\documentclass[11pt,leqno]{amsart}
\usepackage[letterpaper,hmargin=.90in,vmargin=.875in,headheight=15pt,headsep=15pt]{geometry}
\usepackage{lmodern,mathtools,amssymb,xcolor}
\usepackage[expansion=false]{microtype}
\newcommand{\etalchar}[1]{$^{#1}$}
\usepackage[bookmarksnumbered,bookmarksdepth=3,colorlinks=true,allcolors=blue,citecolor=magenta]{hyperref}
\hypersetup{
  pdfauthor={Matthew Rosenzweig}, pdftitle={Convergence and nonconvergence of the Wasserstein gradient flow of the Sinkhorn divergence},
  pdfsubject={Long-time behavior of the Sinkhorn gradient flow and its approximation by particles},
  linktoc=all}
\makeatletter
\renewcommand{\l@section}{\@tocline{1}{3pt}{0pt}{}{\bfseries}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{1.8em}{3.1em}{}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}%
  \z@{.5\linespacing\@plus.7\linespacing}{-.5em}%
  {\normalfont\bfseries\def\@secnumfont{\bfseries}}}
\makeatother
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\KL}{\operatorname{KL}}
\numberwithin{equation}{section}
\title[Convergence and nonconvergence of the Sinkhorn gradient flow]{Convergence and nonconvergence of the Wasserstein\\gradient flow of the Sinkhorn divergence}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Ptwo}{\mathcal P_2(\R^d)}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PP}{\mathbb P}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ind}{\mathbf 1}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense: I directed the work, but OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349. This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University, Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We study the Wasserstein gradient flow of the Sinkhorn divergence
on $\R^d$ for the quadratic cost and its approximation by particle
gradient descent with a fixed sample from the target. For every
fixed regularization parameter $\eps>0$, the flow converges in $W_2$
to a nondegenerate Gaussian target from every initial density of
finite second moment.

In dimensions $d\ge3$, an arbitrarily small smooth perturbation
of the logarithm of a suitable Gaussian density can destroy this
property. Fix $0<m<L$ with $m\eps<1/\sqrt{132}$. Among smooth
targets $p\propto e^{-U}$ with $mI_d\preceq D^2U\preceq LI_d$,
local convergence fails on a dense $G_\delta$ set in $W_2$.
We also construct a single real analytic target in this class such
that every $W_2$ neighborhood of the target contains an open ball of
initial measures, including positive, analytic densities, whose
evolutions stay a positive distance from the target for all time.
Nevertheless, the target is Lyapunov stable, and the linearized
evolution decays in mean square for each fixed gradient displacement.

For $U\in C^2$ with $D^2U\succeq mI_d$ for some $m>0$, we give a
sufficient condition on the steps for almost sure approximation
uniformly in time as the sample sizes tend to infinity, whenever
the flow converges to the target. In the perturbed Gaussian examples
the averages of a bounded Lipschitz function over the two samples
remain separated at every iteration with high probability for all
sufficiently small steps.

Under the two Hessian bounds, for initial densities of finite
second moment and sufficiently small $m\eps$, we prove
\[
 \limsup_{t\to\infty}W_2(q_t,p)
 \le C(d,L/m)\sqrt{\frac{\eps}{1+\log(1/(m\eps))}},
\]
where $q_t$ denotes the law at time $t$. For fixed $d\ge3$ and $0<m<L$,
the dependence of this bound on $\eps$ is sharp as $\eps\downarrow0$. For the same initial data and any target having
a Gaussian moment, the flow converges to the target if the
regularization parameter decreases to zero at an arbitrary rate.
\end{abstract}
\maketitle
\pdfbookmark[1]{Contents}{contents}
\begingroup
\linespread{.84}\small\vspace*{-18pt}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}

In this article, we study the long-time behavior of the Wasserstein
gradient flow of the Sinkhorn divergence. Given a probability
measure $p$ on $\R^d$, the Sinkhorn divergence from $p$ is nonnegative
and vanishes only at $p$. Nevertheless, the point mass at the mean
of $p$ is stationary for the flow. It is natural to ask whether one
has convergence to $p$ if the initial measure has a density.
Throughout the article, we consider measures of finite second moment.

For every fixed regularization parameter $\eps>0$, we prove that if
$p$ is a nondegenerate Gaussian, then the solution $q_t$ converges
to $p$ in the quadratic Wasserstein distance $W_2$ for \emph{every}
initial density $q_0$. In dimensions $d\ge3$, an arbitrarily small
smooth perturbation of the logarithm of a suitable Gaussian density
can destroy this property. In fact, one can fix a positive, real
analytic, uniformly log-concave target $p$ and find positive, analytic
initial densities arbitrarily close to $p$ in $W_2$ for which
\begin{equation}
 \inf_{t\ge0}W_2(q_t,p)>0 .
\end{equation}
Yet $p$ is Lyapunov stable and is the only stationary density.
Moreover, in the linearized equation every fixed gradient
displacement tends to zero in mean square.
Fix $d\ge3$ and $0<m<L$ with $m\eps<1/\sqrt{132}$. Among smooth
targets $p\propto e^{-U}$ with $mI_d\preceq D^2U\preceq LI_d$,
local convergence fails on a dense $G_\delta$ set in $W_2$.

A motivation for studying the flow comes from the problem of sampling
from $p$. Suppose we are given independent samples $X_1^0,\ldots,X_N^0$
from $q_0$ and $Y_1,\ldots,Y_M$ from $p$. Starting from the
$X_i^0$, one may perform gradient descent on the positions
of the $N$ particles for the Sinkhorn divergence between
\begin{equation}
 \frac1N\sum_{i=1}^N\delta_{X_i}
 \qquad\text{and}\qquad
 \frac1M\sum_{j=1}^M\delta_{Y_j},
\end{equation}
keeping the $Y_j$ fixed. If one thinks of $X_i$ as the value of a
transport map at $X_i^0$, one is allowing these $N$ values to vary
freely. This leaves the map undetermined at a new point.

Formally replacing the empirical measures by their laws and passing
to continuous time gives the flow above. How does
the error in approximating the flow by the particle
system depend on time? For a Gaussian target and an
initial density, we prove that the approximation is uniform in time
under a suitable restriction on the steps. In the examples near
Gaussian targets, we exhibit a bounded Lipschitz function, chosen
before sampling, whose averages over the two samples stay separated
at \emph{every} iteration with high probability for large $N,M$,
simultaneously for all sufficiently small steps.

We give precise statements of our main results in Section~\ref{main-results}, where we
also discuss the ideas underlying their proofs and the relevant prior
literature in connection with each problem.

\subsection{The Sinkhorn divergence}\label{intro:divergence}
We measure the error in approximating $p$ by $q$ in the quadratic
Wasserstein distance. Recall that for $q,p$ of finite second moment,
\begin{equation}
 W_2^2(q,p)=\min_{\pi\in\Pi(q,p)}\int |x-y|^2\dd\pi(x,y),
\end{equation}
where $\Pi(q,p)$ is the set of joint laws of $X,Y$ of respective
laws $q,p$. In particular, choosing $X,Y$ to realize the minimum, we
have for any $1$-Lipschitz function $\varphi$,
\begin{equation}
 \left|\int\varphi\dd q-\int\varphi\dd p\right|
 \le \E|X-Y|\le\big(\E|X-Y|^2\big)^{1/2}=W_2(q,p).
\end{equation}

For the gradient descent, we first regularize the transport problem
by setting
\begin{equation}\label{cost}
 C_\eps(q,p)=\min_{\pi\in\Pi(q,p)}
 \left(\frac12\int |x-y|^2\dd\pi(x,y)+\eps\KL(\pi\mid q\otimes p)\right).
\end{equation}
Here, the relative entropy $\KL(\pi\mid q\otimes p)$ equals
$\int f\log f\dd(q\otimes p)$ if $\pi$ has density $f$ with respect
to $q\otimes p$, and is infinite otherwise. Thus, the second term in
\eqref{cost} penalizes the dependence between $X$ and $Y$.

The advantage of the entropy term for computation is that, for two
empirical measures, the optimal mass $\pi_{ij}$ transported from $X_i$
to $Y_j$ is of the form
\begin{equation}
 \pi_{ij}=a_i K_{ij} b_j,\qquad
 K_{ij}=\exp\big(-|X_i-Y_j|^2/(2\eps)\big),
\end{equation}
with $a_i,b_j>0$. Thus, one can compute the plan by alternately
rescaling the rows and columns of $K$ to have sums $1/N$ and $1/M$,
respectively. This is Sinkhorn's algorithm \cite[Lemma~2 and Algorithm~1]{cuturi}.

Note that $C_\eps(p,p)>0$ unless $p$ is a point mass. Indeed, for the
two terms in \eqref{cost} to vanish simultaneously, $X$ and $Y$ would
have to be equal almost surely and independent. Correcting for the
cost of transporting each measure to itself leads to the Sinkhorn
divergence
\begin{equation}\label{debiased}
 S_\eps(q,p)=C_\eps(q,p)-\tfrac12 C_\eps(q,q)-\tfrac12 C_\eps(p,p).
\end{equation}
For compactly supported measures, $S_\eps$ is nonnegative and vanishes
if and only if $q=p$ \cite[Theorem~1]{feydy}. We show in
Lemma~\ref{selfmeasure} that both assertions hold for all measures of
finite second moment.

\subsection{The particle system}\label{intro:particles}
Denote the minimizer in \eqref{cost} by $\pi_{q,p}$ and let
\begin{equation}
 B_{q,p}(x)=\E[Y\mid X=x],\qquad (X,Y)\sim\pi_{q,p}.
\end{equation}
In other words, $B_{q,p}(x)$ is the average destination of the mass
at $x$. Consider a variation $x\mapsto x+sH(x)$ of the first marginal,
where $H$ is a smooth, compactly supported vector field. For $|s|$
small, $\Id+sH$ is invertible. Pushing forward both the plan and
the product of its marginals by the same change of variables
preserves their relative entropy. Thus, if we keep the allocation
of mass fixed, only the quadratic cost varies. By optimality we
formally obtain for the derivative at $s=0$
\begin{equation}
 \int (x-y)\cdot H(x)\dd\pi_{q,p}(x,y)
 =\int (x-B_{q,p}(x))\cdot H(x)\dd q(x).
\end{equation}
In the case of $C_\eps(q,q)$, both marginals vary, giving, by symmetry,
two equal contributions. The resulting factor of two cancels the
factor $1/2$ in \eqref{debiased}, so that the velocity for the descent
is given by
\begin{equation}
 V_{q,p}(x)=\big(B_{q,p}(x)-x\big)-\big(B_{q,q}(x)-x\big)
            =B_{q,p}(x)-B_{q,q}(x).
\end{equation}
Denote by $q_k^{N,M}$ the empirical measure of the positions $X_i^k$
after $k$ iterations and by $p_M$ that of the $Y_j$. Taking as squared
norm of a displacement $(H_1,\ldots,H_N)$ the quantity
$N^{-1}\sum_i|H_i|^2$, we obtain the iteration
\begin{equation}\label{eq:iteration}
 X_i^{k+1}=X_i^k+h_k\big(B_{q_k^{N,M},p_M}(X_i^k)
                   -B_{q_k^{N,M},q_k^{N,M}}(X_i^k)\big),
\end{equation}
where $h_k>0$ is the step size. Differentiation on the space of
labels, as in \eqref{labelgradient} below, gives this formula even
when some of the positions coincide. The second average includes
$X_i^k$ itself. Each iteration of \eqref{eq:iteration} uses two
exact optimal plans and requires no evaluation of the density of $p$.
Computing either plan by Sinkhorn's algorithm is a separate iteration
during which the positions are fixed.

Han et al.~\cite[\S\S3.3--3.4]{Han} fit a generator to points displaced
in this manner, resampling at each step and using an independent second sample
from the generator for the self interaction. In \eqref{eq:iteration}, the self plan uses
the same $N$ particles for both marginals, and the $M$ observations
are fixed throughout. In deriving \eqref{eq:iteration}, we used the inner
product on displacements
induced by the normalized Euclidean norm. In their work on Sinkhorn
barycenters, Shen et al.~\cite{SWRH}
measure the displacement field in a reproducing kernel Hilbert space.

Denote the sample means by $\overline X^k$ and $\overline Y$.
Averaging \eqref{eq:iteration} over $i$, we obtain
\begin{equation}
 \overline X^{k+1}-\overline Y=(1-h_k)(\overline X^k-\overline Y).
\end{equation}
Indeed, the two conditional means average to $\overline Y$ and
$\overline X^k$, respectively. Thus, a single step of size one matches
the means. On the other hand, if all the particles start at
$\overline Y$, both conditional means equal $\overline Y$ at every
particle and the configuration is stationary.

\subsection{The Wasserstein gradient flow}\label{intro:flow}
The analogous observation at the level of the laws is that the point
mass at the mean of $p$ is a stationary solution of
\begin{equation}\label{flow}
 \partial_t q_t+\operatorname{div}(q_t V_{q_t,p})=0,\qquad q_{t=0}=q_0,
\end{equation}
which is the Wasserstein gradient flow of $S_\eps(\cdot,p)$. Suppose
for the moment that $p$ has a smooth, positive density, also denoted by
$p$, and that the Hessian of $-\log p$ is bounded above and below by
positive multiples of the identity. For every initial datum of finite
second moment, we construct a unique global characteristic solution
of \eqref{flow} and prove the dissipation identity
\begin{equation}
 \frac{\dd}{\dd t}S_\eps(q_t,p)=-\int |V_{q_t,p}(x)|^2\dd q_t(x).
\end{equation}
In particular, the dissipation vanishes as soon as the velocity field
vanishes on the support of $q_t$. As the example of the point mass
shows, this can happen even when $S_\eps(q_t,p)>0$.

Carlier, Chizat, and Laborde \cite[\S4.2]{ccl} raised the convergence
question on a compact convex domain, allowing for general initial
measures. On $\R^d$, Hardion and Lacombe~\cite[Theorem~1.1(b)]{hl}
showed that for a singular Gaussian initial measure and a nondegenerate
Gaussian target, the flow converges to a measure different from the
target.

For a stationary measure $s$ we only require $V_{s,p}$ to vanish
on the support of $s$. Vanishing everywhere, as considered by
Han et al.~\cite[\S3.2, following (10)]{Han}, is a stronger
condition. If $s$ has a density, the two conditions agree. Indeed,
the velocity is real analytic and in this case vanishes on a set of
positive Lebesgue measure, hence everywhere. The conditional means
are, up to a common factor, gradients of logarithms of Laplace
transforms. Equality of the means thus gives equality of the
conditional laws by uniqueness of the Laplace transform (see
Subsection~\ref{sec:stationary-densities}).
Their second marginals therefore coincide, i.e., $s=p$.

Moreover, if $q_0$ has a density, so does $q_t$ for every finite
$t$. Hardion and Lacombe~\cite[\S6]{hl} suggested that absolute
continuity of $q_0$ might suffice for convergence to $p$. The
difficulty is that a limit of absolutely continuous measures may
be singular.

\subsection{Convergence to a Gaussian target}\label{intro:gaussian}
When $q_0$ and $p$ are nondegenerate Gaussians, $q_t$ remains Gaussian,
and Hardion and Lacombe \cite[Theorem~1.1]{hl} proved convergence by
studying the evolution of the mean and covariance matrix. We show that
one may dispense with the Gaussian assumption on the initial datum.
Namely, for a nondegenerate Gaussian target,
\begin{equation}
 \lim_{t\to\infty}W_2(q_t,p)=0
 \qquad\text{for every initial density $q_0$ of finite second moment.}
\end{equation}
We require neither smoothness nor strict positivity of $q_0$. For
instance, the initial density may be supported on a
union of disjoint balls of arbitrarily small radii.

The distance to the Gaussian need not decrease along the flow.
Even on the line, for $p=\mathcal N(0,1)$ and a suitable positive,
analytic initial density, it increases initially (Remark~\ref{rise}).

To explain the argument, let us first return to the above class of
smooth targets. The orbit is relatively compact in $W_2$ and every
limit as $t\to\infty$ is stationary. For such a limit $s$, take
$(X,Y)\sim\pi_{s,p}$ and $(X,X')\sim\pi_{s,s}$. By stationarity,
$\E[Y\mid X]=\E[X'\mid X]$. On the other hand, the conditional law
of $Y$ given $X=x$ is obtained by weighting a fixed measure by
$e^{x\cdot y/\eps}$ and normalizing. Differentiating the numerator
and denominator of the mean, and arguing similarly for $X'$, gives
\begin{equation}
 \eps D_xB_{s,p}(x)=\Cov(Y\mid X=x),\qquad
 \eps D_xB_{s,s}(x)=\Cov(X'\mid X=x).
\end{equation}
In the formula for total covariance, the covariances of the two
conditional means cancel. Thus, the difference of the total variances
is given by
\begin{align}
 \tr\Cov(p)-\tr\Cov(s)
 &=\E\big[\tr\Cov(Y\mid X)-\tr\Cov(X'\mid X)\big]\notag\\
 &=\eps\int\Div V_{s,p}\dd s .
\end{align}

Suppose every limit had smaller total variance than $p$. By relative
compactness and continuity of the mean divergence, we would have
\begin{equation}
 \inf_{t\ge T}\int\Div V_{q_t,p}\dd q_t>0
\end{equation}
for some $T$. It is here that we use the absolute continuity of $q_0$.
If the differential entropy $-\int q_t\log q_t$ is initially finite,
its derivative equals the integral above for almost every $t$.
The entropy would grow at least linearly, whereas the second moment
bound gives a uniform upper bound. For general initial densities we
transport a normalized restriction of $q_0$ along the original
characteristics. Extending the estimate of
Feng~\cite[Lemma~6.2]{feng} for compactly supported data, we obtain
\begin{equation}
 \limsup_{T\to\infty}\frac1T\int_0^T\!\int\Div V_{q_t,p}\dd q_t\dd t
 \le0 .
\end{equation}
This again contradicts the positive lower bound. Hence, along some
sequence of times tending to infinity the solution converges in
$W_2$ to a stationary measure of total variance at least that of $p$.

For a Gaussian target, every stationary measure other than $p$ has
strictly smaller total variance. Consequently, $q_t$ converges to $p$
along the preceding sequence. By continuity, $S_\eps(q_t,p)$ tends
to zero along this sequence, hence along the whole flow by monotonicity.
Thus, every limit has zero Sinkhorn divergence from $p$ and equals
$p$. Relative compactness now gives convergence in $W_2$.

\subsection{Perturbations of a Gaussian target}\label{intro:perturbations}
Writing $p=e^{-U}/Z$, where $Z$ normalizes the mass to one, the
Gaussian assumption amounts to requiring that $D^2U$ be a constant
positive definite matrix. A natural relaxation is to allow the Hessian
to vary with $x$, requiring that for some $0<m<L$,
\begin{equation}\label{intro:curvature}
 m|v|^2\le v\cdot D^2U(x)v\le L|v|^2
 \qquad\text{for every }x,v\in\R^d.
\end{equation}
In particular, $U$ is uniformly convex, or equivalently, $p$ is
uniformly log-concave. In dimensions $d\ge3$, even assuming $U$ real
analytic and $L/m$ arbitrarily close to one does not suffice for
convergence.

For suitable targets of this kind we construct a finitely supported
stationary measure of larger total variance than $p$. The existence of
such a measure leaves open the possibility of convergence from every
density. We use that the velocity field points strictly inward on
small spheres centered at the points of the support. One might
therefore try spreading the mass of each point over a small ball about
it. The difficulty is that in so doing we change the velocity field
itself. We show that most of the mass can nevertheless be kept in
the union of the balls for all time, although the target assigns very
little mass to this union.

Note that $L/m$ leaves the scale undetermined. Multiplying all lengths
by $\lambda>0$ and $\eps$ by $\lambda^2$ simply rescales the flow.
Fix $\eps>0$ and consider a centered Gaussian of covariance $\sigma^2 I_d$
with $\sigma^2$ sufficiently large compared to $\eps$ (e.g.,
$\sigma^2\ge12\eps$). We construct real analytic potentials
\begin{equation}
 U_j(x)=\frac{|x|^2}{2\sigma^2}+u_j(x)
 \qquad\text{with}\qquad
 \sup_{x\in\R^d}|\partial^\alpha u_j(x)|\longrightarrow0
 \quad\text{for every multi-index }\alpha,
\end{equation}
including $\alpha=0$, such that for each corresponding target there
is a positive, analytic initial density for which the distance to the
target stays bounded away from zero for all time. Moreover, we may choose the initial
densities so that the initial distances tend to zero as $j\to\infty$. For each
$j$, keeping the initial datum fixed and changing the target back to
the Gaussian restores convergence.

Since the target varies with $j$, the preceding result leaves open
the possibility that for each \emph{fixed} target there is a
neighborhood of the target in which one has convergence from every
initial density. We show that even this local convergence may fail.
More precisely, fix $d\ge3$ and $0<m<L$ with $m\eps<1/\sqrt{132}$.
We construct a single real analytic target $p$ satisfying
\eqref{intro:curvature} such that every $W_2$ neighborhood of $p$
contains an open ball of initial measures whose evolutions remain
separated from $p$ for all time. Each ball contains positive, analytic
densities.

It is worth pointing out that every smooth target satisfying
\eqref{intro:curvature} is \emph{Lyapunov stable} for \eqref{flow},
i.e., given any tolerance, a solution starting sufficiently close
to the target in $W_2$ remains within this tolerance for all time.
For the target just constructed and every $r>0$, we may choose a
positive, analytic initial density $q_0$ with $q_0/p$ bounded above
and away from zero such that
\begin{equation}
 0<\inf_{t\ge0}W_2(q_t,p)\le\sup_{t\ge0}W_2(q_t,p)<r .
\end{equation}
Yet for this same solution there are $c,C>0$ such that
\begin{equation}
 \lim_{t\to\infty}\sup_{A\ {\rm Borel}}|q_t(A)-p(A)|=1,\qquad
 ct-C\le\KL(q_t\mid p)\le d\,t+C\qquad(t\ge0) .
\end{equation}
For the lower bound we show that at least
three quarters of the mass lies in finitely many balls whose radii
decrease exponentially. To prove the assertion concerning total variation, we
also use that every stationary measure other than $p$ is singular. We give
the argument in Subsection~\ref{sec:fixed-concentration}. The comparison
constants for the initial densities may depend on $r$.

The failure of local convergence is also undetected by linearizing
\eqref{flow} about $p$. For each fixed smooth, compactly supported
gradient displacement the linearized evolution tends to zero in
mean square. This convergence is nonuniform. The eigenvalues of
the linearized operator are negative and accumulate at zero, so
at any prescribed time the mean square can be arbitrarily close to
one for an initial displacement of unit mean square.

For the same $d,m,L,\eps$, fix $r>0$.
Among smooth targets satisfying \eqref{intro:curvature}, there is
a relatively open dense set in $W_2$ with the following property.
For each target
in this set, there is an open ball of initial measures, all within
distance $r$ of the target, whose evolutions remain separated from
it for all time.

The open dense set of targets may depend on $r$. Nevertheless, we
show that its intersection over $r=1,1/2,1/3,\ldots$ is still dense.
Thus, local convergence fails on a dense $G_\delta$ set of smooth
targets. We make no assertion of density for the initial measures.
The existence of a single \emph{analytic} target with failure of local
convergence requires a separate argument.

Finally, by restricting the target to a sufficiently large closed ball
and renormalizing, we obtain a negative answer to the question of
Carlier, Chizat, and Laborde even for absolutely continuous initial data
in dimensions $d\ge3$. The target is smooth and uniformly log-concave
on the ball and the initial density is smooth and supported in its
interior.

\subsection{Approximation by particles}\label{intro:approximation}
Han et al.~\cite[Theorem~B.4 and Proposition~B.7]{Han} showed that
for compactly supported initial and target measures the particle system
\eqref{eq:iteration} with constant step size approximates the solution of \eqref{flow}
on any fixed interval $[0,T]$ as both sample sizes tend to infinity
and the step size tends to zero. To approximate $p$ by the particles, one
would like to take $T$ large enough that $q_T$ is close to $p$, by
which time the error in the particle approximation may also be large.

Suppose that $p\propto e^{-U}$ with $U\in C^2(\R^d)$ and
$D^2U\succeq mI_d$ for some $m>0$. If $q_t$ converges to $p$ in
$W_2$, we prove that the approximation is uniform on the whole
half-line. Take the first $N$ and $M$ observations of two independent
sequences of i.i.d.\ samples from $q_0$ and $p$, respectively.
Writing $t_k=\sum_{j<k}h_j$ for the elapsed time, we have almost surely
\begin{equation}
 \sup_{k\ge0}W_2(q_k^{N,M},q_{t_k})\longrightarrow0
 \qquad\text{as }\min(N,M)\longrightarrow\infty,
\end{equation}
uniformly over steps $0<h_k\le(5+4\log(2N))^{-1}$. We follow the
flow up to a large fixed time, when $S_\eps(q_t,p)$ is small. By
then the divergence of the particles from $p_M$ is also small and
the step restriction prevents it from increasing. Compactness allows
us to conclude in $W_2$.

In particular, for a nondegenerate Gaussian target and any initial
density of finite second moment, we may choose when to stop after
seeing the samples and still recover the target, provided the elapsed
time tends to infinity with the sample sizes. We obtain no rate in
$N,M$ and do not know whether the logarithmic restriction on the
steps is necessary for this approximation. The conclusion concerns
the empirical measure of the $N$ particles. It gives no guarantee for
the image of a fresh draw from $q_0$.

In our counterexamples for the flow, approximation on fixed time
intervals leaves open the possibility that the particles eventually
approximate the target. For the examples near Gaussian targets, let
$0\le\varphi\le1$ be a Lipschitz function equal to one on the small
balls about the sites of the stationary measure and zero outside slightly larger balls. We can
choose $\varphi$ before drawing either sample so that, with probability
tending to one as $N,M\to\infty$,
\begin{equation}\label{intro:observation}
 \frac1N\sum_{i=1}^N\varphi(X_i^k)
 -\frac1M\sum_{j=1}^M\varphi(Y_j)\ge\tfrac14
 \qquad\text{for every }k\ge0.
\end{equation}
This holds simultaneously for all positive steps below a bound
independent of $N,M$. In particular, no choice of stopping
time can eliminate the discrepancy between these two sample averages
on the event in \eqref{intro:observation}.

To reconcile \eqref{intro:observation} with the fact that we may take
the initial measure arbitrarily close to the target, recall that the
left-hand side is bounded above by the Lipschitz constant of $\varphi$
times $W_2(q_k^{N,M},p_M)$. Thus, the closer the measures, the larger
the Lipschitz constant must be.

\subsection{Gaussian initial data}\label{intro:gaussian-data}
In the preceding examples we chose the initial datum depending on the
target. Suppose instead that $q_0$ is the standard Gaussian. In
sufficiently high dimension we construct centered analytic targets
satisfying \eqref{intro:curvature}, with $L/m$ arbitrarily close to one,
for which both the flow and the particles stay a positive distance from
the target for all time. For the particles this holds with high
probability for large samples, simultaneously for all sufficiently
small steps.

Here, the target variances and $\eps$ are large compared to the initial
variance. At comparable variances we do not know whether, for some
fixed step $0<h\le1$ and bounded Lipschitz function $\varphi$, the
particle average of $\varphi$ can exceed $\int\varphi\dd p$ by a
fixed positive amount at every iteration after a fixed number of
steps, with probability tending to one as $N,M\to\infty$. We leave
this open for centered analytic targets with all directional variances
and all eigenvalues of $D^2U$ between $1/2$ and $2$, and $\eps$ no
larger than the smallest variance of either measure.

We can, however, bound the size of such a discrepancy. Fix $p,\eps$
as above and a bounded Lipschitz function $\varphi$. Suppose that
\begin{equation}
 c>\int\varphi\dd(s-p)
\end{equation}
for every stationary measure $s$ of total variance at least that of
$p$. There exist $b,h_0>0$ such that, for each fixed step $0<h\le h_0$
and each integer $0\le K\le e^{b/(2h)}$,
\begin{equation}
 \PP\left(\inf_{k\ge K}\left(\frac1N\sum_{i=1}^N\varphi(X_i^k)
             -\int\varphi\dd p\right)\ge c\right)
 \longrightarrow0\quad\text{as }N,M\to\infty .
\end{equation}
If after an orthogonal change of coordinates $p$ is a product of
one-dimensional or radial factors on the respective coordinate
subspaces, the same conclusion holds for every fixed $K\ge0$.

\subsection{The one-dimensional case}\label{intro:line}
The construction of stationary measures described above breaks down
in dimension one. Indeed, under \eqref{intro:curvature} we show that
any stationary measure distinct from $p$ has an atom at which the
derivative of the velocity is strictly positive.
In particular, near this atom the velocity points away from it. As a
consequence, if $q_0$ is atomless with finite second moment and $q_t$
converges weakly as $t\to\infty$, then $q_t$ converges to $p$ in $W_2$.
Whether different sequences of times can yield different limits
remains open. We also do not know whether convergence
from a density holds in general in dimension two.

For the particles on the line, we obtain convergence by taking the
time limit first. Start from distinct positions, sample the target as
above and use a sufficiently small constant step depending on $N$.
The positions have limits as $k\to\infty$. As $N,M\to\infty$, the
empirical measure of these limiting positions converges almost surely
in $W_2$ to $p$. This order of limits leaves the problem for the
flow open.

If we allow an error of order $\sqrt\eps$, a single step may suffice.
Recall that a step of size one matches the sample
means. In the unregularized problem at the level of the laws, the
optimal map $T$ between two densities matches points of equal rank,
while the optimal map from a density to itself is the identity. Thus,
a unit step sends $x$ to $x+(T(x)-x)=T(x)$.

Suppose now that $q_0$ is the standard Gaussian on the line and that
$p\propto e^{-U}$ is centered, with $U\in C^2(\R)$ and
$1/2\le U''\le2$. For fixed $0<\eps\le\min(1,\operatorname{Var}(p))$,
we show that, with probability tending to one as $N,M\to\infty$, the
$W_2$ error is at most $C\sqrt\eps$ after the first unit step and at
every subsequent unit step. The constant $C$ is independent of $\eps$,
although the necessary sample sizes may depend on it. This estimate
does not imply convergence to $p$ at fixed $\eps$.

\subsection{Rates of convergence to a Gaussian target}\label{intro:rates}
Even for a standard Gaussian target, the time needed to obtain a good
approximation may be prohibitively large. Fix a positive upper bound
on the relative entropy $\KL(q_0\mid p)$. Uniformly over this class of
initial data we have $S_\eps(q_t,p)\le C/t$. On the other hand, the
supremum of $W_2(q_t,p)$ over the same class is of order
$(\log t)^{-1/2}$ as $t\to\infty$. In the lower bound the initial
datum may depend on $t$.

To see the origin of the logarithm, perturb the Gaussian density by
oscillations of wavelength $\ell$. We construct examples in which $W_2(q_0,p)$ is of order $\ell$, while $S_\eps(q_0,p)$ is exponentially small in
$1/\ell^2$. By Cauchy--Schwarz along characteristics and the
dissipation identity,
\begin{equation}
 W_2^2(q_t,q_0)\le t\int_0^t\!\int |V_{q_s,p}|^2\dd q_s\dd s
 \le t S_\eps(q_0,p).
\end{equation}
Consequently, the time needed just to halve the initial error may
be exponentially large in $1/\ell^2$.

In this example the initial error tends to zero with $\ell$. By
taking products we obtain a lower bound on the time needed to attain
a \emph{fixed} accuracy in high dimension. For $0<m<1<L$ and all
sufficiently large $d$, we construct a positive, analytic product
density $q_0$ satisfying \eqref{intro:curvature} with the \emph{same
mean and covariance} as the standard Gaussian target, for which
\begin{equation}
 W_2(q_t,p)\ge\eta\qquad\text{for every }0\le t\le\exp(c d^{1/3}),
\end{equation}
where $c,\eta>0$ are independent of $d$. In fact, for each such $d$,
there is a $1$-Lipschitz function with values in $[-1,1]$ whose
expectations under $q_t$ and $p$ differ by at least $\eta$ throughout
this interval. The flow is a product of one-dimensional flows, so
that the squared Wasserstein distances add over the coordinates.
Thus, even for the exact flow \eqref{flow}, no polynomial in $d$
bounds the time needed to reduce the error below $\eta$. The same
lower bound holds if we interchange the initial and target measures,
in which case we make no assertion of eventual convergence.

\subsection{Dependence on the regularization parameter}\label{intro:regularization}
In view of the counterexamples, it is of interest to quantify how far
the flow can remain from the target for small $\eps$. For compactly supported initial and
target measures, with the former absolutely continuous, Feng
\cite[Theorem~3.1]{feng} obtained an upper bound of order $\sqrt\eps$
for $\limsup_{t\to\infty}W_2(q_t,p)$ in fixed dimension. The target
need not have a density. We consider targets satisfying
\eqref{intro:curvature}, which have full support on $\R^d$. For fixed
$m,L$ and $d\ge3$, we show that
\begin{equation}
 \sup_{q_0,p}\limsup_{t\to\infty} W_2(q_t,p)
 \quad\text{is of order}\quad
 \sqrt{\frac{\eps}{\log(1/\eps)}}\qquad\text{as }\eps\downarrow0.
\end{equation}
The supremum is over all initial densities of finite second moment
and targets satisfying \eqref{intro:curvature}. In particular, the
target may depend on $\eps$. The upper bound holds in every dimension.

In dimensions $d\ge3$ we can also keep the target fixed. For each
integer $k\ge2$ there is a target with $C^k$ potential for which the
lower bound holds along a sequence tending to zero, with a constant
depending on $k$. If we require the potential to be $C^\infty$, we
obtain a lower bound with an additional factor tending to zero as
slowly as we please. In both statements the initial density may depend
on $\eps$.

The preceding bounds concern a family of flows,
one for each fixed $\eps>0$. If we vary $\eps$ along a single flow, we
obtain convergence to the target in $W_2$ for
\emph{every} positive nonincreasing function $\eps(t)$ tending to zero,
with no restriction on the rate of decay. It suffices that $\int e^{a|y|^2}\dd p(y)<\infty$ for
some $a>0$ and that $q_0$ be absolutely continuous with finite second
moment.

In particular, in our counterexamples with an initial density we may keep
$\eps$ fixed for as long as we please, during which time the solution
remains a positive distance from the target. If we then let $\eps$
decrease to zero, the solution converges to the target. This last
result concerns the continuous flow. Our particle results use a fixed
$\eps$ throughout the iteration.

\clearpage
\section{Main results}\label{main-results}

\subsection{Mathematical formulation}\label{results:setup}
We refer to $\eps$ as the regularization parameter or coefficient.
We keep it fixed and positive except at the end of
Subsection~\ref{results:reg}. We write $\Ptwo$ for the space of Borel
probability measures on $\R^d$ with finite second moment, endowed with
the distance $W_2$. We say that $q$ has a \emph{Gaussian moment} if
$\int e^{a|x|^2}\dd q(x)<\infty$ for some $a>0$. We use the same
letter for a measure and its density when the latter exists.

For $0<m<L$, denote by $\mathcal C_{m,L}$ the class of smooth
probability densities
\begin{equation}\label{class}
 p=\frac{e^{-U}}{\int_{\R^d}e^{-U}},\qquad
 mI_d\preceq D^2U(x)\preceq LI_d\quad (x\in\R^d).
\end{equation}
We specify when only $U\in C^2$ is required. Unless otherwise indicated,
open sets and dense sets of targets refer to the relative $W_2$ topology
on $\mathcal C_{m,L}$. Each such target has a Gaussian moment. Indeed, if $x_*$ minimizes $U$, then
\begin{equation}
 p(x)\le\left(\frac{L}{2\pi}\right)^{d/2}e^{-m|x-x_*|^2/2},
\end{equation}
as follows by using the two quadratic bounds about $x_*$ in the
numerator and denominator of \eqref{class}.

\subsubsection{The two optimal plans}\label{results:plans}
We use $\Pi(q,\nu)$ for the set of couplings of $q,\nu\in\Ptwo$
and $\KL(\cdot\mid\cdot)$ for relative entropy. Let $\pi_{q,\nu}$ be
the unique minimizer in \eqref{cost}. We remove from the quadratic cost
the terms whose integrals are fixed by the marginals. Thus, setting
\begin{equation}\label{s2:payoff}
 A(q,\nu)=\sup_{\pi\in\Pi(q,\nu)}
 \left(\int x\cdot y\dd\pi(x,y)-\eps\KL(\pi\mid q\otimes\nu)\right),
\end{equation}
we have
\begin{equation}
 S_\eps(q,p)=\tfrac12 A(q,q)+\tfrac12 A(p,p)-A(q,p).
\end{equation}
The unique maximizer in \eqref{s2:payoff} is $\pi_{q,\nu}$.
By the usual representation of the entropic optimal plan
\cite[\S1]{nw}, its conditional law given $x$ is of the form
\begin{equation}\label{s2:row}
 \pi_{q,\nu}(\dd y\mid x)=
 \frac{e^{x\cdot y/\eps}\dd\beta(y)}
 {\int e^{x\cdot z/\eps}\dd\beta(z)}
\end{equation}
for a measure $\beta$ depending on both marginals. More precisely,
$\dd\beta=e^{-g/\eps}\dd\nu$, where $f,g$ are the \emph{dual potentials}
for \eqref{s2:payoff}, normalized in the self problem by $f=g$. Thus,
\begin{equation}
 \frac{\dd\pi_{q,\nu}}{\dd(q\otimes\nu)}(x,y)
 =e^{(x\cdot y-f(x)-g(y))/\eps}.
\end{equation}
We call $\pi_{q,p}$ and $\pi_{q,q}$ the cross and self plans,
respectively, and $B_{q,p}$ and $B_{q,q}$ the corresponding conditional
means. At any $x$ for which the denominator in \eqref{s2:row} is
finite in a neighborhood of $x$, we may differentiate the conditional
mean defined by \eqref{s2:row}. Indeed, take $a>0$ so small that the
denominator is finite at the vertices of $x+[-a,a]^d$. For
$|x'-x|_\infty\le a/2$,
\begin{equation}
 (1+|y|^2)e^{x'\cdot y/\eps}
 \le C_{a,\eps}\sum_{\omega\in\{-1,1\}^d}e^{(x+a\omega)\cdot y/\eps}.
\end{equation}
The right-hand side is integrable against $\beta$. Differentiating
the quotient gives
\begin{equation}\label{s2:cov}
 \eps D_xB_{q,\nu}(x)
 =\int (y-B_{q,\nu}(x))\otimes(y-B_{q,\nu}(x))\dd\pi_{q,\nu}(y\mid x).
\end{equation}
A priori, a conditional law is determined only $q$-almost everywhere.
For the two choices $\nu=p,q$ below, with $p$ having a Gaussian
moment, we show that the denominator in \eqref{s2:row} is finite at
\emph{every} $x\in\R^d$ and that $B_{q,\nu}$ is real analytic. We will
use this fact when displacing the atoms of a discrete measure $q$.

\subsubsection{Continuous and discrete time}\label{results:time}
Write $V_{q,p}=B_{q,p}-B_{q,q}$. A characteristic solution of
\eqref{flow} is the law $q_t$ of $X_t$ satisfying
\begin{equation}\label{s2:char}
 X_t=X_0+\int_0^t V_{q_s,p}(X_s)\dd s,\qquad X_0\sim q_0 .
\end{equation}
We take the integral in $L^2$ on the probability space carrying $X_0$.
Here and below, $T_\# q$ denotes the image of $q$ under $T$.
A measure $s$ is stationary if $V_{s,p}$ vanishes on $\supp s$.
The condition $V_{s,p}\equiv0$ on $\R^d$ discussed by Han et
al.~\cite[\S3.2, following (10)]{Han} is stronger. Indeed, suppose
$p$ has a Gaussian moment and is not a point mass. For
$a=\int y\dd p(y)$ and $s=\delta_a$, the cross and self conditional
laws at $a$ are $p$ and $\delta_a$, respectively. Thus, by \eqref{s2:cov},
\begin{equation}
 V_{s,p}(a)=0,\qquad \eps D_xV_{s,p}(a)=\Cov(p)\ne0 .
\end{equation}
If $s$ has a density, the two conditions agree by analyticity, as
we show in Subsection~\ref{sec:stationary-densities}.

For related questions concerning maximum
mean discrepancy, see Arbel et al.~\cite{AKSG} and, for the energy
kernels, Rosenzweig, Slep\v{c}ev, and Wang~\cite{RSW}. For critical
points of the sliced Wasserstein distance, see Vauthier, Korba, and
M\'erigot~\cite{VKM}.

For steps $h_j>0$ define $t_0=0$, $t_k=\sum_{j<k}h_j$, and let
\begin{equation}\label{s2:pop}
 Q_0=q_0,\qquad Q_{k+1}=(\Id+h_kV_{Q_k,p})_\#Q_k .
\end{equation}
We call \eqref{s2:pop} the \emph{population iteration}. Replacing
$q_0,p$ in this recursion by empirical measures $q_0^N,p_M$ gives
exactly the empirical measure $q_k^{N,M}$ of \eqref{eq:iteration}.
The target measure $p_M$ is the same at all steps. Unless otherwise
specified, we take two independent sequences, one i.i.d.\ with law
$q_0$, the other i.i.d.\ with law $p$, and use their first $N$ and
$M$ terms, respectively. All limits as $N,M\to\infty$
mean $\min(N,M)\to\infty$.

Theorem~\ref{s2:well} reduces the problem of convergence to the
identification of the stationary measures that can arise as limits.
There are two uses of \eqref{s2:cov} in this problem. Averaging the
identity for the two plans against a stationary measure compares its
covariance with that of $p$. For a Gaussian target this comparison,
together with an entropy estimate, suffices to prove convergence from
every density of finite second moment (Theorem~\ref{s2:gaussian}).
In the opposite direction we use \eqref{s2:cov} at individual points
to construct a finite stationary measure about whose sites the flow
confines most of the mass (Theorems~\ref{s2:near} and~\ref{s2:dense}).

\subsection{Well-posedness and particle approximation}\label{results:flow}
For measures supported on a compact convex set, Carlier, Chizat, and
Laborde~\cite[\S4.2]{ccl} obtained well-posedness from regularity
of the potentials under displacements of the marginals. On $\R^d$,
a uniform Lipschitz bound on the self mean would require, by
\eqref{s2:cov}, an upper bound on a conditional covariance even at
a point carrying very little mass. For well-posedness a one-sided
estimate suffices.

\begin{samepage}
\begin{theorem}\label{s2:well}
Suppose that $p$ has density proportional to $e^{-U}$, with
$U\in C^2(\R^d)$ and $D^2U\succeq mI_d$ for some $m>0$.
For every $q_0\in\Ptwo$, \eqref{s2:char} has a unique global solution
$X\in C^1([0,\infty),L^2)$. For two initial measures and the same target,
\begin{equation}\label{s2:diss}
 W_2(q_t,\widetilde q_t)\le e^{t/(m\eps)}W_2(q_0,\widetilde q_0),
 \qquad
 \frac{\mathrm d}{\mathrm dt}S_\eps(q_t,p)
 =-\int |V_{q_t,p}|^2\dd q_t .
\end{equation}
The orbit is relatively compact in $W_2$. Every limit as $t\to\infty$
is stationary and has a Gaussian moment. Absolute continuity of $q_0$
is preserved at every finite time.
\end{theorem}
\end{samepage}

To explain the estimate, let $q_X$ denote the law of a square-integrable
random variable $X$. The two inequalities we use, for $X,Z$ on the same
probability space, are
\begin{align}
 \|B_{q_X,p}(X)-B_{q_Z,p}(Z)\|_2
 &\le (m\eps)^{-1}\|X-Z\|_2,\label{s2:cross}\\
 \E\big[(X-Z)\cdot(B_{q_X,q_X}(X)-B_{q_Z,q_Z}(Z))\big]&\ge0.
 \label{s2:self}
\end{align}
In \eqref{s2:cross}, both the point of evaluation and the first
marginal change. We compare the optimal plans on the common space
of labels. Their symmetrized relative entropy controls the squared
difference of the conditional means, since the conditional laws
inherit the lower curvature bound $m$ from $p$. Here, we apply the
Brascamp--Lieb inequality also to the exponential tilts of these
laws (cf.~\cite[Proposition~10.1]{sw}). For \eqref{s2:self}, we show
that $X\mapsto A(q_X,q_X)/2$ is convex with gradient $B_{q_X,q_X}(X)$.
It is the minus sign of the self term in $V_{q,p}$ that gives the
desired one-sided inequality.

For compactness we use a bound independent even of the second moment
of $q$. If $(X,X')\sim\pi_{q,q}$, then
\begin{equation}\label{s2:subg}
 \E e^{v\cdot(X-X')}\le e^{\eps|v|^2/2}
 \qquad(v\in\R^d).
\end{equation}
Indeed, write $\pi_{q,q}=K(\sigma_q\otimes\sigma_q)$ with
$K(x,y)=e^{-|x-y|^2/(2\eps)}$. After completing the square,
\eqref{s2:subg} amounts to
\begin{equation}
 \iint K(x,y+\eps v)\dd\sigma_q(x)\dd\sigma_q(y)
 \le\iint K(x,y)\dd\sigma_q(x)\dd\sigma_q(y)=1 .
\end{equation}
This is Cauchy--Schwarz for the translation-invariant positive
definite kernel $K$ (Lemma~\ref{selfmeasure}).
In particular, $\E|X-X'|^2\le d\eps$, cf.~\cite[Proposition~5.2]{feng}
for compactly supported laws.

If $Y_t,X'_t$ are cross and self partners of $X_t$, then
\begin{equation}
 X_t=e^{-t}X_0+
 \int_0^t e^{s-t}\E[Y_s+X_s-X'_s\mid X_s]\dd s .
\end{equation}
By \eqref{s2:subg} and Jensen's inequality the integral has a Gaussian
moment uniformly in $t$. The initial term tends to zero in $L^2$.
This proves compactness at large times and gives the asserted moment
of the limits even for initial data with only a second moment.
If $t_j\to\infty$ and $q_{t_j}\to s$, the dissipation on
$[t_j,t_j+1]$ tends to zero by \eqref{s2:diss}. It bounds
$\sup_{0\le u\le1}W_2^2(q_{t_j+u},q_{t_j})$ by Cauchy--Schwarz.
Thus, the same dissipation tends to $\int|V_{s,p}|^2\dd s$ by
continuity of the squared speed, proving stationarity.

The same factorization of the self plan gives a lower bound for
the energy. Testing the cross problem with the dual potentials of
the two self problems, we obtain, for all $q,p\in\Ptwo$,
\begin{equation}
 S_\eps(q,p)\ge\tfrac{\eps}2
 \|k*\sigma_q-k*\sigma_p\|_{L^2(\R^d)}^2,\qquad
 k(z)=\left(\frac{2}{\pi\eps}\right)^{d/4}e^{-|z|^2/\eps}.
\end{equation}
We convolve before subtracting since the factors may have infinite
mass. On a unit cube $Q$ we have
$e^{-d/(2\eps)}\sigma_q(Q)^2\le\pi_{q,q}(Q\times Q)\le q(Q)$.
If $q$ has a Gaussian moment, the square roots of the masses of
the unit lattice cubes are summable. Thus, for $q,p$ with Gaussian
moments both factors are finite, and expanding the square gives
\begin{equation}\label{s2:kernel}
 S_\eps(q,p)\ge\frac{\eps}2
 \iint K(x,y)\dd(\sigma_q-\sigma_p)(x)\dd(\sigma_q-\sigma_p)(y).
\end{equation}
In either case, vanishing of the right-hand side implies
$\sigma_q=\sigma_p$, hence $q=p$ by taking marginals
(Lemma~\ref{selfmeasure}). This extends the separation argument
of Feydy et al.~\cite[Theorem~1]{feydy} beyond compact support.

\subsubsection{Approximation of the iteration and of the flow}\label{results:approximation}
Fix a deterministic sequence of positive steps. For every fixed $k$,
\begin{equation}\label{s2:fixedk}
 W_2(q_k^{N,M},Q_k)\longrightarrow0\qquad\text{almost surely}.
\end{equation}
Here, the number of updates is fixed and the steps need not be small. In
general, $Q_k$ differs from $q_{t_k}$. The initial measure $q_0\in\Ptwo$ is
arbitrary and a Gaussian moment of $p$ suffices.
This follows by induction from continuity of the two conditional means
in $L^2$ under convergence in $W_2$ with a common Gaussian moment bound
on the targets. The latter bound holds almost surely for the empirical
targets by the strong law.

To compare instead with $q_{t_k}$ we let the mesh tend to zero. For
compactly supported data and constant step, Han et al.~\cite[Theorem~B.4
and Proposition~B.7]{Han} obtained a bound on each fixed time interval,
linear in the step and the two sampling errors. Our estimate
on a fixed interval allows unbounded supports and variable steps.
The bound on $W_2$ is linear in the initial error, but contains
the square roots of the maximal step and of the $W_2$ error in the
target. If the flow converges to $p$, we can also approximate it
uniformly on the whole half-line.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:track}
Let $q_0\in\Ptwo$ and let $p$ be as in Theorem~\ref{s2:well}.
Let $q_0^n$ consist of $N_n\to\infty$ equally weighted particles
and let $p_n$ be finitely supported. Suppose
\begin{equation}
 W_2(q_0^n,q_0)+W_2(p_n,p)\longrightarrow0.
\end{equation}
Denote the corresponding iterates by $q_k^n$. For each $T<\infty$,
all large $n$, and $0<\tau\le1$,
\begin{equation}\label{s2:local}
 \sup_{0<h_j\le\tau}\ \sup_{t_k\le T} W_2^2(q_k^n,q_{t_k})
 \le C_T\big(W_2^2(q_0^n,q_0)+W_2(p_n,p)+\tau\big).
\end{equation}
If in addition $W_2(q_t,p)\to0$ as $t\to\infty$, then, setting
$L_N=5+4\log(2N)$,
\begin{equation}\label{s2:global}
 \lim_{n\to\infty}\ \sup_{0<h_j\le L_{N_n}^{-1}}\ \sup_{k\ge0}
 W_2(q_k^n,q_{t_k})=0 .
\end{equation}
In particular, \eqref{s2:global} holds almost surely for the empirical
measures from the two samples whenever the flow converges to $p$.
\end{theorem}
\end{samepage}

The proof of \eqref{s2:local} compares the piecewise affine
interpolation of the particle positions with \eqref{s2:char} by
\eqref{s2:cross}--\eqref{s2:self} and Gronwall's inequality. The
constant may grow exponentially in $T$. We use this estimate only
until the energy has become small. It applies with $\tau=L_{N_n}^{-1}$,
which tends to zero. For later times we use the dissipation
of the particles' own energy. Indeed, for $N$ equally weighted
particles with law $q$ and any target $\nu\in\Ptwo$, a step of
size $h$ gives
\begin{equation}\label{s2:descent}
 S_\eps(q^+,\nu)-S_\eps(q,\nu)
 \le-h(1-hL_N/2)\int|V_{q,\nu}|^2\dd q .
\end{equation}
Conditioning on one label introduces a factor of $N$ in the tail bound
obtained from \eqref{s2:subg}. For the self partners $X,X'$ and $|v|=1$,
the resulting bound for the conditional second moment of
$v\cdot(X-X')$ is
\begin{equation}
 \int_0^\infty\min\{1,2Ne^{-s/(2\eps)}\}\dd s
 =2\eps(1+\log(2N)).
\end{equation}
The logarithmic dependence of $L_N$ on $N$ in \eqref{s2:descent} comes from the
preceding integral. This order is necessary for descent uniformly over
configurations.
Indeed, for one particle at distance $R$ from $N-1$ coincident
particles, Proposition~\ref{logstep} uses a local minimum at which
the derivative of the separation update is
$1-(1+o(1))h(\log N)/3$. This is less than $-1$ for all large $N$
if $\liminf h_N\log N>6$. A small displacement from this minimum can
therefore increase the energy in one step. Whether the logarithm
is necessary for \eqref{s2:global} remains open.

For any sequence $t_{k_n}\to\infty$, fix $T$ and let $j_n$ be the last
index up to $k_n$ with $t_{j_n}\le T$. Then $t_{j_n}\to T$ and
\begin{equation}
 0\le\limsup_{n\to\infty}S_\eps(q_{k_n}^n,p_n)
 \le\lim_{n\to\infty}S_\eps(q_{j_n}^n,p_n)=S_\eps(q_T,p)
 \xrightarrow[T\to\infty]{}0 .
\end{equation}
For compactness, let $X_j$ be the position of a uniform label $I$,
with self and cross partners $X'_j,Y_j^n$. Couple $Y_j^n$ optimally
with $Y_j$ of law $p$. Then
\begin{equation}
 X_{j+1}=(1-h_j)X_j+h_j\E[Y_j+X_j-X'_j\mid I]
                    +h_j\E[Y_j^n-Y_j\mid I].
\end{equation}
After iteration, the initial term and the accumulated last term
are bounded in $L^2$ by $e^{-t_{k_n}}\|X_0\|_2$ and $W_2(p_n,p)$,
respectively. The remaining weighted sum has
a uniform Gaussian moment by \eqref{s2:subg} and Jensen's inequality,
since its weights are nonnegative and sum to at most one
(see Subsection~\ref{sec:approx-flow}). Thus, every subsequence admits a
further subsequence converging in $W_2$. Its limit must be $p$ by
Lemma~\ref{selfmeasure}. This proves the approximation at diverging
times since $q_{t_{k_n}}\to p$. Bounded times are covered by
\eqref{s2:local}.
\par\pagebreak
\subsection{Convergence to Gaussian targets}\label{results:gaussian}
When both marginals are nondegenerate Gaussians, the evolution reduces
to a system for the mean and the covariance matrix. Hardion and
Lacombe~\cite[Theorem~1.1]{hl} proved convergence in this case. In
particular, for commuting covariance matrices they obtained exponential
decay of the divergence. We allow the initial density to be arbitrary.
There is then a considerable difference between the rates one can
guarantee for the divergence and for the Wasserstein distance.

\begin{samepage}
\begin{theorem}\label{s2:gaussian}
Let $p=\gamma$ be a nondegenerate Gaussian on $\R^d$ and let
$q_0\in\Ptwo$ be absolutely continuous. Then $W_2(q_t,\gamma)\to0$ as
$t\to\infty$.

Denote by $\beta_*$ the largest eigenvalue of the covariance of $\gamma$
and by $0<\rho_*<1$ the solution of $\beta_*(1-\rho_*^2)=\eps\rho_*$. If
in addition $\KL(q_0\mid\gamma)<\infty$, then
\begin{equation}\label{s2:int}
 \int_0^\infty S_\eps(q_t,\gamma)\dd t
 \le\frac{\beta_*}{\eps}(\eps+\rho_*\beta_*)\KL(q_0\mid\gamma),
 \qquad S_\eps(q_t,\gamma)=o(t^{-1}).
\end{equation}
By monotonicity, the first bound also controls $t\,S_\eps(q_t,\gamma)$ for
every $t>0$.
For each $M>0$ and $t\ge2$,
\begin{equation}\label{s2:rate}
 \sup_{\KL(q_0\mid\gamma)\le M}W_2(q_t,\gamma)
 \le\frac{C}{\sqrt{1+\log t}},
\end{equation}
where $C$ depends only on $M,\eps,\gamma$. For $\gamma=\mathcal N(0,I_d)$
and every $T\ge2$ there is an analytic initial density with
$\KL(q_0\mid\gamma)\le M$, $1/2\le q_0/\gamma\le2$, and
\begin{equation}
 \inf_{0\le t\le T}W_2(q_t,\gamma)\ge\frac{c}{\sqrt{1+\log T}},
\end{equation}
where $c>0$ depends only on $M,\eps,d$.
\end{theorem}
\end{samepage}

By Theorem~\ref{s2:track}, for the two independent samples the
empirical measures converge almost surely to $\gamma$ whenever
$N,M$ and the elapsed time tend to infinity and $h_j\le L_N^{-1}$.
The number of steps and the steps themselves may be chosen after
observing both samples. There is no estimate here on the sample sizes
needed to achieve a prescribed accuracy.

\subsubsection{Where absolute continuity enters}\label{results:absolute-continuity}
For any target as in Theorem~\ref{s2:well}, let $s$ be stationary.
Taking $(X,Y)\sim\pi_{s,p}$ and $(X,X')\sim\pi_{s,s}$, we have
$\E[Y\mid X]=\E[X'\mid X]$. In particular, $s$ and $p$ have the same
mean. The covariances of the two conditional means cancel in the
formula for total covariance, so by \eqref{s2:cov}
\begin{equation}\label{s2:trace}
 \Cov(p)-\Cov(s)
 =\E\big[\Cov(Y\mid X)-\Cov(X'\mid X)\big]
 =\eps\int D_xV_{s,p}\dd s .
\end{equation}
A stationary measure of smaller total variance than $p$ thus has
positive mean divergence $\int\Div V_{s,p}\dd s$. If all limits of $q_t$ had this property,
the flow would have to keep expanding volume on average.

More precisely, for every initial density of finite second moment,
\begin{equation}\label{s2:select}
 \limsup_{T\to\infty}\frac1T\int_0^T\int\Div V_{q_t,p}\dd q_t\dd t\le0 .
\end{equation}
For compactly supported $q_0,p$ this is Feng's
inequality~\cite[Lemma~6.2, (25)]{feng}. When the initial
differential entropy is finite, the inner integral is the derivative
of $-\int q_t\log q_t$ almost everywhere. The latter is bounded
above by Gaussian comparison since the second moment stays bounded.
For general initial densities we use the truncation of~\cite{feng}.
Restrict the initial measure to
$\{|x|\le R,\ R^{-1}\le q_0(x)\le R\}$ and transport the normalized
restriction $\mu_0$ by the characteristics of the \emph{original} flow.
Writing $u$ for the mass retained, we have $u\mu_t\le q_t$ and
\begin{equation}
 \int\Div V_{q_t,p}\dd q_t\le
 u\frac{\mathrm d}{\mathrm dt}\left(-\int\mu_t\log\mu_t\right)
 +\frac{d(1-u)}{m\eps}.
\end{equation}
Indeed, the cross covariance in \eqref{s2:cov} is bounded above by
$I_d/m$ and the self covariance is nonnegative. First average in
time with $R$ fixed, then send $R$ to infinity. This proves
\eqref{s2:select} without any bound on the entropy of $q_0$.

The mean divergence is continuous on the compact orbit closure, by
total covariance and $L^2$ continuity of the conditional means. If the mean
divergence were positive at every limit, then it would be bounded below by a
positive constant at all sufficiently large times. Hence, at least one limit
belongs to
\begin{equation}\label{s2:W}
 \mathcal W_\eps(p)=\{s\in\Ptwo:
 V_{s,p}=0\ \text{on }\supp s,\quad \tr\Cov(s)\ge\tr\Cov(p)\}.
\end{equation}
In fact, every limit of maximal total variance belongs to this set.
The argument gives no sign for the mean divergence at limits of
smaller total variance.

\subsubsection{Where Gaussianity enters}\label{results:gaussianity}
For $p=\gamma$ and \emph{every} stationary $s$ we prove
\begin{equation}\label{s2:compare}
 0\le S_\eps(s,\gamma)\le
 \frac{\beta_*}{\eps}\big(\tr\Cov(\gamma)-\tr\Cov(s)\big).
\end{equation}
Consequently, $\mathcal W_\eps(\gamma)=\{\gamma\}$. Since the energy
has the same value at all limits, the existence of one limit equal
to $\gamma$ implies that it vanishes at every limit.
By Lemma~\ref{selfmeasure} every limit equals $\gamma$, and the
entire flow converges.

We explain the calculation underlying \eqref{s2:compare}, since it also
accounts for the time integral in \eqref{s2:int}. We center $\gamma$
and diagonalize its covariance, with eigenvalues $\beta_i$. We define
$\rho_i$ from $\beta_i$ as in Theorem~\ref{s2:gaussian}. For any $q\in\Ptwo$,
we draw $(X,Y),(X,X')$ as above with
$s,p$ replaced by $q,\gamma$. Set
\begin{equation}
 Z=\tfrac12(X+X'+\sqrt\eps\,G),\qquad
 G\sim\mathcal N(0,I_d)\quad\text{independent of }(X,X',Y).
\end{equation}
The addition of this particular noise makes $X,X'$ conditionally
independent and identically distributed given $Z$. Indeed, the
self plan has the factorization used in \eqref{s2:subg}, and
\begin{equation}
 \tfrac12|x-x'|^2+2|z-(x+x')/2|^2=|x-z|^2+|x'-z|^2 .
\end{equation}
The two conditional means $\E[X_i\mid Z]$ and $\E[X_i\mid Y]$ are
linear when $q=\gamma$. Measuring their deviations from these linear
functions, put
\begin{align}
 D_{s,i}&=\rho_i^{-1}
  \E\big|(1+\rho_i)\E[X_i\mid Z]-2\rho_i Z_i\big|^2,\\
 D_{c,i}&=\E\big|\rho_iY_i-\E[X_i\mid Y]\big|^2 .
\end{align}
Here, $s,c$ indicate the self and cross plans. Conditional independence
gives $\E|\E[X_i\mid Z]|^2=\E[X_iX'_i]$. For the cross plan,
the reverse conditional variance formula \eqref{s2:cov}, justified
in Subsection~\ref{sec:reverse} using the positivity of the Gaussian density,
and integration by parts give
\begin{equation}
 \E X_i^2=\E|\E[X_i\mid Y]|^2+
          \frac{\eps}{\beta_i}\E[X_iY_i].
\end{equation}
For a general target $p\propto e^{-U}$ the last term would be
$\eps\E[X_i\partial_iU(Y)]$. The linearity of $\partial_iU$ in the
Gaussian case is essential here. It gives the mixed moment $\E[X_iY_i]$,
which at stationarity equals $\E[X_iX'_i]$ by equality of the two
conditional means. For arbitrary $q$ and Gaussian target, expanding the squares gives
\begin{equation}\label{s2:squares}
 D_{s,i}+D_{c,i}=\beta_i-\E X_i^2
 -(\rho_i+\rho_i^{-1})\E[X_iV_{q,\gamma,i}(X)].
\end{equation}

The second ingredient is the comparison
\begin{equation}
 S_\eps(q,\gamma)\le\frac{\beta_*}{\eps}\sum_i(D_{s,i}+D_{c,i}).
\end{equation}
To see the connection with relative entropy, denote by $f_q$ and
$f_\gamma$ the symmetric dual potentials of the two self plans.
In particular, $A(q,q)=2\int f_q\dd q$. Taking logarithms of the
conditional densities in \eqref{s2:row} gives
\begin{equation}
 S_\eps(q,\gamma)=\int(f_q-f_\gamma)\dd q+
 \eps\int\KL\big(\pi_{q,\gamma}(\cdot\mid x)\mid
               \pi_{\gamma,\gamma}(\cdot\mid x)\big)\dd q(x).
\end{equation}
The Gaussian in the last integral has covariance
$\eps\operatorname{diag}(\rho_i)$. The $i$th derivative in $y$ of
the log density ratio is $\eps^{-1}(\rho_i y_i-\E[X_i\mid Y=y])$.
Thus, the Gaussian logarithmic Sobolev inequality~\cite{gross}
bounds the second term by $\tfrac12\sum_i\rho_iD_{c,i}$.

For the self plan such a conditional entropy would be infinite
if $q$ were atomic. We therefore introduced the Gaussian perturbation of the
midpoint.
Set $M_i=2\sqrt{\rho_i}Z_i/(1+\rho_i)$ and let $\mu$ be the law of $M$.
Let $R(x,\cdot)$ be the law of $M$ given $X=x$ for $q=\gamma$.
By \eqref{middle-rows},
\begin{equation}
 0\le\int\KL(\mathcal L(M\mid X=x)\mid R(x,\cdot))\dd q(x)
 =\tfrac12\KL(\mu\mid\gamma)-\eps^{-1}\int(f_q-f_\gamma)\dd q .
\end{equation}
For the remaining entropy we use
\begin{equation}
 \partial_i\log\frac{\dd\mu}{\dd\gamma}(M)
 =\frac{2}{\eps\sqrt{\rho_i}}
 \big((1+\rho_i)\E[X_i\mid Z]-2\rho_iZ_i\big).
\end{equation}
Applying the Gaussian logarithmic Sobolev inequality once more gives
\begin{equation}
 \int(f_q-f_\gamma)\dd q\le\tfrac\eps2\KL(\mu\mid\gamma)
 \le\frac1\eps\sum_i\beta_iD_{s,i}.
\end{equation}
Since $\eps\rho_i\le\beta_i$, the two bounds give the desired
comparison. We give the details in Subsection~\ref{sec:gcompare}.
At stationarity \eqref{s2:squares} gives \eqref{s2:compare}.

Along the flow,
$\E[X_{t,i}V_{q_t,\gamma,i}(X_t)]=\tfrac12\frac{\mathrm d}{\mathrm dt}
\E X_{t,i}^2$. For $\KL(q_0\mid\gamma)<\infty$,
combining \eqref{s2:squares} with the entropy derivative gives,
for almost every $t$,
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}\left(
 \eps\int q_t\log q_t
 +\frac12\sum_i(\rho_i+\rho_i^{-1})\E X_{t,i}^2
 -A(q_t,\gamma)-\tfrac12 A(q_t,q_t)\right)
 =-\sum_i(D_{s,i}+D_{c,i}).
\end{equation}
The difference between the functional in parentheses and its value at
$\gamma$ lies between $\eps\KL(q_t\mid\gamma)/2$ and
$(\eps+\rho_*\beta_*)\KL(q_t\mid\gamma)$. The upper bound uses
Talagrand's Gaussian transport inequality \cite{tal}. Integration
yields the first estimate in \eqref{s2:int}. Finally,
\begin{equation}
 \tfrac t2 S_\eps(q_t,\gamma)
 \le\int_{t/2}^t S_\eps(q_s,\gamma)\dd s\longrightarrow0 .
\end{equation}

\subsubsection{From the energy to the distance}\label{results:distance}
On a class of laws with a common Gaussian moment bound we prove, for
every frequency cutoff $R\ge1$,
\begin{equation}
 W_2^2(q,\gamma)\le C R^{-2}
                    +C e^{CR^2}\sqrt{S_\eps(q,\gamma)}.
\end{equation}
Indeed, \eqref{s2:kernel} bounds a Gaussian-weighted integral of the
squared Fourier transform of $\sigma_q-\sigma_\gamma$.
The decay of this weight accounts for
the exponential cost of recovering frequencies up to $R$. Smoothing
both measures at scale $1/R$ accounts for the first term. Under the
entropy hypothesis we apply this estimate to the law of
$X_t-e^{-t}X_0$, which has a uniform Gaussian moment and is within
$O(e^{-t})$ of $q_t$ in $W_2$. Using local Lipschitz continuity of
$S_\eps$ in $W_2$ and taking $R^2$ a sufficiently small multiple of
$\log t$ for large $t$ gives \eqref{s2:rate}.

For sharpness take $\gamma=\mathcal N(0,I_d)$ and write
$Pf(x)=\int f(y)\dd\pi_{\gamma,\gamma}(y\mid x)$. For
$u(x)=1+a\cos(\nu x_1)$, we have
\begin{equation}
 Pu(x)=1+a e^{-(1-\rho_*^2)\nu^2/2}\cos(\rho_*\nu x_1).
\end{equation}
Set $v=u/\langle u,Pu\rangle_{L^2(\gamma)}^{1/2}$ and
$\dd q_0=v\,(Pv)\dd\gamma$. By perturbing the factor
$v$, we can compute the self plan explicitly. It is
$v(x)v(y)\pi_{\gamma,\gamma}(\dd x,\dd y)$. For fixed sufficiently
small $a>0$ and all sufficiently large $\nu$, the test
$\nu^{-1}\cos(\nu x_1)$ detects a discrepancy of at least $a/(3\nu)$.
By symmetry we may take the cross problem in the order $\gamma,q_0$.
Writing $F=v(Pv)$, we see that the trial plan
$F(y)\pi_{\gamma,\gamma}(\dd x,\dd y)$ has marginals $(PF)\gamma,q_0$,
with $\|PF-1\|_\infty$ exponentially small in $\nu^2$ by the formula
for $P$ above. Correcting the first marginal gives
$S_\eps(q_0,\gamma)\le Ca e^{-\kappa\nu^2}$.
Since $W_2^2(q_t,q_0)\le tS_\eps(q_0,\gamma)$, the choice
$\nu=B\sqrt{1+\log T}$ with $B$ large gives the lower bound.

In these examples the initial distance is of order $1/\nu$ and tends to
zero as $T\to\infty$. To obtain a discrepancy of fixed size we take
products and let the dimension grow. We also require that the
factors satisfy a two-sided curvature bound, so that the delay cannot be
attributed to a lack of log-concavity.

\begin{samepage}
\begin{proposition}\leavevmode\label{s2:delay}
Fix $\eps>0$ and $0<m<1<L$. There are even, positive, analytic
densities $p_i$ on $\R$ of variance one satisfying
$m\le-(\log p_i)''\le L$ such that the following holds. Set
$P_d=\bigotimes_{i=1}^d p_i$ and $\gamma_d=\mathcal N(0,I_d)$.
There exist $c,C,\eta>0$ independent of $d$ and, for every sufficiently
large $d$, a function $\varphi_d$ with
$\|\varphi_d\|_\infty+\Lip(\varphi_d)\le1$ such that for both
$(q_0,p)=(P_d,\gamma_d)$ and $(\gamma_d,P_d)$,
\begin{equation}
 \left|\int\varphi_d\dd(q_t-p)\right|\ge\eta,\qquad
 \sup_{A\ {\rm Borel}}|q_t(A)-p(A)|\ge1-Ce^{-c d^{1/3}}
 \qquad(0\le t\le e^{c d^{1/3}}).
\end{equation}
\end{proposition}
\end{samepage}

In the first case $q_t$ eventually converges to $\gamma_d$ by
Theorem~\ref{s2:gaussian}. In the second, each coordinate evolves by the
flow on the line with target $p_i$, and eventual convergence is an
instance of the question left open in Subsection~\ref{results:line}.

The exponent $1/3$ comes from the curvature bound. At frequency $\nu$
the divergence is exponentially small in $\nu^2$, so the preceding
displacement estimate gives a delay exponential in $\nu^2$. We must
therefore determine how large a frequency we can use while retaining a
discrepancy of fixed size. Two derivatives of
the oscillation cost $\nu^2$, so we take $a=a_0\nu^{-2}$ and correct
the variance by adding an exponentially small multiple of $\cos x$ to
$u$ on the line. The $1$-Lipschitz test $\nu^{-1}\cos(\nu x)$ then
detects an error of order $\nu^{-3}$. For $d$ independent coordinates
the sum of such tests divided by $\sqrt d$ is still $1$-Lipschitz.
Thus, the choices giving a fixed discrepancy are
\begin{equation}
 \sqrt d\,\nu^{-3}\asymp1,\qquad \nu\asymp d^{1/6},
 \qquad \nu^2\asymp d^{1/3}.
\end{equation}
More precisely, we take $\nu_i=\nu_0i^{1/6}$ and use the last half
of the coordinates, where the frequencies are comparable. The flow
preserves products, so the scalar displacement estimates apply separately
to these coordinates. Concentration of the sum permits its truncation
to a bounded test and gives the total variation estimate.

\subsection{Lyapunov stability and failure of convergence to the target}\label{results:failure}
The obstruction to extending Theorem~\ref{s2:gaussian} beyond Gaussian
targets can be expressed in terms of \eqref{s2:trace}. We shall construct
stationary measures $s\ne p$ for which the inequality
$\Cov(s)\succ\Cov(p)$ holds, i.e., the difference is positive
definite. For the evolution from an initial density, we use the
following stronger condition at \emph{each point} of $\supp s$. We
seek $s=\sum_{i=1}^n a_i\delta_{z_i}$ with $a_i>0$ and distinct
$z_i$ such that for some $\kappa>0$,
\begin{equation}\label{s2:strict}
 V_{s,p}(z_i)=0,\qquad D_xV_{s,p}(z_i)\preceq-\kappa I_d
 \quad(1\le i\le n).
\end{equation}
By \eqref{s2:trace}, this implies $\Cov(s)-\Cov(p)\succeq\eps\kappa I_d$.
Condition \eqref{s2:strict} allows us to spread the mass of $s$ over small balls without
losing the separation from $p$ at any later time.

\subsubsection{Behavior near the target}\label{results:stability}
We first record what holds for every $p\in\mathcal C_{m,L}$. We say
that there is local convergence to $p$ if some $W_2$ neighborhood of
$p$ has the property that $q_t\to p$ in $W_2$ for every initial
\emph{density} in that neighborhood. The qualification is essential.
Every such neighborhood contains a law supported on finitely many
points, and the number of points cannot increase under \eqref{s2:char}.

Write $\mathcal G_p$ for the closure in $L^2(p;\R^d)$ of gradients of
smooth, compactly supported functions, and let $P$ be the conditional
expectation operator of $\pi_{p,p}$. We call $H=\nabla\phi$ with $\phi\in
C_c^\infty(\R^d)$ a \emph{test gradient}. For such an $H$, the
first variation of $(\Id+\delta H)_\#p$ relative to $p$ is
$f_H=-p^{-1}\Div(pH)$.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:linear}
For every $p\in\mathcal C_{m,L}$,
\begin{equation}
 \lim_{r\downarrow0}\ \sup_{W_2(q_0,p)<r}\ \sup_{t\ge0}W_2(q_t,p)=0 .
\end{equation}
On $\mathcal G_p$, the linearization is the compact, self-adjoint,
nonpositive operator with trivial kernel given on test gradients by
\begin{equation}
 \mathcal A H=-\eps\nabla P(I-P^2)^{-1}f_H ,
\end{equation}
where the inverse acts on the mean-zero subspace of $L^2(p)$.
More precisely, if $G\sim p$ and $X^\delta$ solves \eqref{s2:char}
with $X_0^\delta=G+\delta H(G)$, then for $H\in\mathcal G_p$ and
$T<\infty$,
\begin{equation}
 \sup_{0\le t\le T}
 \|X_t^\delta-G-\delta(e^{t\mathcal A}H)(G)\|_2=o(|\delta|).
\end{equation}
For each $H\in\mathcal G_p$, $e^{t\mathcal A}H\to0$ in $L^2(p)$ as
$t\to\infty$, while $\|e^{t\mathcal A}\|=1$ at every finite time.
\end{theorem}
\end{samepage}

The first assertion is Lyapunov stability. Its proof uses the same
compactness argument as \eqref{s2:global}, now with initial measures
approaching $p$ and arbitrary observation times. The formula for
$\mathcal A$ comes from varying the two plans on a common space of
labels. The variations of the first label cancel. Varying the second
label of the self plan and eliminating one dual potential from the two
linearized marginal constraints, we obtain $(I-P^2)a=P f_H$. The
variation of the velocity is $-\eps\nabla a$. The operator $P$ has
norm strictly less than one on mean-zero functions. In contrast, the
eigenvalues of $\mathcal A$ accumulate at zero. Thus, even the linearized
decay gives no time by which \emph{all} unit perturbations have decreased
by a given factor.

\subsubsection{Nonconvergence arbitrarily close to a Gaussian}\label{results:near-gaussian}
In the next results we use the following sufficient conditions on the
dimension and the scale. Each row of the display gives a separate
range in which the conclusions hold.
\begin{equation}\label{s2:ranges}
 \begin{array}{ll}
 d\ge3 & \eps m<1/\sqrt{132},\\
 d=4,8 & \eps m<1/\sqrt{56},\\
 d\ge9 & \eps m<1/\sqrt{12},\\
 d\ \text{sufficiently large depending on }\eps m,\eps L
      & \eps m<1/\sqrt 2 .
 \end{array}
\end{equation}
The constants come from the construction below. We do not assert
their necessity.

\begin{samepage}
\begin{theorem}\label{s2:near}
Let $\gamma_\Lambda=\mathcal N(0,\Lambda^{-1})$, with $\Lambda$
positive definite. Assume one of the conditions in \eqref{s2:ranges}
with $\lambda_{\max}(\Lambda)$ in place of $m$. In the last row the
dimension threshold depends only on $\eps\lambda_{\max}(\Lambda)$. There are
non-Gaussian, positive, analytic densities $p_j$ and positive, analytic
initial densities $q_{0,j}$ such that
\begin{equation}
 \|\log(p_j/\gamma_\Lambda)\|_{C_b^k}\longrightarrow0
 \quad(k=0,1,\ldots),\qquad W_2(q_{0,j},p_j)\longrightarrow0 ,
\end{equation}
and for each $j$ a compactly supported Lipschitz function
$0\le\varphi_j\le1$ for which
\begin{equation}
 \inf_{t\ge0}\int\varphi_j\dd(q_{t,j}-p_j)\ge\tfrac12 .
\end{equation}
Here, $q_{t,j}$ is the solution from $q_{0,j}$ with target $p_j$.
For each $j$ there exists $h_{*,j}>0$ such that, for samples from
$q_{0,j}$ and $p_j$, with probability tending to one as $N,M\to\infty$,
\begin{equation}
 \int\varphi_j\dd(q_k^{N,M}-p_j)\ge\tfrac12
 \qquad\text{for every }k\ge0\text{ and all }0<h_i\le h_{*,j}.
\end{equation}
\end{theorem}
\end{samepage}

The $C_b^k$ norm includes the function itself and its derivatives
through order $k$ on the whole space. Replacing $p_j$ by
$\gamma_\Lambda$ with the same initial density restores convergence.
For every fixed $\eps>0$ and $d\ge3$ we can arrange the first condition
in \eqref{s2:ranges} by dilating the Gaussian.

\subsubsection{A fixed target and a prescribed neighborhood}\label{results:fixed-target}
We may prescribe $r$ and consider the set of targets admitting
counterexamples within distance $r$. We may also fix one analytic target and let $r$ tend
to zero. We give both conclusions. In the probability below, the samples for all
pairs $N,M$ are taken from the same two infinite sequences.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:dense}
Fix $0<m<L$ and suppose \eqref{s2:ranges} holds. Given $r>0$ and
$0<\eta<1/2$, there is a relatively open dense subset $\mathcal O_r$
of $\mathcal C_{m,L}$ with the following property. Each of its members
has a relative neighborhood $\mathcal U$ for which there exist a
$W_2$-open ball $\mathcal B\subset\Ptwo$ containing positive, analytic
densities, a compactly supported Lipschitz function $0\le\varphi\le1$
and constants $h_*,C>0$ such that, for every $q_0\in\mathcal B$ and
$p\in\mathcal U$,
\begin{align}
 W_2(q_0,p)&<r,\qquad
 \inf_{t\ge0}\int\varphi\dd(q_t-p)\ge1-\eta,\label{s2:fail}\\
 \PP\left(\inf_{\substack{N,M\ge N_0,\ k\ge0\\0<h_j\le h_*}}
       \int\varphi\dd(q_k^{N,M}-p)\ge1-\eta\right)
 &\ge 1-C/N_0\qquad(N_0\ge1).\label{s2:empfail}
\end{align}
The same $\mathcal B,\varphi,h_*,C$ may be used for all coefficients in some
open interval containing $\eps$, and the infimum in \eqref{s2:empfail} may
be taken over this interval as well. The set
$\mathcal O_r$ contains analytic targets dense both in $W_2$ and in
the topology of local $C^\infty$ convergence of the potentials.

For fixed $\eta$ the sets $\mathcal O_r$ may be chosen so that
$\bigcap_{j\ge1}\mathcal O_{1/j}$ is dense in $\mathcal C_{m,L}$.
In particular, local convergence fails on a dense $G_\delta$ set of
smooth targets.

There also exists a \emph{single real analytic} $p\in\mathcal C_{m,L}$
such that for every $r>0$ one can choose $\mathcal B,\varphi,h_*,C$
for which \eqref{s2:fail}--\eqref{s2:empfail} hold with this $p$ and
$1/2$ in place of $1-\eta$.
\end{theorem}
\end{samepage}

The density assertion concerns the targets. For a given target the
ball of initial measures can be very small. For the single analytic
target in the last assertion, Subsection~\ref{sec:fixed-concentration}
also gives the conclusions in total variation and relative entropy
stated in the introduction.

The difference between the hypotheses of Theorems~\ref{s2:near}
and~\ref{s2:dense} is worth pointing out. In the former we
approximate a prescribed Gaussian
globally, with control of the derivatives of the log density. In the
latter we can modify the potential outside a large ball and arrange
that, sufficiently far out, its Hessian is $\lambda I_d$ with
$\lambda>m$ as close to $m$ as we please. This accounts for the
occurrence of $m$ in place of $\lambda_{\max}(\Lambda)$ in the first
three ranges of \eqref{s2:ranges}.

For a given pair $q_0,p$, the test $\varphi$ and the bound $h_*$ are fixed
before sampling and do not depend on $N,M$. On the event in
\eqref{s2:empfail} the lower bound holds for every admissible choice of
the steps and at every iteration, so that both the steps and a stopping
time may be chosen from the data. To replace $p$ by the observed sample,
write
\begin{equation}
 \int\varphi\dd(q_k^{N,M}-p_M)
 =\int\varphi\dd(q_k^{N,M}-p)-\int\varphi\dd(p_M-p).
\end{equation}
The last term does not depend on $k$ or on the steps, and tends to zero
almost surely as $M\to\infty$. The same subtraction in the last assertion
of Theorem~\ref{s2:near} gives \eqref{intro:observation}.

For the assertion about the intersection we apply Baire's theorem
to the potentials normalized by $U(0)=0$, with the local $C^\infty$
topology. The inverse images of the sets $\mathcal O_{1/j}$ are open
by Gaussian domination and dense by the approximation just stated.
A separate argument is needed for a single analytic target, since
local $C^\infty$ convergence need not preserve analyticity.

\subsubsection{From a finite stationary measure to an open ball of initial measures}\label{results:open-ball}
Fix $p_*\in\mathcal C_{m,L}$ and suppose that $s$, with positive masses
and distinct sites, satisfies \eqref{s2:strict} with $p=p_*$.
The derivative in \eqref{s2:strict} is taken with the two measures
held fixed. It controls the distance between two particles near the
same site. To keep them there one must also control the center of
their group, whose motion changes both plans.

Write $s_u=\sum_i a_i\delta_{u_i}$ and let $\mathcal J$ be the derivative at
$u=z$ of $u\mapsto(V_{s_u,p_*}(u_i))_i$. We prove
\begin{equation}
 \sum_i a_i b_i\cdot(\mathcal J b)_i
 \le \sum_i a_i b_i\cdot D_xV_{s,p_*}(z_i)b_i
 \le-\kappa\sum_i a_i|b_i|^2 .
\end{equation}
For the first inequality we bound the energy from below by an affine
function of the source measure agreeing with it at $s$. We then
differentiate twice along $s_{z+\tau b}$ at $\tau=0$. These two
estimates on the diameters and centers persist under small bounded
perturbations of the velocity. Continuity of the conditional means on
bounded sets allows a small fraction of the mass to be arbitrarily
far from the sites. Thus, as long as the remaining mass stays in the
balls, the velocity there is close to that of a nearby $s_u$. The bounds on the
diameters and the motion of the centers then preclude a first contact of any group
with the boundary of its ball. For the particles this also accommodates errors
in the sampled masses. At least $1-\eta$ of the particles remain in
at most $n$ groups of diameters bounded by $C'e^{-ct_k}$, for
suitable $C',c>0$. Choose the balls so small that a Lipschitz
function $0\le\varphi\le1$ equal to one there and zero outside slightly
larger balls satisfies $\int\varphi\dd p<\eta/2$. Allowing at most
$\eta/2$ of the mass to lie outside the groups gives the separation
by $1-\eta$ for both the particles and the population iteration.
Fix $t>0$ and denote
by $Q_j^{(j)}$ the last population iterate for $j$ steps of length
$t/j$. For all large $j$ we have $t/j\le h_*$. By Euler convergence
in Subsection~\ref{sec:proof-well},
\begin{equation}
 \int\varphi\dd(q_t-p)
 =\lim_{j\to\infty}\int\varphi\dd(Q_j^{(j)}-p)\ge1-\eta .
\end{equation}
The test was chosen independently of $t$.

This argument gives a further distinction between proximity and
convergence. For a pair $s,p_*$ satisfying \eqref{s2:strict},
upon shrinking the neighborhoods of $s,p_*$, we obtain
\begin{equation}
 \KL(q_t\mid p)\ge ct-C,\qquad
 \lim_{t\to\infty}\sup_{A\ {\rm Borel}}|q_t(A)-p(A)|=1 .
\end{equation}
For $p=p_*$, we may even take $q_0/p_*$ bounded above and bounded away
from zero. The first estimate follows by testing the entropy on the
shrinking balls and their complement. For the second, every limit is
stationary and distinct from $p$. It is supported on the zero set of
a nonzero analytic component of the velocity, hence is singular.
We have not used convergence to the finite measure $s$. In fact, this
cannot occur if $q_0$ has unbounded support, since the velocity would
then eventually point outwards on a fixed sphere enclosing the sites.
Since the support is unbounded at every finite time, a positive mass
would then remain outside the sphere, a contradiction.

Restricting $p_*$ to a large closed ball and renormalizing changes
the velocity near the sites by an arbitrarily small amount. By taking as
initial datum a mixture of
smooth densities, each supported near its site in the interior of the ball, we
obtain a counterexample
on a compact convex domain to the convergence question of Carlier,
Chizat, and Laborde~\cite[\S4.2]{ccl}. On the whole space, the examples
also disprove the sufficiency of absolute continuity suggested in
\cite[\S6]{hl}.

\subsubsection{Construction of the two plans}\label{results:construction}
It remains to produce $s,p_*$ satisfying \eqref{s2:strict}.
We start by specifying the factors in the two plans and recover
the target from the second marginal. We take a finite positive measure
$\sigma$ supported
on the sites and a nonzero positive measure $\beta$ with a Gaussian
moment. Write
\begin{equation}
 G(x)=\int e^{x\cdot y/\eps}\dd\sigma(y),\qquad
 F(x)=\int e^{x\cdot y/\eps}\dd\beta(y).
\end{equation}
Define
\begin{equation}
 a_i=\frac{\sigma(\{z_i\})G(z_i)}{\int G\dd\sigma},
 \qquad p_*(\dd y)=\sum_i a_i
              \frac{e^{z_i\cdot y/\eps}}{F(z_i)}\dd\beta(y).
\end{equation}
The two plans with conditional laws given by the exponential tilts of
$\sigma,\beta$ now have precisely the required marginals. By
\eqref{s2:row} and optimality of the Gibbs form,
$V_{s,p_*}=\eps\nabla\log(F/G)$. Thus, it suffices to make each $z_i$
a nondegenerate local maximum of $F/G$.

The heights of these maxima need not agree. This freedom lets us
prescribe just the gradients and Hessians. After rescaling and
completing squares we have to interpolate these derivatives after
Gaussian convolution, while keeping the change in the target
potential small. We choose a positive cubature formula on a
torus which annihilates the nonconstant frequencies below a given
cutoff. On a slightly displaced set of nodes we interpolate zero
gradients and negative definite Hessians with a trigonometric polynomial
of smaller bandwidth. For a Gaussian of precision $\lambda I_d$, let
$\alpha\in(0,1)$ solve $\eps\lambda=(1-\alpha^2)/\alpha$. If the cubature
annihilates $0<|\ell|^2<M_g$ and the interpolant uses $|\ell|^2\le n_0$,
the required inequality is
\begin{equation}
 n_0/M_g<\alpha^2.
\end{equation}
Indeed, use coordinates $x=\sqrt{\eps\alpha}\,z$,
$y=\sqrt{\eps\alpha}\,w$. Completing the square gives
\begin{equation}
 e^{\alpha z\cdot w-|w|^2/2}
 = e^{\alpha^2|z|^2/2}e^{-|w-\alpha z|^2/2}.
\end{equation}
Thus, the Gaussian convolution is evaluated at $\alpha z$.
With the convention $e^{\mathrm i\ell\cdot w}$ for characters,
rescale the periodic array by $a$. Before displacing the nodes, each
nonconstant mode left by cubature is damped by a factor at most
$e^{-M_g/(2a^2)}$. On the other hand, to produce a mode
$e^{\mathrm i\ell\cdot z/a}$ of the interpolant we must invert the
convolution at frequency $\ell/(a\alpha)$. The product of the two
factors is bounded by
\begin{equation}
 \exp\left(-\frac{M_g}{2a^2}\right)
 \exp\left(\frac{n_0}{2a^2\alpha^2}\right)
 =\exp\left(-\frac{M_g-n_0/\alpha^2}{2a^2}\right).
\end{equation}
The strict inequality leaves room for the displacement of the nodes,
the growth of the interpolation coefficients, and the truncation of
the array to a finite set.

For instance, in dimension three we work in the zero-sum hyperplane
of $\R^4$. Let $v_i$ be the projections of the four coordinate vectors
and take the frequency lattice generated by $v_i/2$. Averaging over
the subgroup on which the characters of frequencies $v_i$ are all
one leaves precisely the frequencies generated by the $v_i$.
Their smallest nonzero squared length is $3/4$. We construct the
interpolant using signed sums of at most three distinct $v_i/2$.
For a triple the squared length is at most
$(3-1/4)/4=11/16$, since the sum of three signs cannot vanish.
This gives $n_0/M_g\le11/12$. The same ratio suffices in all
dimensions $d\ge3$. Since $\eps\lambda=(1-\alpha^2)/\alpha$,
the condition $\alpha^2>11/12$ amounts to $\eps\lambda<1/\sqrt{132}$.
More efficient choices of nodes give the other ranges in
\eqref{s2:ranges}. The cubature needed for the last range follows
from Kuperberg~\cite[Theorem~3.3]{Kuperberg}.

To prove the density assertion in $\mathcal C_{m,L}$, we first approximate the given
potential locally by one which is quadratic outside a ball and for which both
Hessian bounds in \eqref{class} hold with a uniform positive margin. We approximate
the corresponding self factor by a Gaussian times a function with
bounded Fourier support. This allows the same interpolation argument.
For the single analytic target we choose successively smaller
closed balls of targets, each contained in the preceding one and
in $\mathcal O_{1/j}$ at stage $j$. We also make the changes in the
densities summable on each fixed complex neighborhood in an exhaustion
of a strip about $\R^d$. The limit then belongs to every required
open set and remains real analytic.

The finite measure $s$ has to be chosen anew at each stage of this
construction, and the number of its sites must grow as we approach the
target. Indeed, if $W_2(s,p)<r$, couple $X\sim s$ and $Y\sim p$ optimally.
Then
\begin{equation}
 \tfrac34\le\PP(|Y-X|<2r)
 \le p\left(\bigcup_i B(z_i,2r)\right)
 \le n\left(\frac{L}{2\pi}\right)^{d/2}|B(0,1)|(2r)^d .
\end{equation}
Thus, $n\ge c_{d,L}r^{-d}$. This is a lower bound on the support size
of the approximating stationary measure, with no implication for the
sample sizes in \eqref{s2:empfail}.

\subsection{The one-dimensional problem}\label{results:line}
On the line the obstruction to \eqref{s2:strict} is particularly
strong. Even if we allow infinitely many sites and replace strict
negativity by nonpositivity, a stationary law distinct from the
target cannot satisfy the resulting condition.

\begin{samepage}
\begin{theorem}\label{s2:line}
Let $d=1$, $p\propto e^{-U}$ with $U\in C^2$ and $0<m\le U''\le L$.
For every stationary $s\in\mathcal P_2(\R)$ different from $p$, there
exists $x$ such that
\begin{equation}
 s(\{x\})>0,\qquad V_{s,p}'(x)>0 .
\end{equation}
Consequently, if $q_0\in\mathcal P_2(\R)$ is atomless and $q_t$ has a
weak limit as $t\to\infty$, then $W_2(q_t,p)\to0$.
\end{theorem}
\end{samepage}

We explain the implication first. If the weak limit $s$ differs from
$p$, Theorem~\ref{s2:well} gives stationarity and convergence in $W_2$.
Choose $x$ as above. By local $C^1$ convergence of the velocities,
on some interval $I=(x-r,x+r)$ and for all $t\ge T$,
\begin{equation}
 V_{q_t,p}(x-r)<0<V_{q_t,p}(x+r),\qquad
 \inf_I V_{q_t,p}'\ge\kappa>0 .
\end{equation}
Every characteristic in $I$ at time $t$ has stayed there since $T$.
The distance between any two of them has grown by a factor of at least
$e^{\kappa(t-T)}$. Consequently,
\begin{equation}
 q_t(I)\le\sup_{a\in\R}q_T([a,a+2re^{-\kappa(t-T)}])\longrightarrow0 ,
\end{equation}
since $q_T$ is atomless. This contradicts $s(\{x\})>0$. The argument
uses the bounds on the velocity and its derivative at every $t\ge T$.
For general $p$ we do not know whether $q_t$ has a limit, even for
initial densities. In dimension two we know neither an analogue of
the first assertion nor a general convergence theorem.

To find the atom we first observe that $s\ne p$ implies that the
analytic velocity is not identically zero. Indeed, equality of the
two conditional means for every $x$ makes the two Laplace transforms
in \eqref{s2:row} proportional. Uniqueness of the Laplace transform
then gives identical conditional laws and hence $s=p$. The occupied
zeros are therefore isolated.

Rescale to $\eps=1$. Completing squares in \eqref{s2:row}, write
$V_{s,p}=(\log(u_1/v_1))'$, where $u_\tau,v_\tau$ are the heat
evolutions, with generator $\tfrac12\partial_{xx}$, of the cross and
self factors in Gaussian kernel coordinates. The initial measure for
$v_\tau$ is supported on the sites of $s$. With $b_\tau=(\log u_\tau)'$
and $z_\tau=v_\tau'-b_\tau v_\tau$, direct differentiation gives
\begin{equation}
 \partial_\tau z_\tau=\tfrac12 z_\tau''+b_\tau' z_\tau,\qquad
 z_1=-v_1 V_{s,p}.
\end{equation}
The initial datum for this linear equation contains derivatives
of point masses at the sites. At an occupied zero the sign of
$V_{s,p}'$ is the opposite of the sign of $z_1'$. Suppose
first that the sites are $x_1<\cdots<x_n$ and write
$v_0=\sum_i a_i\delta_{x_i}$. Let $K(x,y)$ be the kernel of the
equation for $z$ from time zero to time one. Since
$z_0=v_0'-b_0v_0$, we have
\begin{equation}
 z_1(x)=-\sum_i a_i\big(\partial_y K(x,x_i)+b_0(x_i)K(x,x_i)\big).
\end{equation}
Form the matrix $M$ with $(j,i)$ block
\begin{equation}
 \begin{pmatrix} K&\partial_y K\\
                  \partial_x K&\partial_x\partial_y K\end{pmatrix}
 (x_j,x_i).
\end{equation}
We show that $\det M$ and the minors obtained by deleting a derivative
row and a derivative column are positive. The deleted indices are
both even, so $(M^{-1})_{2i,2j}>0$. Evaluating $z_1,z_1'$ at the
sites and using $z_1(x_j)=0$, we find
\begin{equation}
 -a_i=\sum_j (M^{-1})_{2i,2j}z_1'(x_j).
\end{equation}
Since $a_i>0$, at least one $z_1'(x_j)$ is negative, as desired.

For infinitely many sites we have no useful lower bound on the
minimum spacing in $[-R,R]$ as $R$ increases. Using the nonintersection
formula of Karlin and McGregor~\cite{sc:KM} with a weight, we compare
ratios of determinants with their Gaussian counterparts before letting
the interpolation points coalesce. The resulting bound is independent
of the minimum spacing and the contribution of the omitted sites
vanishes by the Gaussian moment of the self factor.

\subsubsection{Taking the time limit first}\label{results:time-first}
For each fixed pair of sample sizes we can prove existence of the
time limit for sufficiently small steps. The order of limits in the following result is therefore
different from that in \eqref{s2:fixedk}.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:terminal}
Let $p$ be as in Theorem~\ref{s2:line}. Suppose $p_M$ is finitely
supported, $W_2(p_M,p)\to0$, and
$\sup_M\int e^{ay^2}\dd p_M(y)<\infty$ for some $a>0$. Start
\eqref{eq:iteration} at $N$ distinct positions with a constant step
$0<h<L_N^{-1}$. Each labeled position has a limit. The empirical
law of the limiting positions satisfies
\begin{equation}
 \lim_{\min(N,M)\to\infty}
 \sup_{\substack{X_1^0,\ldots,X_N^0\ {\rm distinct}\\0<h<L_N^{-1}}}
 W_2(q_\infty^{N,M,h},p)=0 .
\end{equation}
The same holds in continuous time for the particles with target $p_M$,
omitting the step parameter.
\end{theorem}
\end{samepage}

The finite-dimensional energy is coercive and real analytic even
at coincidences. The \L ojasiewicz gradient inequality and
\eqref{s2:descent} give finite length of each orbit, cf.~\cite{sc:AMA}.
Moreover, the upper Hessian bound giving \eqref{s2:descent}, applied
between a configuration and a transposition of two labels, yields
\begin{equation}
 X_i^{k+1}-X_j^{k+1}\ge(1-hL_N)(X_i^k-X_j^k)
 \qquad\text{if } X_i^k>X_j^k .
\end{equation}
Thus, distinct labels cannot meet at a finite step.

Any sequence of terminal laws has a $W_2$-convergent subsequence by
stationarity and \eqref{s2:subg}. If the limit differed from $p$, an
interval about the atom in Theorem~\ref{s2:line} would have strictly
increasing terminal velocity for all sufficiently large systems.
There is at most one zero in the interval, and at most one label can
converge to it, since the distance between two such labels would
eventually increase. The terminal mass there is at most $1/N$, a
contradiction. For independent samples from an atomless law and $p$, the hypotheses
hold almost surely by the strong law, also applied to $e^{ay^2}$ for
sufficiently small $a>0$. The argument gives no bound uniform in $N,M$
on the time needed to approach the terminal configuration.

\subsubsection{Steps up to and including one}\label{results:steps}
For a law $q$ on the line write $X_q$ for its quantile function.
With $\gamma_1=\mathcal N(0,1)$ and constant step $0<h\le1$, let
$\bar Q_k$ be the law with quantile
\begin{equation}
 X_{\bar Q_k}=(1-h)^k X_{\gamma_1}+
                 \big(1-(1-h)^k\big)X_p .
\end{equation}
This is the unregularized iteration, since quadratic transport on
the line matches equal ranks. We set $(1-h)^0=1$ also for $h=1$.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:unit}
Let $q_0=\gamma_1$ and let $p\propto e^{-U}$ be centered, with
$U\in C^2(\R)$. Suppose
\begin{equation}
 \tfrac12\le U''\le2,\qquad 0<\eps\le\min(1,\Var(p)).
\end{equation}
There is an absolute constant $C$ such that, for each fixed admissible
$\eps$, with probability tending to one as $N,M\to\infty$,
\begin{align}
 W_2(q_k^{N,M},\bar Q_k)&\le C\sqrt\eps,\\
 W_2(q_k^{N,M},p)&\le(1-h)^kW_2(\gamma_1,p)+C\sqrt\eps
\end{align}
simultaneously for every $k\ge0$ and every constant step $0<h\le1$.
Both estimates hold deterministically for $Q_k$ in \eqref{s2:pop}.
\end{theorem}
\end{samepage}

For $h=1$, the first term in the second estimate vanishes after one
step. The estimate still allows a permanent error of order
$\sqrt\eps$. We give no rate for the required sample sizes as
$\eps\downarrow0$. For instance,
\eqref{sc:sample-tolerance} imposes a tolerance of $e^{-\eps^{-20}}$ on
the rescaled empirical $W_4$ errors. We do not know what dependence
on $\eps$ is necessary for the conclusion.

Let $(q,\nu)$ denote either $(Q_k,p)$ or
$(q_k^{N,M},p_M)$. We show that at every iterate,
\begin{equation}\label{s2:rank}
 \| B_{q,\nu}(X_q)-X_p\|_{L^2(0,1)}\le C\sqrt\eps .
\end{equation}
By \eqref{s2:subg}, the corresponding self error
$\|X_q-B_{q,q}(X_q)\|_{L^2(0,1)}$ is at most $\sqrt\eps$.
Coupling the inputs by equal ranks gives
\begin{equation}
 W_2(q^+,\bar Q_{k+1})
 \le(1-h)W_2(q,\bar Q_k)+Ch\sqrt\eps .
\end{equation}
This is an admissible coupling of the outputs even if they change
order. Writing $r_k$ for either sequence and iterating, we obtain
\begin{align}
 W_2(r_k,\bar Q_k)
 &\le (1-h)^k W_2(r_0,\gamma_1)+Ch\sqrt\eps\sum_{i=0}^{k-1}(1-h)^i\notag\\
 &=(1-h)^k W_2(r_0,\gamma_1)+C\sqrt\eps\,\big(1-(1-h)^k\big).
\end{align}
The initial error vanishes for the population. For the particles we
intersect the event for \eqref{s2:rank} with
$\{W_2(q_0^N,\gamma_1)\le\sqrt\eps\}$, whose probability tends to one
at fixed $\eps$ by the strong law. The second estimate now follows
from $W_2(\bar Q_k,p)=(1-h)^kW_2(\gamma_1,p)$.

To see the difficulty in proving \eqref{s2:rank}, observe that an atom
occupying the ranks
$(u,v)$ would contribute at least
$\min_a\int_u^v|X_p(s)-a|^2\dd s$ to the squared error. The
same difficulty arises for a large mass concentrated in a very short
interval. The mass we can allow depends on the ranks it occupies,
since in the tails of $p$ a given interval of ranks corresponds to a
much longer interval of positions. We choose cells by minimizing the
quadratic error of approximating $p$ by a measure of finite support.
Each cut is midway between the conditional means of the adjacent
cells~\cite{sc:Lloyd}. Varying the outer cuts while retaining these
identities gives a bound on the length of a rank interval that may
occupy a given short spatial interval. This in turn bounds the difference between the cross mean and
the target quantile by a constant times the local cell length, away
from the two extreme cells. In the interior the square of this bound integrates to at
most $C\eps$ over the ranks. Treating the two tails separately gives \eqref{s2:rank}.

The difficulty in propagating the bound is that the order of the
particles may change. Consider a first violation. For $h\le1/2$, we
localize the preimage of the interval in question in a single short
interval at the preceding step, contradicting the bound there. For
$h>1/2$, we first find an increasing branch of the update on which the
inverse shortens the interval. Even a very small mass arriving from
another branch could invalidate the argument. For instance, a point
far to the right would have a larger cross mean. To reach the same
interval its self mean would have to lie far to its right. We show
that this forces a gap of very small mass and a separation incompatible
with the bounds on the quantiles at the preceding steps. At $h=1$,
the leading estimates at the midpoint of the gap agree, and a
logarithmic correction decides the inequality.

\subsection{Gaussian initialization}\label{results:initial}
In Theorem~\ref{s2:near}, we chose the initial density after constructing
the target. There is no reason for any of the resulting balls of
initial laws to contain the standard Gaussian. We now prescribe this
initial law. It will be important to distinguish the ratio of the
curvature bounds from their size.

\begin{samepage}
\begin{theorem}\label{s2:normal}
Let $d$ be sufficiently large and $\delta>0$. For every sufficiently
large $\eps$ depending on $d,\delta$, there exist a centered, positive,
real analytic density $p\propto e^{-U}$, a function $\varphi$ with
$\|\varphi\|_\infty+\Lip(\varphi)\le1$, and a number $0<h_0\le1$
with the following properties. For some $m>0$,
\begin{equation}
 mI_d\preceq D^2U\preceq(1+\delta)mI_d .
\end{equation}
Starting from $q_0=\gamma_d=\mathcal N(0,I_d)$, we have
\begin{equation}\label{s2:normalgap}
 \inf_{t\ge0}\int\varphi\dd(q_t-p)\ge\tfrac45,\qquad
 \inf_{\substack{k\ge0\\0<h_j\le h_0}}\int\varphi\dd(q_k^{N,M}-p)
 \ge\tfrac45 ,
\end{equation}
where the second inequality holds almost surely for all sufficiently
large $N,M$. The same conclusions, with the same $\varphi,h_0$, hold
for each pair of laws in suitable $W_2$ neighborhoods of $\gamma_d$
in $\Ptwo$ and of $p$ in $\mathcal C_{m,(1+\delta)m}$. In both
integrals $p$ denotes the actual target law.
\end{theorem}
\end{samepage}

The covariance eigenvalues of the constructed target are comparable
to $\eps$ with constants depending on $d,\delta$. To see how the scale
enters, we first work at a fixed large coefficient $\eps_*$ with an initial
Gaussian of covariance $\sigma^2 I_d$ and a target of covariance close
to the identity, independent of $\sigma$.
Dilating both measures by $1/\sigma$
gives the coefficient $\eps=\eps_*/\sigma^2$, without changing the time or
the steps. Since $\sigma$ may be any sufficiently small positive number, the
construction applies to every sufficiently large $\eps$.

When $\sigma$ is small, the initial law is close to the stationary
point mass at the origin. By \eqref{s2:cov}, the spatial derivative
of the velocity at the origin for this point mass is the target
covariance divided by $\eps_*$. A small difference between the
variances allows one distinguished coordinate to grow faster than
the others. We divide the remaining coordinates into two blocks and
perturb their conditional means given the distinguished coordinate.
In this way we arrange that as the blocks grow they approach two
prescribed finite sets of sites, one for each block. These discrete laws
match a number of Gaussian moments. We use a construction of cubature
formulas by linear codes due to Kuperberg~\cite{ng:Kuperberg} to control
the number of sites as the dimension increases.

In Subsection~\ref{results:failure}, we confined the particles near
a finite set in the full space. Here, we need confinement only in
the two blocks, but the distinguished coordinate is still moving
when the blocks have approached the sites. Even a small error in its
velocity could accumulate over time. We prescribe the dependence of
the distinguished coordinate on the pair of sites so that only joint
moments of high degree detect it. In the expansion in powers of
$1/\eps_*$, it then affects the velocity at a much higher order than the
restoring force near the sites. Thus, the blocks have time to settle near the
sites before this
dependence has an appreciable effect. The lower moments impose constraints on the subsequent
motion of the distinguished coordinate. We prove a contraction
estimate for the constrained evolution and iterate it to control
this motion for all later times.

To construct a single test valid even during the approach to the
sites, we project onto the first block. The comparison trajectories
there trace a finite union of rectifiable curves, including the endpoint
at the origin and the limiting sites. If the block has dimension
$d_1$, we can cover these curves by $O(1/r)$ balls of radius $r$, of
total target probability $O(r^{d_1-1})$. Most of the moving mass
remains near these curves throughout the evolution. We take a cutoff
of their neighborhood and normalize it after dilation.

\subsubsection{Comparable variances}\label{results:comparable}
We next fix $q_0=\gamma_d$ and a centered, positive, analytic target
$p\propto e^{-U}$ satisfying
\begin{equation}\label{s2:matched}
 \tfrac12 I_d\preceq D^2U\preceq2I_d,\quad
 \tfrac12 I_d\preceq\Sigma=\Cov(p)\preceq2I_d,\quad
 0<\eps\le\min(1,\lambda_{\min}(\Sigma)).
\end{equation}
It remains open whether there exist fixed data as in \eqref{s2:matched},
a constant step $0<h\le1$, an integer $K\ge0$, a function
$\varphi$ with $\|\varphi\|_\infty+\Lip(\varphi)\le1$ and $c>0$ such that
\begin{equation}\label{s2:open}
 \PP\left(\inf_{k\ge K}\int\varphi\dd(q_k^{N,M}-p)\ge c\right)
 \longrightarrow1 .
\end{equation}
Here, the dimension, the target, and the step are fixed as the sample sizes
tend to infinity, and the discrepancy is required at every iteration from
the $K$th on. In Proposition~\ref{s2:delay}, the discrepancy is
independent of $d$ but is asserted only up to a finite time in each
dimension. If $\tfrac12\le m<1<L\le2$ and $\eps\le1$, the second case there
satisfies \eqref{s2:matched}, so that for the flow a long delay does
occur with comparable variances. In Theorem~\ref{s2:normal}, the discrepancy persists
for all time, but the target variances and $\eps$ are large. For $d=1$,
\eqref{s2:matched} implies the hypotheses of Theorem~\ref{s2:unit}.
Since $\Lip(\varphi)\le1$, letting $k\to\infty$ in its bound shows
that \eqref{s2:open} requires $c\le C\sqrt\eps$. We do not know
whether it can be positive.

We can bound the size of a possible discrepancy in terms of the
stationary measures in \eqref{s2:W}. Put
\begin{equation}
 m_\varphi(p)=\max_{s\in\mathcal W_\eps(p)}
                \int\varphi\dd(s-p).
\end{equation}
The maximum exists by compactness. Indeed, the identity
$X=B_{s,p}(X)+X-B_{s,s}(X)$ for $X\sim s$ and \eqref{s2:subg} give
a common Gaussian moment for stationary measures. Both conditions
in \eqref{s2:W} are closed on this class.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:exclusion}
Fix $d,p,\eps,\varphi$ as above and $c>m_\varphi(p)$. There are
$b,h_0>0$ such that, for each fixed $0<h\le h_0$ and each integer
$0\le K\le e^{b/(2h)}$, the probability in \eqref{s2:open} tends to
\emph{zero}. If after an orthogonal change of coordinates $p$ is a
product of factors each of which is one-dimensional or radial on its
coordinate subspace, the conclusion holds for every fixed $K\ge0$.
\end{theorem}
\end{samepage}

The upper bound on the step size depends on $c-m_\varphi(p)>0$.
We make no assertion for $c\le m_\varphi(p)$ or for
step sizes outside the stated range. Without the product
assumption, we also make no assertion for $K>e^{b/(2h)}$.

We can estimate $m_\varphi(p)$ in terms of the relative Fisher information
of $p$ with respect to the Gaussian of the same mean and covariance,
\begin{equation}
 J=\int|\Sigma^{-1}y-\nabla U(y)|^2\dd p(y).
\end{equation}
For $J>0$, we have
$m_\varphi(p)\le C_{d,\eps}(1+\log_+(1/J))^{-1/2}$, where
$\log_+ x=\max(0,\log x)$. For $J=0$, the maximum is zero by
\eqref{s2:compare}. In the proof we obtain, for the population
iteration and constants depending only on $d,\eps$,
\begin{equation}
 S_\eps(Q_n,p)\le C\big(J+(nh)^{-1}\big)
 \qquad (0<h\le h_0,\ 1\le n\le e^{b/h}),
\end{equation}
for suitable $b,h_0>0$.
The relative Fisher information enters when one integrates by parts
as in \eqref{s2:squares}. Replacing the Gaussian score by
$-\nabla U$ and completing the square introduces an error $\eps^2J/4$.

For the particle conclusion it suffices to find a \emph{single}
deterministic $k\ge K$ for which $\int\varphi\dd(Q_k-p)<c$.
Indeed, \eqref{s2:fixedk} applies at this index. If there were no such
index along a sequence $h\downarrow0$, we could select late population
iterates converging to an element of $\mathcal W_\eps(p)$ with
discrepancy at least $c$, contradicting the definition of $m_\varphi(p)$.

The selection uses a discrete version of \eqref{s2:select}. The map
$\Id+hV_{Q_j,p}$ need not be globally injective. On a ball of radius
$\delta/\sqrt h$ with $\delta>0$ small, we can instead use the change of
variables formula and estimate
$\log\det(I_d+hD V_{Q_j,p})$ by its linear term with a quadratic
remainder. The iterates have a common Gaussian moment. Thus, through
$n$ steps the mass of labels ever outside the ball is at most
$Cn e^{-c_0/h}$. For $0<b<c_0$ and $n\le e^{b/h}$, we have $Cn e^{-c_0/h}\le C
e^{-(c_0-b)/h}\to0$ as $h\downarrow0$. For the products
in the theorem, ranks in each scalar coordinate or radial variable
allow us to retain a set of labels of large mass for all steps.
Only the population laws need this product structure.

To conclude, the discrete energy estimate makes the squared $L^2$ speed
small at all but a vanishing fraction of indices as $h\to0$
with $n=\lfloor e^{b/h}\rfloor$. Discarding also the first $K$ indices
still leaves a fraction tending to one. Among the remaining indices
the entropy estimate gives a sequence along which the mean divergence
has nonpositive upper limit. Compactness and vanishing speed give a
stationary limit, and \eqref{s2:trace} puts it in $\mathcal W_\eps(p)$.
For products we can instead take $n$ arbitrarily large compared with
$K$ and $1/h$.

\subsection{Dependence on the regularization parameter}\label{results:reg}
In Theorem~\ref{s2:dense}, the discrepancy in the average of a
function taking values in $[0,1]$ can be arbitrarily close to one.
To deduce a lower bound on $W_2$ one has to divide by the Lipschitz
constant of the function. We now quantify the distance itself as
$\eps\downarrow0$.

For compactly supported $q_0,p$, with $q_0$ absolutely continuous,
Feng~\cite[Theorem~3.1]{feng} proved
\begin{equation}
 \limsup_{T\to\infty}\frac1T\int_0^T W_2^2(q_t,p)\dd t\le d\eps,
 \qquad
 \limsup_{t\to\infty}W_2^2(q_t,p)\le C d\eps
\end{equation}
with a universal constant $C$. The target there may be singular.
Under two-sided bounds on the Hessian of the target potential we
obtain a logarithmic improvement and allow unbounded supports.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:sharp}
Let $0<m<L$. There are $c,C,\delta>0$, depending only on $d,L/m$,
such that for $0<m\eps<\delta$ the following hold.
For every $p$ satisfying \eqref{class} with $U\in C^2$ and every
absolutely continuous $q_0\in\Ptwo$,
\begin{equation}\label{s2:upper}
 \limsup_{t\to\infty}W_2(q_t,p)
 \le C\sqrt{\frac{\eps}{1+\log(1/(m\eps))}} .
\end{equation}
If $d\ge3$, there exist an analytic $p\in\mathcal C_{m,L}$, a
$W_2$-open ball of initial measures containing positive, analytic
densities and a bounded $1$-Lipschitz function $\varphi$ such that,
throughout the ball,
\begin{equation}\label{s2:lower}
 \inf_{t\ge0}W_1(q_t,p)\ge\inf_{t\ge0}\int\varphi\dd(q_t-p)
 \ge c\sqrt{\frac{\eps}{1+\log(1/(m\eps))}} .
\end{equation}
The same ball and test work in a relative $W_2$ neighborhood of $p$.
Here, $W_1$ denotes the minimum mean distance over all couplings.
\end{theorem}
\end{samepage}

\subsubsection{The logarithmic improvement}\label{results:logarithm}
By the change of variables $x\mapsto\sqrt m\,x$, we may take $m=1$.
By Lemma~\ref{select}, at least one subsequential limit $s$ belongs to
$\mathcal W_\eps(p)$. To prove \eqref{s2:upper}, we need an estimate at every
subsequential limit. We first estimate $S_\eps(s,p)$ and then use that
the Sinkhorn divergence from $p$ has the same value at all such limits.

Let $I(f)=\int|\nabla\log f|^2 f$ denote the Fisher information, and
$H_a$ convolution by $\mathcal N(0,aI_d)$. With $(X,X')\sim\pi_{s,s}$
and $(X,Y)\sim\pi_{s,p}$, let $r_s$ be the density of the intermediate
variable $Z$ in Subsection~\ref{results:gaussian}. Integration by parts
in the Gaussian kernel gives
\begin{equation}
 \E|X-X'|^2=d\eps-\tfrac14\eps^2 I(r_s).
\end{equation}
For the cross plan, put $b(y)=\eps^{-1}\E[X-Y\mid Y=y]$.
The reverse conditional covariance formula and integration by parts
against $p$ give
\begin{equation}
 \E|X-Y|^2=d\eps+\eps^2\left(
 \|b-\tfrac12\nabla\log p\|_{L^2(p)}^2-\tfrac14 I(p)\right).
\end{equation}
By stationarity the difference of the two mean squared displacements,
cross minus self, equals
$\tr\Cov(p)-\tr\Cov(s)\le0$. The leading terms cancel, leaving
\begin{equation}
 I(r_s)+4\|b-\tfrac12\nabla\log p\|_{L^2(p)}^2\le I(p)\le dL .
\end{equation}
To bound the energy we must allow $s$ to be singular.
For $q=s,p$ write $r_q$ for the corresponding midpoint density.
The same calculation with $s=p$ gives $I(r_p)\le I(p)$.
Write $D_s$ for the entropy of the cross conditional law at $x$
relative to $\mathcal N(x,\eps I_d)$, averaged against $s$.
Gaussian logarithmic Sobolev and transport inequalities~\cite{gross,tal},
followed by the HWI inequality~\cite[Proposition~1.5]{sh:glrt},
give in Subsection~\ref{sh:fixed}, with $\operatorname{Ent}(f)=\int f\log f$,
\begin{align}
 D_s&\le\tfrac\eps2 I(p),\\
 \operatorname{Ent}(r_q)-\operatorname{Ent}(p)
 &\le W_2(r_q,p)\sqrt{I(r_q)}\le\tfrac{3\eps}2 I(p).
\end{align}
We use the entropies of the midpoint laws to estimate
the two self costs. Indeed, using nonnegativity of the
conditional entropy of the midpoint relative to
$\mathcal N(x,\eps I_d/2)$ in the cost identities \eqref{sh:costs}
gives
\begin{equation}
 \frac{S_\eps(s,p)}{\eps}
 \le D_s+\tfrac12\big(\operatorname{Ent}(r_s)+\operatorname{Ent}(r_p)\big)
           -\operatorname{Ent}(p)\le 2\eps I(p).
\end{equation}
Only the densities $r_s,r_p$ and $p$ enter the entropy difference.

For any other limit $q$ we thus have $S_\eps(q,p)\le 2\eps^2 I(p)$,
without knowing the sign of $\tr\Cov(p)-\tr\Cov(q)$. We compare the
cross conditional law at $x$ with the conditional law of the self plan
of $p$ at the \emph{same} $x$. The latter has negative log density
with Hessian bounded below by $cI_d/\eps$. Applying the transport
inequality for uniformly convex potentials
\cite[Theorem~1.6(b)]{sh:glrt} to these conditional laws leads to
\begin{equation}
 W_2(H_\eps q,H_\eps p)\le C\eps\sqrt{I(p)}.
\end{equation}
Simply removing the two convolutions by the triangle inequality
would cost order $\sqrt\eps$. Instead, for $a>0$ we prove
\begin{equation}\label{s2:inverse}
 W_2(q,p)\le C_d a+C_d e^{C_d\eps/a^2}W_2(H_\eps q,H_\eps p).
\end{equation}
We smooth at scale $a$ by a probability density with bounded Fourier
support. The inverse Gaussian multiplier on these frequencies gives
a signed kernel. We separate the positive and negative parts of this kernel.
An estimate for the cost of removing the added mass from the two
resulting couplings gives \eqref{s2:inverse}.
Taking $a=B\sqrt{\eps/(1+\log(1/\eps))}$ with $B$ sufficiently large
makes the second term in \eqref{s2:inverse} at most $C\eps^{3/4}$.
This proves \eqref{s2:upper}.

\subsubsection{Sharpness and the choice of target}\label{results:sharpness}
For the reverse bound we need quantitative control of the spacing
of the sites in \eqref{s2:strict}. In the rescaled construction of
Subsection~\ref{results:failure}, a mesh of size $a$ costs an error
exponentially small in $1/a^2$. Returning to the original variables
costs a factor of order $\eps^{-1/2}$ for each derivative of the
potential. We can therefore take $a^{-2}=K\log(1/\eps)$ with $K$
a sufficiently large constant. The sites in the original variables
are separated by at least $c a\sqrt\eps$. By packing disjoint balls
and using the Gaussian upper bound on the density, their union of
neighborhoods of radius $\iota a\sqrt\eps$ has target mass at most
$C\iota^d$. Taking $\iota$ small and multiplying the separating cutoff
by a constant times $\iota a\sqrt\eps$ gives the $1$-Lipschitz test
of \eqref{s2:lower}.

Here, the target can vary with $\eps$. We can also prescribe a sequence
of coefficients in advance and keep the target fixed along a subsequence.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:single}
Let $d\ge3$, $0<m<L$ and let $(\eps_j)$ be any positive sequence
tending to zero.
For each integer $k\ge2$ there is a single target with $C^k$ potential
satisfying \eqref{class} for which the lower bound on $W_1$ in
\eqref{s2:lower} holds along a subsequence, with $c>0$ allowed to
depend on $k$. Given any positive function $\omega$ tending to zero
at zero, there is a single $p\in\mathcal C_{m,L}$ for which, along
a subsequence,
\begin{equation}
 \inf_{t\ge0}W_1(q_t,p)\ge
 \omega(\eps_j)\sqrt{\frac{\eps_j}{1+\log(1/(m\eps_j))}} .
\end{equation}
In each case the bound holds on a $W_2$-open ball of initial measures
containing positive, analytic densities. The same target works along the subsequence,
but the ball may depend on $j$.
\end{theorem}
\end{samepage}

For fixed $k$ we choose $K$ large enough to control $k$ derivatives.
The corresponding lower bound is uniform over the open sets of
potentials to which we apply the construction. Taking the union of
the resulting target neighborhoods over every tail of the sequence
gives open dense sets, to which we apply Baire's theorem. In the
smooth topology the number of derivatives to be controlled depends
on the open set. We may take $j$ sufficiently large that
$\omega(\eps_j)$ absorbs the loss in the constant. We do not
know whether a single smooth target attains \eqref{s2:lower} along
a sequence without this loss.

\subsubsection{Decreasing the coefficient along the flow}\label{results:decreasing}
In \eqref{s2:upper}, we first take the time limit for a fixed
coefficient. This estimate alone does not imply convergence along
an evolution in which the coefficient varies. In fact, the latter
conclusion holds for a much larger class of targets.

\begin{samepage}
\begin{theorem}\leavevmode\label{s2:cool}
Let $p$ have a Gaussian moment and let $q_0\in\Ptwo$ be absolutely
continuous. If $\eps:[0,\infty)\to(0,\infty)$ is nonincreasing and
tends to zero, the equation
\begin{equation}
 \partial_t q_t+\Div(q_t V^{\eps(t)}_{q_t,p})=0,\qquad q_{t=0}=q_0 ,
\end{equation}
where the superscript denotes the coefficient in both optimal plans,
has a unique characteristic solution. It satisfies $W_2(q_t,p)\to0$.
\end{theorem}
\end{samepage}

No convexity or density assumption on $p$ is needed, and the coefficient
may have jumps. We prove first that $W_2(q_t,p)$ has a limit and
then that this limit is zero. At fixed $q,p$, decreasing the coefficient can increase
$S_\eps(q,p)$. For instance, if $q$ is a point mass, the cross cost
is independent of $\eps$ whereas $C_\eps(p,p)$, which increases
with $\eps$ for nondegenerate $p$, enters with a minus sign. We bound the total increase due to the change in $\eps$,
including at its jumps.

The moment bound uses \eqref{s2:subg} with $\eps(0)$ on the
right. For measures with bounded second moments we resample the
first variable of an optimal quadratic coupling conditionally on
its cube of side $e$. This gives \eqref{sh:envelope}, namely
\begin{equation}
 0\le C_e(q,p)-\tfrac12 W_2^2(q,p)
 \le e L_0(e),\qquad L_0(e)=C(1+\log(1+1/e)).
\end{equation}
The logarithm bounds the entropy of the cube index and is integrable
at zero. Put $F(e)=\int_0^eL_0(v)\dd v$. By testing the minimum
at one coefficient with the optimizer at another and subdividing
the interval between them, we obtain
\begin{equation}
 0\le C_b(q,p)-C_a(q,p)\le F(b)-F(a)
 \qquad(0<a<b\le\eps(0)).
\end{equation}
Applying this to the two self costs shows that $S_e(q,p)+F(e)$
is nondecreasing in $e$. Thus, if on each subinterval of a partition
we first move the positions at fixed coefficient and then decrease
the coefficient at fixed positions, the second change can only
decrease the corrected energy. In the limit,
$\mathcal E(t)=S_{\eps(t)}(q_t,p)+F(\eps(t))$ satisfies
\begin{equation}
 \mathcal E(b)+\int_a^b\!\int |V^{\eps(t)}_{q_t,p}|^2\dd q_t\dd t
 \le\mathcal E(a)\qquad(0\le a<b).
\end{equation}
By \eqref{sh:comparison}, the difference between $\mathcal E(t)$
and $W_2^2(q_t,p)/2$ tends to zero. Hence, the distance has a limit.

It remains to show that its time average vanishes. Writing
$e=\eps(t)$ and $V=V^e_{q_t,p}$, we obtain from the two conditional
covariances and \eqref{s2:subg}
\begin{equation}
 W_2^2(q_t,p)\le 2\int|V|^2\dd q_t+2de+e\int\Div V\dd q_t .
\end{equation}
Repeat the truncation leading to \eqref{s2:select}. If $u$ is the
retained mass and $\mathcal H(t)$ the differential entropy of its normalized
image, the last term is at most
$u\eps(t)\mathcal H'(t)+(1-u)^{1/2}(\int|y|^4\dd p)^{1/2}$. The latter error
uses only Cauchy--Schwarz for the discarded cross variance.
Since $\mathcal H(t)\le \mathcal H_*$ uniformly, integration by parts gives
\begin{equation}
 \int_0^T\eps(t)\mathcal H'(t)\dd t\le\eps(0)(\mathcal H_*-\mathcal H(0)).
\end{equation}
Averaging first and then letting $u$ tend to one proves convergence.

\subsection{Organization of the paper}\label{results:road}
Section~\ref{sec:flow} develops the estimates on the optimal plans and
proves well-posedness, the selection of a stationary limit and the
particle approximation. Section~\ref{sec:positive} treats Gaussian
targets, including the lower bounds on the time needed for approximation.
Section~\ref{sec:linear} proves Lyapunov stability, analyzes the
linearization, and constructs the counterexamples. For the dependence
on the regularization parameter one may then pass directly to
Section~\ref{sh:section}, using the change of scale in
\eqref{ng:dilation}. Section~\ref{sc:line} treats the problem on the
line. Appendices~\ref{sc:stationary} and~\ref{sc:quantiles} prove,
respectively, the assertion about an expanding atom and the rank
estimate \eqref{s2:rank}. Section~\ref{sec:normal} treats Gaussian
initial data, with the construction for Theorem~\ref{s2:normal}
in Appendix~\ref{ng:proof}.

\clearpage
\addtocontents{toc}{\protect\newpage}\section{The flow and its approximation by particles}\label{sec:flow}

We prove Theorems~\ref{s2:well} and~\ref{s2:track}. In both proofs we
shall compare the velocities of particles occupying different positions
and belonging to different configurations. For instance, to compare
two solutions with initial data $X_0,\widetilde X_0$ we need to estimate
\begin{equation}
 \E\big[(X_t-\widetilde X_t)\cdot
 (V_{q_t,p}(X_t)-V_{\widetilde q_t,p}(\widetilde X_t))\big].
\end{equation}
The contribution of the self plan to this expression is
nonpositive. We use this sign both to prove uniqueness and to
compare the flow with the piecewise affine interpolation of the
particle positions on bounded time intervals. For the approximation
on the whole half-line we will also estimate the change in the
particles' energy at each step.

\subsection{Optimal plans and conditional means}\label{sec:plans}
We first collect some properties of the optimal plans which do not
require any convexity assumption on the target. Throughout the section
$\eps>0$ is fixed unless otherwise indicated.

\subsubsection{The factors of the optimal plan}\label{sec:plan-factors}
For $q,\nu\in\Ptwo$, recall that
\begin{equation}
 A(q,\nu)=\sup_{\pi\in\Pi(q,\nu)}
 \left\{\int_{\R^d\times\R^d}x\cdot y\dd\pi(x,y)
             -\eps\KL(\pi\mid q\otimes\nu)\right\}.
\end{equation}
To see that the supremum is attained, observe that for any $\pi\in\Pi(q,\nu)$,
\begin{align}
 \frac12\int|x-y|^2\dd\pi(x,y)+\eps\KL(\pi\mid q\otimes\nu)
 &=\frac12\int|x|^2\dd q(x)+\frac12\int|y|^2\dd\nu(y)\notag\\
 &\quad-\left(\int x\cdot y\dd\pi(x,y)-\eps\KL(\pi\mid q\otimes\nu)\right).
\end{align}
The left-hand side is weakly lower semicontinuous, strictly convex
on its effective domain and finite at $q\otimes\nu$. Since
$\Pi(q,\nu)$ is weakly compact, there is a unique minimizer
$\pi_{q,\nu}$, which attains the supremum defining $A(q,\nu)$.

We use the representation of $\pi_{q,\nu}$ by dual potentials,
cf.~\cite[\S1, (1.1)--(1.4) and (1.6)]{nw}.
The integrability assumption there holds since
$\iint |x-y|^2\dd q(x)\dd\nu(y)<\infty$. Absorbing the two quadratic
terms into the potentials, we have
\begin{equation}\label{gibbs}
 \begin{aligned}
 \frac{\dd\pi_{q,\nu}}{\dd(q\otimes\nu)}(x,y)
   &=\exp\left(\frac{x\cdot y-f(x)-g(y)}{\eps}\right),\\
 f(x)&=\eps\log\int e^{(x\cdot y-g(y))/\eps}\dd\nu(y),\qquad
 g(y)=\eps\log\int e^{(x\cdot y-f(x))/\eps}\dd q(x).
 \end{aligned}
\end{equation}
Here, $f\in L^1(q)$ and $g\in L^1(\nu)$, and the two marginal
identities hold almost everywhere for the respective measures.
Consequently,
\begin{align}
 A(q,\nu)
 &=\int\left(x\cdot y-\eps\log
      \frac{\dd\pi_{q,\nu}}{\dd(q\otimes\nu)}(x,y)\right)\dd\pi_{q,\nu}(x,y)\notag\\
 &=\int(f(x)+g(y))\dd\pi_{q,\nu}(x,y)=\int f\dd q+\int g\dd\nu .
\end{align}
In the self problem symmetry and uniqueness up to opposite additive
constants allow us to take $f=g=f_q$.

We record also the continuity estimate
\begin{equation}\label{Acont}
 |A(q,\nu)-A(\widetilde q,\widetilde\nu)|
 \le R\big(W_2(q,\widetilde q)+W_2(\nu,\widetilde\nu)\big)
\end{equation}
if all four second moments are at most $R^2$. Indeed, let $\lambda$ be the product
of optimal quadratic couplings of $q,\widetilde q$ and
$\nu,\widetilde\nu$, with respective coordinates $(X,\widetilde X)$
and $(Y,\widetilde Y)$. Set $D=\dd\pi_{q,\nu}/\dd(q\otimes\nu)$.
Under the probability measure $D(X,Y)\dd\lambda$, the pair $(X,Y)$
has law $\pi_{q,\nu}$, while the law $\widetilde\pi$ of
$(\widetilde X,\widetilde Y)$ satisfies
\begin{equation}
 \widetilde\pi\in\Pi(\widetilde q,\widetilde\nu),\qquad
 \frac{\dd\widetilde\pi}{\dd(\widetilde q\otimes\widetilde\nu)}
  (\widetilde X,\widetilde Y)
 =\E_\lambda[D(X,Y)\mid\widetilde X,\widetilde Y].
\end{equation}
In fact, $\E_\lambda[D(X,Y)\mid X,\widetilde X]=1$ and similarly
for $(Y,\widetilde Y)$, so both optimal quadratic couplings are
preserved. By the conditional form of Jensen's inequality,
\begin{align}
 \KL(\widetilde\pi\mid\widetilde q\otimes\widetilde\nu)
 &\le \E_\lambda[D(X,Y)\log D(X,Y)]
 =\KL(\pi_{q,\nu}\mid q\otimes\nu).
\end{align}
Testing with $\widetilde\pi$ and taking expectations under
$D(X,Y)\dd\lambda$, we obtain
\begin{align}
 A(q,\nu)-A(\widetilde q,\widetilde\nu)
 &\le \E[X\cdot Y-\widetilde X\cdot\widetilde Y]\notag\\
 &= \E\big[(X-\widetilde X)\cdot Y+
                   \widetilde X\cdot(Y-\widetilde Y)\big]\notag\\
 &\le \|Y\|_2W_2(q,\widetilde q)
       +\|\widetilde X\|_2W_2(\nu,\widetilde\nu).
\end{align}
Exchanging the two pairs proves \eqref{Acont}. Since
$S_\eps(q,\nu)=A(q,q)/2+A(\nu,\nu)/2-A(q,\nu)$, the same estimate
holds for $S_\eps$ with $2R$ in place of $R$.

\subsubsection{The Gaussian kernel}\label{sec:gaussian-kernel}
The factorization of the self plan gives both a bound on the
displacement in this plan and a lower bound for the Sinkhorn
divergence. Both hold for arbitrary measures of finite second
moment. To prove the second estimate, we convolve the two factors
before subtracting them, since either factor may have infinite mass.

\begin{lemma}\label{selfmeasure}
Put
\begin{equation}
 K(x,y)=e^{-|x-y|^2/(2\eps)},\qquad
 \dd\sigma_q(x)=e^{(|x|^2/2-f_q(x))/\eps}\dd q(x),\qquad
 k(z)=\left(\frac{2}{\pi\eps}\right)^{d/4}e^{-|z|^2/\eps}.
\end{equation}
If $(X,X')\sim\pi_{q,q}$, then
\begin{equation}\label{eq:subgauss}
 \E e^{v\cdot(X-X')}\le e^{\eps|v|^2/2},\qquad
 \E e^{a|X-X'|^2}\le(1-2a\eps)^{-d/2}
 \quad(v\in\R^d,\ 0<a<1/(2\eps)).
\end{equation}
For $q,\nu\in\Ptwo$,
\begin{equation}\label{lower}
 S_\eps(q,\nu)\ge \tfrac\eps2
 \|k*\sigma_q-k*\sigma_\nu\|_{L^2(\R^d)}^2 .
\end{equation}
In particular, $S_\eps(q,\nu)=0$ if and only if $q=\nu$.
\end{lemma}

\begin{proof}
By \eqref{gibbs},
\begin{equation}
 \pi_{q,q}=K(\sigma_q\otimes\sigma_q),\qquad
 q=(K\sigma_q)\sigma_q,\qquad
 K\sigma_q(x)=\int K(x,y)\dd\sigma_q(y).
\end{equation}
The factor $\sigma_q$ is locally finite. Indeed, for a bounded Borel
set $D$,
\begin{equation}
 q(D)\ge\pi_{q,q}(D\times D)
 \ge e^{-\operatorname{diam}(D)^2/(2\eps)}\sigma_q(D)^2 .
\end{equation}
In particular, if $q$ has a Gaussian moment then $\sigma_q$ is finite,
by summing over unit lattice cubes. In general, completing the square
and using Tonelli's theorem gives
\begin{equation}\label{selfnorm}\begin{aligned}
 \int k(z-x)k(z-y)\dd z&=K(x,y),\\
 \|k*\sigma_q\|_2^2&=\iint K(x,y)\dd\sigma_q(x)\dd\sigma_q(y)=1.
\end{aligned}\end{equation}
Thus, $K\sigma_q(x)=\langle k(x-\cdot),k*\sigma_q\rangle_{L^2}\le1$
for every $x$. Likewise
\begin{align}
 e^{-\eps|v|^2/2}\E e^{v\cdot(X-X')}
 &=\iint K(x,y+\eps v)\dd\sigma_q(x)\dd\sigma_q(y)\notag\\
 &=\int (k*\sigma_q)(z)(k*\sigma_q)(z-\eps v)\dd z\le1 .
\end{align}
Integrating in $v$ against $\gamma_a=\mathcal N(0,2aI_d)$, we deduce
\begin{align}
 \E e^{a|X-X'|^2}
 &=\int \E e^{v\cdot(X-X')}\dd\gamma_a(v)
 \le\int e^{\eps|v|^2/2}\dd\gamma_a(v)
 =(1-2a\eps)^{-d/2}.
\end{align}
Subtracting one, dividing by $a$, and letting $a\downarrow0$ gives
$\E|X-X'|^2\le d\eps$.
For this last bound on compact sets see~\cite[Proposition~5.2]{feng}.

We adapt the dual comparison of Feydy et al.~\cite[Theorem~1]{feydy}.
Use $tz\le t\log t-t+e^z$ with
\begin{equation}
 t=\frac{\dd\pi_{q,\nu}}{\dd(q\otimes\nu)}(x,y),\qquad
 z=\frac{x\cdot y-f_q(x)-f_\nu(y)}{\eps}.
\end{equation}
Since $A(q,q)=2\int f_q\dd q$, the terms involving $f_q,f_\nu$
give precisely the two self terms. Thus,
\begin{align}
 S_\eps(q,\nu)
 &=\eps\int (t\log t-tz)\dd(q\otimes\nu)\notag\\
 &\ge\eps\int(t-e^z)\dd(q\otimes\nu)\notag\\
 &=\eps\left(1-\iint K(x,y)\dd\sigma_q(x)\dd\sigma_\nu(y)\right)\notag\\
 &=\eps\big(1-\langle k*\sigma_q,k*\sigma_\nu\rangle_{L^2}\big)
 =\tfrac\eps2\|k*\sigma_q-k*\sigma_\nu\|_2^2,
\end{align}
where \eqref{selfnorm} also justifies integrability of the exponential.
For finite factors, expanding the square gives precisely the double
integral against the difference of the factors in Section~\ref{main-results}.

Suppose the right-hand side of \eqref{lower} vanishes. Then for
every $x\in\R^d$,
\begin{align}
 \int e^{x\cdot y/\eps}e^{-|y|^2/(2\eps)}\dd\sigma_q(y)
 &=e^{|x|^2/(2\eps)}\langle k(x-\cdot),k*\sigma_q\rangle_{L^2}\notag\\
 &=e^{|x|^2/(2\eps)}\langle k(x-\cdot),k*\sigma_\nu\rangle_{L^2}\notag\\
 &=\int e^{x\cdot y/\eps}e^{-|y|^2/(2\eps)}\dd\sigma_\nu(y).
\end{align}
Both sides are bounded by $e^{|x|^2/(2\eps)}$ by \eqref{selfnorm}.
In particular, at $x=0$ we see that the weighted measures are finite.
Uniqueness of the Laplace transform and positivity of the weight give
$\sigma_q=\sigma_\nu$. Hence, $q=(K\sigma_q)\sigma_q=(K\sigma_\nu)\sigma_\nu
=\nu$. The converse follows from the definition of $S_\eps$.
\end{proof}

\subsubsection{Continuity of the conditional means}\label{sec:conditional-means}
In the construction of counterexamples in Section~\ref{sec:linear}, we will need
to control the velocity on a bounded set even when a small fraction
of the particles may be arbitrarily far away. This is why we assume
only weak convergence of the first marginal in the following lemma.

We specify the version of the conditional law used throughout.
For $r=\nu$ or $q$, we set
\begin{equation}
 \dd\pi_{q,r}(y\mid x)
 =\frac{e^{(x\cdot y-g(y))/\eps}\dd r(y)}
        {\int e^{(x\cdot z-g(z))/\eps}\dd r(z)}
\end{equation}
wherever the denominator is finite, including outside $\supp q$.
By \eqref{gibbs}, $g$ is determined $r$-almost everywhere up to
an additive constant, which cancels in the quotient. Under the
hypotheses below the denominator is finite for every $x\in\R^d$.

\begin{lemma}\label{row}
Suppose $q_n,\nu_n,q,\nu\in\Ptwo$, $q_n\rightharpoonup q$,
$\nu_n\rightharpoonup\nu$, and
$\sup_n\int e^{a|y|^2}\dd\nu_n(y)<\infty$ for some $a>0$.
For $r_n=\nu_n$ or $q_n$, respectively, the conditional mean
$B_{q_n,r_n}$ given by \eqref{gibbs} is real analytic on $\R^d$
and converges in $C^j_{\rm loc}(\R^d)$, for every $j\ge0$, to
$B_{q,\nu}$ or $B_{q,q}$, respectively. The same holds if the
regularization parameters $\eps_n$ converge to $\eps>0$.
\end{lemma}

\begin{proof}
By tightness, fix $R$ such that $\inf_n q_n(B_R)\ge3/4$.
Take $0<b\le a$ with $4b\sup_n\eps_n<1$. We claim that the
conditional laws at some $x_n\in B_R$ have a common Gaussian
moment. Indeed, if $(X,Y)\sim\pi_{q_n,r_n}$, then
\begin{align}
 \E\big[\ind_{\{|X|<R\}}e^{b|Y|^2}\big]
 &\le
 \begin{cases}
  \displaystyle\int e^{a|y|^2}\dd\nu_n(y), &r_n=\nu_n,\\
  \displaystyle e^{2bR^2}\E e^{2b|Y-X|^2}, &r_n=q_n
 \end{cases}\notag\\
 &\le C
\end{align}
by assumption and \eqref{eq:subgauss}. By Markov's inequality we
may choose $x_n\in B_R$ where \eqref{gibbs} holds and
$\mu_n=\pi_{q_n,r_n}(\cdot\mid x_n)$ satisfies
$\int e^{b|y|^2}\dd\mu_n(y)\le 2C$. Dividing the conditional
densities at $x$ and $x_n$ and normalizing, we obtain
\begin{equation}\label{tilt}
 \dd\pi_{q_n,r_n}(y\mid x)
 =\frac{e^{(x-x_n)\cdot y/\eps_n}\dd\mu_n(y)}
 {\int e^{(x-x_n)\cdot z/\eps_n}\dd\mu_n(z)}.
\end{equation}
For each $L<\infty$ and multi-index $\alpha$, we have
\begin{align}
 \sup_{|x|\le L}
 \big|\partial_x^\alpha e^{(x-x_n)\cdot y/\eps_n}\big|
 &\le C_\alpha |y|^{|\alpha|}e^{C_L|y|}
 \le C_{\alpha,L} e^{b|y|^2/2},\\
 \int e^{(x-x_n)\cdot y/\eps_n}\dd\mu_n(y)
 &\ge \exp\left(\frac{x-x_n}{\eps_n}\cdot\int y\dd\mu_n(y)\right)
 \ge e^{-C_L}\qquad (|x|\le L).
\end{align}
Thus, \eqref{tilt} is well defined for every $x$. For any $x_0$ and
$|x-x_0|\le1$, the series of absolute values
in the Taylor expansion of the exponential about $x_0$ is bounded
by $e^{C_{x_0}|y|}$. We may therefore integrate the series termwise,
also after multiplication by $y$. In
particular, the conditional means are real analytic. Differentiating
the quotient for the mean, we obtain, for either second marginal,
\begin{equation}\label{rowcov}
 \begin{aligned}
 \eps D_x B_{q,r}(x)
 &=\int y\otimes y\dd\pi_{q,r}(y\mid x)-B_{q,r}(x)\otimes B_{q,r}(x)\\
 &=\Cov_{\pi_{q,r}}(Y\mid X=x).
 \end{aligned}
\end{equation}

Passing to a subsequence, we may assume $x_n\to x_*$ and
$\mu_n\rightharpoonup\mu$. Set
$\dd\beta(y)=e^{-x_*\cdot y/\eps}\dd\mu(y)$ and
$Z(x)=\int e^{x\cdot y/\eps}\dd\beta(y)$.
For any continuous $\varphi$ of polynomial growth,
\begin{align}
 \int \varphi(y)\dd\pi_{q_n,r_n}(y\mid x)
 &=\frac{\int \varphi(y)e^{(x-x_n)\cdot y/\eps_n}\dd\mu_n(y)}
         {\int e^{(x-x_n)\cdot y/\eps_n}\dd\mu_n(y)}\notag\\
 &\longrightarrow\frac{1}{Z(x)}
              \int\varphi(y)e^{x\cdot y/\eps}\dd\beta(y)
 \quad\text{in }C^j_{\rm loc}(\R^d).
\end{align}
Indeed, for $|x|\le L$, the contribution of $|y|>M$ to each
differentiated integral is bounded by
$C_{\varphi,j,L}e^{-bM^2/4}\int e^{b|y|^2}\dd\mu_n(y)$.
After a continuous cutoff in $y$, the convergence is uniform on
$\overline B_L$ by weak convergence and equicontinuity.

Testing also against $\psi(x)\in C_c(\R^d)$ and using tightness of
both marginals, we deduce
\begin{equation}
 \pi_{q_n,r_n}\rightharpoonup P,\qquad
 \dd P(x,y)=\frac{e^{x\cdot y/\eps}}{Z(x)}\dd q(x)\dd\beta(y),
 \qquad P\in\Pi(q,r),
\end{equation}
where $r$ is the weak limit of $r_n$.

Since the second moments of $q_n$ need not be bounded, we give the
argument identifying $P$ directly. We have
\begin{equation}
 \dd r(y)=G(y)\dd\beta(y),\qquad
 G(y)=\int \frac{e^{x\cdot y/\eps}}{Z(x)}\dd q(x).
\end{equation}
The function $G$ is positive and finite $\beta$-almost everywhere.
By Jensen's inequality and the Gaussian moment of $\beta$,
\begin{equation}
 -C(1+|x|)\le\log Z(x)\le C(1+|x|^2).
\end{equation}
Restricting the integral defining $G$ to a ball of positive
$q$-measure then gives $\log G(y)\ge-C(1+|y|)$. Also,
\begin{equation}
 \log\frac{\dd P}{\dd(q\otimes r)}(x,y)
 =\frac{x\cdot y}{\eps}-\log Z(x)-\log G(y).
\end{equation}
Writing $D=\dd P/\dd(q\otimes r)$ and using $z(\log z)_-\le1/e$,
we obtain
\begin{align}
 \int(\log G)_+\dd r
 &\le\int\left(\frac{|x||y|}{\eps}+|\log Z(x)|+(\log D)_-\right)\dd P\notag\\
 &\le\frac1{2\eps}\left(\int|x|^2\dd q+\int|y|^2\dd r\right)
          +\int|\log Z|\dd q+\frac1e<\infty .
\end{align}
Thus, $\log G\in L^1(r)$ and $\log Z\in L^1(q)$. Let
$\gamma\in\Pi(q,r)$ have finite relative entropy with respect to
$q\otimes r$. By the formula for $\log D$ and the second moments of
the marginals, $\log D\in L^1(\gamma)$. Since $D>0$ almost everywhere
with respect to $q\otimes r$, we have $\gamma\ll P$ and
\begin{equation}
 \KL(\gamma\mid q\otimes r)
 =\int\log\left(\frac{\dd\gamma}{\dd P}D\right)\dd\gamma
 =\KL(\gamma\mid P)+\int\log D\dd\gamma .
\end{equation}
The terms depending on only one variable cancel by equality of the
marginals. Indeed,
\begin{align}
 &\int x\cdot y\dd(P-\gamma)
 -\eps\big(\KL(P\mid q\otimes r)-\KL(\gamma\mid q\otimes r)\big)\notag\\
 &\quad=\int(x\cdot y-\eps\log D)\dd(P-\gamma)
                    +\eps\KL(\gamma\mid P)\notag\\
 &\quad=\eps\int(\log Z(x)+\log G(y))\dd(P-\gamma)
                    +\eps\KL(\gamma\mid P)\notag\\
 &\quad=\eps\KL(\gamma\mid P)\ge0 .
\end{align}
It follows that $P=\pi_{q,r}$. Any two representations of its
conditional laws of the form \eqref{tilt} agree $q$-almost everywhere.
Tilting from any one point of agreement gives equality everywhere.
Thus, the limit is independent of the subsequence.
\end{proof}

\subsubsection{Growth and stability of the conditional means}\label{sec:row-estimates}
We record three consequences of Lemma~\ref{row}. First, if the
$q$'s range over a tight
family, the $\nu$'s have a common Gaussian moment bound and $\eps$
ranges over a compact subinterval of $(0,\infty)$, then for $r=q,\nu$
and $j\ge1$,
\begin{equation}\label{rowgrowth}
 \int |y|^j\dd\pi_{q,r}(y\mid x)\le C_j(1+|x|^j).
\end{equation}
Indeed, relative to the conditional law at the bounded point chosen
above, the density in \eqref{tilt} is bounded by
\begin{equation}
 e^{C(1+|x|)(1+|y|)}\le e^{b|y|^2/2}
 \quad\text{for } |y|\ge C'(1+|x|),
\end{equation}
by Jensen's inequality and the choice of $C'$ sufficiently large.
Writing $\mu$ for the conditional law at the chosen point, we obtain
\begin{equation}
 \int |y|^j\dd\pi_{q,r}(y\mid x)
 \le (C'(1+|x|))^j+\int |y|^j e^{b|y|^2/2}\dd\mu(y)
 \le C_j(1+|x|^j).
\end{equation}

Second, let $X,X_*\in L^2$ have laws $q,q_*$ on a common probability space,
with $|X_*|\le R$ and $\PP(X\ne X_*)\le\theta$. For $p',p_*$ with a
common Gaussian moment bound and any $R'>0$, we have, for small
$\theta+W_2(p',p_*)$,
\begin{equation}\label{eq:transfer-trim}
 \|V_{q,p'}-V_{q_*,p_*}\|_{C^1(\overline B_{R'})}
 \le\omega\big(\theta+W_2(p',p_*)\big),\qquad
 \lim_{s\downarrow0}\omega(s)=0 .
\end{equation}
Here, $\omega$ may depend on $R,R'$ and the moment bound. Indeed,
along any sequence with $\theta+W_2(p',p_*)\to0$, we may extract weak
limits of $q_*,p_*$. Since
$|\int f\dd(q-q_*)|\le2\theta\|f\|_\infty$, the limits of $q,p'$
are the same, respectively. The assertion follows by contradiction
from Lemma~\ref{row}. The same argument applies if instead both
sources are supported in $\overline B_R$ and $W_2(q,q_*)\le\theta$.

Third, under the hypotheses of Lemma~\ref{row}, suppose also that
$X_n\to X$ in $L^2$ with laws $q_n,q$, respectively. Then
\begin{equation}\label{rowL2}
 B_{q_n,r_n}(X_n)\longrightarrow B_{q,r}(X)\quad\text{in }L^2.
\end{equation}
By the lemma the conditional means converge in probability.
Given an event $D$ on the space carrying $X_n$, we have, for $R>0$,
\begin{align}
 \E\big[\ind_D|B_{q_n,r_n}(X_n)|^2\big]
 &\le \E\left[\ind_D\int |y|^2\dd\pi_{q_n,r_n}(y\mid X_n)\right]\notag\\
 &\le R^2\PP(D)+\int_{|y|>R}|y|^2\dd r_n(y).
\end{align}
The last term tends to zero uniformly in $n$ as $R\to\infty$ by the
Gaussian bound for $\nu_n$ or the $L^2$ convergence of $X_n$.
This proves the requisite uniform integrability.

\subsection{Well-posedness and dissipation}\label{sec:well}
For a square-integrable random variable $X$ with law $q_X$, write
\begin{equation}
 N_p(X)=B_{q_X,p}(X),\qquad M(X)=B_{q_X,q_X}(X),\qquad
 F_p(X)=N_p(X)-M(X).
\end{equation}
Unless otherwise specified, norms and inner products in what follows
are those of $L^2$ on the probability space carrying $X$. We call a
point of this space a label. In particular, two labels may have the
same position.

\subsubsection{Comparison of the optimal plans on the space of labels}\label{sec:comparison-labels}
Let $X,Y$ be defined on spaces with probability measures
$\lambda_1,\lambda_2$, respectively. We claim that
\begin{equation}
 A(q_X,q_Y)=\sup_{P\in\Pi(\lambda_1,\lambda_2)}
 \left\{\int X(u)\cdot Y(v)\dd P(u,v)
             -\eps\KL(P\mid\lambda_1\otimes\lambda_2)\right\}.
\end{equation}
Indeed, for $\pi=(X,Y)_\#P$, the conditional form of Jensen's inequality gives
$\KL(\pi\mid q_X\otimes q_Y)\le\KL(P\mid\lambda_1\otimes\lambda_2)$,
which proves the lower bound on $A(q_X,q_Y)$. Conversely, for
$\pi=\pi_{q_X,q_Y}$, set
\begin{equation}\label{lift}
 \frac{\dd P}{\dd(\lambda_1\otimes\lambda_2)}(u,v)
 =D(X(u),Y(v)),\qquad D=\frac{\dd\pi}{\dd(q_X\otimes q_Y)} .
\end{equation}
Then for $\lambda_1$-almost every $u$,
\begin{equation}
 \int D(X(u),Y(v))\dd\lambda_2(v)
 =\int D(X(u),y)\dd q_Y(y)=1 ,
\end{equation}
and similarly for the other marginal. Thus, $P\in\Pi(\lambda_1,\lambda_2)$,
$(X,Y)_\#P=\pi$, and
\begin{align}
 \KL(P\mid\lambda_1\otimes\lambda_2)
 &=\int\log D(X(u),Y(v))\dd P(u,v)
 =\int\log D\dd\pi=\KL(\pi\mid q_X\otimes q_Y).
\end{align}
This gives the reverse bound. Note that the conditional law of
the second label given the first depends on $u$ only through $X(u)$.

Let $P,P'$ be the optimal couplings of the same labels for two choices
of positions, with respective dot products $c,c'$. Then
\begin{equation}\label{ng:eq:transfer-entropy}
 \eps\big(\KL(P'\mid P)+\KL(P\mid P')\big)
 =\int(c'-c)\dd(P'-P).
\end{equation}
Indeed, by \eqref{gibbs} and \eqref{lift}, there are
$a\in L^1(\lambda_1)$ and $b\in L^1(\lambda_2)$ such that
\begin{equation}
 \eps\log\frac{\dd P'}{\dd P}(u,v)
 =c'(u,v)-c(u,v)-a(u)-b(v).
\end{equation}
Both dot products are integrable against either plan by Cauchy--Schwarz.
Since $P,P'$ have the same marginals,
\begin{align}
 \eps\big(\KL(P'\mid P)+\KL(P\mid P')\big)
 &=\eps\int\log\frac{\dd P'}{\dd P}\dd(P'-P)\notag\\
 &=\int(c'-c)\dd(P'-P)-\int(a(u)+b(v))\dd(P'-P)\notag\\
 &=\int(c'-c)\dd(P'-P).
\end{align}

\begin{lemma}\label{lip}
Suppose $p$ has density proportional to $e^{-U}$, with $U\in C^2$
and $D^2U\succeq mI_d$ for some $m>0$. For $X,Z\in L^2$,
\begin{align}
 \|N_p(X)-N_p(Z)\|_2&\le(m\eps)^{-1}\|X-Z\|_2,\label{crosslip}\\
 \langle X-Z,M(X)-M(Z)\rangle&\ge0.\label{selfmono}
\end{align}
If $p'\in\Ptwo$ and $r=W_2(p,p')$, then
\begin{equation}\label{ng:eq:transfer-rough}
 \|F_{p'}(X)-F_p(X)\|_2
 \le r+\sqrt{\frac{4\|X\|_2 r}{m\eps}} .
\end{equation}
\end{lemma}

\begin{proof}
We first consider the cross plan. The potential $g$ of \eqref{gibbs}
is convex as the logarithm of a Laplace transform, up to a positive
factor. Its convex domain has full Lebesgue measure since $p$ is
positive, so $g$ is finite everywhere. It is then smooth by local
differentiation of the Laplace transform. Fix $x$ and write $\rho$ for the conditional law
of $Y$ given $X=x$. For $v\in\R^d$ and $t\in\R$, let
\begin{equation}
 \dd\rho_t(y)=\frac{e^{tv\cdot y}\dd\rho(y)}
                       {\int e^{tv\cdot z}\dd\rho(z)},\qquad
 \dd\rho(y)\propto e^{-U(y)-g(y)/\eps+x\cdot y/\eps}\dd y .
\end{equation}
Writing $\rho_t$ also for its density, we have
$-D^2\log\rho_t=D^2U+\eps^{-1}D^2g\succeq mI_d$.
The Brascamp--Lieb inequality~\cite[Proposition~10.1(a)]{sw}
applied to $y\mapsto v\cdot y$ therefore gives
\begin{align}
 \frac{\mathrm d^2}{\mathrm dt^2}\log\int e^{tv\cdot y}\dd\rho(y)
 &=\int(v\cdot y)^2\dd\rho_t(y)
        -\left(\int v\cdot y\dd\rho_t(y)\right)^2\notag\\
 &\le\int v\cdot(-D^2\log\rho_t(y))^{-1}v\dd\rho_t(y)
 \le\frac{|v|^2}m .
\end{align}
In particular, $\Cov(\rho)\preceq I_d/m$. Writing $\bar y=\int y\dd\rho(y)$,
we obtain
\begin{equation}
 \log\int e^{v\cdot(y-\bar y)}\dd\rho(y)
 =\int_0^1(1-t)\Var_{\rho_t}(v\cdot y)\dd t
 \le\frac{|v|^2}{2m} .
\end{equation}
For any probability measure $\rho'$ with finite first moment,
\begin{align}
 \KL(\rho'\mid\rho)
 &=\KL(\rho'\mid\rho_1)+v\cdot\int(y-\bar y)\dd\rho'(y)
                  -\log\int e^{v\cdot(y-\bar y)}\dd\rho(y)\notag\\
 &\ge v\cdot\int y\dd(\rho'-\rho)-\frac{|v|^2}{2m}.
\end{align}
Taking the supremum in $v$ yields
\begin{equation}\label{meanentropy}
 \KL(\rho'\mid\rho)\ge\frac m2\left|\int y\dd(\rho'-\rho)\right|^2 .
\end{equation}

Take the second label to be the position itself with law $p$, and
write $P_X,P_Z$ for the optimal plans on labels. Applying
\eqref{meanentropy} conditionally on the first label gives
\begin{align}
 \frac m2\|N_p(X)-N_p(Z)\|_2^2
 &\le\int\KL\big(P_X(\cdot\mid u)\mid P_Z(\cdot\mid u)\big)\dd\lambda_1(u)\notag\\
 &=\int\log\frac{\dd P_X}{\dd P_Z}(u,y)\dd P_X(u,y)
 =\KL(P_X\mid P_Z).
\end{align}
Exchanging $X,Z$, adding, and using \eqref{ng:eq:transfer-entropy},
we obtain
\begin{align}
 m\eps\|N_p(X)-N_p(Z)\|_2^2
 &\le\int(X(u)-Z(u))\cdot y\dd(P_X-P_Z)(u,y)\notag\\
 &=\langle X-Z,N_p(X)-N_p(Z)\rangle\notag\\
 &\le\|X-Z\|_2\|N_p(X)-N_p(Z)\|_2 ,
\end{align}
which proves \eqref{crosslip}.

To vary the target, take as second label an optimal quadratic coupling
$(Y,Y')$ of $p,p'$. For $c=X\cdot Y$ and $c'=X\cdot Y'$,
\eqref{ng:eq:transfer-entropy} gives
\begin{equation}
 \eps\KL(P'\mid P)
 \le\int X\cdot(Y'-Y)\dd(P'-P)\le 2\|X\|_2 r .
\end{equation}
For each first label, projection of the conditional laws onto $Y$
can only decrease relative entropy. Under $P$, the projected law is the conditional
law for $p$. Applying \eqref{meanentropy} as above yields
\begin{align}
 \tfrac m2\|\E_{P'}[Y\mid X]-\E_P[Y\mid X]\|_2^2
 &\le\KL\big((X,Y)_\#P'\mid(X,Y)_\#P\big)
 \le\KL(P'\mid P).
\end{align}
Consequently, by the conditional form of Jensen's inequality,
\begin{align}
 \|F_{p'}(X)-F_p(X)\|_2
 &=\|\E_{P'}[Y'\mid X]-\E_P[Y\mid X]\|_2\notag\\
 &\le\|\E_{P'}[Y'-Y\mid X]\|_2
   +\|\E_{P'}[Y\mid X]-\E_P[Y\mid X]\|_2\notag\\
 &\le r+\sqrt{2\KL(P'\mid P)/m}
 \le r+\sqrt{4\|X\|_2 r/(m\eps)} .
\end{align}

We turn to the self plan $P$ on two copies of the first label space.
For $H\in L^2$, we have
\begin{align}
 &\int H(u)\cdot H(v)\dd P(u,v)\notag\\
 &\quad=\int_{\R^d}\left|\int H(u)k(z-X(u))
  e^{(|X(u)|^2/2-f_{q_X}(X(u)))/\eps}\dd\lambda_1(u)\right|^2\dd z
 \ge0 .
\end{align}
Indeed, use \eqref{selfnorm} and \eqref{lift}, observing that the
integral with $|H(u)||H(v)|$ on the left is at most $\|H\|_2^2$,
which justifies Fubini. Testing the problem at $Z=X+H$ with $P$
and using symmetry gives
\begin{align}
 \tfrac12 A(q_Z,q_Z)-\tfrac12 A(q_X,q_X)
 &\ge\tfrac12\int\big(Z(u)\cdot Z(v)-X(u)\cdot X(v)\big)\dd P(u,v)\nonumber\\
 &=\langle H,M(X)\rangle
  +\tfrac12\int H(u)\cdot H(v)\dd P(u,v)\nonumber\\
 &\ge\langle H,M(X)\rangle .\label{supportself}
\end{align}
Exchanging $X,Z$ and adding proves \eqref{selfmono}.
\end{proof}

\subsubsection{The gradient on the space of labels}\label{sec:gradient-labels}
Let $p\in\Ptwo$ and set
\begin{equation}
 G(X)=A(q_X,p),\qquad G_s(X)=\tfrac12 A(q_X,q_X).
\end{equation}
Let $P$ be the optimal cross plan on labels at $X$, with the
position itself as second label. Testing at $X+H$ with $P$ gives
\begin{equation}
 G(X+H)-G(X)\ge\int H(u)\cdot y\dd P(u,y)=\langle H,N_p(X)\rangle .
\end{equation}
This inequality and \eqref{supportself} give convexity of $G$ and
$G_s$ for all such $p$. If in addition $p$ has a Gaussian moment,
both functions are continuously Fr\'echet differentiable. Indeed,
applying the supporting inequalities in both directions, we obtain
\begin{align}
 0&\le G(X+H)-G(X)-\langle H,N_p(X)\rangle
 \le\langle H,N_p(X+H)-N_p(X)\rangle,\\
 0&\le G_s(X+H)-G_s(X)-\langle H,M(X)\rangle
 \le\langle H,M(X+H)-M(X)\rangle .
\end{align}
The upper bounds are $o(\|H\|_2)$ by \eqref{rowL2}. Consequently,
\begin{equation}\label{labelgradient}
 \nabla_X S_\eps(q_X,p)=M(X)-N_p(X)=-F_p(X).
\end{equation}

\subsubsection{Proof of Theorem~\ref{s2:well}}\label{sec:proof-well}
We first construct the solution in $L^2$. By the conditional form of Jensen's
inequality
and Lemma~\ref{lip},
\begin{align}
 \|F_p(X)\|_2&\le\|X\|_2+\left(\int|y|^2\dd p(y)\right)^{1/2},
 \label{lineargrowth}\\
 \langle X-Z,F_p(X)-F_p(Z)\rangle&\le(m\eps)^{-1}\|X-Z\|_2^2 .
 \label{onesided}
\end{align}
The first bound holds for any target of finite second moment.
For $0<a\le1$ let $X^a$ be the piecewise affine interpolation of
the Euler scheme with initial datum $X_0$ and step $a$. Write
$\bar X^a_t=X^a_{ja}$ for $ja\le t<(j+1)a$. Thus,
$\dot X^a=F_p(\bar X^a)$ almost everywhere. Setting
$P_2=(\int |y|^2\dd p(y))^{1/2}$, we have
\begin{equation}
 \|X^a_{(j+1)a}\|_2+P_2\le(1+a)(\|X^a_{ja}\|_2+P_2).
\end{equation}
Hence, on $[0,T]$, the positions and speeds are bounded in $L^2$
by $C_T$, independently of $a$, and
$\|X^a-\bar X^a\|_2\le C_T a$. Comparing two interpolations gives
\begin{align}
 \tfrac12\frac{\mathrm d}{\mathrm dt}\|X^a-X^b\|_2^2
 &=\langle\bar X^a-\bar X^b,F_p(\bar X^a)-F_p(\bar X^b)\rangle\notag\\
 &\quad+\langle X^a-\bar X^a-X^b+\bar X^b,
                   F_p(\bar X^a)-F_p(\bar X^b)\rangle\notag\\
 &\le(m\eps)^{-1}\|\bar X^a-\bar X^b\|_2^2+C_T(a+b)\notag\\
 &\le C_T\big(\|X^a-X^b\|_2^2+a+b\big).
\end{align}
By Gronwall's inequality,
$\sup_{t\le T}\|X_t^a-X_t^b\|_2^2\le C_T(a+b)$. Thus, $X^a$ and
$\bar X^a$ converge uniformly in $L^2$ on $[0,T]$ to the same
continuous limit $X$. By \eqref{rowL2} and dominated convergence,
\begin{align}
 \sup_{t\le T}\left\|X_t-X_0-\int_0^t F_p(X_s)\dd s\right\|_2
 &\le\sup_{t\le T}\|X_t-X_t^a\|_2\notag\\
 &\quad+\int_0^T\|F_p(\bar X^a_s)-F_p(X_s)\|_2\dd s
 \xrightarrow[a\downarrow0]{}0 .
\end{align}
Continuity of $F_p$ gives $X\in C^1([0,T],L^2)$, and $T$ is arbitrary.
By \eqref{onesided}, any two solutions on the same space satisfy
\begin{equation}\label{stability}
 \|X_t-\widetilde X_t\|_2
 \le e^{t/(m\eps)}\|X_0-\widetilde X_0\|_2 .
\end{equation}
This proves uniqueness. Since each Euler interpolation has law
determined by the initial law, the same holds for the limit.
Choosing an optimal coupling of the initial laws, we deduce
\begin{equation}
 W_2(q_t,\widetilde q_t)
 \le\|X_t-\widetilde X_t\|_2
 \le e^{t/(m\eps)}\|X_0-\widetilde X_0\|_2
 =e^{t/(m\eps)}W_2(q_0,\widetilde q_0).
\end{equation}
By \eqref{labelgradient},
\begin{equation}\label{diss}
 \frac{\mathrm d}{\mathrm dt}S_\eps(q_t,p)
 =-\langle F_p(X_t),\dot X_t\rangle
 =-\|F_p(X_t)\|_2^2=-\int|V_{q_t,p}|^2\dd q_t .
\end{equation}

We next identify the characteristics. On $[0,T]$, $q_t$ is
$W_2$-continuous, hence the family is tight. By Lemma~\ref{row}
and \eqref{rowgrowth}, $V_{q_t,p}(x)$ and its spatial derivative are
jointly continuous and $|V_{q_t,p}(x)|\le C_T(1+|x|)$. Thus, the
ordinary differential equation with this field has unique solutions
forward and backward on $[0,T]$ from every point. Denote the characteristic map from time zero to $t$ by
$\Phi_t$. It is a $C^1$ diffeomorphism, and
\begin{equation}
 \partial_t D\Phi_t(x)=D_x V_{q_t,p}(\Phi_t(x))D\Phi_t(x),
 \qquad D\Phi_0(x)=I_d .
\end{equation}
Taking the logarithmic derivative of the determinant and integrating
in time yields
\begin{equation}\label{jac}
 \det D\Phi_t(x)=\exp\left(\int_0^t
 \Div V_{q_s,p}(\Phi_s(x))\dd s\right).
\end{equation}

To identify $X_t$ with $\Phi_t(X_0)$, choose a jointly measurable
representative of $X$ and set
$Y_t=X_0+\int_0^t V_{q_s,p}(X_s)\dd s$ pointwise on the label space.
By \eqref{lineargrowth} and Fubini, $Y$ has absolutely continuous
paths almost surely. The integral equation in $L^2$ gives
\begin{equation}
 \E\int_0^T|X_t-Y_t|^2\dd t=\int_0^T\|X_t-Y_t\|_2^2\dd t=0.
\end{equation}
Hence, almost surely, for all $t\in[0,T]$,
\begin{equation}
 Y_t=X_0+\int_0^t V_{q_s,p}(Y_s)\dd s=\Phi_t(X_0)
\end{equation}
by uniqueness of the characteristics. Thus, $q_t=(\Phi_t)_\#q_0$.
In particular, if $q_0$ has a density, so does $q_t$.

Finally, we write
\begin{equation}\label{duhamel}
 X_t=e^{-t}X_0+\int_0^t e^{s-t}\big(N_p(X_s)+X_s-M(X_s)\big)\dd s .
\end{equation}
Denote the integral by $Z_t$. At time $s$ let $Y$ and $X'_s$ be
partners of $X_s$ in the cross and self plans, chosen conditionally
independently given $X_s$. Then
\begin{equation}
 N_p(X_s)+X_s-M(X_s)=\E[Y+X_s-X_s'\mid X_s].
\end{equation}
The weights $e^{s-t}\dd s$ on $[0,t]$ have mass $1-e^{-t}$. Adding a
mass $e^{-t}$ at the value zero and applying Jensen's inequality, first
in $s$ and then conditionally on $X_s$, we have
\begin{align}\label{moment:jensen}
 \E e^{b|Z_t|^2}
 &\le e^{-t}+\int_0^t e^{s-t}
 \E e^{b|N_p(X_s)+X_s-M(X_s)|^2}\dd s\notag\\
 &\le e^{-t}+\int_0^t e^{s-t}
 \E e^{b|Y+X_s-X_s'|^2}\dd s\notag\\
 &\le e^{-t}+\tfrac12\int_0^t e^{s-t}
 \big(\E e^{4b|Y|^2}+\E e^{4b|X_s-X_s'|^2}\big)\dd s .
\end{align}
Choose $b>0$ so
that $8b\eps<1$ and $\int e^{4b|y|^2}\dd p(y)<\infty$. It follows
from \eqref{eq:subgauss} that
\begin{align}\label{moment:integral}
 \sup_{t\ge0}\E e^{b|Z_t|^2}
 &\le 1+\tfrac12\int e^{4b|y|^2}\dd p(y)
             +\tfrac12(1-8b\eps)^{-d/2}<\infty .
\end{align}
The laws of $Z_t$ are therefore relatively compact in $W_2$.
Given $t_j\to\infty$, extract a subsequence along which the laws
of $Z_{t_j}$ converge in $W_2$ to some $s$. Then
\begin{align}
 W_2(q_{t_j},s)
 &\le e^{-t_j}\|X_0\|_2+W_2(\operatorname{Law}(Z_{t_j}),s)
 \xrightarrow[j\to\infty]{}0,\\
 \int e^{b|x|^2}\dd s(x)
 &\le\liminf_{j\to\infty}\E e^{b|Z_{t_j}|^2}<\infty .
\end{align}
Together with continuity on bounded time intervals this proves
relative compactness of the orbit.

It remains to show that $s$ is stationary. By \eqref{diss} and
\eqref{lower}, $\int_0^\infty\|\dot X_t\|_2^2\dd t\le S_\eps(q_0,p)$.
Consequently,
\begin{align}
 \sup_{0\le u\le1}W_2(q_{t_j+u},s)
 &\le W_2(q_{t_j},s)+\int_{t_j}^{t_j+1}\|\dot X_t\|_2\dd t\notag\\
 &\le W_2(q_{t_j},s)+
       \left(\int_{t_j}^\infty\|\dot X_t\|_2^2\dd t\right)^{1/2}
 \xrightarrow[j\to\infty]{}0 .
\end{align}
Coupling convergent laws optimally to their limit on a common
space, we see from \eqref{rowL2} that
$q\mapsto\int|V_{q,p}|^2\dd q$ is $W_2$-continuous. Hence,
\begin{align}
 \int |V_{s,p}|^2\dd s
 &=\lim_{j\to\infty}\int_0^1\int |V_{q_{t_j+u},p}|^2\dd q_{t_j+u}\dd u
 =\lim_{j\to\infty}\int_{t_j}^{t_j+1}\|\dot X_t\|_2^2\dd t=0 .
\end{align}
Thus, $V_{s,p}=0$ on $\supp s$ by continuity.\qed

We use the lower bound on $D^2U$ in applying Lemma~\ref{lip} and in
obtaining a Gaussian moment for $p$. Indeed, for every $y\in\R^d$,
\begin{equation}
 U(y)\ge U(0)+\nabla U(0)\cdot y+\tfrac m2|y|^2,
\end{equation}
so $\int e^{a|y|^2}\dd p(y)<\infty$ for $0<a<m/2$.
The proof of Theorem~\ref{s2:track} below uses the same two
consequences of the lower bound.
\subsection{A stationary limit with a lower bound on the variance}\label{sec:selection}
Let $p$ be as in Theorem~\ref{s2:well}. Every stationary measure
$s\in\Ptwo$ has a Gaussian moment, as follows by applying the theorem
to the constant solution $q_t=s$. If $(X,Y)\sim\pi_{s,p}$ and
$(X,X')\sim\pi_{s,s}$, then $\E[Y\mid X]=\E[X'\mid X]$. Taking
expectations shows that $s$ and $p$ have the same mean. By total
covariance and \eqref{rowcov},
\begin{align}
 \Cov(p)-\Cov(s)
 &=\E\big[\Cov(Y\mid X)-\Cov(X'\mid X)\big]\nonumber\\
 &\quad+\Cov(\E[Y\mid X])-\Cov(\E[X'\mid X])\nonumber\\
 &=\eps\int D_xV_{s,p}\dd s .\label{trace}
\end{align}

\subsubsection{Uniqueness among stationary measures having a density}\label{sec:stationary-densities}
We claim that if $s$ has a density, then $s=p$. We first show
that $V_{s,p}$ vanishes on $\R^d$. Otherwise, choose $x_*$ such that
$V_{s,p}(x_*)\ne0$ and set $E=\{x:V_{s,p}(x)=0\}$. For each
$\omega\in\mathbb S^{d-1}$ the real analytic function
$r\mapsto|V_{s,p}(x_*+r\omega)|^2$ is nonzero at $0$, so its zeros
are isolated. In polar coordinates about $x_*$ we therefore have
\begin{equation}
 |E|=\int_{\mathbb S^{d-1}}\int_0^\infty
 \ind_E(x_*+r\omega)r^{d-1}\dd r\dd\omega=0 .
\end{equation}
This contradicts $s(E)=1$, since $s$ is absolutely continuous.

For $\nu=p,s$, set
\begin{equation}
 \beta_\nu=\pi_{s,\nu}(\cdot\mid0),\qquad
 Z_\nu(x)=\int e^{x\cdot y/\eps}\dd\beta_\nu(y).
\end{equation}
By \eqref{tilt},
\begin{equation}
 \dd\pi_{s,\nu}(y\mid x)
 =\frac{e^{x\cdot y/\eps}\dd\beta_\nu(y)}{Z_\nu(x)},\qquad
 B_{s,\nu}(x)=\eps\nabla\log Z_\nu(x).
\end{equation}
Since $Z_p(0)=Z_s(0)=1$, for every $x\in\R^d$ we have
\begin{align}
 \eps\log\frac{Z_p(x)}{Z_s(x)}
 &=\int_0^1 x\cdot\big(B_{s,p}(tx)-B_{s,s}(tx)\big)\dd t\notag\\
 &=\int_0^1 x\cdot V_{s,p}(tx)\dd t=0 .
\end{align}
Thus, $\beta_p=\beta_s$ by uniqueness of the Laplace transform,
whence $\pi_{s,p}(\cdot\mid x)=\pi_{s,s}(\cdot\mid x)$ for every $x$.
Integrating against $s$ gives equality of the second marginals,
i.e., $p=s$.

In particular, if even one limit of the flow has a density, then
$q_t\to p$ in $W_2$. Indeed, let $q_{t_j}\to s$ and
$q_{\tilde t_j}\to\tilde s$ in $W_2$ as $t_j,\tilde t_j\to\infty$,
where $s$ has a density. By Theorem~\ref{s2:well} and the preceding
argument, $s=p$. By \eqref{Acont} and \eqref{diss},
\begin{equation}
 S_\eps(\tilde s,p)
 =\lim_{j\to\infty}S_\eps(q_{\tilde t_j},p)
 =\inf_{t\ge0}S_\eps(q_t,p)
 =\lim_{j\to\infty}S_\eps(q_{t_j},p)=0 .
\end{equation}
Hence, $\tilde s=p$ by Lemma~\ref{selfmeasure}, and the assertion
follows from relative compactness of the orbit.

\subsubsection{Selection of a stationary limit}\label{sec:selection-limit}
Absolute continuity of $q_0$ guarantees that $q_t$ has a density
at every finite time. Even if all the limits are singular, we can
still use these densities to control the sign of the trace
in \eqref{trace} at one of the limits.

\begin{lemma}\label{select}
If $q_0\in\Ptwo$ is absolutely continuous, then
\begin{equation}\label{avgdiv}
 \limsup_{T\to\infty}\frac1T\int_0^T\int\Div V_{q_t,p}\dd q_t\dd t\le0 .
\end{equation}
In particular, there exists a sequence $t_j\to\infty$ such that
$q_{t_j}$ converges in $W_2$ to a stationary measure $s$ satisfying
$\tr\Cov(s)\ge\tr\Cov(p)$.
\end{lemma}

\begin{proof}
For compactly supported $q_0,p$, with $q_0$ absolutely continuous,
\eqref{avgdiv} is due to Feng~\cite[Lemma~6.2, (25)]{feng}.
We follow the same truncation argument, using the conditional covariance
bound to control the contribution of the discarded mass when $p$
has unbounded support.
Write $q_0$ also for the initial density, and set
\begin{equation}
 D_R=\{x:|x|\le R,\ R^{-1}\le q_0(x)\le R\},\qquad
 u=q_0(D_R),\qquad
 \mu_t=(\Phi_t)_\#(u^{-1}\ind_{D_R}q_0).
\end{equation}
Here, $u\uparrow1$ as $R\to\infty$, and we take $R$ large enough that
$u>0$. We stress that $\Phi_t$ is the characteristic map of the
original solution. In particular, $u\mu_t\le q_t$.

Write $h(\mu)=-\int\mu\log\mu$ for the differential entropy of a
density $\mu$. On $D_R$, we have
$|\log\mu_0|\le \log R+|\log u|$, so $h(\mu_0)$ is finite.
By change of variables and \eqref{jac},
\begin{align}
 h(\mu_T)-h(\mu_0)
 &=\int\log\frac{\mu_0(x)}{\mu_T(\Phi_T(x))}\dd\mu_0(x)
 =\int\log\det D\Phi_T(x)\dd\mu_0(x)\notag\\
 &=\int_0^T\int\Div V_{q_t,p}(\Phi_t(x))\dd\mu_0(x)\dd t
 =\int_0^T\int\Div V_{q_t,p}\dd\mu_t\dd t .
\end{align}
Here, the use of Fubini is justified by continuity of
$(t,x)\mapsto\Div V_{q_t,p}(\Phi_t(x))$ on $[0,T]\times\overline B_R$.
On the other hand, denoting the standard Gaussian by $\gamma$,
\begin{align}
 h(\mu_T)
 &=\frac d2\log(2\pi)+\frac12\int|x|^2\dd\mu_T(x)-\KL(\mu_T\mid\gamma)\notag\\
 &\le\frac d2\log(2\pi)+\frac1{2u}\sup_{t\ge0}\int|x|^2\dd q_t(x)<\infty
\end{align}
by Theorem~\ref{s2:well}.

It remains to estimate the contribution of the discarded mass.
By \eqref{rowcov} and the cross covariance bound of Lemma~\ref{lip},
\begin{equation}
 \eps\Div V_{q_t,p}(x)
 \le\eps\tr D_x B_{q_t,p}(x)\le d/m .
\end{equation}
The negative part is integrable as well. Indeed, taking
$(X,X')\sim\pi_{q_t,q_t}$ and using \eqref{eq:subgauss}, we have
\begin{align}
 \eps\int(\Div V_{q_t,p})_-\dd q_t
 &\le\E\big[\tr\Cov(X'\mid X)\big]
 =\E\big|X'-\E[X'\mid X]\big|^2\notag\\
 &\le\E|X'-X|^2\le d\eps .
\end{align}
Since $q_t-u\mu_t$ is a positive measure of mass $1-u$, we have
\begin{align}
 \frac1T\int_0^T\int\Div V_{q_t,p}\dd q_t\dd t
 &=\frac uT\big(h(\mu_T)-h(\mu_0)\big)
   +\frac1T\int_0^T\int\Div V_{q_t,p}\dd(q_t-u\mu_t)\dd t\notag\\
 &\le\frac uT\big(h(\mu_T)-h(\mu_0)\big)+\frac{d(1-u)}{m\eps}.
\end{align}
Taking the limit superior as $T\to\infty$ gives an upper bound
of $d(1-u)/(m\eps)$, which tends to zero as $R\to\infty$.

Finally, for $X$ of law $q$, total variance gives
\begin{align}
 \eps\int\Div V_{q,p}\dd q
 &=\int|y|^2\dd p(y)-\|N_p(X)\|_2^2
    -\int|x|^2\dd q(x)+\|M(X)\|_2^2 .
\end{align}
Hence, the mean divergence is continuous in $W_2$ by \eqref{rowL2}.
Choose $t_j\to\infty$ such that
\begin{equation}
 \int\Div V_{q_{t_j},p}\dd q_{t_j}\longrightarrow
 \liminf_{t\to\infty}\int\Div V_{q_t,p}\dd q_t
\end{equation}
and pass to a subsequence such that $q_{t_j}\to s$ in $W_2$. By
Theorem~\ref{s2:well}, $s$ is stationary. Combining \eqref{trace}
and \eqref{avgdiv}, we obtain
\begin{equation}\begin{aligned}[b]
 \frac{\tr\Cov(p)-\tr\Cov(s)}{\eps}
 &=\int\Div V_{s,p}\dd s
 =\liminf_{t\to\infty}\int\Div V_{q_t,p}\dd q_t\\
 &\le\limsup_{T\to\infty}\frac1T\int_0^T\int\Div V_{q_t,p}\dd q_t\dd t
 \le0 .\end{aligned}\qedhere
\end{equation}
\end{proof}

Let $\Omega$ denote the set of $W_2$ limits of $q_t$ as $t\to\infty$.
By continuity of the mean divergence, relative compactness, and
\eqref{trace},
\begin{equation}
 \eps\liminf_{t\to\infty}\int\Div V_{q_t,p}\dd q_t
 =\min_{s\in\Omega}\eps\int\Div V_{s,p}\dd s
 =\tr\Cov(p)-\max_{s\in\Omega}\tr\Cov(s).
\end{equation}
Thus, the limits one can obtain by choosing the sequence in the proof
of Lemma~\ref{select} are precisely those of maximal total variance
in $\Omega$. The argument gives no sign at limits of smaller total
variance.

We can also estimate the time average of the total variance. Since
every limit is stationary, relative compactness of the orbit and
\eqref{trace} give
\begin{equation}
 \eps\int\Div V_{q_t,p}\dd q_t
 +\tr\Cov(q_t)-\tr\Cov(p)\longrightarrow0
 \qquad\text{as }t\to\infty .
\end{equation}
Indeed, the left-hand side is a continuous function of $q_t$
which vanishes at every limit. Averaging and using \eqref{avgdiv},
we obtain
\begin{align}
 \liminf_{T\to\infty}\frac1T\int_0^T\tr\Cov(q_t)\dd t
 &=\tr\Cov(p)-\eps\limsup_{T\to\infty}
   \frac1T\int_0^T\int\Div V_{q_t,p}\dd q_t\dd t\notag\\
 &\ge\tr\Cov(p).
\end{align}

For compactly supported data this last bound also follows from
the proof of Proposition~6.3 in Feng~\cite[(30) and the calculation following it]{feng},
where the second moment is taken about the mean $m_p$ of $p$.
Indeed, writing $m_t$ for the mean of $q_t$ and integrating the two
conditional means against $q_t$, we have $\dot m_t=m_p-m_t$. Thus,
\begin{align}
 \frac1T\int_0^T\!\int |x-m_p|^2\dd q_t(x)\dd t
 &=\frac1T\int_0^T\big(\tr\Cov(q_t)+e^{-2t}|m_0-m_p|^2\big)\dd t\notag\\
 &=\frac1T\int_0^T\tr\Cov(q_t)\dd t
   +\frac{1-e^{-2T}}{2T}|m_0-m_p|^2 .
\end{align}

\subsection{A descent estimate for the particle system}\label{sec:descent}
The restriction on the step size depends on the number
of particles because of the self plan. For the
cross term, we use only the supporting inequality,
which holds for every target of finite second moment.

\subsubsection{A sufficient condition for descent}\label{sec:sufficient-descent}
For $X=(X_i)_{i=1}^N$, we use the norm
$\|X\|_2^2=N^{-1}\sum_i |X_i|^2$ and set $q_X=N^{-1}\sum_i\delta_{X_i}$.

\begin{proposition}\label{emp-descent}
Let $\nu\in\Ptwo$. Set
$L_N=5+4\log(2N)$ and $f(X)=A(q_X,q_X)/2$. Then
\begin{equation}
 0\le D^2f(X)[H,H]\le L_N\|H\|_2^2 .
\end{equation}
For $X^+=X+hF_\nu(X)$ and $h>0$ we have
\begin{equation}\label{emp-diss}
 S_\eps(q_{X^+},\nu)-S_\eps(q_X,\nu)
 \le -h(1-hL_N/2)\|F_\nu(X)\|_2^2 .
\end{equation}
\end{proposition}
\begin{proof}
Work on the labels, allowing coincident positions. By \eqref{gibbs}
and \eqref{lift}, the optimal self table $\pi$ is strictly positive.
For any nonzero matrix $D$ with zero row and column sums,
\begin{equation}
 \left.\frac{\mathrm d^2}{\mathrm dt^2}\right|_{t=0}
 \sum_{i,j}(\pi_{ij}+tD_{ij})
   \big(X_i\cdot X_j-\eps\log(N^2(\pi_{ij}+tD_{ij}))\big)
 =-\eps\sum_{i,j}\frac{D_{ij}^2}{\pi_{ij}}<0 .
\end{equation}
Applying the implicit function theorem to the first variation on
the affine space of tables with prescribed marginals, we see that
$\pi$ depends real analytically on $X$. By \eqref{supportself}
and the discussion in Subsection~\ref{sec:gradient-labels},
$f$ is convex with gradient $M(X)$.

Let $(I,J)$ have the optimal self table $\pi$ and put
$b_i=\E[X_J\mid I=i]$. For every unit vector $v$, \eqref{eq:subgauss}
and the exponential Markov inequality give, for $s>0$,
\begin{equation}
 \PP\big(|v\cdot(X_J-X_I)|^2>s\mid I=i\big)
 \le N\PP\big(|v\cdot(X_J-X_I)|^2>s\big)\le 2Ne^{-s/(2\eps)} .
\end{equation}
Consequently,
\begin{align}
 \Var(v\cdot X_J\mid I=i)
 &\le \E[|v\cdot(X_J-X_I)|^2\mid I=i]\notag\\
 &\le \int_0^\infty \min\{1,2N e^{-s/(2\eps)}\}\dd s
 = 2\eps(1+\log(2N)).
\end{align}
We next compute the second variation of $f$. By symmetry of $\pi$,
\begin{equation}
 Df(X)[H]=\langle H,M(X)\rangle
 =\E[H_I\cdot X_J]=\tfrac12\E\Delta,\qquad
 \Delta=H_I\cdot X_J+X_I\cdot H_J .
\end{equation}
Both $\Delta$ and the table $\pi$ depend on $X$. Since
$\partial_H\Delta=2H_I\cdot H_J$, differentiating once more gives
\begin{align}
 D^2f(X)[H,H]
 &=\tfrac12\E[\partial_H\Delta]
       +\tfrac12\E[\Delta\,\partial_H\log\pi_{IJ}]\notag\\
 &=\E[H_I\cdot H_J]+\tfrac12\E[\Delta\,\partial_H\log\pi_{IJ}].
\end{align}
To compute the last term, let $\mathsf P$ denote orthogonal projection
in $L^2(\pi)$ onto the subspace
\begin{equation}
 \{Z:\E[Z\mid I]=\E[Z\mid J]=0\}.
\end{equation}
Differentiation of the constraints gives
\begin{equation}
 \E[\partial_H\log\pi_{IJ}\mid I=i]
 =N\sum_j\pi_{ij}\partial_H\log\pi_{ij}
 =N\partial_H\sum_j\pi_{ij}=0
\end{equation}
and similarly for $J$. By \eqref{gibbs}, $\eps\log\pi_{ij}-X_i\cdot X_j$
is a sum of a function of $i$ and a function of $j$. Its derivative
belongs to the same space of sums, which is orthogonal to the range
of $\mathsf P$. Therefore,
\begin{align}
 \eps\partial_H\log\pi_{IJ}
 &=\mathsf P(\eps\partial_H\log\pi_{IJ})=\mathsf P\Delta\notag\\
 &=\mathsf P\big(H_I\cdot(X_J-b_I)+H_J\cdot(X_I-b_J)\big),
\end{align}
where in the last line we subtracted $H_I\cdot b_I+H_J\cdot b_J$
before projecting. Consequently,
\begin{align}
 D^2 f(X)[H,H]
 &=\E[H_I\cdot H_J]+(2\eps)^{-1}\|\mathsf P\Delta\|_{L^2(\pi)}^2\notag\\
 &\le \|H\|_2^2+(2\eps)^{-1}
  \E\big|H_I\cdot(X_J-b_I)+H_J\cdot(X_I-b_J)\big|^2\notag\\
 &\le \big(1+4(1+\log(2N))\big)\|H\|_2^2 .
\end{align}
For the last inequality we used symmetry and
\begin{equation}
 \E|H_I\cdot(X_J-b_I)|^2
 =\frac1N\sum_i H_i\cdot\Cov(X_J\mid I=i)H_i
 \le 2\eps(1+\log(2N))\|H\|_2^2 .
\end{equation}
For $g_\nu(X)=A(q_X,\nu)$, we need only the supporting inequality
of Subsection~\ref{sec:gradient-labels}, which holds for every $\nu\in\Ptwo$.
Indeed, taking $H=hF_\nu(X)$ and using Taylor's formula for $f$,
we obtain
\begin{equation}\begin{aligned}[b]
 S_\eps(q_{X+H},\nu)-S_\eps(q_X,\nu)
 &=f(X+H)-f(X)-g_\nu(X+H)+g_\nu(X)\\
 &\le \langle M(X)-N_\nu(X),H\rangle+\tfrac12 L_N\|H\|_2^2\\
 &=-h(1-hL_N/2)\|F_\nu(X)\|_2^2 .\end{aligned}\qedhere
\end{equation}
\end{proof}

\subsubsection{Necessity of the logarithm for descent}\label{sec:necessary-log}
The loss in passing from an unconditional to a conditional tail
bound can be realized by a single particle separated from all the
others. We give the calculation, since the initial configuration in
this example is important to the interpretation of the result.

\begin{proposition}\label{logstep}
Fix $\eps>0$. If $\liminf_{N\to\infty}h_N\log N>6$, then for all
sufficiently large $N$ there exists a configuration of $N$ particles
on the line for which one step of size $h_N$ strictly increases the
Sinkhorn divergence to $\mathcal N(0,\eps/2)$. The same holds for
this configuration and all sufficiently close finitely supported
targets in $W_2$.
\end{proposition}

\begin{proof}
Let $w=1/N$ and $p=\mathcal N(0,\eps/2)$. We place a fraction $w$ of
the mass at $(1-w)R$ and the remaining mass at $-wR$, where $R>0$.
Write $s=s(R)$ for the probability in the self plan of the upper
site given the upper site. By the marginals, the table with the
upper site listed first is
\begin{equation}
 \begin{pmatrix}ws&w(1-s)\\ w(1-s)&1-2w+ws\end{pmatrix}.
\end{equation}
Taking the ratio of the products on the two diagonals in
\eqref{gibbs} yields
\begin{equation}\label{ratio}
 \frac{s(1-2w+ws)}{w(1-s)^2}=e^{R^2/\eps}.
\end{equation}
For the cross plan, the probability of the upper site given
$Y\sim p$ is
\begin{equation}
 \ell(Y)=\frac{1}{1+e^{-\alpha-RY/\eps}},\qquad \E\ell=w .
\end{equation}
The constraint determines $\alpha$ uniquely and smoothly in $R$,
since the expectation increases from $0$ to $1$ with derivative
$\E[\ell(1-\ell)]>0$. Put $b=\E[\ell^2]/w$. By Gaussian integration
by parts the conditional mean at the upper site is
\begin{equation}
 \frac{\E[Y\ell]}w
 =\frac{\eps}{2w}\E[\partial_y\ell(Y)]
 =\frac{R}{2w}\E[\ell(1-\ell)]=\frac R2(1-b).
\end{equation}
The corresponding self mean is $R(s-w)$. Both measures are centered,
so the mean velocity vanishes. Hence, the separation after an Euler
step, as a signed difference, is $R+hF(R)$, where
\begin{equation}\label{sepvel}
 F(R)=\frac{R}{1-w}\left(\frac{1-b}{2}-s+w\right).
\end{equation}

We estimate $b$ and its derivative uniformly for
$R^2/\eps=\log(1/w)+a$ with $a$ in a fixed bounded interval.
Writing $D=w e^{RY/\eps-R^2/(4\eps)}$, we have
$\ell=cD/(1+cD)$ for some $c>0$. Completing the square gives,
for $j=1,2$ and any nonnegative Borel function $\varphi$,
\begin{equation}
 \E[\varphi(Y)D^j]=w^j e^{j(j-1)R^2/(4\eps)}\E[\varphi(Y+jR/2)].
\end{equation}
In particular, $\E D=w$ and $\E D^2=w^{3/2}e^{a/2}$. Since
$\E\ell=w$, Cauchy--Schwarz gives
\begin{align}
 w^2=(\E D)^2
 &\le\E\left[\frac{D}{1+cD}\right]\E[D(1+cD)]
 =\frac wc\big(w+c\E D^2\big).
\end{align}
Combining this with $w=\E\ell\le cw$, we find, for $w$ small,
\begin{equation}
 1\le c\le\left(1-\frac{\E D^2}w\right)^{-1}=1+O(\sqrt w),
 \qquad b=\frac{\E\ell^2}w\le\frac{c^2\E D^2}w=O(\sqrt w).
\end{equation}
Differentiating the mass constraint with respect to $R$ gives
$0=\E[\ell(1-\ell)(\alpha'+Y/\eps)]$. Using the two tilted Gaussian
laws above, we obtain
\begin{align}
 |\alpha'|
 &=\frac{|\E[Y\ell(1-\ell)]|}{\eps w(1-b)}
 \le\frac{c\E[|Y|D]}{\eps w(1-b)}
 \le C_\eps(1+R),\\
 |b'|&=\frac2w\left|\E\big[\ell^2(1-\ell)(\alpha'+Y/\eps)\big]\right|\notag\\
 &\le\frac{2c^2}w\left(|\alpha'|\E D^2+\eps^{-1}\E[|Y|D^2]\right)
 \le C_\eps(1+R)\sqrt w .
\end{align}

For fixed $a$, \eqref{ratio} gives $s/(1-s)^2\to e^a$. The limit
of $s$ passes through $1/2$ at $a=\log 2$. Thus, the bracket in
\eqref{sepvel} has opposite signs at $a=\log2-1$ and $a=\log2+1$
for all large $N$. Take a zero $R_*$ in between. There
$s=(1-b)/2+w\to1/2$,
and logarithmic differentiation of \eqref{ratio} gives
\begin{equation}
 s'\left(\frac1s+\frac{w}{1-2w+ws}+\frac2{1-s}\right)
 =\frac{2R_*}{\eps},\qquad s'(R_*)\sim\frac{R_*}{3\eps}.
\end{equation}
It follows that
\begin{equation}\label{logslope}
 -F'(R_*)=\frac{R_*}{1-w}\big(s'(R_*)+b'(R_*)/2\big)
 \sim\frac{R_*^2}{3\eps}\sim\tfrac13\log N .
\end{equation}

Denote the configuration by $X(R)$ and its energy by
$E(R)=S_\eps(q_{X(R)},p)$. Since $F_p(X(R))=F(R)X'(R)$, we have by
\eqref{labelgradient}
\begin{align}
 E'(R)&=-\langle F_p(X(R)),X'(R)\rangle
 =-F(R)\big(w(1-w)^2+(1-w)w^2\big)\notag\\
 &=-w(1-w)F(R).
\end{align}
Thus, $E'(R_*)=0$ and $E''(R_*)=-w(1-w)F'(R_*)>0$ for large $N$.
Fix such an $N$ and write $h=h_N$ and $R=R_*+\xi$. As $\xi\to0$,
\begin{equation}
 E(R+hF(R))-E(R)
 =\tfrac12 E''(R_*)\big((1+hF'(R_*))^2-1\big)\xi^2+o(\xi^2).
\end{equation}
By \eqref{logslope},
\begin{equation}
 \liminf_{N\to\infty}\big(-h_NF'(R_*)\big)
 =\tfrac13\liminf_{N\to\infty}h_N\log N>2 .
\end{equation}
Thus, $1+hF'(R_*)<-1$ for all sufficiently large $N$, and the
coefficient of $\xi^2$ is positive. For each such $N$ choose a small
nonzero $\xi$. For this fixed configuration and step, the strict
inequality persists upon approximating $p$ in
$W_2$ by \eqref{ng:eq:transfer-rough} for the updated positions and
\eqref{Acont} for the energy.
\end{proof}

The argument applies along any subsequence of $N$. Consequently,
if a step $c_N$ never increases the divergence for any configuration
of $N$ particles and any finitely supported target, then
\begin{equation}
 \limsup_{N\to\infty}c_N\log N\le6 .
\end{equation}
Conversely, Proposition~\ref{emp-descent} allows
$c_N=2/L_N\sim(2\log N)^{-1}$. Thus, the order of the step size
is sharp for descent uniformly over configurations. The example
concerns a single step with $N-1$ coincident particles. Whether the
logarithmic restriction is necessary for uniform approximation in
time, in particular for independent Gaussian samples, remains open.

\subsection{Fixed iterates and uniform approximation in time}\label{sec:approx}
The approximation of the population iteration and that of the
continuous flow involve different limits. We begin with the former,
for which the steps may be arbitrary.

\subsubsection{A fixed number of steps}\label{sec:fixed-steps}
Let $q_0\in\Ptwo$, suppose $p$ has a Gaussian moment and fix a
sequence of positive steps $h_j$. Starting from $Q_0=q_0$, let
$Q_{j+1}=(\Id+h_jV_{Q_j,p})_\#Q_j$. For two independent sequences of
i.i.d.\ samples from $q_0,p$, respectively, denote the initial
empirical measures by $q_0^N,p_M$ and the iterates with target $p_M$
by $q_j^{N,M}$. For every fixed $k$,
\begin{equation}\label{consistency}
 W_2(q_k^{N,M},Q_k)\longrightarrow0
 \quad\text{almost surely as }\min(N,M)\longrightarrow\infty .
\end{equation}
Indeed, the strong law applied to a countable convergence-determining
family, to the squared norm and, for $p$, to $e^{a|y|^2}$ with $a>0$
sufficiently small gives, almost surely,
\begin{equation}
 W_2(q_0^N,q_0)+W_2(p_M,p)\longrightarrow0,\qquad
 \int e^{a|y|^2}\dd p_M(y)\longrightarrow\int e^{a|y|^2}\dd p(y)<\infty .
\end{equation}
Fix a realization
with these properties and couple $X_0^N,X_0$ optimally for each $N$,
using the same $X_0$ by disintegration. Update the two positions with
their respective fields. If $X_j^{N,M}\to X_j$ in $L^2$, then
\begin{align}
 \|X_{j+1}^{N,M}-X_{j+1}\|_2
 &\le\|X_j^{N,M}-X_j\|_2
   +h_j\|F_{p_M}(X_j^{N,M})-F_p(X_j)\|_2\longrightarrow0
\end{align}
by \eqref{rowL2} applied to both plans. Since the laws of these
variables are precisely the iterates, induction proves \eqref{consistency}.

\subsubsection{Proof of Theorem~\ref{s2:track}}\label{sec:approx-flow}
For the comparison with continuous time we use
\eqref{ng:eq:transfer-rough}. In particular, we do not need a
uniform Gaussian moment bound on the approximating targets.
Fix $T<\infty$ and put $r=W_2(p_n,p)$. Couple the initial positions
of the particles optimally to those of the solution $\widetilde X$ with target
$p$. Denote by $X$ the piecewise affine interpolation of the particle
positions on this probability space and by $\bar X$ its value at
the preceding mesh point. We compare on an arbitrary finite list
of steps $0<h_j\le\tau\le1$ with total time at most $T$. In particular,
the argument applies without any assumption on $\sum_jh_j$.

The second moments of $p_n,q_0^n$ are uniformly bounded. By
\eqref{lineargrowth} and $\prod_{j<k}(1+h_j)\le e^{t_k}$, the $L^2$
norms of both positions and both velocities are bounded by $C_T$,
independently of the list. Thus, for $n$ large enough that $r\le1$,
\begin{equation}
 \|X-\bar X\|_2\le C_T\tau,\qquad
 \|F_{p_n}(\bar X)-F_p(\bar X)\|_2\le C_T\sqrt r
\end{equation}
by \eqref{ng:eq:transfer-rough}. Using \eqref{onesided} we obtain
almost everywhere
\begin{align}
 \tfrac12\frac{\mathrm d}{\mathrm dt}\|X-\widetilde X\|_2^2
 &=\langle\bar X-\widetilde X,F_p(\bar X)-F_p(\widetilde X)\rangle\notag\\
 &\quad+\langle X-\bar X,F_p(\bar X)-F_p(\widetilde X)\rangle\notag\\
 &\quad+\langle X-\widetilde X,F_{p_n}(\bar X)-F_p(\bar X)\rangle\notag\\
 &\le(m\eps)^{-1}\|\bar X-\widetilde X\|_2^2
       +C_T(\tau+\sqrt r\|X-\widetilde X\|_2)\notag\\
 &\le C_T\big(\|X-\widetilde X\|_2^2+\tau+r\big).
\end{align}
By Gronwall's inequality and the choice of the initial coupling,
\begin{equation}\label{tracklocal}
 \sup_{0<h_j\le\tau}\ \sup_{t_k\le T} W_2^2(q_k^n,q_{t_k})
 \le C_T\big(W_2^2(q_0^n,q_0)+\tau+r\big).
\end{equation}

Suppose now that $W_2(q_t,p)\to0$ as $t\to\infty$, and take
$\tau=L_{N_n}^{-1}$. If uniform approximation were to fail, then
along a subsequence there would be lists of admissible steps and
indices $k_n$ with $W_2(q_{k_n}^n,q_{t_{k_n}})$ bounded away from
zero. By \eqref{tracklocal}, necessarily $t_{k_n}\to\infty$ since
$\tau\to0$.

Fix $T>0$ and let $j_n$ be the last index up to $k_n$ with
$t_{j_n}\le T$. For all large $n$ we have $t_{k_n}>T$, whence
$t_{j_n}\le T<t_{j_n+1}$ and $0\le T-t_{j_n}\le\tau$.
By \eqref{tracklocal} and continuity of the flow,
\begin{align}
 W_2(q_{j_n}^n,q_T)
 &\le W_2(q_{j_n}^n,q_{t_{j_n}})+W_2(q_{t_{j_n}},q_T)\notag\\
 &\le C_T\big(W_2^2(q_0^n,q_0)+\tau+r\big)^{1/2}
       +\sup_{0\le u\le\tau} W_2(q_{T-u},q_T)
 \xrightarrow[n\to\infty]{}0 .
\end{align}
From this index onwards we use only the descent
estimate \eqref{emp-diss}. By \eqref{lower} and \eqref{Acont},
\begin{equation}
 0\le\limsup_{n\to\infty}S_\eps(q_{k_n}^n,p_n)
 \le\lim_{n\to\infty}S_\eps(q_{j_n}^n,p_n)
 =S_\eps(q_T,p)\xrightarrow[T\to\infty]{}0 .
\end{equation}
\par
It remains to show relative compactness in $W_2$. Let $X_j$ be the
position of a uniform particle label $I$ at step $j$, and $X'_j,Y_j^n$
its self and cross partners. Given $Y_j^n$, draw $Y_j$ according to
an optimal quadratic coupling of $p_n$ and $p$. Then
\begin{equation}
 X_{j+1}=(1-h_j)X_j+h_j A_j+h_j D_j,\quad
 A_j=\E[Y_j+X_j-X'_j\mid I],\quad D_j=\E[Y_j^n-Y_j\mid I].
\end{equation}
By the conditional form of Jensen's inequality, $\|D_j\|_2\le r$. As in
\eqref{duhamel}, for
some $b>0$ independent of $j,n$,
\begin{equation}
 \E e^{b|A_j|^2}\le\tfrac12\E e^{4b|Y_j|^2}
                     +\tfrac12\E e^{4b|X_j-X'_j|^2}\le C .
\end{equation}
Here, we used the Gaussian moment of $p$ and \eqref{eq:subgauss}.
Iterating, we find
\begin{equation}
 X_k=\left(\prod_{l<k}(1-h_l)\right)X_0
       +\sum_{j<k}a_{j,k} A_j+\sum_{j<k}a_{j,k}D_j,\qquad
 a_{j,k}=h_j\prod_{j<l<k}(1-h_l).
\end{equation}
Since $h_j\le1$, the coefficients $a_{j,k}$ are nonnegative. Also,
\begin{align}
 \sum_{j<k}a_{j,k}
 &=\sum_{j<k}\left(\prod_{j<l<k}(1-h_l)-\prod_{j\le l<k}(1-h_l)\right)
 =1-\prod_{l<k}(1-h_l).
\end{align}
Set $Z_k=\sum_{j<k}a_{j,k}A_j$. Adding the remaining mass at zero
and applying Jensen's inequality, we find
\begin{align}
 \E e^{b|Z_k|^2}
 &\le\prod_{l<k}(1-h_l)+\sum_{j<k}a_{j,k}\E e^{b|A_j|^2}\le 1+C,\\
 \|X_k-Z_k\|_2
 &\le\prod_{l<k}(1-h_l)\|X_0\|_2+\sum_{j<k}a_{j,k}\|D_j\|_2
 \le e^{-t_k}\|X_0\|_2+r .
\end{align}
The last bound tends to zero for $k=k_n$, so $q_{k_n}^n$ is relatively
compact in $W_2$. If $q_{k_n}^n\to s$ along a subsequence, then by
\eqref{Acont} we have $S_\eps(s,p)=\lim_n S_\eps(q_{k_n}^n,p_n)=0$.
Thus, $s=p$ by Lemma~\ref{selfmeasure}, whence the whole sequence
converges to $p$. We conclude that
\begin{equation}
 W_2(q_{k_n}^n,q_{t_{k_n}})
 \le W_2(q_{k_n}^n,p)+W_2(p,q_{t_{k_n}})\longrightarrow0,
\end{equation}
contradicting the choice of the lists.

Finally, for the empirical measures, fix a realization in the event
of probability one on which
\begin{equation}
 W_2(q_0^N,q_0)+W_2(p_M,p)\longrightarrow0
 \qquad\text{as }\min(N,M)\to\infty .
\end{equation}
This event is independent of the choice of steps. The preceding
argument applies to every sequence of pairs $(N_n,M_n)$ with
$\min(N_n,M_n)\to\infty$. Since the convergence is uniform over all
admissible steps and all indices, both may be chosen after observing
the samples.\qed

\clearpage
\section{Convergence to Gaussian targets}\label{sec:positive}

Let $\gamma$ be a nondegenerate Gaussian on $\R^d$. By
Lemma~\ref{select} and the monotonicity of the divergence, to prove
convergence from an arbitrary initial density in $\Ptwo$, it suffices to show that every
stationary measure $s$ for the flow with target $\gamma$ satisfies
\begin{equation}
 s\ne\gamma\quad\Longrightarrow\quad
 \tr\Cov(s)<\tr\Cov(\gamma).
\end{equation}
In fact, we shall bound $S_\eps(s,\gamma)$ by a multiple of the
difference of the two traces. We do the computation for a measure
$q$ which need not be stationary. The additional terms which we
obtain in this way will allow us to estimate the time integral of
$S_\eps(q_t,\gamma)$.

We prove the convergence in Theorem~\ref{s2:gaussian} in
Subsection~\ref{sec:conv}, the estimates \eqref{s2:int} in
Subsection~\ref{sec:intgauss}
and the upper and lower bounds on $W_2$ in Subsection~\ref{sec:upper} and
Subsection~\ref{sec:lower}, respectively. We then prove
Proposition~\ref{s2:delay} in Subsection~\ref{sec:dim-delay}.
In Subsection~\ref{sec:gerror}, we return to the comparison of
second moments for non-Gaussian targets.

\subsection{Comparison with the Gaussian optimal plan}\label{sec:gcompare}

Translating and rotating both measures, we may suppose that
$\gamma=\mathcal N(0,\Sigma)$, where $\Sigma$ is diagonal. Indeed,
these changes of variables preserve the cost and relative entropy
and transform the difference of the conditional means by the
corresponding rotation. Put
\begin{equation}\label{rho}
 \beta_i=\Sigma_{ii},\qquad
 \beta_i(1-\rho_i^2)=\eps\rho_i,\qquad 0<\rho_i<1,\qquad
 a_i=\rho_i+\rho_i^{-1}.
\end{equation}
Thus, $\rho_i^{-1}-\rho_i=\eps/\beta_i$. In particular,
$\rho_*=\max_i\rho_i$ corresponds to $\beta_*=\max_i\beta_i$.

We shall use repeatedly the converse of \eqref{gibbs}. Suppose
$\pi_*\in\Pi(q,p)$ has density
$e^{(x\cdot y-\theta(x)-\zeta(y))/\eps}$ with respect to $q\otimes p$,
where $\theta\in L^1(q)$ and $\zeta\in L^1(p)$. For every
$\pi\in\Pi(q,p)$, integrating the logarithm gives
\begin{equation}\label{optimality}
 \int x\cdot y\dd\pi-\eps\KL(\pi\mid q\otimes p)
 =\int\theta\dd q+\int\zeta\dd p-\eps\KL(\pi\mid\pi_*).
\end{equation}
Indeed, the logarithm of the density of $\pi_*$ is integrable
against every such $\pi$, and $\pi_*$ and $q\otimes p$ are equivalent.
Thus, $\pi_*=\pi_{q,p}$.

Write $\Gamma=\operatorname{diag}(\rho_1,\ldots,\rho_d)$ and set
\begin{equation}
 P(x,\cdot)=\mathcal N(\Gamma x,\eps\Gamma),\qquad
 f_\gamma(x)=\tfrac12 x\cdot\Gamma x
                 +\tfrac\eps4\sum_{i=1}^d\log(1-\rho_i^2).
\end{equation}
Since $\Gamma\Sigma\Gamma+\eps\Gamma=\Sigma$, the measure $\gamma$
is invariant under $P$. Furthermore, by \eqref{rho},
\begin{align}
 \frac{\dd P(x,\cdot)}{\dd\gamma}(y)
 &=\prod_{i=1}^d\frac{1}{\sqrt{1-\rho_i^2}}
 \exp\left(-\frac{(y_i-\rho_i x_i)^2}{2\eps\rho_i}
                   +\frac{y_i^2}{2\beta_i}\right)\nonumber\\
 &=\exp\left(\frac{x\cdot y-f_\gamma(x)-f_\gamma(y)}\eps\right).
 \label{gausskernel}
\end{align}
It follows from \eqref{optimality} that
$\pi_{\gamma,\gamma}=\gamma(\mathrm dx)P(x,\mathrm dy)$. In particular,
$P$ is reversible with respect to $\gamma$.

Take $q\in\Ptwo$ and let $(X,X')\sim\pi_{q,q}$,
$(X,Y)\sim\pi_{q,\gamma}$. We wish to compare each of these plans
with $\pi_{\gamma,\gamma}$. Given $X=x$, we can compare the law
of $Y$ with $P(x,\cdot)$ by relative entropy. For the self plan
this relative entropy is infinite whenever $q$ is singular.
Instead, we introduce an intermediate variable $Z$ such that $X$
and $X'$ are independent and identically distributed conditionally
on $Z$. As we verify in \eqref{midjoint} below, this is accomplished
by adding to the midpoint an independent Gaussian of covariance
$\eps I_d/4$. Set
\begin{equation}
 Z=\tfrac12(X+X'+\sqrt\eps\,G),\qquad
 w(Z)=\E[X\mid Z],\qquad g(Y)=\E[X\mid Y],
\end{equation}
where $G\sim\mathcal N(0,I_d)$ is independent of $(X,X',Y)$.

When $q=\gamma$, the pairs $(X,Y)$ and $(X,Z)$ are Gaussian.
By \eqref{rho} and \eqref{gausskernel},
\begin{align}
 \E[X_iY_i]&=\E[X_iX_i']=\rho_i\beta_i,\qquad
 \E[X_iZ_i]=\tfrac12(1+\rho_i)\beta_i,\\
 \E Z_i^2&=\tfrac12(1+\rho_i)\beta_i+\tfrac\eps4
           =\frac{(1+\rho_i)^2}{4\rho_i}\beta_i .
\end{align}
Thus, the rescaling
\begin{equation}\label{midscale}
 M_i=\frac{2\sqrt{\rho_i}}{1+\rho_i}Z_i
\end{equation}
gives $M\sim\gamma$ in this case, and Gaussian regression gives
\begin{equation}
 w_i(Z)=\sqrt{\rho_i}M_i=\frac{2\rho_i}{1+\rho_i}Z_i,
 \qquad g_i(Y)=\rho_i Y_i.
\end{equation}
For general $q$, we measure the errors in these two formulas by
\begin{equation}\label{two-squares}
 \begin{aligned}
 D_{s,i}&=\rho_i^{-1}\E\big|(1+\rho_i)w_i(Z)-2\rho_i Z_i\big|^2,\\
 D_{c,i}&=\E\big|\rho_i Y_i-g_i(Y)\big|^2,\qquad
 \mathcal D(q)=\sum_{i=1}^d(D_{s,i}+D_{c,i}).
 \end{aligned}
\end{equation}

The factor $\rho_i^{-1}$ makes the coefficients of $\E[X_iX'_i]$
and $\E[X_iY_i]$ in the expansions equal to $a_i$ and $-a_i$,
respectively. In particular, their contributions cancel when $q$
is stationary.

\begin{proposition}\label{compare}
For every $q\in\Ptwo$ and every $1\le i\le d$,
\begin{equation}\label{gsquares}
 D_{s,i}+D_{c,i}=\beta_i-\E X_i^2
              -a_i\E[X_iV_{q,\gamma,i}(X)].
\end{equation}
Moreover,
\begin{equation}\label{gpoint}
 0\le S_\eps(q,\gamma)
 \le\sum_{i=1}^d\left(\frac{\beta_i}{\eps}D_{s,i}
                            +\frac{\rho_i}2D_{c,i}\right)
 \le\frac{\beta_*}{\eps}\mathcal D(q).
\end{equation}
\end{proposition}

We first prove \eqref{gsquares}. To prove \eqref{gpoint} we split
the divergence into two terms and apply the Gaussian logarithmic
Sobolev inequality to the conditional law of $Y$ given $X$ and
to the law of $M$, respectively.

\subsubsection{The second moments of the conditional means}\label{sec:reverse}
Recall from Lemma~\ref{selfmeasure} that
$\pi_{q,q}=K(\sigma_q\otimes\sigma_q)$. The conditional law of $Z$
given $(X,X')$ is Gaussian with covariance $\eps I_d/4$. Since
\begin{equation}
 \tfrac12|x-x'|^2+2\left|z-\tfrac{x+x'}2\right|^2
 =|x-z|^2+|x'-z|^2,
\end{equation}
the joint law of $(X,Z,X')$ is
\begin{equation}\label{midjoint}
 \left(\frac2{\pi\eps}\right)^{d/2}
 e^{-|x-z|^2/\eps}e^{-|x'-z|^2/\eps}
 \dd\sigma_q(x)\dd z\dd\sigma_q(x').
\end{equation}
In particular, $X$ and $X'$ are conditionally independent with the
same law given $Z$. Hence,
\begin{align}
 \E w_i(Z)^2&=\E\big[\E[X_iX_i'\mid Z]\big]=\E[X_iX'_i],\\
 \E[w_i(Z)Z_i]&=\E[X_iZ_i]=\tfrac12\E[X_i^2+X_iX'_i],\\
 \E Z_i^2&=\tfrac14\E[(X_i+X'_i)^2]+\tfrac\eps4
             =\tfrac12\E[X_i^2+X_iX'_i]+\tfrac\eps4.
\end{align}
Expanding the first square in \eqref{two-squares}, we obtain
\begin{align}
 D_{s,i}
 &=\frac{(1+\rho_i)^2}{\rho_i}\E[X_iX'_i]
   -4(1+\rho_i)\E[w_i(Z)Z_i]+4\rho_i\E Z_i^2 \nonumber\\
 &=\frac{(1+\rho_i)^2}{\rho_i}\E[X_iX'_i]
   -2\E[X_i^2+X_iX'_i]+\eps\rho_i \nonumber\\
 &=a_i\E[X_iX'_i]-2\E X_i^2+\eps\rho_i .\label{self-square}
\end{align}

For the cross plan we need \eqref{rowcov} with the roles of the
two marginals interchanged. Since $q$ need not have a Gaussian
moment, we give the justification. More generally let $(X,Y)$
have law $\pi_{q,p}$, where $p$ has a density positive almost
everywhere, and write $\theta,\zeta$ for the potentials as in
\eqref{optimality}. The second marginal identity gives
\begin{equation}
 L(y)\coloneqq\int e^{(x\cdot y-\theta(x))/\eps}\dd q(x)
 =e^{\zeta(y)/\eps}\quad\text{for Lebesgue-a.e. }y.
\end{equation}
By H\"older's inequality the set where $L$ is finite is convex.
It contains every $y$, since it contains both $y+v$ and $y-v$
for almost every $v$. On any compact cube, the integrand and its
first two derivatives in $y$ are dominated by a constant times
the sum of the integrands at the vertices of a larger concentric
cube. Indeed, the extra exponential in each orthant absorbs
$1+|x|^2$. Taking $\zeta=\eps\log L$, we obtain
\begin{align}
 g(y)=\E[X\mid Y=y]
 &=\frac{\int x e^{(x\cdot y-\theta(x))/\eps}\dd q(x)}{L(y)}
 =\nabla\zeta(y),\\
 \eps Dg(y)
 &=\frac{\int x\otimes x\,e^{(x\cdot y-\theta(x))/\eps}\dd q(x)}
          {L(y)}-g(y)\otimes g(y)
 =\Cov(X\mid Y=y).
\end{align}
Returning to $p=\gamma$ and integrating by parts, we find
\begin{align}
 \E X_i^2-\E g_i(Y)^2
 &=\eps\int\partial_i g_i(y)\dd\gamma(y)
 =\frac{\eps}{\beta_i}\int y_i g_i(y)\dd\gamma(y)
 =\frac{\eps}{\beta_i}\E[X_iY_i].\label{gibp}
\end{align}
Indeed, we may first integrate by parts with a cutoff $\chi(y/R)$,
where $\chi\in C_c^\infty(\R^d)$ is one near the origin. We have
$\partial_i g_i\in L^1(\gamma)$ by the conditional variance formula,
and the term where the derivative falls on the cutoff is bounded by
$R^{-1}\|\nabla\chi\|_\infty\|g_i\|_{L^2(\gamma)}$, which tends to
zero. It follows that
\begin{align}
 D_{c,i}
 &=\rho_i^2\beta_i+\E g_i(Y)^2-2\rho_i\E[X_iY_i]\notag\\
 &=\rho_i^2\beta_i+\E X_i^2
   -\left(2\rho_i+\frac{\eps}{\beta_i}\right)\E[X_iY_i]
 =\rho_i^2\beta_i+\E X_i^2-a_i\E[X_iY_i].
\end{align}
Adding \eqref{self-square} and using \eqref{rho}, we conclude that
\begin{equation}
 D_{s,i}+D_{c,i}
 =\beta_i-\E X_i^2-a_i\E\big[X_i\E[Y_i-X'_i\mid X]\big],
\end{equation}
as asserted.

\subsubsection{The relative entropy of the cross plan}
For $r$ with $\KL(r\mid\gamma)<\infty$, set
\begin{equation}
 \mathcal H(q,r)=\int\KL\big(\pi_{q,r}(\cdot\mid x)\mid P(x,\cdot)\big)\dd q(x),
 \qquad
 \ell_q=\frac1\eps\int(f_q-f_\gamma)\dd q.
\end{equation}
For any $\pi\in\Pi(q,r)$ with finite relative entropy with respect
to $q\otimes r$, taking logarithms in \eqref{gausskernel} gives
\begin{align}
 \eps\KL\big(\pi\mid q(\mathrm dx)P(x,\mathrm dy)\big)
 &=\eps\KL(\pi\mid q\otimes r)+\eps\KL(r\mid\gamma)\notag\\
 &\quad-\int x\cdot y\dd\pi(x,y)+\int f_\gamma\dd(q+r).
\end{align}
The same identity holds with both sides infinite in the remaining
case, since the last two integrals are finite and
$\log(\mathrm dr/\dd\gamma)\in L^1(r)$. Minimizing in $\pi$ yields
\begin{align}
 \eps\mathcal H(q,r)
 &=\eps\inf_{\pi\in\Pi(q,r)}\KL\big(\pi\mid q(\mathrm dx)P(x,\mathrm dy)\big)\nonumber\\
 &=\eps\KL(r\mid\gamma)+\int f_\gamma\dd(q+r)-A(q,r).\label{HR}
\end{align}
Here, we used that the relative entropy of two plans with the same
first marginal is the average of the relative entropies of their
conditional laws. Since $A(q,q)=2\int f_q\dd q$, taking $r=\gamma$
in \eqref{HR} gives
\begin{equation}\label{split}
 S_\eps(q,\gamma)=\eps\mathcal H(q,\gamma)+\eps\ell_q .
\end{equation}

We use the Gaussian logarithmic Sobolev inequality~\cite{gross} in
the following form. If $\lambda$ is Gaussian with diagonal covariance
$\operatorname{diag}(b_i)$, $b_i>0$, and $h$ is a positive $C^1$
probability density with respect to $\lambda$, then
\begin{equation}\label{gaussLS}
 \KL(h\lambda\mid\lambda)
 \le\tfrac12\sum_i b_i\int|\partial_i\log h|^2h\dd\lambda .
\end{equation}
This follows from the standard Gaussian case by translation and
rescaling. When the right-hand side is finite,
$\sqrt h$ belongs to the Gaussian Sobolev space $W^{1,2}(\lambda)$,
since $4|\partial_i\sqrt h|^2=h|\partial_i\log h|^2$. The extension
from smooth functions follows by cutoff and mollification of $\sqrt h$,
normalization in $L^2(\lambda)$, and lower semicontinuity of entropy.

We apply \eqref{gaussLS} first with $\lambda=P(x,\cdot)$. Since
$\nabla\zeta=g$, \eqref{gibbs} and \eqref{gausskernel} give
\begin{align}
 \eps\partial_{y_i}\log
 \frac{\dd\pi_{q,\gamma}(\cdot\mid x)}{\dd P(x,\cdot)}(y)
 &=(x_i-g_i(y))-(x_i-\rho_i y_i)
 =\rho_i y_i-g_i(y).\label{cross-score}
\end{align}
The square of the last expression is integrable against the joint
law, so \eqref{gaussLS} applies for $q$-almost every $x$. Integrating,
we obtain
\begin{equation}\label{cross-entropy}
 \eps\mathcal H(q,\gamma)
 \le\frac{\eps}2\sum_i\eps\rho_i
            \int\frac{|\rho_i y_i-g_i(y)|^2}{\eps^2}\dd\gamma(y)
 =\tfrac12\sum_i\rho_iD_{c,i}.
\end{equation}

\subsubsection{An entropy estimate for the self plan}
We now compare the law of $M$ in \eqref{midscale} with $\gamma$.
To relate this comparison to $\ell_q$, we identify the conditional
laws of $X$ given $M$ and of $M$ given $X$.

We first write $P$ as the composition of two identical Gaussian
transitions. Set
\begin{equation}
 R(x,\cdot)=\mathcal N\big(\Gamma^{1/2}x,\Sigma(I_d-\Gamma)\big),
 \qquad r(x,z)=\frac{\dd R(x,\cdot)}{\dd\gamma}(z).
\end{equation}
As in \eqref{gausskernel}, $r(x,z)=r(z,x)$. Since
$\Sigma(I_d-\Gamma)(I_d+\Gamma)=\eps\Gamma$, we have $R^2=P$.
Put
\begin{equation}
 \dd b_q(x)=e^{(f_\gamma(x)-f_q(x))/\eps}\dd q(x),\qquad
 h(z)=\int r(z,x)\dd b_q(x).
\end{equation}
For the moment $h$ may take the value $+\infty$. The Gaussian
convolution identity $R^2=P$ holds at the level of densities for
every $x,x'$. Consequently, by \eqref{gausskernel} and \eqref{gibbs},
\begin{align}
 \int r(x,z)r(z,x')\dd\gamma(z)\dd b_q(x)\dd b_q(x')
 &=\exp\left(\frac{x\cdot x'-f_\gamma(x)-f_\gamma(x')}\eps\right)
       \dd b_q(x)\dd b_q(x')\notag\\
 &=\dd\pi_{q,q}(x,x').
\end{align}
Consequently,
\begin{equation}\label{bridge}
 r(x,z)r(z,x')\dd b_q(x)\dd\gamma(z)\dd b_q(x')
\end{equation}
is a probability measure with first and last coordinates distributed
according to $\pi_{q,q}$ and middle marginal $\mu=h^2\gamma$. In particular, by Tonelli's
theorem, the invariance of $\gamma$ under $R$, and Cauchy--Schwarz,
\begin{equation}\label{mass-b}
 b_q(\R^d)=\int h\dd\gamma
 \le\left(\int h^2\dd\gamma\right)^{1/2}=1 .
\end{equation}

We identify the middle variable in \eqref{bridge}. Given $x,x'$,
the part of minus twice the log density depending on $z_i$ is,
up to an additive constant,
\begin{align}
 \frac{z_i^2}{\beta_i}
 +\frac{(x_i-\sqrt{\rho_i}z_i)^2+(x'_i-\sqrt{\rho_i}z_i)^2}
             {\beta_i(1-\rho_i)}
 &=\frac{(1+\rho_i)^2}{\eps\rho_i}
 \left(z_i-\frac{\sqrt{\rho_i}(x_i+x_i')}{1+\rho_i}\right)^2
 +\mathrm{const}.
\end{align}
Comparing the conditional mean and variance with \eqref{midscale},
we see that \eqref{bridge} is the law of $(X,M,X')$.
Since the map from $Z$ to $M$ is invertible, $\E[X\mid M]=w(Z)$.
Integrating out $x'$ in \eqref{bridge} and conditioning in turn on
$M$ and on $X$, we get
\begin{equation}\label{middle-rows}
 \begin{aligned}
 \dd\mathcal L(X\mid M=z)(x)&=\frac{r(z,x)}{h(z)}\dd b_q(x),\\
 \dd\mathcal L(M\mid X=x)(z)&=
 e^{(f_\gamma(x)-f_q(x))/\eps}h(z)\dd R(x,\cdot)(z).
 \end{aligned}
\end{equation}

On compact sets of $z$, all derivatives in $z$ of $r(z,x)$ are
bounded uniformly in $x$ by the Gaussian formula for $R$.
Thus, \eqref{mass-b} gives $0<h<\infty$ and permits differentiation
under the integral sign.

Using the conditional law of $X$ given $M$ in \eqref{middle-rows},
we obtain
\begin{align}
 \partial_i\log\frac{\dd\mu}{\dd\gamma}(z)
 &=\frac2{h(z)}\int
   \frac{\sqrt{\rho_i}(x_i-\sqrt{\rho_i}z_i)}{\beta_i(1-\rho_i)}
          r(z,x)\dd b_q(x),\\
 \partial_i\log\frac{\dd\mu}{\dd\gamma}(M)
 &=\frac{2\sqrt{\rho_i}}{\beta_i(1-\rho_i)}
                    \big(w_i(Z)-\sqrt{\rho_i}M_i\big)\notag\\
 &=\frac{2}{\eps\sqrt{\rho_i}}
                    \big((1+\rho_i)w_i(Z)-2\rho_i Z_i\big).
\end{align}
Using \eqref{gaussLS} with $\lambda=\gamma$, we deduce
\begin{equation}
 \KL(\mu\mid\gamma)\le\frac2{\eps^2}\sum_i\beta_iD_{s,i}<\infty .
\end{equation}
In particular, $\log h\in L^1(\mu)$. Taking the logarithm of the
density in the second identity of \eqref{middle-rows} and integrating
against the joint law of $(X,M)$ now gives
\begin{align}
 0&\le\int\KL\big(\mathcal L(M\mid X=x)\mid R(x,\cdot)\big)\dd q(x)\notag\\
 &=\frac1\eps\int(f_\gamma-f_q)\dd q+\int\log h\dd\mu
 =-\ell_q+\tfrac12\KL(\mu\mid\gamma).
\end{align}
It follows that
\begin{equation}\label{self-entropy}
 \eps\ell_q\le\tfrac\eps2\KL(\mu\mid\gamma)
              \le\frac1\eps\sum_i\beta_iD_{s,i}.
\end{equation}
Together with \eqref{split}, \eqref{cross-entropy}, Lemma~\ref{selfmeasure},
and $\eps\rho_i\le\beta_i$, this proves \eqref{gpoint}, completing
the proof of Proposition~\ref{compare}.\qed

\subsubsection{Convergence from an arbitrary initial density}\label{sec:conv}
Let $s$ be stationary. By Subsection~\ref{sec:selection}, $s$ is
centered. Applying Proposition~\ref{compare}
with $q=s$ and using $V_{s,\gamma}=0$ on $\supp s$, we find
\begin{align}
 0\le S_\eps(s,\gamma)
 &\le\frac{\beta_*}\eps\mathcal D(s)
 =\frac{\beta_*}\eps\sum_i\left(\beta_i-\int x_i^2\dd s(x)\right)\notag\\
 &=\frac{\beta_*}\eps\big(\tr\Cov(\gamma)-\tr\Cov(s)\big).
\end{align}
This proves \eqref{s2:compare}. In particular,
$\mathcal W_\eps(\gamma)=\{\gamma\}$ by Lemma~\ref{selfmeasure}.

If $q_0\in\Ptwo$ has a density, Lemma~\ref{select} gives a sequence
$t_j\to\infty$ along which $q_{t_j}$ converges in $W_2$ to an element
of $\mathcal W_\eps(\gamma)$, necessarily $\gamma$. By \eqref{Acont} and monotonicity,
\begin{equation}
 0\le\lim_{t\to\infty}S_\eps(q_t,\gamma)
 =\lim_{j\to\infty}S_\eps(q_{t_j},\gamma)=0 .
\end{equation}
Thus, any other limit $s$ satisfies $S_\eps(s,\gamma)=0$, hence
$s=\gamma$ by Lemma~\ref{selfmeasure}. Relative compactness of
the orbit gives $W_2(q_t,\gamma)\to0$, proving the first assertion of
Theorem~\ref{s2:gaussian}.

\begin{remark}\label{rise}
For every $\eps>0$, the distance $W_2(q_t,\gamma)$ may increase
initially, even for $\gamma=\mathcal N(0,1)$ and a positive, analytic
initial density. We first construct a two-point measure with this
property. We choose its atoms to be the conditional means on two adjacent
intervals. A small displacement of one atom will then suffice,
provided the velocity at that atom is nonzero.

Write $X_r$ for the quantile function of a probability measure $r$
on the line. Since $\Phi_t$ is increasing, $X_{q_t}=\Phi_t\circ X_{q_0}$
almost everywhere. By the quantile formula for $W_2$
\cite[Proposition~2.17]{santam} and differentiability in $L^2(0,1)$,
\begin{align}
 \left.\frac12\frac{\mathrm d}{\mathrm dt}\right|_{t=0}W_2^2(q_t,\gamma)
 &=\left.\frac12\frac{\mathrm d}{\mathrm dt}\right|_{t=0}
                \|X_{q_t}-X_\gamma\|_2^2\notag\\
 &=\int_0^1(X_{q_0}-X_\gamma)V_{q_0,\gamma}(X_{q_0})\dd u .
\end{align}
For $Y\sim\gamma$ and $z>0$, put
\begin{equation}
 w=\PP(Y>z),\qquad A=\E[Y\mid Y\le z],\qquad B=\E[Y\mid Y>z],
 \qquad R=B-A .
\end{equation}
Take $q_a=(1-w)\delta_A+w\delta_a$ with $a>A$. The integral over
$(0,1-w)$ vanishes by the choice of $A$, so
\begin{equation}
 \int_0^1(X_{q_a}-X_\gamma)V_{q_a,\gamma}(X_{q_a})\dd u
 =V_{q_a,\gamma}(a)\int_{1-w}^1(a-X_\gamma(u))\dd u
 =w(a-B)V_{q_a,\gamma}(a).
\end{equation}
By \eqref{rowL2}, $a\mapsto V_{q_a,\gamma}(a)$ is continuous, since
the interval $(1-w,1)$ has fixed positive length. It suffices to
show that $V_{q_B,\gamma}(B)\ne0$ for all sufficiently large $z$.

Let $s=\PP(X'=B\mid X=B)$ for the self plan of $q_B$ and
$\ell(y)=\PP(X=B\mid Y=y)$ for the cross plan. By \eqref{gibbs},
\begin{align}
 \frac{ws(1-2w+ws)}{w^2(1-s)^2}
 &=e^{R^2/\eps},&
 \ell(y)&=\frac{1}{1+e^{-\alpha-Ry/\eps}},\qquad \E\ell(Y)=w .
\end{align}
Indeed, the product of the two diagonal masses divided by the
product of the two off-diagonal masses eliminates both potentials.
For the cross plan, the ratio of the two conditional probabilities
eliminates the second potential and $\alpha$ is a constant. Hence,
\begin{equation}
 V_{q_B,\gamma}(B)=m-(A+Rs),\qquad m=\frac{\E[Y\ell(Y)]}{w}.
\end{equation}
Writing $\phi$ for the standard Gaussian density, we have
\begin{align}
 w&=\frac{\phi(z)}z-\int_z^\infty\frac{\phi(y)}{y^2}\dd y
   =\frac{\phi(z)}z\big(1+O(z^{-2})\big),\\
 B&=\frac{\phi(z)}w,\qquad A=-wR,\qquad
 R=\frac{B}{1-w}=z+O(z^{-1}).
\end{align}

Suppose first that $0<\eps<2$. The self plan satisfies
\begin{equation}
 B-(A+Rs)=R(1-s)\le Rw^{-1/2}e^{-R^2/(2\eps)}=o(z^{-1}).
\end{equation}
For the cross plan, put $h=\eps/R$. Since $|\ell'|\le 1/(4h)$,
we have $1-\ell(z+u)+\ell(z-u)\ge1/2$ for $0\le u\le h$.
Using $\E\ell(Y)=w$ and restricting a nonnegative integrand to
$|Y-z|\le h$, we obtain
\begin{align}
 w(B-m)
 &=\E\big[(Y-z)(\ind_{\{Y>z\}}-\ell(Y))\big]\notag\\
 &\ge\phi(z+h)\int_0^h u\big(1-\ell(z+u)+\ell(z-u)\big)\dd u\notag\\
 &\ge\tfrac14 h^2\phi(z+h)\ge c_\eps w/z,
\end{align}
where the last inequality follows from $\phi(z+h)/\phi(z)\to e^{-\eps}$.
Thus, $V_{q_B,\gamma}(B)<0$ for large $z$.

Suppose now that $\eps\ge2$. Since $R^2=z^2+O(1)$,
\begin{equation}
 s\le\frac{w e^{R^2/\eps}}{1-2w}=O(z^{-1}),\qquad
 \frac{A+Rs}{R}=s-w\longrightarrow0 .
\end{equation}
To estimate $m$, set $D=w\exp(RY/\eps-R^2/(2\eps^2))$. Then
$\ell(Y)=cD/(1+cD)$ for some $c>0$, and
\begin{equation}
 \E D=w,\qquad \frac{\E D^2}w=w e^{R^2/\eps^2}=o(1),\qquad
 \E\frac{2D}{1+2D}\ge2w-4\E D^2>w
\end{equation}
for large $z$. Since $\E\ell(Y)=w$, we have $c<2$ and $\E[\ell(Y)^2]\le4\E D^2=o(w)$.
Gaussian integration by parts now gives
\begin{equation}
 \frac mR=\frac{\E\ell'(Y)}{wR}
 =\frac1\eps\left(1-\frac{\E[\ell(Y)^2]}w\right)
 \longrightarrow\frac1\eps .
\end{equation}
In this case $V_{q_B,\gamma}(B)>0$ for large $z$.

Fix such a $z$ and take $a$ sufficiently close to $B$, with $a<B$
in the first case and $a>B$ in the second. For
$q^\delta=q_a*\mathcal N(0,\delta^2)$, the quantile formula and
\eqref{rowL2} give
\begin{align}
 \|X_{q^\delta}-X_{q_a}\|_2
 &=W_2(q^\delta,q_a)\le\delta,\\
 \|V_{q^\delta,\gamma}(X_{q^\delta})-V_{q_a,\gamma}(X_{q_a})\|_2
 &\longrightarrow0 .
\end{align}
Consequently, the initial derivative of $\tfrac12W_2^2(q_t,\gamma)$
for $q_0=q^\delta$ converges to $w(a-B)V_{q_a,\gamma}(a)>0$ as
$\delta\downarrow0$. This proves the assertion.
\end{remark}

\subsection{The time integral of the Sinkhorn divergence}\label{sec:gentropy}
By \eqref{gpoint}, it suffices to estimate the time integral of
$\mathcal D(q_t)$. Since $t\mapsto X_t$ is $C^1$ with values in
$L^2$, \eqref{gsquares} gives
\begin{equation}\label{gdt}
 \mathcal D(q_t)=\tr\Sigma-\E|X_t|^2
             -\frac12\frac{\mathrm d}{\mathrm dt}\sum_i a_i\E X_{t,i}^2.
\end{equation}
The last term can be integrated directly. To integrate the difference
of the second moments, we return to the formula for the divergence
of the velocity.

\subsubsection{Differentiation along the flow}
For this calculation we can take any centered target $p$ as in
Theorem~\ref{s2:well}, with $\Cov(p)=\Sigma$. Suppose that
$\KL(q_0\mid\gamma)<\infty$. We use the negative of the differential
entropy in Lemma~\ref{select} and set
\begin{equation}
 H(q)=\int_{\R^d}q(x)\log q(x)\dd x,\qquad V_t=V_{q_t,p}.
\end{equation}
By the change of variables formula and \eqref{jac}, for $q_0$-almost
every $x$,
\begin{equation}
 \log q_T(\Phi_T(x))=\log q_0(x)
                      -\int_0^T\Div V_t(\Phi_t(x))\dd t.
\end{equation}
We have $\log q_0\in L^1(q_0)$, since both $\log(q_0/\gamma)$ and
$\log\gamma$ belong to this space. Taking $(X_t,Y)\sim\pi_{q_t,p}$
and $(X_t,X_t')\sim\pi_{q_t,q_t}$, we have by \eqref{rowcov}
\begin{align}
 \eps\int|\Div V_t|\dd q_t
 &\le \E\big[\tr\Cov(Y\mid X_t)+\tr\Cov(X_t'\mid X_t)\big]\notag\\
 &\le \tr\Sigma+\E|X_t|^2 .
\end{align}
The right-hand side is bounded in time by Theorem~\ref{s2:well}.
Consequently, $\log q_T\in L^1(q_T)$ and, by Fubini,
\begin{equation}\label{ent-flow}
 H(q_T)-H(q_0)=-\int_0^T\int\Div V_t\dd q_t\dd t .
\end{equation}

On the other hand, subtracting the two conditional variances gives
\begin{align}
 \eps\int\Div V_t\dd q_t
 &=\tr\Sigma-\int|B_{q_t,p}|^2\dd q_t
                   -\E|X_t|^2+\int|B_{q_t,q_t}|^2\dd q_t\nonumber\\
 &=\tr\Sigma-\E|X_t|^2
     -\int(B_{q_t,p}+B_{q_t,q_t})\cdot V_t\dd q_t\nonumber\\
 &=\tr\Sigma-\E|X_t|^2
     -\frac{\mathrm d}{\mathrm dt}\left(A(q_t,p)+\tfrac12A(q_t,q_t)\right).
 \label{div}
\end{align}
In the last equality we used the derivatives computed in
Subsection~\ref{sec:gradient-labels}. It follows from
\eqref{ent-flow} and \eqref{div} that
\begin{equation}\label{second}
 \eps\big(H(q_T)-H(q_0)\big)
 =\int_0^T(\E|X_t|^2-\tr\Sigma)\dd t
   +\left[A(q_t,p)+\tfrac12 A(q_t,q_t)\right]_{t=0}^{t=T}.
\end{equation}

\subsubsection{Proof of the time integral bound}\label{sec:intgauss}
We return to $p=\gamma$. By \eqref{ent-flow} and the second
moment bound, $\KL(q_T\mid\gamma)<\infty$ for every $T\ge0$.
Set
\begin{equation}\label{ent-functional}
 \mathcal F(q)=\eps H(q)+\frac12\sum_i a_i\int x_i^2\dd q(x)
                            -A(q,\gamma)-\tfrac12 A(q,q).
\end{equation}
Integrating \eqref{gdt} and substituting \eqref{second}, we obtain
\begin{align}
 \int_0^T\mathcal D(q_t)\dd t
 &=\int_0^T(\tr\Sigma-\E|X_t|^2)\dd t
       -\frac12\sum_i a_i\big(\E X_{T,i}^2-\E X_{0,i}^2\big)\nonumber\\
 &=\mathcal F(q_0)-\mathcal F(q_T).\label{law}
\end{align}

We claim that for any $q\in\Ptwo$ with
$\KL(q\mid\gamma)<\infty$,
\begin{equation}\label{coercive}
 \tfrac\eps2\KL(q\mid\gamma)
 \le\mathcal F(q)-\mathcal F(\gamma)
 \le(\eps+\rho_*\beta_*)\KL(q\mid\gamma).
\end{equation}
Indeed, by \eqref{HR} and the definition of $\ell_q$,
\begin{align}
 A(q,\gamma)-A(\gamma,\gamma)
 &=\int f_\gamma\dd(q-\gamma)-\eps\mathcal H(q,\gamma),\\
 \tfrac12\big(A(q,q)-A(\gamma,\gamma)\big)
 &=\int f_\gamma\dd(q-\gamma)+\eps\ell_q.
\end{align}
Since $a_i-2\rho_i=\eps/\beta_i$, it follows that
\begin{align}
 \mathcal F(q)-\mathcal F(\gamma)
 &=\eps\big(H(q)-H(\gamma)\big)
       +\frac\eps2\sum_i\frac1{\beta_i}\int x_i^2\dd(q-\gamma)(x)
       +\eps\big(\mathcal H(q,\gamma)-\ell_q\big)\nonumber\\
 &=\eps\big(\KL(q\mid\gamma)+\mathcal H(q,\gamma)-\ell_q\big).
 \label{func-split}
\end{align}
Taking $r=q$ in \eqref{HR} gives
$2\ell_q=\KL(q\mid\gamma)-\mathcal H(q,q)\le\KL(q\mid\gamma)$.
In the other direction, Jensen's inequality and \eqref{mass-b} give
\begin{equation}
 -\ell_q\le\log\int e^{(f_\gamma-f_q)/\eps}\dd q
 =\log b_q(\R^d)\le0 .
\end{equation}

It remains to bound $\mathcal H(q,\gamma)$ from above. Let $(X,W)$
be an optimal coupling for $W_2(q,\gamma)$ and, conditionally on
$(X,W)$, draw $Y$ from $P(W,\cdot)$. Then $Y$ has law $\gamma$,
so we can use the law of $(X,Y)$ as a competitor in \eqref{HR}.
By convexity of relative entropy and the formula for the relative
entropy of two translates of a Gaussian,
\begin{align}
 \mathcal H(q,\gamma)
 &\le\E\KL\big(\E[P(W,\cdot)\mid X]\mid P(X,\cdot)\big)\notag\\
 &\le\E\KL\big(P(W,\cdot)\mid P(X,\cdot)\big)\notag\\
 &=\frac1{2\eps}\E\big|\Gamma^{1/2}(W-X)\big|^2
 \le\frac{\rho_*}{2\eps}W_2^2(q,\gamma)
 \le\frac{\rho_*\beta_*}\eps\KL(q\mid\gamma).
\end{align}
For the last step, put $\widetilde q=(\Sigma^{-1/2})_\#q$ and
$\gamma_d=\mathcal N(0,I_d)$. Talagrand's transport inequality
for the standard Gaussian~\cite{tal} gives
\begin{equation}
 W_2^2(q,\gamma)\le\beta_*W_2^2(\widetilde q,\gamma_d)
 \le2\beta_*\KL(\widetilde q\mid\gamma_d)=2\beta_*\KL(q\mid\gamma).
\end{equation}
This proves \eqref{coercive}.

Consequently, by \eqref{gpoint}, \eqref{law}, and \eqref{coercive},
\begin{align}
 \int_0^T S_\eps(q_t,\gamma)\dd t
 &\le\frac{\beta_*}\eps\int_0^T\mathcal D(q_t)\dd t
 =\frac{\beta_*}\eps\big(\mathcal F(q_0)-\mathcal F(q_T)\big)\notag\\
 &\le\frac{\beta_*}\eps(\eps+\rho_*\beta_*)\KL(q_0\mid\gamma).
\end{align}
Letting $T\to\infty$ proves the integral bound in \eqref{s2:int}.
The second assertion of \eqref{s2:int} follows by monotonicity, since
\begin{equation}
 0\le\tfrac t2S_\eps(q_t,\gamma)
 \le\int_{t/2}^t S_\eps(q_s,\gamma)\dd s\longrightarrow0 .
\end{equation}

\subsection{The sharp uniform rate in Wasserstein distance}\label{sec:wrate}
The estimate \eqref{s2:int} gives a uniform bound of order $1/t$ for
the divergence on each sublevel set of the relative entropy.
We first quantify the loss in the rate of decay in
passing from the Sinkhorn divergence to $W_2$. We then
construct initial densities for which this loss is attained.

\subsubsection{An estimate by Fourier inversion}
We use a smoothing argument as in the proof of
\cite[Theorem~2]{nguyen}. Here, the Gaussian convolution controlled
by the divergence is that of the self factors. We must first recover
an estimate on the Fourier transforms of the measures themselves.

\begin{lemma}\label{inverse-gauss}
Fix $b>0$ and $B<\infty$. There is a constant $C$ depending only on
$d,\eps,b,B$ such that if $\int e^{b|x|^2}\dd(q+p)(x)\le B$, then
for every $R\ge1$,
\begin{equation}\label{fourier}
 W_2^2(q,p)\le \frac C{R^2}+Ce^{CR^2}\sqrt{S_\eps(q,p)} .
\end{equation}
\end{lemma}

\begin{proof}
We use the convention $\widehat q(\xi)=\int e^{-ix\cdot\xi}\dd q(x)$.
The two self factors have uniformly bounded mass. Indeed, if
$Q_n=n+[0,1)^d$ for $n\in\mathbb Z^d$, then
\begin{equation}
 e^{-d/(2\eps)}\sigma_q(Q_n)^2
 \le\iint_{Q_n\times Q_n}K(x,y)\dd\sigma_q(x)\dd\sigma_q(y)
 =\pi_{q,q}(Q_n\times Q_n)\le q(Q_n).
\end{equation}
Consequently,
\begin{equation}
 \sigma_q(Q_n)\le e^{d/(4\eps)}q(Q_n)^{1/2}
 \le e^{d/(4\eps)}\sqrt B\,e^{-b(|n|-\sqrt d)_+^2/2},
\end{equation}
and similarly for $p$. Put $\tau=\sigma_q-\sigma_p$. Writing
$K(x)=e^{-|x|^2/(2\eps)}$ for the convolution kernel, we have
$\widehat K(\xi)=(2\pi\eps)^{d/2}e^{-\eps|\xi|^2/2}$. Hence, by
\eqref{lower} and \eqref{selfnorm},
\begin{equation}\label{fourier-energy}
 \frac1{(2\pi)^d}\int\widehat K(\xi)|\widehat\tau(\xi)|^2\dd\xi
 =\iint K(x-y)\dd\tau(x)\dd\tau(y)
 \le\frac2\eps S_\eps(q,p).
\end{equation}
By the marginal identities,
\begin{align}
 q-p&=(K*\tau)\sigma_q+(K*\sigma_p)\tau,\\
 \widehat q(\xi)-\widehat p(\xi)
 &=\frac1{(2\pi)^d}\int\widehat K(u)\big(
 \widehat\tau(u)\widehat\sigma_q(\xi-u)
 +\widehat\sigma_p(u)\widehat\tau(\xi-u)\big)\dd u .
\end{align}
The first term is bounded by $C\sqrt{S_\eps(q,p)}$ by
Cauchy--Schwarz and \eqref{fourier-energy}. For the second, changing
variables $v=\xi-u$ and completing the square, we obtain
\begin{align}
 \int e^{-\eps|\xi-v|^2/2}|\widehat\tau(v)|\dd v
 &\le\left(\int e^{-\eps|v|^2/2}|\widehat\tau(v)|^2\dd v\right)^{1/2}
 \left(\int e^{-\eps|\xi-v|^2+\eps|v|^2/2}\dd v\right)^{1/2}\notag\\
 &\le C\sqrt{S_\eps(q,p)}\,e^{\eps|\xi|^2/2}
 \left(\int e^{-\eps|v-2\xi|^2/2}\dd v\right)^{1/2}.
\end{align}
Consequently,
\begin{equation}\label{fourier-cut}
 \sup_{|\xi|\le R}|\widehat q(\xi)-\widehat p(\xi)|
 \le C e^{\eps R^2/2}\sqrt{S_\eps(q,p)} .
\end{equation}

Let $\chi$ be a Schwartz probability density with $\widehat\chi$
supported in $\overline B_1$. For instance, take the squared modulus
of the inverse Fourier transform of a nonzero function in
$C_c^\infty(B_{1/2})$ and normalize its integral to one. Put
\begin{equation}
 \chi_R(x)=R^d\chi(Rx),\qquad q_R=\chi_R*q,\qquad p_R=\chi_R*p .
\end{equation}
Adding independent noise of law $\chi_R$ and using Fourier inversion,
respectively, gives
\begin{align}
 W_2^2(q,q_R)+W_2^2(p,p_R)
 &\le\frac2{R^2}\int|x|^2\chi(x)\dd x,\\
 \|q_R-p_R\|_\infty
 &\le\frac1{(2\pi)^d}\int_{|\xi|\le R}
       |\widehat q(\xi)-\widehat p(\xi)|\dd\xi
 \le CR^d e^{\eps R^2/2}\sqrt{S_\eps(q,p)} .
\end{align}
Couple the common part $\min(q_R,p_R)$ identically and the two
remainders independently after normalization. Since
$|x-y|^2\le2|x|^2+2|y|^2$, this gives
\begin{align}
 W_2^2(q_R,p_R)
 &\le2\int|x|^2|q_R(x)-p_R(x)|\dd x\notag\\
 &\le CR^{d+2}\|q_R-p_R\|_\infty
           +\frac2{R^2}\int|x|^4\dd(q_R+p_R)(x)\notag\\
 &\le CR^{2d+2}e^{\eps R^2/2}\sqrt{S_\eps(q,p)}+\frac C{R^2}.
\end{align}
In the second line we split the integral at $|x|=R$ and in the third
used the uniform fourth moment bound. The triangle inequality now
gives \eqref{fourier}.
\end{proof}

\subsubsection{The upper bound under an entropy constraint}\label{sec:upper}
Suppose that $\KL(q_0\mid\gamma)\le M$. This hypothesis gives a
uniform bound on the second moment of $q_0$, since for $0<b<1/(2\beta_*)$
\begin{equation}
 b\E|X_0|^2\le M+\log\int e^{b|x|^2}\dd\gamma(x).
\end{equation}
It need not give a Gaussian moment. We therefore apply
Lemma~\ref{inverse-gauss} to the law $r_t$ of the integral in
\eqref{duhamel}. By \eqref{moment:integral} and the coupling of $X_t$ with
$X_t-e^{-t}X_0$, we have, for some
$b'>0$ depending only on $\eps,\gamma$,
\begin{equation}
 r_t=\mathcal L(X_t-e^{-t}X_0),\qquad
 \sup_{t\ge0}\int e^{b'|x|^2}\dd r_t(x)\le C,\qquad
 W_2(q_t,r_t)\le e^{-t}\|X_0\|_2 .
\end{equation}
In particular, $q_t$ and $r_t$ have uniformly bounded second moments,
with constants independent of $q_0$ in the given sublevel set.
By \eqref{Acont}, monotonicity, and \eqref{s2:int}, for $t\ge2$,
\begin{align}
 S_\eps(r_t,\gamma)
 &\le S_\eps(q_t,\gamma)+C W_2(q_t,r_t)\notag\\
 &\le\frac1t\int_0^t S_\eps(q_s,\gamma)\dd s+Ce^{-t}\le C/t .
\end{align}
Substituting in \eqref{fourier}, we deduce
\begin{equation}
 W_2^2(q_t,\gamma)
 \le 2W_2^2(q_t,r_t)+2W_2^2(r_t,\gamma)
 \le Ce^{-2t}+\frac C{R^2}+\frac{Ce^{CR^2}}{\sqrt t}.
\end{equation}
For $t$ sufficiently large choose $R^2=(4C)^{-1}\log t$, where $C$
is the constant in the exponent. The last two terms are then bounded
by $C'((\log t)^{-1}+t^{-1/4})$. Increasing the constant to cover
the remaining bounded interval of times proves \eqref{s2:rate}.

\subsubsection{An oscillatory perturbation of the self plan}\label{sec:perturb}
We now take $\gamma=\mathcal N(0,I_d)$ and write $\rho$ for the
common value of the $\rho_i$. The dissipation identity \eqref{diss}
gives
\begin{equation}\label{travel}
 W_2^2(q_t,q_0)\le\E|X_t-X_0|^2
 \le t\int_0^t\E|\dot X_s|^2\dd s
 =t\big(S_\eps(q_0,p)-S_\eps(q_t,p)\big)\le tS_\eps(q_0,p).
\end{equation}
Thus, to keep $q_t$ away from $\gamma$ up to time $T$ it suffices
to find $q_0$ for which $TS_\eps(q_0,\gamma)$ is small compared
to $W_2^2(q_0,\gamma)$. The estimate \eqref{fourier-cut} suggests
putting the discrepancy at high frequencies. We perturb a factor of
the self plan, so that we can compute its contribution to the energy
exactly.

Let $u$ be a positive function with $9/10\le u\le11/10$, and write
$Pu(x)=\int u(y)\dd P(x,\cdot)(y)$. Set
\begin{equation}\label{osc-density}
 v=\frac{u}{\langle u,Pu\rangle_{L^2(\gamma)}^{1/2}},\qquad
 F=v\,Pv,\qquad q=F\gamma .
\end{equation}
Then $\int F\dd\gamma=1$ and $1/2\le F\le2$. We claim that
\begin{equation}\label{osc-energy}
 S_\eps(q,\gamma)\le C\big(\|Pv-1\|_\infty+\|PF-1\|_\infty\big),
\end{equation}
where $C$ depends only on $d,\eps$.

Indeed, put $Q(\mathrm dx,\mathrm dy)=\gamma(\mathrm dx)P(x,\mathrm dy)$ and denote the
density of $Q$ with respect to $\gamma\otimes\gamma$ by $k_\gamma$.
The probability $v(x)v(y)Q(\mathrm dx,\mathrm dy)$ has both marginals equal
to $q$, and
\begin{align}
 \frac{\dd(v(x)v(y)Q)}{\dd(q\otimes q)}(x,y)
 &=\frac{k_\gamma(x,y)}{Pv(x)Pv(y)}\notag\\
 &=\exp\left(\frac{x\cdot y-f_\gamma(x)-f_\gamma(y)}\eps
                     -\log Pv(x)-\log Pv(y)\right).
\end{align}
Hence, $\pi_{q,q}=v(x)v(y)Q$ by \eqref{optimality}, with
$f_q=f_\gamma+\eps\log Pv$. For the cross plan use \eqref{HR}
and \eqref{split}, interchanging the two coordinates by symmetry of $Q$,
to obtain
\begin{equation}\label{osccross}
 S_\eps(q,\gamma)/\eps
 =\inf_{\pi\in\Pi(\gamma,q)}\KL(\pi\mid\pi_0)+\int\log Pv\dd q,
 \qquad \dd\pi_0(x,y)=F(y)\dd Q(x,y).
\end{equation}
The second marginal of $\pi_0$ is $q$, but its first marginal is
$(PF)\gamma$. Put $\delta=\|PF-1\|_\infty$. If $\delta=0$, the
infimum vanishes. Otherwise, set
\begin{equation}
 \omega=\frac{1+\delta-PF}{\delta},\qquad
 \pi=\frac{\pi_0+\delta(\omega\gamma)\otimes q}{1+\delta}.
\end{equation}
Since $0\le \omega\le2$, $\int \omega\dd\gamma=1$, and $PF+\delta \omega=1+\delta$,
we have $\pi\in\Pi(\gamma,q)$. By convexity of relative entropy,
\begin{align}
 \KL(\pi\mid\pi_0)
 &\le\frac{\delta}{1+\delta}\KL\big((\omega\gamma)\otimes q\mid\pi_0\big)\notag\\
 &=\frac{\delta}{1+\delta}
   \iint\log\frac{\omega(x)}{k_\gamma(x,y)}\,\omega(x)F(y)\dd\gamma(x)\dd\gamma(y)\notag\\
 &\le C\delta\iint(1+|x|^2+|y|^2)\dd\gamma(x)\dd\gamma(y)\le C'\delta ,
\end{align}
where the penultimate inequality follows from \eqref{gausskernel}.
Since $\log Pv\le Pv-1$, this proves \eqref{osc-energy}.

\subsubsection{Sharpness of the upper bound in Theorem~\ref{s2:gaussian}}\label{sec:lower}
In \eqref{osc-density} take
\begin{equation}
 u(x)=1+a\cos(\nu x_1),\qquad 0<a\le1/10,\qquad \nu\ge1.
\end{equation}
Since $P(x,\cdot)=\mathcal N(\rho x,(1-\rho^2)I_d)$, we have
\begin{align}
 Pu(x)&=1+a e^{-(1-\rho^2)\nu^2/2}\cos(\rho\nu x_1),\\
 |\langle u,Pu\rangle_{L^2(\gamma)}-1|
 &\le \|u\|_\infty\|Pu-1\|_\infty+\left|\int(u-1)\dd\gamma\right|\notag\\
 &\le 2a e^{-(1-\rho^2)\nu^2/2}+a e^{-\nu^2/2}.
\end{align}
It follows from $F=uPu/\langle u,Pu\rangle_{L^2(\gamma)}$ and
$\|PF-Pu\|_\infty\le\|F-u\|_\infty$ that, with $\kappa=(1-\rho^2)/2$,
\begin{equation}\label{osc-est}
 \|Pv-1\|_\infty+\|F-u\|_\infty+\|PF-1\|_\infty
 \le Ca e^{-\kappa\nu^2}.
\end{equation}
Take $q_0=F\gamma$. This is a positive, analytic density with
$1/2\le q_0/\gamma\le2$. Moreover,
\begin{equation}
 \KL(q_0\mid\gamma)\le\int F(F-1)\dd\gamma
 =\int(F-1)^2\dd\gamma\le Ca^2 .
\end{equation}
Given $M>0$, fix $a>0$ sufficiently small that the right-hand side
is at most $M$, independently of $\nu$.

The function $\nu^{-1}\cos(\nu x_1)$ is $1$-Lipschitz. Thus, for large $\nu$,
\begin{align}
 W_2(q_0,\gamma)
 &\ge\frac1\nu\int\cos(\nu x_1)(F(x)-1)\dd\gamma(x)\nonumber\\
 &\ge\frac a\nu\int\cos^2(\nu x_1)\dd\gamma(x)
                        -\frac1\nu\|F-u\|_\infty\nonumber\\
 &\ge\frac a\nu\left(\frac{1+e^{-2\nu^2}}2-Ce^{-\kappa\nu^2}\right)
 \ge\frac a{3\nu}.\label{osc-test}
\end{align}
By \eqref{osc-energy} and \eqref{osc-est},
$S_\eps(q_0,\gamma)\le C^2 a e^{-\kappa\nu^2}$.

We have fixed $a$ in terms of $M,\eps,d$. Let \eqref{osc-test}
hold for $\nu\ge\nu_*$ and choose $B$ so large that
\begin{equation}
 B\ge\nu_*,\qquad B^2\ge2/\kappa,\qquad
 C\nu e^{-\kappa\nu^2/4}\le\tfrac16\sqrt a\quad(\nu\ge B).
\end{equation}
Given $T\ge2$, take $\nu=B\sqrt{1+\log T}$. Since $\nu\ge B$ and
$T\le e^{\nu^2/B^2}$, we obtain from \eqref{travel}, for $0\le t\le T$,
\begin{align}
 W_2(q_t,\gamma)
 &\ge W_2(q_0,\gamma)-\sqrt{T S_\eps(q_0,\gamma)}\notag\\
 &\ge\frac a{3\nu}-C\sqrt a\,e^{-(\kappa-B^{-2})\nu^2/2}\notag\\
 &\ge\frac a{3\nu}-C\sqrt a\,e^{-\kappa\nu^2/4}
 \ge\frac a{6B\sqrt{1+\log T}} .
\end{align}
This completes the proof of Theorem~\ref{s2:gaussian}.\qed

Observe that the initial distance itself is of order $\nu^{-1}$.
Indeed, since $q_0\le2\gamma$, \eqref{fourier} with $R=c\nu$ gives
\begin{equation}
 W_2^2(q_0,\gamma)\le\frac C{c^2\nu^2}
        +C\sqrt a\,e^{(Cc^2-\kappa/2)\nu^2}\le\frac{C'}{\nu^2}
\end{equation}
for small fixed $c>0$ and large $\nu$.

\subsection{A lower bound on the time needed for approximation}\label{sec:dim-delay}
In the preceding example the error detected by our Lipschitz test
is of order $a/\nu$. To keep this error bounded away from zero as
$\nu\to\infty$, we add the contributions of many coordinates.
There is an additional constraint in Proposition~\ref{s2:delay}.
To bound the second derivative of the logarithm of the density we
take $a=a_0\nu^{-2}$. For $d$ coordinates with frequencies
comparable to $\nu$, the sum of the tests divided by $\sqrt d$
is still $1$-Lipschitz. The error it detects is of order
\begin{equation}
 \frac1{\sqrt d}\,d\,\frac{a_0}{\nu^3}
 =\frac{a_0\sqrt d}{\nu^3}.
\end{equation}
Thus, we take $\nu$ of order $d^{1/6}$. Since the divergence in
each coordinate is exponentially small in $\nu^2$, this explains
the exponent $1/3$ in the lower bound on the time. To choose the
factors independently of $d$, we will take $\nu_i=\nu_0 i^{1/6}$
and use only the last half of the coordinates in the test. We
first correct the perturbation so as to preserve the variance.

\subsubsection{The variance and curvature of the factors}
Take $\gamma=\mathcal N(0,1)$. In \eqref{osc-density} put
\begin{equation}
 a=a_0\nu^{-2},\qquad u_b(x)=1+a\cos(\nu x)+b\cos x,
 \qquad F_b=\frac{u_bPu_b}{\langle u_b,Pu_b\rangle_{L^2(\gamma)}} ,
\end{equation}
where $0<a_0\le1/20$ and $|b|\le1/20$. Since $F_b$ is even,
$F_b\gamma$ has variance one if and only if
\begin{equation}
 \Psi(b)\coloneqq\int(x^2-1)u_b(x)Pu_b(x)\dd\gamma(x)=0.
\end{equation}
Using reversibility, the formula $P(x^2-1)=\rho^2(x^2-1)$, and the identity
\begin{equation}
 \int(x^2-1)\cos(tx)\dd\gamma(x)
 =-\left(\frac{\mathrm d^2}{\mathrm dt^2}+1\right)e^{-t^2/2}
 =-t^2e^{-t^2/2},
\end{equation}
we have
\begin{align}
 \Psi(0)
 &=-(1+\rho^2)a\nu^2e^{-\nu^2/2}
     +a^2e^{-(1-\rho^2)\nu^2/2}
      \int(x^2-1)\cos(\nu x)\cos(\rho\nu x)\dd\gamma(x),\\
 \Psi'(b)
 &=\int(x^2-1)\big(\cos(x)Pu_b(x)+u_b(x)P(\cos)(x)\big)\dd\gamma(x)\notag\\
 &=-(1+\rho^2)e^{-1/2}+O(a+|b|).
\end{align}
With $\kappa=(1-\rho^2)/2$ as above, we have
\begin{equation}
 \nu^2e^{-\nu^2/2}=e^{-\kappa\nu^2}\nu^2e^{-\rho^2\nu^2/2}
 \le C_\rho e^{-\kappa\nu^2},\qquad
 |\Psi(0)|\le Ca e^{-\kappa\nu^2}.
\end{equation}
On a fixed neighborhood of $0$ we have
$\Psi'\le-c<0$ for all large $\nu$. The intermediate value theorem
therefore gives a zero $b=b_\nu$ with
$|b_\nu|\le c^{-1}|\Psi(0)|\le Ca e^{-\kappa\nu^2}$.

With this choice write $p^{(\nu)}=F_{b_\nu}\gamma$. Both $u_{b_\nu}$
and $Pu_{b_\nu}$ are bounded below by $9/10$ and, for either
function $h$,
\begin{equation}
 \|h^{(j)}\|_\infty\le a\nu^j+|b_\nu|\quad(j=1,2),\qquad
 \|(\log h)''\|_\infty
 \le C\big(\|h''\|_\infty+\|h'\|_\infty^2\big)\le Ca_0.
\end{equation}
Consequently,
\begin{equation}
 \|(\log p^{(\nu)})''+1\|_\infty
 =\|(\log u_{b_\nu})''+(\log Pu_{b_\nu})''\|_\infty\le Ca_0 .
\end{equation}
Taking $Ca_0\le\min(1-m,L-1)$ gives the required bounds.
The densities are positive and analytic by the explicit formula for
$P$ applied to the two cosines.

The denominators in \eqref{osc-density} are bounded below uniformly
and $\|u_{b_\nu}-u_0\|_\infty+\|P(u_{b_\nu}-u_0)\|_\infty\le2|b_\nu|$.
Thus, the change in $v$ and $F$ is at most $C|b_\nu|$ in supremum norm.
By \eqref{osc-energy}--\eqref{osc-test}, for all sufficiently large $\nu$,
\begin{equation}\label{scalar-delay}
 \int\cos(\nu x)\dd(p^{(\nu)}-\gamma)(x)\ge\frac{a_0}{3\nu^2},
 \qquad
 S_\eps(p^{(\nu)},\gamma)\le Ca_0\nu^{-2}e^{-\kappa\nu^2}.
\end{equation}
Indeed, the integral on the left is $a(1+e^{-2\nu^2})/2+O(a e^{-\kappa\nu^2})$.

\subsubsection{Proof of Proposition~\ref{s2:delay}}
Fix $\nu_0$ sufficiently large that the preceding estimates hold
for $\nu\ge\nu_0$, and take
\begin{equation}
 \nu_i=\nu_0 i^{1/6},\qquad p_i=p^{(\nu_i)},\qquad
 P_d=\bigotimes_{i=1}^d p_i,\qquad \gamma_d=\mathcal N(0,I_d).
\end{equation}
Thus, the factors have been chosen independently of $d$.
For either $(q_0,p)=(P_d,\gamma_d)$ or $(\gamma_d,P_d)$, denote by
$q_{t,i}$ the solution on the line with the corresponding initial
and target marginals. We claim that the solution is the product of these flows.
Indeed, for $q=\bigotimes_i r_i$ and $p=\bigotimes_i s_i$, let
$\theta_i,\zeta_i$ be the potentials for $\pi_{r_i,s_i}$. Then
\begin{equation}
 \frac{\dd(\bigotimes_i\pi_{r_i,s_i})}{\dd(q\otimes p)}(x,y)
 =\prod_i\exp\left(\frac{x_i y_i-\theta_i(x_i)-\zeta_i(y_i)}\eps\right)
 =\exp\left(\frac{x\cdot y-\sum_i\theta_i(x_i)-\sum_i\zeta_i(y_i)}\eps\right).
\end{equation}
The two sums are integrable against the respective marginals.
Applying \eqref{optimality} to both plans and taking conditional
means, we obtain
\begin{equation}
 \pi_{q,p}=\bigotimes_i\pi_{r_i,s_i},\qquad
 \pi_{q,q}=\bigotimes_i\pi_{r_i,r_i},\qquad
 V_{q,p,i}(x)=V_{r_i,s_i}(x_i)\quad\text{for }q\text{-a.e. }x .
\end{equation}
Thus, independent one-dimensional characteristics solve the equation
in $\R^d$. By uniqueness in Theorem~\ref{s2:well},
\begin{equation}
 q_t=\bigotimes_{i=1}^d q_{t,i}.
\end{equation}
By symmetry of the divergence,
\eqref{travel}, and \eqref{scalar-delay}, in either case we have
\begin{equation}\label{onedtravel}
 W_2^2(q_{t,i},q_{0,i})\le Ct\nu_i^{-2}e^{-\kappa\nu_i^2}.
\end{equation}

Put $j=\lceil d/2\rceil$ and
\begin{equation}
 U_d(x)=\frac1{\sqrt d}\sum_{i=j}^d
           \frac{\cos(\nu_i x_i)-e^{-\nu_i^2/2}}{\nu_i}.
\end{equation}
Then $|\nabla U_d|^2=d^{-1}\sum_{i=j}^d\sin^2(\nu_i x_i)\le1$,
$\int U_d\dd\gamma_d=0$, and by \eqref{scalar-delay},
\begin{align}
 \int U_d\dd P_d
 &\ge\frac{a_0}{3\sqrt d}\sum_{i=j}^d\nu_i^{-3}
 =\frac{a_0}{3\nu_0^3\sqrt d}\sum_{i=j}^d i^{-1/2}
 \ge\frac{a_0}{6\nu_0^3}.
\end{align}
Fix $0<r<1/4$ so that the last expression is at least $4r$.
The use of the last half of the coordinates ensures that
$\nu_i^2\ge\nu_0^2(d/2)^{1/3}$ in the sum. Since
$\nu_i^{-1}\cos(\nu_i x_i)$ is $1$-Lipschitz, \eqref{onedtravel} gives
\begin{align}
 \left|\int U_d\dd(q_t-q_0)\right|
 &\le\frac1{\sqrt d}\sum_{i=j}^d W_2(q_{t,i},q_{0,i})\notag\\
 &\le C\sqrt{dt}\exp\left(-\tfrac\kappa2\nu_0^2(d/2)^{1/3}\right)
 \le r/2
\end{align}
for $0\le t\le e^{c d^{1/3}}$, provided $c>0$ is sufficiently
small and $d$ is sufficiently large.

It remains to replace $U_d$ by a bounded test. Under either law
$\lambda=q_t,p$ the summands are independent, and the $i$th summand
has range of length $2/(\sqrt d\,\nu_i)$. By Hoeffding's
inequality~\cite[Theorem~2]{hoeff},
\begin{align}
 \lambda\left(\left|U_d-\int U_d\dd\lambda\right|\ge r/2\right)
 &\le 2\exp\left(-\frac{2(r/2)^2}
                        {4d^{-1}\sum_{i=j}^d\nu_i^{-2}}\right)
 \le2e^{-c'd^{1/3}} .
\end{align}
Here, we used $d^{-1}\sum_{i=j}^d\nu_i^{-2}\le\nu_j^{-2}$.
In the first case $\int U_d\dd q_t\ge7r/2$ and $\int U_d\dd p=0$.
In the second case $\int U_d\dd p\ge4r$ and
$|\int U_d\dd q_t|\le r/2$. Thus, writing $\lambda_+,\lambda_-$
for $q_t,p$ in the first case and $p,q_t$ in the second, we have
\begin{equation}
 \lambda_+(U_d<3r)+\lambda_-(U_d>r)\le4e^{-c'd^{1/3}}.
\end{equation}
Taking $A=\{U_d>2r\}$ proves the asserted total variation bound.
Finally, set
\begin{equation}
 \varphi_d(x)=\tfrac12\max\{0,\min\{U_d(x),1\}\}.
\end{equation}
We have $\|\varphi_d\|_\infty+\Lip(\varphi_d)\le1$, and in both cases
\begin{align}
 \int\varphi_d\dd(\lambda_+-\lambda_-)
 &\ge\tfrac{3r}2\lambda_+(U_d\ge3r)
                       -\tfrac r2-\tfrac12\lambda_-(U_d>r)\notag\\
 &\ge r-2e^{-c'd^{1/3}}\ge r/2
\end{align}
for all sufficiently large $d$. This proves Proposition~\ref{s2:delay}
with $\eta=r/2$ upon decreasing $c$ if necessary.\qed

For each fixed $d$, Theorem~\ref{s2:gaussian} gives convergence when
the target is $\gamma_d$. Proposition~\ref{s2:delay} shows that even
for the above initial densities no polynomial in $d$ bounds the time
needed to reach a fixed accuracy smaller than $\eta$ in the bounded
Lipschitz distance. For the reverse choice of initial and
target densities,
\begin{equation}
 W_2^2(q_t,P_d)=\sum_{i=1}^d W_2^2(q_{t,i},p_i).
\end{equation}
Indeed, projecting any coupling onto the coordinate pairs gives
the lower bound, and taking the product of optimal couplings gives
the upper bound. We do not know whether the flows on the line
starting from $\mathcal N(0,1)$ converge to the respective $p_i$.

\subsection{Consequences for non-Gaussian targets}\label{sec:gerror}
Let $p$ be a centered target as in Theorem~\ref{s2:well},
$\Sigma=\Cov(p)$ and $\gamma=\mathcal N(0,\Sigma)$.
We first use \eqref{second} to give a necessary condition for
failure of convergence. We then estimate the error in replacing
$\gamma$ by $p$ in Proposition~\ref{compare}.

\subsubsection{Failure of convergence and growth of the relative entropy}
Suppose $\KL(q_0\mid\gamma)<\infty$. If $W_2(q_t,p)$ does not
tend to zero, as in the examples of Section~\ref{sec:linear}, then
\begin{equation}\label{entropy-escape}
 H(q_T)\longrightarrow+\infty,\qquad
 \int_0^T\big(\tr\Cov(q_t)-\tr\Sigma\big)\dd t\longrightarrow+\infty .
\end{equation}
Since $\int\log\gamma\dd q_t$ is bounded, the first limit is
equivalent to $\KL(q_T\mid\gamma)\to\infty$. If it failed, we could choose $T_j\to\infty$
such that $H(q_{T_j})$ is bounded above. Passing to a subsequence,
we have $q_{T_j}\to s$ in $W_2$. By lower semicontinuity,
\begin{equation}
 \KL(s\mid\gamma)\le\liminf_{j\to\infty}
 \left(H(q_{T_j})-\int\log\gamma\dd q_{T_j}\right)<\infty .
\end{equation}
Thus, $s$ has a density, which would imply convergence to $p$ by
Subsection~\ref{sec:stationary-densities}.
For the second assertion use \eqref{second}, the boundedness of the
bracketed terms by \eqref{Acont}, and
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}\E X_t=\E[Y-X_t']=-\E X_t,\qquad
 \int_0^T\big(\E|X_t|^2-\tr\Cov(q_t)\big)\dd t
 =\tfrac12(1-e^{-2T})|\E X_0|^2 .
\end{equation}

\subsubsection{Comparison with the Gaussian of the same covariance}
For this comparison we assume in addition that $D^2U\preceq LI_d$,
so that $p$ satisfies \eqref{class} with $U\in C^2$. We will use the
estimates in Section~\ref{sec:normal} for the iteration starting from
a Gaussian. Let $q\in\Ptwo$ and work in an eigenbasis of $\Sigma$. Put
\begin{equation}
 \psi(y)=\nabla\log(p/\gamma)(y)=\Sigma^{-1}y-\nabla U(y),
 \qquad J_i=\int\psi_i^2\dd p,\qquad J=\sum_i J_i.
\end{equation}
Thus, $J$ is the relative Fisher information of $p$ with respect
to $\gamma$. Both $J$ and $\KL(p\mid\gamma)$ are finite, since
$\nabla U$ grows at most linearly and $U$ at most quadratically.
The terms involving the self plan are unchanged. In the cross plan
take $(X,Y)\sim\pi_{q,p}$, $g(Y)=\E[X\mid Y]$ and replace the second
square in \eqref{two-squares} by
\begin{equation}
 D_{c,i}=\E|L_i(Y)|^2,\qquad
 L_i(y)=\rho_i y_i-g_i(y)+\tfrac\eps2\psi_i(y).
\end{equation}
With $\mathcal D(q)$ still denoting the sum of the two squares over
$i$, we claim that
\begin{align}
 D_{s,i}+D_{c,i}
 &=\beta_i-\E X_i^2-a_i\E[X_i V_{q,p,i}(X)]+\tfrac{\eps^2}4J_i,
 \label{static}\\
 S_\eps(q,p)
 &\le\sum_i\left(\frac{\beta_i}\eps D_{s,i}
                  +\rho_i\left(D_{c,i}+\tfrac{\eps^2}4J_i\right)\right)
 \le\frac{\beta_*}\eps\mathcal D(q)+\tfrac{\eps^2}4 J .\label{point}
\end{align}
In particular, for a stationary $s$, summing \eqref{static} gives
\begin{equation}
 \mathcal D(s)=\tr\Sigma-\tr\Cov(s)+\tfrac{\eps^2}4J,\qquad
 s\in\mathcal W_\eps(p)\ \Longleftrightarrow\
              \mathcal D(s)\le\tfrac{\eps^2}4J.
\end{equation}

To prove \eqref{static}, observe that the integration by parts in
\eqref{gibp} now gives
\begin{align}
 \E X_i^2-\E g_i(Y)^2
 &=\eps\E[g_i(Y)\partial_iU(Y)]
 =\frac{\eps}{\beta_i}\E[X_iY_i]-\eps\E[g_i(Y)\psi_i(Y)],\\
 \E[Y_i\psi_i(Y)]&=\beta_i^{-1}\E Y_i^2-\E[Y_i\partial_i U(Y)]=0 .
\end{align}
The same cutoff argument applies since $\nabla U$ has at most
linear growth. This explains the correction in $L_i$, since
\begin{align}
 \E|L_i(Y)|^2
 &=\rho_i^2\beta_i-2\rho_i\E[X_iY_i]+\E g_i(Y)^2
             -\eps\E[g_i(Y)\psi_i(Y)]+\tfrac{\eps^2}4J_i\notag\\
 &=\rho_i^2\beta_i+\E X_i^2-a_i\E[X_iY_i]+\tfrac{\eps^2}4J_i .
\end{align}
Adding \eqref{self-square} proves \eqref{static}.

For \eqref{point}, use \eqref{HR} twice to obtain
\begin{align}
 S_\eps(q,p)/\eps
 &=\mathcal H(q,p)+\ell_q+\ell_p-\KL(p\mid\gamma)\notag\\
 &=\mathcal H(q,p)+\ell_q
              -\tfrac12\big(\mathcal H(p,p)+\KL(p\mid\gamma)\big)
 \le\mathcal H(q,p)+\ell_q.
\end{align}
In \eqref{cross-score}, differentiating the extra factor $p/\gamma$
in the density gives
\begin{equation}
 \eps\partial_{y_i}\log
 \frac{\dd\pi_{q,p}(\cdot\mid x)}{\dd P(x,\cdot)}(y)
 =\rho_i y_i-g_i(y)+\eps\psi_i(y)=L_i(y)+\tfrac\eps2\psi_i(y).
\end{equation}
Hence, \eqref{gaussLS} gives
\begin{equation}
 \eps\mathcal H(q,p)
 \le\tfrac12\sum_i\rho_i\E\big|L_i(Y)+\tfrac\eps2\psi_i(Y)\big|^2
 \le\sum_i\rho_i\big(D_{c,i}+\tfrac{\eps^2}4J_i\big).
\end{equation}
Combining this estimate with \eqref{self-entropy} proves \eqref{point}.

Finally, suppose $\KL(q_0\mid\gamma)<\infty$ and put
\begin{equation}
 \mathcal F_p(q)=\eps H(q)+\frac12\sum_i a_i\int x_i^2\dd q(x)
                            -A(q,p)-\tfrac12 A(q,q).
\end{equation}
Summing \eqref{static}, integrating in time, and using
\eqref{second}, we obtain
\begin{align}
 \int_0^T\mathcal D(q_t)\dd t
 &=\int_0^T(\tr\Sigma-\E|X_t|^2)\dd t
   -\frac12\sum_i a_i\big(\E X_{T,i}^2-\E X_{0,i}^2\big)
   +\frac{\eps^2}4JT\notag\\
 &=\mathcal F_p(q_0)-\mathcal F_p(q_T)+\frac{\eps^2}4JT .
\end{align}

\clearpage
\section{Lyapunov stability and failure of convergence to the target}\label{sec:linear}

Let $p\in\mathcal C_{m,L}$. By Theorem~\ref{s2:gaussian}, if $p$ is
Gaussian, then $W_2(q_t,p)\to0$ for every initial density $q_0\in\Ptwo$.
We now consider the weaker assertion that there exists $r>0$ such that
\begin{equation}
 q_0\ll\mathrm dx,\qquad W_2(q_0,p)<r
 \quad\Longrightarrow\quad \lim_{t\to\infty}W_2(q_t,p)=0 .
\end{equation}
As in Subsection~\ref{results:failure}, we call this property local
convergence to $p$. The restriction to initial densities is essential.
Indeed, if $q_0$ is supported on at most $N$ points, then so is $q_t$
for every $t\ge0$. On the other hand, given any $N+1$ pairwise disjoint
nonempty open balls, $p$ assigns positive mass to each of them.
Weak convergence to $p$ would require all of them to be charged
simultaneously for all sufficiently large times.

We first prove Theorem~\ref{s2:linear}. In particular, if $q_0$ is
close to $p$, then $q_t$ remains close to $p$ for all time.
To see how local convergence can nevertheless fail, suppose that
there is a finitely supported stationary measure $s$ close to $p$.
We would like to replace each atom of $s$ by a smooth density
supported on a small ball and keep most of the mass in these balls
for all time. A sufficient condition is \eqref{s2:strict}.
In Subsections~\ref{sec:force} and~\ref{sec:persistence} we prove
this assertion simultaneously for the flow and for the particles.

The remainder of the section is devoted to constructing $s$ and $p$.
In Subsection~\ref{sec:realization}, we prescribe the factors of both
plans and recover the target as a marginal. The construction requires
a cubature formula and a trigonometric polynomial on the same torus.
We construct them in Subsection~\ref{sec:fourier} and prove
Theorem~\ref{s2:near} and the density assertions of
Theorem~\ref{s2:dense} in Subsection~\ref{sec:conclude}. In
Subsection~\ref{sec:analytic}, we keep one analytic target fixed as
the initial densities approach it.

\subsection{Lyapunov stability and linearization at the target}\label{sec:tangent}

\subsubsection{Lyapunov stability}
Let $W_2(q_0^j,p)\to0$ and $t_j\ge0$. We claim that
$W_2(q_{t_j}^j,p)\to0$. Indeed, if $t_j\le T$, then by \eqref{stability},
\begin{equation}
 W_2(q_{t_j}^j,p)\le e^{T/(m\eps)}W_2(q_0^j,p)\longrightarrow0 .
\end{equation}
If $t_j\to\infty$, write $X^j$ for the corresponding characteristics.
By \eqref{duhamel}, for some $b>0$,
\begin{equation}
 \|e^{-t_j}X_0^j\|_2\longrightarrow0,\qquad
 \sup_j\E\exp\big(b|X^j_{t_j}-e^{-t_j}X^j_0|^2\big)<\infty .
\end{equation}
Thus, the laws $q^j_{t_j}$ are relatively compact in $W_2$. For
any limit $s$, passing to the corresponding subsequence, we have
by \eqref{Acont}, \eqref{lower}, and \eqref{diss},
\begin{equation}
 0\le S_\eps(s,p)=\lim_j S_\eps(q^j_{t_j},p)
 \le\lim_j S_\eps(q^j_0,p)=0 .
\end{equation}
Hence, $s=p$ by Lemma~\ref{selfmeasure}. Applying this argument to
subsequences proves the claim and hence
the first assertion of Theorem~\ref{s2:linear}.

\subsubsection{The conditional expectation operator}
Let $(X,Y)\sim\pi_{p,p}$ and set
\begin{equation}
 Pu(x)=\E[u(Y)\mid X=x],\qquad B(x)=\E[Y\mid X=x].
\end{equation}
We write $P(x,\cdot)$ for the conditional law of $Y$ given $X=x$.
By symmetry and the factorization in Lemma~\ref{selfmeasure},
$P$ is self-adjoint and nonnegative on $L^2(p)$. Indeed, for
bounded $u$, with $K=k*k$ as in that lemma,
\begin{equation}
 \langle u,Pu\rangle_{L^2(p)}
 =\iint K(x,y)u(x)u(y)\dd\sigma_p(x)\dd\sigma_p(y)
 =\|k*(u\sigma_p)\|_{L^2(\R^d)}^2 .
\end{equation}
The assertion follows by density since $P$ is a contraction.
We need a strict contraction on $L^2_0(p)$, the subspace of
mean-zero functions. By \eqref{tilt} and the conditional covariance
bound in the proof of Lemma~\ref{lip},
\begin{align}
 \eps\nabla Pu(x)&=\Cov(Y,u(Y)\mid X=x),\\
 |\eps\nabla Pu(x)|^2
 &\le\|\Cov(Y\mid X=x)\|_{\rm op}\Var(u(Y)\mid X=x)
 \le m^{-1}\big(P(u^2)(x)-(Pu(x))^2\big).
\end{align}
Integrating and applying the Brascamp--Lieb inequality
\cite[Theorem~4.1]{bl} to $Pu$ (see also \cite[Proposition~10.1(b)]{sw}),
we obtain, for $\int u\dd p=0$,
\begin{align}
 m\|Pu\|_2^2\le\|\nabla Pu\|_2^2
 &\le(m\eps^2)^{-1}\big(\|u\|_2^2-\|Pu\|_2^2\big),\\
 \|P\|_{L^2_0(p)\to L^2_0(p)}
 &\le(1+m^2\eps^2)^{-1/2}<1 .
\end{align}
The calculation first applies to bounded $u$ and extends by
approximation in $L^2(p)$.

\subsubsection{Compactness of the linearized operator}
We first study the operator appearing in Theorem~\ref{s2:linear}.
We verify below that it differentiates the flow. For a smooth,
compactly supported field $H$, put
\begin{equation}\label{linformula}
 f_H=-p^{-1}\Div(pH),\qquad
 \mathcal A H=-\eps\nabla P(I-P^2)^{-1}f_H .
\end{equation}
Since $\int f_H\dd p=0$, the inverse is well defined on this
argument. The difficulty is that $\|f_H\|_2$ need not be bounded
in terms of $\|H\|_2$. We transfer the derivative to the kernel
of $P$.

To prove compactness we estimate the kernel of $P$ after
conjugating to Lebesgue measure. Write $\sigma=\sigma_p$,
$A_0=K\sigma$, so $p=A_0\sigma$ with $K$ as in Section~\ref{sec:flow}.
In this paragraph we identify measures with their densities. Translate
the minimum of $U$ to zero. For a given $x$, let $y_x$ minimize the
negative log density $W_x$ of the conditional law $P(x,\cdot)$. By \eqref{gibbs},
\begin{equation}
 x=B(y_x)+\eps\nabla U(y_x),\qquad
 mI\preceq D^2W_x\preceq\big(L+(m\eps^2)^{-1}\big)I.
\end{equation}
Integration by parts and the lower Hessian bound give
\begin{align}
 m\E[|Y-y_x|^2\mid X=x]
 &\le\E[(Y-y_x)\cdot\nabla W_x(Y)\mid X=x]=d,\\
 \eps m |y_x|
 &\le |x-B(y_x)|\notag\\
 &\le |x-y_x|+|y_x-B(x)|+|B(x)-B(y_x)|\notag\\
 &\le (1+(m\eps)^{-1})|x-y_x|+\sqrt{d/m}.
\end{align}
Here, we used $\Lip B\le(m\eps)^{-1}$ from \eqref{rowcov}.
In particular, $|x-y_x|\ge c|x|-C$. Comparing $W_x$ with the
two quadratic functions at its minimum gives, on the diagonal,
\begin{equation}
 \frac{\sigma(x)}{A_0(x)}
 =\frac{e^{-W_x(x)}}{\int e^{-W_x(y)}\dd y}
 \le \left(\frac{L+(m\eps^2)^{-1}}{2\pi}\right)^{d/2}
            e^{-m|x-y_x|^2/2}\le Ce^{-c|x|^2}.
\end{equation}
Consequently, the kernel of $P$ after conjugation by $\sqrt p$ is
$K(x,y)\sqrt{\sigma(x)\sigma(y)/(A_0(x)A_0(y))}$ and is square
integrable even after multiplication by a polynomial.

In fact, writing $\ell=\dd\pi_{p,p}/\dd(p\otimes p)$, we have
\begin{equation}
 \eps\nabla_x\ell(x,y)=(y-B(x))\ell(x,y),\qquad
 \eps\nabla_y\ell(x,y)=(x-B(y))\ell(x,y).
\end{equation}
For a test field $H$, integration by parts in $y$ followed by
differentiation in $x$ gives
\begin{align}
 P f_H(x)&=\eps^{-1}\E[H(Y)\cdot(x-B(Y))\mid X=x],\label{linpf}\\
 \eps\nabla P f_H(x)
 &=PH(x)+\eps^{-1}\E[(Y-B(x))(H(Y)\cdot(x-B(Y)))\mid X=x].
\end{align}
Since $B$ grows at most linearly, $\nabla P$, $H\mapsto P f_H$, and
$H\mapsto\nabla P f_H$ are all Hilbert--Schmidt. The decomposition
\begin{equation}
 \nabla P(I-P^2)^{-1}f_H
 =\nabla P f_H+(\nabla P)(I-P^2)^{-1}P(P f_H)
\end{equation}
proves compactness. In this decomposition $P f_H$ for general
$H\in\mathcal G_p$ denotes the continuous extension in \eqref{linpf}.
The images are in $\mathcal G_p$, by cutoff and
mollification of the $H^1(p)$ potentials. For test gradients,
\begin{equation}\label{lin:sign}
 -\langle J,\mathcal A H\rangle
   =\eps\langle f_J,P(I-P^2)^{-1}f_H\rangle,\qquad
 -\langle H,\mathcal A H\rangle\ge\eps\|P f_H\|_2^2 .
\end{equation}
The last inequality follows by the spectral theorem on mean-zero
functions, since $\lambda/(1-\lambda^2)\ge\lambda^2$ on $[0,1)$.
These facts extend symmetry and the inequality to $\mathcal G_p$.

\subsubsection{Injectivity and decay}
If $H\in\mathcal G_p$ and $\mathcal A H=0$, then $P f_H=0$.
Thus, the right-hand side of \eqref{linpf}
vanishes. Multiplying by $A_0$ identifies it with the Gaussian
convolution of the distribution
\begin{equation}
 -A_0^{-1}\Div(pH)=-\Div(\sigma H)-(\nabla\log A_0)\cdot\sigma H .
\end{equation}
Indeed, $\nabla\log A_0=(B-x)/\eps$ and $\sigma H$ has all absolute
polynomial moments by Cauchy--Schwarz and the bound on $\sigma/A_0$.
In fact, in the sense of distributions,
\begin{align}
 K*\big(-A_0^{-1}\Div(pH)\big)(x)
 &=\int\big(\nabla_y K(x,y)-K(x,y)\nabla\log A_0(y)\big)
                       \cdot H(y)\dd\sigma(y)\notag\\
 &=\eps^{-1}\int K(x,y)(x-B(y))\cdot H(y)\dd\sigma(y)
 =A_0(x)P f_H(x).
\end{align}
The distribution being convolved is tempered by the preceding
moment bounds. Its Fourier transform vanishes against every
compactly supported smooth test, since we may divide each such test
by the nowhere vanishing Fourier transform of $K$. Consequently,
$\Div(pH)=0$.
Thus, $H$ is orthogonal to all test gradients, whence $H=0$. Since $\mathcal A$
is compact and self-adjoint, we may choose an orthonormal eigenbasis $(e_j)$
of $\mathcal G_p$, with $\mathcal A e_j=-\lambda_j e_j$. By \eqref{lin:sign},
$\mathcal A$ is nonpositive. Since
$\mathcal A$ is injective, $\lambda_j>0$ for every $j$. By compactness on the
infinite-dimensional space $\mathcal G_p$,
$\lambda_j\to0$ as $j\to\infty$. Thus, for any $H\in\mathcal G_p$ and $t\ge0$,
\begin{equation}
 \|e^{t\mathcal A}\|=\sup_j e^{-t\lambda_j}=1,\qquad
 \|e^{t\mathcal A}H\|_2^2
 =\sum_j e^{-2t\lambda_j}|\langle H,e_j\rangle|^2
 \xrightarrow[t\to\infty]{}0
\end{equation}
by dominated convergence.

\subsubsection{Differentiation of the two optimal plans}\label{sec:plandediff}
We give the details since differentiating the marginal constraints
formally would leave open whether the resulting operator differentiates
the flow. We use the same orthogonal projection as in the proof of Proposition~\ref{emp-descent},
now on the fixed space with law $\pi=\pi_{p,p}$.

All norms and inner products involving both labels in this argument
refer to $L^2(\pi)$. Consider two smooth, compactly supported fields $H,J$. We
displace
the labels $X$ and $Y$ by $\delta H(X)$ and $\delta J(Y)$, respectively. The
marginals
on labels stay fixed. For small $|\delta|$ both changes of variables are
diffeomorphisms, so lifting a plan to the labels or pushing it forward
preserves the relative entropy with respect to the product. Relative to the optimum at $\delta=0$ the change
of the maximized objective, divided by $\eps$, is the supremum of
\begin{equation}
 \mathcal J_\delta(\pi')=
 \int(\delta D+\delta^2 E)\dd\pi'-\KL(\pi'\mid\pi),\qquad
 D=\frac{H(X)\cdot Y+X\cdot J(Y)}{\eps},\quad
 E=\frac{H(X)\cdot J(Y)}{\eps}
\end{equation}
over couplings of $p$ with itself. This follows by subtracting the
one-variable terms in \eqref{gibbs}. These are integrable under
the corresponding marginals by the bounds on the logarithms of the partition
functions in the
proof of Lemma~\ref{row}, also for the perturbed positions.
For the maximizer $\pi_\delta$,
the same calculation gives
\begin{equation}
 \mathcal J_\delta(\pi_\delta)-\mathcal J_\delta(\pi')
 =\KL(\pi'\mid\pi_\delta).
\end{equation}
Let $\mathsf P$ project onto the closed space of functions with both
conditional means zero. We claim
\begin{equation}\label{planexpand}
 \mathcal J_\delta(\pi_\delta)=
 \mathcal J_\delta(\pi)+\tfrac12\delta^2\|\mathsf P D\|_2^2+o(\delta^2).
\end{equation}
For the upper bound subtract any bounded sum $a(X)+b(Y)$ from $D$,
adding its fixed integral back. With $D_0=D-a-b$, the entropy
variational inequality, without marginal constraints, yields
\begin{align}
 \mathcal J_\delta(\pi_\delta)-\mathcal J_\delta(\pi)
 &\le \log\int e^{\delta D_0+\delta^2 E}\dd\pi
      -\int(\delta D_0+\delta^2 E)\dd\pi\notag\\
 &=\tfrac12\delta^2\Var_\pi(D_0)+o(\delta^2).
\end{align}
The expansion is justified by the Gaussian tails of the marginals.
Minimize over $a,b$, using that the closure of such sums
is the orthogonal complement of the range of $\mathsf P$.

For the reverse inequality use $(1+\delta r)\pi$ for any bounded
$r$ in that range. The two conditional means of $r$ vanish, so this is an admissible
coupling for $|\delta|\|r\|_\infty<1$. Expanding its entropy gives
\begin{align}
 \mathcal J_\delta((1+\delta r)\pi)-\mathcal J_\delta(\pi)
 &=\delta^2\langle D+\delta E,r\rangle
       -\int(1+\delta r)\log(1+\delta r)\dd\pi\notag\\
 &=\tfrac{\delta^2}2\big(\|\mathsf P D\|_2^2
                  -\|r-\mathsf P D\|_2^2\big)+o(\delta^2).
\end{align}
We verify the required density of
these $r$. With $\ell=\dd\pi/\dd(p\otimes p)$, they include
$r=u(X)v(Y)/\ell(X,Y)$ for bounded compactly supported mean-zero
$u,v$, since $\ell$ is continuous and positive. If $z\in L^2(\pi)$
annihilates these products, then $z=a(X)+b(Y)$ locally and hence
globally. Indeed, choose $0\le\chi\in C_c^\infty$ with $\int\chi\dd p=1$.
For bounded compactly supported $u,v$, test against
$(u-\chi\int u\dd p)(v-\chi\int v\dd p)$ with respect to $p\otimes p$.
Upon expanding we obtain, almost everywhere,
\begin{align}
 z(x,y)
 &=\int z(x,y')\chi(y')\dd p(y')
    +\int z(x',y)\chi(x')\dd p(x')\notag\\
 &\quad-\iint z(x',y')\chi(x')\chi(y')\dd p(x')\dd p(y').
\end{align}
All these integrals exist locally since $\ell$ is bounded below
on compact sets.
The two summands $a(X),b(Y)$ belong to $L^2(\pi)$. To see this, clip
both to $[-n,n]$ by the same odd contraction, obtaining $a_n,b_n$.
Then $|a_n+b_n|\le |z|$, and the strict norm bound for $P$ gives
\begin{equation}
 (1-\|P\|_{L^2_0\to L^2_0})(\Var a_n+\Var b_n)
 \le \Var_\pi(a_n+b_n)\le \|z\|_2^2 .
\end{equation}
For independent $X,X'\sim p$, Fatou's lemma therefore gives
\begin{equation}
 \iint |a(x)-a(x')|^2\dd p(x)\dd p(x')
 \le 2\liminf_{n\to\infty}\Var a_n<\infty .
\end{equation}
Fixing $x'$ for which the inner integral is finite gives
$a\in L^2(p)$, and likewise $b\in L^2(p)$. If $z$ itself belongs
to the range of $\mathsf P$, then
\begin{equation}
 \|z\|_{L^2(\pi)}^2
 =\E[z(a(X)+b(Y))]
 =\E[a(X)\E[z\mid X]]+\E[b(Y)\E[z\mid Y]]=0 .
\end{equation}
This proves the desired density and completes the proof of
\eqref{planexpand}.

\subsubsection{Differentiation of the conditional means}
Subtracting the value of the trial plan from \eqref{planexpand} gives
\begin{align}
 \KL((1+\delta r)\pi\mid\pi_\delta)
 &=\tfrac{\delta^2}2\big(\|\mathsf P D\|_2^2-2\langle D,r\rangle
                            +\|r\|_2^2\big)+o(\delta^2)\notag\\
 &=\tfrac{\delta^2}2\|\mathsf P D-r\|_2^2+o(\delta^2).
\end{align}
Write $T_\delta(x)$ for the conditional mean of $Y+\delta J(Y)$
under $\pi_\delta$ given $X=x$. For small $|\delta|$ the second
physical marginal has lower log curvature $m/2$ by the change of
variables formula, since $J$ is compactly supported. Its conditional
laws inherit this lower bound. Indeed, the density $p_\delta$ of the displaced
second marginal
satisfies
\begin{equation}
 -\log p_\delta(y+\delta J(y))
 =-\log p(y)+\log\det(I_d+\delta DJ(y)).
\end{equation}
The inverse maps converge to the identity in $C^2$ on compact sets
and agree with it off a fixed compact set. The conditional log
density has an additional concave term by \eqref{gibbs}.
Apply \eqref{meanentropy} with $m/2$ on each conditional law,
then integrate over $X$. Since the two first marginals are $p$,
the integrated conditional entropy equals the joint entropy. Thus,
\begin{align}
 &\limsup_{\delta\to0}\left\|
 \frac{T_\delta-B}{\delta}-PJ-\E[Y r\mid X]\right\|_{L^2(p)}^2\notag\\
 &\hspace{15mm}\le \frac4m\limsup_{\delta\to0}
       \delta^{-2}\KL((1+\delta r)\pi\mid\pi_\delta)
       =\frac2m\|r-\mathsf P D\|_2^2 .
\end{align}
Here, the conditional mean under the trial plan contributes the additional term
$\delta\E[J(Y)r\mid X]$ in the quotient, which tends to zero. For
conditionally centered functions the map $r\mapsto\E[Y r\mid X]$
is bounded into $L^2(p)$ by the conditional covariance bound. We can
therefore take $r\to\mathsf P D$ to obtain
\begin{equation}\label{conditional-derivative}
 \frac{T_\delta-B}{\delta}\longrightarrow
 PJ+\E[(Y-B(X))\mathsf P D\mid X]\quad\text{in }L^2(p).
\end{equation}

\subsubsection{From the conditional means to the characteristics}
Let $H$ be a test gradient and put $q_\delta=(\Id+\delta H)_\#p$.
We apply \eqref{conditional-derivative} with displacements $(H,0)$
for the cross plan and $(H,H)$ for the self plan. Writing
\begin{equation}
 D_X=\frac{H(X)\cdot Y}{\eps},\qquad
 D_Y=\frac{X\cdot H(Y)}{\eps},
\end{equation}
we obtain in $L^2(p)$
\begin{align}
 \frac{B_{q_\delta,p}(X+\delta H(X))-B(X)}{\delta}
 &\longrightarrow \E[(Y-B(X))\mathsf P D_X\mid X],\\
 \frac{B_{q_\delta,q_\delta}(X+\delta H(X))-B(X)}{\delta}
 &\longrightarrow (PH)(X)+\E[(Y-B(X))\mathsf P(D_X+D_Y)\mid X].
\end{align}
By linearity of $\mathsf P$ the terms in $D_X$ cancel. Hence,
\begin{equation}
 \frac{V_{q_\delta,p}(X+\delta H(X))}{\delta}
 \longrightarrow -(PH)(X)-\E[(Y-B(X))\mathsf P D_Y\mid X].
\end{equation}
To identify the limit, write $\mathsf P D_Y=D_Y-a(X)-b(Y)$.
The two marginal equations are
\begin{align}
 a+Pb&=\eps^{-1}x\cdot PH(x),&
 b+Pa&=\eps^{-1}B\cdot H .
\end{align}
We choose $a$ centered. Eliminating $b$ and using \eqref{linpf} gives
\begin{equation}
 b(y)=B(y)\cdot H(y)/\eps-Pa(y),\qquad
 (I-P^2)a=P f_H .
\end{equation}
Conversely, these formulas give $a,b\in L^2(p)$ for which
$D_Y-a(X)-b(Y)$ has both conditional means zero. Differentiating
$a(x)=\E[D_Y-b(Y)\mid X=x]$ gives
\begin{equation}
 \eps\nabla a(X)=(PH)(X)+\E[(Y-B(X))\mathsf P D_Y\mid X] .
\end{equation}
Since $P$ commutes with $(I-P^2)^{-1}$ on $L^2_0(p)$, the limit is
\begin{equation}
 -\eps\nabla a=-\eps\nabla P(I-P^2)^{-1}f_H=\mathcal A H .
\end{equation}

In particular, with $G\sim p$, we have
\begin{equation}\label{directional}
 \lim_{\delta\to0}\left\|
      \delta^{-1}F_p(G+\delta H(G))-(\mathcal A H)(G)\right\|_2=0
\end{equation}
for test gradients. The convergence is uniform on compact subsets
of each finite-dimensional space of test gradients. To see this,
take $\delta_j\to0$ and $H_j\to H$ in such a compact set.
For either choice of displacements, the corresponding functions
$D_j$ of Subsection~\ref{sec:plandediff} tend to $D$ in $L^2(\pi)$ and
\begin{equation}
 |D_j(x,y)|\le C(|x|+|y|),\qquad
 \sup_j\|E_j\|_\infty<\infty .
\end{equation}
Thus, the Taylor remainder in the upper bound for \eqref{planexpand}
is uniform for each fixed pair $a,b$. In the lower bound use the
same bounded $r$ for all $j$ and then take $r\to\mathsf P D$.
The fields $H_j$ have common compact support and uniformly bounded
derivatives through order three. Hence, the curvature bound $m/2$
used in \eqref{conditional-derivative} holds for all large $j$,
which proves \eqref{directional} along the sequence.

Let $H_n(t)$ be orthogonal projections of $e^{t\mathcal A}H$ onto
increasing finite spans of test gradients with dense union in $\mathcal G_p$. They and their derivatives
converge uniformly on $[0,T]$ by compactness of the two paths.
For $Z_t=G+\delta H_n(t)(G)$, the resulting residual satisfies
\begin{equation}
 \sup_{t\le T}\|\dot Z_t-F_p(Z_t)\|_2
 \le |\delta|\sup_{t\le T}\|\dot H_n(t)-\mathcal A H_n(t)\|_2+o_n(|\delta|).
\end{equation}
It follows from \eqref{onesided} that
\begin{align}
 \sup_{t\le T}\|X_t^\delta-Z_t\|_2
 &\le e^{T/(m\eps)}
 \left(|\delta|\|H-H_n(0)\|_2+
                \int_0^T\|\dot Z_s-F_p(Z_s)\|_2\dd s\right),\\
 \limsup_{\delta\to0}\sup_{t\le T}
 \left\|\frac{X_t^\delta-G}{\delta}-(e^{t\mathcal A}H)(G)\right\|_2
 &\le\sup_{t\le T}\|H_n(t)-e^{t\mathcal A}H\|_2\notag\\
 &\quad+e^{T/(m\eps)}\left(\|H-H_n(0)\|_2
 +T\sup_{t\le T}\|\dot H_n-\mathcal A H_n\|_2\right).
\end{align}
Letting $n\to\infty$ proves Theorem~\ref{s2:linear}.\qed

\subsection{Dynamics near a strict finite equilibrium}\label{sec:force}
We now study perturbations of a second stationary law $s$.
The spatial derivative of the velocity on its support will control
both the motion of the centers of small groups of particles and
the change of the diameter of each group.

Fix a reference coefficient $\eps_*>0$ and a reference target
$p_*$ with a Gaussian moment, meaning
$\int e^{\lambda |y|^2}\dd p_*(y)<\infty$ for some $\lambda>0$.
Let
$s=\sum_{i=1}^n a_i\delta_{z_i}$, with $a_i>0$, $\sum_i a_i=1$ and
distinct sites. In this subsection and the next, $V$ and $F$ without
an explicit coefficient refer to $\eps_*$. For clarity, we recall
\eqref{s2:strict} at this coefficient,
\begin{equation}\label{eq:strict-sites}
 V_{s,p_*}(z_i)=0,\qquad D_xV_{s,p_*}(z_i)\preceq-\kappa I_d
 \quad(1\le i\le n),\qquad \kappa>0.
\end{equation}
We refer to such an $s$ as a strict finite equilibrium.
In the spatial derivative both measures are held fixed. Moving one
site of $s$, however, changes the velocity at every site.
We first show that the same strict bound holds for the resulting
system of centers.

\subsubsection{Motion of the centers}

For $u=(u_1,\ldots,u_n)$ put
\begin{equation}
 s_u=\sum_{i=1}^na_i\delta_{u_i},\qquad
 \mathcal V_i(u)=V_{s_u,p_*}(u_i),\qquad
 \langle b,c\rangle_a=\sum_i a_i b_i\cdot c_i,\qquad
 |b|_a^2=\langle b,b\rangle_a .
\end{equation}
For $J=D\mathcal V(z)$, we claim that
\begin{equation}\label{eq:strict-center}
 J=J^{*a},\qquad
 \langle b,Jb\rangle_a
 \le\sum_i a_i b_i\cdot D_x V_{s,p_*}(z_i)b_i\le-\kappa |b|_a^2,
\end{equation}
where $J^{*a}$ denotes the adjoint for $\langle\cdot,\cdot\rangle_a$.

We first verify differentiability. For $\nu=p_*$ or $\nu=s_u$,
the conditional probabilities of the first labels given the
second coordinate $y$ under $\pi_{s_u,\nu}$ are
\begin{equation}
 w_i(y)=\frac{e^{b_i+u_i\cdot y/\eps_*}}
                  {\sum_j e^{b_j+u_j\cdot y/\eps_*}},
 \qquad
 \int w_i\dd \nu=a_i,\qquad \sum_i b_i=0,
\end{equation}
by \eqref{gibbs}, after adding a common constant to the $b_i$. Denoting the vector of integrals by $M(b,u)$, we have
for $\sum_i c_i=0$,
\begin{align}
 \partial_{b_j}w_i&=w_i(\delta_{ij}-w_j),\\
 c\cdot D_bM(b,u)c
 &=\int\left(\sum_iw_ic_i^2-\Big(\sum_iw_ic_i\Big)^2\right)\dd\nu
 =\int\sum_i w_i\Big(c_i-\sum_jw_jc_j\Big)^2\dd\nu,
\end{align}
strictly positive for $c\ne0$. This derivative maps the subspace
$\sum_i c_i=0$ into itself. The conditional probabilities have bounded
derivatives of all fixed orders in their exponents, hence
derivatives in $u,b$ grow at most polynomially in $y$ on compact
parameter sets. For the self problem the integrals are finite sums
with $y=u_j$. The implicit function theorem gives smooth functions $b_i(u)$ and hence smooth
conditional means near $z$, since
\begin{equation}
 B_{s_u,\nu}(u_i)=\frac1{a_i}\int y\, w_i(y)\dd\nu(y).
\end{equation}
By \eqref{labelgradient} applied on the $n$ labels with
weights $a_i$, we have
\begin{equation}
 \nabla_a S_{\eps_*}(s_u,p_*)=-\mathcal V(u),\qquad
 \langle b,D\mathcal V(u)c\rangle_a
 =-D^2_u S_{\eps_*}(s_u,p_*)[b,c] .
\end{equation}
In particular, $D\mathcal V(u)$ is self-adjoint near $z$.

\subsubsection{An affine lower bound for the divergence}
In this calculation we absorb the one-variable Gaussian factors
into the two measures. We use the kernel $K_*(x,y)=e^{x\cdot y/\eps_*}$.
For a finitely supported law $q$ denote by $\tau_q$ the symmetric self
factor with $q=G_q\tau_q$ and $G_q=K_*\tau_q$, where
$K_*\sigma(x)=\int K_*(x,y)\dd \sigma(y)$. Let $v(y)\dd p_*(y)$ be
the second factor of the cross plan at $s$ and put
$F_*(x)=\int K_*(x,y)v(y)\dd p_*(y)$. Here, $v$ is the reciprocal
of a positive finite exponential sum, so $|\log v(y)|\le C(1+|y|)$.
Let $A$ be given by \eqref{s2:payoff} with coefficient $\eps_*$.
For $\pi\in\Pi(q,p_*)$ write $\pi_x$ for its conditional law
given $x$. Then
\begin{align}
 &\eps_*\int\KL\left(\pi_x\,\middle|\,
             \frac{K_*(x,\cdot)v}{F_*(x)}p_*\right)\dd q(x)\notag\\
 &\quad=\eps_*\KL(\pi\mid q\otimes p_*)-\int x\cdot y\dd\pi
       +\eps_*\int\log F_*\dd q-\eps_*\int\log v\dd p_*.
\end{align}
Minimizing in $\pi$ gives
\begin{equation}
 A(q,p_*)\le\eps_*\int\log F_*\dd q-\eps_*\int\log v\dd p_*,
\end{equation}
with equality at $s$. For the self plan,
\begin{align}
 \frac{\dd\pi_{q,q}}{\dd(q\otimes q)}(x,y)
 &=\frac{K_*(x,y)}{G_q(x)G_q(y)},\qquad
 \tfrac12 A(q,q)=\eps_*\int\log G_q\dd q,\\
 \int\log(G_s/G_q)\dd q
 &\le\log\int G_s\dd\tau_q
 =\log\iint K_*(x,y)\dd\tau_q(x)\dd\tau_s(y)\le0 .
\end{align}
Indeed, the kernel is positive definite, since for every finitely
supported signed measure $\tau$,
\begin{equation}
 \iint K_*(x,y)\dd\tau(x)\dd\tau(y)
 =\sum_{j=0}^\infty\frac1{j!\eps_*^j}
      \left|\int x^{\otimes j}\dd\tau(x)\right|^2 .
\end{equation}
Apply Cauchy--Schwarz and use $\int G_q\dd\tau_q=\int G_s\dd\tau_s=1$.
Since $S_{\eps_*}$ equals $\frac12 A(q,q)-A(q,p_*)$ up to a target constant,
we obtain
\begin{equation}
 S_{\eps_*}(q,p_*)-S_{\eps_*}(s,p_*)
   \ge\int H_*\dd (q-s),\qquad
 H_*=\eps_*\log(G_s/F_*),\qquad
 \nabla H_*=-V_{s,p_*}.
\end{equation}
For $q=s_{z+\tau b}$, the difference between the two sides
has a minimum at $\tau=0$. Twice differentiating there gives
\begin{equation}
 -\langle b,Jb\rangle_a\ge
 -\sum_i a_i b_i\cdot D_x V_{s,p_*}(z_i)b_i
 \ge \kappa |b|_a^2 .
\end{equation}
This proves \eqref{eq:strict-center}.

\subsubsection{Motion inside each group}

Set
\begin{equation}
 \Lambda_*=\max\Big\{\|-J\|_{a\to a},
                  \max_i\|-D_xV_{s,p_*}(z_i)\|_{\rm op}\Big\}.
\end{equation}
A common translation of the first tuple leaves the cross means
unchanged and translates the self means by the same vector,
since the integrals of the additional terms depend
only on the marginals. Thus, $\Lambda_*\ge1$.

\begin{lemma}[Stability under a bounded forcing]\label{lem:strict-force}
Suppose \eqref{eq:strict-sites} holds. Fix $0<h_*<2/\Lambda_*$
and any $r>0$. On any probability space partitioned into groups
of masses $a_i$ let $Z=z_i$ on group $i$. There exist $b_0,c_0>0$,
independent of that space, such that every recurrence
\begin{equation}
 A_{k+1}=A_k+h_k(F_{p_*}(A_k)+f_k),\qquad
 0<h_k\le h_*,\quad \|f_k\|_\infty\le b_0
\end{equation}
satisfies
\begin{equation}
 \|A_0-Z\|_\infty\le c_0
 \quad\Longrightarrow\quad
 \sup_{k\ge0}\|A_k-Z\|_\infty<r .
\end{equation}
\end{lemma}

\begin{proof}
For the current positions $A$, write $u_i$ for their mean on
group $i$, and $w$ for the largest essential diameter within any
one group, measured with the product conditional probability.
Thus, $|A-u_i|\le w$ almost surely on that group, by averaging.
Let $a_{\min}=\min_i a_i$. We have
\begin{equation}
 \|A-Z\|_\infty\le a_{\min}^{-1/2}|u-z|_a+w .
\end{equation}
Choose $0<\mu<\kappa$ and $\Lambda_*<B<2/h_*$. For $A$ sufficiently
close in this sup norm, $D\mathcal V$ along the segment from
$z$ to $u$ has spectrum in $[-B,-\mu]$ by
\eqref{eq:strict-center}, continuity, and symmetry. On a fixed
small ball around each $z_i$ containing the positions of that group,
the matrices $D_x V_{\mathcal L(A),p_*}$ have spectrum in the same
interval by \eqref{eq:strict-sites} and Lemma~\ref{row}. Indeed, as
$\|A-Z\|_\infty\to0$, the fields and their first derivatives converge
uniformly on bounded sets to those for $s$. The matrices are symmetric
by \eqref{rowcov}, since each is the difference of two conditional
covariance matrices divided by $\eps_*$.
For every $0<h\le h_*$ each such
matrix $D$ satisfies
\begin{equation}
 \|I+hD\|\le1-ch,\qquad c=\min\{\mu,2/h_*-B\}>0
\end{equation}
in the corresponding norm, by bounding $|1-h\lambda|$ for
$\mu\le\lambda\le B$.

For two labels of the same group, let $x,y$ be the current
positions, $x^+,y^+$ the new ones, and $f_x,f_y$ their forcings.
Writing $q=\mathcal L(A)$, we have
\begin{align}
 x^+-y^+
 &=\int_0^1\big(I_d+hD_xV_{q,p_*}(y+\theta(x-y))\big)(x-y)\dd\theta
   +h(f_x-f_y),\\
 |x^+-y^+|&\le(1-ch)|x-y|+2h b_0,\qquad
 w^+\le(1-ch)w+2h b_0 .
\end{align}
This bounds the maximal diameter within a group even as its mean moves.
For the mean, $W_2(\mathcal L(A),s_u)\le w$.
Apply \eqref{eq:transfer-trim} to these two laws. The additional
error from evaluating the field at $A$ in place of $u_i$ is bounded
by $Cw$ by the spatial derivative bound. Including this linear
term in the modulus gives, for $w\le1$,
\begin{equation}
 \left|\E[F_{p_*}(A)\mid i]-\mathcal V_i(u)\right|
      \le \omega(w) .
\end{equation}
Consequently, with $|e|_a\le\omega(w)+b_0$, we have
\begin{align}
 u^+-z
 &=\int_0^1\big(I+hD\mathcal V(z+\theta(u-z))\big)(u-z)\dd\theta+he,\\
 |u^+-z|_a&\le(1-ch)|u-z|_a+h(\omega(w)+b_0).
\end{align}
First choose a small upper bound $R_0>0$ for $|u-z|_a$, then a small
upper bound $W_0>0$ for $w$, such that $a_{\min}^{-1/2}R_0+W_0<r$,
both spectral estimates hold throughout and
$\omega(W_0)\le cR_0/4$. Take
$b_0\le c\min\{R_0,W_0\}/4$ and
$c_0\le\min\{R_0,W_0\}/4$. The two recursions preserve the
bounds, proving the assertion by induction.
\end{proof}

\subsection{Separation for the flow and the particle system}\label{sec:persistence}
In Lemma~\ref{lem:strict-force}, each group has a prescribed mass
and all its particles start near the corresponding site. Neither
assumption is appropriate for a sample from a positive density.
We first show how to dispense with both assumptions.

\begin{theorem}\label{thm:strict-transfer}
Suppose \eqref{eq:strict-sites} holds, $p_*(\{z_1,\ldots,z_n\})=0$,
and $0<h_*<2/\Lambda_*$. Let $\mathcal C\subset\Ptwo$ contain $p_*$
and admit a common Gaussian moment bound in some relative $W_2$
neighborhood of $p_*$. Fix $0<\eta<1/2$. There exist a relative
$W_2$ neighborhood $\mathcal U$ of $p_*$, a weakly open neighborhood
$\mathcal B\subset\Ptwo$ of $s$, an open interval $I_*$ about
$\eps_*$, a compactly supported Lipschitz function $0\le\varphi\le1$
and constants $c,C>0$ with the following properties.

For $q_0\in\mathcal B$ and $p\in\mathcal U$, the population iteration
\eqref{s2:pop} satisfies
\begin{equation}
 \inf_{\eps\in I_*,\,k\ge0,\,0<h_j\le h_*}
 \int\varphi\dd(Q_k-p)\ge1-\eta .
\end{equation}
For the empirical measures obtained from the two independent sample
sequences,
\begin{equation}\label{eq:uniform-prefix}
 \PP\left(
 \inf_{\substack{\eps\in I_*,\,N,M\ge N_0\\ k\ge0,\,0<h_j\le h_*}}
       \int\varphi\dd(q_k^{N,M}-p)\ge1-\eta\right)
 \ge 1-C/N_0 \qquad(N_0\ge1).
\end{equation}
On the same event one can assign at least $(1-\eta)N$ particles
to at most $n$ groups, fixed at time zero, whose diameters are at
most $Ce^{-ct_k}$ at every step.

If $p\in\mathcal C_{m,L}$, then for every $\eps\in I_*$ and $t\ge0$,
\begin{equation}
 \int\varphi\dd(q_t-p)\ge1-\eta,\qquad
 q_t\left(\bigcup_{i=1}^n\overline B(x_i(t),Ce^{-ct})\right)\ge1-\eta
\end{equation}
for suitable $x_i(t)$. The neighborhood $\mathcal B$ contains a
$W_2$ ball about $s$ and positive, analytic densities.
\end{theorem}

\subsubsection{Perturbations of the measures and the coefficient}
Let $D=\{z_1,\ldots,z_n\}$. We choose $r>0$ small enough that the
closed $4r$-neighborhood of $D$ has $p_*$-mass below $\eta/4$ and
the balls of radius $4r$ are disjoint. Put
\begin{equation}
 \varphi(x)=\min\{1,(2-\dist(x,D)/(2r))_+\}.
\end{equation}
Thus, $\varphi=1$ within distance $2r$ of $D$ and
$\int\varphi\dd p<\eta/2$ in a sufficiently small neighborhood of $p_*$.
Choose $b_0,c_0,R_0,W_0$ as in the proof of
Lemma~\ref{lem:strict-force} for this $r$. We can decrease $c_0$
so that $c_0<r$. We then take $\lambda>0$ and $K<\infty$ such that in a first
relative neighborhood of $p_*$,
\begin{equation}
 \int e^{4\lambda|y|^2}\dd p(y)\le K .
\end{equation}

We write $V^\eps$ when the coefficient differs from $\eps_*$.
Fix $R$ so large that the closed $2r$-neighborhood of $D$ lies
in $B_R$. Let $X,A$ be positions on the same label space with laws
$q,\widetilde q$, respectively, and suppose $|A|\le R$ almost surely.
For a target $p'$ with $\int e^{\lambda|y|^2}\dd p'(y)\le 2K$ we have
\begin{equation}\label{eq:strict-error}
 \|V^\eps_{q,p'}-V_{\widetilde q,p_*}\|_{C^1(\overline B_R)}
 \le\omega\big(\PP(X\ne A)+W_2(p',p_*)+|\eps-\eps_*|\big),
 \qquad\lim_{\delta\downarrow0}\omega(\delta)=0 .
\end{equation}
As in the proof of \eqref{eq:transfer-trim}, consider any sequence
along which the argument of $\omega$ tends to
zero. We may extract a weakly convergent subsequence of the laws
of $A$. For every bounded continuous $f$,
\begin{equation}
 \left|\int f\dd(q-\widetilde q)\right|
 \le 2\|f\|_\infty\PP(X\ne A).
\end{equation}
The laws of $X$ therefore have the same weak limit. Lemma~\ref{row}
applies also to the varying coefficients, proving \eqref{eq:strict-error}
by contradiction. In particular, the estimate is independent of
the second moment of $X$.

With $\mu,B$ as in the spectral bounds of
Lemma~\ref{lem:strict-force}, choose $\alpha\in(0,\eta/2)$ and
$\delta>0$ so small that, taking $\omega$ nondecreasing,
\begin{equation}
 \omega(\alpha+2\delta)
 \le\min\{b_0,\mu/2,(2/h_*-B)/2\}.
\end{equation}
Take $I_*=(\eps_*-\delta,\eps_*+\delta)\subset(0,\infty)$,
decreasing $\delta$ if necessary. Restrict $\mathcal U$ to the
preceding neighborhoods and $W_2(p,p_*)<\delta/4$.

\subsubsection{Keeping the prescribed masses in the comparison}
Suppose $W_2(p',p_*)<\delta$ and $p'$ has the indicated moment bound.
Let $X^0$ be coupled to $Z\sim s$ and fix a set $E$ of labels such that
\begin{equation}
 \PP(E)\le\alpha,\qquad |X^0-Z|\le c_0\quad\text{on }E^c.
\end{equation}
Write $q^k=\mathcal L(X^k)$ for the laws of the iterates, with target $p'$.
On the same space, we define comparison positions $A^k$ by
\begin{align}
 X^{k+1}&=X^k+h_k V^\eps_{q^k,p'}(X^k),\qquad
 A^0=\ind_{E^c}X^0+\ind_E Z,\\
 A^{k+1}&=\ind_{E^c} X^{k+1}+
              \ind_E\big(A^k+h_k F_{p_*}(A^k)\big).
\end{align}
Thus, all labels, including those in $E$, enter the particle iteration.
In the comparison, the group $\{Z=z_i\}$ has mass exactly $a_i$.
With $\widetilde q^k=\mathcal L(A^k)$, we have
\begin{align}
 A^{k+1}&=A^k+h_k\big(F_{p_*}(A^k)+f_k\big),\\
 f_k&=\ind_{E^c}\big(V^\eps_{q^k,p'}(A^k)-V_{\widetilde q^k,p_*}(A^k)\big).
\end{align}
As long as the bounds $R_0,W_0$ in the proof of
Lemma~\ref{lem:strict-force} hold, $|A^k-Z|<r$. Since
$\PP(X^k\ne A^k)\le\alpha$, \eqref{eq:strict-error} then gives
$\|f_k\|_\infty\le b_0$. The two inductive bounds of that lemma
therefore hold at every step. In particular,
\begin{equation}
 \int\varphi\dd(q^k-p)\ge\PP(E^c)-\int\varphi\dd p
 \ge 1-\alpha-\eta/2\ge1-\eta .
\end{equation}
For labels in $E^c$ in one group we can use the true velocity in
the estimate of the diameter. On the segments joining them,
\begin{equation}
 -\tfrac12(B+2/h_*)I_d\preceq D_xV^\eps_{q^k,p'}
               \preceq-\tfrac\mu2 I_d
\end{equation}
by \eqref{eq:strict-error}. Thus, for $c=\tfrac12\min\{\mu,2/h_*-B\}$,
the essential diameter $w_{k,i}$ of that part of the group satisfies
\begin{equation}
 w_{k,i}\le w_{0,i}\prod_{j<k}(1-ch_j)
          \le 2c_0 e^{-ct_k}.
\end{equation}
An empty group may be omitted.

\subsubsection{The sampling event}
Take $D_i=B(z_i,c_0)$ and set
\begin{equation}
 \mathcal B=\{q\in\Ptwo:q(D_i)>a_i-\alpha/(2n)\text{ for all }i\}.
\end{equation}
This set is weakly open by lower semicontinuity. It contains $s$,
hence a $W_2$ ball about $s$. For $\sigma>0$,
\begin{equation}
 W_2(s*\mathcal N(0,\sigma^2 I_d),s)\le\sigma\sqrt d ,
\end{equation}
which gives the assertion about positive, analytic densities.
For any $q$ satisfying $q(D_i)>a_i-\alpha/n$ for all $i$, couple
$\min(q(D_i),a_i)$ units of mass in $D_i$ to $z_i$. Complete the
coupling arbitrarily on the remaining mass. The latter labels form
$E$, of probability
\begin{equation}
 1-\sum_i\min(q(D_i),a_i)=\sum_i(a_i-q(D_i))_+\le\alpha.
\end{equation}
Applying the preceding argument with $q=q_0$ and $p'=p$ proves the
assertion for the population iteration. For $q=q_0^N$ a label may
be split when coupling the masses. Each part follows the same true
trajectory. Count every index with a positive portion in $E^c$ in
the corresponding group. The balls are disjoint, so the assignment
is unambiguous, and there are at least $(1-\alpha)N$ such indices.

It suffices to impose the following conditions for all $N,M\ge N_0$,
\begin{equation}
 q_0^N(D_i)>a_i-\alpha/n,\qquad
 \int e^{\lambda|y|^2}\dd p_M(y)\le2K,\qquad
 W_2(p_M,p)<\delta/2 .
\end{equation}
For the last condition take a finite-valued Borel map $T$ which
rounds a large ball to a fine grid and is zero outside the ball.
The common Gaussian moment bound allows us to arrange
\begin{equation}
 \sup_{p\in\mathcal U}\int |y-T(y)|^2\dd p(y)<(\delta/10)^2 .
\end{equation}
Let $D_T$ denote the diameter of the finite range. Coupling common
masses identically on this range gives
\begin{align}
 W_2(p_M,p)
 &\le\left(\int|y-T(y)|^2\dd p_M(y)\right)^{1/2}
 +D_T\left(\tfrac12\sum_z |(T_\#p_M-T_\#p)(\{z\})|\right)^{1/2}\notag\\
 &\quad+\left(\int|y-T(y)|^2\dd p(y)\right)^{1/2}.
\end{align}
Require the first squared error to differ from its expectation
by less than $(\delta/10)^2$, and each grid mass to differ from
its expectation by so little that the middle term is below $\delta/10$.
Then $W_2(p_M,p)<(\sqrt2+2)\delta/10<\delta/2$.

All the requirements now concern finitely many empirical averages
with fixed positive tolerances and uniformly bounded fourth moments.
For centered i.i.d.\ variables $U_j$ of this kind, expansion gives
\begin{align}
 \E\left|\frac1n\sum_{j=1}^n U_j\right|^4
 &=\frac{n\E U_1^4+3n(n-1)(\E U_1^2)^2}{n^4}\le\frac C{n^2},\\
 \PP\left(\sup_{n\ge N_0}\left|\frac1n\sum_{j=1}^n U_j\right|\ge b\right)
 &\le \frac{C}{b^4}\sum_{n\ge N_0}n^{-2}\le\frac{C'}{b^4N_0}
 \qquad(b>0).
\end{align}
We sum separately over lengths of the two sample sequences. This
proves \eqref{eq:uniform-prefix}. Measurability follows by restricting
to countable dense sets of coefficients and steps at each fixed
iteration. Indeed, the optimal coupling of finite label sets is
continuous in these parameters and positions by compactness of the
coupling polytope and uniqueness of the optimizer.

\subsubsection{Passage to the flow}
For fixed $t>0$ take $j$ steps of length $t/j\le h_*$. With
$Q_j^{(j)}$ denoting the last population iterate, Euler convergence
in Subsection~\ref{sec:proof-well} gives
\begin{equation}
 W_2(Q_j^{(j)},q_t)\to0,\qquad
 \int\varphi\dd(q_t-p)=\lim_{j\to\infty}\int\varphi\dd(Q_j^{(j)}-p)
 \ge1-\eta .
\end{equation}
The groups in $E^c$ have total mass at least $1-\alpha$ and
diameters at most $2c_0e^{-ct}$. Cover each nonempty group by
a closed ball of this radius centered at a point of its support.
The centers belong to the fixed compact $r$-neighborhood of $D$.
Along a subsequence they converge, say to $x_i(t)$, using $z_i$
for empty groups. For every $\rho>0$ the closed-set inequality gives
\begin{equation}
 q_t\left(\bigcup_i\overline B(x_i(t),2c_0e^{-ct}+\rho)\right)
 \ge\limsup_j Q_j^{(j)}
 \left(\bigcup_i\overline B(x_i(t),2c_0e^{-ct}+\rho)\right)
 \ge1-\alpha.
\end{equation}
Letting $\rho\downarrow0$ proves the result. At $t=0$, the assertion
follows from the same coupling. This completes the proof of
Theorem~\ref{thm:strict-transfer}.\qed

\subsubsection{A uniform Gaussian moment bound}\label{sec:localmoment}
For the class $\mathcal C_{m,L}$ the moment hypothesis of
Theorem~\ref{thm:strict-transfer} is automatic.
For $mI\preceq D^2U\preceq LI$, let $x_*$ minimize $U$, and
let $Y$ have density proportional to $e^{-U}$. Integration by
parts and the Gaussian envelope from the Hessian lower bound give
\begin{equation}
 m\E|Y-x_*|^2\le
   \E[(Y-x_*)\cdot\nabla U(Y)]=d .
\end{equation}
In a $W_2$ ball of radius one about $p_*$ we thus have
$|x_*|\le |\int y\dd p_*(y)|+1+\sqrt{d/m}=:R_*$. The normalizer
is at least $e^{-U(x_*)}(2\pi/L)^{d/2}$, so the density is at most
$(L/(2\pi))^{d/2}e^{-m|y-x_*|^2/2}$. With $\lambda=m/32$,
\begin{equation}
 \E e^{4\lambda|Y|^2}
 \le (2L/m)^{d/2}\exp(mR_*^2/4).
\end{equation}

\subsubsection{Concentration near the sites}\label{consequences}
For the remainder of this subsection we fix $\eps=\eps_*$.
The shrinking balls in Theorem~\ref{thm:strict-transfer} give a
lower bound for the relative entropy. To obtain the limit in total
variation we also use the description of stationary measures
in Subsection~\ref{sec:stationary-densities}.

\begin{corollary}\label{compression}
In Theorem~\ref{thm:strict-transfer} take $p_*$ in $\mathcal C_{m,L}$
and restrict perturbations $p$ to this class. Upon shrinking the
neighborhoods there exist $c,C>0$ such that, for every
$q_0\in\mathcal B$ and $p\in\mathcal U$,
\begin{equation}
 \KL(q_t\mid p)\ge ct-C\quad(t\ge0),\qquad
 \lim_{t\to\infty}\sup_{A\ {\rm Borel}}|q_t(A)-p(A)|=1 .
\end{equation}
For $p=p_*$, one may take $q_0$ satisfying $0<a\le q_0/p_*\le b<\infty$.
If $p_*$ is analytic, so is this choice of $q_0$.
Nevertheless, a solution from a law of unbounded support cannot converge
to $s$, even when $p=p_*$.
\end{corollary}
\begin{proof}
Take $0<\eta<1/2$ as in Theorem~\ref{thm:strict-transfer}.
For the entropy lower bound and the limit in total variation we
can use the very same neighborhoods as in that theorem. Indeed,
for the union $A_t$ of the balls there we have
\begin{equation}
 q_t(A_t)\ge1-\eta,\qquad
 p(A_t)\le n(L/(2\pi))^{d/2}|B(0,1)|C^d e^{-cdt}.
\end{equation}
Writing $a=q_t(A_t)$ and $b=p(A_t)$ and applying Jensen's
inequality on $A_t$ and its complement, we obtain
\begin{align}
 \KL(q_t\mid p)
 &\ge a\log(a/b)+(1-a)\log((1-a)/(1-b))\notag\\
 &\ge a\log(1/b)-\log2\ge c't-C'.
\end{align}
Every limit $s'$ at infinity is stationary by Theorem~\ref{s2:well}
and distinct from $p$ by the test $\varphi$. As in
Subsection~\ref{sec:stationary-densities}, $\supp s'$ lies in the zero set of
a nonzero real analytic component of $V_{s',p}$. Thus, $s'\perp p$.
By relative compactness and lower semicontinuity of total variation,
along a sequence realizing the lower limit with $q_{t_j}\to s'$,
\begin{equation}
 1=\sup_{0\le f\le1,\,f\in C_b}\int f\dd(s'-p)
 \le\liminf_j\sup_{A\ {\rm Borel}}|q_{t_j}(A)-p(A)|\le1 .
\end{equation}

The law $(1-\delta)(s*\mathcal N(0,\sigma^2 I_d))+\delta p_*$ lies in the
initial neighborhood for small $\sigma,\delta>0$. Its ratio to $p_*$
is at least $\delta$, and is bounded above if $\sigma^{-2}>L$, by
the quadratic upper bound on $-\log p_*$.

Finally, suppose $q_t\to s$ in $W_2$. The support of $q_t$ is unbounded
at each finite time. Indeed, \eqref{rowgrowth} gives a
linear growth bound on the velocity on each finite interval.
Gronwall's inequality applied backwards shows
that initial points with a bounded image at a fixed time are bounded.
At $s$, the self mean lies in the convex hull of the sites. Write
$Z(x)=\int e^{x\cdot y/\eps}\dd\beta(y)$ for the cross partition.
The measure $\beta$ has full support by \eqref{gibbs}. Uniformly for
$|\theta|=1$,
\begin{equation}
 \theta\cdot B_{s,p}(R\theta)\ge\frac{\eps}{R}
       \log\frac{Z(R\theta)}{Z(0)}\xrightarrow[R\to\infty]{}+\infty .
\end{equation}
Indeed, for each $M>0$ a finite cover of the sphere gives a common
positive lower bound on $\beta\{y:\theta\cdot y>M\}$. Choose a sphere
enclosing all the sites on which the limiting velocity points strictly
outwards. By Lemma~\ref{row}, this remains true at all sufficiently
late times. In particular, if $T$ is sufficiently large,
\begin{equation}
 \inf_{t\ge T}q_t(\overline B_R^{\,c})
 \ge q_T(\overline B_R^{\,c})>0,\qquad
 \limsup_{t\to\infty}q_t(B_R^c)\le s(B_R^c)=0 ,
\end{equation}
a contradiction.
\end{proof}

\subsubsection{Restriction to a compact convex domain}
Carlier, Chizat, and Laborde~\cite[\S4.2]{ccl} ask whether the
flow on a compact convex set converges to the minimizer. For a
nonatomic target the obstruction for finitely supported initial
laws is immediate. The following corollary, together with the
construction in Subsections~\ref{sec:realization}--\ref{sec:conclude},
gives a negative answer in every dimension $d\ge3$ for the quadratic
cost even when the initial law has a smooth density. In the
normalization of \cite{ccl}, taking $c(x,y)=|x-y|^2/(2\eps)$
divides $S_\eps$ by $\eps$ and merely rescales time.
On $\R^d$, Corollary~\ref{compression} shows that the absolute
continuity of the initial law suggested in \cite[\S6]{hl} does
not suffice either.

\begin{corollary}\label{ball}
If \eqref{eq:strict-sites} holds for a target $p_*\in\mathcal C_{m,L}$,
there is also a counterexample on a compact convex ball. The target
there is the restriction of $p_*$ renormalized to have mass one.
The initial density may be taken smooth and supported in the interior.
\end{corollary}
\begin{proof}
We choose disjoint closed balls $K_i$ around the sites such that
$p_*(K)<1/4$ for $K=\bigcup_i K_i$. Fix $0<h_*<2/\Lambda_*$ and apply
Lemma~\ref{lem:strict-force} with $r$ smaller than the radii of
these balls. Put
\begin{equation}
 D_R=\overline B(0,R),\qquad p_R=\frac{\ind_{D_R}p_*}{p_*(D_R)} .
\end{equation}
Since $p_R\to p_*$ in $W_2$ with a common Gaussian moment bound,
\eqref{eq:transfer-trim} gives
\begin{equation}
 \sup_{\supp q\subset K}\|V_{q,p_R}-V_{q,p_*}\|_{L^\infty(K)}
 \longrightarrow0 .
\end{equation}
Fix $R$ so large that this supremum is below $b_0$, that
$K\subset\operatorname{int} D_R$, and that $p_*(D_R)>1/2$.
We take smooth probability densities $\rho_i$ supported in
$B(z_i,c_0)\cap\operatorname{int}K_i$ and put $q_0=\sum_i a_i\rho_i$.
We group the initial positions according to the balls $K_i$ in which they lie.
While the positions are in
$K$, the difference of the two fields is a forcing term bounded by $b_0$.
Lemma~\ref{lem:strict-force}, applied
inductively, keeps every Euler approximation with steps at most $h_*$
in the respective $K_i$.

We give the passage to the flow since $p_R$ has a boundary.
For $\supp q\subset K$, \eqref{rowcov} and boundedness of both
supports give
\begin{equation}
 \|V_{q,p_R}\|_\infty\le 2R,\qquad
 \|D_xV_{q,p_R}\|_\infty\le 2R^2/\eps .
\end{equation}
Write $\Phi^h_t$ for the piecewise affine interpolation of the Euler
maps with constant step $h$. On the initial support, for $t,u\le T$,
\begin{equation}
 |\Phi^h_t(x)-\Phi^h_u(y)|
 \le 2R|t-u|+\exp(2R^2 T/\eps)|x-y|.
\end{equation}
Since the $K_i$ are convex, the interpolated maps stay in the same
balls. Extract a locally uniform limit as $h\downarrow0$ by
Arzel\`a--Ascoli. Passing in the integral equation by
Lemma~\ref{row} and dominated convergence gives a solution.

For uniqueness, every exponential tilt $\rho_v$ of a conditional
law with second marginal $p_R$ is supported in $D_R$. Hence,
$\Var_{\rho_v}(a\cdot Y)\le R^2|a|^2$. Repeating the integration
of the variance in Lemma~\ref{lip} gives
\begin{equation}
 \KL(\rho'\mid\rho)\ge\frac1{2R^2}\left|\int y\dd(\rho'-\rho)\right|^2 .
\end{equation}
The rest of that proof gives \eqref{onesided} with constant
$R^2/\eps$, and uniqueness follows by Gronwall's inequality.
The characteristics stay in the interior of $D_R$, so the constraint
to $D_R$ is inactive. Finally,
\begin{equation}
 q_t(K)=1,\qquad p_R(K)=p_*(K)/p_*(D_R)<1/2 ,
\end{equation}
which excludes even weak convergence by the closed-set inequality.
\end{proof}

\subsection{Constructing the two optimal plans}\label{sec:realization}
To apply Theorem~\ref{thm:strict-transfer} we must find both $s$ and
$p$. In particular, at each site the two conditional means must
agree, while their spatial derivatives must satisfy a strict inequality.
We show how to impose both requirements by prescribing two
Laplace transforms.

\subsubsection{Prescribing the two factors}
Given a nonzero, finitely
supported positive measure $\sigma=\sum_i\sigma_i\delta_{x_i}$ and
a nonzero positive measure $\beta$ with a Gaussian moment, set
\begin{equation}
 G(x)=\int e^{x\cdot y/\eps}\dd \sigma(y),\qquad
 F(x)=\int e^{x\cdot y/\eps}\dd \beta(y),\qquad
 Z_\sigma=\sum_i \sigma_i G(x_i).
\end{equation}
Define the probability measures $s,p$ by
\begin{equation}\label{eq:density-inverse}
 s_i=\frac{\sigma_i G(x_i)}{Z_\sigma},\qquad s=\sum_i s_i\delta_{x_i},
 \qquad p(\mathrm dy)=\sum_i\frac{s_i}{F(x_i)} e^{x_i\cdot y/\eps}\,\beta(\mathrm dy).
\end{equation}
Thus, $x_i$ and $s_i$ denote the sites and masses of $s$, respectively.
We will use $z_i$ for the rescaled site and $a$ for the spatial scale.
The corresponding self and cross plans are
\begin{align}
 \pi_{s,s}(\mathrm dx,\mathrm dy)
 &=Z_\sigma^{-1}e^{x\cdot y/\eps}\sigma(\mathrm dx)\sigma(\mathrm dy),\\
 \pi_{s,p}(\mathrm dx,\mathrm dy)
 &=\sum_i\frac{s_i}{F(x_i)}\delta_{x_i}(\mathrm dx)
                       e^{x_i\cdot y/\eps}\beta(\mathrm dy).
\end{align}
Their marginals follow from \eqref{eq:density-inverse}, and
\begin{align}
 \frac{\dd\pi_{s,s}}{\dd(s\otimes s)}(x_i,x_j)
 &=\frac{Z_\sigma e^{x_i\cdot x_j/\eps}}{G(x_i)G(x_j)},\\
 \frac{\dd\pi_{s,p}}{\dd(s\otimes p)}(x_i,y)
 &=\frac{e^{x_i\cdot y/\eps}}
          {F(x_i)\sum_j s_j e^{x_j\cdot y/\eps}/F(x_j)} .
\end{align}
The logarithm of the sum in the second line grows at most linearly.
Both plans are therefore optimal by \eqref{optimality}. Taking
conditional means and differentiating with the laws fixed gives
\begin{equation}\label{eq:physical-sign}
 V_{s,p}(x)=\frac{\int y e^{x\cdot y/\eps}\dd\beta(y)}{F(x)}
          -\frac{\int y e^{x\cdot y/\eps}\dd\sigma(y)}{G(x)}
          =\eps\nabla_x\log(F/G)(x).
\end{equation}
Thus, it suffices that each $x_i$ be a nondegenerate local maximum
of $F/G$. The values at these maxima need not be the same.
We will use this freedom in dimensions three through five and
when taking products to cover dimensions six through eight.

\subsubsection{The Gaussian change of variables}
After an orthogonal change of coordinates, we may write a positive definite Gaussian
precision matrix as $\Lambda=\operatorname{diag}(\lambda_i)$.
Define $\alpha_i\in(0,1)$, $A$, and $D$ by
\begin{equation}
 \eps\lambda_i=\frac{1-\alpha_i^2}{\alpha_i},\qquad
 A=\operatorname{diag}(\alpha_i),\qquad D=(\eps A)^{1/2}.
\end{equation}
Thus, $\Lambda=D^{-1}(I-A^2)D^{-1}$. Put
$\alpha_-=\min_i\alpha_i$, $\alpha_+=\max_i\alpha_i$.
We prescribe the two measures in the coordinates $x=Dz,\ y=Dw$,
for which $x\cdot y/\eps=z^{\mathrm T}Aw$. We will return to $x,y$
when computing the derivative in \eqref{eq:strict-sites}.

In particular,
\begin{equation}
 z^{\mathrm T}Aw-\tfrac12|w|^2
 =\tfrac12|Az|^2-\tfrac12|w-Az|^2,\qquad
 \tfrac12(|w|^2-|Aw|^2)=\tfrac12y^{\mathrm T}\Lambda y .
\end{equation}
Let $g$ be the standard Gaussian density, $H$ convolution by $g$,
and $\gamma_\Lambda$ the centered Gaussian density of precision
$\Lambda$. Suppose $u$ is real, bounded below by a positive constant and
of the form
\begin{equation}
 u(w)=\int e^{\mathrm i\eta\cdot w}\dd\widehat u(\eta),\qquad
 \supp\widehat u\subset\overline B_K,\qquad
 |\widehat u|(\R^d)<\infty .
\end{equation}
Here, $\widehat u$ denotes the finite Fourier measure, with the
Fourier inversion constant included.
Such $u$ is analytic and
has bounded derivatives of each finite order. Define
\begin{equation}\label{eq:background}
 b_u(y)=Z_u^{-1}\gamma_\Lambda(y)u(w)(Hu)(Aw),\qquad w=D^{-1}y,
\end{equation}
where $Z_u$ is the normalizing integral. We call $b_u$ the background
density with factor $u$. It is the density one would
obtain before discretization if both factors in the $w$ coordinates
were $g(w)u(w)\dd w$. Indeed, their common Laplace transform at $Dz$
would be $e^{|Az|^2/2}(Hu)(Az)$. Our task is to discretize the
self factor while changing the density \eqref{eq:background} as
little as possible.

By a cubature on a torus we mean a probability measure supported
on finitely many distinct nodes. The next proposition separates
the construction of the plans from the choice of the nodes. The
latter will enter through two frequency bounds, one for integration
and one for interpolation.

\begin{proposition}\label{prop:background}
Let $\mathcal L$ be any full-rank lattice of periods in $\R^d$.
The frequencies are the vectors $\ell$ with
$\ell\cdot\mathcal L\subset 2\pi\mathbb Z$. Suppose a positive
cubature with nodes $w_i$ and weights $\omega_i$ on $\R^d/\mathcal L$
cancels all nonzero frequencies with $|\ell|^2<M_g$. Suppose further
that there exist $c,C>0$ and $J\ge0$ such that for every sufficiently
small $t>0$ there are points $w_i(t)$ and a real trigonometric polynomial
\begin{equation}
 P_t(w)=\sum_{|\ell|^2\le n_0}\widehat P_t(\ell)e^{\mathrm i\ell\cdot w},
 \qquad \sum_\ell|\widehat P_t(\ell)|\le Ct^{-J},
\end{equation}
satisfying, for every $i$ and a suitable choice of lifts to $\R^d$,
\begin{equation}
 |w_i(t)-w_i|\le Ct,\qquad
 \nabla P_t(w_i(t))=0,\qquad D^2P_t(w_i(t))\preceq-cI_d .
\end{equation}
If
\begin{equation}
                            n_0/\alpha_-^2<M_g ,
\end{equation}
there exist non-Gaussian, positive, analytic densities $p_a$ and
finitely supported probability measures $s_a$ satisfying \eqref{eq:strict-sites} at
coefficient $\eps$ with
\begin{equation}
 \|\log(p_a/b_u)\|_{C_b^j}\longrightarrow0\quad (j=0,1,\ldots),
        \qquad W_2(s_a,b_u)\longrightarrow0
          \qquad(a\downarrow0).
\end{equation}
We impose no condition on the values of $P_t$ at the displaced nodes.
Here, $\kappa>0$ in \eqref{eq:strict-sites} may depend on $a$.
\end{proposition}

By \eqref{eq:physical-sign}, we want to place the sites at strict
local maxima of $F/G$. We will first arrange that $(F-G)/G$ is
close to a small multiple of $P_t$ in the rescaled variables.
There are two reasons for moving the sites in the course of the proof.

The first displacement is necessary even for the interpolation
problem on the torus. Indeed, $n_0<M_g$, so the cubature integrates
$\Delta P_t$ exactly. Since the latter has mean zero,
\begin{equation}
 \sum_i\omega_i\Delta P_t(w_i)=0 .
\end{equation}
In particular, the Hessian cannot be negative definite at all the
original nodes. We next show that the sum of the absolute values of the
coefficients must grow at least as fast as $t^{-1}$.
Using the Hessian bound at the displaced nodes, we obtain
\begin{align}
 dc&\le-\sum_i\omega_i\Delta P_t(w_i(t))
     =\sum_i\omega_i\big(\Delta P_t(w_i)-\Delta P_t(w_i(t))\big)\notag\\
   &\le Ct\|\nabla\Delta P_t\|_\infty
     \le Ct\, n_0^{3/2}\sum_\ell|\widehat P_t(\ell)|.
\end{align}
The constructions in
Lemmas~\ref{lem:three}--\ref{lem:nine}
attain this order.

The second displacement corrects the error in approximating
$(F-G)/G$. Truncating the periodic array breaks the translation
symmetry, so a single correction on the torus need no longer suffice.
We therefore allow each retained site to move independently. We will show that the required
motions are small enough to preserve the sign of the Hessians.

\subsubsection{The periodic array}
Let $a>0$ be the spatial scale. First choose $\delta>0$ and
$\theta_0,\theta_1,\theta_2$ such that
\begin{equation}
 u_*:=\frac{\sqrt{n_0}}{\alpha_-}+\delta<\theta_0<\theta_1<\theta_2<\sqrt{M_g}.
\end{equation}
We will invert Gaussian convolution up to frequency $u_*/a$.
Since $\theta_0>u_*$, the damping of the frequencies above
$\theta_0/a$ more than compensates for the cost of this inversion.

Fix $B,L_1>J+2$. In terms of two constants $b,B_0>0$ to be chosen
below, set
\begin{equation}
 \begin{array}{ll}
  \text{displacement on the torus} & t=e^{-b/a^2},\\[2pt]
  \text{radius of each independent motion} & r_a=t^{L_1},\\[2pt]
  \text{amplitude in }(F-G)/G & \ell_a=e^{-u_*^2/(2a^2)}t^B,\\[2pt]
  \text{truncation radius} & R=B_0/a .
 \end{array}
\end{equation}
The choices of $B$ and $L_1$ ensure, respectively, that
\begin{equation}
 \ell_a e^{u_*^2/(2a^2)}t^{-J}=t^{B-J}\to0,\qquad
 \frac{r_a}{a}t^{-J}=\frac{t^{L_1-J}}a\to0 .
\end{equation}
The first estimate controls the size of the inverse convolution,
the second the variation of $D^2P_t$ during the independent motions.
Choose $b$ small enough that
\begin{equation}
 (B+2L_1)b<(\theta_0^2-u_*^2)/2,\qquad
 (J+2L_1+1)b<\delta^2/16 .
\end{equation}
These inequalities will make both errors in \eqref{eq:residual}
$o(\ell_a r_a^2)$. We choose $B_0$ large at the truncation step
and then let $a\downarrow0$.

Let $\Omega$ be a fundamental parallelepiped of $\mathcal L$.
Place mass $a^d|\Omega|\omega_i$ at each point
\begin{equation}
              a(w_i(t)+m),\qquad m\in\mathcal L .
\end{equation}
This gives a periodic measure of spatial average one. Retain the
points in $[-R,R]^d$, relabel them as $z_i^0$ and let $m_i$
denote their masses. The independent motions are parametrized by
\begin{equation}
 X=(z_i)_i\in\prod_i\overline B(z_i^0,r_a),\qquad
 \mu_X^R=\sum_i m_i\delta_{z_i}.
\end{equation}
Leave the other points fixed. Write $\mu_X$ for the entire array after these motions. All locations remain
distinct, since the unperturbed cubature has finitely many
distinct nodes and $r_a=o(a)$. Every cube of side $a$ has mass
at most $Ca^d$. Every point of the retained box is within $Ca$
of a retained site. Indeed, the original periodic array has
covering radius at most $a\,\operatorname{diam}(\Omega)$.
First move the point into the box by at least this distance
from each face, changing each coordinate by at most this distance.
The nearest original site is retained, and the additional
displacement is at most $r_a$. These bounds hold for oblique
lattices and orthogonal products of lattices.
All the estimates below are uniform in the allowed motions.

\subsubsection{Two Fourier estimates}
Choose a smooth real radial multiplier $T_a$ with symbol
$\vartheta(a\xi)$ equal to one on $|a\xi|\le\theta_1$ and zero
on $|a\xi|\ge\theta_2$. The two estimates we need for each $j\ge0$
are
\begin{align}
 \|T_a\mu_X-1\|_{C_b^j}
     &\le C_j(a^{-j}t+a^{-j-1}r_a),\label{eq:low}\\
 \|H[u(T_a-I)\mu_X]\|_{C_b^j}
     &\le C_j a^{-C_j}e^{-\theta_0^2/(2a^2)}.\label{eq:high}
\end{align}
Before the independent motions, the Fourier coefficient of the array
at $\ell/a$ is the integral of the corresponding character against
the displaced cubature. Indeed, integration over a period cell
and division by $a^d|\Omega|$ give
\begin{equation}
 \sum_i \omega_i e^{-\mathrm i\ell\cdot w_i(t)}
  =\sum_i \omega_i e^{-\mathrm i\ell\cdot w_i(0)}+O(|\ell|t).
\end{equation}
Here, $w_i(0)$ denotes the original node. Only finitely many $\ell$
satisfy $|\ell|\le\theta_2$, and the last sum vanishes for every
nonzero such $\ell$. For the motions use the
mean value theorem on the kernel of $T_a$, whose derivatives of
order $j+1$ are bounded by
$C_j a^{-d-j-1}(1+|x|/a)^{-d-1}$.
Indeed, if $K_a$ denotes the kernel and $\mu^0$ the array
before these motions, for $|\beta|=j$ we get
\begin{align}
 |\partial^\beta T_a(\mu_X-\mu^0)(x)|
 &\le r_a\int\sup_{|e|\le r_a}
        |\nabla\partial^\beta K_a(x-y+e)|\dd\mu^0(y)\notag\\
 &\le C_jr_a a^{-d-j-1}\sum_{k\in\mathbb Z^d}a^d(1+|k|)^{-d-1}
 \le C'_jr_a a^{-j-1}.
\end{align}
Here, we sum over cubes $x+a(k+[0,1)^d)$. This proves \eqref{eq:low}.
For \eqref{eq:high} first take $u(w)=e^{i\eta\cdot w}$ with
$|\eta|\le K$ on the fixed Fourier support. Up to the modulation
$e^{i\eta\cdot w}$ the multiplier acting on the array is
\begin{equation}
              e^{-|\xi+\eta|^2/2}(\vartheta(a\xi)-1).
\end{equation}
The support lies in $|\xi|\ge\theta_1/a$. Thus, after multiplication
by a polynomial of any fixed degree, the $L^1$ norms of its
derivatives through order $d+1$ are at most
$Ca^{-C}e^{-\theta_0^2/(2a^2)}$. Indeed, for every fixed $N$ and $a$ sufficiently small,
\begin{align}
 \int_{|\xi|\ge\theta_1/a}(1+|\xi|)^N e^{-|\xi+\eta|^2/2}\dd\xi
 &\le C_N\int_{|v|\ge(\theta_1+\theta_0)/(2a)}
                   (1+|v|)^N e^{-|v|^2/2}\dd v\notag\\
 &\le C'_N e^{-\theta_0^2/(2a^2)} .
\end{align} Fourier inversion and $d+1$ integrations by parts give the
same bound times $(1+|w|)^{-d-1}$ for the kernel and its required
derivatives. Summing over unit cubes and integrating
in $\widehat u$, we obtain \eqref{eq:high}.

Put $\rho_X=H(u\mu_X)$ and $\rho_R=H(u\mu_X^R)$. The two estimates give
\begin{equation}
 \rho_X-Hu=H[u(T_a\mu_X-1)]-H[u(T_a-I)\mu_X]\longrightarrow0
 \quad\text{in }C_b^j .
\end{equation}

\subsubsection{Inverting the Gaussian convolution}
We want the oscillatory term in $F-G$ to be proportional to $G$
before dividing by $G$. To this end we need an approximation to
$\rho_X$ with a smaller Fourier support. Denote by $\Psi_X$ the
result of applying to $\rho_X$ a smooth even real Fourier multiplier
equal to one on $|a\xi|\le\delta/2$ and zero on $|a\xi|\ge\delta$.
The argument of \eqref{eq:high} with no modulation applied to
$u\mu_X$ gives, for each fixed $j$,
\begin{equation}
       \|\Psi_X-\rho_X\|_{C_b^j}
        \le C_j a^{-C_j}e^{-\delta^2/(16a^2)} .
\end{equation}
Indeed, the discarded multiplier includes $e^{-|\xi|^2/2}$
on $|\xi|\ge\delta/(2a)$ and the measure has uniformly bounded
mass in each unit cube.

Both $T_a\mu_X$ and $\Psi_X$ have finite Fourier measures of
compact support, with total variation bounded by a polynomial
in $a^{-1}$. To see this, the periodic part of the array has
Fourier coefficients bounded by one on the scaled reciprocal
lattice. For $\Psi_X$, these give translates of the fixed measure
$\widehat u$, multiplied by the Gaussian and the cutoff. Only
finitely many translates meet the cutoff, since $|\eta|\le K$
and the lattice is scaled by $1/a$. The same argument applies
to $T_a\mu_X$ without the $u$ factor. For the independent displacements, writing $\mu^0$ for the
periodic array before those displacements, we have
\begin{align}
 \mu_X-\mu^0&=\sum_i m_i(\delta_{z_i}-\delta_{z_i^0}),\\
 \|\mu_X-\mu^0\|_{\rm TV}+\|u(\mu_X-\mu^0)\|_{\rm TV}
 &\le 2(1+\|u\|_\infty)\sum_i m_i\le C(R+1)^d .
\end{align}
Here, the norm is the total mass of the variation measure.
The Fourier transforms of the differences are bounded by this
quantity on a ball of volume $O(a^{-d})$. At fixed $a$
the Fourier measures of the cutoff functions depend continuously
in total variation on the finitely many displacements, by dominated
convergence for these Fourier densities.

The displacement of the nodes on the torus spoils the exact
cancellation in the cubature. Even for $j=0$, the bound in
\eqref{eq:low} is only $O(t)$, whereas $\ell_a=o(t)$. We therefore
include the low frequencies of the array in the second factor as
well. More precisely, put
\begin{equation}
 c_X(w)=u(w)T_a\mu_X(w)+\ell_a
       H^{-1}\!\left[\Psi_X(\,\cdot\,)
             P_t(A^{-1}(\,\cdot\,)/a)\right](w).
\end{equation}
Here, $H^{-1}$ multiplies the indicated compact Fourier measure
by $e^{|\xi|^2/2}$. Indeed, the product in brackets has frequency
support in $|a\xi|\le\delta+\sqrt{n_0}/\alpha_-=u_*$ by the triangle
inequality, and Fourier mass at most $C a^{-C}t^{-J}$ from the
coefficient bound. Thus, $c_X$ is real analytic and the added
term has $C_b^j$ norm bounded by
\begin{equation}
 C_j a^{-C_j}\ell_a t^{-J}e^{u_*^2/(2a^2)}
     = C_j a^{-C_j}e^{-(B-J)b/a^2}.
\end{equation}
In particular, $c_X-u\to0$ in all these norms by \eqref{eq:low}
and $c_X$ is strictly positive for small $a$. The cancellation
we need is now explicit. Since $\rho_X=H(u\mu_X)$,
\begin{align}
 Hc_X(w)-\rho_X(w)
 &=H[u(T_a-I)\mu_X](w)+\ell_a\Psi_X(w)P_t(A^{-1}w/a).
\end{align}
The first term is precisely the high frequency error estimated in
\eqref{eq:high}.

\subsubsection{Truncation of the self factor}
Let $\sigma,\beta$ be the pushforwards by $D$ of
\begin{equation}
 g(w)u(w)\dd \mu_X^R(w),\qquad
 g(w)c_X(w)\frac{\rho_X(Aw)}{\rho_R(Aw)}\dd w,
\end{equation}
respectively. The ratio in the second expression will remove
the effect of truncating the array in the final target density.
In particular, $\sigma_i=m_i g(z_i)u(z_i)$ at $x_i=Dz_i$. By
completing the square the two transforms satisfy
\begin{align}
 e^{-|Az|^2/2}G(Dz)&=\rho_R(Az),\\
 e^{-|Az|^2/2}F(Dz)&=\int g(w-Az)c_X(w)
                              \frac{\rho_X(Aw)}{\rho_R(Aw)}\dd w .
\end{align}
We compare the second line to $(Hc_X)(Az)$ uniformly up to two
$z$ derivatives for $|z|_\infty\le R+2r_a$. Here, $X$ is fixed
during differentiation. Choose $1<v<1/\alpha_+$. On
$|w|_\infty\le vR$, every omitted site has distance at least
$(1-v\alpha_+)R$ from $Aw$. Summing Gaussian tails over unit
cubes, also after differentiating, gives
$\rho_R(Aw)=\rho_X(Aw)+O_{C^2}(e^{-cR^2})$ on this region.
The latter heat integral is bounded below uniformly since
$Hu\ge\inf u>0$. This also estimates the first line at $Az$.

For exterior $w$, project $Aw$ onto the box and use one retained
site within $Ca$ of this projection, of mass at least $c a^d$.
With $(s)_+=\max(s,0)$, this gives
\begin{equation}
 \rho_R(Aw)\ge c a^d\exp\left[
      -\tfrac12\sum_j\big((\alpha_j|w_j|-R)_++Ca\big)^2\right].
\end{equation}
To compare this lower bound with the other Gaussian in the
integral, choose $\alpha_+<\alpha'<1$. Then
\begin{align}
 (\alpha_j|w_j|-R)_+
 &\le \alpha_+|w_j-\alpha_j z_j|+2r_a,\\
 \sum_j\big((\alpha_j|w_j|-R)_++Ca\big)^2
 &\le(\alpha')^2|w-Az|^2+C',\\
 \frac{|\partial_z^\nu g(w-Az)|}{\rho_R(Aw)}
 &\le C a^{-d}(1+|w-Az|^2)e^{-(1-(\alpha')^2)|w-Az|^2/2}
 \quad (|\nu|\le2).
\end{align}
The two remaining factors $c_X(w),\rho_X(Aw)$ are uniformly bounded.
Taking $z=0$ shows that $\beta$ has a Gaussian moment.
On the exterior $|w-Az|\ge cR$, so the
integral of the error there is at most $Ca^{-d}e^{-c''R^2}$.
These bounds also justify continuity in $X$ by dominated
convergence at fixed $a$.
Taking $B_0$ large enough and applying \eqref{eq:high}, we obtain
\begin{equation}
 e^{-|Az|^2/2}(F-G)(Dz)=\ell_a\Psi_X(Az) P_t(z/a)
                      +O_{C^2}(a^{-C}e^{-\theta_0^2/(2a^2)}).
\end{equation}
On the box $|z|_\infty\le R+2r_a$, the function $\rho_R(Az)$
has bounded derivatives through order two and a uniform positive
lower bound. Dividing by $e^{-|Az|^2/2}G(Dz)=\rho_R(Az)$ gives
\begin{equation}
 \frac{F-G}{G}(Dz)-\ell_a P_t(z/a)
 =\ell_a P_t(z/a)\frac{\Psi_X(Az)-\rho_R(Az)}{\rho_R(Az)}
    +O_{C^2}\big(a^{-C}e^{-\theta_0^2/(2a^2)}\big).
\end{equation}
Enlarging $B_0$ if
necessary and using the cutoff and truncation bounds, we obtain
\begin{equation}
 \|\Psi_X(A\,\cdot\,)-\rho_R(A\,\cdot\,)\|_{C^2}
             \le Ca^{-C}e^{-\delta^2/(16a^2)} .
\end{equation}
Since $\|P_t(\,\cdot\,/a)\|_{C^2}\le Ca^{-2}t^{-J}$,
we obtain, with the $C^2$ norm taken over $|z|_\infty\le R+2r_a$,
\begin{equation}\label{eq:residual}
\begin{aligned}
 ((F-G)/G)(Dz)&=\ell_a P_t(z/a)+\mathcal R_a(z),\\
 \|\mathcal R_a\|_{C^2}
 &\le Ca^{-C}\left(e^{-\theta_0^2/(2a^2)}
          +\ell_a t^{-J} e^{-\delta^2/(16a^2)}\right)
                                      =o(\ell_a r_a^2).
\end{aligned}
\end{equation}
Indeed, after division by $\ell_a r_a^2$, the two exponentials
in the bound have the form $e^{-\nu_i/a^2}$, where
\begin{equation}
 \nu_1=\tfrac12(\theta_0^2-u_*^2)-(B+2L_1)b>0,
 \qquad
 \nu_2=\delta^2/16-(J+2L_1)b>0 .
\end{equation}
The factor $\Psi_X$ allows us to estimate the ratio itself in
\eqref{eq:residual}, even when the critical values of $P_t$ differ.

\subsubsection{Moving the sites to the critical points}
Let $f_X(z)=\log (F/G)(Dz)$. On $|z-z_i^0|\le2r_a$,
\begin{equation}
 \left\|D^2 P_t(z/a)-D^2 P_t(z_i^0/a)\right\|
      \le C t^{-J} r_a/a=o(1),
\end{equation}
where $D^2P_t$ denotes differentiation in the torus variable.
Write $h(z)=((F-G)/G)(Dz)$. We have $\|h\|_\infty=o(1)$ on
the box since $\ell_a t^{-J}\to0$. By periodicity,
$\nabla P_t(z_i^0/a)=0$ for each $i$. Hence, on $|z-z_i^0|\le2r_a$
\begin{equation}
 |\nabla h(z_i^0)|=o(\ell_a r_a^2),\qquad
 D^2h(z)=\ell_a a^{-2}\big(D^2P_t(z_i^0/a)+o(1)\big).
\end{equation}
Since $D^2P_t(z_i^0/a)\preceq-cI$, we deduce
\begin{align}
 |\nabla f_X(z_i^0)|&=o(\ell_a r_a^2),\\
 D^2 f_X(z)&=\frac{D^2h(z)}{1+h(z)}
    -\frac{\nabla h(z)\otimes\nabla h(z)}{(1+h(z))^2}
    \preceq-c_1\ell_a a^{-2}I .
\end{align}
Consequently, on $|z-z_i^0|=r_a$ we have
\begin{equation}
 (z-z_i^0)\cdot\nabla f_X(z)
       \le o(\ell_a r_a^3)-c_1\ell_a r_a^2/a^2<0 .
\end{equation}
On the product of the closed radius-$r_a$ balls, map $X$ to the
projections of $z_i+\nabla f_X(z_i)$ onto the respective balls.
The continuity in $X$ proved above and Brouwer's theorem give a
fixed point. At a boundary coordinate of such a point, the projection
inequality with test point $z_i^0$ would imply
$(z_i-z_i^0)\cdot\nabla f_X(z_i)\ge0$. Thus, all coordinates are
interior and $\nabla f_X(z_i)=0$ for each $i$. By \eqref{eq:physical-sign},
at $x_i=D z_i$ we get
\begin{equation}
 V_{s,p}(x_i)=0,\qquad
 D_xV_{s,p}(x_i)=\eps D^{-1}D^2 f_X(z_i)D^{-1}
     \preceq -c_1\eps\ell_a a^{-2}\|D\|^{-2}I .
\end{equation}
This is precisely \eqref{eq:strict-sites}. Every mass in
\eqref{eq:density-inverse} is strictly positive.

\subsubsection{Convergence of the two marginals}
At the fixed point, \eqref{eq:density-inverse} gives the density
of $p_a$ in the $w$ variable as
\begin{equation}
 \frac{g(w)c_X(w)\rho_X(Aw)}{Z_\sigma\rho_R(Aw)}
 \sum_i\sigma_i(G/F)(Dz_i)e^{z_i^{\mathrm T}Aw}.
\end{equation}
The sum with $G/F$ replaced by one is $G(Dw)=e^{|Aw|^2/2}\rho_R(Aw)$.
Factoring out this sum cancels $\rho_R(Aw)$, and
$g(w)e^{|Aw|^2/2}$ is proportional to $\gamma_\Lambda(Dw)$.
Returning to $y=Dw$, we obtain
\begin{equation}\label{eq:physical-target}
 p_a(y)\propto\gamma_\Lambda(y)c_X(w)\rho_X(Aw)
  \frac{\sum_i\sigma_i(G/F)(Dz_i)e^{z_i^{\mathrm T}Aw}}
       {\sum_i\sigma_i e^{z_i^{\mathrm T}Aw}} .
\end{equation}
By \eqref{eq:residual}, the coefficients $(G/F)(Dz_i)$
are $1+O(\ell_a t^{-J})$. Hence, the ratio is within
$C\ell_a t^{-J}$ of one uniformly. For completeness, write $L,L_0$ for the numerator and denominator,
respectively, and $\Delta=L/L_0-1$. For every multi-index $\nu$,
\begin{align}
 |\partial^\nu(L-L_0)|&\le C_\nu R^{|\nu|}\ell_a t^{-J}L_0,&
 |\partial^\nu L_0|&\le C_\nu R^{|\nu|}L_0,\\
 L_0\,\partial^\nu\Delta
 &=\partial^\nu(L-L_0)-
   \sum_{0<\beta\le\nu}\binom{\nu}{\beta}
       \partial^\beta L_0\,\partial^{\nu-\beta}\Delta .
\end{align}
The first line follows by differentiating the finite sums, since
$|Az_i|\le CR$. Induction on $|\nu|$ and the chain rule give
\begin{equation}
 \|\partial^\nu\Delta\|_\infty+
 \|\partial^\nu\log(1+\Delta)\|_\infty
 \le C_\nu R^{|\nu|}\ell_a t^{-J}=o(1).
\end{equation}
Also $c_X(w)\rho_X(Aw)$ converges
to $u(w)(Hu)(Aw)$ in $C_b^j$ with a uniform positive lower bound.
For the normalization, if $a_1,a_2$ are positive integrable
functions then
\begin{equation}
 \left|\log\frac{\int a_1}{\int a_2}\right|
    \le\|\log(a_1/a_2)\|_\infty .
\end{equation}
This proves convergence of the normalized log ratio as asserted. Analyticity
holds also for $\rho_X$, since the Gaussian series converges
locally uniformly on the complex space by the unit cube bound.
All denominators are positive on the real space.

The law $s_a$ is the pushforward under $D$ of the normalization of
\begin{equation}
           g(z)e^{|Az|^2/2}u(z)\rho_R(Az)\dd \mu_X^R(z).
\end{equation}
On the retained box $\rho_R(Az)-(Hu)(Az)\to0$ uniformly.
For compactly supported continuous tests the array converges to
Lebesgue measure by the Riemann sum criterion on period cells,
since the cell diameters and the independent displacements tend
to zero. The uniform cube mass bound and the Gaussian envelope
$Ce^{-(1-\alpha_+^2)|z|^2/2}$ give uniform second moment tails
and convergence of the normalizing integral. Thus, $s_a$ converges
in $W_2$ to $b_u$.

Finally, if $p_a$ were Gaussian, then \eqref{trace} and
\eqref{eq:strict-sites} would give $\tr\Cov(s_a)>\tr\Cov(p_a)$.
This contradicts \eqref{s2:compare}. We have proved
Proposition~\ref{prop:background}.\qed

\subsection{Cubature and interpolation}\label{sec:fourier}
We verify the hypotheses of Proposition~\ref{prop:background}.
At scale $a$, the Gaussian multiplier on the nonconstant modes
left by the original cubature is at most $e^{-M_g/(2a^2)}$, whereas
the inverse multiplier for a mode of $P_t$ is at most
$e^{n_0/(2\alpha_-^2a^2)}$. Thus, we seek a cubature and an
interpolant for which
\begin{equation}
 \frac{n_0}{M_g}<\alpha_-^2,\qquad
 \eps\lambda_{\max}(\Lambda)=\frac{1-\alpha_-^2}{\alpha_-}.
\end{equation}
The smaller the ratio on the left, the larger the range of
$\eps\lambda_{\max}(\Lambda)$.

We start with the three-dimensional example described in
Subsection~\ref{results:failure}. The same choice of signed sums also works for $d=4$ after a change of coefficients. Taking
products then leaves only dimension five, for which we use two
three-dimensional subspaces with a common line. We give two
further constructions to enlarge the range of $\eps$. We write
$u\odot v=uv^{\mathrm T}+vu^{\mathrm T}$.

\subsubsection{Cubature in dimensions three and four}

In these two dimensions we
will prescribe only the first and second derivatives at the displaced
nodes. The construction in Subsection~\ref{sec:realization} accommodates
unequal critical values.

\begin{lemma}\label{lem:three}
In dimension $d=3$ or $4$ there is a periodic cubature cancelling
all nonzero frequencies of squared length below $M_g=d/(d+1)$.
There are displacements of the nodes by $O(t)$ and a real
trigonometric polynomial $P_t$ with
\begin{equation}
 \nabla P_t=0,\qquad D^2P_t\preceq-c_d I
\end{equation}
at every displaced node. The coefficient sum in absolute value
is $O_d(t^{-1})$. The ratio of the largest squared frequency used
to $M_g$ is at most $11/12$ for $d=3$ and $7/8$ for $d=4$.
\end{lemma}

We prove Lemma~\ref{lem:three} in this and the next two subsubsections.
Write $n=d+1$, realize Euclidean space isometrically as the
zero-sum hyperplane of $\R^n$, and let $v_i=e_i-\mathbf{1}/n$.
We use the frequency lattice $\tfrac12\sum_i\mathbb Z v_i$.
Take the nodes to be the subgroup on which all $v_i$ are trivial
characters, with uniform weights. Since $v_1/2,\ldots,v_{n-1}/2$ form a lattice basis and
$\sum_i v_i=0$, the nodes are indexed by the $2^{n-1}$ sign lists
\begin{equation}
 \chi_i=\exp(\mathrm i v_i\cdot w/2)\in\{-1,1\},\qquad
 \prod_i\chi_i=1.
\end{equation}
Here and below, a character has nonzero average on the subgroup
if and only if it is identically one there, by translation.
Thus, the frequencies of nonzero average are precisely the
projections of integer vectors $z$. If $z$ is nonconstant and $k$
entries attain its minimum, then
\begin{equation}
 \left|\sum_i z_i v_i\right|^2
 =\sum_i z_i^2-\frac1n\left(\sum_i z_i\right)^2
 =\frac1n\sum_{i<j}(z_i-z_j)^2
 \ge\frac{k(n-k)}n\ge\frac{n-1}n .
\end{equation}

Write $v_S=\sum_{i\in S}v_i$ and $\chi_S=\prod_{i\in S}\chi_i$.
We use frequencies formed from at most three of the $v_i/2$.
For $1\le |S|\le 3$ and $s_i\in\{-1,1\}$,
\begin{equation}
 \left|\frac12\sum_{i\in S}s_i v_i\right|^2
   =\frac14\left(|S|-\frac1n\left(\sum_{i\in S}s_i\right)^2\right)
   \le\frac{3-1/n}{4},
\end{equation}
since three signs have nonzero sum. Dividing by $(n-1)/n$
gives the stated ratios.

\subsubsection{The Hessian in dimensions three and four}
For each triple $S$ use independent uniform signs $s_i$ on $S$
and set $l_s=\tfrac12\sum_{i\in S}s_i v_i$. Take
\begin{equation}
 P_0(x)=8\sum_{|S|=3}\E_s\Big[\Big(\prod_{i\in S}s_i\Big)
                                   \sin(l_s\cdot x)\Big],
 \qquad
 \tau_w=-\sum_{|S|=3}\chi_S v_S.
\end{equation}
At every node both the gradient and the Hessian vanish. Indeed, the
sines vanish, and the expectation of the product of the three signs
times $l_s$ is zero. At the new nodes $w+t \tau_w$ we have
\begin{align}
 -D^2P_0(w+t \tau_w)&=t H(w)+O(t^2),\\
 H(w)&=\sum_{S,T}\chi_{S\triangle T}
   \sum_{i\in S}(-v_i\cdot v_T)\,v_j\odot v_k .
\end{align}
Here, $S,T$ range over triples and $\{j,k\}=S\setminus\{i\}$.
Indeed, for any vector $u$ the only terms with nonzero expectation
below contain each sign twice, so
\begin{equation}
 8\E_s\left[\Big(\prod_{i\in S}s_i\Big)
            (l_s\cdot u)l_sl_s^{\mathrm T}\right]
 =\sum_{i\in S}(v_i\cdot u)v_j\odot v_k .
\end{equation}
Use this identity with $u=\tau_w$ and $\cos(l_s\cdot w)=\chi_S$. The constant part,
from $S=T$, equals
\begin{equation}
 -(1-3/n)(n-2)\sum_{j<k}v_j\odot v_k=(1-3/n)(n-2)I,
\end{equation}
since $\sum v_i=0$ and $\sum v_iv_i^{\mathrm T}=I$ on the hyperplane.

We now add $tP_1$ for a cosine sum $P_1$. At the original nodes
a cosine with frequency $l_s$ on a set $A$ has zero gradient and
negative Hessian $\chi_A l_sl_s^{\mathrm T}$. The coefficient of each
character in $H$ is invariant under permutations preserving the
character. Indeed, permuting the indices permutes the terms indexed
by $(S,T)$ and conjugates their matrices by the same permutation.
For each pair $\{i,j\}$, we can therefore cancel the coefficient
of $\chi_{\{i,j\}}$ or replace it by any scalar multiple of $I$.
To see this, we show that the available rank-one matrices span
the matrices invariant under permutations preserving the pair.

For $n=4$, the two complementary pairs represent the same
character. For $\{i,j,k,l\}=\{1,2,3,4\}$, the three vectors
\begin{equation}
 v_i+v_j,\qquad v_i-v_j,\qquad v_k-v_l
\end{equation}
are orthogonal. Their halves are allowed frequencies.
The transpositions $(i,j)$ and $(k,l)$ independently reverse the
last two vectors and fix the first, so the invariant matrices are
diagonal in this basis.
For $n=5$, the pair and complementary triple represent the same
character. The two pair frequencies supply the squares of
$v_i+v_j$ and $v_i-v_j$. For the complementary triple $T$, sign averaging supplies
the third matrix,
\begin{equation}
 4\E_s[l_s l_s^{\mathrm T}]
 =\sum_{k\in T}v_kv_k^{\mathrm T}
 =I-v_iv_i^{\mathrm T}-v_jv_j^{\mathrm T}.
\end{equation}
On the hyperplane the first two matrices act on the lines spanned
by $v_i+v_j$ and $v_i-v_j$, respectively. The third acts as the
identity on the zero-sum subspace of the triple. These matrices are
therefore independent. They span all invariant symmetric matrices,
since such a matrix has constant diagonal and constant off-diagonal
entries on each block and constant entries between the blocks.
It acts by a scalar on each of the three indicated subspaces. All desired corrections can be made
permutation-invariant as a whole by averaging over the permutations.

For $n=4$, all nonconstant terms of $H$ are pair characters,
so cancelling them leaves $I/2$. For $n=5$, we also have the
characters $\chi_{\{i\}}$ from triples intersecting only at $i$.
Their matrix coefficient is
\begin{equation}
 -\frac25\sum_{j<k,\ j,k\ne i}v_j\odot v_k
       +3\frac35 v_i\odot\sum_{j\ne i}v_j
 =\frac25 I-\frac{22}{5}v_iv_i^{\mathrm T}.
\end{equation}
In fact, each unordered pair among the remaining four indices occurs
once in the first sum and every single index three times in the
second. Remove the last rank-one term by the cosine of frequency
$v_i/2$, and prescribe the coefficient of each pair character
to be $I/5$. The resulting leading matrix is
\begin{equation}
 \left(\frac65+\frac25\sum_i\chi_i+
                 \frac15\sum_{i<j}\chi_i\chi_j\right)I
 \succeq \frac25 I,
\end{equation}
since $\sum_{i<j}\chi_i\chi_j=((\sum_i\chi_i)^2-5)/2$ and the
three possible values $5,1,-3$ for $\sum_i\chi_i$ give scalar
coefficients $26/5,6/5,2/5$, respectively.

\subsubsection{Exact gradients in dimensions three and four}
The gradient of $P_0+tP_1$ at the new nodes is $O(t^2)$.
This table, indexed by the original sign lists, is equivariant
under permutations. Expand it in characters $\chi_A$, with
$A$ and $A^c$ identified. Its constant vector is zero, and the
coefficient at $\chi_A$ is fixed by the stabilizer of its character.
It is thus a multiple of $v_A$ and is zero if $|A|=|A^c|$,
by the interchange of the halves. More explicitly, if $C_A$ is
the coefficient, averaging against $\chi_A$ gives
\begin{equation}
 \pi C_A=C_{\pi A},\qquad C_A=C_{A^c}
\end{equation}
for every permutation $\pi$. Constancy of the entries within each
of $A$ and $A^c$, together with zero sum, gives the claim. At $t=0$, the
gradients of the
permutation-invariant sums
\begin{equation}
        \sum_{|A|=j}\sin(v_A\cdot x/2),\qquad 1\le j<n/2,
\end{equation}
therefore form a basis of equivariant tables, by character
independence. This remains true with bounded inverse at the moved
nodes by continuity. We can therefore correct the gradients exactly by adding
a trigonometric
polynomial whose coefficients and second derivatives are $O(t^2)$. Dividing
the resulting
polynomial by $t$ proves Lemma~\ref{lem:three}.\qed

\subsubsection{Products of cubatures}
Scaling the frequencies in each block by $1/\sqrt{M_g}$, and
the periods and nodes by $\sqrt{M_g}$, gives a common cutoff one.
For the product cubature and the sum of the polynomials,
\begin{equation}
 \int e^{\mathrm i\ell\cdot w}\dd\bigotimes_j\mu_j(w)
 =\prod_j\int e^{\mathrm i\ell_j\cdot w_j}\dd\mu_j(w_j),
 \qquad D^2\Big(\sum_j P_{t,j}(w_j)\Big)=\bigoplus_j D^2P_{t,j}(w_j).
\end{equation}
A nonzero frequency of squared length below one has a nonzero
component below the cutoff in its block. The sum uses frequencies
from one block at a time, so the largest of the ratios suffices.
Since every $d\ge6$ is a sum of threes and fours, $11/12$ suffices
in these dimensions, and $7/8$ suffices for $d=8$.

\subsubsection{Two three-dimensional subspaces with a common line}
\begin{lemma}\label{lem:dimfive}
In dimension five the conclusion of Lemma~\ref{lem:three}
holds with $M_g=3/4$ and squared frequencies at most $11/16$.
\end{lemma}
\begin{proof}
We use two copies of the three-dimensional construction sharing
one vector $v_1=\widetilde v_1$, with the two planes perpendicular to
that vector mutually orthogonal. We take the frequency lattice
generated by all $v_i/2,\widetilde v_i/2$ and the uniform nodes on which
all $v_i,\widetilde v_i$ are trivial characters. This is a full lattice
since $v_1,v_2,v_3,\widetilde v_2,\widetilde v_3$ are independent, with both fourth
vectors determined by the zero sums. Thus, the nodes are the two
sign lists of the preceding construction agreeing at entry one.
In either block the projections perpendicular to the common line
form a regular triangle. In the first block, for $2\le i,j\le4$,
\begin{align}
 b_i&=v_i+\tfrac13v_1,\qquad b_i\cdot b_j=\delta_{ij}-\tfrac13,\\
 \left|\sum_{i=2}^4 k_i b_i\right|^2
 &=\tfrac13\sum_{2\le i<j\le4}(k_i-k_j)^2
 \ge\tfrac23
\end{align}
for every nonconstant integer triple.
When the projection
vanishes the three integer coefficients agree, giving an
integer multiple of $v_1$ before projection. A frequency survives
the cubature precisely when the coefficients of the five independent
half-vectors in the lattice basis are all even, since the five
corresponding signs vary independently. A surviving frequency
with both projections nonzero therefore has squared
length at least $4/3$, and every other surviving frequency lies
in a single block's original lattice. This proves the gap.

We modify the displacement in each block to have a common axial
component depending only on $\chi_1$. In the first block put
\begin{equation}
 b_1=\tfrac43v_1,\qquad b_i=v_i+\tfrac13v_1\quad(2\le i\le4),
 \qquad \tau^{(1)}_w=\sum_i\chi_i b_i .
\end{equation}
Use the analogous formula in the second block. Since $b_i$ for $i>1$
are perpendicular to $v_1$, the two block displacements $\tau^{(1)}_w,\tau^{(2)}_w$
have the same projection $\chi_1 b_1$ on the common line. They are
therefore the orthogonal projections of $\tau^{(1)}_w+\tau^{(2)}_w-\chi_1 b_1$.
Write $\tau_w=\tau^{(1)}_w$ for the displacement in the first block.
It suffices to build a polynomial on each block, then add them.
Indeed, the two blocks span the whole space, so the sum of their
orthogonal projections is positive definite.

We use the same $P_0$ as for $n=4$, doubling just the summand on
the triple omitting index one. Write
\begin{equation}
 T_i(u)=\sum_{j\ne i}(v_j\cdot u)\,v_k\odot v_l,
 \qquad \{k,l\}=\{1,2,3,4\}\setminus\{i,j\}.
\end{equation}
The coefficient of $t$ in $-D^2P_0(w+t\tau_w)$ is now
$2\chi_1 T_1(\tau_w)+\sum_{i>1}\chi_iT_i(\tau_w)$. Its constant term is
\begin{equation}
 2T_1(b_1)+\sum_{i>1}T_i(b_i)
 =-\tfrac23(2v_1v_1^{\mathrm T}-I)
                      +\tfrac43v_1v_1^{\mathrm T}=\tfrac23 I .
\end{equation}
Here, $v_j\cdot b_i=-1/3$ for distinct $i,j>1$, while
$v_1\cdot b_i=0$ for $i>1$. The coefficient of $\chi_1\chi_2$
is
\begin{align}
 &2T_1(b_2)+T_2(b_1)+T_3(b_4)+T_4(b_3)\notag\\
 &\qquad=\tfrac73 v_3\odot v_4+\tfrac43 v_1\odot v_2
               -\tfrac23(v_1+v_2)\odot(v_3+v_4).
\end{align}
Indeed, $v_3+v_4=-(v_1+v_2)$, and for $u=v_1+v_2$,
$u'=v_1-v_2$, $u''=v_3-v_4$ the last expression equals
\begin{equation}
 \tfrac76(uu^{\mathrm T}-u''(u'')^{\mathrm T})
 +\tfrac23(uu^{\mathrm T}-u'(u')^{\mathrm T})+\tfrac43uu^{\mathrm T}.
\end{equation}
The two remaining characters
follow by permutation of indices $2,3,4$. Thus, all nonconstant
terms are removed by the three cosine corrections per pair
character used above, without any permutation assumption.

It remains to correct the gradients. Reversing all the signs
reverses $\tau_w$. The gradient at the shifted node of
each triple sine is its character times an even function of $\tau_w$,
and that of each correcting pair cosine is its character times
an odd function of $\tau_w$. Consequently, the residual gradient table
is odd on sign lists. Its only characters are the four singleton
characters, each equivalent to the complementary triple. The
signed half-sums on each complementary triple span the block
because any three of the $v_i$ are independent. For each character,
we choose three independent frequencies. The corresponding sine
gradients at the original nodes form a basis of all odd vector
tables. They remain odd at the shifted nodes, so continuity again
gives a bounded inverse. The $O(t^2)$ correction and division by
$t$ finish the proof.
\end{proof}

\subsubsection{The cubature and three characters in dimensions nine and higher}

We now work on $\mathbb T^d=\R^d/(2\pi\mathbb Z^d)$. The idea is
again to displace the nodes in order to obtain the desired Hessians
to first order in $t$, then correct the gradients. We use the extra
coordinates to reduce the ratio of the two squared frequencies.

\begin{lemma}\label{lem:nine}
In every dimension $d\ge9$ there is a positive torus cubature
cancelling all nonconstant frequencies of squared length less
than $8$. For its nodes moved by $O(t)$ one can prescribe
\begin{equation}
 P_t=0,\qquad \nabla P_t=0,\qquad D^2P_t\preceq-c_d I
\end{equation}
at all the moved nodes, with squared frequencies at most $6$
and coefficient sum in absolute value $O_d(t^{-1})$.
\end{lemma}

We prove Lemma~\ref{lem:nine} in this and the next two subsubsections.
Use the uniform distribution on the finite subgroup of the torus
generated by $(\pi/2)\mathbf{1}$ and all $\pi b$, where
$b\in\{0,1\}^d$ has even sum over the first eight coordinates.
The frequencies whose characters are identically one on this group
are precisely the integer vectors of coordinate sum divisible by
four for which the set of odd coordinates is either empty or $\{1,\ldots,8\}$.
Indeed, this
is the condition for triviality on the generators. The shift
$(\pi/2)\mathbf 1$ imposes the sum condition. Testing $\pi b$ with
$b=e_j$ for $j>8$ and with $b=e_i+e_j$ for $i<j\le 8$ gives the
two possible sets of odd coordinates. Both pass every remaining parity test.
All other characters average to zero by translation. A nonzero
even vector of squared length less than eight is $\pm2e_j$, which
fails the sum condition. This proves the required cancellation.

Our polynomials use three characters $\xi,\eta,\zeta$ on the
subgroup. Each takes only the values $\pm1$. The following table
specifies the set of odd coordinates of a representative frequency and its
coordinate sum modulo four.
\begin{equation}
 \begin{array}{c|c|c}
 &\text{set of odd coordinates}&\text{sum modulo four}\\ \hline
 \xi &\{1,2,3,9\} &0\\
 \eta&\{4,5\}&2\\
 \zeta&\{6,7\}&2
 \end{array}
\end{equation}
Replacing the set of odd coordinates by its symmetric difference with
$\{1,\ldots,8\}$ leaves the character unchanged if the sum class
is fixed. In particular, the three characters are independent,
since no nonempty product is trivial. Put $U=\{1,2,3\}$,
$W=\{4,5,6,7,8\}$, and
\begin{equation}
           a=e_9,\qquad b=e_4-e_5,\qquad c=e_6-e_7 .
\end{equation}
At each node $w$, take the new position $w+t \tau_w$ with
$\tau_w=\xi(w)a+\eta(w)b+\zeta(w)c$.

\subsubsection{The Hessian in dimensions nine and higher}
For a set $S$ of even size, use the uniform sign vector $l$
supported on $S$, with $l_i=\pm1$ there, conditioned to have
coordinate sum in a specified class $0$ or $2$ modulo four.
We suppress the class in the expectation when it is stipulated
by the character. This fixes exactly the product of the signs,
so that any proper subset consists of independent uniform signs.
Define the sine polynomial in character $\xi$ by
\begin{equation}
 P_\xi(x)=\E_{W\cup\{9\}}[\,l_9\sin(l\cdot x)\,]
          -\E_{U\cup\{9\}}[\,l_9\sin(l\cdot x)\,].
\end{equation}
For $\eta$ use
\begin{equation}
 P_\eta(x)=\sin(b\cdot x)\sum_{k\ne4,5} A_k \cos(2x_k),
 \qquad
 8A_k=\begin{cases}
   3/5 & k\in U,\\
   -4/5& k=6,7,\\
   -3/10& k=8,\\
   1/[10(d-8)]& k\ge9 .
 \end{cases}
\end{equation}
For $P_\zeta$ interchange $(4,5)$ and $(6,7)$, denoting the new
coefficients by $A'_k$. In fact, $\sum A_k=\sum A'_k=0$, as
$3(3/5)-2(4/5)-3/10+1/10=0$. Each individual frequency of
$P_\eta$ is $b\pm2e_k$ up to sign, so it has the claimed character.
The analogous statement holds for $P_\zeta$.
All three polynomials have frequencies of squared length at most
six. At each node $w$ every frequency $l$ in the three sums satisfies
$e^{\mathrm i l\cdot w}=\pm1$. This gives zero values and Hessians.
The gradients vanish by the two zero coefficient sums and the identity
$\E_S[l_9 l]=e_9$ for both terms of $P_\xi$.

Let $P_0=P_\xi+P_\eta+P_\zeta$. Write $T_\xi(u)$ for
the difference of the two expectations defining $P_\xi$ with
$l_9\sin(l\cdot x)$ replaced by $l_9(l\cdot u)ll^{\mathrm T}$.
Write $T_\eta,T_\zeta$ for the corresponding linear matrix maps
using the sine coefficients of $P_\eta,P_\zeta$. Taylor expansion gives
\begin{equation}
 -D^2P_0(w+t \tau_w)
    =t\big(\xi T_\xi(\tau_w)+\eta T_\eta(\tau_w)+\zeta T_\zeta(\tau_w)\big)
       +O_d(t^2),
\end{equation}
where the characters are evaluated at $w$.
The terms with character one in parentheses give
\begin{equation}
 H_*=T_\xi(a)+T_\eta(b)+T_\zeta(c)
 =\operatorname{diag}\big(
         \mathbf1_W-\mathbf1_U+8A+8A'\big),
\end{equation}
with missing entries of $A,A'$ set to zero. Indeed, the first
term uses $\E_S[ll^{\mathrm T}]=\operatorname{diag}(\mathbf1_S)$.
For the second, putting $l=b\pm2e_k$ and averaging over the two
signs gives
\begin{equation}
 T_\eta(u)=\sum_{k\ne4,5}A_k
 \left[(b\cdot u)(bb^{\mathrm T}+4e_k e_k^{\mathrm T})
                    +4u_k(b\odot e_k)\right].
\end{equation}
The third term is given by interchanging the two pairs.
The diagonal of $H_*$ equals $1/5$ on the first seven entries,
$2/5$ at entry eight and $1/[5(d-8)]$ thereafter.

We next cancel every remaining character in the leading Hessian.
Since any four signs from $W\cup\{9\}$ are independent and
$b,c$ vanish on $U\cup\{9\}$, we have
$T_\xi(b)=a\odot b$, $T_\xi(c)=a\odot c$. Thus, the other
three coefficients of the matrix in parentheses are
\begin{equation}
 \begin{array}{c|c}
 \xi\eta &(1+4A_9)\,a\odot b\\
 \xi\zeta&(1+4A'_9)\,a\odot c\\
 \eta\zeta&4(A_6+A'_4)\,b\odot c .
 \end{array}
\end{equation}
For each displayed row there is a cosine polynomial with zero
values and gradients at the original nodes and whose negative
Hessian there is the indicated character times the indicated
matrix. For the first one use the sign vector on
$U\cup\{4,5,9\}$ of sum class two. Then
\begin{equation}
       \E\big[l_9(l_4-l_5)ll^{\mathrm T}\big]=a\odot b .
\end{equation}
The corresponding cosine polynomial is therefore
\begin{equation}
 (1+4A_9)\E\big[l_9(l_4-l_5)\cos(l\cdot x)\big].
\end{equation}
Interchange the two pairs for the second. For the last one take
signs on $\{4,5,6,7\}$ of sum class zero. Their product is one,
so
\begin{equation}
       \E\big[l_4(l_6-l_7)ll^{\mathrm T}\big]=b\odot c.
\end{equation}
For example, in the last expectation the $(4,6)$ and $(4,7)$
entries equal $1$ and $-1$. The product constraint gives
$l_5l_7=l_4l_6$ and $l_5l_6=l_4l_7$, giving the other two
nonzero entries above the diagonal. In each case the weights
have mean zero. Let $P_1$ be the
\emph{negative} of the sum of these three cosine polynomials.
We have proved
\begin{equation}
 -D^2(P_0+tP_1)(w+t \tau_w)=tH_*+O_d(t^2).
\end{equation}
At these points the values and gradients are respectively
$O_d(t^3)$ and $O_d(t^2)$.

\subsubsection{Exact values and gradients in dimensions nine and higher}
On the new nodes
the value table is in the span of the four even products
$1,\xi\eta,\xi\zeta,\eta\zeta$ and each gradient component is
in the span of the four odd products
$\xi,\eta,\zeta,\xi\eta\zeta$. Indeed, for a sine of odd character
$\omega$ its value is $\omega(w)\sin(tl\cdot \tau_w)$, an even
function of the three signs under their simultaneous reversal,
and its gradient involves the cosine instead. Cosines of even
characters give the same two parities. These are all the even
and odd functions on the three-sign cube by character orthogonality.

For $k>9$, the gradient component is already exactly zero.
Indeed, $\tau_w$ has no such component, the only dependence on
$x_k$ is through $\cos(2x_k)$, and $2w_k\in\pi\mathbb Z$.
We make all corrections using just the first nine coordinates.
Choose one cosine for each even character (the constant for the
identity) and nine sines of linearly independent frequencies for
each odd character, always within the same band.
For $\xi$, the two sign sets together span the first nine
coordinates by their second moment matrices. For the other odd
characters use the following lists, selecting a basis in each.
\begin{equation}
 \begin{array}{c|c|c}
 &\text{frequencies}&\text{range of }k\\\hline
 \eta&e_4+e_5,\ b\pm2e_k&1\le k\le9,\ k\ne4,5\\
 \zeta&e_6+e_7,\ c\pm2e_k&1\le k\le9,\ k\ne6,7\\
 \xi\eta\zeta&e_8-e_9,\ e_8+e_9\pm2e_k&1\le k\le7
 \end{array}
\end{equation}
Indeed, $\xi\eta\zeta$ is represented by the set $\{8,9\}$ and sum
class zero. In each row, adding and subtracting the two choices
of signs recovers the indicated pair direction and all remaining
coordinate vectors.
At $t=0$, the four cosines give a basis for the values and have
zero gradients. The $36$ sines have zero values and their gradients
give a basis for the nine components of the odd vector functions.
Let $M_t$ be the matrix taking these $40$ coefficients to the
tables at the moved nodes in the character bases, and $b_t$ the
two tables of $P_0+tP_1$. Since $M_0$ is invertible,
\begin{equation}
 c_t=-M_t^{-1}b_t,\qquad |c_t|\le C_d|b_t|\le C'_dt^2 .
\end{equation}
If $R_t$ is the corresponding correction, then $P_t=t^{-1}(P_0+tP_1+R_t)$
has the prescribed zero values and gradients and
\begin{equation}
 -D^2P_t(w+t\tau_w)=H_*+O_d(t)\succeq c_d I .
\end{equation}
The coefficient sum is $O_d(t^{-1})$. This proves Lemma~\ref{lem:nine}.\qed

\subsubsection{A construction in sufficiently large dimension}
For the last range in \eqref{s2:ranges}, we let the cubature
order grow. Given $k$, we construct a cubature on $\mathbb T^d$
using $O_k(d^k)$ nodes. We then interpolate arbitrary second order
data at this many slightly displaced nodes.

\begin{lemma}\label{lem:cubature}
Fix an integer $k\ge1$. For all sufficiently large $d$, there is
a cubature on $\mathbb T^d$ with at most $C_kd^k$ nodes whose Fourier
coefficients vanish for $0<|\ell|^2<2k+2$.
\end{lemma}
\begin{proof}
This is a consequence of Kuperberg's cubature formula
\cite[Theorem~3.3]{Kuperberg} on the standard torus. Indeed, his
formula is exact through trigonometric degree $2k+1$, and for
$\ell\in\mathbb Z^d$,
\begin{equation}
 0<|\ell|^2<2k+2\quad\Longrightarrow\quad
 1\le\sum_{i=1}^d|\ell_i|\le\sum_{i=1}^d\ell_i^2\le 2k+1.
\end{equation}
We include a short proof using power sums over a finite field
as in that reference. By Bertrand's postulate choose a
prime $\max\{d,k\}<Q\le2d$ and distinct $a_1,\ldots,a_d\in\mathbb F_Q$.
With $(b_0,b_1,\ldots,b_k)$ uniform on
$\mathbb Z/(2k+2)\mathbb Z\times \mathbb F_Q^k$, take the law of
the point with coordinates
\begin{equation}
       w_i=\frac{2\pi b_0}{2k+2}+\frac{2\pi}{Q}\sum_{j=1}^k b_j a_i^j
                 \pmod{2\pi}.
\end{equation}
Suppose $|\ell|^2<2k+2$ and the character has nonzero average.
Since $|\ell|_1\le|\ell|^2\le 2k+1$, averaging over $b_0$ gives
$\sum_i\ell_i=0$. The positive and negative parts of $\ell$ therefore
define two multisets of the $a_i$ of equal cardinality at most $k$.
Averaging over the remaining variables gives
\begin{equation}
 \sum_i(\ell_i)_+ a_i^j=\sum_i(-\ell_i)_+ a_i^j
     \quad\text{in }\mathbb F_Q,\qquad 1\le j\le k .
\end{equation}
Indeed, writing $S_j$ for the common power sums and $e_j^\pm$
for the elementary symmetric functions of the two lists, Newton's
identities give
\begin{equation}
 e_0^\pm=1,\qquad
 j e_j^\pm=\sum_{i=1}^j(-1)^{i-1}S_i e_{j-i}^\pm,\qquad 1\le j\le k .
\end{equation}
Since $Q>k$, the two monic polynomials with the listed roots agree.
The multisets agree, so $\ell=0$. There are at most $(2k+2)Q^k$
distinct nodes.
\end{proof}

\begin{lemma}\label{lem:interpolation}
Fix an integer $k\ge1$ and $L_0>0$. For all sufficiently large $d$,
let $w_1,\ldots,w_N$ be any $N\le L_0d^k$ nodes of $\mathbb T^d$.
For all small $t>0$ there exist nodes $w_i(t)=w_i+O(t)$ and a real
trigonometric polynomial $P_t$ with frequencies $|\ell|^2\le k+3$
such that
\begin{equation}\label{eq:jets}
     P_t(w_i(t))=0,\qquad \nabla P_t(w_i(t))=0,\qquad D^2P_t(w_i(t))=-I_d.
\end{equation}
The coefficients of $P_t$ are bounded by $Ct^{-J}$ for some
finite $J$ depending on the original tuple.
\end{lemma}
\begin{proof}
We first construct one tuple at which we can prescribe all values
and derivatives through order two independently. We use $B=k+4$ blocks
of $r$ coordinates each, choosing a prime $d/(3B)\le r\le d/B$
by Bertrand's postulate. We set the remaining coordinates equal to zero.
Fix an integer $C\ge L_0(3B)^k$ and take $d$ large enough that
$r>\max\{C,B\}$.

Choose distinct $\xi_1,\ldots,\xi_B\in\mathbb F_r$. We label the sites
by polynomials $f$ over $\mathbb F_r$ of degree at most $k$, with
coefficient of degree $k$ in a fixed set of $C$ elements. We index the
coordinates in each block by $\mathbb F_r$. In block $b$, we set the angle
at coordinate $f(\xi_b)$ to zero and the others to $\pi$. Two distinct
labels agree in at most $k$ blocks, since their difference has at most
$k$ roots. There are $Cr^k\ge N$ labels. We retain any $N$ of them.

Fix a site $w^*$ corresponding to $f$ and put
\begin{equation}
 L_b(w)=\frac{1+\cos w_{b,f(\xi_b)}}2,\qquad
 L_I(w)=\prod_{b\in I}L_b(w).
\end{equation}
At any of the sites, $L_b$ equals one in a matching block and vanishes
to second order in an unmatched block. At every other site at least
$|I|-k$ blocks of $I$ are unmatched. At $w^*$, the gradient of each
factor vanishes.

For a coordinate $i$, choose a set $I$ of $k+1$ blocks omitting
the block of $i$. For a pair $i\ne j$ omit both blocks. A coordinate
outside the blocks imposes no restriction. The functions
\begin{equation}
 \sin(w_i)L_I(w),\qquad \sin(w_i)\sin(w_j)L_I(w)
\end{equation}
give respectively a first derivative and a mixed second derivative
at $w^*$, up to sign. Their other derivatives of order at most two
at this point vanish. At every other site an unmatched factor and
at least one sine give a zero of order at least three.

For the diagonal derivative in coordinate $i$ take $|I|=k+2$,
again omitting its block, and use
\begin{equation}
 (\cos w_i-\cos w_i^*)L_I(w).
\end{equation}
Only the desired diagonal derivative is nonzero among the values
and derivatives through order two at all sites. Finally, $L_I$ itself
prescribes a unit value at $w^*$ and vanishes through order two
elsewhere. Correct its diagonal derivatives by the preceding functions.
Every product uses at most $k+3$ distinct coordinates, each with
frequencies in $\{0,\pm1\}$, so the squared frequencies are at most
$k+3$. This proves surjectivity.

Join the original tuple at $t=0$ to the one just constructed at $t=1$
by linear interpolation of angle representatives. In a fixed real
trigonometric basis, choose a maximal minor of the matrix evaluating
all these derivatives and values which is nonzero at $t=1$.
Its determinant is a real analytic function of $t$, so it has finite
order of vanishing $J$ at zero. Its absolute value is at least $ct^J$
for small $t>0$. Set the coefficients outside the minor to zero and
use Cramer's rule to obtain \eqref{eq:jets} and the coefficient bound.
Initially distinct nodes remain distinct for small $t$.
\end{proof}

For $0<\alpha_-<1$ with $\alpha_-^2>1/2$ choose $k$ large enough to have
\begin{equation}\label{eq:gap}
                  (k+3)/\alpha_-^2<2k+2.
\end{equation}
Taking $L_0=C_k$ in Lemma~\ref{lem:interpolation} gives $n_0=k+3$
and $M_g=2k+2$ in Proposition~\ref{prop:background}.

\subsection{Density of targets admitting nonconvergent flows}\label{sec:conclude}

\subsubsection{The admissible ranges in Theorems~\ref{s2:near} and~\ref{s2:dense}}
Let $0<r_*<1$ be an upper bound for $n_0/M_g$. By
$\eps\lambda_{\max}(\Lambda)=(1-\alpha_-^2)/\alpha_-$,
\begin{equation}
 \alpha_-^2>r_*\quad\Longleftrightarrow\quad
 \eps\lambda_{\max}(\Lambda)<\frac{1-r_*}{\sqrt{r_*}} .
\end{equation}
For clarity, we collect the choices made in Subsection~\ref{sec:fourier}.
\begin{equation}
 \begin{array}{c|c|c|c}
 \text{dimension}&\text{construction}& r_* &(1-r_*)/\sqrt{r_*}\\ \hline
 d\ge3&\text{Lemmas \ref{lem:three} and \ref{lem:dimfive}, products}
       &11/12&1/\sqrt{132}\\
 d=4,8&\text{one or two blocks of dimension four}&7/8&1/\sqrt{56}\\
 d\ge9&\text{Lemma \ref{lem:nine}}&3/4&1/\sqrt{12}
 \end{array}
\end{equation}
For the last range in \eqref{s2:ranges} we use
\begin{equation}
 \lim_{k\to\infty}\frac{k+3}{2k+2}=\frac12,\qquad
 \alpha_-^2>\tfrac12
 \quad\Longleftrightarrow\quad \eps\lambda_{\max}(\Lambda)<1/\sqrt2 .
\end{equation}
Thus, we can choose $k$ in \eqref{eq:gap} as a function of
$\eps\lambda_{\max}(\Lambda)$ alone. Lemmas~\ref{lem:cubature}
and~\ref{lem:interpolation} then apply in all dimensions above a
threshold depending only on this parameter.

\subsubsection{Proof of Theorem~\ref{s2:near}}
In \eqref{eq:background} take $u=1$, so that $b_u=\gamma_\Lambda$.
By Proposition~\ref{prop:background}, there are pairs $s_a,p_a$
satisfying \eqref{eq:strict-sites} with
\begin{equation}
 \|\log(p_a/\gamma_\Lambda)\|_{C_b^k}\to0\quad(k\ge0),\qquad
 W_2(s_a,p_a)\le W_2(s_a,\gamma_\Lambda)+W_2(\gamma_\Lambda,p_a)\to0 .
\end{equation}
Indeed, the uniform log ratio estimate gives convergence of both the
densities and their second moments by domination. Taking $k=2$
shows that, for all small $a$,
\begin{equation}
 \tfrac12\lambda_{\min}(\Lambda)I_d\preceq-D^2\log p_a
                  \preceq 2\lambda_{\max}(\Lambda)I_d .
\end{equation}
Fix $a_j\downarrow0$ in this range. For each $j$ apply
Theorem~\ref{thm:strict-transfer} at $s_{a_j},p_{a_j}$ with
$\eta=1/4$ and $h_*=1/\Lambda_*$ computed for that pair. Denote
the resulting initial neighborhood by $\mathcal B_j$ and choose
$\sigma_j>0$ so small that
\begin{equation}
 q_{0,j}=s_{a_j}*\mathcal N(0,\sigma_j^2I_d)\in\mathcal B_j,\qquad
 W_2(q_{0,j},p_{a_j})\le\sqrt d\,\sigma_j+W_2(s_{a_j},p_{a_j})
 \le j^{-1}+W_2(s_{a_j},p_{a_j}).
\end{equation}
The test for this $j$ gives the required bounds for the flow and
the particles, the latter by taking $N_0=\min(N,M)$ in
\eqref{eq:uniform-prefix}. This proves Theorem~\ref{s2:near}.\qed

\subsubsection{Approximation of a prescribed target}\label{sec:self-localization}
In Theorem~\ref{s2:dense} only $m$ enters the restriction on $\eps$.
We will arrange for the potential to agree, up to an additive constant,
with $\lambda|x|^2/2$ outside a large ball, where $m<\lambda<L$.
For such a potential it remains to approximate the density by one
of the form \eqref{eq:background}. The two factors $u$ and $Hu$
there cannot be chosen independently.

\begin{lemma}\label{lem:self}
Let $\lambda,\eps>0$ and $0<\alpha<1$ satisfy
$\eps\lambda=(1-\alpha^2)/\alpha$. For
$f\in C_c^\infty(\R^d)$ let $p_0$ be the normalization of
$\gamma_{\lambda I}e^f$. Then $p_0$ can be approximated by
densities \eqref{eq:background} with $A=\alpha I$ so that
the log density ratios converge to zero in every $C_b^j$.
\end{lemma}

The proof of Lemma~\ref{lem:self} occupies the next three subsubsections.

\subsubsection{The scaling equation}
Let $s=\alpha\eps$ and
\begin{equation}
     P_\alpha h(x)=\int h(\alpha x+z)\,g_s(z)\dd z ,
\end{equation}
where $g_s$ is the centered Gaussian of covariance $s I$.
We first solve
\begin{equation}\label{eq:relative-scaling}
               v+\log P_\alpha(e^v)=f .
\end{equation}
Put $K=\|\nabla f\|_\infty/(1-\alpha)$ and consider the convex
class of functions vanishing at zero with Lipschitz constant at
most $K$. This set is compact for uniform convergence on compact
sets by Arzel\`a--Ascoli and a diagonal argument. Subtract from
$f-\log P_\alpha(e^v)$ its value at zero and call the resulting
function $\mathcal T v$. This map preserves the class. Indeed,
\begin{align}
 |v(\alpha x+z)-v(\alpha x'+z)|&\le\alpha K|x-x'|,\\
 e^{-\alpha K|x-x'|}\le\frac{P_\alpha(e^v)(x)}{P_\alpha(e^v)(x')}
 &\le e^{\alpha K|x-x'|},\qquad
 \Lip(\mathcal T v)\le\|\nabla f\|_\infty+\alpha K=K .
\end{align}
Continuity in the specified topology follows by splitting the
integral at a large radius and using the bound
$e^{K(\alpha|x|+|z|)}$ on the tails.

For completeness we give the fixed point argument. For each
$n$ choose a finite $1/n$-net $(v_i)$ in the class for the
seminorm $\|\cdot\|_{L^\infty(B_n)}$, using open balls. Set
\begin{equation}
 w_i(u)=(n^{-1}-\|u-v_i\|_{L^\infty(B_n)})_+,\qquad
 \Pi_n u=\frac{\sum_i w_i(u)v_i}{\sum_i w_i(u)} .
\end{equation}
By Brouwer's theorem on the convex hull of the $v_i$, there exists
$u_n=\Pi_n\mathcal T u_n$. Thus,
$\|u_n-\mathcal T u_n\|_{L^\infty(B_n)}<1/n$. A subsequential
limit $u$ in the class satisfies $\mathcal T u=u$. Hence, for some
constant $c$,
\begin{equation}
 u+\log P_\alpha(e^u)=f+c,\qquad
 v=u-c/2,\qquad v+\log P_\alpha(e^v)=f .
\end{equation}
The function $v$ is smooth by Gaussian convolution and has
Lipschitz constant at most $K$.

\subsubsection{Decay of the gradient of the scaling potential}
Define $Q_x$ as the probability on $y$ with density
$e^{v(y)}g_s(y-\alpha x)/(P_\alpha e^v)(x)$.
Since $\nabla v$ is bounded and $v$ grows at most linearly,
we may differentiate \eqref{eq:relative-scaling} by translating
the mean, obtaining $\nabla v+\alpha Q\nabla v=\nabla f$.
The series
\begin{equation}
                   \nabla v=\sum_{j=0}^\infty(-\alpha)^j Q^j\nabla f
\end{equation}
converges uniformly since the transition operator has sup norm
one. For its chain $X_j$ from $x$, the increments
$X_{j+1}-\alpha X_j$ have uniformly bounded conditional moments
of any fixed order. Indeed, after subtracting $v(\alpha x)$
from the exponent, the normalizer is at least
$\int e^{-K|z|}g_s(z)\dd z$ and the numerator density at offset
$z$ is bounded by $e^{K|z|}g_s(z)$. Hence,
\begin{equation}
 \|X_j-\alpha^j x\|_2
 \le\sum_{i=0}^{j-1}\alpha^{j-1-i}\|X_{i+1}-\alpha X_i\|_2
 \le C/(1-\alpha).
\end{equation}
Let $\supp(\nabla f)\subset B_{R_f}$ and
$J=\lfloor\log|x|/(2|\log\alpha|)\rfloor$. For $|x|$ large,
\begin{align}
 j\le J\quad&\Longrightarrow\quad
 |\alpha^j x|\ge\sqrt{|x|},\qquad
 \PP_x(X_j\in B_{R_f})
 \le\frac{\E_x|X_j-\alpha^j x|^2}{(\sqrt{|x|}-R_f)^2}
 \le\frac C{|x|},\\
 |\nabla v(x)|&\le\|\nabla f\|_\infty
 \left(\sum_{j=0}^J\alpha^j\PP_x(X_j\in B_{R_f})
       +\sum_{j>J}\alpha^j\right)
 \le C'|x|^{-1/2}.
\end{align}

For $|z|\le\alpha|x|/2$, this gives
$|v(\alpha x+z)-v(\alpha x)|\le C|x|^{-1/2}|z|$.
On the complement use $K|z|$. Integrating the exponential and
using $|e^a-1|\le|a|e^{|a|}$ yields
\begin{equation}
  \log P_\alpha(e^v)(x)=v(\alpha x)+O(|x|^{-1/2}),\qquad
         v(x)+v(\alpha x)=O(|x|^{-1/2})
\end{equation}
outside a sufficiently large ball. Iterate the second relation
until $\alpha^j x$ enters that ball. The sum of the absolute
errors is uniformly bounded by a geometric series counted back
from the last step. More precisely, if $N$ is the first index with
$|\alpha^N x|\le R_0$ for this fixed radius $R_0$ and $|x|> R_0$, then
\begin{equation}
 \sum_{j=0}^{N-1}|\alpha^j x|^{-1/2}
 \le R_0^{-1/2}\sum_{l=0}^{N-1}\alpha^{l/2}
 \le\frac{R_0^{-1/2}}{1-\sqrt{\alpha}} .
\end{equation}
Thus, $v$ is bounded. Every derivative of $P_\alpha e^v$ of
positive order tends to zero at infinity. Indeed, the
corresponding derivative of the Gaussian kernel integrates to
zero, so one may subtract $e^{v(\alpha x)}$ from $e^{v(\alpha x+z)}$
inside the integral and use dominated convergence by the local
gradient decay. Since $P_\alpha e^v$ is bounded below,
\eqref{eq:relative-scaling} shows that all derivatives of $v$ of
positive order tend to zero as well.

\subsubsection{Cutoff in space and in frequency}
We have shown that $\nabla v$ vanishes at infinity. We have no
corresponding estimate for $v$ itself. We therefore choose the
cutoff so that its values at $x$ and $\alpha x$ differ by $o(1)$
uniformly in $x$, preserving the cancellation between $v(x)$ and
$v(\alpha x)$.

Take a smooth cutoff $\chi_R$ equal to one for $|x|\le R$
and zero for $|x|\ge R^2$, by applying a fixed smooth cutoff
to $\log |x|/\log R$. On its transition annulus every derivative
of order $k\ge1$ is bounded by $C_k|x|^{-k}/\log R$. Put
$v_R=\chi_R v$. We claim
\begin{equation}\label{eq:approx-f}
       f_R=v_R+\log P_\alpha(e^{v_R})\longrightarrow f
                         \quad\text{in }C_b^j,\qquad j\ge0.
\end{equation}
For $|x|\le R/2$, the factors $v_R,v$ agree and the difference
of the convolved terms and their derivatives is controlled by
Gaussian tails with $|z|\ge R/2$. On $|x|>R/2$, all derivatives of $v_R$
of positive order tend uniformly to zero, and the same
holds for the logarithm in \eqref{eq:approx-f}. To see the
latter, split the Gaussian integral at $|z|=\alpha R/4$ and
use the decay of the derivatives of $v_R$ of positive order on
$|y|\ge\alpha R/4$ together with uniform bounds on all of
$\R^d$. The same split and the gradient estimate give
$\log P_\alpha(e^{v_R})(x)=v_R(\alpha x)+o(1)$ uniformly on
$|x|>R/2$. Finally,
\begin{equation}
 v_R(x)+v_R(\alpha x)=\chi_R(x)[v(x)+v(\alpha x)]
             +[\chi_R(\alpha x)-\chi_R(x)]v(\alpha x).
\end{equation}
The first term tends uniformly to zero there, and the second is
$O(|\log\alpha|/\log R)$. This proves \eqref{eq:approx-f}.

Take a real Schwartz function $\psi$ of integral one with compact
Fourier support, and let $\psi_\delta(x)=\delta^{-d}\psi(x/\delta)$.
For fixed $R$ put
\begin{equation}
 u_0=1+\psi_\delta*(e^{v_R}-1),\qquad u(w)=u_0(Dw).
\end{equation}
Then $u_0\to e^{v_R}$ in every $C_b^j$ as $\delta\downarrow0$.
In particular, $u_0$ is bounded below by a positive constant for
small $\delta$ and has a compactly supported finite Fourier measure.
Since $D=\sqrt{s}\,I$,
\begin{align}
 (Hu)(A D^{-1}x)&=\int g(z)u_0(\alpha x+\sqrt{s}\,z)\dd z
                  =P_\alpha u_0(x),\\
 \log u_0+\log P_\alpha u_0
 &\longrightarrow v_R+\log P_\alpha e^{v_R}=f_R
                         \quad\text{in }C_b^j .
\end{align}
As in the proof of Proposition~\ref{prop:background}, the error in the logarithm
of the normalizing integral is bounded by the uniform error in the
logarithm of the unnormalized density. Choosing successive approximations through
order $j$ with $j\to\infty$ proves Lemma~\ref{lem:self}.\qed

\subsubsection{Proof of the density assertions in Theorem~\ref{s2:dense}}
Let $c$ be the upper bound on $\eps m$ in the applicable row of
\eqref{s2:ranges}. Choose
\begin{equation}
 \lambda=\tfrac12(m+\min\{L,c/\eps\}),\qquad
 m<\lambda<L,\qquad \eps\lambda<c .
\end{equation}
For $\Lambda=\lambda I_d$, the construction of the first part of
this subsection therefore applies. In the last row the dimension
threshold depends only on $\eps m,\eps L$, since they determine
$\eps\lambda$.

Given a normalized potential $U$, put $Q(x)=\lambda|x|^2/2$ and
$U_\tau=(1-\tau)U+\tau Q$ with $0<\tau<1$. The two Hessian
margins are now at least $\tau\min\{\lambda-m,L-\lambda\}>0$.
Put $f=Q-U_\tau$ and use the logarithmic cutoff of
Lemma~\ref{lem:self}. Then
\begin{align}
 D^2(Q-\chi_R f)
 &= (1-\chi_R)D^2Q+\chi_R D^2U_\tau\notag\\
 &\quad -\nabla\chi_R\otimes\nabla f
       -\nabla f\otimes\nabla\chi_R-f D^2\chi_R .
\end{align}
On the transition annulus the norm of the second line is at most
\begin{equation}
 \frac{C}{\log R}
 \left(\frac{1+|x|}{|x|}+\frac{1+|x|^2}{|x|^2}\right),
\end{equation}
by boundedness of $D^2f$. Choose $R$ after $\tau$ so as to
keep half the margins. We have reduced to a compact smooth
perturbation of the Gaussian potential, with arbitrarily small
error locally through any specified number of derivatives.

All local approximations within the curvature class also converge
in $W_2$. Indeed, if $U_j(0)=0$ and $|\nabla U_j(0)|\le C$, then
\begin{equation}
  -C|x|+m|x|^2/2\le U_j(x)\le C|x|+L|x|^2/2 .
\end{equation}
The normalizers are bounded below and converge by domination,
and so do second moments. Alternatively, couple the common part
of the densities identically and bound the remaining squared
cost by twice the second moment of the absolute difference.

Now use Lemma~\ref{lem:self} and then
Proposition~\ref{prop:background}. At each stage choose the
global log-ratio error through at least order two small enough
to preserve strict margins. We get analytic non-Gaussian targets
$p_a$ and exact finite stationary laws $s_a$ satisfying
\eqref{eq:strict-sites}. For each fixed background,
\begin{equation}
 W_2(p_a,s_a)\le W_2(p_a,b_u)+W_2(b_u,s_a)\longrightarrow0 .
\end{equation}
Here, the first term tends to zero by the uniform log-ratio bound
and the finite second moment of $b_u$. Taking successively more
accurate approximations on larger balls through increasing orders
proves the claimed simultaneous density.

Fix $r>0$ and $0<\eta<1/2$. We now define $\mathcal O_r$ using
\emph{all} pairs $(p_*,s)$ such that
\begin{equation}
 p_*\in\mathcal C_{m,L},\qquad
 s\text{ is a strict finite equilibrium for }p_*
 \text{ at coefficient }\eps,\qquad W_2(s,p_*)<r/3 .
\end{equation}
For each such pair, $p_*$ gives zero mass to the sites of $s$ and
the moment bound of Subsection~\ref{sec:localmoment} holds. We apply
Theorem~\ref{thm:strict-transfer} with $\eps_*=\eps$ and
$h_*=1/\Lambda_*$. We may therefore choose a relative $W_2$ ball $\mathcal U$
about $p_*$ and a $W_2$ ball $\mathcal B$ about $s$, each of radius
less than $r/3$, inside the respective neighborhoods of that theorem.
For every $q_0\in\mathcal B$ and $p\in\mathcal U$,
\begin{equation}
 W_2(q_0,p)\le W_2(q_0,s)+W_2(s,p_*)+W_2(p_*,p)<r .
\end{equation}
The ball $\mathcal B$ contains positive, analytic densities by Gaussian
convolution of $s$. The same test, constants, and interval about $\eps$
work in \eqref{s2:fail} and \eqref{s2:empfail} throughout
$\mathcal B\times\mathcal U$.

Let $\mathcal O_r$ be the union of these relative target balls
$\mathcal U$ over all the above pairs. It is relatively open in
$W_2$. In the approximation just proved we may take
$W_2(p_a,s_a)<r/3$ at each stage, so that $p_a\in\mathcal O_r$.
The analytic members of $\mathcal O_r$ are therefore dense in
both stated topologies.

For the countable intersection, put
\begin{equation}
 \mathcal U_{m,L}=\{U\in C^\infty(\R^d):U(0)=0,\ 
                 mI_d\preceq D^2U\preceq LI_d\},\qquad
 \mathcal P(U)=e^{-U}/\int e^{-U}.
\end{equation}
This is a closed subset of the complete metrizable space of smooth
functions with its local $C^\infty$ topology, and $\mathcal P$ is
continuous into $W_2$ by the quadratic bounds above.
For fixed $\eta$ each $\mathcal P^{-1}(\mathcal O_{1/j})$ is open
and dense. By Baire's theorem,
\begin{equation}
 \overline{\bigcap_{j\ge1}\mathcal P^{-1}(\mathcal O_{1/j})}
 =\mathcal U_{m,L},\qquad
 \overline{\bigcap_{j\ge1}\mathcal O_{1/j}}^{\,W_2}
 =\mathcal C_{m,L},
\end{equation}
where the second closure is relative to $\mathcal C_{m,L}$.
Every target in the intersection admits positive, analytic initial
densities arbitrarily close to it for which convergence fails.\qed

\subsection{Nonconvergence for a single analytic target}\label{sec:analytic}
To finish the proof of Theorem~\ref{s2:dense} we need a single
analytic density in $\bigcap_j\mathcal O_{1/j}$. Baire's theorem
gives no control of analyticity. Moreover, although the approximants
in Subsection~\ref{sec:conclude} are analytic, convergence of all
their derivatives on real compact sets would only give a smooth
limit. The cutoffs in that argument are smooth and the quotient
defining the scaling factor $e^v$ in \eqref{eq:relative-scaling}
could a priori have poles arbitrarily close to $\R^d$.

We will make the successive changes of the densities summable on
compact subsets of a fixed complex neighborhood of $\R^d$.
The covariance estimate of Lemma~\ref{lip} will give a strip
on which the denominator in the formula for $e^v$ has no zeros.
Its width depends only on $\eps$ and $m$. For the numerator we
will only need a holomorphic extension on successively larger
boxes, chosen so that the spatial cutoffs equal one on their
real projections.
Fix $\eta=1/4$, and let $\lambda$
be as in Subsection~\ref{sec:conclude}, with
$\eps\lambda=(1-\alpha^2)/\alpha$. Write
\begin{equation}
 D_j(\varrho)=\{x+\mathrm i\theta\colon |x|_\infty\le j,\ |\theta|\le \varrho\},
 \qquad 0<\varrho<\min\{1/8,\eps\sqrt m/8\}.
\end{equation}
At step $j$ we want uniform approximation on $D_j(\varrho)$ and a new
density holomorphic on a neighborhood of $D_{j+3}(2\varrho)$.

\subsubsection{Holomorphic extension of the scaling factor}
Suppose the current density extends holomorphically past
$D_{j+2}(2\varrho)$ and the Hessians of both its potential and the
Gaussian potential lie between $(m+\mu)I$ and $(L-\mu)I$ for some
$\mu>0$. Cut off the real log ratio to $\gamma_{\lambda I}$ as in
Subsection~\ref{sec:conclude}, using $\chi_T$ with $T$ large.
This reduces the common margin $\mu$ by at most $C/\log T$
and gives convergence in $W_2$ as $T\to\infty$. The resulting
density $p_{\rm cut}$ agrees on the real box and a neighborhood
with the old density times a constant tending to one. Thus, it has
the same local holomorphic extension up to this constant. We never
need a logarithm of the density at complex points.

With the cutoff fixed, let $v$ solve \eqref{eq:relative-scaling} for the
cutoff log ratio before normalization, and write $h=e^v$.
By Lemma~\ref{lem:self} and its proof, $h$ is bounded above and
below by positive constants.

Recall the transition $Q_x$ in that proof. With $s=\alpha\eps$,
the joint law $p_{\rm cut}(x)\dd x\,Q_x(\mathrm dy)$ has density
proportional to
\begin{equation}
 \gamma_{\lambda I}(x)g_s(y-\alpha x)h(x)h(y)
 = C e^{x\cdot y/\eps}
   e^{-(|x|^2+|y|^2)/(2s)}h(x)h(y).
\end{equation}
Here, $\lambda=(1-\alpha^2)/s$. Symmetry gives the second marginal.
By \eqref{optimality}, this is the optimal self plan.
Its one-variable terms are integrable by the bounds on $h$ and
the Gaussian tails. Thus, Lemma~\ref{lip} and its proof give
$\Cov_{Q_x}(Y)\preceq m^{-1}I$. Write
\begin{equation}
 P_\alpha h(z)=(2\pi s)^{-d/2}\int_{\R^d}
 e^{-(y-\alpha z)\cdot(y-\alpha z)/(2s)}h(y)\dd y,
\end{equation}
where the dot product is extended bilinearly. Then
\begin{equation}
 \frac{P_\alpha h(x+i\theta)}{P_\alpha h(x)}
 =e^{\alpha^2|\theta|^2/(2s)}
  \E_{Q_x}\exp\!\left(\frac{i}{\eps}\theta\cdot(Y-\alpha x)\right).
\end{equation}
Removing the phase of the mean leaves a factor satisfying
\begin{equation}
 \left|\E_{Q_x}e^{\mathrm i\theta\cdot(Y-\E_{Q_x}Y)/\eps}-1\right|
 \le\frac{(\theta^{\mathrm T}\Cov_{Q_x}(Y)\theta)^{1/2}}{\eps}
 \le\frac{|\theta|}{\eps\sqrt m}.
\end{equation}
Thus, $P_\alpha h$ has no zeros for $|\theta|\le 2\varrho$. By
\eqref{eq:relative-scaling}, the formula
\begin{equation}
 h(z)=\frac{C p_{\rm cut}(z)}{\gamma_{\lambda I}(z)P_\alpha h(z)}
\end{equation}
extends $h$ holomorphically past $D_{j+2}(2\varrho)$, since the
right-hand side agrees with $h$ on the real box.

\subsubsection{Approximation on a complex neighborhood}
The real cutoff $h_R=e^{v_R}$ in \eqref{eq:approx-f} agrees with
$h$ near the real projection of $D_{j+2}(2\varrho)$ for large $R$.
Also $P_\alpha h_R\to P_\alpha h$ uniformly on $D_{j+2}(2\varrho)$
by domination in the complex Gaussian integral. Approximate $h_R$ by a factor with
compact Fourier support both in real $C_b^2$ and uniformly on $D_j(\varrho)$.
First smooth $h_R-1$ by the Gaussian $g_\tau$ of covariance
$\tau I$ as $\tau\downarrow0$. This gives convergence in $C_b^2$
on the real space by smoothness and compact support of $h_R-1$.
For $x+i\theta\in D_j(\varrho)$ shift the integral over $x+[-1,1]^d$ by
$i\theta$, one coordinate at a time. This is legitimate since the
shift and all intermediate contours lie in $D_{j+2}(2\varrho)$, where
$h$ extends $h_R$. Indeed, for $z=x+\mathrm i\theta$ and a point $y+\mathrm i\nu$
on a side face,
\begin{equation}
 |g_\tau(z-y-\mathrm i\nu)|
 =(2\pi\tau)^{-d/2}
 e^{-(|x-y|^2-|\theta-\nu|^2)/(2\tau)}
 \le (2\pi\tau)^{-d/2}e^{-(1-\varrho^2)/(2\tau)} .
\end{equation}
The integral on the real exterior is bounded by
\begin{equation}
 C e^{\varrho^2/(2\tau)}\int_{|z|\ge1}g_\tau(z)\dd z
 \le C' e^{-(1-2\varrho^2)/(4\tau)} .
\end{equation}
On the shifted cube the integral becomes
\begin{equation}
 \int_{[-1,1]^d}g_\tau(z)\big(h(x+i\theta+z)-1\big)\dd z ,
\end{equation}
which converges uniformly to $h(x+i\theta)-1$ by uniform
continuity on the larger box. More explicitly, with $\chi$ a smooth even cutoff equal to one
near zero and $\widehat{h_R-1}$ the Fourier transform, put
\begin{equation}
 u_{\tau,N}(z)=1+(2\pi)^{-d}\int e^{\mathrm i z\cdot\xi}
   \chi(\xi/N)e^{-\tau|\xi|^2/2}\widehat{h_R-1}(\xi)\dd\xi .
\end{equation}
For fixed $\tau$, the error made by inserting $\chi(\xi/N)$ on
$D_j(\varrho)$ is at most
\begin{equation}
 C_R\int|1-\chi(\xi/N)|e^{\varrho|\xi|-\tau|\xi|^2/2}\dd\xi
 \longrightarrow0 .
\end{equation}
On the real space the same estimate with $1+|\xi|^2$ in place
of $e^{\varrho|\xi|}$ gives convergence through two derivatives.
Convergence after applying $P_\alpha$ follows from
\begin{equation}
 |P_\alpha g(x+i\theta)|\le e^{\alpha^2|\theta|^2/(2s)}\|g\|_\infty .
\end{equation}
Positivity on the real space and strict curvature margins persist.
Consequently, for fixed $p_{\rm cut}$ the backgrounds approximate
$p_{\rm cut}$ uniformly on $D_j(\varrho)$ and in the real $C_b^2$ norm
of the log ratio. In particular, the normalizers converge as in
Lemma~\ref{lem:self}, and the real $W_2$ error tends to zero.

\subsubsection{Approximation by targets admitting a strict finite equilibrium}
Fix such a background. We show that $p_a\to b_u$ uniformly on any
fixed box $D_\ell(2\varrho)$ as $a\downarrow0$, using \eqref{eq:physical-target}. First, $c_X-u\to0$
on fixed complex boxes. Before the independent motions, the nonconstant
frequencies retained by $T_a$ have coefficients $O(t)$ by \eqref{eq:low}
and its proof. For the independent motions, the absolute value of the Fourier
transform of the change in the measure, up to a fixed convention
for the Fourier constant, is bounded by
\begin{equation}
 \left|\sum_i m_i(e^{-\mathrm i\xi\cdot z_i}
                       -e^{-\mathrm i\xi\cdot z_i^0})\right|
 \le|\xi|r_a\sum_i m_i\le C|\xi|r_a(R+1)^d .
\end{equation}
Integrating over the support of the multiplier $T_a$ costs at most
$Ca^{-C}r_a$. For frequencies $|\xi|\le C/a$ and $z$ in a fixed
complex box, $|e^{\mathrm i\xi\cdot z}|\le e^{C'/a}$. Together
with the Fourier measure estimate for the inverse convolution this
gives, on every such box,
\begin{equation}
 \sup |c_X-u|
 \le Ca^{-C}e^{C'/a}\big(t+r_a+e^{-(B-J)b/a^2}\big)\longrightarrow0.
\end{equation}
Moreover, $\rho_X$ and $\rho_R$ converge to $Hu$ on fixed complex
boxes by Riemann summation and the uniform bounds on the masses of unit
cubes. For $w=D^{-1}y$ their common limit at $Aw$ is
$P_\alpha\widetilde u(y)$, with $\widetilde u(y)=u(D^{-1}y)$.
The argument for $P_\alpha h$ applies to this background as well,
since its Hessian bounds persist and its self plan is given by the
same formula with $h$ replaced by $\widetilde u$. Thus, the limit
has no zeros on $D_\ell(2\varrho)$.

In the quotient in \eqref{eq:physical-target}, remove the factor
$e^{(Aw)\cdot(Aw)/2}$ from both sums. The denominator becomes
$\rho_R(Aw)$. By \eqref{eq:residual}, the difference between the
numerator and the denominator in absolute value is at most
\begin{equation}
 C\ell_a t^{-J}\exp\!\big(|\operatorname{Im}(Aw)|^2/2\big)
             \rho_R(\operatorname{Re}(Aw)).
\end{equation}
The denominator stays bounded away from zero on $D_\ell(2\varrho)$, so the
quotient tends uniformly to one there. The normalizing constants
converge by the real estimates in Proposition~\ref{prop:background}.
This proves the asserted convergence on $D_\ell(2\varrho)$ and holomorphy
past this box for small enough $a$.

\subsubsection{Choice of the sequence}
We take $p_0=\gamma_{\lambda I}$ and set
$\mu_0=\min\{\lambda-m,L-\lambda\}$. Suppose $p_{j-1}$ extends
holomorphically past $D_{j+2}(2\varrho)$, as holds for $j=1$.
We choose, in order, the real cutoffs $T,R$, the smoothing parameter
$\tau$, the frequency cutoff $N$, and finally the scale $a$.
By the preceding estimates, we can arrange that the new target
$p_j$ extends past $D_{j+3}(2\varrho)$ and satisfies
\begin{equation}
 \sup_{D_j(\varrho)}|p_j-p_{j-1}|<2^{-j},\qquad
 W_2(p_j,p_{j-1})<2^{-j}.
\end{equation}
Take the total loss of curvature margin at this step less than
$2^{-j-1}\mu_0$. Thus, all margins exceed $\mu_0/2$.

For the same choice of $a$, Proposition~\ref{prop:background}
gives a finite law $s_j$ such that, writing
$s_j=\sum_i a_{j,i}\delta_{z_{j,i}}$,
\begin{equation}
 V_{s_j,p_j}(z_{j,i})=0,\qquad
 D_xV_{s_j,p_j}(z_{j,i})\preceq-\kappa_j I_d\quad\text{for all }i,
 \qquad W_2(s_j,p_j)<\frac1{3j},
\end{equation}
with $\kappa_j>0$. Indeed, for the fixed background both laws
approach $b_u$ in $W_2$ as $a\downarrow0$. Thus, $(p_j,s_j)$ is one
of the pairs in the definition of $\mathcal O_{1/j}$.
Let $\mathcal U_j$ be the relative target ball for this pair.
We choose a relatively closed $W_2$ ball centered at $p_j$ of positive
radius less than $2^{-j}$, contained in
$\mathcal U_j\subset\mathcal O_{1/j}$. For $j>1$, we take it inside
the relative interior of the preceding ball. This is possible since we can require $W_2(p_j,p_{j-1})$
to be smaller than half the preceding radius.

By completeness of $\Ptwo$ the laws converge in $W_2$. Their densities
converge locally uniformly in the tube $|\operatorname{Im}z|<\varrho$ to a
holomorphic function $p$. Testing against compactly supported continuous
functions identifies its restriction to $\R^d$ with the density of the
limiting law. To see positivity, write $x_j$ for the mode of $p_j$.
The curvature bounds give
\begin{equation}
 \left(\frac m{2\pi}\right)^{d/2}e^{-L|x-x_j|^2/2}
 \le p_j(x)\le
 \left(\frac L{2\pi}\right)^{d/2}e^{-m|x-x_j|^2/2}.
\end{equation}
Consequently, denoting the $W_2$ limit by $\nu$,
\begin{align}
 \sup_j |x_j|^2
 &\le 2\sup_j\int |x|^2\dd p_j(x)
        +2\sup_j\int |x-x_j|^2\dd p_j(x)<\infty,\\
 p(x)&\ge\left(\frac m{2\pi}\right)^{d/2}
         e^{-L(|x|+\sup_j|x_j|)^2/2}>0,\qquad \dd\nu(x)=p(x)\dd x .
\end{align}
By Cauchy's formula the derivatives converge uniformly on compact
sets. Thus, the curvature bounds pass to $-\log p$, and
$p\in\mathcal C_{m,L}$. For every $j$ the tail of the sequence lies
in the $j$th relatively closed ball. We conclude that
$p\in\bigcap_j\mathcal O_{1/j}$.

Given $r>0$, take $1/j<r$. Since $p\in\mathcal U_j$, the initial
ball $\mathcal B$, test $\varphi$, and constants chosen for
$(p_j,s_j)$ give \eqref{s2:fail}--\eqref{s2:empfail} with gap
$3/4$, in particular with gap $1/2$. For any $q_0\in\mathcal B$,
the estimate at time zero alone gives
\begin{equation}
 \tfrac12\le\int\varphi\dd(q_0-p)
 \le\Lip(\varphi)W_2(q_0,p)<\frac{\Lip(\varphi)}j .
\end{equation}
Thus, the Lipschitz constants of these tests necessarily tend to
infinity as $j\to\infty$. This completes the proof of
Theorem~\ref{s2:dense}.\qed
\pagebreak
\subsubsection{Concentration arbitrarily close to a fixed target}\label{sec:fixed-concentration}
We return to the assertion in the introduction concerning relative
entropy and total variation. Keep the analytic target $p$ just
constructed. Given $r>0$, by Theorem~\ref{s2:linear} we can take $j$
so large that
\begin{equation}
 W_2(q_0,p)<1/j\quad\Longrightarrow\quad
 \sup_{t\ge0}W_2(q_t,p)<r .
\end{equation}
Recall that $s_j$ is stationary for $p_j$. For the limiting target $p$,
we use that $p\in\mathcal U_j$. Thus, for every $q_0$ in the corresponding
ball about $s_j$ we have $W_2(q_0,p)<1/j$ and
\begin{equation}
 \Lip(\varphi)W_2(q_t,p)\ge\int\varphi\dd(q_t-p)\ge\tfrac34
 \qquad(t\ge0).
\end{equation}
By the proof of Corollary~\ref{compression} with $\eta=1/4$, for
these same initial measures,
\begin{equation}
 \lim_{t\to\infty}\sup_{A\ {\rm Borel}}|q_t(A)-p(A)|=1,\qquad
 \KL(q_t\mid p)\ge ct-C
\end{equation}
for some $c,C>0$ which may depend on $j$.

We may take the initial density comparable to $p$ itself. Indeed, for
$0<\delta<1$ and $\sigma>0$ put
\begin{equation}
 q_0=(1-\delta)\big(s_j*\mathcal N(0,\sigma^2 I_d)\big)+\delta p .
\end{equation}
Coupling the first term with $s_j$ by adding independent Gaussian
noise and the second by an optimal coupling gives
\begin{equation}
 W_2^2(q_0,s_j)\le(1-\delta)d\sigma^2+\delta W_2^2(p,s_j).
\end{equation}
Choose $\sigma,\delta$ small enough to enter the ball, with
$\sigma^{-2}>L$. Then $q_0$ is positive and real analytic and
$q_0/p\ge\delta$. For each of the finitely many sites $z$ of $s_j$,
\begin{equation}
 U(x)-\frac{|x-z|^2}{2\sigma^2}
 \le U(0)+\left(\nabla U(0)+\frac z{\sigma^2}\right)\cdot x
        -\tfrac12(\sigma^{-2}-L)|x|^2 .
\end{equation}
Thus, each Gaussian density in the mixture divided by $p$ is bounded.

For this choice the relative entropy grows at most linearly as well.
Indeed, $\log q_0\in L^1(q_0)$ by the ratio bounds and the quadratic
growth of $U$. The change of variables leading to \eqref{ent-flow}
uses no centering. As in the proof of Lemma~\ref{select}, for
$(X_s,X'_s)\sim\pi_{q_s,q_s}$, we have
\begin{equation}
 \eps\int(\Div V_{q_s,p})_-\dd q_s
 \le \E|X'_s-\E[X'_s\mid X_s]|^2
 \le \E|X'_s-X_s|^2\le d\eps .
\end{equation}
Consequently, by the uniform second moment bound,
\begin{align}
 \KL(q_t\mid p)-\KL(q_0\mid p)
 &=-\int_0^t\!\int\Div V_{q_s,p}\dd q_s\dd s
   +\int U\dd(q_t-q_0)\notag\\
 &\le d\,t+C .
\end{align}
\clearpage
\section{The flow and the particles on the line}\label{sc:line}

Throughout this section, $d=1$, $\eps>0$, and
\begin{equation}
 p=\frac{e^{-U}}{\int_\R e^{-U}},\qquad U\in C^2(\R),\qquad
 0<m\le U''\le L .
\end{equation}
We impose further assumptions on $p$ and $\eps$ only in
Subsection~\ref{sc:iterations}.

Suppose that the flow has a weak limit $s$ different from $p$.
By Theorem~\ref{s2:well}, $s$ is stationary. The main difficulty in
the proof of Theorem~\ref{s2:line} is to show that there exists
$x\in\R$ such that
\begin{equation}\label{sc:expanding}
 s(\{x\})>0,\qquad V_{s,p}'(x)>0 .
\end{equation}
In Appendix~\ref{sc:stationary} we prove \eqref{sc:expanding} for every stationary
$s\ne p$, allowing $\supp s$ to be infinite.

In Subsection~\ref{results:line}, we used \eqref{sc:expanding} to
exclude such a limit when $q_0$ is atomless. To treat the flow and
the particles together, we argue in terms of ranks. The atom at $x$
occupies an interval of ranks. As long as strict order is preserved,
two trajectories of ranks interior to this interval must both converge
to $x$. If they started at distinct positions, their distance would
eventually increase, by \eqref{sc:expanding}.

\subsection{Identification of a limit}\label{sc:identify}

For a probability measure $r$ on the line, let
\begin{equation}
 X_r(u)=\inf\{y\in\R:r((-\infty,y])\ge u\},\qquad 0<u<1 .
\end{equation}
If the limiting measure $s$ has an atom at $x$, the interval of
ranks it occupies, up to its endpoints, is
\begin{equation}
 J_x=\big(s((-\infty,x)),s((-\infty,x])\big).
\end{equation}

\begin{lemma}\label{sc:ranks-atom}
Let $\nu$ have a Gaussian moment and let $t\mapsto r_t$ be a continuous
curve in $(\mathcal P_2(\R),W_2)$
transported by the characteristics of $V_{r_t,\nu}$. Suppose that
$r_t\rightharpoonup s\in\mathcal P_2(\R)$ as $t\to\infty$. If $x$ is an atom of $s$ and
$V_{s,\nu}'(x)>0$, then $X_{r_0}$ is constant on $J_x$. In particular,
\begin{equation}\label{sc:mass}
 s(\{x\})\le \sup_{y\in\R}r_0(\{y\}).
\end{equation}
The same conclusions hold if $r_k\rightharpoonup s\in\mathcal P_2(\R)$ and
$r_{k+1}=(\Id+h V_{r_k,\nu})_\#r_k$ with $h>0$ fixed, provided
$\Id+hV_{r_k,\nu}$ is strictly increasing on $\supp r_k$ for every $k$.
\end{lemma}

\begin{proof}
Fix $u<v$ in $J_x$. We choose continuity points $a<x<b$ of the distribution
function of $s$. For all sufficiently large $t$,
\begin{equation}
 r_t((-\infty,a])<u<v<r_t((-\infty,b]),\qquad
 a\le X_{r_t}(u)\le X_{r_t}(v)\le b .
\end{equation}
Letting $a\uparrow x$ and $b\downarrow x$, we obtain
\begin{equation}\label{sc:collision}
 X_{r_t}(u),\,X_{r_t}(v)\longrightarrow x,\qquad
 D_t\coloneqq X_{r_t}(v)-X_{r_t}(u)\longrightarrow0 .
\end{equation}
The same argument applies in discrete time.

For the continuous evolution, fix $T<\infty$. Since $t\mapsto r_t$
is continuous, $\{r_t:0\le t\le T\}$ is tight. By Lemma~\ref{row}
and \eqref{rowgrowth}, $V_{r_t,\nu}(x)$ and its spatial derivative
are jointly continuous and
\begin{equation}
 |V_{r_t,\nu}(x)|\le C_T(1+|x|)\qquad (0\le t\le T,\ x\in\R).
\end{equation}
Thus, the characteristic equation has unique solutions forward and
backward on $[0,T]$, as in Subsection~\ref{sec:proof-well}. In particular,
the characteristic map $\Phi_t$ is strictly increasing. Here, the
Gaussian moment of $\nu$ suffices, so we may also take $\nu$ finitely
supported. Using the order assumption in discrete time, we obtain
\begin{equation}
 X_{r_t}=\Phi_t\circ X_{r_0},\qquad
 X_{r_{k+1}}=(\Id+hV_{r_k,\nu})\circ X_{r_k}.
\end{equation}
Indeed, $X_{r_k}$ takes values in $\supp r_k$ and the update is
continuous by Lemma~\ref{row}. Both right-hand sides are therefore
nondecreasing and left continuous, and have the prescribed laws
under Lebesgue measure on $(0,1)$. In particular, if $D_0>0$, then the gap is positive at
every finite time.

By Lemma~\ref{row}, there are an interval $I$ about $x$ and
$\kappa>0$ such that $\inf_I V_{r_t,\nu}'\ge\kappa$ for all sufficiently
large $t$. By \eqref{sc:collision}, both quantiles belong to $I$ for all
$t\ge T$ with $T$ sufficiently large. Thus,
\begin{align}
 \frac{\mathrm d}{\mathrm dt}D_t
 &= V_{r_t,\nu}(X_{r_t}(v))-V_{r_t,\nu}(X_{r_t}(u))
 =\int_{X_{r_t}(u)}^{X_{r_t}(v)} V_{r_t,\nu}'(y)\dd y
 \ge\kappa D_t,\\
 D_t&\ge e^{\kappa(t-T)}D_T .
\end{align}
Similarly, for all $k\ge K$ sufficiently large,
\begin{equation}
 D_{k+1}=D_k+h\int_{X_{r_k}(u)}^{X_{r_k}(v)} V_{r_k,\nu}'(y)\dd y
 \ge(1+h\kappa)D_k,\qquad D_k\ge(1+h\kappa)^{k-K}D_K .
\end{equation}
If $D_0>0$, both estimates contradict \eqref{sc:collision}. Thus,
$X_{r_0}$ is constant on $J_x$, say equal to $y$, and
$r_0(\{y\})\ge |J_x|=s(\{x\})$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{s2:line}]
By relative compactness in $W_2$ and uniqueness of the weak limit,
$q_t\to s$ in $W_2$. If $s\ne p$, we apply Lemma~\ref{sc:ranks-atom}
with $\nu=p$ at the atom given by \eqref{sc:expanding}. By \eqref{sc:mass},
\begin{equation}
 0<s(\{x\})\le\sup_{y\in\R}q_0(\{y\})=0 ,
\end{equation}
a contradiction.
\end{proof}

Suppose instead that $q_{t_j}\rightharpoonup s$ along some sequence
$t_j\to\infty$. For each fixed $T>0$, by Cauchy--Schwarz along
characteristics and \eqref{s2:diss},
\begin{equation}
 \sup_{0\le u\le T}W_2^2(q_{t_j+u},q_{t_j})
 \le T\big(S_\eps(q_{t_j},p)-S_\eps(q_{t_j+T},p)\big)
 \xrightarrow[j\to\infty]{}0.
\end{equation}
Thus, we can still use the expansion estimate on $[t_j,t_j+T]$ if
$s\ne p$ and $j$ is sufficiently large. But $D_{t_j}\to0$ is
consistent with $D_{t_j+T}\ge e^{\kappa T}D_{t_j}$ for every
\emph{fixed} $T$. For a Gaussian target and an initial density,
convergence follows from
Theorem~\ref{s2:gaussian}. For general $p$ we do not know whether
$q_t$ has a limit, even for initial densities.

Suppose that $q_0$ is atomless and $q_t$ fails to converge to $p$.
Its set of limits at infinity is
\begin{equation}
 \bigcap_{n\ge1}\overline{\{q_t:t\ge n\}}^{\,W_2}.
\end{equation}
It is nonempty, compact, and connected, being a decreasing intersection
of nonempty compact connected sets by Theorem~\ref{s2:well} and
continuity in time. If it were a singleton, relative compactness would
give convergence, and Theorem~\ref{s2:line} would identify the limit
with $p$. Thus, it contains more than one measure. Each of these
measures $s$ is stationary and satisfies
\begin{equation}
 S_\eps(s,p)=\lim_{t\to\infty}S_\eps(q_t,p)
            =\inf_{t\ge0}S_\eps(q_t,p)>0 .
\end{equation}
The equalities follow from \eqref{Acont} and \eqref{s2:diss}. If the
infimum were zero, Lemma~\ref{selfmeasure} would give $s=p$ for
every such $s$.

\subsection{Taking the time limit first}\label{sc:time-first}

We prove Theorem~\ref{s2:terminal}. Fix $N,M$ and write $p_M$ for
the finitely supported target. We first show that the positions have
limits. The estimates for this part of the proof may depend on the
initial configuration, both sample sizes, and the step. We will obtain
the uniformity asserted in the theorem by considering only the
limiting configurations.

\subsubsection{The energy as a function of the positions}\label{sc:energy}
For $X=(X_1,\ldots,X_N)$ put
\begin{equation}
 q_X=\frac1N\sum_{i=1}^N\delta_{X_i},\qquad
 \langle X,H\rangle=\frac1N\sum_{i=1}^N X_i H_i,\qquad
 \|X\|_2^2=\langle X,X\rangle .
\end{equation}
With respect to this inner product, by \eqref{labelgradient},
\begin{align}
 E(X)&\coloneqq S_\eps(q_X,p_M)
 =\tfrac12 A(q_X,q_X)-A(q_X,p_M)+\tfrac12 A(p_M,p_M),\\
 (\nabla E(X))_i&=-V_{q_X,p_M}(X_i).\label{sc:gradient}
\end{align}
In particular, the two evolutions under consideration are
\begin{equation}
 X^{k+1}=X^k-h\nabla E(X^k),\qquad \dot X(t)=-\nabla E(X(t)).
\end{equation}

We claim that $E$ is real analytic on all of $\R^N$, including at
coincidences. For the self term the proof of Proposition~\ref{emp-descent}
gives real analyticity of the optimal table and hence of $A(q_X,q_X)$.
For the cross term write $p_M=\sum_{j=1}^J b_j\delta_{y_j}$ with $b_j>0$.
By \eqref{lift}, we can optimize on the labels, so that
\begin{equation}
 A(q_X,p_M)=
 \max_{\substack{\pi_{ij}\ge0,\ \sum_j\pi_{ij}=1/N\\
                  \sum_i\pi_{ij}=b_j}}
 \sum_{i,j}\pi_{ij}\left(X_i y_j-\eps\log\frac{N\pi_{ij}}{b_j}\right).
\end{equation}
The maximizing table is strictly positive. In any nonzero direction
$D$ with zero row and column sums, the second derivative of the
objective at this table is $-\eps\sum_{i,j}D_{ij}^2/\pi_{ij}<0$.
In affine coordinates on the constraint space, the analytic implicit
function theorem therefore gives real analytic dependence of the
optimal table on $X$ and on the target positions $y_1,\ldots,y_J$
for fixed weights. The objective is affine in $X$ for each table. By convexity of the
maximum and Proposition~\ref{emp-descent},
\begin{equation}\label{sc:hessian}
 D^2E(X)[H,H]\le\tfrac12 D_X^2 A(q_X,q_X)[H,H]\le L_N\|H\|_2^2,
 \qquad L_N=5+4\log(2N).
\end{equation}

Testing the self problem with $\pi_{ij}=\ind_{\{i=j\}}/N$ and using
Cauchy--Schwarz in the cross problem gives
\begin{align}
 A(q_X,q_X)&\ge \|X\|_2^2-\eps\log N,\\
 A(q_X,p_M)&\le \|X\|_2\left(\int_\R y^2\dd p_M(y)\right)^{1/2}.
\end{align}
Hence, $E(X)\to\infty$ as $\|X\|_2\to\infty$.

\begin{remark}\label{sc:nonanalytic}
The finite support of $p_M$ enters the analyticity argument.
Even a Gaussian target can lead to a loss of analyticity when two particle
positions coincide. Take $N=2$, $X=(x,-x)$, and $\gamma_1=\mathcal N(0,1)$.
For $z\in\{x,-x\}$ set
\begin{equation}
 \frac{\dd\pi}{\dd(q_X\otimes\gamma_1)}(z,y)
      =\frac{e^{zy/\eps}}{\cosh(xy/\eps)} .
\end{equation}
Averaging the density over $z$ gives one. Its integral in $y$ is
the same for both signs by symmetry, hence is also one. By
\eqref{optimality},
\begin{equation}
 A(q_X,\gamma_1)=\eps\int_\R\log\cosh(xy/\eps)\dd\gamma_1(y).
\end{equation}
Write $\log\cosh z=\sum_{j\ge1}a_{2j}z^{2j}$ near zero. This series
has radius $\pi/2$ since its derivative is $\tanh z$, whose nearest
poles are $\pm i\pi/2$. All derivatives of positive order of
$\log\cosh$ are bounded on the real line, being polynomials in
$\tanh$. The integrand after $n\ge1$ differentiations is thus bounded
by $C_{n,\eps}|y|^n$, justifying differentiation under the integral.
The Taylor coefficients $b_{2j}$ of $x\mapsto A(q_X,\gamma_1)$ satisfy
\begin{align}
 b_{2j}&=\eps^{1-2j}a_{2j}\int_\R y^{2j}\dd\gamma_1(y),\\
 |b_{2j}|^{1/(2j)}
 &=\eps^{1/(2j)-1}|a_{2j}|^{1/(2j)}\|y\|_{L^{2j}(\gamma_1)} .
\end{align}
Since $\limsup_j|a_{2j}|^{1/(2j)}=2/\pi$ and
$\|y\|_{L^{2j}(\gamma_1)}\to\infty$, the Taylor series of the cross
term at $x=0$ has radius zero.
\end{remark}

\subsubsection{Finite length of the trajectories}
Since $0<h<L_N^{-1}$, it follows from \eqref{emp-diss} and
\eqref{sc:gradient} that
\begin{align}
 E(X^k)-E(X^{k+1})
 &\ge \tfrac h2\|\nabla E(X^k)\|_2^2
 =\tfrac12\|\nabla E(X^k)\|_2\,\|X^{k+1}-X^k\|_2,\label{sc:descent}\\
 -\frac{\mathrm d}{\mathrm dt}E(X(t))
 &=\|\nabla E(X(t))\|_2^2
 =\|\nabla E(X(t))\|_2\,\|\dot X(t)\|_2.
\end{align}
Both trajectories stay in the compact initial sublevel set. In
particular, the solution in continuous time is global.

We follow the argument of Absil, Mahony, and Andrews
\cite[Theorems~2.2 and~3.2]{sc:AMA} for both evolutions.
Consider either trajectory, denote its limiting energy by $E_*$ and
put $e(X)=E(X)-E_*$.
By the \L ojasiewicz gradient inequality
\cite[Lemma~2.1]{sc:AMA}, applied in the Euclidean coordinates
$X/\sqrt N$, there exist $c>0$ and $0<\theta<1$ such that
\begin{equation}\label{sc:loj}
 \|\nabla E(X)\|_2\ge c\,e(X)^{1-\theta}
\end{equation}
along the trajectory at all sufficiently large times with $e(X)>0$.
Indeed, cover the compact level set $\{E=E_*\}$ by finitely many
neighborhoods on each of which the gradient inequality holds. For
$0<e(X)\le1$ take the smallest $c$ and the smallest $\theta$ in
this cover. On the complement of their union in the initial sublevel
set, $|E-E_*|$ is bounded away from zero.

If $e$ vanishes at a finite time, the trajectory is constant
thereafter by \eqref{sc:descent} and its continuous analogue.
Otherwise, by concavity and \eqref{sc:loj}, for all sufficiently large $k$,
\begin{align}
 e(X^k)^\theta-e(X^{k+1})^\theta
 &\ge\theta e(X^k)^{\theta-1}\big(E(X^k)-E(X^{k+1})\big)\notag\\
 &\ge\tfrac\theta2 e(X^k)^{\theta-1}
          \|\nabla E(X^k)\|_2\,\|X^{k+1}-X^k\|_2\notag\\
 &\ge\tfrac{c\theta}2\|X^{k+1}-X^k\|_2 .
\end{align}
Similarly, for all sufficiently large $t$,
\begin{equation}
 -\frac{\mathrm d}{\mathrm dt}e(X(t))^\theta
 =\theta e(X(t))^{\theta-1}\|\nabla E(X(t))\|_2\,\|\dot X(t)\|_2
 \ge c\theta\|\dot X(t)\|_2 .
\end{equation}
Summing and integrating, respectively, gives
\begin{equation}
 \sum_{k\ge K}\|X^{k+1}-X^k\|_2\le\frac{2e(X^K)^\theta}{c\theta},
 \qquad
 \int_T^\infty\|\dot X(t)\|_2\dd t\le\frac{e(X(T))^\theta}{c\theta}.
\end{equation}
Thus, in either case $X$ has a limit $X^\infty$. By continuity,
$\nabla E(X)\to\nabla E(X^\infty)$. The squared norm of the gradient
is summable in discrete time and integrable in continuous time, so
\begin{equation}
 \nabla E(X^\infty)=0,\qquad V_{q_{X^\infty},p_M}=0
 \quad\text{on }\supp q_{X^\infty}.
\end{equation}

\subsubsection{Preservation of strict order}
The preceding argument allows the limiting positions of two distinct
labels to coincide. To apply Lemma~\ref{sc:ranks-atom} we need to
exclude coincidences at finite times. Let $\sigma$ transpose labels
$i,j$ and put $H=X-\sigma X$. By symmetry of $E$ and \eqref{sc:hessian},
\begin{align}
 \frac2N(X_i-X_j)\big((\nabla E(X))_i-(\nabla E(X))_j\big)
 &=\langle\nabla E(X)-\nabla E(\sigma X),H\rangle\notag\\
 &=\int_0^1D^2E(\sigma X+tH)[H,H]\dd t\notag\\
 &\le\frac{2L_N}N(X_i-X_j)^2 .
\end{align}
Consequently, whenever $X_i>X_j$, we have
\begin{equation}
 X_i^+-X_j^+\ge(1-hL_N)(X_i-X_j),\qquad
 \frac{\mathrm d}{\mathrm dt}(X_i-X_j)\ge-L_N(X_i-X_j)
\end{equation}
in discrete and continuous time, respectively. For $X_i^0>X_j^0$,
we obtain by induction or integration up to a first coincidence,
\begin{align}
 X_i^k-X_j^k&\ge(1-hL_N)^k(X_i^0-X_j^0)>0,\\
 X_i(t)-X_j(t)&\ge e^{-L_Nt}(X_i^0-X_j^0)>0 .
\end{align}
In particular, the discrete update is strictly increasing on the
occupied sites. Applying Lemma~\ref{sc:ranks-atom} with $\nu=p_M$
and $s=q_{X^\infty}$, we conclude that
\begin{equation}\label{sc:one-label}
 V_{s,p_M}'(x)>0\quad\Longrightarrow\quad s(\{x\})\le 1/N .
\end{equation}

\subsubsection{The limit of the terminal measures}
Take any $N_j,M_j\to\infty$ and, for each $j$, any distinct initial
positions and any $0<h_j<L_{N_j}^{-1}$. Write $s_j$ for the terminal
measure. The argument applies without change to the terminal measures
in continuous time. We need no uniform moment bound on the initial configurations.

Indeed, let $X\sim s_j$ and let $Y,X'$ be its partners in
$\pi_{s_j,p_{M_j}},\pi_{s_j,s_j}$, respectively, chosen independently
given $X$. By stationarity,
\begin{equation}
 X=B_{s_j,p_{M_j}}(X)+X-B_{s_j,s_j}(X)=\E[Y+X-X'\mid X].
\end{equation}
Choose $b>0$ with $4b\le a$ and $8b\eps<1$, where $a$ is as in
Theorem~\ref{s2:terminal}. By Jensen's inequality, Cauchy--Schwarz
and \eqref{eq:subgauss},
\begin{align}
 \int_\R e^{bx^2}\dd s_j(x)
 &\le\E e^{b|Y+X-X'|^2}\notag\\
 &\le\big(\E e^{4bY^2}\big)^{1/2}\big(\E e^{4b|X-X'|^2}\big)^{1/2}\notag\\
 &\le(1-8b\eps)^{-1/4}
        \left(\sup_M\int_\R e^{ay^2}\dd p_M(y)\right)^{1/2}.
\end{align}
In particular, the second moments are uniformly integrable. Passing
to a subsequence, we have by compactness and Lemma~\ref{row},
\begin{equation}
 W_2(s_j,s)\longrightarrow0,\qquad
 V_{s_j,p_{M_j}}\longrightarrow V_{s,p}\quad\text{in }C^1_{\rm loc}(\R).
\end{equation}
Every neighborhood of $x\in\supp s$ has positive $s_j$-mass for all
large $j$. Taking $x_j\in\supp s_j$ with $x_j\to x$, we deduce
\begin{equation}
 V_{s,p}(x)=\lim_{j\to\infty}V_{s_j,p_{M_j}}(x_j)=0 .
\end{equation}

If $s\ne p$, choose $x$ as in \eqref{sc:expanding} and a bounded open
interval $I$ containing $x$ with $\inf_{\overline I}V_{s,p}'>0$.
For all sufficiently large $j$, $V_{s_j,p_{M_j}}$ has positive derivative
throughout $I$, hence at most one zero there. Since every occupied
site is a zero, \eqref{sc:one-label} gives
\begin{equation}
 0<s(\{x\})\le s(I)\le\liminf_{j\to\infty}s_j(I)
 \le\limsup_{j\to\infty}\frac1{N_j}=0 .
\end{equation}
Thus, every limit is $p$. If the supremum in Theorem~\ref{s2:terminal}
failed to tend to zero, we could choose the configurations and steps
above so that $\inf_j W_2(s_j,p)>0$, a contradiction. This completes
the proof of Theorem~\ref{s2:terminal}.

For independent samples as in Subsection~\ref{results:line} with
$q_0$ atomless, the initial positions are almost surely distinct
for every $N$. The strong law applied to the indicators of half-lines
with rational endpoints, to $y^2$ and to $e^{ay^2}$ for sufficiently
small $a>0$ gives, almost surely,
\begin{equation}
 p_M\rightharpoonup p,\quad \int y^2\dd p_M\longrightarrow\int y^2\dd p,
 \quad \int e^{ay^2}\dd p_M\longrightarrow\int e^{ay^2}\dd p<\infty .
\end{equation}
Thus, on a single event of probability one, as $\min(N,M)\to\infty$,
\begin{equation}
 \sup_{0<h<L_N^{-1}}W_2(q_\infty^{N,M,h},p)\longrightarrow0 ,
\end{equation}
and the same holds in continuous time with the supremum omitted.
The constants in \eqref{sc:loj} may depend on the trajectory and on
$N,M$, which prevents us from estimating the time of approach to the
terminal configuration uniformly by this argument.

\subsection{An error bound uniform in the number of iterations}\label{sc:iterations}

In Theorem~\ref{s2:unit}, we allow any constant step $0<h\le1$.
The lower bound on the separation of two labels in
Subsection~\ref{sc:time-first} is then of no use when $hL_N\ge1$.
We will couple the two measures by equal ranks \emph{before} each
update, allowing the order to change afterwards.

Let $\gamma_1=\mathcal N(0,1)$ and let $p\propto e^{-U}$ be centered,
with $U\in C^2(\R)$ and
\begin{equation}
 \tfrac12\le U''\le2,\qquad 0<\eps\le\min(1,\Var(p)).
\end{equation}
In particular, $\tfrac12\le\Var(p)\le2$. Indeed, for independent
$Y,Y'$ of law $p$, we have
\begin{align}
 \tfrac12\Var(p)
 &\le \tfrac12\E[(Y-Y')(U'(Y)-U'(Y'))]\le 2\Var(p),\\
 \tfrac12\E[(Y-Y')(U'(Y)-U'(Y'))]
 &=\E[YU'(Y)]=-\int_\R y p'(y)\dd y=1 .
\end{align}
The first line follows from the bounds on $U''$ and the second
from centering and integration by parts.

Write $\|\cdot\|_2$ for the norm in $L^2(0,1)$. By the formula for
quadratic transport on the line \cite[Proposition~2.17]{santam},
\begin{equation}
 W_2(r,s)=\|X_r-X_s\|_2\qquad (r,s\in\mathcal P_2(\R)).
\end{equation}
In the unregularized iteration starting from $\gamma_1$, the
particle of rank $u$ moves a fraction $h$ of the distance to $X_p(u)$.
Since the resulting function of $u$ is increasing, we obtain
\begin{equation}\label{sc:unreg}\begin{aligned}
 X_{\bar Q_{k+1}}&=(1-h)X_{\bar Q_k}+hX_p,\qquad \bar Q_0=\gamma_1,\\
 X_{\bar Q_k}-X_p&=(1-h)^k(X_{\gamma_1}-X_p).
\end{aligned}\end{equation}
\subsubsection{The two conditional means}

Let $(q,\nu)$ denote either $(Q_k,p)$ or $(q_k^{N,M},p_M)$, and
$q^+=(\Id+hV_{q,\nu})_\#q$. In Appendix~\ref{sc:quantiles} we prove \eqref{s2:rank},
i.e.,
\begin{equation}\label{sc:row-error}
 \|B_{q,\nu}(X_q)-X_p\|_2\le C_0\sqrt\eps .
\end{equation}
Here, $C_0$ is absolute. For the population iterates this holds for
every $k$ and $h$ as above. For the particles, at each fixed $\eps$,
with probability tending to one as $N,M\to\infty$, we have
\begin{equation}
 \sup_{0<h\le1}\sup_{k\ge0}
 \int_0^1\big|B_{q_k^{N,M},p_M}(X_{q_k^{N,M}}(u))-X_p(u)\big|^2\dd u
 \le C_0^2\eps .
\end{equation}
Thus, even for the plan with second marginal $p_M$ we compare the
conditional mean with $X_p$.

To see that the supremum is measurable, keep the labels of both
samples, including at coincidences. The constraints on the tables
then depend only on $N,M$. In each problem the objective is jointly
continuous in the table and the positions. By compactness, along a
convergent sequence of positions every limit point of the optimal
tables maximizes the limiting objective. Strict concavity gives
uniqueness, hence continuity of the tables. By induction, for fixed
$k$ the positions and their conditional means depend continuously on
$h$ and both samples. Sorting the positions preserves continuity of
the corresponding list of means since tied positions have identical
means. Thus, the integral is continuous, and we may take the supremum
over rational $h$.

For the self plan we need no information on the preceding iterates.
Indeed, for $(X,X')\sim\pi_{q,q}$, the conditional form of Jensen's inequality
and the proof
of Lemma~\ref{selfmeasure} give
\begin{equation}
 \|X_q-B_{q,q}(X_q)\|_2^2
 =\E\big|\E[X-X'\mid X]\big|^2\le\E|X-X'|^2\le\eps .
\end{equation}

\subsubsection{One update and the iteration}
The image of Lebesgue measure on $(0,1)$ by
\begin{equation}
 u\longmapsto\big((\Id+hV_{q,\nu})(X_q(u)),\,X_{\bar Q_{k+1}}(u)\big)
\end{equation}
is a coupling of $q^+$ and $\bar Q_{k+1}$. Subtracting the two
coordinates and using the recursion preceding \eqref{sc:unreg}, we find
\begin{align}
 (\Id+hV_{q,\nu})(X_q)-X_{\bar Q_{k+1}}
 &=(1-h)(X_q-X_{\bar Q_k})\notag\\
 &\quad+h\big(B_{q,\nu}(X_q)-X_p\big)
        +h\big(X_q-B_{q,q}(X_q)\big).
\end{align}
Even if $(\Id+hV_{q,\nu})\circ X_q$ fails to be increasing, the
cost of the coupling gives the upper bound
\begin{align}
 W_2(q^+,\bar Q_{k+1})
 &\le\|(\Id+hV_{q,\nu})(X_q)-X_{\bar Q_{k+1}}\|_2\notag\\
 &\le(1-h)W_2(q,\bar Q_k)+(C_0+1)h\sqrt\eps .
\end{align}
At the next step we couple $q^+$ and $\bar Q_{k+1}$ anew by equal
ranks. Indeed, $X_{q^+}$ and $(\Id+hV_{q,\nu})\circ X_q$ have the
same law, and this law and $\nu$ determine the next velocity.
We can therefore apply \eqref{sc:row-error} to $X_{q^+}$ regardless
of any change of order in the preceding step.

Writing $r_k$ for either sequence and iterating, we obtain
\begin{align}
 W_2(r_k,\bar Q_k)
 &\le (1-h)^kW_2(r_0,\gamma_1)
       +(C_0+1)\sqrt\eps\,h\sum_{j=0}^{k-1}(1-h)^j\notag\\
 &=(1-h)^kW_2(r_0,\gamma_1)
       +(C_0+1)\sqrt\eps\,\big(1-(1-h)^k\big).
\end{align}
In the population case $r_0=\gamma_1$. In the empirical case we
intersect the event for \eqref{sc:row-error} with
$\{W_2(q_0^N,\gamma_1)\le\sqrt\eps\}$, whose probability tends to
one by the strong law. Thus, in both cases, by \eqref{sc:unreg},
\begin{align}
 W_2(r_k,\bar Q_k)&\le(C_0+1)\sqrt\eps,\\
 W_2(r_k,p)&\le W_2(r_k,\bar Q_k)+W_2(\bar Q_k,p)\notag\\
 &\le(C_0+1)\sqrt\eps+(1-h)^k W_2(\gamma_1,p).
\end{align}
This proves Theorem~\ref{s2:unit}. In particular, for $h=1$,
\begin{equation}
 \sup_{k\ge1}W_2(r_k,p)\le(C_0+1)\sqrt\eps .
\end{equation}
At fixed $\eps$ this estimate alone does not imply convergence of
the population iterates to $p$.

\begin{remark}\label{sc:gauss-iteration}
For a centered Gaussian target $p=\mathcal N(0,b^2)$, $b>0$, the
population iteration from $\gamma_1$ converges to $p$ for every
$\eps>0$ and every constant $0<h\le1$. Indeed, the optimal plan
between $\mathcal N(0,s^2)$ and $\mathcal N(0,b^2)$, $s>0$, is
Gaussian with cross covariance $c(sb)$, where
\begin{equation}
 c(w)=\tfrac12\big(\sqrt{\eps^2+4w^2}-\eps\big).
\end{equation}
See Janati et al.~\cite[Theorem~1]{sc:JMPC} with $\sigma^2=\eps$.
To check the normalization directly, the coefficient of $xy$ in
the log density of this Gaussian relative to the product is
\begin{equation}
 \frac{c(sb)}{s^2b^2-c(sb)^2}=\frac1\eps ,
\end{equation}
so optimality follows from \eqref{optimality}. If
$Q_k=\mathcal N(0,s_k^2)$, the two conditional means are linear,
and for $Z\sim\gamma_1$ we obtain
\begin{align}
 B_{Q_k,p}(s_kZ)&=\frac{c(s_kb)}{s_k}Z,\qquad
 B_{Q_k,Q_k}(s_kZ)=\frac{c(s_k^2)}{s_k}Z,\\
 (\Id+hV_{Q_k,p})(s_kZ)
 &=\left(s_k+\frac h{s_k}\big(c(s_kb)-c(s_k^2)\big)\right)Z .
\end{align}
Since $0<c'(w)=2w/\sqrt{\eps^2+4w^2}<1$ for $w>0$, the coefficient
of $Z$ in the last line is a convex combination
\begin{equation}
 s_{k+1}=(1-hc'(\xi_k))s_k+hc'(\xi_k)b,\qquad
 \xi_k\ \text{between }s_k^2\text{ and }s_kb .
\end{equation}
In particular, $s_{k+1}$ lies between $s_k$ and $b$. Starting at
$s_0=1$, we obtain by induction $Q_k=\mathcal N(0,s_k^2)$, with
$s_k$ tending monotonically to some $s_\infty\ge\min(1,b)>0$.
Passing to the limit in the update yields
\begin{equation}
 c(s_\infty b)=c(s_\infty^2)
 \quad\Longrightarrow\quad s_\infty=b
 \quad\Longrightarrow\quad W_2(Q_k,p)=|s_k-b|\longrightarrow0 .
\end{equation}
\end{remark}

\clearpage
\section{Gaussian initialization}\label{sec:normal}

We take $\gamma_d=\mathcal N(0,I_d)$ as our initial law. In
Theorem~\ref{s2:normal}, the variance of the target is large in
every direction. We show how to choose a single test function
which separates the particles from the target throughout the
motion, deferring the construction of the target to Appendix~\ref{ng:proof}.

For comparable variances we prove Theorem~\ref{s2:exclusion},
which bounds the size of a possible discrepancy for small steps.
We conclude with an estimate for the Sinkhorn divergence at a
prescribed iterate of the population.

\subsection{Permanent separation for targets of large variance}\label{ng:starts}

It is convenient to change units so that the initial variance is
small and the target variances are of order one. Write
$\gamma_{d,\sigma}=\mathcal N(0,\sigma^2 I_d)$. We use the following
result of Appendix~\ref{ng:proof}.

\begin{proposition}\label{ng:small}
Let $d$ be sufficiently large and $\delta>0$. We can choose
$m_0>0$, $C<\infty$ and an orthogonal projection $\pi_1$ onto a
coordinate subspace of dimension $d_1\ge2$.
For each $0<r<1$ we can find $\eps_*>0$, a centered real analytic
density $p_*$ satisfying
\begin{equation}
 p_*\in\mathcal C_{m_0,(1+\delta)m_0},\qquad
 \tfrac12 I_d\preceq\Cov(p_*)\preceq 2I_d ,
\end{equation}
and a union $\Gamma_*$ of at most $C$ rectifiable curves in this
subspace, of total length at most $C$, with the following property.

For every sufficiently small $\sigma>0$ there exist
$0<h_0\le1$, $\delta_0>0$, $0<a_0<m_0/8$, and
$C_0>\int e^{a_0|y|^2}\dd p_*(y)$ such that if the empirical
measures $\nu,p'$ of $N,M$ points, respectively, satisfy
\begin{equation}\label{ng:inputs}
 W_2(\nu,\gamma_{d,\sigma})+W_2(p',p_*)<\delta_0,\qquad
 \int e^{a_0|y|^2}\dd p'(y)\le C_0 ,
\end{equation}
then the iteration with coefficient $\eps_*$, initial measure $\nu$
and target $p'$ satisfies
\begin{equation}\label{ng:tube}
 \inf_{\substack{k\ge0\\0<h_j\le h_0}}
 q_k^{N,M}\big(\{x:\dist(\pi_1 x,\Gamma_*)\le r\}\big)\ge0.98 .
\end{equation}
\end{proposition}

We shall take as our test function a cutoff of the
$2r$-neighborhood of $\Gamma_*$ in the first block. By
\eqref{ng:tube}, at every step at least $0.98$ of the mass lies
where the cutoff equals one. On the other hand, the target mass
of this neighborhood is at most $C_{d,\delta}r^{d_1-1}$, as we
show below. Since $d_1\ge2$ and the bounds on the number and
length of the curves are independent of $r$, we can first choose
$r$ to make this mass small. We can then keep $\eps_*,p_*$ and
$\Gamma_*$ fixed as $\sigma$ tends to zero. The step bound and
the sizes of the neighborhoods may tend to zero with $\sigma$.

\subsubsection{The curves in Proposition~\ref{ng:small}}
We write a point as $(z_1,z_2,H)$, where $\pi_1$ extracts the first
block $z_1$ and $H$ is scalar. Put $t=1/\eps_*$ and denote physical
time by $u$. We first describe the motion of each block by itself.

For the first block, Lemma~\ref{ng:lem:fast} gives a solution consisting of
finitely many positions $Z_i(\tau)$ with fixed masses, defined
for $-\infty<\tau<\infty$ in the time variable $\tau=tu$. For
a stationary array of sites $(x_i)$ and $T\ge0$ we have
\begin{equation}
 \max_i|Z_i(-T)|\le C e^{-0.98T},\qquad
 \max_i|Z_i(T)-x_i|\le C e^{-1.85T}.
\end{equation}
We take $\Gamma_*$ to be the union of these trajectories with their
endpoints. The vector field for the array is uniformly Lipschitz
on the bounded set in question and vanishes at both limiting
configurations. The bounds therefore give a uniform estimate on
the lengths by integration.

The two block orbits are constructed by prescribing their approach
to the sites and solving backwards. To reach these orbits from
$\gamma_{d,\sigma}$, we use the last coordinate. Its target
variance is slightly larger than those of the two blocks. As it
grows, a small perturbation of the conditional mean of the blocks
given this coordinate determines how the blocks start to separate.
More precisely, Lemma~\ref{ng:lemma:startup} gives a time $T_1$ at which the joint law
of the blocks is close in $W_2$ to the product of the two array
laws at a large negative value of $\tau$. Up to $T_1$ the first
block stays close in $L^2$ to the origin, which belongs to $\Gamma_*$.

To see why the blocks then follow the two orbits, consider the target
before this last perturbation. Its moments through total degree $48$
agree with those of the product of its three marginals. The first
moments detecting the dependence of $H$ on the blocks have degrees
$24,24,1$, respectively, in $z_1,z_2,H$ (Lemma~\ref{ng:lem:code-target}). Their contribution
to the velocity first occurs at order $t^{48}$. Lemma~\ref{ng:lem:fast-target-change} gives a
further small factor when the blocks are near the origin. In
Section~\ref{ng:sec:end}, we use these estimates to compare the motion with
the product
of the two orbits until both arrays are close to their sites, after an
additional time of order $t^{-1}\log(1/t)$.

It remains to keep the particles near the sites. For either block,
with its law fixed at the stationary array, the spatial derivative
of the velocity at each site is $-\theta_0t^{31}I$ for some
$\theta_0>0$ (Lemma~\ref{ng:lem:code-array}). For instance, for the linearized equation
$\dot v=-\theta_0t^{31}v+f$ with $|f|\le Ct^{48}$ we have
\begin{align}
 |v(u)|&\le e^{-\theta_0t^{31}u}|v(0)|
     +Ct^{48}\int_0^u e^{-\theta_0t^{31}(u-w)}\dd w\notag\\
 &\le e^{-\theta_0t^{31}u}|v(0)|+Ct^{17}.
\end{align}
This calculation explains the role of the restoring force on the
time scale $t^{-31}$. On the longer scale $t^{-48}$ the motion
of $H$ could itself displace the blocks. Proposition~\ref{ng:prop:slow}
controls this motion and confines the blocks. The comparison with the particle
system in Subsection~\ref{ng:sec:end} includes
the effect of the particles outside the prescribed neighborhoods.

\subsubsection{A single test for all the iterates}
Put $M_0=(1+\delta)m_0$. Integrating the density bound following
\eqref{class} in the remaining $d-d_1$ coordinates gives
\begin{equation}
 \|(\pi_1)_\#p_*\|_\infty
 \le\left(\frac{M_0}{2\pi}\right)^{d/2}
      \left(\frac{2\pi}{m_0}\right)^{(d-d_1)/2}.
\end{equation}
Dividing a curve of length $\ell$ into arcs of length at most $r$
covers it by at most $1+\lceil\ell/r\rceil$ balls of radius $r$.
The concentric balls of radius $3r$ cover its $2r$-neighborhood.
Consequently, with constants independent of $r$,
\begin{equation}
 p_*\{x:\dist(\pi_1x,\Gamma_*)\le2r\}
 \le C_{d,\delta}(1+r^{-1})r^{d_1}\le C_{d,\delta}r^{d_1-1}.
\end{equation}
Fix $r$ so small that this last bound is at most $0.01$. Set
\begin{equation}
 \phi(x)=\min\{1,(2-r^{-1}\dist(\pi_1x,\Gamma_*))_+\}.
\end{equation}
Then $\Lip(\phi)\le1/r$, $\int\phi\dd p_*\le0.01$, and
\eqref{ng:tube} gives $\int\phi\dd q_k^{N,M}\ge0.98$.

\subsubsection{The sampling event and the passage to the flow}
Fix $\sigma$ as in Proposition~\ref{ng:small}. We claim that for
every pair of sampling laws $q_0^\sharp,p^\sharp$ in sufficiently
small $W_2$ neighborhoods of $\gamma_{d,\sigma},p_*$ in $\Ptwo$ and
$\mathcal C_{m_0,M_0}$, respectively, we have
\begin{align}
 W_2(q_0^\sharp,\gamma_{d,\sigma})+W_2(p^\sharp,p_*)&<\delta_0/2,\\
 \int e^{a_0|y|^2}\dd p^\sharp(y)&<C_0,\qquad
 \int\phi\dd p^\sharp\le0.02 .
\end{align}
Only the exponential moment requires explanation. As in
Subsection~\ref{sec:localmoment}, the minimizers of the potentials are uniformly
bounded in the unit $W_2$ ball about $p_*$. Hence,
\begin{equation}
 p^\sharp(y)\le C e^{-m_0|y|^2/4},\qquad
 \sup_{p^\sharp}\int e^{2a_0|y|^2}\dd p^\sharp(y)<\infty .
\end{equation}
This gives continuity of the exponential moment by truncation.

For each such pair of laws the strong law gives, almost surely,
\begin{equation}
 W_2(q_0^N,q_0^\sharp)+W_2(p_M,p^\sharp)\to0,\qquad
 \int e^{a_0|y|^2}\dd p_M(y)\to\int e^{a_0|y|^2}\dd p^\sharp(y).
\end{equation}
For the first convergence apply the strong law to a countable
convergence-determining family and to the second moments. Thus, on
one event, for all sufficiently large $N,M$, \eqref{ng:inputs} holds
with $\nu=q_0^N$, $p'=p_M$. It follows that
\begin{equation}\label{ng:rawgap}
 \inf_{\substack{k\ge0\\0<h_j\le h_0}}
 \int\phi\dd(q_k^{N,M}-p^\sharp)\ge0.98-0.02=0.96 .
\end{equation}
The infimum is measurable. For a fixed number of steps the positions
depend continuously on the steps and the two samples, by uniqueness
of the maximizing tables on the compact polytopes of couplings of
the labels. Thus, one can take the infimum over rational steps.

Let $q_u^\sharp$ be the flow for $q_0^\sharp,p^\sharp$. For $u>0$
take $l$ steps of size $u/l\le h_0$. By \eqref{tracklocal},
\begin{equation}
 \left|\int\phi\dd(q_l^{N,M}-q_u^\sharp)\right|
 \le\frac{C_u}r\left(W_2^2(q_0^N,q_0^\sharp)+u/l+
                  W_2(p_M,p^\sharp)\right)^{1/2}.
\end{equation}
Letting $l,N,M$ tend to infinity gives
$\int\phi\dd(q_u^\sharp-p^\sharp)\ge0.96$. This holds also at $u=0$
by continuity. We used the approximation on a finite time interval
only after establishing \eqref{ng:rawgap} for all the steps.

\subsubsection{Returning to unit variance}
Write $D_a(x)=ax$, $a>0$, and indicate the coefficient by a superscript.
Dilation preserves relative entropy with respect to the product of
the marginals and multiplies the quadratic cost by $a^2$. Consequently,
\begin{equation}\label{ng:dilation}\begin{aligned}
 \pi^{a^2\eps_*}_{(D_a)_\#q,(D_a)_\#p}
 &=(D_a,D_a)_\#\pi^{\eps_*}_{q,p},\\
 V^{a^2\eps_*}_{(D_a)_\#q,(D_a)_\#p}(ax)
 &=aV^{\eps_*}_{q,p}(x)\quad\text{for }q\text{-a.e. }x .
\end{aligned}\end{equation}
Thus, the time variable and the steps are unchanged.

\begin{proof}[Conclusion of the proof of Theorem~\ref{s2:normal}]
Given $\eps$ sufficiently large, take
\begin{equation}
 \sigma=\sqrt{\eps_*/\eps}\le r/10,\qquad a=1/\sigma,\qquad
 p=(D_a)_\#p_*,\qquad \varphi(x)=\frac{\phi(\sigma x)}{1+\sigma/r}.
\end{equation}
We have $(D_a)_\#\gamma_{d,\sigma}=\gamma_d$ and
$\|\varphi\|_\infty+\Lip(\varphi)\le1$. Moreover,
\begin{equation}
 p\in\mathcal C_{m,(1+\delta)m},\qquad m=\sigma^2m_0,\qquad
 \frac{\eps}{2\eps_*}I_d\preceq\Cov(p)\preceq
                       \frac{2\eps}{\eps_*}I_d .
\end{equation}
Dilation carries the two neighborhoods onto neighborhoods in the
spaces of the theorem since it multiplies $W_2$ by $a$. For each
pair in the resulting neighborhoods, \eqref{ng:rawgap} and the flow
bound give both inequalities in \eqref{s2:normalgap}, since
\begin{equation}
 \frac{0.96}{1+\sigma/r}\ge\frac{0.96}{1.1}>\frac45 .
\end{equation}
Here, the measure subtracted in each integral is $(D_a)_\#p^\sharp$.
\end{proof}

\begin{corollary}\label{ng:anisotropic}
Let $d$ be sufficiently large and $\delta,\eps>0$. There exist a
centered nondegenerate Gaussian $\gamma'$ of nonscalar covariance
and a constant $\kappa>0$ such that the conclusions of
Theorem~\ref{s2:normal} hold at this $\eps$ with $\gamma'$ and
$\kappa$ in place of $\gamma_d$ and $4/5$, respectively.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{s2:normal} at a sufficiently large $\eps'$,
and denote the resulting target by $p'$. The centered Gaussian with
covariance $\operatorname{diag}(1+\eta,1,\ldots,1)$ belongs to the
resulting neighborhood of $\gamma_d$ for all sufficiently small
$\eta>0$, as is seen by coupling the two Gaussians with the same
standard Gaussian vector. Put
\begin{equation}
 a=\sqrt{\eps/\eps'},\qquad
 \gamma'=\mathcal N\big(0,a^2\operatorname{diag}(1+\eta,1,\ldots,1)\big),
 \qquad p=(D_a)_\#p'.
\end{equation}
By \eqref{ng:dilation}, the test $\min(1,a)\varphi(\cdot/a)$
gives the gap $\kappa=\tfrac45\min(1,a)$. Both curvature bounds
are multiplied by $a^{-2}$.
\end{proof}

Here, we prescribe $\eps$. The construction determines the scale of
the initial covariance. Indeed, taking $\eta\le1$ and recalling
the covariance estimate in the proof of Theorem~\ref{s2:normal},
we obtain
\begin{equation}
 \frac{\lambda_{\max}(\Cov(\gamma'))}{\lambda_{\min}(\Cov(p))}
 \le\frac{2a^2}{a^2\eps'/(2\eps_*)}
 =\frac{4\eps_*}{\eps'} .
\end{equation}

\subsection{Comparable variances}\label{sec:matched}

In Subsection~\ref{ng:starts}, we could make $\sigma$ arbitrarily
small after fixing the target. This gave the last coordinate time
to grow while the two blocks were still close to the origin. A
common dilation preserves the ratios of directional variances, so
it cannot give us this freedom when the variances are comparable.
In this case we can bound the size of a persistent discrepancy,
but we do not know whether one can occur.

We now impose \eqref{s2:matched}, i.e., we fix a centered, positive, analytic
$p\propto e^{-U}$ for which
\begin{equation}
 \tfrac12 I_d\preceq D^2U\preceq2I_d,\qquad
 \tfrac12 I_d\preceq\Sigma=\Cov(p)\preceq2I_d,\qquad
 0<\eps\le\min(1,\lambda_{\min}(\Sigma)).
\end{equation}
Throughout the rest of this section the initial law is $\gamma_d$
and the step $0<h\le1$ is constant. We write
\begin{equation}
 V_j=V_{Q_j,p},\qquad T_j=\Id+hV_j,\qquad
 Q_0=\gamma_d,\qquad Q_{j+1}=(T_j)_\#Q_j .
\end{equation}
Constants $C$ may change from line to line and depend only on
$d,\eps$, unless otherwise indicated. We use the Hilbert--Schmidt
norm for matrices.

\subsubsection{Reduction to a single population iterate}
Let $\|\varphi\|_\infty+\Lip(\varphi)\le1$, and recall that
\begin{equation}
 m_\varphi(p)=\max_{s\in\mathcal W_\eps(p)}\int\varphi\dd(s-p),
 \qquad
 \mathcal W_\eps(p)=\{s\in\Ptwo:V_{s,p}|_{\supp s}=0,\
                               \tr\Cov(s)\ge\tr\Sigma\}.
\end{equation}
In particular, $m_\varphi(p)\ge0$ since $p\in\mathcal W_\eps(p)$.
Fix $c>m_\varphi(p)$ and an integer $K\ge0$. If for some $j\ge K$
we have $\eta=c-\int\varphi\dd(Q_j-p)>0$, then
\begin{align}
 \PP\left(\inf_{k\ge K}\int\varphi\dd(q_k^{N,M}-p)\ge c\right)
 &\le\PP\left(\int\varphi\dd(q_j^{N,M}-Q_j)\ge\eta\right)\notag\\
 &\le\PP\big(W_2(q_j^{N,M},Q_j)\ge\eta\big)
 \longrightarrow0
 \label{ng:oneindex}
\end{align}
by \eqref{s2:fixedk}. Here, $j$ may depend on $h,K$ and the other
fixed data, but is independent of the samples and their sizes.

To find such a $j$ we shall estimate the averages of
\begin{equation}
 \int |V_k|^2\dd Q_k\qquad\text{and}\qquad\int\Div V_k\dd Q_k .
\end{equation}
The first will ensure stationarity of a limit as $h\downarrow0$.
The second will allow us to choose the limit to have total variance
at least $\tr\Sigma$, as in Lemma~\ref{select}. We treat the second
average first, since it is here that the restriction on $K$ arises.

\subsubsection{Bounds independent of the step and the iterate}
By the calculation in Subsection~\ref{sec:localmoment} and centering, the
minimizer $y_*$ of $U$ satisfies $|y_*|\le\sqrt{2d}$. Thus, the targets
have a common Gaussian moment bound. Let $X\sim q$, and given $X$
draw $Y,X'$ from the cross and self plans, respectively. Write
$V=V_{q,p}$. For $G_a(x)=e^{a|x|^2}$, by the conditional form of Jensen's inequality,
\begin{align}
 X+hV(X)&=(1-h)X+h\E[Y+X-X'\mid X],\\
 \E G_a(X+hV(X))
 &\le(1-h)\E G_a(X)+\tfrac h2\E\big[G_a(2Y)+G_a(2X-2X')\big]\notag\\
 &\le(1-h)\E G_a(X)+Ch ,
\end{align}
where we took $a>0$ sufficiently small and used \eqref{eq:subgauss}.
Iteration, and the same calculation with $V(X)=0$ for stationary
measures, give
\begin{equation}\label{ng:mom}
 \sup_{h,j}\int G_a\dd Q_j+
 \sup_{s\ \mathrm{stationary}}\int G_a\dd s\le C .
\end{equation}
In the stationary case use $h=1$ in the first line, so no moment
of $G_a(X)$ is needed a priori.

The class of measures with this bound is compact in $W_2$ by
lower semicontinuity and uniform integrability. On this class,
\eqref{rowgrowth} and \eqref{s2:cov} imply
\begin{equation}\label{ng:growth}
 |V(x)|\le C(1+|x|),\qquad
 \|DV(x)\|+\|D B_{q,q}(x)\|\le C(1+|x|^2).
\end{equation}
Consequently, by Lemma~\ref{row} and truncation, both
$q\mapsto\int|V_{q,p}|^2\dd q$ and $q\mapsto\int\Div V_{q,p}\dd q$
are continuous on this class. The zero set of the former consists
of the stationary measures, since $V_{q,p}$ is continuous in space.
This also proves compactness of $\mathcal W_\eps(p)$ and justifies
the maximum defining $m_\varphi(p)$.

\subsection{The change in volume along the iteration}\label{ng:volume}

For the flow we estimated the integral of $\Div V_{q_t,p}$ using
the Jacobian of the characteristic map. In discrete time the analogous
calculation involves $\log\det(I_d+hDV_j)$. The bound
\eqref{ng:growth} does not even ensure that this determinant is
positive on all of $\R^d$. We first find a set of initial positions
on which the change of variables is justified at every step under
consideration.

\subsubsection{Restriction of the initial measure}
Put $R=\delta/\sqrt h$, where $0<\delta\le1$. We shall require
$\delta$ to be small here, in the proof of \eqref{ng:inc} and in
the proof of Proposition~\ref{ng:euler}. All three conditions
depend only on $d,\eps$. The constants $C$ are independent of
$\delta$, whereas the exponents in the estimates below and the
upper bound on $h$ may depend on $\delta$. By \eqref{ng:growth},
for $\delta$ and then $h$ sufficiently small,
\begin{equation}
 h\sup_{j\ge0,\ |x|\le R}\|DV_j(x)\|
 \le C(h+\delta^2)\le\tfrac12 .
\end{equation}
As $DV_j$ is symmetric, we obtain, for $x,y\in\overline B_R$,
\begin{equation}
 (T_j(x)-T_j(y))\cdot(x-y)\ge\tfrac12|x-y|^2,\qquad
 \det DT_j(x)\ge2^{-d}.
\end{equation}
In particular, $T_j$ is injective on this ball. Let $X_0\sim\gamma_d$
and $X_{j+1}=T_j(X_j)$. For $1\le n\le\exp(a\delta^2/(2h))$, by
\eqref{ng:mom} we have
\begin{equation}\label{ng:discard}
 \PP\big(\max_{0\le j<n}|X_j|\ge R\big)
 \le\sum_{j<n}\PP(|X_j|\ge R)
 \le Cn e^{-aR^2}\le C e^{-a\delta^2/(2h)} .
\end{equation}
The factor $n$ comes from allowing a different set of initial
positions to leave the ball at each step.

\subsubsection{A set of initial positions for all times}
Suppose now that, after an orthogonal change of coordinates, $p$
is a product of one-dimensional or radial factors as in
Theorem~\ref{s2:exclusion}. Each $Q_j$ has the same product structure.
Indeed, the product of the optimal plans has the required marginals
and satisfies \eqref{gibbs} with the sum of the respective potentials.
It is therefore optimal by \eqref{optimality}. In a radial factor
uniqueness of the plan under simultaneous rotations and reflections
gives equivariance of both conditional means. This proves the assertion
by induction starting with $\gamma_d$.

In a scalar factor, we use the signed coordinate, and in a radial factor
of dimension at least two, we use the radius. Write $f_j$ for the
resulting one-dimensional update and $F_j$ for the distribution
function of this variable at step $j$. Put $r=R/\sqrt d$. In the
scalar case $f_j$ is strictly increasing on $[-r,r]$. In a radial
factor the vector map fixes zero and sends $se$ to $f_j(s)e$ for
$0\le s\le r$ and any unit vector $e$. Indeed, its component along
$e$ has derivative at least $1/2$ there. For $s\ge r$, the same
component is bounded below by
\begin{equation}
 s-Ch(1+s)>r/2
\end{equation}
by \eqref{ng:growth}, applied with the other coordinates zero.
The identical estimate holds on the right in a scalar factor, and
on the left we have $f_j(-s)<-r/2$.

It follows that each $y$ with $|y|<r/2$ has a unique preimage
$z$ in the central interval and no others. For a radius we take
$0\le y<r/2$. By monotonicity there and the preceding bounds outside,
\begin{equation}\label{ng:order}
 \{s:f_j(s)\le y\}=\{s:s\le z\},\qquad F_{j+1}(y)=F_j(z)
\end{equation}
on the respective domains. Fix $\eta=C e^{-a r^2/4}<1/2$ strictly
larger than the probability of being outside the open interval
$(-r/2,r/2)$ at any step in any factor. This is possible by
\eqref{ng:mom}. With $F_j^{-1}(u)=\inf\{s:F_j(s)\ge u\}$, we claim
\begin{equation}\label{ng:ranks}
 f_j(F_j^{-1}(u))=F_{j+1}^{-1}(u)
                 \qquad(\eta<u<1-\eta).
\end{equation}
Indeed, put $y=F_{j+1}^{-1}(u)$, which lies strictly inside
$(-r/2,r/2)$. Then $F_j(z)=F_{j+1}(y)\ge u$. For $y'<y$ sufficiently
close to $y$, the corresponding central preimages $z'$ increase to
$z$ as $y'\uparrow y$ and $F_j(z')=F_{j+1}(y')<u$.
Thus, $F_j^{-1}(u)=z$. For $y=0$ in a radial factor this follows
directly from $z=0$. This proves \eqref{ng:ranks}, even in the
presence of atoms.

In each factor the initial distribution function is continuous
and strictly increasing on its domain. Hence, the initial rank $u$
is uniform on $(0,1)$ and the initial value is $F_0^{-1}(u)$.
Retain the initial positions for which all the ranks belong to
$(\eta,1-\eta)$. For each such rank, \eqref{ng:ranks} gives
\begin{equation}
 (f_{j-1}\circ\cdots\circ f_0)(F_0^{-1}(u))
       =F_j^{-1}(u)\in(-r/2,r/2)\qquad(j\ge1).
\end{equation}
Thus, the \emph{same} initial positions suffice at every step and
\begin{equation}
 |X_j|^2\le d(r/2)^2=R^2/4\quad\text{for all }j\ge0,\qquad
 \PP(\text{discarded positions})\le2d\eta .
\end{equation}
Only the population laws were used in this argument.

\subsubsection{The entropy of the restricted measure}
Taking $b_0=a\delta^2/2$ and $c_\delta=a\delta^2/(8d)$, we
have found an event $E$ determined by $X_0$ such that
\begin{equation}
 X_j\in B_R\ \text{on } E\ (0\le j<n),\qquad
 \PP(E^c)\le C e^{-2c_\delta/h}.
\end{equation}
This holds for $n\le e^{b_0/h}$ in general and for every $n$
under the product assumption. Let $\mu_j$ be the law of $X_j$
restricted to $E$, without renormalization. In particular,
$\mu_j\le Q_j$. We have $\mu_{j+1}=(T_j)_\#\mu_j$, where the field
in $T_j$ is still computed with the entire measure $Q_j$.

Since $\mu_0$ has a density, the change of variables on $B_R$
shows inductively that each $\mu_j$, $0\le j\le n$, has a density.
Writing $H(\mu)=\int\mu\log\mu$ and $m=\PP(E)$, we obtain
\begin{align}
 \mu_{j+1}(T_j(x))\det DT_j(x)&=\mu_j(x)
                  \quad\text{for }\mu_j\text{-a.e. }x,\\
 \sum_{j<n}\int\log\det(I_d+hDV_j)\dd\mu_j
 &=H(\mu_0)-H(\mu_n)\le C .
\end{align}
Indeed, the logarithms are bounded on the ball at each step,
$H(\mu_0)\le0$ by the Gaussian density bound and
\begin{equation}
 H(\mu_n)=m\KL(\mu_n/m\mid\gamma_d)+m\log m+
             \int\log\gamma_d\dd\mu_n\ge-C
\end{equation}
by \eqref{ng:mom}. Using $\log(1+z)\ge z-z^2$ for $|z|\le1/2$
on each eigenvalue, we conclude that
\begin{align}
 h\sum_{j<n}\int\Div V_j\dd Q_j
 &\le C+ Cnh e^{-c_\delta/h}
       +h^2\sum_{j<n}\int_{B_R}\|DV_j\|^2\dd Q_j .
 \label{ng:det}
\end{align}
Here, we restored the omitted mass in the linear term using
\begin{equation}
 \left|\int\Div V_j\dd(Q_j-\mu_j)\right|
 \le\PP(E^c)^{1/2}\left(\int|\Div V_j|^2\dd Q_j\right)^{1/2}
 \le C e^{-c_\delta/h}
\end{equation}
by \eqref{ng:growth} and \eqref{ng:mom}. These same bounds give
\begin{equation}\label{ng:divavg}
 \frac1n\sum_{j<n}\int\Div V_j\dd Q_j
 \le C\left(\frac1{nh}+h+e^{-c_\delta/h}\right).
\end{equation}
We keep \eqref{ng:det} for the more precise estimate at the end
of this section.

\subsection{Selection of a stationary limit}\label{ng:selection}

The descent estimate in Section~\ref{sec:flow} requires a bound on the step
depending on the number of particles. For the population iteration
we shall prove, for some $c_1>0$ and all sufficiently small $h$,
\begin{equation}\label{ng:inc}
 S_\eps(Q_{j+1},p)-S_\eps(Q_j,p)
 \le-\tfrac h2\int |V_j|^2\dd Q_j+Ch^2e^{-c_1/h}
 \qquad(j\ge0).
\end{equation}
The error comes from the part of $Q_j$ outside $B_R$ and is
independent of $j$.

\subsubsection{An upper bound for the change in the Sinkhorn divergence}
Write $q=Q_j$, $V=V_j$, $T=\Id+hV$, $q^+=T_\#q$, and
$v^2=\int|V|^2\dd q$. Using the original labels for both problems
as in Subsection~\ref{sec:comparison-labels}, we may test the new cross
problem with the old plan. This gives
\begin{equation}\label{ng:crosschange}
 A(q^+,p)-A(q,p)\ge h\int V\cdot B_{q,p}\dd q .
\end{equation}
For the self plan we need an upper bound. Lift the new optimizer
to the original labels using \eqref{lift}, i.e., set
\begin{equation}
 \dd\widehat\pi(x,y)=
 \frac{\dd\pi_{q^+,q^+}}{\dd(q^+\otimes q^+)}(T(x),T(y))
 \dd q(x)\dd q(y).
\end{equation}
This is a symmetric coupling of $q$ with itself, even if $T$ fails
to be injective. Its entropy relative to $q\otimes q$ equals that
of the new plan relative to $q^+\otimes q^+$. Applying
\eqref{optimality} to the old self problem yields
\begin{align}
 A(q^+,q^+)-A(q,q)
 &=\int\big(T(x)\cdot T(y)-x\cdot y\big)\dd\widehat\pi(x,y)
       -\eps\KL(\widehat\pi\mid\pi_{q,q})\notag\\
 &\le 2h\int V(x)\cdot y\dd\widehat\pi(x,y)+h^2v^2
       -\eps\KL(\widehat\pi\mid\pi_{q,q}) .
\end{align}
Here, we used symmetry in the linear terms and Cauchy--Schwarz in
the quadratic term.

For the potential $f_q$ in the self problem, \eqref{gibbs} gives
$\nabla f_q=B_{q,q}$ and
\begin{equation}
 \eps\log\int e^{2hV(x)\cdot y/\eps}\dd\pi_{q,q}(y\mid x)
 = f_q(x+2hV(x))-f_q(x).
\end{equation}
Comparing $\widehat\pi(\cdot\mid x)$ in relative entropy with this
exponential tilt, normalized to have mass one, gives
\begin{align}
 2h\int V(x)\cdot y\dd\widehat\pi(y\mid x)
 -\eps\KL\big(\widehat\pi(\cdot\mid x)\mid\pi_{q,q}(\cdot\mid x)\big)
 \le f_q(x+2hV(x))-f_q(x).
\end{align}
Integrating in $x$ recovers the relative entropy of the two plans
since their first marginals agree. Consequently,
\begin{align}
 S_\eps(q^+,p)-S_\eps(q,p)
 &\le-hv^2+\tfrac12h^2v^2\notag\\
 &\quad+\tfrac12\int\big(f_q(x+2hV(x))-f_q(x)
                      -2hV(x)\cdot B_{q,q}(x)\big)\dd q(x).
\end{align}
Using \eqref{ng:growth}, we bound the last line by
\begin{align}
 Ch^2\int(1+|x|^2)|V(x)|^2\dd q(x)
 &\le Ch^2(1+R^2)v^2
       +Ch^2\int_{|x|>R}(1+|x|^4)\dd q(x)\notag\\
 &\le Ch(h+\delta^2)v^2+Ch^2 e^{-a\delta^2/(2h)},
\end{align}
where the last inequality follows from \eqref{ng:mom}. For $\delta$ and then
$h$ sufficiently small this
proves \eqref{ng:inc} with $c_1=a\delta^2/2$. In particular, for every $n\ge1$,
\begin{equation}\label{ng:speed}
 \frac1n\sum_{j<n}\int|V_j|^2\dd Q_j
 \le\frac{2S_\eps(\gamma_d,p)}{nh}+Ch e^{-c_1/h}.
\end{equation}

\subsubsection{Proof of Theorem~\ref{s2:exclusion}}
Fix $0<b\le b_0$, where $b_0$ is as in the proof of \eqref{ng:det}.
We prove that, for every sufficiently small $h$ and every $K$ in
the stated range, there is a $j\ge K$ as in \eqref{ng:oneindex}.
Suppose otherwise. We can find $h_l\downarrow0$ and integers $K_l$
such that, denoting the orbit for step $h_l$ by $(Q_{l,j})_{j\ge0}$,
\begin{equation}\label{ng:bad}
 \int\varphi\dd(Q_{l,j}-p)\ge c\quad\text{for every }j\ge K_l .
\end{equation}
In the general case set $n_l=\lfloor e^{b/h_l}\rfloor$. Since
$K_l\le e^{b/(2h_l)}$,
\begin{equation}
 K_l/n_l\to0,\qquad n_l h_l\to\infty .
\end{equation}
Under the product assumption there is no upper bound on $K_l$,
but \eqref{ng:divavg} holds for all $n$. In this case we can take
$n_l=\lceil l(K_l+1/h_l)\rceil$ to obtain the same two limits.

Write $V_{l,j}=V_{Q_{l,j},p}$ and let $a_l$ denote the average
on the left-hand side of \eqref{ng:speed} for $h_l,n_l$. Then
$a_l\to0$. Retain the indices
\begin{equation}
 I_l=\left\{K_l\le j<n_l:
       \int|V_{l,j}|^2\dd Q_{l,j}\le\sqrt{a_l}+1/l\right\}.
\end{equation}
By Markov's inequality,
\begin{equation}
 1-\frac{|I_l|}{n_l}\le\frac{K_l}{n_l}
                 +\frac{a_l}{\sqrt{a_l}+1/l}\longrightarrow0 .
\end{equation}
Since the integrals of $\Div V_{l,j}$ are uniformly bounded in
absolute value by \eqref{ng:growth} and \eqref{ng:mom}, we have
\begin{align}
 \min_{j\in I_l}\int\Div V_{l,j}\dd Q_{l,j}
 &\le\frac1{|I_l|}\sum_{j\in I_l}\int\Div V_{l,j}\dd Q_{l,j}\notag\\
 &\le\frac1{n_l}\sum_{j<n_l}\int\Div V_{l,j}\dd Q_{l,j}
       +C\left(1-\frac{|I_l|}{n_l}\right)\le o(1)
\end{align}
by \eqref{ng:divavg}. Choose a minimizing index $j_l$. By
\eqref{ng:mom}, along a subsequence $Q_{l,j_l}\to s$ in $W_2$.
The continuity assertions in Subsection~\ref{sec:matched} give
\begin{equation}
 \int |V_{s,p}|^2\dd s=0,\qquad \int\Div V_{s,p}\dd s\le0 .
\end{equation}
The first identity gives stationarity. Hence, by \eqref{trace},
\begin{equation}
 \tr\Sigma-\tr\Cov(s)=\eps\int\Div V_{s,p}\dd s\le0 .
\end{equation}
Thus, $s\in\mathcal W_\eps(p)$, whereas \eqref{ng:bad} implies
$\int\varphi\dd(s-p)\ge c>m_\varphi(p)$. This contradiction and
\eqref{ng:oneindex} conclude the proof. \hfill$\square$

\subsection{Dependence on the relative Fisher information}\label{ng:fisher}

Let $\gamma=\mathcal N(0,\Sigma)$ and recall from
Subsection~\ref{sec:gerror} that
\begin{equation}
 \psi(y)=\nabla\log(p/\gamma)(y)=\Sigma^{-1}y-\nabla U(y),
 \qquad J=\int|\psi|^2\dd p .
\end{equation}
The comparison with $\gamma$ gives an upper bound on the discrepancies
left open by Theorem~\ref{s2:exclusion}. It also gives a bound for the
population iteration at a prescribed time.

\subsubsection{The discrepancy at a stationary measure}
For $s\in\mathcal W_\eps(p)$, stationarity gives
$\int x\dd s=\int y\dd p=0$. Summing \eqref{static} and using
\eqref{point} gives
\begin{align}
 \mathcal D(s)&=\tr\Sigma-\tr\Cov(s)+\tfrac{\eps^2}4J
                         \le\tfrac{\eps^2}4J,\\
 S_\eps(s,p)&\le\tfrac{\beta_*}\eps\mathcal D(s)+\tfrac{\eps^2}4J
                         \le CJ ,
\end{align}
where $\beta_*$ is the largest eigenvalue of $\Sigma$. If $J=0$,
then $s=p$. For $J>0$, by \eqref{ng:mom} and \eqref{fourier},
\begin{equation}
 \left|\int\varphi\dd(s-p)\right|^2
 \le W_2^2(s,p)\le C/\Lambda^2+Ce^{C\Lambda^2}\sqrt J\qquad(\Lambda\ge1).
\end{equation}
For $J$ sufficiently small take $\Lambda^2=(4C)^{-1}\log(1/J)$, so
the second term is at most $CJ^{1/4}$. For the remaining $J$
use $\|\varphi\|_\infty\le1$. We conclude that
\begin{equation}
 m_\varphi(p)\le\frac{C}{\sqrt{1+\log_+(1/J)}}\quad(J>0),
 \qquad m_\varphi(p)=0\quad(J=0).
\end{equation}

\subsubsection{Estimates for the population iteration}
We use $\mathcal D$ with the correction for a non-Gaussian target
in Subsection~\ref{sec:gerror}.

\begin{proposition}\label{ng:euler}
There exist $b,c_0,C,h_0>0$, depending only on $d,\eps$, such that
for $0<h\le h_0$ and $1\le n\le e^{b/h}$,
\begin{align}
 \frac1n\sum_{j<n}\big(\mathcal D(Q_j)+S_\eps(Q_j,p)\big)
 &\le C\left(J+\frac1{nh}+e^{-c_0/h}\right),\label{ng:avg}\\
 S_\eps(Q_n,p)&\le C\left(J+\frac1{nh}\right).\label{ng:last}
\end{align}
Under the product assumption of Theorem~\ref{s2:exclusion},
\eqref{ng:avg} holds for every $n\ge1$ and
\begin{equation}\label{ng:sharp}
 \limsup_{h\downarrow0}\limsup_{n\to\infty}
 \frac1n\sum_{j<n}\mathcal D(Q_j)\le\tfrac{\eps^2}4J .
\end{equation}
\end{proposition}

The error of order $h$ in \eqref{ng:divavg} would dominate $(nh)^{-1}$
for $n\gg h^{-2}$. When $J=0$, this would prevent us from obtaining
\eqref{ng:last}. We therefore return to \eqref{ng:det} and estimate
its quadratic term in terms of the very quantity we wish to bound.

\subsubsection{Control of the derivative by the two squares}
We work in an eigenbasis of $\Sigma$. Recall $\beta_i,\rho_i,a_i$ from
\eqref{rho} and put $\Gamma=\operatorname{diag}(\rho_i)$. Let
$(X,Y)\sim\pi_{q,p}$, $(X,X')\sim\pi_{q,q}$, with $q$ in the class
\eqref{ng:mom}. For an independent standard Gaussian $G$, set
\begin{equation}
 Z=\tfrac12(X+X'+\sqrt\eps G),\qquad
 w(Z)=\E[X\mid Z],\qquad g(Y)=\E[X\mid Y].
\end{equation}
Thus, putting
\begin{equation}
 W(z)=(I_d+\Gamma)w(z)-2\Gamma z,\qquad
 L(y)=\Gamma y-g(y)+\tfrac\eps2\psi(y),
\end{equation}
we have by \eqref{two-squares} and Subsection~\ref{sec:gerror},
\begin{equation}
 \mathcal D(q)=\E|\Gamma^{-1/2}W(Z)|^2+\E|L(Y)|^2 .
\end{equation}
We claim that, for $V=V_{q,p}$ and every $R\ge1$,
\begin{align}
 \int |V|^2\dd q&\le C\big(\mathcal D(q)+J\big),\label{ng:localV}\\
 \int_{B_R}\|DV\|^2\dd q
 &\le C(1+R^2)\big(\mathcal D(q)+J\big).\label{ng:localDV}
\end{align}

By \eqref{midjoint}, conditionally on $Z$, the variables $X,X'$
are independent and identically distributed. Thus,
\begin{align}
 \E[w(Z)\mid X]&=\E[X'\mid X]=B_{q,q}(X),\\
 \E[W(Z)\mid X]
 &=(I_d+\Gamma)B_{q,q}(X)-\Gamma(X+B_{q,q}(X))\notag\\
 &=B_{q,q}(X)-\Gamma X .\label{ng:selfmean}
\end{align}
For the cross plan, write $\zeta$ for the second potential in
\eqref{gibbs}, so that $\nabla\zeta=g$ by Subsection~\ref{sec:reverse}.
Writing $r_x$ for the Lebesgue density of the cross
conditional law at $x$, we have
\begin{align}
 \eps\nabla_y r_x(y)&=\big(x-g(y)-\eps\nabla U(y)\big)r_x(y),\\
 x-\E[g(Y)+\eps\nabla U(Y)\mid X=x]
 &=\eps\int_{\R^d}\nabla_y r_x(y)\dd y=0 .
\end{align}
Indeed, $g$ has at most linear growth by \eqref{rowgrowth} with
the marginals reversed. The same is true of $\nabla U$, and the
conditional law has a Gaussian moment by the proof of
Lemma~\ref{row}. Since $\Gamma^{-1}-\Gamma=\eps\Sigma^{-1}$,
\begin{align}
 \E[L(Y)+\tfrac\eps2\psi(Y)\mid X=x]
 &=\E[\Gamma^{-1}Y-g(Y)-\eps\nabla U(Y)\mid X=x]\notag\\
 &=\Gamma^{-1}B_{q,p}(x)-x .\label{ng:crossmean}
\end{align}
Subtracting \eqref{ng:selfmean} from $\Gamma$ times
\eqref{ng:crossmean} and applying the conditional form of Jensen's inequality gives
\eqref{ng:localV}.

We emphasize that the identities hold as functions of $x$ on
$\R^d$. In particular, in \eqref{ng:selfmean} we use the joint
conditional law obtained by fixing $x$ in \eqref{midjoint} and
normalizing in $z,x'$. Its $X'$ marginal is the self conditional
law by Gaussian integration, and given $Z=z$ the mean of $X'$ is
$w(z)$ independently of $x$. Thus, even for a discrete $q$, we
can differentiate the identities in $x$. Denoting the covariance
of two vectors by the matrix of pairwise covariances, we obtain
\begin{align}
 D B_{q,q}(x)-\Gamma
 &=\tfrac2\eps\Cov(W(Z),Z\mid X=x),\\
 D B_{q,p}(x)-\Gamma
 &=\tfrac1\eps\Gamma\Cov(L(Y)+\tfrac\eps2\psi(Y),Y\mid X=x).
\end{align}
The factors $2/\eps$ and $1/\eps$ come respectively from
$e^{-|x-z|^2/\eps}$ and $e^{x\cdot y/\eps}$. For the first
differentiation, $Z$ given $x$ has a Gaussian moment by its
definition and the same property for $X'$ given $x$. Furthermore,
$\E[|w(Z)|^2\mid x]\le\E[|X'|^2\mid x]$ by the conditional form of Jensen's
inequality.
For example, for any $A>0$,
\begin{align}
 &\E\big[|w(Z)|(1+|Z|)e^{A|Z|}\mid X=x\big]\notag\\
 &\qquad\le
 \E[|X'|^2\mid X=x]^{1/2}
 \E[(1+|Z|)^2e^{2A|Z|}\mid X=x]^{1/2}<\infty .
\end{align}
This gives an integrable majorant for the tilt and its first
derivatives in a neighborhood of $x$. The cross differentiation
follows in the same way.

By \eqref{rowgrowth} and the definition of $Z$,
\begin{equation}
 \E[|Z|^2+|Y|^2\mid X=x]\le C(1+|x|^2).
\end{equation}
Hence, by conditional Cauchy--Schwarz,
\begin{equation}
 \|DV(x)\|^2
 \le C(1+|x|^2)\E\big[|W(Z)|^2+|L(Y)|^2+
                               |\psi(Y)|^2\mid X=x\big].
\end{equation}
Integration on $B_R$ proves \eqref{ng:localDV}.

\subsubsection{Summation of the endpoint terms}
\begin{proof}[Proof of Proposition~\ref{ng:euler}]
As in the last calculation of Subsection~\ref{sec:gerror}, put
\begin{equation}
 \mathcal B(q)=\frac12\sum_i a_i\int x_i^2\dd q(x)
                     -A(q,p)-\tfrac12 A(q,q).
\end{equation}
The quantities $\mathcal B(Q_j)$ are uniformly bounded by
\eqref{ng:mom}, since testing $A$ with the product gives a lower
bound and Cauchy--Schwarz gives an upper bound. Put $q=Q_j$,
$q^+=Q_{j+1}$, $V=V_j$, and $v^2=\int|V|^2\dd q$. We
next estimate $A(q^+,q^+)-A(q,q)$ from below. Using the
self plan for $q$ on the original labels, we obtain
\begin{align}
 A(q^+,q^+)-A(q,q)
 &\ge 2h\int B_{q,q}\cdot V\dd q+h^2\E[V(X)\cdot V(X')]\notag\\
 &\ge 2h\int B_{q,q}\cdot V\dd q-h^2v^2.
\end{align}
Combining this with \eqref{ng:crosschange}, we have
\begin{align}
 \mathcal B(q^+)-\mathcal B(q)
 &\le h\sum_i a_i\E[X_i V_i(X)]
     -h\int(B_{q,p}+B_{q,q})\cdot V\dd q+Ch^2v^2 .
\end{align}
By \eqref{static} and the conditional variance calculation in
\eqref{div}, respectively,
\begin{align}
 \sum_i a_i\E[X_iV_i(X)]
 &=\tr\Sigma-\E|X|^2-\mathcal D(q)+\tfrac{\eps^2}4J,\\
 \int(B_{q,p}+B_{q,q})\cdot V\dd q
 &=\tr\Sigma-\E|X|^2-\eps\int\Div V\dd q .
\end{align}
The second moments cancel. Summing in $j$ and dividing by $nh$
yields
\begin{equation}\label{ng:sum}
 \frac1n\sum_{j<n}\mathcal D(Q_j)
 \le\tfrac{\eps^2}4J+\frac C{nh}
    +\frac\eps n\sum_{j<n}\int\Div V_j\dd Q_j
    +\frac{Ch}n\sum_{j<n}\int |V_j|^2\dd Q_j .
\end{equation}
Under the product assumption, use \eqref{ng:divavg} and the uniform
bound on the squared speed. Letting $n\to\infty$ and then
$h\downarrow0$ proves \eqref{ng:sharp}.

For \eqref{ng:avg}, use instead \eqref{ng:det} and
\eqref{ng:localV}--\eqref{ng:localDV} with $R=\delta/\sqrt h$.
Since $h(1+R^2)=h+\delta^2$,
\begin{align}
 \big(1-C(h+\delta^2)\big)\frac1n\sum_{j<n}\mathcal D(Q_j)
 &\le\left(\tfrac{\eps^2}4+C(h+\delta^2)\right)J
       +\frac C{nh}+Ce^{-c_\delta/h}.
\end{align}
The constant in front of $h+\delta^2$ is independent of $\delta$.
Fix $\delta$ small enough and then decrease $h_0$ so the coefficient
on the left is at least $1/2$. This proves \eqref{ng:avg} by
\eqref{point}, with $c_0=c_\delta$, for $n\le e^{b_0/h}$ in
general and for all $n$ under the product assumption.

Finally, sum \eqref{ng:inc} from each $j<n$ to $n-1$ and average
over $j$. By \eqref{ng:avg},
\begin{align}
 S_\eps(Q_n,p)
 &\le\frac1n\sum_{j<n}S_\eps(Q_j,p)+Cnh^2 e^{-c_1/h}\notag\\
 &\le C\left(J+\frac1{nh}+e^{-c_0/h}+nh^2e^{-c_1/h}\right).
\end{align}
Choose $0<b<\min(b_0,c_0,c_1/2)$. For $n\le e^{b/h}$,
\begin{equation}
 nh\big(e^{-c_0/h}+nh^2e^{-c_1/h}\big)
 \le h e^{-(c_0-b)/h}+h^3 e^{-(c_1-2b)/h}\le2 ,
\end{equation}
which proves \eqref{ng:last}.
\end{proof}

For products the same initial positions suffice for all $n$ in
\eqref{ng:det}, so the average in \eqref{ng:avg} can be taken
over arbitrarily many steps. The error $Cnh^2e^{-c_1/h}$ in the
estimate at a prescribed iterate still accumulates with $n$.

To return to \eqref{s2:open}, suppose that $c>m_\varphi(p)$.
For the constants $h_0,b$ of Theorem~\ref{s2:exclusion}, a necessary
condition for \eqref{s2:open} is
\begin{equation}
 h>h_0\qquad\text{or}\qquad K>e^{b/(2h)} .
\end{equation}
Under the product assumption we must have $h>h_0$. The step bound
may depend on $c-m_\varphi(p)$, and the theorem gives no exclusion
for $0<c\le m_\varphi(p)$. Whether \eqref{s2:open} holds for any
fixed data satisfying \eqref{s2:matched} remains open.

\clearpage
\section{Dependence on the regularization parameter}\label{sh:section}

We first keep $\eps$ fixed throughout the evolution. For
Theorems~\ref{s2:sharp} and~\ref{s2:single} we may take $m=1$.
Indeed, by \eqref{ng:dilation}, the change of variables
$x\mapsto\sqrt m\,x$ leaves time unchanged and gives
\begin{equation}
 (m,L,\eps)\mapsto(1,L/m,m\eps),\qquad
 W_j\mapsto\sqrt m\,W_j\quad(j=1,2).
\end{equation}
In these units we take $0<\eps\le1$, and constants $C$ may depend
on $d,L$. In the last subsection we allow $\eps$ to decrease to zero
along the flow. There we make no convexity assumption on the target.

\subsection{The limiting value of the Sinkhorn divergence}\label{sh:fixed}
Assume the hypotheses of the upper bound in Theorem~\ref{s2:sharp}.
In particular, $q_0$ is absolutely continuous. By
Theorem~\ref{s2:well}, the orbit is relatively compact in $W_2$.
By \eqref{diss} and \eqref{Acont}, every limit $q$ along a sequence
of times tending to infinity satisfies
\begin{equation}
 S_\eps(q,p)=\lim_{t\to\infty}S_\eps(q_t,p).
\end{equation}
For \emph{one} such limit $s$, Lemma~\ref{select} gives
$\tr\Cov(s)\ge\tr\Cov(p)$. We use this inequality to prove
\begin{equation}\label{sh:energy}
 S_\eps(s,p)\le 2\eps^2 I(p),\qquad
 I(p)=\int|\nabla\log p|^2\dd p=\int\Delta U\dd p\le dL .
\end{equation}
Thus, we will have the same bound at every limit. The identity for
the Fisher information follows by integration by parts, since
$\nabla U$ has at most linear growth and $p$ has Gaussian tails.

\subsubsection{The two mean squared displacements}
In this subsection take $q=s$ or $q=p$. Both measures are stationary,
have the same mean and have a Gaussian moment by Subsection~\ref{sec:selection}.
Take $(X,Y)\sim\pi_{q,p}$ and $(X,X')\sim\pi_{q,q}$. Since
$\E[Y-X'\mid X]=0$,
\begin{align}
 \E|X-Y|^2-\E|X-X'|^2
 &=\E|Y|^2-\E|X'|^2-2\E[X\cdot(Y-X')]\notag\\
 &=\tr\Cov(p)-\tr\Cov(q)\le0 .\label{sh:sign}
\end{align}
We calculate both terms on the left to exhibit a cancellation.

Write $g_h$ for the density of $\mathcal N(0,hI_d)$ and $H_h$ for
convolution by $g_h$. Absorb the normalizing constant of the Gaussian
into the factor of Lemma~\ref{selfmeasure} by putting
\begin{equation}\label{sh:factors}
 \begin{gathered}
 a_q=(2\pi\eps)^{d/4}\sigma_q,\qquad A_q=H_\eps a_q,\qquad
 \dd q=A_q\dd a_q,\\
 \dd\pi_{q,q}(x,x')=g_\eps(x-x')\dd a_q(x)\dd a_q(x').
 \end{gathered}
\end{equation}
The cube estimate in the proof of that lemma gives $a_q(\R^d)<\infty$.
For $G$ an independent standard Gaussian put
$Z=\tfrac12(X+X'+\sqrt\eps G)$. In the normalization
\eqref{sh:factors}, the joint law of $(X,Z,X')$ in \eqref{midjoint}
takes the form
\begin{equation}
 g_{\eps/2}(x-z)g_{\eps/2}(x'-z)\dd a_q(x)\dd z\dd a_q(x').
\end{equation}
In particular, $Z$ has density $r_q=(H_{\eps/2}a_q)^2$. Using
$|x|^2g_\eps=d\eps g_\eps+\eps^2\Delta g_\eps$ and splitting the
convolution in half, we obtain
\begin{align}
 \E|X-X'|^2
 &=d\eps+\eps^2\iint\Delta g_\eps(x-x')\dd a_q(x)\dd a_q(x')\notag\\
 &=d\eps+\eps^2\int(H_{\eps/2}a_q)\Delta(H_{\eps/2}a_q)\dd z\notag\\
 &=d\eps-\eps^2\int|\nabla H_{\eps/2}a_q|^2\dd z
 =d\eps-\tfrac{\eps^2}4 I(r_q).\label{sh:self}
\end{align}
Here, the Gaussian and its first two derivatives are in $L^2$,
as are their convolutions with $a_q$.

For the cross plan put
\begin{equation}
 b(y)=\eps^{-1}\E[X-Y\mid Y=y],\qquad \xi=\nabla\log p .
\end{equation}
The reverse conditional mean formula in Subsection~\ref{sec:reverse} gives
$\eps^2\Div b(y)=\tr\Cov(X\mid Y=y)-d\eps$. Consequently,
\begin{align}
 \E|X-Y|^2
 &=\E\tr\Cov(X\mid Y)+\eps^2\int |b|^2\dd p\notag\\
 &=d\eps+\eps^2\int(\Div b+|b|^2)\dd p\notag\\
 &=d\eps+\eps^2\int(|b|^2-b\cdot\xi)\dd p\notag\\
 &=d\eps+\eps^2\left(\|b-\xi/2\|_{L^2(p)}^2-\tfrac14 I(p)\right).
 \label{sh:cross}
\end{align}
Indeed, $b\in L^2(p)$ by the conditional form of Jensen's inequality, and
$\Div b\in L^1(p)$
by the covariance formula, so we can integrate by parts with a
cutoff and then remove it. Substituting \eqref{sh:self} and
\eqref{sh:cross} into \eqref{sh:sign} gives
\begin{equation}\label{sh:scores}
 I(r_q)+4\|b-\xi/2\|_{L^2(p)}^2\le I(p),\qquad
 \|\xi-b\|_{L^2(p)}\le\sqrt{I(p)} .
\end{equation}

\subsubsection{Comparison of the conditional laws with Gaussians}
Write $G_{x,h}=\mathcal N(x,hI_d)$ and let $\pi_{q,p}^x$ denote the
conditional law of $Y$ given $X=x$. Put
\begin{equation}
 D_q=\int\KL(\pi_{q,p}^x\mid G_{x,\eps})\dd q(x),\qquad
 \operatorname{Ent}(f)=\int f\log f
\end{equation}
for a density $f$. Expressing the costs in terms of the Gaussian
kernel, we will see in Subsection~\ref{sh:entropies} that
\begin{equation}
 \frac{S_\eps(s,p)}{\eps}
 =D_s+\int\log A_s\dd s+\int\log A_p\dd p-\operatorname{Ent}(p).
\end{equation}
We first bound $D_s$ by $\eps I(p)/2$ and each integral of $\log A_q$
by $\operatorname{Ent}(r_q)/2$. To compare the entropies of $r_q$
and $p$ we shall also need a bound on $W_2(r_q,p)$.

We use the Gaussian transport
and logarithmic Sobolev inequalities \cite{tal,gross} in the form
\begin{equation}\label{sh:gauss}
 W_2^2(\nu,G_{x,h})\le2h\KL(\nu\mid G_{x,h})
 \le h^2\int|\nabla\log(\dd\nu/\dd G_{x,h})|^2\dd\nu .
\end{equation}
See also \cite[Theorem~1.6(b),(c)]{sh:glrt} and rescale the standard
Gaussian. We will repeatedly use
\begin{equation}\label{sh:mix}
 W_2^2\left(\int\mu_x\dd q(x),\int\nu_x\dd q(x)\right)
 \le\int W_2^2(\mu_x,\nu_x)\dd q(x).
\end{equation}
Indeed, integrate the bound for any admissible pair of Kantorovich
potentials against $q$, then take the supremum.

By \eqref{gibbs} and Subsection~\ref{sec:reverse},
\begin{equation}
 \nabla_y\log\frac{\dd\pi_{q,p}^x}{\dd G_{x,\eps}}(y)
 =\xi(y)+\frac{x-\E[X\mid Y=y]}{\eps}+\frac{y-x}{\eps}
 =\xi(y)-b(y).
\end{equation}
Since $\int\pi_{q,p}^x\dd q(x)=p$, it follows from
\eqref{sh:gauss}--\eqref{sh:mix} that
\begin{equation}\label{sh:first}
 W_2^2(p,H_\eps q)
 \le2\eps D_q
 \le\eps^2\|\xi-b\|_{L^2(p)}^2\le\eps^2 I(p).
\end{equation}
For the conditional law of $Z$ given $X=x$, denoted by $\nu_x$,
\eqref{midjoint} and \eqref{sh:factors} give
\begin{equation}
 \frac{\dd\nu_x}{\dd G_{x,\eps/2}}(z)=\frac{\sqrt{r_q(z)}}{A_q(x)} .
\end{equation}
Consequently,
\begin{align}
 W_2^2(r_q,H_{\eps/2}q)
 &\le\eps\int\KL(\nu_x\mid G_{x,\eps/2})\dd q(x)\notag\\
 &=\eps\left(\tfrac12\operatorname{Ent}(r_q)-\int\log A_q\dd q\right)
 \le\tfrac{\eps^2}{16} I(r_q).\label{sh:mid}
\end{align}
The density $r_q$ is bounded and has finite second moment. Hence, its
entropy is finite. The function $\log A_q$ is bounded above and is
bounded below by $-C_q(1+|x|^2)$ by restricting $a_q$ to a ball of
positive mass.

We also use the following consequence of the same argument. For a
positive $C^1$ density $f$ with finite second moment and Fisher
information, take independent $X\sim f$ and $G\sim G_{0,h}$. The
conditional law of $X$ given $X+G=z$ has density $x\mapsto f(x)/(H_h f)(z)$
relative to $G_{z,h}$. Integrating these two laws against $(H_h f)(z)\dd z$
gives $f$ and $H_{2h}f$, respectively. Hence, by
\eqref{sh:gauss}--\eqref{sh:mix},
\begin{equation}\label{sh:heat}
 W_2^2(f,H_{2h}f)\le h^2 I(f).
\end{equation}
Thus, by contraction under convolution with a common probability law,
\begin{align}
 W_2(r_q,p)
 &\le W_2(r_q,H_{\eps/2}r_q)+W_2(H_{\eps/2}r_q,H_\eps q)
                                    +W_2(H_\eps q,p)\notag\\
 &\le\tfrac\eps4\sqrt{I(r_q)}+W_2(r_q,H_{\eps/2}q)+\eps\sqrt{I(p)}
 \le\tfrac{3\eps}2\sqrt{I(p)} .
\end{align}

\subsubsection{Cancellation of the entropy terms}\label{sh:entropies}
We need an upper bound on $\operatorname{Ent}(r_q)-\operatorname{Ent}(p)$.
Apply the HWI inequality \cite[Proposition~1.5]{sh:glrt} to the pair
$p,r_q$ in this order, with reference measure $G_{0,R}$, $R\ge1$.
Its negative log density is smooth and nonnegative, as required
in Setting~1(a) of that reference. Expanding the two relative entropies gives
\begin{align}
 \operatorname{Ent}(r_q)-\operatorname{Ent}(p)
       +\frac1{2R}\int |x|^2\dd(r_q-p)
 &\le W_2(r_q,p)\|\nabla\log r_q+x/R\|_{L^2(r_q)}
       -\frac1{2R}W_2^2(r_q,p).
\end{align}
Letting $R\to\infty$ and using \eqref{sh:scores}, we conclude that
\begin{equation}
 \operatorname{Ent}(r_q)-\operatorname{Ent}(p)
 \le W_2(r_q,p)\sqrt{I(r_q)}\le\tfrac{3\eps}2 I(p).
\end{equation}

We now return to the costs in \eqref{cost}. By disintegration
for the cross plan and \eqref{sh:factors} for the self plan,
\begin{equation}
 \frac{\dd\pi_{q,p}}{\dd(q\otimes p)}(x,y)
 =\frac{\dd\pi_{q,p}^x}{\dd G_{x,\eps}}(y)\frac{g_\eps(x-y)}{p(y)},
 \qquad
 \frac{\dd\pi_{q,q}}{\dd(q\otimes q)}(x,x')
 =\frac{g_\eps(x-x')}{A_q(x)A_q(x')}.
\end{equation}
Taking logarithms and integrating gives
\begin{equation}\label{sh:costs}\begin{aligned}
 C_\eps(q,p)/\eps
 &=D_q-\operatorname{Ent}(p)-\tfrac d2\log(2\pi\eps),\\
 C_\eps(q,q)/(2\eps)
 &=-\int\log A_q\dd q-\tfrac d4\log(2\pi\eps).
\end{aligned}\end{equation}
In the difference \eqref{debiased} the constants cancel. Using
\eqref{sh:first} and \eqref{sh:mid} for $q=s,p$ gives
\begin{align}
 \frac{S_\eps(s,p)}{\eps}
 &=D_s+\int\log A_s\dd s+\int\log A_p\dd p-\operatorname{Ent}(p)\notag\\
 &\le D_s+\tfrac12\big(\operatorname{Ent}(r_s)+\operatorname{Ent}(r_p)\big)
            -\operatorname{Ent}(p)
 \le 2\eps I(p).
\end{align}
This proves \eqref{sh:energy}. Only the entropies of $r_s,r_p$
and $p$ enter the comparison, so $s$ itself may be singular.

\subsection{The logarithmic improvement}\label{sh:improvement}
Now let $q$ be any limit of the flow as $t\to\infty$. We will prove
\begin{equation}\label{sh:smooth}
 W_2(H_\eps q,H_\eps p)\le C\eps\sqrt{I(p)} .
\end{equation}
For the particular limit $s$ this follows from \eqref{sh:first}
and \eqref{sh:heat}. For an arbitrary limit $q$ we do not know
the sign in \eqref{sh:sign}, but the energy bound \eqref{sh:energy}
still holds. We use it to compare $\pi_{q,p}^x$ with the conditional
law $R_x$ of the self plan of $p$ at the \emph{same} point $x$.
Indeed, by \eqref{sh:factors}, we may put
\begin{equation}
 \dd R_x(y)=\frac{g_\eps(x-y)}{A_p(x)}\dd a_p(y),\qquad
 qR=\int R_x\dd q(x).
\end{equation}
Averaging $\pi_{q,p}^x$ against $q$ gives $p$. Thus, a comparison
of the conditional laws controls the middle term in
\begin{equation}
 W_2(H_\eps q,H_\eps p)
 \le W_2(H_\eps q,qR)+W_2(qR,p)+W_2(p,H_\eps p).
\end{equation}
To estimate the first term, we use the fact that the following logarithmic
derivative is independent of $x$.
\begin{equation}
 \nabla_y\log\frac{\dd R_x}{\dd G_{x,\eps}}(y)=\nabla\log a_p(y).
\end{equation}
The last term is bounded by \eqref{sh:heat}.

\subsubsection{A comparison by relative entropy}
Since $q$ has a Gaussian moment by Theorem~\ref{s2:well}, we may
use \eqref{sh:factors} for $q$ as well. Form the probability measure
\begin{equation}
 \dd\omega(x,y)=\frac1Z g_\eps(x-y)\dd a_q(x)\dd a_p(y).
\end{equation}
By Cauchy--Schwarz,
\begin{equation}
 0<Z=\int (H_{\eps/2}a_q)(z)(H_{\eps/2}a_p)(z)\dd z
     =\int\sqrt{r_q r_p}\dd z\le1 .
\end{equation}
The first marginal of $\omega$ is $Z^{-1}A_p a_q$ and its conditional
law at $x$ is $R_x$. By the chain rule for relative entropy and the
self cost identity in \eqref{sh:costs},
\begin{align}
 \int\KL(\pi_{q,p}^x\mid R_x)\dd q(x)
 &\le\KL(\pi_{q,p}\mid\omega)\notag\\
 &=\KL(\pi_{q,p}\mid q\otimes p)
   +\int\log\frac{ZA_q(x)A_p(y)}{g_\eps(x-y)}\dd\pi_{q,p}(x,y)\notag\\
 &=S_\eps(q,p)/\eps+\log Z\le 2\eps I(p).\label{sh:cond}
\end{align}
Only the last inequality uses that $q$ is a limit of the flow.

\subsubsection{Curvature of the conditional laws}
To convert \eqref{sh:cond} into a bound of order $\eps^2$ on the
mean squared distance, we need a lower bound of order $1/\eps$
on $-D^2\log R_x$. We give the covariance argument of Chewi and
Pooladian~\cite[proof of Theorem~8]{sh:cp} in the self case.
By \eqref{gibbs} and \eqref{rowcov}, writing $R_x$ also for the
density, we have
\begin{equation}
 -D_y^2\log R_x(y)=D^2U(y)+\eps^{-2}\Cov(R_y).
\end{equation}
In particular, this matrix is independent of $x$. Denote the
infimum and supremum of its quadratic forms over all $y$ and unit
vectors by $\lambda,\Lambda$. We have $\lambda\ge1$. By the
Brascamp--Lieb inequality \cite[Proposition~10.1(a)]{sw},
$\Cov(R_y)\preceq\lambda^{-1}I_d$, so $\Lambda<\infty$.

Conversely, let $Y$ have any one of these densities $e^{-W}$.
Integrating by parts twice, for $|v|=1$ we obtain
\begin{align}
 1&=\E[(v\cdot(Y-\E Y))\partial_v W(Y)]\notag\\
 &\le\Var(v\cdot Y)^{1/2}\E[|\partial_v W(Y)|^2]^{1/2}
 =\Var(v\cdot Y)^{1/2}\E[\partial_{vv}W(Y)]^{1/2}
 \le(\Lambda\Var(v\cdot Y))^{1/2}.
\end{align}
The two Hessian bounds give Gaussian decay and at most linear
growth of $\nabla W$, justifying the integrations. It follows that
\begin{align}
 \lambda&\ge1+\frac1{\eps^2\Lambda},\\
 \Lambda&\le L+\frac1{\eps^2\lambda}
             \le L+\frac{\Lambda}{1+\eps^2\Lambda},\\
 (\eps\Lambda)^2&\le L(1+\eps^2\Lambda)\le L(1+\eps\Lambda).
\end{align}
Since $D^2\log a_p=\eps^{-1}I_d+D_y^2\log R_x$, we conclude that
\begin{equation}\label{sh:curv}
 \lambda\ge c/\eps,\qquad \Lambda\le C/\eps,\qquad
 \|D^2\log a_p\|_\infty\le C/\eps .
\end{equation}

\subsubsection{The distance after Gaussian convolution}
The transport inequality \cite[Theorem~1.6(b)]{sh:glrt} gives
\begin{equation}
 W_2^2(\nu,R_x)\le(2/\lambda)\KL(\nu\mid R_x).
\end{equation}
In Setting~1(a) of that reference the negative log density of
the reference law is smooth and nonnegative. We explain why the
inequality applies here. Write $R_x=e^{-W}\dd y$ and mollify $W$
with an even smooth probability kernel $\chi_r$ supported in $B_r$.
For $W_r=W*\chi_r+\log\int e^{-W*\chi_r}\dd y$, we have
\begin{align}
 \lambda I_d\preceq D^2 W_r&\preceq\Lambda I_d,\qquad
 \|W*\chi_r-W\|_\infty\le\tfrac12\Lambda r^2,\\
 \|W_r-W\|_\infty&\le2\|W*\chi_r-W\|_\infty\le\Lambda r^2 .
\end{align}
For the second bound use Taylor's formula and evenness. Dilating
both measures by $b$ adds $d\log b$ to the negative log density
at the corresponding points. For $b$ large enough this makes the
new potential nonnegative. The squared distance is multiplied by
$b^2$, the curvature lower bound by $b^{-2}$, and relative entropy
is unchanged. Thus, the inequality holds with reference law
$e^{-W_r}\dd y$. Letting $r\downarrow0$ gives the assertion, since
the uniform bound on $W_r-W$ gives both convergence in $W_2$ and
convergence of the relative entropies for each $\nu$ of finite
relative entropy.

We obtain from \eqref{sh:mix},
\eqref{sh:cond}, and \eqref{sh:curv},
\begin{equation}
 W_2^2(qR,p)\le\int W_2^2(R_x,\pi_{q,p}^x)\dd q(x)
 \le\frac2\lambda\int\KL(\pi_{q,p}^x\mid R_x)\dd q(x)
 \le C\eps^2 I(p).
\end{equation}
For $q=p$, the relative score in \eqref{sh:first} is
$\nabla\log a_p$. Thus, by \eqref{sh:scores} and an optimal coupling,
\begin{align}
 \|\nabla\log a_p\|_{L^2(qR)}
 &\le\|\nabla\log a_p\|_{L^2(p)}
           +\|D^2\log a_p\|_\infty W_2(qR,p)
 \le C\sqrt{I(p)} .
\end{align}
Applying \eqref{sh:gauss} to $R_x$ and integrating in $x$ gives
\begin{align}
 W_2^2(H_\eps q,qR)
 &\le\int W_2^2(G_{x,\eps},R_x)\dd q(x)
 \le\eps^2\|\nabla\log a_p\|_{L^2(qR)}^2
 \le C\eps^2 I(p).
\end{align}
Together with \eqref{sh:heat} this proves \eqref{sh:smooth}.

\subsubsection{Removing the Gaussian convolutions}
Adding an independent Gaussian with law
$G_{0,\eps}$ gives a coupling of cost $\sqrt{d\eps}$ in $W_2$. To improve on this
bound we use a smoothing kernel with compact Fourier support,
as in the proof of \cite[Theorem~2]{nguyen}. Here, we have a
$W_2$ estimate on the convolved measures and only second moments
are needed to undo the convolution. The difficulty is that the
inverse Fourier multiplier gives a kernel which changes sign.
More precisely, for a probability density $J_a$ at scale $a$ we
construct in Lemma~\ref{sh:inverse} a signed kernel $K_a=K_+-K_-$
such that $H_\eps K_a=J_a$. Then
\begin{align}
 q*J_a+(H_\eps q)*K_-&=(H_\eps q)*K_+,\\
 p*J_a+(H_\eps p)*K_-&=(H_\eps p)*K_+ .
\end{align}
Translating both coordinates of a coupling of $H_\eps q,H_\eps p$
by the same vector and averaging against $K_+$ couples the two
right-hand sides. Doing the same with $K_-$ couples the measures
added on the left. We use these two couplings to construct one
of $q*J_a$ and $p*J_a$.

\begin{lemma}\label{sh:cancel}
Let $\mu,\nu\in\Ptwo$ and let $\alpha,\beta$ be nonnegative measures
of equal mass such that $\alpha\le K\mu$ for some $0<K<\infty$.
Suppose $\Gamma_+$ couples $\mu+\alpha$ to $\nu+\beta$ and
$\Gamma_-$ couples $\alpha$ to $\beta$. Put
$C_\pm=\int|x-y|^2\dd\Gamma_\pm(x,y)$. Then
\begin{equation}
 W_2(\mu,\nu)\le
 \frac{\sqrt{C_+}+\sqrt{C_-}}{1-\sqrt{K/(1+K)}}.
\end{equation}
\end{lemma}
\begin{proof}
We may assume $C_+,C_-<\infty$ and $\alpha\ne0$, since otherwise
the assertion is immediate. Start with the law $\mu$. From $x$ draw $y$ according to the
conditional law of $\Gamma_+$ given $x$. Stop at $y$ with probability
$(\dd\nu/\dd(\nu+\beta))(y)$. Otherwise return to a new point $x$
using the reverse conditional of $\Gamma_-$ given $y$, and repeat.

Let $P$ send the initial measure of a round to the measure of points
returned for the next round. For input $\mu+\alpha$ the measure after
the first move is $\nu+\beta$. The part that continues thus has
measure $\beta$ and the return move sends it to $\alpha$. Hence,
$P(\mu+\alpha)=\alpha$. Let $\theta=K/(1+K)$. By positivity
and the inequality $\alpha\le\theta(\mu+\alpha)$, we have
\begin{equation}
 P^j\mu\le\theta^j(\mu+\alpha),\qquad
 \sum_{j=0}^nP^j\mu=(\mu+\alpha)-P^{n+1}(\mu+\alpha).
\end{equation}
Thus, the procedure stops almost surely and the sum of the input
measures is $\mu+\alpha$. The stopping law is therefore $\nu$.
In round $j$, the law of the outward move, restricted to paths
making it, is dominated by $\theta^j\Gamma_+$. The corresponding
law for the return move is dominated by the transpose of
$\theta^j\Gamma_-$. Set the displacement of an unperformed move
equal to zero. With $X_0$ as the starting point and $Y$ as the stopping point,
the triangle inequality in $L^2$ gives
\begin{equation}
 W_2(\mu,\nu)\le\|X_0-Y\|_2
 \le\sum_{j\ge0}\theta^{j/2}\big(\sqrt{C_+}+\sqrt{C_-}\big)
 =\frac{\sqrt{C_+}+\sqrt{C_-}}{1-\sqrt\theta}.\qedhere
\end{equation}
\end{proof}

\begin{lemma}\label{sh:inverse}
For any $q,p\in\Ptwo$ and $a,\eps>0$ we have \eqref{s2:inverse}, i.e.,
\begin{equation}
 W_2(q,p)\le C_da+C_de^{C_d\eps/a^2}W_2(H_\eps q,H_\eps p).
\end{equation}
\end{lemma}
\begin{proof}
Write $\operatorname{sinc} x=\sin(x)/x$ with value one at zero.
We normalize
\begin{equation}
 j(x)=c\big(\operatorname{sinc}^4 x+
 \operatorname{sinc}^4(x+\pi/2)+\operatorname{sinc}^4(x-\pi/2)\big)
\end{equation}
to have integral one. We added the translates to ensure that
$j(x)\asymp(1+|x|)^{-4}$. Indeed, $j$ is positive on compact sets
and $\sin^4 x+\cos^4 x\ge1/2$. Set $J(x)=\prod_i j(x_i)$ and
$J_a(x)=a^{-d}J(x/a)$. We seek a signed kernel $K_a$ such that
$H_\eps K_a=J_a$. With $\widehat f(\xi)=\int e^{-\mathrm i x\cdot\xi} f(x)\dd x$,
this amounts to
\begin{equation}
 \widehat K_a(\xi)=\widehat J(a\xi)e^{\eps|\xi|^2/2}.
\end{equation}
We claim that
\begin{equation}\label{sh:kernel}
 |K_a|+H_\eps|K_a|\le C_d e^{C_d\eps/a^2} J_a .
\end{equation}
Up to a constant, $\widehat j$ is the fourfold convolution of
$\ind_{[-1,1]}$ multiplied by $1+2\cos(\pi\xi/2)$. Each of its
distributional derivatives through order four is a finite measure,
since we may differentiate each interval factor once. For
$b=\eps/a^2$, let $k_b$ have Fourier transform
$\widehat j(\xi)e^{b\xi^2/2}$. The product rule on $[-4,4]$ and
Fourier inversion give
\begin{align}
 (1+|x|^4)|k_b(x)|
 &\le (2\pi)^{-1}\left(\|\widehat k_b\|_1+
              \|\partial_\xi^4\widehat k_b\|_{\rm TV}\right)
 \le C(1+b)^4e^{8b},\\
 |K_a(x)|&=a^{-d}\prod_i|k_b(x_i/a)|\le C_de^{C_db}J_a(x).
\end{align}
For the second term in \eqref{sh:kernel}, use
$1+|x_i|/a\le(1+|x_i-y_i|/a)(1+|y_i|/a)$ to obtain
\begin{equation}
 \frac{(H_\eps J_a)(x)}{J_a(x)}
 \le C_d\int\prod_i(1+|y_i|/a)^4g_\eps(y)\dd y
 \le C_d(1+b)^{2d}.
\end{equation}

Write $K_a=K_+-K_-$ for its positive and negative parts and put
$K=C_de^{C_db}$ as in \eqref{sh:kernel}. Since $H_\eps K_a=J_a$,
\begin{align}
 \mu&=q*J_a,& \alpha&=(H_\eps q)*K_-=q*(H_\eps K_-)\le K\mu,\\
 \nu&=p*J_a,& \beta&=(H_\eps p)*K_-=p*(H_\eps K_-)\le K\nu,\\
 \mu+\alpha&=(H_\eps q)*K_+,&
 \nu+\beta&=(H_\eps p)*K_+ .
\end{align}
Take an optimal coupling of $H_\eps q,H_\eps p$, translate both
coordinates by $z$ and integrate against $K_\pm(z)\dd z$. This gives
the two couplings of Lemma~\ref{sh:cancel}, with costs
\begin{equation}
 C_\pm=\|K_\pm\|_1 W_2^2(H_\eps q,H_\eps p)
 \le K W_2^2(H_\eps q,H_\eps p).
\end{equation}
Since $(1-\sqrt{K/(1+K)})^{-1}\le2(1+K)$,
\begin{align}
 W_2(q,p)&\le W_2(q,\mu)+W_2(\mu,\nu)+W_2(\nu,p)\notag\\
 &\le 2a\left(\int |x|^2 J(x)\dd x\right)^{1/2}
       +4(1+K)\sqrt K\,W_2(H_\eps q,H_\eps p).
\end{align}
This proves the lemma after increasing $C_d$.
\end{proof}

\begin{proof}[Conclusion of the proof of \eqref{s2:upper}]
With $C_d$ as in Lemma~\ref{sh:inverse}, choose $B,a>0$ so that
\begin{equation}
 B^2\ge4C_d,\qquad a=B\sqrt{\frac{\eps}{1+\log(1/\eps)}} .
\end{equation}
For each limit $q$, by the lemma, \eqref{sh:smooth}, and $I(p)\le dL$,
\begin{align}
 W_2(q,p)&\le C_da+C\eps\exp\left(\frac{C_d}{B^2}(1+\log(1/\eps))\right)\notag\\
 &\le C_da+C\eps^{3/4}\le Ca .
\end{align}
Relative compactness gives the same bound on
the limit superior. Undoing the dilation gives \eqref{s2:upper}.
\end{proof}

\subsection{Sharpness of the bound on the long-time error}\label{sh:choice}
Assume $d\ge3$. To prove \eqref{s2:lower} we return to the strict
finite equilibria of Section~\ref{sec:linear}. We need a lower bound
on the distances between their sites as $\eps\downarrow0$.
In Proposition~\ref{prop:background}, we fixed $\eps$ before sending
the mesh size $a$ to zero. Here, we must retain the curvature bounds
on the target with $a$ of order $1/\sqrt{\log(1/\eps)}$.

Put $\lambda=(1+L)/2$ and make the change of variables in
Subsection~\ref{sec:realization} with
\begin{equation}
 \Lambda=\lambda I_d,\qquad
 A=\alpha I_d,\qquad 1-\alpha^2=\eps\lambda\alpha,\qquad
 D=\sqrt{\alpha\eps}\,I_d .
\end{equation}
If $v$ is real, bounded below by a positive constant and $v-1$ is
a Schwartz function of compact Fourier support, then $u(w)=v(Dw)$
gives the background density in \eqref{eq:background}
\begin{equation}\label{sh:background}
 b_{\eps,v}(y)\propto\gamma_\Lambda(y)v(y)(H_{\alpha\eps}v)(\alpha y),
\end{equation}
where $\gamma_\Lambda$ has precision matrix $\Lambda$.
For Theorem~\ref{s2:sharp}, we only need $v=1$ and $k=2$ in the
following lemma. The independence of $K_k$ from $v$ will be important for
Theorem~\ref{s2:single}.

\begin{lemma}\label{sh:mesh}
For each integer $k\ge2$ there is $K_k>0$ depending only on $d,L,k$
such that, for every $v$ as above and every sufficiently small $\eps$,
there is a positive, analytic target $p_\eps$ admitting a strict finite
equilibrium as in \eqref{eq:strict-sites}. Its sites in the original
coordinates and the target satisfy
\begin{equation}\label{sh:ck}
 \min_{i\ne j}|x_i-x_j|\ge c_d a\sqrt\eps,\qquad
 \|\log(p_\eps/b_{\eps,v})\|_{C_b^k}=o(1),\qquad
 a^{-2}=K_k\log(1/\eps).
\end{equation}
The threshold on $\eps$ may depend on $v$.
\end{lemma}

\subsubsection{Choice of frequencies and size of the array}
We retain the notation of the proof of
Proposition~\ref{prop:background}. The distance from the contracted
box $[-\alpha R,\alpha R]^d$ to the boundary of $[-R,R]^d$ is
$(1-\alpha)R$. Since $1-\alpha$ is now of order $\eps$, we must
enlarge the array to keep this distance of order $1/a$. We track the
dependence on $R$ both in the Fourier estimates and when differentiating
the density in \eqref{eq:physical-target}.

Recall that the cubature cancels
the nonzero frequencies of squared length less than $M_g$, while
the trigonometric polynomial $P_t$ with strict maxima at the
displaced nodes uses frequencies of squared length at most $n_0$.
By Lemmas~\ref{lem:three} and~\ref{lem:dimfive} and the products
in Subsection~\ref{sec:fourier}, we can take $J=1$ and $n_0/M_g\le11/12$.
Fix $\sqrt{11/12}<\alpha_0<1$. For small $\eps$ we have
$\alpha\ge\alpha_0$. Choose the constants of the construction so that
\begin{align}
 u_*&=\sqrt{n_0}/\alpha_0+\delta
            <\theta_0<\theta_1<\theta_2<\sqrt{M_g},\\
 B,L_1&>J+2,\qquad
 (B+2L_1)b<(\theta_0^2-u_*^2)/2,\qquad
 (J+2L_1+1)b<\delta^2/16 .
\end{align}
Using the fixed lower bound $\alpha_0$ in $u_*$ allows us to
choose all these constants, including $\delta,b>0$, independently
of $\eps,v$. The frequencies to be inverted have length at most
$u_*/a$. We take
\begin{equation}\label{sh:parameters}
 t=e^{-b/a^2},\qquad r_a=t^{L_1},\qquad
 \ell_a=e^{-u_*^2/(2a^2)}t^B,\qquad R=\frac{B_0}{\eps a} .
\end{equation}
We fix $B_0$ sufficiently large in Subsection~\ref{sh:truncation}, also
independently of $\eps,v$.

Write $\mu_X^R$ for the part of the array retained in $[-R,R]^d$
after the independent motions of size at most $r_a$, and $\mu_X$
for the entire array with the omitted sites left in place.
Recall that $T_a$ cuts off the frequencies of $\mu_X$ between
$\theta_1/a$ and $\theta_2/a$, while $\Psi_X$ cuts off the frequencies
of $\rho_X=H(u\mu_X)$ between $\delta/(2a)$ and $\delta/a$, with $H=H_1$.

The Fourier measure of $u$ is the pushforward of that of $v$ by
$\xi\mapsto\sqrt{\alpha\eps}\,\xi$. Its total variation is unchanged
and for small $\eps$ its support lies in the unit ball. Thus, the
estimates on unit cubes giving \eqref{eq:low}--\eqref{eq:high}
and the approximation of $\rho_X=H(u\mu_X)$ by $\Psi_X$ give
\begin{align}
 \|T_a\mu_X-1\|_{C_b^k}
 &\le C_k(a^{-k}t+a^{-k-1}r_a),\\
 \|H[u(T_a-I)\mu_X]\|_{C_b^k}
 &\le C_{v,k}a^{-C_k}e^{-\theta_0^2/(2a^2)},\\
 \|\Psi_X-\rho_X\|_{C_b^2}
 &\le C_v a^{-C}e^{-\delta^2/(16a^2)}.
\end{align}
The number of displaced sites enters the estimate
for the total variation of the Fourier measures. Moving the retained sites changes the array by a signed measure
of total variation at most $2\sum_i m_i\le C(1+R)^d$. Multiplication
by $u$ costs at most $\|v\|_\infty$. Both cutoffs restrict the
resulting Fourier transforms to a ball of volume $O(a^{-d})$.
Including the periodic part gives
\begin{equation}
 \|\widehat{\Psi_X}\|_{\rm TV}+
 \|\widehat{T_a\mu_X}\|_{\rm TV}\le C_v(1+R)^d a^{-d}.
\end{equation}
In this calculation the hats denote Fourier measures as in
Subsection~\ref{sec:realization}.

Recall the choice of the second factor,
\begin{equation}
 c_X(w)=u(w)T_a\mu_X(w)+\ell_a
 H^{-1}\!\left[\Psi_X(\,\cdot\,)P_t(\,\cdot\,/(\alpha a))\right](w).
\end{equation}
Since $H^{-1}$ costs at most $e^{u_*^2/(2a^2)}$ on these frequencies,
while the Fourier coefficients of $P_t$ have absolute sum at most
$Ct^{-J}$, we obtain
\begin{align}
 \|c_X-uT_a\mu_X\|_{C_b^k}
 &\le C_{v,k}(1+R)^d a^{-d-k}\ell_a t^{-J}e^{u_*^2/(2a^2)}\notag\\
 &\le C_{v,k}\eps^{-d}a^{-2d-k}e^{-(B-J)b/a^2}.
\end{align}
Since $B-J>2$, $L_1>2$, and $\theta_0^2/2>b$, we can absorb the
powers of $a^{-1}$ into the exponentials. Put $\eta=b/2$. Using
$\rho_X-Hu=H[u(T_a\mu_X-1)]-H[u(T_a-I)\mu_X]$, we get
\begin{equation}\label{sh:factor-bound}
 \|c_X-u\|_{C_b^k}\le C_{v,k}\eps^{-d}e^{-\eta/a^2},\qquad
 \|\rho_X-Hu\|_{C_b^k}\le C_{v,k}e^{-\eta/a^2}.
\end{equation}
In \eqref{sh:ck} choose
\begin{equation}
 M_k=\max\{d,k\}+k/2,\qquad K_k=(M_k+2)/\eta .
\end{equation}
Indeed, the mass of the retained sites costs a factor $\eps^{-d}$
above, while differentiating the quotient in \eqref{eq:physical-target}
will cost $\eps^{-k}$. Both estimates incur the additional factor
$\eps^{-k/2}$ upon returning to the original coordinates.
Since $e^{-\eta/a^2}=\eps^{M_k+2}$ and $u,Hu\ge\inf v>0$,
both $c_X$ and $\rho_X$ are bounded above and away from zero
uniformly in the displacements for all sufficiently small $\eps$.

\subsubsection{Truncation of the array}\label{sh:truncation}
Put $\rho_R=H(u\mu_X^R)$. Recall that the Laplace transforms of
the self and cross factors satisfy
\begin{align}
 e^{-|\alpha z|^2/2}G(Dz)&=\rho_R(\alpha z),\\
 e^{-|\alpha z|^2/2}F(Dz)&=
 \int g_1(w-\alpha z)c_X(w)\frac{\rho_X(\alpha w)}{\rho_R(\alpha w)}
       \dd w .
\end{align}
We compare the second expression with $(Hc_X)(\alpha z)$ in
$C^2$ on $|z|_\infty\le R+2r_a$, keeping the sites fixed.
Write $Q_R=[-R,R]^d$ and put
\begin{equation}
 \tau=(1-\alpha^2)R=\lambda\alpha B_0/a,\qquad h=w-\alpha z .
\end{equation}
Since $|z|_\infty\le R+2r_a$, we have
$R-|\alpha^2z|_\infty\ge\tau-2r_a$. Thus, the ball of radius
$\tau-2r_a$ about $\alpha^2z$ lies in $Q_R$. Writing
$\alpha w=\alpha^2z+\alpha h$, we obtain
\begin{align}
 \dist(\alpha w,Q_R)&\le(\alpha|h|-\tau+2r_a)_+,\\
 R-|\alpha w|_\infty&\ge\tau-2r_a-\alpha|h| .
\end{align}
The gain of $\tau$ in the first estimate will offset the growth of
$1/\rho_R(\alpha w)$ outside the box.

The projection of $\alpha w$ onto $Q_R$ lies within $Ca$
of a retained site of mass at least $ca^d$. Its contribution gives
\begin{equation}
 \rho_R(\alpha w)\ge c_v a^d
 \exp\left(-\tfrac12\big(\dist(\alpha w,Q_R)+Ca\big)^2\right).
\end{equation}
For fixed $\eps$ we have $\alpha<1$ and
$\dist(\alpha w,Q_R)\le\alpha|w|$. Consequently,
\begin{equation}
 \frac{g_1(w)}{\rho_R(\alpha w)}
 \le C_v a^{-d}\exp\left(-\tfrac12(1-\alpha^2)|w|^2+Ca|w|+Ca^2\right).
\end{equation}
This gives a Gaussian moment for the cross factor. We may therefore
differentiate the integral in $z$ before splitting the domain
according to $|h|$. We now estimate the error uniformly in $\eps$.

For $|h|\le\tau/2$, we have $R-|\alpha w|_\infty\ge\tau/3$ for
small $\eps$. Summing the omitted Gaussian tails over unit cubes
as in Subsection~\ref{sec:realization} gives
\begin{equation}
 0\le\rho_X(\alpha w)-\rho_R(\alpha w)\le C_v e^{-c\tau^2},
 \qquad
 \left|\frac{\rho_X(\alpha w)}{\rho_R(\alpha w)}-1\right|
 \le C_v e^{-c\tau^2}
\end{equation}
by \eqref{sh:factor-bound}. Since the derivatives of $g_1$ are
integrable, the error on this region is at most $C_v e^{-c\tau^2}$
through two derivatives. Also $R-|\alpha z|_\infty\ge
\tau/(1+\alpha)-2r_a\ge\tau/3$, so the same summation, with up to
two derivatives on the Gaussian, gives
\begin{equation}
 \|(\rho_X-\rho_R)(\alpha\,\cdot\,)\|_{C^2(Q_{R+2r_a})}
 \le C_v e^{-c\tau^2}.
\end{equation}

For $|h|\ge\tau/2$, take $\eps$ small enough that $2r_a+Ca\le\tau/4$.
Then
\begin{align}
 \dist(\alpha w,Q_R)+Ca
 &\le (|h|-\tau+2r_a)_++Ca\le |h|-\tau/4,\\
 -|h|^2+\big(\dist(\alpha w,Q_R)+Ca\big)^2
 &\le-\tfrac12\tau|h|+\tfrac1{16}\tau^2
 \le-\tfrac38\tau|h| .
\end{align}
Consequently, for $|\beta|\le2$ and $\tau\ge1$,
\begin{align}
 \int_{|w-\alpha z|\ge\tau/2}
   \frac{|\partial_z^\beta g_1(w-\alpha z)|}{\rho_R(\alpha w)}\dd w
 &\le C_v a^{-d}\int_{|h|\ge\tau/2}
        (1+|h|^2)e^{-3\tau|h|/16}\dd h\notag\\
 &\le C_v a^{-d}e^{-c\tau^2}.
\end{align}
In the last line we used $\tau|h|\ge\tau^2/4+|h|/2$. The integral
without the denominator has a Gaussian tail. Since $\tau\ge B_0/(2a)$
and the constants $c>0$ in the exponents are independent of $B_0,v,\eps$,
we can fix $B_0$ such that $c B_0^2/4>\theta_0^2/2$ for all these
estimates. In particular,
\begin{equation}
 \left\|e^{-|\alpha z|^2/2}F(Dz)-(Hc_X)(\alpha z)\right\|_{C^2(Q_{R+2r_a})}
 \le C_v a^{-d}e^{-\theta_0^2/(2a^2)} .
\end{equation}

\subsubsection{Conclusion of the proof of Lemma~\ref{sh:mesh}}
By the preceding estimates, \eqref{eq:residual} holds on the
enlarged box, uniformly in the motions of the sites. More precisely,
\begin{align}
 \frac{F-G}{G}(Dz)&=\ell_a P_t(z/a)+\mathcal R_a(z),\\
 \frac{\|\mathcal R_a\|_{C^2}}{\ell_a r_a^2}
 &\le C_v a^{-C}\left(e^{-\nu_1/a^2}+e^{-\nu_2/a^2}\right)
   \longrightarrow0 ,
\end{align}
where the two exponents following \eqref{eq:residual} are now
independent of $\eps$. Thus, for $f_X(z)=\log(F/G)(Dz)$, we have
\begin{equation}
 |\nabla f_X(z_i^0)|=o(\ell_a r_a^2),\qquad
 D^2 f_X(z)\preceq-c\ell_a a^{-2}I_d
              \quad\text{on }\overline B(z_i^0,r_a).
\end{equation}
As in Proposition~\ref{prop:background}, the gradient points strictly
inwards on each boundary. Applying Brouwer's theorem to the projected
map of that proof gives sites satisfying \eqref{eq:strict-sites} and
the positive, analytic target in \eqref{eq:physical-target}.

By \eqref{eq:physical-target} and \eqref{sh:background}, with
$w=D^{-1}y$ and up to an additive constant,
\begin{align}
 \log\frac{p_\eps(y)}{b_{\eps,v}(y)}
 &=\log\frac{c_X(w)}{u(w)}
   +\log\frac{\rho_X(\alpha w)}{(Hu)(\alpha w)}\notag\\
 &\quad+\log\frac{\sum_i\sigma_i(G/F)(Dz_i)e^{\alpha z_i\cdot w}}
                 {\sum_i\sigma_i e^{\alpha z_i\cdot w}} .
\end{align}
By the differentiation of the quotient following
\eqref{eq:physical-target}, the $C_b^k$ norm in $w$ of the last
logarithm is at most
\begin{equation}
 C_k(1+R)^k\ell_a t^{-J}
 \le C_k\eps^{-k}a^{-k}e^{-(B-J)b/a^2}
 \le C_k\eps^{-k}e^{-\eta/a^2}.
\end{equation}
The factors $u,Hu$ are bounded away from zero and have uniformly
bounded derivatives through order $k$. We can therefore take logarithms
in \eqref{sh:factor-bound} at the cost of a constant depending on $v,k$.
Each derivative in the original variables costs $(\alpha\eps)^{-1/2}$.
Since the change in the log normalizer is bounded by the error at
order zero, \eqref{eq:physical-target} gives
\begin{equation}\label{sh:loss}
 \begin{aligned}
 \|\log(p_\eps/b_{\eps,v})\|_{C_b^k}
 &\le C_{v,k}(\alpha\eps)^{-k/2}
    (\eps^{-d}+1+\eps^{-k})e^{-\eta/a^2}\\
 &\le C_{v,k}\eps^{\eta K_k-M_k}=C_{v,k}\eps^2\longrightarrow0 .
 \end{aligned}
\end{equation}
Finally, the periodic sites before
perturbation have separation at least $c_d' a$ in the $z$ coordinates.
Both perturbations together move each point by $O_d(at)+r_a=o(a)$.
Dilation by $\sqrt{\alpha\eps}$ gives the claimed separation.
\qed

\subsubsection{A separating test at the scale of the sites}
Take $v=1$ and $k=2$ in Lemma~\ref{sh:mesh}. By \eqref{sh:ck}, the curvature bounds
hold with strict margins. The argument below only uses the
curvature bounds and the separation in \eqref{sh:ck} once we have a
strict finite equilibrium. Write $\mathcal X$ for the finite
set of sites and $\ell=a\sqrt\eps$. Let $r=\iota\ell$ with
$0<\iota<c_d/16$. The density is bounded by $C e^{-|x-x_*|^2/2}$ about its
mode $x_*$. The number of sites at distance in $[j,j+1)$ from
$x_*$ is at most $C_d(j+2)^d\ell^{-d}$ by packing disjoint balls
of radius $c_d\ell/3$. For small $\eps$ we have $4r<1$, so summing
over these shells gives
\begin{equation}
 p_\eps\{\dist(x,\mathcal X)\le 4r\}
 \le C r^d\ell^{-d}\sum_{j=0}^\infty(j+2)^d e^{-(j-1)_+^2/2}
 \le C\iota^d .
\end{equation}
Choose $\iota$ small enough that this probability is below $1/16$.
We can therefore use this $r$ in the proof of
Theorem~\ref{thm:strict-transfer} with $\eta=1/4$, since the
$4r$-balls are disjoint. In particular, the smaller radii used
subsequently in that proof impose no further restriction on $r$.

For use below we allow perturbations of the target in the class
of $C^2$ potentials satisfying \eqref{class}. The uniform Gaussian
moment bound of Subsection~\ref{sec:localmoment} holds in a relative $W_2$
neighborhood of $p_\eps$. The discrete estimate of
Theorem~\ref{thm:strict-transfer} and the passage to the flow in
Subsection~\ref{sec:proof-well} thus give, after shrinking that neighborhood,
\begin{align}
 \varphi(x)&=\min\{1,(2-\dist(x,\mathcal X)/(2r))_+\},\\
 \inf_{t\ge0}\int\varphi\dd(q_t-p)&\ge\tfrac12
\end{align}
for all such $p$ and all initial laws in a common $W_2$ ball about
the finite equilibrium. The ball contains positive, analytic densities,
as is seen by convolving the equilibrium with a narrow Gaussian.
Since $2r\varphi$ is bounded and $1$-Lipschitz,
\begin{equation}\label{sh:gap}
 \inf_{t\ge0} W_1(q_t,p)\ge
 \inf_{t\ge0}\int 2r\varphi\dd(q_t-p)
 \ge r=\frac{\iota}{\sqrt{K_2}}\sqrt{\frac{\eps}{\log(1/\eps)}} .
\end{equation}
In the original units we replace the test $\phi=2r\varphi$ by
$x\mapsto\phi(\sqrt m\,x)/\sqrt m$. This proves \eqref{s2:lower}
and completes the proof of Theorem~\ref{s2:sharp}.\qed

\subsection{A single target along a subsequence}\label{sh:fixed-target}
Whenever the target of Lemma~\ref{sh:mesh} satisfies the curvature
bounds, the preceding argument gives \eqref{sh:gap} with $K_k$ in
place of $K_2$.
In particular, $\iota$ is independent of $v,k$. We use this fact
to prove Theorem~\ref{s2:single}. As before we take $m=1$, replacing
$\omega(e)$ by $\omega(e/m)$ under the dilation.

\subsubsection{Approximation by the background densities}
Consider potentials $U$ satisfying
\begin{equation}
 U(0)=0,\qquad I_d\preceq D^2U\preceq LI_d ,
\end{equation}
with the local $C^k$ topology in the first assertion of the theorem
and the local $C^\infty$ topology in the second. These spaces are
closed in the respective complete metrizable spaces of functions.
The map taking a potential to its probability measure is continuous
into $W_2$ by the Gaussian domination in Subsection~\ref{sec:conclude}.

Fix a potential in a given nonempty open set. To remain in that set
it suffices to approximate it on a compact set through some order
$l\ge2$, where we may take $l=k$ in the first case. We will choose
$v$ \emph{before} choosing $\eps$. Put $Q(x)=\lambda|x|^2/2$.
As in Subsection~\ref{sec:conclude}, first replace $U$ by
$U_\tau=(1-\tau)U+\tau Q$ for small $\tau>0$. With the logarithmic
cutoff of Lemma~\ref{lem:self}, we have
\begin{equation}
 D^2(Q-\chi_R(Q-U_\tau))
 =(1-\chi_R)D^2Q+\chi_R D^2U_\tau+O(1/\log R)
\end{equation}
uniformly in space. Since $\chi_R=1$ on the prescribed compact set
for large $R$, we can preserve half the strict curvature margins of
$U_\tau$. Mollifying $\chi_R(Q-U_\tau)$ now gives an approximation
$Q-f$ with $f\in C_c^\infty$ and both margins still positive.

Cutting off the Fourier transform of $e^{f/2}-1$ smoothly and
symmetrically gives real Schwartz approximations in $C_b^l$.
Adding one, we obtain a positive $v$ as in Lemma~\ref{sh:mesh}
with $2\log v$ arbitrarily close to $f$ in $C_b^l$. Moreover,
\begin{align}
 \|(H_{\alpha\eps}v)(\alpha\,\cdot\,)-v\|_{C_b^l}
 &\le \|H_{\alpha\eps}v-v\|_{C_b^l}
       +\|v(\alpha\,\cdot\,)-v\|_{C_b^l}
 \longrightarrow0 .
\end{align}
The first term tends to zero by uniform continuity of the derivatives.
For the second, use uniform convergence on compact sets and rapid
decay of $v-1$ and its derivatives at infinity. By \eqref{sh:background},
the potential of $b_{\eps,v}$ therefore differs from $Q-2\log v$
by $o(1)$ in $C_b^l$ after normalizing both at zero. This normalization
at most doubles the error of order zero.

\subsubsection{Choice of the subsequence}
By \eqref{sh:ck} with $k=l$, for every sufficiently large $j$ the
given open set contains the potential of an analytic target for
$\eps=\eps_j$, with both curvature margins positive. By \eqref{sh:gap},
we have, on a relative target neighborhood and a ball of initial laws,
\begin{equation}
 \inf_{t\ge0} W_1(q_t,p)\ge
 \frac{\iota}{\sqrt{K_l}}
 \sqrt{\frac{\eps_j}{1+\log(1/\eps_j)}} .
\end{equation}
In the $C^k$ topology the prefactor is independent of the open set.
In the smooth topology, after $l$ has been fixed we can choose $j$
large enough that $\omega(\eps_j)\le\iota/\sqrt{K_l}$.

Choose $N_0$ with $\eps_j<1$ for $j\ge N_0$. For each such $j$
take the union of the relative target neighborhoods on which this
bound holds on some ball of initial measures as in the theorem, with
prefactor $\iota/\sqrt{K_k}$ in the first case and $\omega(\eps_j)$
in the second. Let $\mathcal U_j$ be its preimage in the space of
potentials. Continuity into $W_2$ gives openness of $\mathcal U_j$,
and the approximation just proved gives density of
$\bigcup_{j\ge N}\mathcal U_j$ for every $N\ge N_0$.
By the Baire category theorem the set
\begin{equation}
 \bigcap_{N\ge N_0}\,\bigcup_{j\ge N}\mathcal U_j
\end{equation}
is a dense $G_\delta$ in the corresponding space of normalized
potentials. For each potential in this set the same target works
for infinitely many $j$. The ball of initial measures may vary
with $j$. This proves Theorem~\ref{s2:single}.\qed

In the first assertion we can choose the same constant for every
prescribed sequence and every target obtained from the corresponding
intersection. Indeed, with
$\eta=b/2$ as in \eqref{sh:factor-bound}, our choice gives
\begin{equation}
 \frac{\iota}{\sqrt{K_k}}
 =\frac{\iota\sqrt\eta}{\sqrt{\max\{d,k\}+k/2+2}}
 \ge \frac{c(d,L/m)}{\sqrt{k}}
\end{equation}
upon returning to the original units. The dependence on $k$
in this estimate comes from differentiating the quotient of sums
and from the change of variables in \eqref{sh:loss}. We do not
know whether this loss is necessary.

\subsection{Convergence for a decreasing regularization parameter}\label{sh:cooling}
We turn to Theorem~\ref{s2:cool}. From now on $p$ is any probability
measure with a Gaussian moment and $\eps(t)>0$ decreases to zero,
possibly with jumps. Denote by $V^e_{q,p}$ the field
obtained by using the coefficient $e$ in both plans. We seek
\begin{equation}\label{sh:flow}
 X_t=X_0+\int_0^t V^{\eps(s)}_{q_s,p}(X_s)\dd s,\qquad
 X_0\sim q_0,\qquad q_t=\operatorname{Law}(X_t).
\end{equation}
The bound \eqref{s2:upper} gives no control on the time needed
to attain a prescribed accuracy as $\eps$ decreases. Moreover,
$p$ need no longer satisfy \eqref{class}. We shall construct the
characteristics for a field which may be discontinuous in time
and replace \eqref{crosslip} by an estimate with a logarithmic loss.
To prove convergence we will have to control the increase in
$S_{\eps(t)}(q_t,p)$ due to the change in the coefficient.

For existence and uniqueness it suffices that $q_0\in\Ptwo$.
We use absolute continuity only to show that the time average of
$W_2^2(q_t,p)$ vanishes. This last conclusion can fail for singular
initial data. If $q_0$ is the point mass at the
mean of $p$, then both conditional means there equal this point for
every coefficient. Thus, $q_t=q_0$ for all $t$, precluding convergence
unless $p=q_0$.

\subsubsection{Existence of characteristics}\label{sh:existence}
On $[0,T]$, the coefficient takes values in
$[\eps(T),E]$, where $E=\eps(0)$. By Lemma~\ref{row},
\eqref{rowcov}, and \eqref{rowgrowth}, on any family of laws
with bounded second moment the fields have uniform linear growth
and uniform local $C^1$ bounds. For $0<a\le1$ define inductively
\begin{equation}
 X_t^a=X_0+\int_0^t V^{\eps(s)}_{\bar q_s^a,p}(\bar X_s^a)\dd s,\qquad
 \bar X_s^a=X_{a\lfloor s/a\rfloor}^a,\qquad
 \bar q_s^a=\operatorname{Law}(\bar X_s^a).
\end{equation}
Only the positions are held fixed on each time interval. The
integrand is measurable by \eqref{rowL2}. By \eqref{lineargrowth},
with $P_2^2=\int|y|^2\dd p(y)$,
\begin{align}
 \sup_{r\le t}\|X_r^a\|_2
 &\le\|X_0\|_2+\int_0^t\left(P_2+\sup_{r\le s}\|X_r^a\|_2\right)\dd s,\\
 \sup_{t\le T}\|X_t^a\|_2+
 \operatorname*{ess\,sup}_{t\le T}\|\dot X_t^a\|_2&\le C_T .
\end{align}
Using the spatial growth bound and applying Gronwall's inequality
once more gives, pointwise,
\begin{equation}
 \sup_{t\le T}\big(|X_t^a|+a^{-1}|X_t^a-\bar X_t^a|\big)
 \le C_T(1+|X_0|).
\end{equation}
Thus, the variables $|X_t^a|^2$ are uniformly integrable and the laws are
equicontinuous in $W_2$. By compactness, along a subsequence
the laws of $X_t^a$ and of $\bar X_t^a$ converge uniformly on
$[0,T]$ to the same continuous curve $q_t$.

Put $V_t=V^{\eps(t)}_{q_t,p}$ and $V_t^a=V^{\eps(t)}_{\bar q_t^a,p}$. By Lemma~\ref{row} and
compactness of the coefficient interval, for each $R<\infty$ we have
\begin{equation}
 \delta_a(R):=\sup_{t\le T}\|V_t^a-V_t\|_{L^\infty(B_R)}\longrightarrow0 .
\end{equation}
Indeed, along any sequence of times we may extract a subsequence on
which both the times and the coefficients converge. The two limiting
laws coincide, which suffices even at a jump.

For the prescribed field $V_t$ the spatial bounds give unique
characteristics $\Phi_t(x)$ on $[0,T]$ by the integral equation.
On $\{|X_0|\le M\}$, all the paths under consideration lie in a ball
$B_R$ depending only on $M,T$ and the data. Hence,
\begin{align}
 |X_t^a-\Phi_t(X_0)|
 &\le t\delta_a(R)+C_{R,T}\int_0^t
        \big(|X_s^a-\bar X_s^a|+|X_s^a-\Phi_s(X_0)|\big)\dd s,\\
 \sup_{t\le T}|X_t^a-\Phi_t(X_0)|
 &\le C_{M,T}(\delta_a(R)+a).
\end{align}
The growth bound extends convergence to $L^2$ by domination.
Consequently, $(\Phi_t)_\#q_0=q_t$ and $X_t=\Phi_t(X_0)$ solves
\eqref{sh:flow}.

\subsubsection{Moment bounds and uniqueness}
As in \eqref{duhamel}, any solution satisfies
\begin{equation}\label{sh:tail}
 X_t=e^{-t}X_0+
 \int_0^t e^{s-t}\big(B^{\eps(s)}_{q_s,p}(X_s)+X_s-
                         B^{\eps(s)}_{q_s,q_s}(X_s)\big)\dd s .
\end{equation}
For $b>0$ such that $8bE<1$ and $\int e^{4b|y|^2}\dd p(y)<\infty$,
applying Jensen's inequality twice as in \eqref{moment:jensen}
and using \eqref{eq:subgauss}, we obtain
\begin{equation}\label{sh:uniform}
 \E e^{b|X_t-e^{-t}X_0|^2}
 \le 1+\tfrac12\left(\int e^{4b|y|^2}\dd p(y)+(1-8bE)^{-d/2}\right).
\end{equation}
In particular, the second moments are bounded independently of $T$.

Let $(q_t)$ and $(\widetilde q_t)$ be two characteristic solutions
with initial law $q_0$. The random variables representing them may
be defined on different probability spaces. We first realize the
two solutions on $(\R^d,q_0)$ with the \emph{same} initial variable.

Indeed, for the prescribed curve $(q_t)$, the bounds in
Subsection~\ref{sh:existence} give a unique characteristic $\Phi_t(x)$
from each $x$. As in Subsection~\ref{sec:proof-well}, choose a jointly
measurable representative $Y$ of the solution on its label space.
The process
\begin{equation}
 \widehat Y_t=Y_0+\int_0^t V^{\eps(s)}_{q_s,p}(Y_s)\dd s
\end{equation}
defined pointwise has absolutely continuous paths almost surely by
\eqref{lineargrowth} and Fubini's theorem. By \eqref{sh:flow},
$\widehat Y_t=Y_t$ in $L^2$ for each $t$, so
\begin{equation}
 \E\int_0^T|\widehat Y_s-Y_s|^2\dd s=0 .
\end{equation}
We can thus replace $Y_s$ by $\widehat Y_s$ under the integral,
almost surely for all $t\le T$. Uniqueness for the prescribed field
gives $\widehat Y_t=\Phi_t(Y_0)$. Applying the same argument to
$(\widetilde q_t)$, we obtain
\begin{equation}
 q_t=(\Phi_t)_\#q_0,\qquad
 \widetilde q_t=(\widetilde\Phi_t)_\#q_0 .
\end{equation}
Consequently, $X_t(x)=\Phi_t(x)$ and $Z_t(x)=\widetilde\Phi_t(x)$
both solve \eqref{sh:flow} in $L^2(q_0)$, with $X_0(x)=Z_0(x)=x$.
In particular, by \eqref{sh:uniform},
\begin{equation}
 \sup_{t\le T}\E|X_t-Z_t|^4
 \le 8\sup_{t\le T}\big(\E|X_t-e^{-t}X_0|^4
                      +\E|Z_t-e^{-t}Z_0|^4\big)<\infty .
\end{equation}

Put $H=X-Z$. We fix a time $t$, suppress it in the notation,
and put $e=\eps(t)$. Denote by $P_X,P_Z$ the two cross
plans on labels as in \eqref{lift}, using the position $y$ as
second label. By \eqref{ng:eq:transfer-entropy},
\begin{align}
 D&:=\langle H,B^e_{q_X,p}(X)-B^e_{q_Z,p}(Z)\rangle\notag\\
  &=\int H\cdot y\dd(P_X-P_Z)
   =e\big(\KL(P_X\mid P_Z)+\KL(P_Z\mid P_X)\big).
\end{align}
With $\rho=P_X+P_Z$ and $f,g$ the respective densities relative
to $\rho$, we have $f+g=1$. By $(f-g)\log(f/g)\ge2(f-g)^2/(f+g)$,
\begin{equation}
 D^2\le\int(f-g)^2\dd\rho\int |H|^2|y|^2\dd\rho
 \le\frac{D}{2e}\int |H|^2|y|^2\dd\rho .
\end{equation}
The monotonicity \eqref{selfmono} concerns only the self plan.
Thus, for $u(t)=\E|H|^2$ and almost every $t\le T$,
\begin{align}
 \tfrac12u'(t)&\le D\le\frac1{2\eps(T)}\int |H|^2|y|^2\dd\rho\notag\\
 &\le\frac1{\eps(T)}
 \left(R^2u(t)+(\E|H|^4)^{1/2}
          \left(\int_{|y|>R}|y|^4\dd p\right)^{1/2}\right)
 \le C_T(R^2u(t)+e^{-cR^2}).
\end{align}
Choose $R^2=c^{-1}(1+|\log u|)$ for $0<u<1$.
If $u$ first reached $\alpha\in(0,1)$ by time $T$, integrate
from its last preceding visit to $\eta\in(0,\alpha)$ to obtain
\begin{equation}
 \int_\eta^\alpha\frac{\dd r}{r(1+|\log r|)}\le C_T T .
\end{equation}
The left-hand side diverges as $\eta\downarrow0$. Thus, $u=0$ on $[0,T]$.
Since $W_2^2(q_t,\widetilde q_t)\le u(t)$, the two curves coincide.
The solutions constructed on finite intervals therefore agree on
their overlaps and define a unique global characteristic solution.

\subsubsection{The change in the energy at fixed positions}
Decreasing the coefficient need not decrease the Sinkhorn divergence.
We estimate the total possible increase by bounding the entropy
of each of the optimal plans. For any $q,p$ with second moments
bounded by $M$ and $0<e\le E$, we claim that
\begin{equation}\label{sh:envelope}
 0\le e\KL(\pi^e_{q,p}\mid q\otimes p)
 \le C_e(q,p)-\tfrac12 W_2^2(q,p)\le e L_0(e),
 \qquad L_0(e)=C_{d,M,E}(1+\log(1+1/e)).
\end{equation}
Only the last inequality needs proof. We adapt the block
approximation of Carlier, Duval, Peyr\'e, and Schmitzer
\cite[(2.12) and Proposition~2.14, arXiv version]{sh:cdps},
partitioning only the first marginal. For a related argument
by quantization see Eckstein and Nutz~\cite[proof of Theorem~3.3]{sh:en}.

Take an optimal quadratic coupling $(X,Y)$ and put $J=\lfloor X/e\rfloor$ coordinatewise.
Conditionally on $J$, draw $X'$ with the conditional law of $X$
independently of $Y$. Writing $p_j=\PP(J=j)$, we have
\begin{align}
 \tfrac12\E(|X'-Y|^2-|X-Y|^2)
   &=\E[(X-X')\cdot Y]\le e\sqrt{dM},\\
 \KL(\operatorname{Law}(X',Y)\mid q\otimes p)
   &=\sum_{j:p_j>0}p_j\KL(\operatorname{Law}(Y\mid J=j)\mid p)
   \le-\sum_j p_j\log p_j .
\end{align}
Indeed, $J$ is determined by $X'$ and
$p_j\operatorname{Law}(Y\mid J=j)\le p$. For $U_0$ uniform on
$[0,1)^d$ and independent of $J$, the density of $J+U_0$ equals
$p_j$ on $j+[0,1)^d$. Comparing with the Gaussian of covariance
$\sigma^2 I_d$, $\sigma^2=1+M/e^2$, gives
\begin{equation}
 -\sum_jp_j\log p_j
 \le\tfrac d2\log(2\pi\sigma^2)+\frac{\E|J+U_0|^2}{2\sigma^2}
 \le C_{d,M}(1+\log(1+1/e)).
\end{equation}
Testing with the law of $(X',Y)$ proves \eqref{sh:envelope}.

Set $F(e)=\int_0^e L_0(v)\dd v$, which tends to zero at zero. For
$0<a<b\le E$, testing at $b$ with the optimal plan at $a$ gives
\begin{align}
 0\le C_b(q,p)-C_a(q,p)
 &\le (b-a)\KL(\pi^a_{q,p}\mid q\otimes p)\le (b-a)L_0(a).
\end{align}
Subdividing $[a,b]$ and taking the limit of the upper sums gives
$C_b-C_a\le F(b)-F(a)$. By \eqref{sh:envelope}, this extends to
$a=0$ with $C_0=W_2^2/2$. Applying the estimate to both self
costs and using monotonicity of the cross cost, we get
\begin{align}
 S_b(q,p)-S_a(q,p)
 &\ge-\tfrac12(C_b-C_a)(q,q)-\tfrac12(C_b-C_a)(p,p)
 \ge F(a)-F(b).
\end{align}
Thus, $S_e(q,p)+F(e)$ is nondecreasing in $e$. Using $0\le C_e-C_0\le F(e)$
for the cross cost as well, we obtain
\begin{equation}\label{sh:comparison}
 \tfrac12 W_2^2(q,p)\le S_e(q,p)+F(e)
                    \le\tfrac12 W_2^2(q,p)+2F(e).
\end{equation}

\subsubsection{Dissipation along the flow}
Choose $M$ using \eqref{sh:uniform} and put
$\mathcal E(t)=S_{\eps(t)}(q_t,p)+F(\eps(t))$. For $0\le a<b$, we have
\begin{equation}\label{sh:action}
 \mathcal E(b)-\mathcal E(a)
 \le-\int_a^b\|V^{\eps(t)}_{q_t,p}\|_{L^2(q_t)}^2\dd t .
\end{equation}
Indeed, fix a partition $a=t_0<\cdots<t_n=b$ and write $e_i=\eps(t_i)$.
On each interval we first move the positions at fixed coefficient
$e_i$ and then change the coefficient at fixed positions. By monotonicity
at fixed positions and \eqref{labelgradient},
\begin{align}
 \mathcal E(t_{i+1})-\mathcal E(t_i)
 &\le S_{e_i}(q_{t_{i+1}},p)-S_{e_i}(q_{t_i},p)\notag\\
 &=-\int_{t_i}^{t_{i+1}}\langle V^{e_i}_{q_t,p}(X_t),V^{\eps(t)}_{q_t,p}(X_t)\rangle\dd t .
\end{align}
As the mesh size tends to zero, the left endpoint values converge to
$\eps(t)$ except possibly at its countably many discontinuities.
By \eqref{rowL2}, \eqref{lineargrowth}, and the uniform moment bound,
we may sum and pass to the limit by dominated convergence. This
proves \eqref{sh:action}, including when an endpoint is a jump.
In view of \eqref{sh:comparison},
\begin{equation}
 \int_0^\infty\|V^{\eps(t)}_{q_t,p}\|_{L^2(q_t)}^2\dd t
 \le\mathcal E(0),\qquad
 \lim_{t\to\infty}\tfrac12 W_2^2(q_t,p)
 =\lim_{t\to\infty}\mathcal E(t).
\end{equation}

\subsubsection{Vanishing of the time average}
Fix $t$, put $e=\eps(t)$, and denote the two conditional means
by $N=B^e_{q_t,p}$ and $M_0=B^e_{q_t,q_t}$. Let $X\sim q_t$ and let
$Y,X'$ be its cross and self partners. By \eqref{rowcov}, for $V=N-M_0$,
\begin{equation}
 e\int\Div V\dd q_t=\E\tr\Cov(Y\mid X)-\E\tr\Cov(X'\mid X).
\end{equation}
Using \eqref{eq:subgauss} in each coordinate in the last line, we get
\begin{align}
 W_2^2(q_t,p)
 &\le \E|X-Y|^2=\E|X-N(X)|^2+\E\tr\Cov(Y\mid X)\notag\\
 &\le 2\E|V(X)|^2+2\E|X-M_0(X)|^2
       +\E\tr\Cov(X'\mid X)+e\int\Div V\dd q_t\notag\\
 &\le 2\E|V(X)|^2+2\E|X-X'|^2+e\int\Div V\dd q_t\notag\\
 &\le 2\E|V(X)|^2+2de+e\int\Div V\dd q_t .\label{sh:average}
\end{align}
\par\pagebreak
To integrate the last term we use the truncation in
Lemma~\ref{select}, following Feng~\cite[Lemma~6.2]{feng}.
Writing $f_0$ for the density of $q_0$, put
\begin{equation}
 A=\{x:|x|\le R,\ R^{-1}\le f_0(x)\le R\},\qquad
 u=q_0(A),\qquad \tilde q_t=(\Phi_t)_\#(u^{-1}\ind_A q_0)
\end{equation}
with $R$ large enough that $u\ge1/2$. Write $\mathcal H(t)$ for the
differential entropy of $\tilde q_t$, with the convention
$\mathcal H=-\operatorname{Ent}$. The spatial derivative bounds on
each finite interval allow us to differentiate the integral equation
for $\Phi_t$ in $x$. The backward characteristics give its inverse.
Consequently, by the Jacobian formula,
\begin{align}
 \mathcal H(t)-\mathcal H(0)
 &=\frac1u\int_A\log\det D\Phi_t(x)\dd q_0(x)\notag\\
 &=\int_0^t\int\Div V^{\eps(s)}_{q_s,p}\dd\tilde q_s\dd s .
\end{align}
Here, $\mathcal H(0)$ is finite by construction, and $\mathcal H(t)$
is bounded above by a constant $\mathcal H_*$ by Gaussian comparison
and the uniform second moment bound. Since $u\tilde q_t\le q_t$,
the density $\theta=\mathrm d(q_t-u\tilde q_t)/\mathrm d q_t$ satisfies
$0\le\theta\le1$ and $\int\theta\dd q_t=1-u$.
Discarding the self variance and applying Cauchy--Schwarz under the
cross plan gives, for almost every $t$,
\begin{align}
 e\int\Div V\dd q_t-ue\mathcal H'(t)
 &=e\int\theta\Div V\dd q_t\notag\\
 &\le\E\big[\theta(X)\tr\Cov(Y\mid X)\big]
 \le\E\big[\theta(X)|Y|^2\big]\notag\\
 &\le\big(\E\theta(X)^2\big)^{1/2}\big(\E|Y|^4\big)^{1/2}
 \le(1-u)^{1/2}\left(\int|y|^4\dd p(y)\right)^{1/2}.
\end{align}

For a partition of $[0,T]$ as above, summation by parts gives
\begin{align}
 \sum_{i=0}^{n-1} e_i\big(\mathcal H(t_{i+1})-\mathcal H(t_i)\big)
 &=e_{n-1}\big(\mathcal H(T)-\mathcal H(0)\big)\notag\\
 &\quad+\sum_{i=1}^{n-1}(e_{i-1}-e_i)
                  \big(\mathcal H(t_i)-\mathcal H(0)\big)\notag\\
 &\le E(\mathcal H_*-\mathcal H(0)).
\end{align}
The left-hand side tends to $\int_0^T\eps(t)\mathcal H'(t)\dd t$ by
dominated convergence. Averaging \eqref{sh:average} and using
\eqref{sh:action}, we find
\begin{align}
 \frac1T\int_0^T W_2^2(q_t,p)\dd t
 &\le \frac{2\mathcal E(0)+uE(\mathcal H_*-\mathcal H(0))}{T}
       +\frac{2d}T\int_0^T\eps(t)\dd t\notag\\
 &\quad +(1-u)^{1/2}\left(\int|y|^4\dd p(y)\right)^{1/2}.
\end{align}
Since $W_2^2(q_t,p)$ has a limit and $\eps(t)\to0$, sending $T$ to
infinity and then $R$ to infinity gives
\begin{equation}
 \lim_{t\to\infty}W_2^2(q_t,p)
 =\lim_{T\to\infty}\frac1T\int_0^T W_2^2(q_t,p)\dd t=0 .
\end{equation}
This concludes the proof of Theorem~\ref{s2:cool}.\qed

\clearpage
\appendix
\begingroup
\def\cV{\mathcal V}
\def\TV{\operatorname{TV}}
\section{An expanding atom at a stationary law on the line}\label{sc:stationary}

Let $p\propto e^{-U}$ on $\R$, with $U\in C^2(\R)$ and
$0<m\le U''\le L$. We prove the first assertion of
Theorem~\ref{s2:line}. Namely, if $s\in\mathcal P_2(\R)$ is stationary
and $s\ne p$, then
\begin{equation}
 s(\{x\})>0 \quad\text{and}\quad V_{s,p}'(x)>0
 \qquad\text{for some }x\in\R .
\end{equation}
As we will see, $\supp s$ is locally finite. If it is finite, the
proof reduces to the sign of certain minors of an interpolation
matrix. We explain the difficulty when the support is infinite.

Suppose that $V_{s,p}'\le0$ on $\supp s$. We will show that
$V_{s,p}$ vanishes identically, which implies that $s=p$.
We work with $z_1=-v_1 V_{s,p}$, where $v_1$ is a strictly positive
function defined below. Let $x_1<\cdots<x_N$ be the sites of $s$ in
$[-R,R]$. Since $z_1(x_i)=0$, interpolation of the values and first
derivatives of $z_1$ at these sites gives an estimate of the form
\begin{equation}
 \left|z_1(x)-\sum_{i=1}^N P_i(x)z_1'(x_i)\right|\le T_R
 \qquad (|x|\le R),
\end{equation}
where $T_R$ bounds the contribution of the omitted sites. The
functions $P_i$ can be large if two sites are close. The same
inverse matrix that determines $P_i$ also controls $z_1'(x_i)$.
Indeed, denoting by $d_i$ its diagonal entry corresponding to the
derivative at $x_i$, we will show that
\begin{equation}
 \sup_{|x|\le R}\frac{|P_i(x)|}{\sqrt{d_i}}\le e^{o(R^2)},\qquad
 0\le\sqrt{d_i}\,z_1'(x_i)\le T_R,\qquad T_R\le e^{-cR^2}
\end{equation}
for $R$ sufficiently large, uniformly in $i$. Thus, $d_i$ cancels
in the estimate for each summand. Since $N=O(R^2)$, letting $R$
tend to infinity gives $z_1\equiv0$.

For the Gaussian kernel the first bound follows from the
Cauchy--Schwarz inequality. The kernel of the equation satisfied by
$z_\tau$ need not be symmetric. To pass from one kernel to the
other we compare the quotients of determinants giving $P_i$ and $d_i$.
This is the purpose of Subsection~\ref{sc:comparison}.

\subsection{A parabolic equation for the velocity}

\subsubsection{Gaussian moments of the factors}
Write $T(x)=x/\sqrt\eps$. Invariance of the relative entropy
under dilation and the formula for the conditional means give
\begin{equation}
 \pi^1_{T_\#s,T_\#p}=(T\times T)_\#\pi^\eps_{s,p},\qquad
 V^1_{T_\#s,T_\#p}(Tx)=\eps^{-1/2}V^\eps_{s,p}(x).
\end{equation}
The first identity follows on dividing the objective by $\eps$.
For the second we use the version of the conditional law in
Subsection~\ref{sec:conditional-means}, also off $\supp s$. The exponential
moments needed for this formula on the whole line are verified below.
The derivatives at corresponding points agree. Henceforth we take
$\eps=1$, denote the new lower curvature bound by $m$ and write
$V=V_{s,p}$.

Let $X\sim s$ and take its partners $Y,X'$ in the cross and self
plans conditionally independently given $X$. By stationarity,
$X=\E[Y+X-X'\mid X]$. Thus, for sufficiently small $b>0$, by
\eqref{eq:subgauss},
\begin{align}
 \E e^{bX^2}
 &\le \E e^{b|Y+X-X'|^2}
 \le (\E e^{4bY^2})^{1/2}(\E e^{4b|X-X'|^2})^{1/2}\notag\\
 &\le (1-8b)^{-1/4}(\E e^{4bY^2})^{1/2}<\infty .
\end{align}
Write the factorizations \eqref{gibbs} as
\begin{align}
 \pi_{s,s}(\dd x,\dd y)&=e^{xy}\sigma(\dd x)\sigma(\dd y),&
 \pi_{s,p}(\dd x,\dd y)&=e^{xy}\alpha(\dd x)\beta(y)\dd y,\\
 G(x)&=\int e^{xy}\dd\sigma(y),&
 F(x)&=\int e^{xy}\beta(y)\dd y .
\end{align}
With $A(y)=\int e^{xy}\dd\alpha(x)$, the marginal identities read
\begin{equation}
 \dd s=G\dd\sigma=F\dd\alpha,\qquad p=A\beta .
\end{equation}
Restricting the three transforms to bounded intervals of positive
mass gives $\min\{F(x),G(x),A(x)\}\ge c e^{-C|x|}$. In particular,
for some $\delta>0$,
\begin{equation}
 \int e^{\delta x^2}(\dd\sigma(x)+\dd\alpha(x)+\beta(x)\dd x)
 \le C\int e^{\delta x^2+C|x|}(\dd s(x)+\dd p(x))<\infty.
\end{equation}
We will use the factors in Gaussian coordinates,
\begin{equation}
 a(\dd y)=e^{y^2/2}\sigma(\dd y),\qquad B(y)=e^{y^2/2}\beta(y).
\end{equation}
The preceding estimate need not give a Gaussian moment for $a$
directly. Instead, for $I_j=[j,j+1)$ we use
\begin{align}
 e^{-1/2}a(I_j)^2
 &\le\int_{I_j^2} e^{-(x-y)^2/2}\dd a(x)\dd a(y)
   =\pi_{s,s}(I_j^2)\le s(I_j)\notag\\
 &\le e^{-b(|j|-1)_+^2}\E e^{bX^2}.
\end{align}
Consequently, for $0<c<b/2$,
\begin{equation}\label{sc:atail}
 \int_\R e^{cy^2}\dd a(y)
 \le C\sum_{j\in\mathbb Z} e^{c(|j|+1)^2-b(|j|-1)_+^2/2}<\infty .
\end{equation}

\subsubsection{Counting the sites}
Write $P=F'G-FG'$, so $V=P/(FG)$. The functions $F,G$ are entire
by the Gaussian moments. If $P\equiv0$, then $F=cG$ for some $c>0$.
Uniqueness of the Laplace transform and the marginal identities give
\begin{equation}
 \beta(y)\dd y=c\dd\sigma(y),\qquad
 \dd\alpha=\frac{\dd s}{F}=\frac1c\dd\sigma,\qquad
 A=G/c,\qquad \dd p=G\dd\sigma=\dd s ,
\end{equation}
a contradiction. We claim that
\begin{equation}\label{sc:count}
 \#(\supp s\cap[-R,R])\le\#\{x\in[-R,R]:V(x)=0\}\le C(1+R^2).
\end{equation}
The first inequality follows from stationarity. For the second fix
$P(z_*)\ne0$, put $r=R+|z_*|+1$ and choose $\rho\in[2r,3r]$ so
that $P$ has no zero on $\partial B(z_*,\rho)$. The Gaussian
moments give $|P(z)|\le C e^{C|z|^2}$. By Jensen's formula,
\begin{align}
 (\log2)\,\#\{x\in[-R,R]:V(x)=0\}
 &\le\sum_{\substack{P(z)=0\\|z-z_*|<\rho}}\log\frac{\rho}{|z-z_*|}\notag\\
 &=\int_0^{2\pi}\log|P(z_*+\rho e^{\mathrm i t})|
           \frac{\dd t}{2\pi}-\log|P(z_*)|
 \le C(1+R^2).
\end{align}
Thus, every site is isolated and is an atom of both $s$ and $a$.
\subsubsection{Heat evolution of the factors}
Denote the centered Gaussian density of variance $\tau$ by $g_\tau$.
For $0<\tau\le1$ put
\begin{equation}
 u_\tau=g_\tau*B,\qquad v_\tau=g_\tau*a,\qquad
 b_\tau=(\log u_\tau)',\qquad z_\tau=v_\tau'-b_\tau v_\tau .
\end{equation}
Here and below, primes denote spatial derivatives. Set $u_0=B$ and
$b_0=(\log B)'$. To bound the growth of $B$ write
\begin{equation}
 W=-\log\beta=U+\log A+\mathrm{constant},\qquad
 \dd\alpha_y(x)=\frac{e^{xy}}{A(y)}\dd\alpha(x).
\end{equation}
For $C_0\ge1/\delta$ and $r=C_0(1+|y|)$ we have
$xy\le\delta x^2$ on $|x|>r$. Hence,
\begin{align}
 \int x^2\dd\alpha_y(x)
 &\le r^2+C e^{C|y|-\delta r^2}\int x^2e^{2\delta x^2}\dd\alpha(x)
 \le C(1+y^2),\\
 |W'(y)|&=\left|U'(y)+\int x\dd\alpha_y(x)\right|
 \le C(1+|y|),\\
 m\le W''(y)&=U''(y)+\int x^2\dd\alpha_y(x)
                    -\left(\int x\dd\alpha_y(x)\right)^2
 \le C(1+y^2),
\end{align}
where we decreased $\delta$ if necessary. Since $B(y)=e^{y^2/2-W(y)}$,
\begin{equation}
 |B^{(j)}(y)|\le C(1+|y|)^j e^{(1-m)y^2/2+C|y|}
 \qquad(0\le j\le2).
\end{equation}
This justifies the convolutions and gives $u_\tau\to B$ in
$C^2_{\rm loc}$ as $\tau\downarrow0$.
Completing squares gives $u_1=g_1 F$ and $v_1=g_1 G$. Hence,
\begin{equation}\label{sc:sign}
 z_1=-v_1 V\ \text{ on }\R,\qquad z_1'(x)=-v_1(x)V'(x)\quad (x\in\supp s).
\end{equation}
The function $z_\tau$ satisfies a linear equation whose potential
depends only on the evolution of $B$. Indeed,
\begin{align}
 \partial_\tau b_\tau
 &=\tfrac12\partial_x(u_\tau''/u_\tau)
 =\tfrac12\partial_x(b_\tau'+b_\tau^2),\\
 (\partial_\tau-\tfrac12\partial_{xx})z_\tau
 &=-(\partial_\tau b_\tau-\tfrac12 b_\tau'')v_\tau+b_\tau'v_\tau'
 =b_\tau'(v_\tau'-b_\tau v_\tau),
\end{align}
so that
\begin{equation}\label{sc:PDE}
 \partial_\tau z_\tau=\tfrac12 z_\tau''+\cV_\tau z_\tau,
 \qquad \cV_\tau=b_\tau'.
\end{equation}

\subsubsection{Bounds on the potential}
For the comparison of determinants we need control of the spatial
variation of $\cV_\tau$ integrated in time. The function $-1/\tau$
in the lower bound for $\cV_\tau$ is not integrable at zero.

\begin{lemma}\label{sc:pot}
The potential extends continuously to $\tau=0$. With $1/0=\infty$,
we have for $0\le\tau\le1$
\begin{align}
 |b_\tau(x)|&\le C(1+|x|),\qquad
 -\min\{1/\tau,C(1+x^2)\}\le\cV_\tau(x)\le C,\label{sc:potential}\\
 \int_{-L}^L|\cV_\tau'(x)|\dd x&\le C L\tau^{-3/4}\qquad(L\ge1,\ \tau>0).
 \label{sc:variation}
\end{align}
\end{lemma}
\begin{proof}
Continuity follows from the convergence of $u_\tau$ just proved.
Fix $0<\tau\le1$ and $x\in\R$, let $Y$ have density $\rho(y)=g_\tau(x-y)B(y)/u_\tau(x)$
and let $y_*$ minimize $J=-\log\rho$. Since
$J''\ge\lambda:=1/\tau-1+m\ge c/\tau$, we have
$|y_*|\le\lambda^{-1}|J'(0)|\le C(1+|x|)$. For $j=1,2$ integration
by parts gives
\begin{align}
 \lambda\E|Y-y_*|^{2j}
 &\le \E[(Y-y_*)^{2j-1}(J'(Y)-J'(y_*))]\notag\\
 &=(2j-1)\E|Y-y_*|^{2j-2}.
\end{align}
In particular, for $\mu=\E Y$ we have $\E|Y-\mu|^4\le C\tau^2$.
Differentiating first on $B$ and then, alternatively, on $g_\tau$
gives
\begin{align}
 b_\tau(x)&=\E b_0(Y),&
 \cV_\tau(x)&=\E b_0'(Y)+\Var(b_0(Y)),\\
 \cV_\tau(x)&=\frac{\Var(Y)-\tau}{\tau^2},&
 \cV_\tau'(x)&=\frac{\E(Y-\mu)^3}{\tau^3}.
\end{align}
The first line and $\Var(Y)\ge0$ give the bound on $b_\tau$ and
both lower bounds on $\cV_\tau$.

To estimate the third moment we use the one-dimensional Stein
kernel, cf.~Saumard~\cite[(5)--(6), arXiv version]{sc:Saumard},
\begin{equation}
 h(y)=\frac1{\rho(y)}\int_y^\infty(t-\mu)\rho(t)\dd t.
\end{equation}
For any nondecreasing $f$ of mean zero under $\rho$,
\begin{equation}
 \int_y^\infty f(t)\rho(t)\dd t
 =\int_{t\ge y}\int_{u<y}(f(t)-f(u))\rho(t)\rho(u)\dd u\dd t\ge0 .
\end{equation}
Apply this first to $t-\mu$ and then to $J'(t)-\lambda(t-\mu)$.
Since $J'\rho=-\rho'$, we obtain
\begin{equation}
 0\le\rho(y)h(y)\le\lambda^{-1}\int_y^\infty J'(t)\rho(t)\dd t
 =\lambda^{-1}\rho(y).
\end{equation}
Also $(h\rho)'(t)=-(t-\mu)\rho(t)$, so
\begin{equation}
 \E[(Y-\mu)f(Y)]=\E[h(Y)f'(Y)]
\end{equation}
for every polynomial $f$ by integration by parts. In particular,
\begin{align}
 \Var(Y)&=\E h(Y)\le1/\lambda,&
 \cV_\tau(x)&\le\frac{1/\lambda-\tau}{\tau^2}
                  =\frac{1-m}{1+(m-1)\tau},\\
 \E(Y-\mu)^3&=2\E[(Y-\mu)(h(Y)-1/\lambda)] .
\end{align}
This proves \eqref{sc:potential} for $\tau>0$. Since $u_\tau\to B$
in $C^2_{\rm loc}$ and $B>0$, we have $b_\tau\to b_0$ in
$C^1_{\rm loc}$. Letting $\tau\downarrow0$ gives \eqref{sc:potential}
at time zero as well.

The identity for the third moment allows us to use the deficit $d(x)=1-\lambda\Var(Y)$ in the variance estimate.
Indeed, since $0\le1-\lambda h\le1$,
\begin{align}
 |\cV_\tau'(x)|
 &\le\frac{2}{\tau^3\lambda}
    (\E|Y-\mu|^4)^{1/4}
    \big(\E(1-\lambda h(Y))^{4/3}\big)^{3/4}
 \le C\tau^{-3/2}d(x)^{3/4},\\
 \int_{-L}^L d(x)\dd x
 &=\lambda\tau^2\left(2L\frac{1/\lambda-\tau}{\tau^2}
              -b_\tau(L)+b_\tau(-L)\right)\le CL\tau .
\end{align}
Combining the estimates gives
\begin{equation}
 \int_{-L}^L|\cV_\tau'(x)|\dd x
 \le C\tau^{-3/2}(2L)^{1/4}(CL\tau)^{3/4}
 \le CL\tau^{-3/4}.\qedhere
\end{equation}
\end{proof}

\subsubsection{The kernel and its derivative in the initial point}
Let $K(x,y)$ be the kernel of \eqref{sc:PDE} from time zero to
time one, with initial point $y$ and final point $x$. We shall use
two expressions for it. The first is the Feynman--Kac formula
\begin{equation}
 K(x,y)=g_1(x-y)\E_{y\to x}
 \exp\left(\int_0^1\cV_\tau(\omega_\tau)\dd\tau\right),
\end{equation}
where the expectation is with respect to a standard Brownian bridge.
The second is
\begin{equation}\label{sc:kernel}
 K(x,y)=\frac{u_1(x)}{B(y)}
 \partial_x\left(\frac{\int_y^\infty g_1(x-r) B(r)\dd r}{u_1(x)}\right).
\end{equation}

To verify the identity, let $\eta\in C_c^\infty(\R)$ and repeat the
calculation giving \eqref{sc:PDE} with $v_\tau$ replaced by the heat
evolution $w_\tau$ of
\begin{equation}
 w_0(r)=B(r)\int_{-\infty}^r\eta(y)\dd y,\qquad
 w_0'-b_0w_0=B\eta .
\end{equation}
Put $f_\tau=w_\tau'-b_\tau w_\tau$. We claim that
$f_1(x)=\int K(x,y)B(y)\eta(y)\dd y$. Indeed, by the bounds on $B,B'$
and \eqref{sc:potential}, for some $0<\kappa<1$,
\begin{align}
 |w_0(r)|+|w_0'(r)|&\le C e^{\kappa r^2/2},\\
 |f_\tau(x)|&\le C(1+|x|)(1-\kappa\tau)^{-1/2}
         e^{\kappa x^2/(2(1-\kappa\tau))}\le C e^{C x^2}.
\end{align}
Let $\omega$ be Brownian motion started at $x$ and put
$\sigma_L=\inf\{r:|\omega_r|\ge L\}$ for $L>|x|$. For $0\le r<t\le1$,
write $A_r=\exp(\int_0^r\cV_{t-u}(\omega_u)\dd u)$. By It\^o's
formula and \eqref{sc:PDE},
\begin{align}
 \mathrm d\big(A_rf_{t-r}(\omega_r)\big)
 &=A_r\big(-\partial_t f+\tfrac12\partial_{xx}f+\cV f\big)_{t-r}
          (\omega_r)\dd r+A_r f_{t-r}'(\omega_r)\,\mathrm d\omega_r\notag\\
 &=A_r f_{t-r}'(\omega_r)\,\mathrm d\omega_r .
\end{align}
Stopping at $\sigma_L\wedge\Delta$ for $0<\Delta<t$ gives
\begin{align}
 f_t(x)
 &=\E_x[A_\Delta f_{t-\Delta}(\omega_\Delta)\ind_{\{\sigma_L>\Delta\}}]
 +\E_x[A_{\sigma_L}f_{t-\sigma_L}(\omega_{\sigma_L})
                                            \ind_{\{\sigma_L\le\Delta\}}].
\end{align}
The identity extends to $\Delta=t$ by local uniform convergence to
$f_0$. By \eqref{sc:potential} and reflection, the last term is
bounded in absolute value by
\begin{equation}
 C e^{CL^2}\PP_x(\sigma_L\le\Delta)
 \le 4C e^{CL^2-(L-|x|)^2/(2\Delta)}\longrightarrow0
\end{equation}
for $\Delta$ sufficiently small. Since $e^{C\omega_\Delta^2}$ is
then integrable, letting $L\to\infty$ gives
$f_t(x)=\E_x[A_\Delta f_{t-\Delta}(\omega_\Delta)]$.

Apply this identity over a partition of $[0,1]$ of sufficiently
small mesh. By the Markov property and reversal of the bridge,
\begin{align}
 f_1(x)
 &=\E_x\left[e^{\int_0^1\cV_{1-r}(\omega_r)\dd r}
             B(\omega_1)\eta(\omega_1)\right]\notag\\
 &=\int g_1(x-y)\E_{x\to y}
      \left[e^{\int_0^1\cV_{1-r}(\omega_r)\dd r}\right]B(y)\eta(y)\dd y\notag\\
 &=\int K(x,y)B(y)\eta(y)\dd y .
\end{align}
On the other hand,
\begin{align}
 f_1(x)
 &=u_1(x)\partial_x\left(\frac{w_1(x)}{u_1(x)}\right)\notag\\
 &=\int \eta(y)u_1(x)\partial_x
 \left(\frac{\int_y^\infty g_1(x-r)B(r)\dd r}{u_1(x)}\right)\dd y.
\end{align}
Since $\eta$ was arbitrary, we obtain \eqref{sc:kernel} by
continuity. For the bridge expectation this follows by writing
$\omega_r=(1-r)y+rx+\omega_r^0$ with $\omega^0$ a bridge from zero
to zero and using the upper bound in \eqref{sc:potential}.

Formula \eqref{sc:kernel} gives continuous derivatives of every
order in $x$, also after one differentiation in $y$. Since
$x+b_1(x)=F'(x)/F(x)=B_{s,p}(x)$, we obtain
\begin{equation}\label{sc:Ky}
 \begin{aligned}
 (\partial_y+b_0(y))K(x,y)
 &=-u_1(x)\partial_x\big(g_1(x-y)/u_1(x)\big)\\
 &=(B_{s,p}(x)-y)g_1(x-y).
 \end{aligned}
\end{equation}
Returning to $v_1=g_1*a$ gives
\begin{equation}\label{sc:column}
 \begin{aligned}
 z_1(x)&=\int_\R(\partial_x-b_1(x))g_1(x-y)\dd a(y)\\
       &=\int_\R(y-B_{s,p}(x))g_1(x-y)\dd a(y)\\
       &=-\int_\R(\partial_y+b_0(y))K(x,y)\dd a(y).
 \end{aligned}
\end{equation}
The second line gives locally uniform convergence also after one
$x$ derivative. Thus, we have avoided applying the bridge formula to
a derivative of a measure.

\subsection{A comparison of determinants}\label{sc:comparison}
We will interpolate at the sites of $s$ using $K$ and its first
derivatives. By Cramer's rule, changing one column entails comparing
two determinants of the same size. Bounding each separately by a
factor exponential in the number of sites would already cost
$e^{CR^2}$ on $[-R,R]$ by \eqref{sc:count}. There is no reason
for this $C$ to be smaller than the $c$ in \eqref{sc:atail}.
We give a comparison for which the logarithm of the loss is
$o(R^2)$.

Let $D$ be a continuous potential on $[0,1]\times\R$, bounded
above and satisfying
\begin{equation}\label{sc:D}
 D_\tau(x)\ge-C\min\{1+x^2,1/\tau\},\qquad
 \int_0^1\TV_{[-L,L]}(D_\tau)\dd\tau\le CL\qquad(L\ge1),
\end{equation}
where $1/0=\infty$ and $\TV$ denotes total variation in space.
Lemma~\ref{sc:pot} gives these bounds for $D=\cV$. Set
\begin{equation}
 k(x,y)=g_1(x-y),\qquad
 K^D(x,y)=k(x,y)\E_{y\to x}
          \exp\left(\int_0^1D_\tau(\omega_\tau)\dd\tau\right).
\end{equation}
For two increasing lists $X=(x_1,\ldots,x_l)$ and $Y=(y_1,\ldots,y_l)$,
write
\begin{equation}
 K^D(X,Y)=[K^D(x_i,y_j)]_{i,j=1}^l,\qquad
 Z_D(X,Y)=\frac{\det K^D(X,Y)}{\det k(X,Y)} .
\end{equation}
The empty determinant is one. We allow repetitions, taking successive
derivatives of orders $0,1,\ldots$ in a run of equal arguments,
in the first variable for rows and the second for columns. This
convention presupposes that the indicated mixed derivatives exist
and are continuous in a neighborhood of the arguments.

\begin{lemma}\label{sc:bridge}
The two determinants defining $Z_D$ are strictly positive.
Consider pairs of lists $(X,Y),(\widetilde X,\widetilde Y)$ in $[-L,L]$, $L\ge2$,
each of length at most $n$. Suppose one pair is obtained from the
other by inserting one entry into each list, or by changing one
entry of one list and reordering. Then
\begin{equation}\label{sc:bridgecompare}
 |\log Z_D(\widetilde X,\widetilde Y)-\log Z_D(X,Y)|
 \le C'\big(L+\sqrt{n\log(2+n+L)}\big).
\end{equation}
Moreover,
\begin{equation}\label{sc:Zlower}
 Z_D(X,Y)\ge e^{-C'n\log(2+n+L)} .
\end{equation}
The constant $C'$ depends only on the bounds on $D$.
\end{lemma}

It suffices to prove \eqref{sc:bridgecompare} for insertion.
Indeed, if $X$ and $\widetilde X$ differ by one entry, delete
the differing entry from each and any one entry from $Y$.
Both pairs are obtained from the resulting pair by one insertion,
so the triangle inequality gives \eqref{sc:bridgecompare} with twice
the constant. The argument for a change in $Y$ is the same. We first
take the entries of each list to be distinct.

\subsubsection{Nonintersecting bridges}
Write $\E_{Y\to X}$ for expectation under independent standard
Brownian bridges from $y_i$ to $x_i$, $1\le i\le l$. Denote their
law conditioned on the event
\begin{equation}
 \mathcal O=\{\omega_1(t)<\cdots<\omega_l(t)
                   \text{ for all }t\in[0,1]\}
\end{equation}
by $\PP_0$. This event has positive probability, as one sees by
taking disjoint tubes about the segments joining the endpoints.
We apply the cancellation argument of Karlin and
McGregor~\cite[Theorem~1]{sc:KM} with the same weight on each path.
We claim that for $0\le\theta\le1$,
\begin{equation}\label{sc:KM}
 Z_{\theta D}(X,Y)=\E_0 e^{\theta H},\qquad
 H=\int_0^1\sum_{i=1}^l D_t(\omega_i(t))\dd t .
\end{equation}

Indeed, let $\E_Y$ now denote expectation under independent Brownian
motions starting at $Y$. For disjoint ordered intervals $I_i$ about
$x_i$ and a permutation $\pi$, put
$E_\pi=\{\omega_j(1)\in I_{\pi(j)},\ 1\le j\le l\}$. Conditioning
each motion on its endpoint gives
\begin{align}
 \det\left[\int_{I_i}K^{\theta D}(u,y_j)\dd u\right]_{i,j=1}^l
 &=\sum_\pi\operatorname{sgn}(\pi)\,
       \E_Y\big[e^{\theta H}\ind_{E_\pi}\big].
\end{align}
On $\mathcal O^c$ let $T$ be the first collision time and $\rho$
the transposition of the colliding indices, resolving ties in
lexicographic order. By the strong Markov property, the involution
\begin{equation}
 \omega_j^*(t)=
 \begin{cases}
 \omega_j(t)&t\le T,\\
 \omega_{\rho(j)}(t)&t>T
 \end{cases}
\end{equation}
preserves the law on $\mathcal O^c$. Since $H(\omega^*)=H(\omega)$
and $\ind_{E_\pi}(\omega^*)=\ind_{E_{\pi\circ\rho}}(\omega)$,
\begin{align}
 \sum_\pi\operatorname{sgn}(\pi)\ind_{E_\pi}(\omega^*)
 &=-\sum_\pi\operatorname{sgn}(\pi)\ind_{E_\pi}(\omega)
 \qquad\text{on }\mathcal O^c,\\
 \det\left[\int_{I_i}K^{\theta D}(u,y_j)\dd u\right]_{i,j=1}^l
 &=\E_Y\big[e^{\theta H}\ind_{\mathcal O}\ind_{E_{\Id}}\big].
\end{align}

To shrink the intervals, condition on the terminal positions
$U=(u_1,\ldots,u_l)$. The preceding identity becomes
\begin{equation}
 \det\left[\int_{I_i}K^{\theta D}(u,y_j)\dd u\right]_{i,j=1}^l
 =\int_{I_1\times\cdots\times I_l}
   \left(\prod_i k(u_i,y_i)\right)
   \E_{Y\to U}\big[e^{\theta H}\ind_{\mathcal O}\big]\dd U .
\end{equation}
We realize the bridges for all $U$ together by varying their linear
parts while keeping the centered bridges fixed. The difference of two
bridges with initial and terminal gaps $a,b>0$ has diffusion
coefficient $\sqrt2$. By reflection, for $r<\min\{a,b\}$,
\begin{equation}
 \PP\left(\min_{0\le t\le1}(\omega_j(t)-\omega_i(t))>r\right)
 =1-e^{-(a-r)(b-r)} .
\end{equation}
The minimum therefore has no atom at zero, and
$e^{\theta H}\ind_{\mathcal O}$ is almost surely continuous at $U=X$
under this coupling. It is bounded by $e^{Cl}$, so its expectation is
continuous at $U=X$ as well. Dividing by $\prod_i |I_i|$ and letting
$I_i$ shrink to $x_i$, we obtain
\begin{equation}
 \det K^{\theta D}(X,Y)
 =\left(\prod_i k(x_i,y_i)\right)
   \E_{Y\to X}\big[e^{\theta H}\ind_{\mathcal O}\big]>0 .
\end{equation}
Dividing by the identity for $\theta=0$ proves \eqref{sc:KM}.

\subsubsection{The expected number of paths below a given point}\label{sc:paths}
Define
\begin{equation}
 \dd\PP_\theta=\frac{e^{\theta H}}{\E_0 e^{\theta H}}\dd\PP_0,\qquad
 N_\tau(r)=\sum_{i=1}^l\ind_{\{\omega_i(\tau)\le r\}} .
\end{equation}
We use tildes for the ensemble obtained by insertion. For fixed $\theta$, put
\begin{equation}
 F_\tau(r)=\widetilde\E_\theta\widetilde N_\tau(r)-\E_\theta N_\tau(r).
\end{equation}
To see the relevance of this difference, observe that
$\dd N_\tau=\sum_i\delta_{\omega_i(\tau)}$. Hence, by \eqref{sc:KM},
\begin{align}
 \frac{\dd}{\dd\theta}
  \log\frac{Z_{\theta D}(\widetilde X,\widetilde Y)}{Z_{\theta D}(X,Y)}
 &=\widetilde\E_\theta\widetilde H-\E_\theta H\notag\\
 &=\int_0^1\int_\R D_\tau(r)\dd F_\tau(r)\dd\tau .
\end{align}
Indeed, $H\le Cn$ and $|D_\tau(r)|\le C(1+r^2)$ by the upper bound
on $D$ and \eqref{sc:D}. Thus, the Gaussian moments of the bridges
and the positivity of $\E_{Y\to X}\ind_{\mathcal O}$ justify differentiation
and Fubini's theorem for each pair of lists.

Estimating the two expectations separately would cost a factor of $n$.
We claim that
\begin{equation}\label{sc:CDF}
 0\le F_\tau(r)\le1\qquad (r\in\R,\ 0\le\tau\le1).
\end{equation}
This will allow us, after controlling the tails, to integrate by
parts in $r$ and use the bound on the variation in \eqref{sc:D}.
Observe that \eqref{sc:CDF} bounds the cumulative mass of the signed
measure $\dd F_\tau$ and makes no assertion about its sign.

If $\tau\in\{0,1\}$, the counts are deterministic and differ by the indicator
that the inserted endpoint is at most $r$. The case $l=0$ is also
immediate. Suppose $0<\tau<1$ and $l\ge1$. The inserted entries can
have different ranks in $\widetilde X$ and $\widetilde Y$. We compare the original $l$ paths
separately with the lowest $l$ and the highest $l$ of the $l+1$ paths.

For unweighted bridges see Corwin and Hammond~\cite[Lemmas~2.6
and~2.7, arXiv version]{sc:CH} on monotonicity under changes of barriers and
endpoints. For the weighted comparison fix a mesh
$0=t_0<\cdots<t_m=1$ containing $\tau$, with $m\ge2$, and put
$\Delta_j=t_j-t_{j-1}$. Take the interior positions on a finite
grid of at least $l+1$ points. With $\xi_{i0}=y_i,\ \xi_{im}=x_i$,
give the arrays satisfying $\xi_{1j}<\cdots<\xi_{lj}$ weights
\begin{equation}
 w(\xi)=\prod_{i=1}^l\prod_{j=1}^m
 g_{\Delta_j}(\xi_{ij}-\xi_{i,j-1})
 \exp\big(\theta\Delta_j D_{t_j}(\xi_{ij})\big).
\end{equation}
Denote expectation under the normalized weights by $\E_{X,Y}$.

The ordered arrays form a distributive lattice for coordinatewise
minimum and maximum. All single-coordinate factors cancel in the
following quotient. Writing $a=\xi_{i,j-1}$, $b=\xi_{ij}$,
$c=\zeta_{i,j-1}$, and $d=\zeta_{ij}$ in each summand, we have
\begin{align}
 \log\frac{w(\xi\wedge\zeta)w(\xi\vee\zeta)}{w(\xi)w(\zeta)}
 &=\sum_{i,j}\frac{(a\wedge c)(b\wedge d)+(a\vee c)(b\vee d)-ab-cd}{\Delta_j}\notag\\
 &=\sum_{i,j}\frac{|a-c||b-d|-(a-c)(b-d)}{2\Delta_j}\ge0 .
\end{align}
By the FKG inequality~\cite[Proposition~1]{sc:FKG}, for increasing
$f$ and nonnegative increasing $G$ of positive mean,
\begin{equation}
 \frac{\E_{X,Y}[fG]}{\E_{X,Y}G}-\E_{X,Y}f
 =\frac{\Cov_{X,Y}(f,G)}{\E_{X,Y}G}\ge0 .
\end{equation}
Reversing the monotonicity of one function reverses the inequality.
In particular, increasing the endpoints by $\delta x_i,\delta y_i\ge0$
multiplies the weights, up to a constant, by
\begin{equation}
 G(\xi)=\exp\left(\sum_i\frac{\delta y_i\,\xi_{i1}}{\Delta_1}
                 +\sum_i\frac{\delta x_i\,\xi_{i,m-1}}{\Delta_m}\right).
\end{equation}
Thus, $\E_{X,Y}f$ is increasing in both lists for increasing $f$.

Write $\E_-$ and $\E_+$ for the grid expectations with the
first and last $l$ endpoints of $\widetilde X,\widetilde Y$,
respectively. By insertion,
\begin{equation}
 \widetilde x_i\le x_i\le\widetilde x_{i+1},\qquad
 \widetilde y_i\le y_i\le\widetilde y_{i+1}\qquad(1\le i\le l).
\end{equation}
For $t_j=\tau$, the count $N(\xi)=\sum_{i=1}^l\ind_{\{\xi_{ij}\le r\}}$
is decreasing, so $\E_-N\ge\E_{X,Y}N\ge\E_+N$.

Let $w_i(\eta)$ be the weight of a single path with endpoints
$\widetilde y_i,\widetilde x_i$. Summing over the highest path
in the larger ensemble, or over the lowest one, gives the respective
multipliers
\begin{align}
 G_-(\xi)&=\sum_\eta w_{l+1}(\eta)
              \prod_{k=1}^{m-1}\ind_{\{\eta_k>\xi_{lk}\}},
 &G_+(\xi)&=\sum_\eta w_1(\eta)
              \prod_{k=1}^{m-1}\ind_{\{\eta_k<\xi_{1k}\}} .
\end{align}
Here, $G_-$ is decreasing and $G_+$ is increasing. With
$\widetilde\E$ denoting the full grid expectation for $l+1$ paths,
\begin{align}
 \widetilde\E\widetilde N
 &\ge \widetilde\E\sum_{i=1}^l\ind_{\{\widetilde\xi_{ij}\le r\}}
 =\frac{\E_-[NG_-]}{\E_-G_-}
 \ge \E_-N\ge\E_{X,Y}N,\\
 \widetilde\E\widetilde N-1
 &\le \widetilde\E\sum_{i=2}^{l+1}\ind_{\{\widetilde\xi_{ij}\le r\}}
 =\frac{\E_+[NG_+]}{\E_+G_+}
 \le \E_+N\le\E_{X,Y}N .
\end{align}

\subsubsection{Passage to the bridges}
Let $\mathcal O_m$ require strict order at the mesh times and put
$H_m=\sum_{j=1}^m\Delta_j\sum_iD_{t_j}(\omega_i(t_j))$.
For fixed mesh, let the spatial grid spacing tend to zero on
$[-A,A]$, then send $A\to\infty$. For the count and the indicators
of one-time upper or lower tails, the Riemann sums and Gaussian
integrability give
\begin{equation}
 \E_{X,Y}f\longrightarrow
 \frac{\E_{Y\to X}[f e^{\theta H_m}\ind_{\mathcal O_m}]}
      {\E_{Y\to X}[e^{\theta H_m}\ind_{\mathcal O_m}]} .
\end{equation}
Indeed, the discontinuities in the interior positions lie in a
finite union of hyperplanes, and the product of the Gaussian
transition densities integrates to $\prod_i k(x_i,y_i)$.

Now let $\max_j\Delta_j\to0$, keeping $\tau$ on the mesh.
Continuity gives $H_m\to H$ almost surely, with $e^{\theta H_m}\le e^{Cl}$.
On $\mathcal O$, we have $\ind_{\mathcal O_m}=1$ for every mesh.
On $\mathcal O^c$ at least one gap has nonpositive minimum. By
the reflection formula each such minimum is almost surely nonzero.
Hence, almost surely on $\mathcal O^c$, for some $1\le i<l$,
\begin{equation}
 \min_{0\le j\le m}\big(\omega_{i+1}(t_j)-\omega_i(t_j)\big)
 \longrightarrow
 \min_{0\le t\le1}\big(\omega_{i+1}(t)-\omega_i(t)\big)<0
\end{equation}
by continuity of the paths.
Thus, $\ind_{\mathcal O_m}\to\ind_{\mathcal O}$ almost surely. By
dominated convergence,
\begin{equation}
 \frac{\E_{Y\to X}[f e^{\theta H_m}\ind_{\mathcal O_m}]}
      {\E_{Y\to X}[e^{\theta H_m}\ind_{\mathcal O_m}]}
 \longrightarrow
 \frac{\E_{Y\to X}[f e^{\theta H}\ind_{\mathcal O}]}
      {\E_{Y\to X}[e^{\theta H}\ind_{\mathcal O}]}
 =\E_\theta f .
\end{equation}
This proves \eqref{sc:CDF} and preserves the endpoint comparison
for the maximum and minimum at time $\tau$.

\subsubsection{The density when the endpoints coalesce}
To use \eqref{sc:CDF} we need to restrict the paths at time $\tau$
to an interval on which we control the variation of $D_\tau$.
We first estimate the tails of $M_\tau=\max_i|\omega_i(\tau)|$
under $\PP_0$, for $0<\tau<1$. Take $M_\tau=0$ if $l=0$ and
suppose for the moment that $l\ge1$. By monotonicity in the endpoints
it suffices to consider lists tending to a common point $b$,
with $b=L+1$ for the upper tail and $b=-L-1$ for the lower tail.

We recall the computation for nonintersecting bridges,
cf.~Tracy and Widom~\cite[\S2.2.1, arXiv version]{sc:TW}. Applying the cancellation
on $[0,\tau]$ and $[\tau,1]$ separately, we obtain the density
at $Z=(z_1,\ldots,z_l)$, $z_1<\cdots<z_l$,
\begin{equation}
 \frac{\det[g_\tau(z_i-y_j)]_{i,j=1}^l\,
       \det[g_{1-\tau}(z_i-x_j)]_{i,j=1}^l}
      {\det k(X,Y)} .
\end{equation}
Both determinants in the numerator vanish as the endpoints coalesce
if $l\ge2$. We divide them by the respective Vandermonde products
$\Delta(Y)=\prod_{i<j}(y_j-y_i)$ and $\Delta(X)$ before normalizing.

Indeed, for $\phi_i\in C^{l-1}$ the triangular change of columns
\begin{equation}
 \phi_i[y_1,\ldots,y_j]
 =\sum_{h=1}^j\frac{\phi_i(y_h)}
               {\prod_{k\le j,\,k\ne h}(y_h-y_k)}
\end{equation}
gives, by the mean value theorem for divided differences,
\begin{align}
 \frac{\det[\phi_i(y_j)]_{i,j=1}^l}{\Delta(Y)}
 &=\det[\phi_i[y_1,\ldots,y_j]]_{i,j=1}^l
 \longrightarrow
 \det\left[\frac{\phi_i^{(j-1)}(b)}{(j-1)!}\right]_{i,j=1}^l .
\end{align}
For $\phi_i(y)=g_\tau(z_i-y)$, we have
\begin{equation}
 \partial_b^j g_\tau(z-b)=g_\tau(z-b)
       \big(\tau^{-j}(z-b)^j+\text{terms of lower degree}\big).
\end{equation}
Extracting the Gaussian factors from the rows and the leading
coefficients from the columns, we get
\begin{equation}
 \lim_{Y\to(b,\ldots,b)}
 \frac{\det[g_\tau(z_i-y_j)]}{\Delta(Y)}
 =\frac{\Delta(Z)\prod_i g_\tau(z_i-b)}
        {\prod_{j=0}^{l-1}(j!\,\tau^j)}.
\end{equation}
The same formula holds with $(X,1-\tau)$ in place of $(Y,\tau)$.
For fixed $l,\tau,b$ and $|y_j-b|\le1$,
\begin{equation}
 |\phi_i[y_1,\ldots,y_j]|
 \le\frac{\sup_{|u-b|\le1}|\partial_u^{j-1}g_\tau(z_i-u)|}{(j-1)!}
 \le C e^{-c z_i^2}.
\end{equation}
Thus, the product of the two divided determinants is dominated by
$C e^{-c\sum_i z_i^2}$, and its limit has strictly positive integral.
Since $1/\tau+1/(1-\tau)=1/(\tau(1-\tau))$, the limiting density in
the variables $w_i=(z_i-b)/\sqrt{\tau(1-\tau)}$ is proportional to
\begin{equation}
 \Delta(w)^2\prod_i e^{-w_i^2/2}
 \qquad(w_1<\cdots<w_l).
\end{equation}

Take strictly increasing lists $X^\delta,Y^\delta$ tending to
$(b,\ldots,b)$ and denote the corresponding law by $\PP_0^\delta$.
For $b=L+1$ and $\delta$ small enough, both lists dominate the
original ones entry by entry. By the endpoint comparison and the
preceding limit, for $r\ge0$,
\begin{align}
 \PP_0(\omega_l(\tau)>L+1+r)
 &\le\lim_{\delta\downarrow0}\PP_0^\delta(\omega_l(\tau)>b+r)\notag\\
 &=\PP\big(\sqrt{\tau(1-\tau)}\,w_l>r\big)\le\PP(w_l>r).
\end{align}
Taking $b=-L-1$ in the same argument bounds
$\PP_0(\omega_1(\tau)<-L-1-r)$ by $\PP(w_1<-r)$. Hence,
\begin{equation}\label{sc:free}
 \PP_0(M_\tau>L+1+r)
 \le \E\sum_{i=1}^l\ind_{\{|w_i|>r\}}
 \le C e^{Cn-cr^2}.
\end{equation}
Here, the first inequality follows by adding the two bounds, since
$\ind_{\{w_l>r\}}+\ind_{\{w_1<-r\}}\le\sum_i\ind_{\{|w_i|>r\}}$.
It remains to prove the second inequality.

\subsubsection{The tail estimate}
Let $\gamma_1$ denote the standard Gaussian law and $\mathrm{He}_j$
the monic Hermite polynomials. For $G\sim\gamma_1$,
\begin{align}
 \sum_{j\ge0}\mathrm{He}_j(w)\frac{t^j}{j!}
 &= e^{tw-t^2/2}=\E e^{t(w+\mathrm i G)},\\
 \int e^{tw-t^2/2}e^{uw-u^2/2}\dd\gamma_1(w)&=e^{tu}.
\end{align}
Comparing coefficients gives
$\mathrm{He}_j(w)=\E(w+\mathrm i G)^j$ and
$\int\mathrm{He}_i\mathrm{He}_j\dd\gamma_1=j!\,\ind_{\{i=j\}}$.
Put $h_j=\mathrm{He}_j/\sqrt{j!}$. Then
\begin{equation}
 \big(\det[h_{j-1}(w_i)]_{i,j=1}^l\big)^2
 =\frac{\Delta(w)^2}{\prod_{j=0}^{l-1}j!}.
\end{equation}
In the expansion of the square, integration in $w_2,\ldots,w_l$
forces the two permutations to agree at $2,\ldots,l$, hence also
at $1$. More precisely,
\begin{align}
 \int_{\R^{l-1}}\big(\det[h_{j-1}(w_i)]\big)^2
           \prod_{i=2}^l\dd\gamma_1(w_i)
 &=\sum_{\pi\in S_l} h_{\pi(1)-1}(w_1)^2
 =(l-1)!\sum_{j=0}^{l-1} h_j(w_1)^2 .
\end{align}
The integral in all $l$ variables is therefore $l!$.
By symmetry, for $f\ge0$ the expectation under the limiting law is
\begin{equation}
 \E\sum_{i=1}^l f(w_i)
 =\frac{l(l-1)!}{l!}\sum_{j=0}^{l-1}
    \int f(w)h_j(w)^2\dd\gamma_1(w).
\end{equation}

For independent standard Gaussians $G_1,G_2$, Jensen's inequality
and a change of Gaussian variance give
\begin{align}
 \int e^{w^2/4}\mathrm{He}_j(w)^2\dd\gamma_1(w)
 &\le\int e^{w^2/4}\E(w^2+G_2^2)^j\dd\gamma_1(w)\notag\\
 &=\sqrt2\,\E(2G_1^2+G_2^2)^j
 \le\sqrt2\,2^j\E(G_1^2+G_2^2)^j=\sqrt2\,4^j j! .
\end{align}
Using the first inequality of \eqref{sc:free}, we obtain,
uniformly for $0<\tau<1$ and $r\ge0$,
\begin{align}
 \PP_0(M_\tau>L+1+r)
 &\le e^{-r^2/4}\E\sum_{i=1}^l e^{w_i^2/4}\notag\\
 &\le \sqrt2\,e^{-r^2/4}\sum_{j=0}^{l-1}4^j
 \le C e^{Cn-cr^2}.
\end{align}

\subsubsection{Comparison of the logarithms}
Set $r_0=C_1\sqrt n$ with $C_1$ sufficiently large. By the tail estimate,
\begin{align}
 \E_0(M_\tau-L-1)_+^2
 &=\int_0^\infty 2r\,\PP_0(M_\tau>L+1+r)\dd r\notag\\
 &\le r_0^2+C\int_{r_0}^\infty r e^{-cr^2/2}\dd r\le C(n+1).
\end{align}
Thus, $\E_0 M_\tau^2\le C(1+L^2+n)$. Since
$\int_0^1\min\{A,1/\tau\}\dd\tau=1+\log A$ for $A\ge1$,
\eqref{sc:D} and Jensen's inequality give
\begin{align}
 \log Z_{\theta D}(X,Y)&\ge\theta\E_0 H\notag\\
 &\ge-Cn\int_0^1\min\{1+\E_0 M_\tau^2,1/\tau\}\dd\tau\notag\\
 &\ge-Cn\int_0^1\min\{1+L^2+n,1/\tau\}\dd\tau
 \ge-C'n\log(2+n+L).
\end{align}
This proves \eqref{sc:Zlower} for distinct endpoints. Put
$R_0=C_0(L+\sqrt{n\log(2+n+L)})$ with $C_0\ge4$. For $r\ge R_0$, we have
$L+1\le2L\le r/2$ and $n\log(2+n+L)\le r^2/C_0^2$. Using $H\le Cn$,
\eqref{sc:Zlower}, and \eqref{sc:free}, we obtain
\begin{align}
 \PP_\theta(M_\tau>r)
 &=\frac{\E_0[e^{\theta H}\ind_{\{M_\tau>r\}}]}{Z_{\theta D}(X,Y)}\notag\\
 &\le C\exp\big(Cn\log(2+n+L)-c(r-L-1)^2\big)\notag\\
 &\le C\exp\big((C/C_0^2-c/4)r^2\big)
 \le C e^{-c'r^2}
\end{align}
provided $C_0$ is large enough. Extend $D_\tau$ from $[-R_0,R_0]$ by
its endpoint values, denoting this extension by $\bar D_\tau$.
Since $D$ is bounded above, \eqref{sc:D} gives
$|D_\tau-\bar D_\tau|(x)\le C(1+x^2)\ind_{\{|x|>R_0\}}$. As
$n\le R_0^2$,
\begin{align}
 \E_\theta\sum_i|(D_\tau-\bar D_\tau)(\omega_i(\tau))|
 &\le Cn\E_\theta[(1+M_\tau^2)\ind_{\{M_\tau>R_0\}}]\notag\\
 &\le Cn\left((1+R_0^2)e^{-c'R_0^2}
                  +\int_{R_0}^\infty 2r e^{-c'r^2}\dd r\right)\notag\\
 &\le C(1+R_0^2)^2e^{-c'R_0^2}\le C .
\end{align}
The same bounds hold for the larger ensemble. The limits of $F_\tau$ at
$-\infty,+\infty$ are $0,1$, respectively. For almost every $\tau$,
\eqref{sc:D} gives bounded variation of $D_\tau$ on $[-R_0,R_0]$.
Integrating by parts and using \eqref{sc:CDF}, we obtain
\begin{align}
 \left|\int_\R D_\tau\dd F_\tau\right|
 &\le C+\left|\int_\R\bar D_\tau\dd F_\tau\right|\notag\\
 &=C+\left|D_\tau(R_0)-\int_{-R_0}^{R_0} F_\tau\dd D_\tau\right|\notag\\
 &\le C+|D_\tau(0)|+2\TV_{[-R_0,R_0]}(D_\tau)\notag\\
 &\le C+2\TV_{[-R_0,R_0]}(D_\tau).
\end{align}
Returning to the derivative computed in Subsection~\ref{sc:paths}, we obtain
\begin{align}
 \left|\frac{\dd}{\dd\theta}
      \log\frac{Z_{\theta D}(\widetilde X,\widetilde Y)}
                {Z_{\theta D}(X,Y)}\right|
 &\le\int_0^1\left|\int_\R D_\tau\dd F_\tau\right|\dd\tau\notag\\
 &\le C+2\int_0^1\TV_{[-R_0,R_0]}(D_\tau)\dd\tau\le C'R_0 .
\end{align}
Integration from $\theta=0$ to $\theta=1$ proves
\eqref{sc:bridgecompare}.

\subsubsection{Repeated arguments}
We finally justify the use of derivative rows and columns.
For a list $X$ write $m_x$ for the multiplicity of each distinct
entry $x$. Let $X^\delta$ be strictly ordered and converge to $X$,
and set
\begin{equation}
 \Delta_X(X^\delta)
 =\prod_{\substack{i<j\\x_i=x_j}}(x_j^\delta-x_i^\delta),
 \qquad c_X=\prod_{x\ \mathrm{distinct}}\prod_{j=0}^{m_x-1}j! .
\end{equation}
For $Y$ denote the multiplicities by $n_y$ and define $\Delta_Y,c_Y$ similarly. Taking divided differences
within each group, first in the rows and then in the columns,
gives for $J=k,K^D$
\begin{equation}
 \lim_{\delta\downarrow0}
 \frac{\det J(X^\delta,Y^\delta)}
      {\Delta_X(X^\delta)\Delta_Y(Y^\delta)}
 =\frac{\det J(X,Y)}{c_Xc_Y}\ge0 .
\end{equation}
Indeed, the divided difference of orders $i,j$ is a value of
$\partial_x^i\partial_y^j J/(i!j!)$ in the corresponding rectangle,
by two applications of the mean value theorem.

We show that the limit for $k$ is positive. By the product rule,
removing the factors $e^{-x^2/2}$ and $e^{-y^2/2}$ from
$k(x,y)=g_1(0)e^{-x^2/2}e^{xy}e^{-y^2/2}$ amounts to triangular
row and column operations with positive diagonals.
Since
$\partial_y^j e^{xy}=x^j e^{xy}$, a column dependence would give
polynomials $p_y$, not all zero, with
\begin{equation}
 P(t)=\sum_{y\ \mathrm{distinct}}p_y(t)e^{yt},\qquad
 \deg p_y<n_y,\qquad
 P^{(i)}(x)=0\quad(x\in X,\ 0\le i<m_x).
\end{equation}

In fact, for any such exponential polynomial the number of zeros
counted with multiplicity is at most $d-1$, where
$d=\sum_{p_y\ne0}(1+\deg p_y)$. For $d=1$, the assertion is immediate.
For $d>1$ take $p_b\ne0$. Then
\begin{equation}
 (e^{-bt}P(t))'=p_b'(t)
    +\sum_{y\ne b}\big(p_y'(t)+(y-b)p_y(t)\big)e^{(y-b)t}.
\end{equation}
Differentiation removes one degree at $b$, with a constant term
disappearing, and preserves the degrees at all other exponents.
The sum defining $d$ is now $d-1$. By induction and Rolle's theorem,
\begin{equation}
 \#\{\text{zeros of }P\}
 \le 1+\#\{\text{zeros of }(e^{-b\,\cdot}P)'\}
 \le 1+(d-2)=d-1 .
\end{equation}
For the proposed column dependence we would have
$l=\sum_xm_x\le d-1\le\sum_y n_y-1=l-1$, a contradiction.

The common factors in the divided determinants now cancel, giving
\begin{equation}
 Z_D(X,Y)=\lim_{\delta\downarrow0}Z_D(X^\delta,Y^\delta)
 \ge e^{-C'n\log(2+n+L)}>0 .
\end{equation}
For an insertion, separate the entries of the longer lists within
$[-L,L]$ and delete the inserted entries to obtain approximations
of the shorter lists. Thus, \eqref{sc:bridgecompare} passes to the
limit for both pairs together. This proves Lemma~\ref{sc:bridge}.\qed

\subsection{Interpolation at the occupied sites}\label{sc:sec:determinant}

We apply Lemma~\ref{sc:bridge} with $D=\cV$ and $K^D=K$.
By Lemma~\ref{sc:pot}, the integral in \eqref{sc:D} is bounded by
$CL\int_0^1\tau^{-3/4}\dd\tau$. Only first derivatives in either
variable and the mixed first derivative are needed.

\subsubsection{The sign in the finite case}
Select finitely many sites $x_1<\cdots<x_N$ and put
$X=(x_1,x_1,\ldots,x_N,x_N)$. With the preceding convention
$M=K(X,X)$ has $(j,i)$ block
\begin{equation}
 \begin{pmatrix}
 K&\partial_y K\\
 \partial_x K&\partial_x\partial_y K
 \end{pmatrix}(x_j,x_i).
\end{equation}
If $X^{(i)}$ denotes $X$ with the second copy of $x_i$ removed,
then
\begin{equation}
 (M^{-1})_{2i,2j}
 =(-1)^{2i+2j}\frac{\det K(X^{(j)},X^{(i)})}{\det K(X,X)}>0 .
\end{equation}
Deleting a derivative row or column leaves the value row or
column required by the convention for repeated arguments.

Write $z_1(X)=(z_1(x_j),z_1'(x_j))_{j=1}^N$ as a column vector and
$a_i=a(\{x_i\})$. If the selected sites exhaust $\supp s$, then
by \eqref{sc:column}, with $e_j$ the coordinate vectors,
\begin{align}
 z_1(X)&=-M\sum_{i=1}^N a_i\big(b_0(x_i)e_{2i-1}+e_{2i}\big),\\
 -a_i&=e_{2i}^{\mathsf T}M^{-1}z_1(X)
      =\sum_{j=1}^N(M^{-1})_{2i,2j}z_1'(x_j).
\end{align}
In the last equality we used $z_1(x_j)=0$. Since $a_i>0$,
at least one $z_1'(x_j)$ is negative, which proves
\eqref{sc:expanding} by \eqref{sc:sign}.

\subsubsection{The estimate for a finite interval}
For infinite support we have to account for the columns in
\eqref{sc:column} corresponding to the omitted sites. Estimating
the entries of $M^{-1}$ separately would introduce the very
dependence on the spacings that we wish to avoid. Instead, we
estimate the contribution of the omitted sites to $z_1$ itself.

\begin{lemma}\label{sc:lem:det-local}
Let $I=[-R,R]$ with $R\ge2$. If $V'(x)\le0$ at every site in $I$, then
\begin{equation}\label{sc:eq:det-local}
 \sup_{|x|\le R}|z_1(x)|
 \le\int_{\R\setminus I}
 \exp\big(C(R+|y|)\sqrt{\log(2+R+|y|)}\big)\dd a(y).
\end{equation}
The constant $C$ depends only on $s$ and $p$. In particular, the
estimate is independent of the minimum spacing of the sites in $I$.
\end{lemma}

Take the sites in $I$ for $x_1,\ldots,x_N$. If $N=0$, then by
\eqref{sc:column} and the linear growth of $B_{s,p}(x)=x+b_1(x)$,
\begin{equation}
 \sup_{|x|\le R}|z_1(x)|
 \le C\int_{|y|>R}(1+|y|+R)\dd a(y),
\end{equation}
which gives \eqref{sc:eq:det-local}. For $N\ge1$ put
\begin{align}
 d_i&=(M^{-1})_{2i,2i},&
 L_i(y)&=e_{2i}^{\mathsf T}M^{-1}K(X,y),\\
 P_i(x)&=K(x,X)M^{-1}e_{2i},&
 H_x(y)&=K(x,y)-K(x,X)M^{-1}K(X,y).
\end{align}
The columns of $M$ give the interpolation identities
\begin{align}
 \big(L_i(x_j),L_i'(x_j)\big)
 &=e_{2i}^{\mathsf T}M^{-1}M(e_{2j-1},e_{2j})
 =(0,\ind_{\{i=j\}}),\\
 \big(H_x(x_j),H_x'(x_j)\big)
 &=K(x,X)(I_{2N}-M^{-1}M)(e_{2j-1},e_{2j})=(0,0).
\end{align}
We will estimate $L_i/\sqrt{d_i}$ and $P_i/\sqrt{d_i}$.
The former will give a bound for $\sqrt{d_i}\,z_1'(x_i)$ by
positivity. The latter will then control $P_i(x)z_1'(x_i)$
independently of $d_i$.
\subsubsection{A derivative estimate independent of the sites}
The determinants will give estimates for $L_i$ and $H_x$, whereas
\eqref{sc:column} involves $\mathcal D_y=\partial_y+b_0(y)$.
We first explain how to pass from one estimate to the other.
Suppose $H\in C^1(\R)$ and
\begin{equation}\label{sc:eq:det-aux}
 e^{y^2/2}\mathcal D_y H(y)=P(y)=\sum_j p_j(y)e^{\lambda_j y},
 \qquad \sum_j(1+\deg p_j)\le n ,
\end{equation}
with real exponents and nonzero real polynomials, $n\ge1$. For $L\ge2$
and $|y_0|\le L-1$ we claim
\begin{equation}\label{sc:eq:det-deriv}
 |\mathcal D_y H(y_0)|
 \le C L n^2\sup_{|y-y_0|\le1/L}|H(y)|.
\end{equation}

We give a short proof of the pointwise $L^1$ estimate for $P$.
For sums of real exponentials compare Borwein and
Erd\'elyi~\cite[Theorem~2.2]{sc:BE}. Put $\delta=1/L$ and
$J=[y_0-\delta,y_0+\delta]$. Consider on $L^2(0,\delta)$ the operator
\begin{equation}
 Tf(u)=\int_0^\delta P(y_0+u-v)f(v)\dd v .
\end{equation}
Taylor expansion of each polynomial factor gives
\begin{equation}
 P(y_0+u-v)
 =\sum_j\sum_{r=0}^{\deg p_j}u^r e^{\lambda_j u}
   \frac{p_j^{(r)}(y_0-v)}{r!}e^{\lambda_j(y_0-v)} .
\end{equation}
Thus, $\operatorname{rank}T\le n$. Taking the trace of each
rank-one summand and using Young's inequality, respectively, gives
\begin{align}
 \tr T&=\int_0^\delta P(y_0+u-u)\dd u=\delta P(y_0),\\
 \|Tf\|_{L^2(0,\delta)}
 &\le\|\ind_{[-\delta,\delta]}P(y_0+\cdot)\|_{L^1(\R)}
                \|f\|_{L^2(0,\delta)} .
\end{align}
In the second line we extended $f$ by zero. Taking an orthonormal
basis of the range and extending it to the whole space, we obtain
\begin{equation}
 \delta |P(y_0)|=|\tr T|\le\operatorname{rank}(T)\|T\|_{L^2\to L^2}
 \le n\int_J|P(y)|\dd y .
\end{equation}
On $J$, $|y^2-y_0^2|\le 2L\delta=2$.
Unless $P$ vanishes identically,
the zero count at the end of Subsection~\ref{sc:comparison} partitions
$J$ into at most $n$ intervals $J_r$ of constant sign for
$\mathcal D_y H$. Therefore,
\begin{align}
 |\mathcal D_y H(y_0)|
 &\le C L n\int_J|\mathcal D_y H(y)|\dd y\notag\\
 &=C L n\sum_r\left|\int_{J_r}(H'+b_0 H)\dd y\right|\notag\\
 &\le C L n\left(2n+\int_J|b_0|\dd y\right)\|H\|_{L^\infty(J)}
 \le C L n^2\|H\|_{L^\infty(J)}
\end{align}
by \eqref{sc:potential} at time zero. This proves
\eqref{sc:eq:det-deriv} with no restriction on the sizes or
spacings of the exponents.

\subsubsection{Comparison with Gaussian interpolation}
For $L\ge R+2$ and $|x|,|y|\le L$ we claim
\begin{equation}\label{sc:eq:det-kernel}
 \frac{|L_i(y)|+|P_i(x)|}{\sqrt{d_i}}+|H_x(y)|
 \le e^{CL\sqrt{\log(2+L)}} .
\end{equation}
Denote the corresponding quantities for $k$ by a superscript $0$
and put $M_0=k(X,X)$. The special feature of $k$ is the representation
\begin{equation}
 k(x,y)=\langle f_x,f_y\rangle_{L^2(\R)},\qquad
 f_x=g_{1/2}(x-\cdot).
\end{equation}
Set $h_{2j-1}=f_{x_j}$, $h_{2j}=\partial_{x_j}f_{x_j}$, and
$h_i^*=\sum_j(M_0^{-1})_{2i,j}h_j$. Since $M_0$ is the Gram matrix
of the $h_j$, the orthogonal projection onto their span satisfies
\begin{equation}
 \Pi f=\sum_{i,j=1}^{2N} h_i(M_0^{-1})_{ij}\langle h_j,f\rangle,
 \qquad k(x,X)M_0^{-1}k(X,y)=\langle f_x,\Pi f_y\rangle .
\end{equation}
Consequently,
\begin{align}
 \|h_i^*\|_2^2&=e_{2i}^{\mathsf T}M_0^{-1}M_0 M_0^{-1}e_{2i}=d_i^0,\\
 |L_i^0(y)|=|P_i^0(y)|&=|\langle h_i^*,f_y\rangle|
                       \le\sqrt{d_i^0 k(0,0)},\\
 |H_x^0(y)|&=|\langle(1-\Pi)f_x,(1-\Pi)f_y\rangle|\le k(0,0).
\end{align}
\begin{samepage}%
Write $X^{(i)}_y,X_y$ for the lists obtained by inserting $y$ in
$X^{(i)},X$, respectively. For $x,y$ off the sites, the cofactor
formula, the block determinant identity, and Cramer's rule give
\begin{align}
 d_i&=\frac{\det K(X^{(i)},X^{(i)})}{\det K(X,X)},&
 |H_x(y)|&=\frac{\det K(X_x,X_y)}{\det K(X,X)},\\
 |L_i(y)|&=\frac{\det K(X,X^{(i)}_y)}{\det K(X,X)},&
 |P_i(x)|&=\frac{\det K(X^{(i)}_x,X)}{\det K(X,X)} .
\end{align}
\end{samepage}%
For $H_x(y)$, we used
\begin{equation}
 \det\begin{pmatrix} M & K(X,y)\\ K(x,X) & K(x,y) \end{pmatrix}
 =(\det M)H_x(y).
\end{equation}
For $L_i,P_i$, we replaced a derivative column or row by the values at
$y$ or $x$ and kept the corresponding value column or row. Reordering
accounts for the absolute values. The same identities hold for $k$
with a superscript $0$. Dividing the identities for the two kernels gives
\begin{align}
 |H_x(y)|&=|H_x^0(y)|\,\frac{Z_{\cV}(X_x,X_y)}{Z_{\cV}(X,X)},\\
 \frac{|L_i(y)|}{\sqrt{d_i}}
 &=\frac{|L_i^0(y)|}{\sqrt{d_i^0}}\,
   \frac{Z_{\cV}(X,X^{(i)}_y)}
        {\sqrt{Z_{\cV}(X,X)\,Z_{\cV}(X^{(i)},X^{(i)})}},\\
 \frac{|P_i(x)|}{\sqrt{d_i}}
 &=\frac{|P_i^0(x)|}{\sqrt{d_i^0}}\,
   \frac{Z_{\cV}(X^{(i)}_x,X)}
        {\sqrt{Z_{\cV}(X,X)\,Z_{\cV}(X^{(i)},X^{(i)})}} .
\end{align}
The Gaussian factors are bounded by $k(0,0)$ in the first line and
$\sqrt{k(0,0)}$ in the other two, independently of the spacings.
In each of the last two lines the numerator is obtained from
$Z_{\cV}(X,X)$ by replacing one entry and from
$Z_{\cV}(X^{(i)},X^{(i)})$ by inserting one entry in each list.
Thus, \eqref{sc:bridgecompare} applies to both quotients in the geometric
mean. Since $2N+1\le CL^2$ by \eqref{sc:count}, the loss in all three
lines is at most
\begin{equation}
 \exp\Big(C\big(L+\sqrt{(2N+1)\log(3+2N+L)}\big)\Big)
 \le e^{C'L\sqrt{\log(2+L)}} .
\end{equation}
This proves \eqref{sc:eq:det-kernel},
including at the sites by continuity.

By \eqref{sc:Ky} and differentiation in $u$,
\begin{align}
 e^{y^2/2}\mathcal D_y K(u,y)
 &=g_1(u)(B_{s,p}(u)-y)e^{uy},\\
 e^{y^2/2}\mathcal D_y\partial_u K(u,y)
 &=g_1(u)e^{uy}\big(B_{s,p}'(u)+(y-u)(B_{s,p}(u)-y)\big).
\end{align}
Thus, \eqref{sc:eq:det-aux} holds for $L_i,H_x$ with $n\le3N+2$,
counting degree two at each site and degree one at $x$.
For $|x|\le R$ take $L=R+2+|y|$. If $|y'-y|\le1/L$, then
$|y'|\le L$. By \eqref{sc:eq:det-deriv}, \eqref{sc:eq:det-kernel}, and
$n\le CL^2$,
\begin{align}
 \frac{|\mathcal D_y L_i(y)|}{\sqrt{d_i}}
 &\le CLn^2\sup_{|y'-y|\le1/L}\frac{|L_i(y')|}{\sqrt{d_i}}\notag\\
 &\le CL^5e^{CL\sqrt{\log(2+L)}}\le e^{C'L\sqrt{\log(2+L)}},
\end{align}
and similarly for $H_x$. Since $L\le2(R+|y|)$, we obtain
\begin{equation}\label{sc:eq:det-dkernel}
 \frac{|\mathcal D_y L_i(y)|}{\sqrt{d_i}}+|\mathcal D_y H_x(y)|
 \le e^{C(R+|y|)\sqrt{\log(2+R+|y|)}} .
\end{equation}

\subsubsection{The contribution of the omitted sites}
Denote the right-hand side of \eqref{sc:eq:det-local} by $T_R$, with $C$
as in \eqref{sc:eq:det-dkernel}. By \eqref{sc:sign},
$z_1(x_j)=0$ and $z_1'(x_j)\ge0$. Thus, by $(M^{-1})_{2i,2j}>0$ and
\eqref{sc:column},
\begin{align}
 0\le d_i z_1'(x_i)
 &\le\sum_{j=1}^N(M^{-1})_{2i,2j}z_1'(x_j)
 =e_{2i}^{\mathsf T}M^{-1}z_1(X)\notag\\
 &=-\int_\R\mathcal D_y L_i(y)\dd a(y)\notag\\
 &=-a_i-\int_{\R\setminus I}\mathcal D_y L_i(y)\dd a(y)
 \le\sqrt{d_i}\,T_R .
\end{align}
Here, $(\mathcal D_y L_i)(x_j)=\ind_{\{i=j\}}$. Dividing by $\sqrt{d_i}$ gives
\begin{equation}
 0\le\sqrt{d_i}\,z_1'(x_i)\le T_R .
\end{equation}
Inserting $K(x,y)=H_x(y)+K(x,X)M^{-1}K(X,y)$ in \eqref{sc:column} and
using $(\mathcal D_y H_x)(x_j)=0$ for every $j$, we obtain
\begin{align}
 z_1(x)
 &=-\int_\R\mathcal D_y K(x,y)\dd a(y)\notag\\
 &=K(x,X)M^{-1}z_1(X)-\int_\R\mathcal D_y H_x(y)\dd a(y)\notag\\
 &=\sum_{i=1}^N\frac{P_i(x)}{\sqrt{d_i}}\,
       \sqrt{d_i}\,z_1'(x_i)
   -\int_{\R\setminus I}\mathcal D_y H_x(y)\dd a(y).
\end{align}
Consequently, by \eqref{sc:eq:det-kernel} with $L=R+2$ and
\eqref{sc:eq:det-dkernel}, for $|x|\le R$ we have
\begin{align}
 \left|z_1(x)-\sum_{i=1}^N P_i(x)z_1'(x_i)\right|
 &\le\int_{\R\setminus I}|\mathcal D_y H_x(y)|\dd a(y)\le T_R,\\
 |z_1(x)|
 &\le T_R+\sum_{i=1}^N\frac{|P_i(x)|}{\sqrt{d_i}}\,\sqrt{d_i}\,z_1'(x_i)\notag\\
 &\le\big(1+N e^{CR\sqrt{\log(2+R)}}\big)T_R.
\end{align}
Since $N\le CR^2$ by \eqref{sc:count}, increasing the constant in
\eqref{sc:eq:det-local} absorbs the prefactor. This proves
Lemma~\ref{sc:lem:det-local}.\qed

The same bound holds for $|x|\le AR$ with any fixed $A\ge1$,
allowing $C$ to depend also on $A$. Indeed, in the proof we may
take $L=AR+2+|y|\le(A+1)(R+|y|)$ in \eqref{sc:eq:det-deriv}
and $L=AR+2$ in the last application of \eqref{sc:eq:det-kernel}.

\subsubsection{Conclusion}
Suppose $V'\le0$ on $\supp s$. For $|y|>R$, the exponent in
\eqref{sc:eq:det-local} is at most $2C|y|\sqrt{\log(2+2|y|)}=o(y^2)$.
With $c$ as in \eqref{sc:atail}, for $R$ large we obtain
\begin{equation}
 \sup_{|x|\le R}|z_1(x)|
 \le\int_{|y|>R} e^{cy^2/2}\dd a(y)
 \le e^{-cR^2/2}\int_\R e^{cy^2}\dd a(y)\longrightarrow0 .
\end{equation}
It follows that $z_1$ vanishes identically. By \eqref{sc:sign} so
does $V$, contradicting $s\ne p$. Thus, some $x\in\supp s$ has
$V'(x)>0$. By \eqref{sc:count}, it is an atom, proving
\eqref{sc:expanding}.\qed
\endgroup

\clearpage
\begingroup
\def\mean{\mathsf m}
\def\wh{\widehat}
\def\cl{\mathrm{cl}}
\def\sgn{\operatorname{sgn}}

\section{The estimate on ranks for steps up to and including one}\label{sc:quantiles}

We prove \eqref{sc:row-error}. Let $p\propto e^{-U}$ be centered on
$\R$, with $U\in C^2(\R)$, $1/2\le U''\le2$, and
$0<\eps\le\min(1,\Var(p))$. Starting from $\gamma_1$ or its empirical
measure, we claim that, with an absolute constant $C_0$,
\begin{equation}
 \sup_{0<h\le1}\sup_{k\ge0}
 \int_0^1 |B_{q,\nu}(X_q(s))-X_p(s)|^2\dd s\le C_0^2\eps,
 \qquad
 (q,\nu)=
 \begin{cases}
 (Q_k,p),\\
 (q_k^{N,M},p_M).
 \end{cases}
\end{equation}
The step is constant along each orbit. In the second case the assertion
holds on an event of probability tending to one as $\min(N,M)\to\infty$
at fixed $\eps$. In both cases the comparison is with the quantile of $p$.

This estimate cannot hold for arbitrary $q$. Indeed, suppose that the
current law $q$ has an atom at $x$ occupying the ranks $(u,v)$.
All those ranks give the same cross mean. Thus, writing $\nu$ for
the target in the iteration, we have
\begin{equation}
 \int_u^v |B_{q,\nu}(X_q(s))-X_p(s)|^2\dd s
 \ge \min_{a\in\R}\int_u^v|a-X_p(s)|^2\dd s .
\end{equation}
The right-hand side is the quadratic error of representing this part
of the target by one point. We need to control concentrations of mass
also when the inputs are very close but distinct. We will do this by
bounding the mass in every sufficiently short spatial interval.

A given mass occupies a longer interval of target positions in the
tails than near the mode. To determine how much mass to allow at
each rank, we first minimize the error of approximating $p$ by
$n$ points. This divides the line into $n$ intervals, or cells.
Each point is the conditional mean of its cell, and each cut between
two cells is the midpoint of their means.

The first rank $u$ of the mass in a short interval need not be the
rank of a cut. In Subsection~\ref{sc:quant}, we let the two exterior
cuts vary and minimize the same error on the interval between them,
now with $n-1$ cells. Each interior cut then moves continuously
from one cut of the original partition to the next. In this way we
can use the midpoint equations at every rank between the first and
last cuts of the original partition.

Proposition~\ref{sc:propagate} gives the bounds
\eqref{sc:test} and \eqref{sc:terminal-ranks} on the ranks in short
intervals. Lemma~\ref{sc:crosslemma} converts the first bound into
an estimate for the cross mean, which we integrate in
Subsection~\ref{sc:endproof}.

Since the order of the labels may change at each iteration,
we consider the first violation of the rank bound on a short
interval $I$. For $h\le1/2$, we put all the preimages of
$I$ in a single short interval and use the bound at the preceding
step. For this case one may pass from Subsection~\ref{sc:small-step} to the
conclusion of the proof of Proposition~\ref{sc:propagate} in
Subsection~\ref{sc:common-end}. We prove both population bounds at $h=1/2$
since the sample steps may approach $1/2$ from either side.
For $h>1/2$, we can at first put the preimages in a single short
interval only up to an exponentially small error in mass. Even
that error is too large if $I$ is a singleton.

To eliminate it we follow the inverse of $I$ along an increasing
branch for several steps. This gives a bound on the distance between
two quantiles in Subsection~\ref{sc:twoquant}. A second preimage would
force a lower bound on the same distance, as we show in
Subsection~\ref{sc:remote}. At the unit step the leading terms in
these bounds agree. The logarithmic correction in
\eqref{sc:shortfall} will exclude the second preimage.

For samples, a source position may lie arbitrarily far beyond the
largest target observation. We treat this difficulty separately in
Subsection~\ref{sc:sec:exterior}. The argument requires a lower bound
on the mass above a prescribed level. This is the reason for the
additional condition \eqref{sc:terminal-ranks} near the last cut.

\subsection{Moment bounds and continuity of the iteration}\label{sc:basic}
\subsubsection{Uniformity in the step and the iteration index}
All positions in this subsection are in the original units.
Writing $y_*$ for the mode of $p$, we have
\begin{equation}
 \tfrac14|y-y_*|^2\le U(y)-U(y_*)\le |y-y_*|^2 .
\end{equation}
We write $f\lesssim g$ for $f\le Cg$ and $f\asymp g$ when both
inequalities hold. Constants are absolute unless otherwise indicated.
By normalization and centering,
\begin{align}
 p(y_*)^{-1}&=\int_\R e^{U(y_*)-U(y)}\dd y\asymp1,\\
 |y_*|&\le\int_\R|y-y_*|p(y)\dd y\lesssim1 .
\end{align}
In particular, $p(y)\le Ce^{-cy^2}$ uniformly in the target.

Let $X$ have law $q$, with partners $Y$ and $X'$ in the cross and
self plans, respectively. Write $X^+$ for the updated position. By
\eqref{eq:subgauss}, for $j\ge2$,
\begin{align}
 \E e^{|X-X'|^2/(4\eps)}&\le\sqrt2,\qquad
 \|X-X'\|_j\le C\sqrt{\eps j},\\
 X^+&=(1-h)X+h\E[Y+X-X'\mid X].
\end{align}
By the conditional form of Jensen's inequality and the triangle inequality,
\begin{equation}\label{sc:induct}
 \|X^+\|_j\le(1-h)\|X\|_j+h\big(\|Y\|_j+C\sqrt{\eps j}\big).
\end{equation}
Suppose that the initial law and the target have a common Gaussian
moment bound, as we shall require also of the samples. For a position
$Z_k$ at step $k$ and sufficiently small $c>0$ we obtain
\begin{align}
 \sup_{k\ge0}\|Z_k\|_j
 &\le\max\{\|Z_0\|_j,\|Y\|_j+C\sqrt{\eps j}\}\le C_1\sqrt j,\\
 \sup_{k\ge0}\E e^{cZ_k^2}
 &\le 1+\sum_{l\ge1}\frac{(2cC_1^2l)^l}{l!}<\infty .
\end{align}

\subsubsection{Continuity and the support of the population iterates}
Write $V_{q,\nu}=B_{q,\nu}-B_{q,q}$. For fixed $\eps>0$, let
$q_i\rightharpoonup q$, $\nu_i\rightharpoonup\nu$ under a common
Gaussian moment bound and let $h_i\to h\in[0,1]$. By Lemma~\ref{row},
\begin{equation}
 T_i:=\Id+h_iV_{q_i,\nu_i}\longrightarrow T:=\Id+hV_{q,\nu}
 \qquad\text{locally uniformly}.
\end{equation}
For $f\in C_b(\R)$ and $R>0$, this gives
\begin{align}
 \limsup_i\left|\int f\dd(q_i^+-q^+)\right|
 &\le\limsup_i\int|f\circ T_i-f\circ T|\dd q_i
      +\limsup_i\left|\int f\circ T\dd(q_i-q)\right|\notag\\
 &\le 2\|f\|_\infty q(\{|x|\ge R\}).
\end{align}
Letting $R\to\infty$ gives $q_i^+\rightharpoonup q^+$. Since
$\sup_i\int x^4\dd q_i^+<\infty$ by \eqref{sc:induct}, we have
$W_2(q_i^+,q^+)\to0$. The same uniform integrability argument and
lower semicontinuity give compactness of
$\{q:\int e^{cx^2}\dd q\le C\}$ in $W_2$ for $c>0$.

Write $b=\sigma_q$ as in Lemma~\ref{selfmeasure} and
$g_b(x)=\int e^{-(x-y)^2/(2\eps)}\dd b(y)$. By its proof,
\begin{equation}
 q=g_b b,\qquad g_b\le1,\qquad
 b(I)^2\le e^{1/(2\eps)}q(I)\quad(\diam I\le1).
\end{equation}
Thus,
\begin{equation}
 b(\R)\le e^{1/(4\eps)}\sum_{j\in\mathbb Z}q([j,j+1))^{1/2}
 \lesssim_\eps\sum_{j\in\mathbb Z} e^{-cj^2}<\infty .
\end{equation}
In particular, $g_b(x)\to0$ as $|x|\to\infty$.

For the population target, $B_{q,p}$ is strictly increasing by
\eqref{rowcov} and tends to $+\infty$ on the right. Indeed, if
$\lambda_0$ is the conditional law at zero, then for $x>0$ and any $a$,
\begin{equation}
 B_{q,p}(x)\ge\frac{\eps}{x}\log\int e^{xy/\eps}\dd\lambda_0(y)
 \ge a+\frac{\eps}{x}\log\lambda_0([a,\infty)).
\end{equation}
The first inequality follows by convexity and the last logarithm is
finite by full support. Along a sequence $x\to+\infty$ with
$g_b'(x)\le0$,
\begin{align}
 x+hV_{q,p}(x)
 &=(1-h)x+h B_{q,p}(x)-h\eps\,g_b'(x)/g_b(x)\notag\\
 &\ge (1-h)x+h B_{q,p}(x)\longrightarrow+\infty .
\end{align}
Reflecting gives the other end. The update is onto and real analytic,
so every level set is countable. It therefore preserves full support
and absence of atoms, starting from $\gamma_1$.

\subsection{Rescaling and target quantiles}\label{sc:rescale}

Put $\tau=\sqrt\eps$. We first treat small $\tau$ and return to
the remaining values in Subsection~\ref{sc:endproof}. Dilation by
$1/\tau$ preserves the relative entropy and divides the quadratic
cost by $\eps$. Thus, the regularization in the new units is one.

\subsubsection{The two conditional means in rescaled positions}
Set
\begin{equation}
 P(y)=\tau p(\tau y),\qquad Y=X_P,\qquad X_{\mathrm G}=\tau^{-1}X_{\gamma_1}.
\end{equation}
We use $P$ also for the law of density $P$. For the two iterations put
\begin{equation}
 (q_j,\nu)=
 \begin{cases}
 ((\tau^{-1}\Id)_\# Q_j,P)&\text{for the population},\\
 ((\tau^{-1}\Id)_\#q_j^{N,M},(\tau^{-1}\Id)_\#p_M)&\text{for the particles},
 \end{cases}
 \qquad X_j=X_{q_j}.
\end{equation}
Write $\Phi_q$ for the distribution function of $q$ and $\Phi=\Phi_P$.
When $q=q_j$, suppressing the index $j$, put
\begin{equation}
 \mathsf C^\circ(x)=B_{q,P}(x),\qquad X=X_q .
\end{equation}
We reserve $\mathsf C$ for the conditional mean used in the iteration.
Thus, $q_{j+1}=T_\#q$ with
\begin{equation}\label{sc:rescaledT}\begin{aligned}
 \mathsf C(x)&=B_{q,\nu}(x),\qquad \mathsf S(x)=B_{q,q}(x),\qquad B(x)=x-\mathsf S(x),\\
 H(x)&=(1-h)x+h \mathsf C(x),\qquad T(x)=H(x)+hB(x).
\end{aligned}\end{equation}
Thus, $H$ is increasing and only the term $hB$ can change the
order of the inputs. We call the conditional law of the second
coordinate given the first coordinate $x$ the \emph{row} of the plan
at $x$. We use the version given by \eqref{gibbs}. In particular,
the point of evaluation $x$
need not belong to $\supp q$.

Write $b$ for the self factor, so that
\begin{equation}\label{sc:physical}
 q=g_b b,\qquad
 g_b(x)=\int e^{-(x-z)^2/2}\dd b(z),\qquad
 B(x)=\frac{\int(x-z)e^{-(x-z)^2/2}\dd b(z)}{g_b(x)} .
\end{equation}

\subsubsection{Estimates at the target quantiles}
The bounds on the curvature give
\begin{equation}
 \tfrac12|y-y_*|\le |U'(y)|\le 2|y-y_*| .
\end{equation}
For $y\ge y_*+1$ and every fixed $j\ge0$,
\begin{equation}\label{sc:mills}
 \int_y^\infty (z-y)^j p(z)\dd z\asymp_j\frac{p(y)}{U'(y)^{j+1}} .
\end{equation}
Indeed, putting $a=U'(y)\ge1/2$ and $u=a(z-y)$, we obtain
\begin{align}
 \int_{1/2}^1 u^je^{-u-u^2/a^2}\dd u
 &\le \frac{a^{j+1}}{p(y)}\int_y^\infty(z-y)^jp(z)\dd z\notag\\
 &=\int_0^\infty u^je^{U(y)-U(y+u/a)}\dd u
 \le\int_0^\infty u^je^{-u}\dd u .
\end{align}
Reflect for the other tail. The same calculation applies to $p^\alpha$
for fixed $\alpha>0$. Thus, as $s\downarrow0$, with $x=X_p(s)$,
\begin{equation}
 s\asymp \frac{p(x)}{|U'(x)|},\qquad
 \log(1/s)\asymp |U'(x)|^2,\qquad
 p(X_p(s))\asymp s\sqrt{\log(1/s)} .
\end{equation}
The same estimates hold for $\gamma_1$ and at rank $1-s$.
On compact subintervals of $(0,1)$ the densities at the respective
quantiles are bounded above and away from zero uniformly. Since
$Y'(s)=1/(\tau p(X_p(s)))$, we obtain
\begin{equation}\label{sc:gausslip}
             X_{\mathrm G}'(s)\asymp Y'(s),\qquad 0<s<1 .
\end{equation}

We take an integer $n$ and let
\begin{equation}\label{sc:scale}
                     K=\frac1{n\tau}.
\end{equation}
The deterministic argument excludes a sequence of first violations
with
\begin{equation}
 n\to\infty,\qquad K\to\infty,\qquad \tau=(nK)^{-1}\to0.
\end{equation}
All $o(1)$ terms below refer to this regime, allowing the target
and step to vary. This gives a common lower threshold on $n,K$.
We then fix $K$ within a factor two of that threshold and take
$n\asymp1/\tau$. For the probability estimates we always send
$\min(N,M)$ to infinity at fixed $\tau$.

\subsection{The empirical target and positions in the tails}\label{sc:sec:exterior}

Only the estimate \eqref{sc:exacttail} in this subsection will also
be used for the population. For samples, the approximation of
$\mathsf C$ by $\mathsf C^\circ$ is necessarily local. Indeed,
\begin{equation}
 \sup_x\mathsf C(x)\le\max\supp\nu,\qquad
 \lim_{x\to\infty}\mathsf C^\circ(x)=\infty .
\end{equation}
At large inputs we will instead exclude a return below a prescribed
level if enough mass lies above it. See \eqref{sc:barrierS}.

\subsubsection{Approximation on a fixed interval}
Fix $\tau$ small. The events below have probability tending to
one uniformly in $p$. First require
\begin{equation}
 \int e^{c\tau^2x^2}\dd q_0(x)+\int e^{c\tau^2y^2}\dd\nu(y)\le C.
\end{equation}
By \eqref{sc:induct}, this gives a common Gaussian moment bound at
every step. Put $R_\tau=\tau^{-10}$. On $[-R_\tau,R_\tau]$ require
\begin{equation}\label{sc:approxC}
          \|\mathsf C-\mathsf C^\circ\|_{C^1}\le e^{-1/\tau^{40}}
\end{equation}
for every current law satisfying the latter bound. Require also
\begin{equation}\label{sc:sample-tolerance}
 W_4(q_0,(\tau^{-1}\Id)_\#\gamma_1)+W_4(\nu,P)
 +\sup_{\tau^{10}\le s\le1-\tau^{10}}|X_0(s)-X_{\mathrm G}(s)|
 \le e^{-1/\tau^{40}} .
\end{equation}
Here, $q_0$ denotes the rescaled empirical input.

We give the details of the uniformity. For a sample of size $l$ from
a law $r$ in the original units write $r_l$ for its empirical law.
Choose $c>0$ with $\sup_r\int e^{2cx^2}\dd r\le C$. Then
\begin{equation}
 \PP\left(\int e^{cx^2}\dd r_l>2C\right)\le \frac1{Cl}.
\end{equation}
Round $[-A,A]$ to a finite grid of mesh $\delta$, sending the tails
to zero. Denote this map by $\pi$ and the size of its range by $d$.
Coupling the common mass on the grid identically gives
\begin{align}
 \E W_4^4(r_l,\pi_\#r_l)+W_4^4(r,\pi_\#r)
 &\le 2\delta^4+2\int_{|x|>A}|x|^4\dd r(x),\\
 \E W_4^4(\pi_\# r_l,\pi_\# r)
 &\le (2A)^4\sum_z\E|r_l(\pi^{-1}\{z\})-r(\pi^{-1}\{z\})|
 \le (2A)^4d/\sqrt l.
\end{align}
Consequently,
\begin{equation}
 \limsup_{l\to\infty}\sup_r\E W_4^4(r_l,r)
 \lesssim\delta^4+\sup_r\int_{|x|>A}|x|^4\dd r(x)
 \lesssim\delta^4+e^{-c'A^2}.
\end{equation}
Let $\delta\downarrow0$ and $A\uparrow\infty$. At fixed $\tau$
this convergence persists after rescaling. For
$\tau^{10}\le s\le1-\tau^{10}$ and $0<\eta<\tau^{10}/2$,
monotonicity gives
\begin{equation}
 X_{\mathrm G}(s-\eta)-\eta^{-1/4}\|X_0-X_{\mathrm G}\|_4
 \le X_0(s)\le
 X_{\mathrm G}(s+\eta)+\eta^{-1/4}\|X_0-X_{\mathrm G}\|_4 .
\end{equation}
This proves the quantile assertion by uniform continuity.
For \eqref{sc:approxC}, compactness of the moment classes and
Lemma~\ref{row} give, on these classes,
\begin{equation}
 \lim_{\delta\downarrow0}
 \sup_{q,\,\nu,\,P:\, W_4(\nu,P)\le\delta}
 \|B_{q,\nu}-B_{q,P}\|_{C^1([-R_\tau,R_\tau])}=0 .
\end{equation}
Thus, a single tolerance on $W_4(\nu,P)$ suffices along the orbit.

\subsubsection{The largest target observation}
Write $b_*$ for the largest rescaled target observation. Require
\begin{equation}
 b_*\ge \tau^{-30},\qquad c\sqrt{\log M}\le \tau b_*\le C\sqrt{\log M}.
\end{equation}
Fix a sufficiently small absolute $\xi>0$. For $P_+(z)=\int_z^\infty P$ require,
uniformly over $\tau z$ above a sufficiently large fixed constant and
$z\le(1-\xi)b_*$,
\begin{equation}\label{sc:sample-tail}
 \nu([z,\infty))\ge P_+(z)/2,\qquad
 \int (t-z)_+\dd\nu(t)\le C P_+(z)/\tau .
\end{equation}
Impose the same conditions after reflection. To verify them take $b_M$
with $P_+(b_M)=1/M$. By \eqref{sc:mills}, $\tau b_M\asymp\sqrt{\log M}$.
For $\tau z$ sufficiently large and $s\ge0$, convexity gives
\begin{equation}
 P_+(z+s)\le e^{-c\tau^2zs}P_+(z).
\end{equation}
In particular, $MP_+((1-\xi/2)b_M)\ge M^{c_\xi}$ and
$MP_+((1+\xi/4)b_M)\le M^{-c_\xi}$. Hence,
\begin{align}
 \PP(b_*<b_M/2)&\le e^{-MP_+(b_M/2)}\le e^{-M^{c_\xi}},\\
 \PP(b_*>(1+\xi/4)b_M)&\le MP_+((1+\xi/4)b_M)\le M^{-c_\xi}.
\end{align}
At fixed $\tau$, $b_M/2\ge\tau^{-30}$ for large $M$.
For $i=1,2$ and $W\sim P$,
\begin{equation}
 \E\big[(\tau(W-z)_+)^i\big]
 = i\tau^i\int_0^\infty s^{i-1}P_+(z+s)\dd s
 \le C_i(\tau z)^{-i}P_+(z).
\end{equation}
Take a grid up to $(1-\xi/2)b_M$ with spacing $(\tau b_M)^{-2}$
in the original units, including the endpoints. Chebyshev's inequality
for $\ind_{\{W\ge z\}}$ and $\tau(W-z)_+$ gives
\begin{equation}
 \PP\left(\text{some error exceeds }P_+(z)/4\right)
 \le C\sum_{z\text{ on grid}}\frac1{MP_+(z)}
 \le C(\tau b_M)^3M^{-c_\xi}.
\end{equation}
For adjacent grid points we use
\begin{equation}
 -(\log P_+)'(z)=\frac{P(z)}{P_+(z)}\lesssim \tau^2 b_M
\end{equation}
in this range by \eqref{sc:mills}. Their ratio is therefore at most
$\exp(C/(\tau b_M))=1+o(1)$. Both empirical quantities are nonincreasing in
$z$. Interpolation gives \eqref{sc:sample-tail}, since
$(1-\xi)b_*\le (1-\xi/2)b_M$ on the event for the maximum.

\subsubsection{A Gaussian tail bound for the self displacement}

Let $g_b,b$ be as in \eqref{sc:physical}. For any $q\in\mathcal P_2(\R)$, even without Gaussian moments, and every $t\ge0$,
\begin{equation}\label{sc:exacttail}
                 q\{x:|B(x)|\ge t\}\le C e^{-t^2}.
\end{equation}
We only use the representation \eqref{sc:physical}. In the self
row at $x$ we have
\begin{equation}
 \frac{g_b(x-t)}{g_b(x)}=\E[\exp(t(x-X')-t^2/2)\mid x]
                   \ge \exp(t B(x)-t^2/2).
\end{equation}
Let $E=\{B\ge t\}$. For every unit interval $I$ meeting $E$,
\begin{align}
 b(I)&\le e^{1/2}\inf_I g_b\le e^{(1-t^2)/2}\sup_{x\in I}g_b(x-t),\\
 q(I\cap E)&\le b(I)\sup_{I\cap E}g_b
 \le C e^{-t^2}\sup_{x\in I}g_b(x-t)^2 .
\end{align}
Write $I_j=[j,j+1)$ and $a_j=e^{-(|j|-2)_+^2/2}$. By the unit
interval bound and Young's inequality for sequences,
\begin{align}
 \sup_{x\in I_j}g_b(x-t)&\le\sum_l a_{j-\lfloor t\rfloor-l}b(I_l),\\
 q(E)&\le C e^{-t^2}\|a\|_{\ell^1}^2\sum_l b(I_l)^2
 \le C e^{-t^2}\sum_l q(I_l)=C e^{-t^2}.
\end{align}
Reflection gives the bound for $B\le-t$.

\subsubsection{Excluding a return from the tail}

Fix any sufficiently large absolute exponent $P_0$ and any positive fixed $H_0$. For
all sufficiently small $\tau$, on the indicated events we claim
\begin{equation}\label{sc:barrierS}
\begin{gathered}
 j\ge J_\tau =\lceil \tau^{-2}\rceil,\quad 1/2\le h\le1,\quad
 |A_0|\le H_0 \tau^{-3},\qquad q_j([A_0,\infty))\ge \tau^{P_0}
 \\ \Longrightarrow\qquad T_j(y)>A_0 \quad(y\ge R_\tau).
\end{gathered}
\end{equation}
The reflected assertion holds on the left. The level $A_0$ in the
conclusion is exactly the one at which we assume a lower bound on
the mass. This will be important when we apply the estimate to
successive iterates.

\subsubsection{A lower bound for the cross mean near the maximum}
We use $(1-h)^0=1$ also for $h=1$. We first relate the cross
mean to the largest target observation.
For $y\ge4b_*$, we claim that
\begin{equation}\label{sc:crossfar}
                          \mathsf C(y)\ge b_*- b_*^2/(32y).
\end{equation}
Indeed, $q_j((2b_*,\infty))<1/(2M)$ for large $M$ and small $\tau$. To verify this,
write $Z_i$ for the position at step $i$ of a uniformly chosen label. Iterating \eqref{sc:rescaledT} gives
\begin{equation}
 Z_j\le(1-h)^j Z_0+(1-(1-h)^j)(b_*+D_j),\qquad
 D_j=\sum_{i<j}\frac{h(1-h)^{j-1-i}}{1-(1-h)^j}B_i(Z_i).
\end{equation}
For $v\ge2$, Jensen's inequality and \eqref{sc:exacttail} yield
\begin{equation}
 \PP(D_j\ge v)\le v\E(D_j-v+1/v)_+
 \le Cv\int_{v-1/v}^\infty e^{-t^2}\dd t\le C e^{-v^2}.
\end{equation}
Take $H_*=C_*/\tau$ with $C_*$ large enough that
$\PP(Z_0>H_*t)\le C e^{-2t^2}$.
For $j\ge J_\tau$, we have $H_*(1-h)^j\le(1-h)/16$ since
$1-h\le1/2$. If $Z_0\le H_*t$ and $Z_j\ge b_*+t$, then
\begin{equation}
 (1-(1-h)^j)D_j\ge (1-h)^j b_*+(1-H_*(1-h)^j)t.
\end{equation}
Taking the union bound gives
\begin{equation}\label{sc:empOuter}
 q_j([b_*+t,\infty))\le C e^{-(1-H_*(1-h)^j)^2 t^2}\quad(t\ge4).
\end{equation}
This gives the assertion at $2b_*$ since $\log M\le C \tau^2 b_*^2$. The target
maximum has mass at least $1/M$, so the row at some $z\le2b_*$ puts mass at least
$1/(2M)$ there. Denote this row by $\lambda_z$ and put
\begin{equation}
 f(a)=\log\int e^{a(w-b_*)}\dd\lambda_z(w).
\end{equation}
We have $f(0)=0$ and $f(a)\ge-\log(2M)$. By \eqref{gibbs} and
convexity,
\begin{equation}
 \mathsf C(y)-b_*=f'(y-z)\ge \frac{f(y-z)}{y-z}
 \ge-\frac{\log(2M)}{y-2b_*}\ge-\frac{b_*^2}{32y},
\end{equation}
where we used $\log M\lesssim \tau^2 b_*^2$ and smallness of $\tau$.
This proves \eqref{sc:crossfar}.

\subsubsection{The comparison with the self mean}
First consider all $y\ge b_*/2$ for which \eqref{sc:crossfar}
holds, including any such $y<4b_*$.
Write $q=q_j$. Summing
$b(I)\le e^{1/4}q(I)^{1/2}$ over consecutive unit intervals and using
\eqref{sc:empOuter} gives
\begin{equation}
 b([b_*+t,\infty))\le C e^{-(1-H_*(1-h)^j)^2 t^2/2}\qquad (t\ge4).
\end{equation}
Put $t_0=y-A_0-b_*^2/(16y)$, $t=t_0+(1-h)y/4$, and $z_0=b_*+t$. Then $t_0\ge y/2$,
$(1-H_*(1-h)^j)t\ge t_0$, and $z_0-y\ge 3 b_*/4$ for small $\tau$. By the mass
assumption, the moment bound, and $b\ge q$,
\begin{equation}
 g_b(y)\ge \tfrac12 \tau^{P_0} e^{-(y-A_0)^2/2}.
\end{equation}
Indeed, the part above $y$ has mass less than $\tau^{P_0}/2$. We have
\begin{align}
 \mathsf S(y)-z_0
 &\le \frac{e^{-(z_0-y)^2/2}}{g_b(y)}
                \int_0^\infty b([z_0+s,\infty))\dd s \notag\\
 &\le \frac{C \tau^{-P_0}}y \exp\left(\frac{(y-A_0)^2-t_0^2-(z_0-y)^2}{2}\right)
 \le \frac{C \tau^{-P_0}}y e^{-c b_*^2}.
\end{align}
In the second inequality we used
\begin{equation}
  \int_0^\infty e^{-(1-H_*(1-h)^j)^2(t+s)^2/2}\dd s
  \le \frac{e^{-t_0^2/2}}{(1-H_*(1-h)^j)^2t}
  \lesssim y^{-1}e^{-t_0^2/2}.
\end{equation}
The last inequality in the estimate for $\mathsf S$ uses
$(y-A_0)^2-t_0^2\le b_*^2/6$. The factor $1/y$ matters when $h=1$,
as the positive term that remains in the next estimate also tends to
zero as $y\to\infty$. Substitution now gives
\begin{equation}
 T_j(y)-A_0\ge(1-h)(y-A_0-h y/4)
          +h\left(\frac{b_*^2}{32y}-\frac{C \tau^{-P_0}}y e^{-c b_*^2}\right)>0 .
\end{equation}

\subsubsection{The remaining positions in the right tail}
It remains to treat $R_\tau \le y\le4b_*$, under the assumption that $y<b_*/2$ or
\eqref{sc:crossfar} fails. For $z$ in the range of \eqref{sc:sample-tail}, let
$u=P_+(z)/4$. On any label event of probability $u$ the average position at step $j$
is at most
\begin{equation}\label{sc:sampleavg}
 z+C/\tau +C(1+(1-h)^j/\tau)\sqrt{\log(C/u)}=z+o(z)
               \qquad(z\gtrsim R_\tau).
\end{equation}
Indeed, given the label, draw $W_i$ from the cross row at $Z_i$
using independent randomness. Then $W_i$ has law $\nu$, and for any
label event $E$ of probability $u$,
\begin{equation}
 \frac1u\E[\ind_E\mathsf C_i(Z_i)]
 =\frac1u\E[\ind_E W_i]
 \le z+\frac1u\int (w-z)_+\dd\nu(w)
 \le z+C/\tau
\end{equation}
by \eqref{sc:sample-tail}. We may split a label by adjoining an
independent uniform random variable. By \eqref{sc:exacttail} and the
moment bound for the initial sample,
\begin{align}
 \E\big[\ind_E(|B_i(Z_i)|+\tau|Z_0|)\big]
 &\le 2\int_0^\infty\min(u,Ce^{-cr^2})\dd r
 \le Cu\sqrt{\log(C/u)},\\
 \frac{\E[\ind_E Z_j]}u
 &\le (1-h)^j\frac{\E[\ind_E Z_0]}u+
 \sum_{i<j}h(1-h)^{j-1-i}
 \frac{\E[\ind_E(\mathsf C_i(Z_i)+B_i(Z_i))]}u\notag\\
 &\le z+C/\tau+C(1+(1-h)^j/\tau)\sqrt{\log(C/u)}.
\end{align}
Since $\log(C/u)\lesssim1+\tau^2z^2$ by \eqref{sc:mills} and
$(1-h)^j/\tau\le 2^{-J_\tau}/\tau$, this proves \eqref{sc:sampleavg}.

Apply \eqref{sc:sampleavg} with $z=y/8$. We must have
$q_j((y/2,\infty))<P_+(z)/4$, since otherwise one could choose
an event of mass $P_+(z)/4$ with average at least $4z$.
Writing $\lambda_x$ for the empirical cross row,
\begin{align}
 \int_{x\le y/2}\lambda_x([z,\infty))\dd q_j(x)
 &\ge\nu([z,\infty))-q_j((y/2,\infty))\notag\\
 &>P_+(z)/4
\end{align}
by \eqref{sc:sample-tail}. Some row at $x\le y/2$ therefore gives
$[z,\infty)$ probability at least $P_+(z)/4$. Tilting it as in
\eqref{sc:crossfar} yields
\begin{equation}
 t=\mathsf C(y)\ge z-2\log(4/P_+(z))/y\ge y/9 .
\end{equation}
Suppose now that $T_j(y)\le A_0$. Then
\begin{equation}
 \mathsf S(y)-y\ge t-A_0+\frac{1-h}{h}(y-A_0)\ge t-A_0=:l\gtrsim y .
\end{equation}
By Jensen's inequality as in the proof of \eqref{sc:exacttail}, evaluated
at the signed shift $B(y)$, and since $b\ge q$,
\begin{equation}
 \tfrac12 e^{-(y+C/\tau)^2/2}
 \le g_b(y)\le e^{-B(y)^2/2}g_b(y-B(y))\le e^{-l^2/2}.
\end{equation}
Here, $q([-C/\tau,C/\tau])\ge1/2$ by the moment bound. Consequently,
$l\le y+C'/\tau$ and $t\le y+o(y)$. If $y<b_*/2$, this gives $t\le0.6 b_*$.
Otherwise failure of \eqref{sc:crossfar} gives $t\le(1-1/128)b_*$.
Take $\xi=1/1000$ in \eqref{sc:sample-tail}. Since $y\le4b_*$, we may
take $\zeta=1/1000$ and put $z=t+\zeta y\le(1-\xi)b_*$.

By $g_b(y)\le e^{-l^2/2}$,
\begin{equation}
 q([y-l/2,y+l/2])\le b([y-l/2,y+l/2])\le e^{-3l^2/8}.
\end{equation}
We use the stochastic monotonicity of the rows $\lambda_x$
and the exchange of outputs
\eqref{sc:swap}. As shown in Subsection~\ref{sc:short}, both
follow from \eqref{gibbs} alone, even for discrete $\nu$. Since
$q((-\infty,y])\ge1/2$, we have
\begin{align}
 \tfrac12\int w_-\dd\lambda_y(w)
 &\le\int_{x\le y}\int w_-\dd\lambda_x(w)\dd q(x)
 \le \int w_-\dd\nu(w)\lesssim 1/\tau,\\
 \lambda_y((-\infty,t+\zeta y/2])
 &\ge 1-\frac{\int w_+\dd\lambda_y(w)}{t+\zeta y/2}
 \ge 1-\frac{t+C/\tau}{t+\zeta y/2}\ge c_\zeta>0 .
\end{align}
Here, we used $\int w\dd\lambda_y(w)=t$ and $t\le y+o(y)$. For $x\le y-l/2$,
swapping outputs as in \eqref{sc:swap} gives
\begin{equation}
  c_\zeta\lambda_x([z,\infty))
  \le \lambda_x([z,\infty))\lambda_y((-\infty,t+\zeta y/2])
  \le e^{-l\zeta y/4}.
\end{equation}
By \eqref{sc:sample-tail}, subtracting the contributions from the
left and the middle interval gives
\begin{equation}
 q([y+l/2,\infty))\ge P_+(z)/2-C_\zeta e^{-c_\zeta y^2}\ge P_+(z)/4,
\end{equation}
as $l\gtrsim y$ and $P_+(z)\ge e^{-C \tau^2 y^2}$. But
\begin{equation}
 y+l/2-t=y-(t+A_0)/2\ge (1/2-o(1))y.
\end{equation}
An event of mass $P_+(z)/4$ chosen from the labels in $[y+l/2,\infty)$
would therefore have average at least $z+y/4$, contradicting
\eqref{sc:sampleavg}. This proves \eqref{sc:barrierS}.

\subsection{A coordinate on ranks from scalar quantization}\label{sc:quant}
We need a partition of the target into intervals of unequal mass.
Moreover, the left endpoint of an interval of ranks on which we
apply the estimate can be arbitrary. For this reason we construct
a family of partitions in which each cut varies continuously from
one cut of an optimal quantizer to the next.

For $0\le s<t\le1$ put
\begin{equation}
             \mean(s,t)=\frac{1}{t-s}\int_s^t Y(u)\dd u.
\end{equation}
We construct an increasing homeomorphism $g:[0,1]\to[0,n]$. For this coordinate write
\begin{equation}\label{sc:gdef}\begin{aligned}
 F(s)&=g^{-1}(\min(n,g(s)+1)),&
 F_-(s)&=g^{-1}(\max(0,g(s)-1)),\\
 A(s)&=\mean(s,F(s)),&
 A_-(s)&=\mean(F_-(s),s),\qquad 0<s<1.
\end{aligned}\end{equation}
Use the continuous extensions of $A$ at $0$ and $A_-$ at $1$. The functions $A,A_-$
increase. Denote by $s_j=g^{-1}(j)$ the integer cuts. We require
\begin{equation}\label{sc:balanced}
 A(s)+A_-(s)
 \begin{cases}
  = 2Y(s)& s_1\le s\le s_{n-1},\\
  \ge 2Y(s)& 0<s<s_1,\\
  \le 2Y(s)& s_{n-1}<s<1 .
 \end{cases}
\end{equation}

\subsubsection{The midpoint equations}
We use the original positions through the proof of
\eqref{sc:thirds}. The conditional mean and midpoint conditions for scalar quantization
are classical \cite[(14), (17)]{sc:Lloyd}. For a log-concave
density, see Trushkin~\cite{sc:Trushkin} for uniqueness of the
locally optimal quantizer with squared error and Kieffer~\cite{sc:Kieffer}
for strictly increasing, continuously differentiable convex functions
of the absolute error.
We need in addition to vary both endpoints of the interval on which
we minimize. We give the argument.

For real or infinite $a<b$ let $m(a,b)$ be the conditional mean of $p$
on $[a,b]$. Consider
\begin{equation}
 \min_{a=x_0\le x_1\le\cdots\le x_N=b}
 \sum_{j=1}^N\int_{x_{j-1}}^{x_j}
      |y-m(x_{j-1},x_j)|^2 p(y)\dd y .
\end{equation}
For a cell of ranks $(s,t)$ the contribution to the error is
\begin{equation}
 \int_s^t X_p^2-\frac{1}{t-s}\left(\int_s^t X_p\right)^2
 \ \in\ \left[0,\int_s^t X_p^2\right].
\end{equation}
It extends continuously by zero at $s=t$. Thus, the minimum is
attained on the compact simplex of ordered ranks. Splitting a
positive cell into two of masses $\alpha,\beta>0$ and means $m_1,m_2$
decreases the error by
\begin{equation}
 \alpha m_1^2+\beta m_2^2-
 \frac{(\alpha m_1+\beta m_2)^2}{\alpha+\beta}
 =\frac{\alpha\beta}{\alpha+\beta}(m_1-m_2)^2>0.
\end{equation}
Hence, no minimizing cell is empty. For $m_j=m(x_{j-1},x_j)$,
\begin{align}
 \int_{x_{j-1}}^{x_j}(y-m_j)p(y)\dd y&=0,\\
 0&=\partial_{x_j}\sum_i\int_{x_{i-1}}^{x_i}(y-m_i)^2p(y)\dd y\notag\\
  &=p(x_j)\big((x_j-m_j)^2-(x_j-m_{j+1})^2\big).
\end{align}
Since $m_j<x_j<m_{j+1}$, we obtain
\begin{equation}\label{sc:lloyd}
             2 x_j=m(x_{j-1},x_j)+m(x_j,x_{j+1}),
       \qquad x_0=a,\quad x_N=b .
\end{equation}

The function $m$ is strictly increasing in each endpoint. If $Z$ has
law $p$ conditioned on $[a,b]$, then
\begin{equation}
 \left.\frac{\dd}{\dd t}\right|_{t=0}m(a+t,b+t)
 =1-\Cov(Z,U'(Z))<1.
\end{equation}
Indeed, translating the integration variable puts the derivative on the
density, with Gaussian decay justifying differentiation at infinite
endpoints. The covariance is positive since $U'$ is strictly increasing.
Consequently, $m(a+t,b+t)<m(a,b)+t$ for $t>0$.

For $N=1$, there are no interior cuts. For $N\ge2$, consider two
solutions to \eqref{sc:lloyd} with the same number of intervals. Write
the two sets of cuts as $x_j,\tilde x_j$ and suppose $x_0\le\tilde x_0$,
$x_N\le\tilde x_N$. If $d=\max_{1\le j<N}(x_j-\tilde x_j)>0$ is attained
at $i$, then
\begin{align}
 2x_i
 &\le m(\tilde x_{i-1}+d,\tilde x_i+d)
     +m(\tilde x_i+d,\tilde x_{i+1}+d)\notag\\
 &< 2\tilde x_i+2d=2x_i.
\end{align}
Hence, $x_j\le\tilde x_j$ for every $j$. Equality at an interior
cut forces equality at its neighbors by \eqref{sc:lloyd}, and
therefore at every cut. This gives uniqueness for fixed endpoints.
To bound the change of the cuts from above, suppose that
$\tilde x_0\le x_0+t$ and $\tilde x_N\le x_N+t$ for some $t>0$.
If $d=\max_{1\le j<N}(\tilde x_j-x_j)>t$, the same argument with
the roles of $x,\tilde x$ interchanged gives a contradiction.
In particular, if $a$ is finite and $0<t<b-a$, then
\begin{equation}
 0<x_j(a+t,b)-x_j(a,b)\le t\qquad(1\le j<N).
\end{equation}
If $b$ is finite, the same inequalities hold for
$x_j(a,b+t)-x_j(a,b)$ and $t>0$. In either assertion the endpoint
held fixed may be infinite.

We record the continuity argument also for use with varying targets.
Let $p_i$ be positive densities with $W_2(p_i,p)\to0$, and let
$a_i\to a$, $b_i\to b$, allowing infinite limits with $a<b$.
For intervals $I_i$ whose endpoints tend to those of $I$ in rank,
\begin{equation}
 \|\ind_{I_i}X_{p_i}-\ind_I X_p\|_2
 \le W_2(p_i,p)+\left(\int_{I_i\triangle I}X_p^2\right)^{1/2}\to0.
\end{equation}
Thus, the cell errors converge by the formula above, including at
an empty limiting cell. Write $D_i,D$ for the total errors as
functions of the cut ranks. If minimizing ranks $\mathbf r_i$ tend
along a subsequence to $\mathbf r$, then for any competing ranks
$\mathbf t$ on the limiting interval set
\begin{equation}
 t_{i,j}=\max\{\Phi_{p_i}(a_i),\min\{t_j,\Phi_{p_i}(b_i)\}\}
 \qquad(1\le j<N).
\end{equation}
Since $\mathbf t_i\to\mathbf t$,
\begin{equation}
 D(\mathbf r)=\lim_iD_i(\mathbf r_i)
 \le\lim_iD_i(\mathbf t_i)=D(\mathbf t).
\end{equation}
Uniqueness identifies every subsequential limit. The interior cut
positions converge as well, since their limiting ranks lie in $(0,1)$.

\subsubsection{Varying the two exterior cuts}
We take the optimal $n$-cell partition of the entire line with cuts
\begin{equation}
           -\infty=z_0<z_1<\cdots<z_{n-1}<z_n=\infty.
\end{equation}
Take $n\ge3$. For $a<z_1$ and $b\ge z_{n-1}$ let $x_0=a,\ldots,x_{n-1}=b$
be the optimal partition into $n-1$ cells on $[a,b]$. Form the two residuals
\begin{equation}
       \mathcal R_1(a,b)=m(-\infty,a)+m(a,x_1)-2a,\qquad
       \mathcal R_2(a,b)=m(x_{n-2},b)+m(b,\infty)-2b .
\end{equation}
The first residual is strictly
increasing in $b$ and the second strictly increasing in $a$. On
the other hand, increasing $a$ by $t>0$ moves $x_1$ by at most $t$.
The translation inequality gives
\begin{align}
 \mathcal R_1(a+t,b)-\mathcal R_1(a,b)
 &\le m(-\infty,a+t)-m(-\infty,a)\notag\\
 &\quad +m(a+t,x_1+t)-m(a,x_1)-2t<0 .
\end{align}
Similarly, $\mathcal R_2$ strictly decreases with $b$. By uniqueness on the
two truncations of the original partition and \eqref{sc:mills},
for $a<z_1$ finite we have
\begin{align}
 \lim_{b\to\infty} \mathcal R_1(a,b)&=\mathcal R_1(a,\infty)>\mathcal R_1(z_1,\infty)=0,\\
 \mathcal R_2(a,z_{n-1})&>\mathcal R_2(-\infty,z_{n-1})=0,\qquad
 \lim_{b\to\infty}\mathcal R_2(a,b)=-\infty .
\end{align}
Indeed, $x_{n-2}$ has a finite limit and
$m(b,\infty)-b=O(1/U'(b))$. We may therefore set
\begin{equation}
 b(a)=\min\{b\ge z_{n-1}: \mathcal R_1(a,b)\ge0,\ \mathcal R_2(a,b)\le0\}.
\end{equation}
At this minimum at least one inequality is an equality, which
increasing $a$ strictly violates. Thus, $b(a)$ increases strictly.
For $b>b(a)$, both inequalities are strict, whereas for $b<b(a)$
at least one fails strictly. Bracketing $b(a)$ by such points
proves continuity.

For every fixed $b>z_{n-1}$,
\begin{align}
 \lim_{a\to-\infty}\mathcal R_1(a,b)&=+\infty,\qquad
 \lim_{a\to-\infty}\mathcal R_2(a,b)=\mathcal R_2(-\infty,b)<0,\\
 \lim_{a\uparrow z_1} \mathcal R_1(a,b)&=\mathcal R_1(z_1,b)<0 .
\end{align}
Here, we used the left tail analogue of \eqref{sc:mills} and the
finite limit of $x_1$ as $a\to-\infty$. It follows that
\begin{equation}
 \lim_{a\to-\infty} b(a)=z_{n-1},\qquad
 \lim_{a\uparrow z_1} b(a)=+\infty .
\end{equation}
Consequently, $x_j(a,b(a))$ increases continuously from $z_j$ to
$z_{j+1}$. Put $\theta=\Phi_p(a)/\Phi_p(z_1)$ and set
\begin{equation}
             g(\Phi_p(x_j))=j+\theta,\qquad 0\le j\le n-1 .
\end{equation}
The endpoint limits give $s_j=\Phi_p(z_j)$. At each interior moving cut the midpoint
condition \eqref{sc:lloyd} gives the first line of \eqref{sc:balanced}, and
$\mathcal R_1\ge0$, $\mathcal R_2\le0$ give the other two. Rescaling positions preserves these
relations.

For fixed $b>z_{n-1}$ the corresponding $a$ is the greatest
admissible first endpoint, since one residual vanishes. Under reflection
\begin{equation}
 (a,b)\mapsto(-b,-a),\qquad
 (\mathcal R_1,\mathcal R_2)\mapsto(-\mathcal R_2,-\mathcal R_1).
\end{equation}
Thus, the reflected moving cuts occur in reverse order. We may take
\begin{equation}
 g^{\rm ref}(s)=n-g(1-s).
\end{equation}
Indeed, replacing $j+\theta$ by $j+\varphi(\theta)$ with the same
increasing homeomorphism of $[0,1]$ in each cell leaves the two
neighboring cuts in \eqref{sc:gdef} unchanged.

\subsubsection{Size of the cells}
We shall use
\begin{equation}\label{sc:thirds}
       \int_{z_{j-1}}^{z_j}p(y)^{1/3}\dd y\asymp \frac1n,
                    \qquad 1\le j\le n .
\end{equation}
For background on the one-third power, see the formal calculation in
\cite[(24)--(28)]{sc:Lloyd}. For the mass of the cell containing a fixed point, see the arXiv version of
\cite[Corollary 5.1, (5.20)]{sc:GLP} with exponent two and dimension one. We give a
proof uniform also over the cells escaping to infinity and over the allowed targets.

Let $D_n$ be the minimum quadratic error on the line. Using two
terminal cells outside $[-A,A]$ and $n-2$ equal intervals inside it gives
\begin{equation}
 D_n\le\frac{4A^2}{(n-2)^2}+\int_{|y|>A}y^2p(y)\dd y
 \le\frac{4A^2}{(n-2)^2}+Ce^{-cA^2}.
\end{equation}
Conversely, if a cell contains an interval $J\subset[-A,A]$, its contribution is
at least
\begin{equation}
 \inf_{[-A,A]}p\ \min_{z\in\R}\int_J(y-z)^2\dd y\ge c_A|J|^3 .
\end{equation}
Thus, the two finite cuts adjacent to the tails escape to the respective
infinities. The lengths of finite cells meeting a fixed compact interval
tend uniformly to zero, by applying the last bound on a slightly
larger compact interval.

Write $\delta_j=z_j-z_{j-1}$ for finite lengths. On the right of the mode the mean of
a finite cell lies at or to the left of its midpoint. Consequently, the midpoint
equation gives $\delta_j\le\delta_{j+1}$ for consecutive such cells. For $Z=z_{n-1}$,
it gives
\begin{equation}
 \tfrac12\delta_{n-1}\le Z-m(z_{n-2},Z)
   =m(Z,\infty)-Z\asymp 1/U'(Z),\qquad
 Z-m(z_{n-2},Z)\le \delta_{n-1}.
\end{equation}
Here, we used \eqref{sc:mills}. Reflecting this argument gives
\begin{equation}\label{sc:cellosc}
       (1+\sup_{[z_{j-1},z_j]}|U'|)\delta_j\lesssim1
                   \qquad(2\le j\le n-1).
\end{equation}
The density varies by at most a fixed factor within each finite cell. Thus, both
mean-to-endpoint distances are comparable to the length, and consecutive finite
lengths are comparable.

At a cut $x$ with adjacent finite lengths $\delta_-,\delta_+$ put $a=U'(x)$. On
either interval Taylor's formula and \eqref{sc:cellosc} give, for $0\le t\le
\delta_\pm$,
\begin{equation}
           \frac{p(x\pm t)}{p(x)}=1\mp at+O((1+a^2)t^2).
\end{equation}
Integrating with weights one and $t$ and dividing gives
\begin{align}
 m(x,x+\delta_+)-x&=\tfrac12\delta_+-\tfrac1{12}a\delta_+^2
                              +O((1+a^2)\delta_+^3),\\
 x-m(x-\delta_-,x)&=\tfrac12\delta_-+\tfrac1{12}a\delta_-^2
                              +O((1+a^2)\delta_-^3).
\end{align}
The denominators after division by the respective lengths are bounded below by \eqref{sc:cellosc}. Equating these expressions yields
\begin{equation}
 \delta_+-\delta_-=\tfrac16 a(\delta_+^2+\delta_-^2)
                      +O((1+a^2)(\delta_+^3+\delta_-^3)).
\end{equation}
In particular, $|\delta_+-\delta_-|\lesssim (1+|a|)\delta_-^2$. If $I_\pm$ are
the two
integrals in \eqref{sc:thirds}, expansion of $p^{1/3}$ in the same way gives
\begin{align}
 \log(I_+/I_-)
  &=\log(\delta_+/\delta_-)-\tfrac16a(\delta_++\delta_-)
                          +O((1+a^2)\delta_-^2)\notag\\
  &=O((1+a^2)\delta_-^2).
\end{align}
For the last equality use comparability of the two lengths to write
\begin{align}
 \log(\delta_+/\delta_-)
 &=\frac{\delta_+-\delta_-}{\delta_-}
   +O\left(\frac{(\delta_+-\delta_-)^2}{\delta_-^2}\right)\notag\\
 &=\frac a6\left(\frac{\delta_+^2}{\delta_-}+\delta_-\right)
       +O((1+a^2)\delta_-^2)\notag\\
 &=\frac a6(\delta_++\delta_-)+O((1+a^2)\delta_-^2).
\end{align}

\subsubsection{Summation of the errors up to the terminal cells}
For $|a|\le1$, the cuts lie in a fixed compact interval about the
mode. Hence,
\begin{equation}
 \sum_{|a|\le1}(1+a^2)\delta_-^2
 \le 2\max_{|a|\le1}\delta_-\sum_{|a|\le1}\delta_-\lesssim1.
\end{equation}
Suppose $a=U'(x)\ge1$. For $0\le t\le\delta_+/2$,
\begin{equation}
 p(x+t)-p(x+\delta_+-t)
 =\int_{x+t}^{x+\delta_+-t}U'(y)p(y)\dd y
 \gtrsim a p(x)(\delta_+-2t)
\end{equation}
by \eqref{sc:cellosc}. Pairing points equidistant from the midpoint gives
\begin{align}
 x+\tfrac12\delta_+-m(x,x+\delta_+)
 &=\frac{\int_0^{\delta_+/2}(\delta_+/2-t)
    (p(x+t)-p(x+\delta_+-t))\dd t}{\int_x^{x+\delta_+}p(y)\dd y}\notag\\
 &\gtrsim a\delta_+^2.
\end{align}
For large $n$ the density decreases also on the left cell. Thus,
\begin{equation}
 \tfrac12\delta_-\le x-m(x-\delta_-,x)
 =m(x,x+\delta_+)-x\le\tfrac12\delta_+-ca\delta_+^2 .
\end{equation}
Since $a\le U'(Z)$, summation gives
\begin{equation}
 \sum_{a\ge1}(1+a^2)\delta_-^2
       \lesssim U'(Z)\sum_{a\ge1}(\delta_+-\delta_-)
       \le U'(Z)\delta_{n-1}\lesssim1 .
\end{equation}
Reflect for $a\le-1$. At the last cut,
\begin{equation}
 \int_Z^\infty p^{1/3}\asymp p(Z)^{1/3}/U'(Z)
       \asymp \int_{z_{n-2}}^Z p^{1/3}
\end{equation}
by \eqref{sc:mills}, and similarly at the first cut. Consequently,
writing $I_j=\int_{z_{j-1}}^{z_j}p^{1/3}$, we have
\begin{equation}
 \max_{i,j}|\log(I_i/I_j)|
 \le\sum_{j=1}^{n-1}|\log(I_{j+1}/I_j)|\lesssim1,\qquad
 nI_i\asymp\sum_{j=1}^n I_j=\int_\R p^{1/3}\asymp1 .
\end{equation}
This proves \eqref{sc:thirds}. In particular,
\begin{equation}\label{sc:endorders}
 U'(Z)\asymp \sqrt{\log n},\qquad
 p(Z)\asymp (\log n)^{3/2}/n^3,\qquad
 1-s_{n-1}\asymp (\log n)/n^3 ,
\end{equation}
since $p(Z)^{1/3}\asymp U'(Z)/n$ and $-\log p(Z)\asymp U'(Z)^2$ for large $Z$. The reflected estimates hold at $z_1$.

\subsubsection{Local length and mass}
Return to rescaled positions. Write
\begin{equation}\label{sc:LM}\begin{aligned}
 Y_{\cl}(s)&=Y\big(\max(s_1,\min(s,s_{n-1}))\big),&
 \wh P(s)&=P(Y_{\cl}(s)),\\
 L(s)&=K\big(\wh P(s)/\tau \big)^{-1/3},&
 \mu(s)&=\wh P(s)L(s)=n^{-1}\big(\wh P(s)/\tau \big)^{2/3}.
\end{aligned}\end{equation}
Thus, $\mu(s)L(s)^2=K^2/n$, $L(s)\gtrsim K$, and $\mu(s)\lesssim n^{-1}$.
We call $[s_{j-1},s_j]$ an ordinary cell to distinguish it from
$[s,F(s)]$. The first and last ordinary cells are the terminal cells.

Let $2\le j\le n-1$ and $s_{j-1}\le s\le s_j$. By
\eqref{sc:cellosc} and \eqref{sc:thirds}, with $p_s=p(\tau Y_{\cl}(s))$,
\begin{align}
 n^{-1}&\asymp\int_{z_{j-1}}^{z_j}p(y)^{1/3}\dd y
         \asymp p_s^{1/3}(z_j-z_{j-1}),\\
 Y(s_j)-Y(s_{j-1})&=\frac{z_j-z_{j-1}}{\tau}
       \asymp\frac{p_s^{-1/3}}{n\tau}=L(s),\\
 s_j-s_{j-1}&=\int_{z_{j-1}}^{z_j}p(y)\dd y
       \asymp p_s(z_j-z_{j-1})\asymp\frac{p_s^{2/3}}n=\mu(s).
\end{align}

In the last cell we measure distance from the finite endpoint
$Y(s_{n-1})=Z/\tau$. By \eqref{sc:mills} and \eqref{sc:endorders},
\begin{align}
 L(1)&=\frac{p(Z)^{-1/3}}{n\tau}\asymp\frac1{\tau U'(Z)},\\
 1-s_{n-1}&\asymp\frac{p(Z)}{U'(Z)}
       \asymp\tau p(Z)L(1)=\mu(1).
\end{align}
For every fixed $r\ge1$,
\begin{align}
 \frac1{1-s_{n-1}}\int_{s_{n-1}}^1 |Y(t)-Y(s_{n-1})|^r\dd t
 &=\frac{\int_Z^\infty(y-Z)^rp(y)\dd y}{\tau^r\int_Z^\infty p(y)\dd y}\notag\\
 &\asymp_r \frac1{(\tau U'(Z))^r}\asymp_r L(1)^r .
\end{align}
In particular, $A(s_{n-1})-Y(s_{n-1})\asymp L(1)$. Reflection gives
the estimates in the first cell. Consecutive cells have comparable
length and mass scales, as is seen by evaluating $L,\mu$ at their
common cut.

We next prove
\begin{equation}\label{sc:localder}\begin{aligned}
 \tau L(s)&\lesssim (\log n)^{-1/2},\qquad
       \tau |U'(\tau Y_{\cl}(s))|\lesssim L(s)^{-1},\\
 \Lip(\mu)&\lesssim1,\qquad
 L(0),L(1)\asymp K n/\sqrt{\log n}.
\end{aligned}\end{equation}
Since the minimum of $p$ on $[z_1,Z]$ is attained at an endpoint,
\begin{align}
 \tau L(s)&\le \tau\max\{L(0),L(1)\}
   \asymp (\log n)^{-1/2},\\
 \tau L(s)|U'(\tau Y_{\cl}(s))|
 &\le \tau L(s)\max\{|U'(z_1)|,U'(Z)\}\lesssim1 .
\end{align}
Here, we used \eqref{sc:endorders} at both ends. On $(s_1,s_{n-1})$,
\begin{equation}
 \mu'(s)=-\tfrac23\tau U'(\tau Y(s))L(s),\qquad
 Y_{\cl}'(s)=\frac{L(s)}{\mu(s)} .
\end{equation}
Both derivatives vanish in the terminal cells. This proves
\eqref{sc:localder}. If $|t-s|\le\delta\mu(s)$ for $\delta$ sufficiently
small, then, uniformly for $u$ between $s$ and $t$,
\begin{align}
 \frac{\mu(u)}{\mu(s)}&=1+O(\delta),\qquad
 \frac{L(u)}{L(s)}=\left(\frac{\mu(s)}{\mu(u)}\right)^{1/2}=1+O(\delta),\\
 |Y_{\cl}(t)-Y_{\cl}(s)|&\le |t-s|\sup_u\frac{L(u)}{\mu(u)}
                   \lesssim\delta L(s).
\end{align}

For $R\ge1$ fixed and $|z-Y_{\cl}(s)|\le R L(s)$ we claim
\begin{align}
 P(z)&\asymp_R \wh P(s),&
 \tau |U'(\tau z)|&\lesssim_R 1/L(s),&
 \tau |z|&\lesssim_R\sqrt{\log(2+L(s))}.\label{sc:localp}
\end{align}
More generally at such $z$ and any real $t$,
\begin{equation}\label{sc:logp}
 \big|\log(P(z+t)/P(z))\big|\lesssim_R |t|/L(s)+\tau^2 t^2 .
\end{equation}
Indeed, by \eqref{sc:localder},
\begin{align}
 \tau |U'(\tau z)|&\le \tau |U'(\tau Y_{\cl}(s))|+2R\tau^2 L(s)
       \lesssim_R L(s)^{-1},\\
 |\log P(z+t)-\log P(z)|&\le \tau|U'(\tau z)|\,|t|+\tau^2t^2 .
\end{align}
Taking $z+t=Y_{\cl}(s)$ gives $P(z)\asymp_R \wh P(s)$.
By the quadratic bounds on $U$ and $p_s=(K/L(s))^3$,
\begin{equation}
 \tau^2 z^2\lesssim 1+|\log p(\tau z)|
 \lesssim_R 1+|\log p_s|\lesssim\log(2+L(s)).
\end{equation}
This proves \eqref{sc:localp} and \eqref{sc:logp} with $K\ge1$.

For each sufficiently small fixed $\alpha>0$, call $s$ interior at level $\alpha$ if
\begin{equation}\label{sc:interior}
           \min(s,1-s)\ge\alpha\mu(s).
\end{equation}
These ranks form $[\alpha\mu(0),1-\alpha\mu(1)]$ and satisfy
\begin{equation}\label{sc:level}
 |Y(s)-Y_{\cl}(s)|\lesssim_\alpha L(s),\qquad
  P(Y(s))\asymp_\alpha \wh P(s) .
\end{equation}
Indeed, $s-\alpha\mu(s)$ increases and $1-s-\alpha\mu(s)$ decreases,
with zeros in the terminal cells. In the upper terminal cell,
for $1-s\ge\alpha\mu(1)$, the case $r=1$ above gives
\begin{equation}
 0\le Y(s)-Y_{\cl}(s)\le
 \frac{\int_{s_{n-1}}^1(Y(t)-Z/\tau)\dd t}{1-s}
 \lesssim_\alpha L(1).
\end{equation}
Reflection and \eqref{sc:localp} prove \eqref{sc:level}.

\subsubsection{Intervals of length one in the rank coordinate}
For $s\le s_{n-1}$, the following hold, with infinite distances allowed.
\begin{equation}\label{sc:moving}\begin{aligned}
 F(s)-s&\asymp\mu(s),\qquad
 |A(s)-Y_{\cl}(s)|\lesssim L(s),\\
 A(s)-Y(s)&\gtrsim L(s),\qquad Y(F(s))-A(s)\gtrsim L(s).
\end{aligned}\end{equation}
We set $Y(0)=-\infty$, $Y(1)=+\infty$. Since $[s,F(s)]$
meets at most two ordinary cells in positive mass, $F(s)-s\lesssim\mu(s)$.
Suppose the reverse bound fails along a sequence. There must be an
ordinary cut $s_j$ between the two endpoints. Put $z=Y(s_j)$.
For every fixed $0<\delta<1$, \eqref{sc:localp} gives
\begin{equation}
 \min_\pm\left|\int_z^{z\pm\delta L(s)}P(y)\dd y\right|
 \gtrsim\delta\mu(s).
\end{equation}
Consequently,
\begin{equation}
 F(s)-s=o(\mu(s))\quad\Longrightarrow\quad
 |Y(s)-z|+|Y(F(s))-z|+|A(s)-z|=o(L(s)).
\end{equation}
We choose the neighboring interval of $g$-length one on the right if
$g(s)\le n-2$, and on the left otherwise. Let $a$ be the common
endpoint in target positions, $J$ the neighboring interval in those
positions, and $\bar y_J$ its mean. By \eqref{sc:balanced},
\begin{equation}
 |\bar y_J-a|=|a-A(s)|=o(L(s)).
\end{equation}
But the union contains an ordinary cell of comparable mass. By
the cell bounds and monotonicity of the density in the terminal
cells,
\begin{equation}
 P(J)\gtrsim\mu(s),\qquad
 D:=\sup_J P\lesssim\mu(s)/L(s).
\end{equation}
Integrating the conditional tail of the distance to $a$ now gives
\begin{equation}
 |\bar y_J-a|
 =\int_0^\infty\frac{P(J\cap\{y:|y-a|>t\})}{P(J)}\dd t
 \ge\int_0^\infty\left(1-\frac{Dt}{P(J)}\right)_+\dd t
 =\frac{P(J)}{2D}\gtrsim L(s),
\end{equation}
a contradiction.

The upper bound on $F(s)-s$ and both lower bounds on the distances
to the mean follow from the same cell estimates. To bound the mean
itself, let $J$ be the union of a fixed number of consecutive cells
containing $s$. With $f=Y-Y_{\cl}(s)$, the preceding moment bounds give
\begin{equation}
 \int_J |f|^2\lesssim \mu(s)L(s)^2.
\end{equation}
This proves the bound on $A(s)$ by Cauchy--Schwarz. More generally,
let $I,I'\subset J$ be intervals of lengths comparable to $\mu(s)$
whose endpoints differ by at most $\delta\mu(s)$. Enlarging $J$ by
one neighboring cell on either side if necessary, we obtain
\begin{align}\label{sc:changes-of-mean}
 \left|\frac{\int_I Y}{|I|}-\frac{\int_{I'}Y}{|I'|}\right|
 &\le\frac1{|I|}\int_{I\triangle I'}|f|
      +\frac{\big||I|-|I'|\big|}{|I||I'|}\int_{I'}|f|\notag\\
 &\lesssim (\sqrt\delta+\delta)L(s).
\end{align}
At ranks satisfying \eqref{sc:interior}, \eqref{sc:moving} also gives
\begin{equation}\label{sc:levelmeans}
 A(s)-Y(s)\asymp_\alpha L(s),\qquad
 Y(s)-A_-(s)\asymp_\alpha L(s).
\end{equation}
Indeed, if a rank interval is shortened by the end of the domain, its mass is
still at least $\alpha\mu(s)$.

\subsubsection{Sensitivity to small changes of rank}
We record a modulus for $F$ and $F_-$. There exist constants $D<\infty$ and $\beta>0$ such that, for all sufficiently small $\delta$,
\begin{equation}\label{sc:modulus}
 |t-s|\le\delta\mu(s)
  \quad\Longrightarrow\quad
 |F(t)-F(s)|+|F_-(t)-F_-(s)|\le C L(s)^D\mu(s)\delta^\beta .
\end{equation}
We shall use this for exponentially small errors and at the extreme ranks for
sufficiently high powers of $1/L(s)$. We prove this for $F$, as reflection then gives
the other case. Take $s<t\le s_{n-1}$. For $F(s)\le w<F(t)$,
\begin{equation}
 \partial_w\mean(s,w)=\frac{Y(w)-\mean(s,w)}{w-s}
                   \gtrsim L(s)/\mu(s).
\end{equation}
Indeed, $[s,w]$ is contained in a bounded number of consecutive ordinary cells with
maximum density $C\mu(s)/L(s)$. The inequality follows by the mean distance estimate.
Hence,
\begin{equation}\label{sc:Amod}
    F(t)-F(s)\lesssim\frac{\mu(s)}{L(s)}\big(A(t)-A(s)\big)
\end{equation}
by monotonicity in the lower endpoint and continuity at the upper endpoint.
For $s\ge s_1$, the difference in parentheses
is at most $2(Y(t)-Y(s))\lesssim\delta L(s)$ by \eqref{sc:balanced}. Beyond $s_{n-1}$
the function $F$ is constant.

It remains to consider $0\le s<t\le s_1$. Use unscaled positions for a moment, with
$a=X_p(s)$ and $w_1(a)$ the first cut in the optimal $n$-cell partition of
$[a,\infty)$. For $0<s<s_1$, the construction gives
\begin{equation}\label{sc:endpointmax}
 \tau A(s)=\max\big(2a-m(-\infty,a),\,m(a,w_1(a))\big).
\end{equation}
Indeed, let $b_0$ be the last finite cut of the optimal partition of
$[a,\infty)$. By \eqref{sc:lloyd}, $\mathcal R_2(a,b_0)=0$.
At $b=b(a)$, we have
\begin{align}
 \mathcal R_2(a,b)\le0&\ \Longrightarrow\ b\ge b_0
 \ \Longrightarrow\ m(a,x_1(a,b))\ge m(a,w_1(a)),\\
 \mathcal R_1(a,b)\ge0&\ \Longrightarrow\
 m(a,x_1(a,b))\ge 2a-m(-\infty,a).
\end{align}
One residual vanishes, giving equality in the corresponding line.
Both terms in the maximum are Lipschitz in $a$ with constant two
by the translation comparison.

We check the endpoint estimate
\begin{equation}\label{sc:endmod}
               \tau (A(s)-A(0))\le C n^6\sqrt s,\qquad 0<s\le s_1.
\end{equation}
For $s\gtrsim s_1$, \eqref{sc:moving} and \eqref{sc:endorders} give
\begin{equation}
 \tau(A(s)-A(0))\lesssim \tau L(0)
 \lesssim(\log n)^{-1/2}\lesssim n^6\sqrt s .
\end{equation}
Suppose $s<s_1/2$ and write $w_i(a)$ for the finite cuts of the
truncated partition. At every cut except the first, the translation
comparison in the proof of uniqueness excludes a positive maximum
of $w_i(a)-z_i$. Thus,
\begin{equation}
 0<\Delta:=\max_{1\le i<n}(w_i(a)-z_i)
 =w_1(a)-z_1\le x_1(a,b(a))-z_1\le z_2-z_1 .
\end{equation}
Put $m_0=m(-\infty,z_1+\Delta)$. By the conditional form of Jensen's inequality,
$|m_0|^2 s_1\le\int y^2 p(y)\dd y$. Hence,
\begin{align}
 0\le m(a,z_1+\Delta)-m_0
 &\le\frac{\int_{-\infty}^a|y|p(y)\dd y+s|m_0|}{s_1-s}\notag\\
 &\lesssim\frac{\sqrt s+s/\sqrt{s_1}}{s_1}
 \lesssim n^3\sqrt s.
\end{align}

For $0\le t\le\Delta$ let $Z,Z'$ be independent with law $p$
conditioned on $[z_1+t,z_2+t]$. Put $d=z_2-z_1$.
By \eqref{sc:thirds}, $d\gtrsim1/n$. By \eqref{sc:cellosc},
$d\sup_{[z_1,z_2+\Delta]}|U'|\lesssim1$, so the conditional
density is bounded below by $c/d$. Therefore,
\begin{align}
 \Var(Z)&\ge\frac{c}{d}\inf_b\int_0^d(y-b)^2\dd y
 \gtrsim d^2\gtrsim n^{-2},\\
 \Cov(Z,U'(Z))&=\tfrac12\E[(Z-Z')(U'(Z)-U'(Z'))]
 \ge\tfrac12\Var(Z).
\end{align}
The derivative of $m(z_1+t,z_2+t)$ is at most $1-c/n^2$.
Subtracting the first midpoint equations and using $w_2(a)\le z_2+\Delta$,
\begin{align}
 2\Delta&\le m(a,z_1+\Delta)-m(-\infty,z_1)\notag\\
 &\qquad +m(z_1+\Delta,z_2+\Delta)-m(z_1,z_2)\notag\\
 &\le Cn^3\sqrt s+\Delta+(1-c/n^2)\Delta .
\end{align}
This bounds the excess of the second term in \eqref{sc:endpointmax}
over $\tau A(0)$ by $Cn^5\sqrt s$. If the first term exceeds
$\tau A(0)=m(-\infty,z_1)$, then $a<z_1$ and \eqref{sc:mills} give
\begin{align}
 z_1-a
 &< z_1-m(-\infty,z_1)+a-m(-\infty,a)\notag\\
 &\lesssim |U'(z_1)|^{-1}+|U'(a)|^{-1}
 \lesssim |U'(z_1)|^{-1}.
\end{align}
Thus, $|U'(a)|\asymp |U'(z_1)|$ and $0\le U(a)-U(z_1)\lesssim1$.
By \eqref{sc:mills} again,
\begin{equation}
 s\asymp\frac{p(a)}{|U'(a)|}\asymp\frac{p(z_1)}{|U'(z_1)|}\asymp s_1,
\end{equation}
which reduces \eqref{sc:endmod} to the case already considered.

If $s\le\sqrt\delta$, apply \eqref{sc:endmod} at $t\le2\sqrt\delta$. If
$s>\sqrt\delta$, then $p(X_p(w))\gtrsim s$ for $s\le w\le t$ by \eqref{sc:mills}, so
the translation comparison in the proof of \eqref{sc:endpointmax} (both terms
in the maximum are $2$-Lipschitz in $a$) gives $\tau (A(t)-A(s))\lesssim
\sqrt\delta$. Using \eqref{sc:Amod}, $\tau^{-1}=Kn$, and $L(0)\asymp
Kn/\sqrt{\log n}$
gives
\begin{equation}
  \frac{F(t)-F(s)}{\mu(s)}
  \lesssim n^6\sqrt{\log n}\,\delta^{1/4}
  \lesssim L(s)^8\delta^{1/4}\qquad(0\le s<t\le s_1).
\end{equation}
Thus, we can take $\beta=1/4$ and $D=8$ in \eqref{sc:modulus}. Splitting at $s_1$ or
$s_{n-1}$ and using comparability of the scales covers intervals crossing either
point. Interchanging the order of $s,t$ is allowed by \eqref{sc:localder}.

\subsection{Conditional laws and short intervals}\label{sc:short}

\subsubsection{A comparison for the cross mean}
For a given input $q$ we first use the true target $P$, also when
$q$ is empirical. Denote the conditional law at $x$ by $\lambda_x$.
For $x'>x$, the density of $\lambda_{x'}$ relative to $\lambda_x$
is proportional to $e^{(x'-x)u}$. Hence, the rows increase in stochastic
order. Indeed, writing $f=\dd\lambda_{x'}/\dd\lambda_x$,
\begin{equation}
 \lambda_{x'}([t,\infty))-\lambda_x([t,\infty))
 =\int_{u\ge t}\int_{v<t}(f(u)-f(v))\dd\lambda_x(v)\dd\lambda_x(u)\ge0 .
\end{equation}
We will also use the identity, for $x'\ge x+\Delta$ and $u\ge v$,
\begin{equation}\label{sc:swap}
 \lambda_x(\dd u)\lambda_{x'}(\dd v)
   = e^{-(x'-x)(u-v)}\lambda_x(\dd v)\lambda_{x'}(\dd u)
   \le e^{-\Delta(u-v)}\lambda_x(\dd v)\lambda_{x'}(\dd u),
\end{equation}
obtained from \eqref{gibbs}.

Write $\sigma(x)>0$ for the standard deviation of $\lambda_x$. We will use
\begin{align}
 \lambda_x((-\infty,\mathsf C^\circ(x)])\wedge\lambda_x([\mathsf C^\circ(x),\infty))&\ge c_0>0,
       \label{sc:halfmass}\\
 (\mathsf C^\circ)'(x)=\sigma(x)^2,\qquad |(1/\sigma)'(x)|&\le C_\sigma,\\
 |\mathsf C^\circ(z)-\mathsf C^\circ(x)|&\ge
 \frac{\sigma(x)^2|z-x|}{1+C_\sigma\sigma(x)|z-x|}.\label{sc:secant}
\end{align}
Let $Z$ have a positive log-concave density $f$, mean zero, and
variance one. Write $G(x)=\PP(Z\ge x)$. Since
\begin{equation}
 \frac{G(x)}{f(x)}=\int_0^\infty\frac{f(x+s)}{f(x)}\dd s
\end{equation}
is nonincreasing, $(\log G)'=-f/G$ is nonincreasing. By Chebyshev,
$G(2)\le1/4$ and $G(-2)\ge3/4$. Hence, for $t>2$,
\begin{equation}
 \frac{\log G(t)-\log G(2)}{t-2}
 \le\frac{\log G(2)-\log G(-2)}4\le-\frac{\log3}4.
\end{equation}
Reflecting yields $\PP(|Z|>t)\lesssim e^{-ct}$, so
$\E|Z|^3\lesssim1$. Consequently,
\begin{equation}
 1=\E |Z|^2\le(\E|Z|\,\E|Z|^3)^{1/2},\qquad
 \PP(Z\ge0)^{1/2}\ge\E Z_+=\tfrac12\E |Z|\gtrsim1 .
\end{equation}
This applies to the standardized cross row. Indeed, its density is
log-concave by log-concavity of $P$ and convexity of the second
potential in \eqref{gibbs}, which follows by H\"older's inequality.
For $W\sim\lambda_x$, differentiation of the exponential tilt gives
\begin{align}
 (\mathsf C^\circ)'(x)&=\sigma(x)^2,\qquad
 (\sigma^2)'(x)=\E[(W-\mathsf C^\circ(x))^3],\\
 |(1/\sigma)'(x)|&=\frac{|\E[(W-\mathsf C^\circ(x))^3]|}{2\sigma(x)^3}\le C_\sigma,\\
 |\mathsf C^\circ(z)-\mathsf C^\circ(x)|
 &\ge\int_0^{|z-x|}\frac{\dd t}{(\sigma(x)^{-1}+C_\sigma t)^2}
 =\frac{\sigma(x)^2|z-x|}{1+C_\sigma\sigma(x)|z-x|}.
\end{align}

The next lemma bounds the conditional mean at $x$ if we know how
much input mass to the right of rank $s$ can lie within distance $\Delta$
of $x$. The comparison is with the average of the target quantile
over precisely this amount of mass.

\begin{lemma}\label{sc:crosslemma}
Take $\Phi_q(x-)\le s\le \Phi_q(x)$ and $\Delta>0$. Suppose $0<m\le1-s$
and $\Phi_q(x+\Delta)-s\le m$. Put
\begin{equation}
 a=\mean(s,s+m),\qquad J_\Delta(t)=\int_t^\infty e^{-\Delta(u-t)} P(u)\dd u .
\end{equation}
If $m=1-s$, then $\mathsf C^\circ(x)\le a$. If $m<1-s$ and
$\mathsf C^\circ(x)>a$, at least one of the following inequalities holds,
the second for some $a\le t\le Y(s+m)$,
\begin{align}
 c_0^2m&\le J_\Delta(a),\label{sc:firstcase}\\
 \mathsf C^\circ(x)-a&\le\frac8\Delta\sqrt{\frac{J_{\Delta/2}(t)}m}.\label{sc:secondcase}
\end{align}
\end{lemma}
\begin{proof}
With $\lambda=\lambda_x$, let
\begin{equation}
 \omega=\int_{s+m}^1\lambda_{X_q(w)}\dd w .
\end{equation}
All inputs contributing to $\omega$ are at least $x+\Delta$. For $D_t=[t,\infty)$,
stochastic order and the marginal condition give
\begin{align}
 (m\lambda+\omega)(D_t)
 &\le\int_s^1\lambda_{X_q(w)}(D_t)\dd w\notag\\
 &\le\min\{1-s,P(D_t)\}
 =\int_0^{1-s}\ind_{\{Y(s+w)\ge t\}}\dd w.
\end{align}
Thus, the quantile $Z$ of $m\lambda+\omega$, defined on $(0,1-s)$
using its unnormalized mass, satisfies
\begin{equation}
 Z(w)\le Y(s+w),\qquad \frac1m\int_0^m Z(w)\dd w\le a .
\end{equation}
If $m=1-s$, the last average equals $\mathsf C^\circ(x)$.

Otherwise let $t$ be the cut of mass $m$ from below for $m\lambda+\omega$. It satisfies
\begin{equation}
       t\le Y(s+m),\qquad \omega((-\infty,t])=m\lambda([t,\infty)).
\end{equation}
If $t<a<\mathsf C^\circ(x)$, then $\lambda([a,\infty))\ge c_0$ by \eqref{sc:halfmass}. By \eqref{sc:swap},
\begin{equation}
 c_0^2m\le \lambda([a,\infty))\omega((-\infty,t])
      \le \int_a^\infty e^{-\Delta(u-a)}\dd\omega(u)\le J_\Delta(a).
\end{equation}
Here, we used $\omega\le P$ as measures. If $t\ge a$, then the equality
of the masses at the cut and \eqref{sc:swap} give, for $D\ge0$,
\begin{align}
 m\lambda([t+D,\infty))^2
 &\le \lambda([t+D,\infty))\omega((-\infty,t])\notag\\
 &\le\int_{t+D}^\infty e^{-\Delta(u-t)}P(u)\dd u
 \le e^{-\Delta D/2}J_{\Delta/2}(t),\\
 m^{-1}\omega((-\infty,t-D])^2
 &\le \lambda([t,\infty))\omega((-\infty,t-D])\notag\\
 &\le e^{-\Delta D}J_\Delta(t)\le e^{-\Delta D/2}J_{\Delta/2}(t).
\end{align}
Subtracting the mean of the lowest mass $m$ from $\mathsf C^\circ(x)$
and using $\omega((-\infty,t])=m\lambda([t,\infty))$ gives
\begin{align}
 \mathsf C^\circ(x)-a&\le\int (u-t)_+\dd\lambda(u)
                    +\frac1m\int(t-u)_+\dd\omega(u)\notag\\
 &\le 2\sqrt{J_{\Delta/2}(t)/m}\int_0^\infty e^{-\Delta D/4}\dd D .
\end{align}
This yields \eqref{sc:secondcase}.
\end{proof}

\subsubsection{Intervals of ranks and atoms}

We return to the actual target $\nu$. For $0\le u<v\le1$ put
\begin{equation}
 w=\diam_{\mathrm{ess}}X_q((u,v))=X_q(v-)-X_q(u+).
\end{equation}
Thus, $w=0$ if the interval lies in the ranks of an atom.
We may split the mass of a label without changing its position.
For finite $a\le b$, monotonicity gives
\begin{equation}
 X_q(t)\in [a,b]\ \text{for a.e. }t\in(u,v)
 \quad\Longleftrightarrow\quad
 \Phi_q(a-)\le u<v\le\Phi_q(b).
\end{equation}
In particular, a bound on the width applies with $b-a$ in place of
$w$ whenever $b-a$ satisfies the same upper restriction.

We call $s$ a rank of $x$ if $\Phi_q(x-)\le s\le\Phi_q(x)$.
This includes cuts in gaps and the ranks $0,1$ for empty tails.
For $q^{\rm ref}=(-\Id)_\#q$, we have
\begin{align}
 [\Phi_{q^{\rm ref}}(-x-),\Phi_{q^{\rm ref}}(-x)]
   &=[1-\Phi_q(x),1-\Phi_q(x-)],\\
 X_{q^{\rm ref}}(1-s)&=-X_q(s+)\qquad(0<s<1).
\end{align}

\subsubsection{The two bounds to be propagated}
The first bound limits the mass in a short
interval. In the last cell, $F(u)=1$, so the
forward bound is automatic. We also need a lower
bound on the mass to the right of a prescribed
position, even if most of the mass of
this cell is concentrated in a short interval.

We choose a small absolute $\rho>0$, to be specified below. Fix integers
$H_1,P_1$ with
\begin{equation}
 H_1>100(D+100)/\beta,\qquad P_1>H_1+100,
\end{equation}
where $D,\beta$ are as in \eqref{sc:modulus}. We use slightly
stronger estimates for the population than for the samples, with
constants as follows.
\begin{equation}
 \begin{array}{c|cccc}
   & b_0 & R_0 & P_2 & b_e\\ \hline
   \text{Population} & 1 & \rho & P_1+1 & 2\\
   \text{Samples} & 1/2 & \rho/2 & P_1 & 1
 \end{array}
\end{equation}
For every rank interval $(u,v)$, including
those for which $w=0$, we require
\begin{equation}\label{sc:test}
 \begin{array}{ll}
 v\le F(u) &\text{if } h\le1/2,\quad w\le b_0,\\
 v\le F(u)+\mu(u)L(u)^{-P_2}w &\text{if } h>1/2,\quad w\le R_0 L(u).
 \end{array}
\end{equation}
Impose the same bounds on the reflected interval $(1-v,1-u)$.
For the population we prove both bounds at $h=1/2$, since the
sample steps may approach $1/2$ from either side. Thus, the population
proof for $h>1/2$ includes equality, with the second line of
\eqref{sc:test} throughout.

An additional condition will be used on the right when $h>1/2$. Write
\begin{equation}
 s_e=s_{n-1},\qquad L_e=L(1),\qquad
 m_e=1-s_e,\qquad \eta_e=m_e L_e^{-H_1},\qquad a_e=A(s_e).
\end{equation}
For a sufficiently small absolute $\kappa_0>0$ to be fixed below,
we rule out the simultaneous inequalities
\begin{equation}\label{sc:terminal-ranks}
 \diam_{\mathrm{ess}} X_q((s_e,1-4\eta_e))\le b_e/L_e,
 \qquad X_q(1-\eta_e)\le a_e+b_e\kappa_0 L_e .
\end{equation}
We impose the analogous condition on
the left by reflection. Thus, when nearly the whole last cell is
compressed, at least $\eta_e$ of the mass remains above
$a_e+b_e\kappa_0L_e$. This is the mass we will need in
\eqref{sc:barrierS}, independently of the relative sample sizes.

The two exponents serve different purposes. Replacing $1$ by
$1-4\eta_e$ changes its image under $F_-$ by at most
\begin{equation}
 C m_e L_e^{D-\beta H_1}=o(m_e L_e^{-60})
\end{equation}
by \eqref{sc:modulus}. On the other hand, the allowance in the second
line of \eqref{sc:test} for $u$ in the last cell is at most
$C m_e L_e^{1-P_2}=o(\eta_e)$. These estimates explain the order in
which $H_1$ and $P_1$ are chosen.

A law satisfying all the indicated requirements will be called admissible within the
proof. For the initial Gaussian the requirements hold by \eqref{sc:gausslip} and
\eqref{sc:moving}, for $\rho$ sufficiently small. Indeed, if $u<s_{n-1}$, then
\begin{equation}
 X_{\mathrm G}(F(u))-X_{\mathrm G}(u)\gtrsim Y(F(u))-Y(u)\gtrsim L(u).
\end{equation}
If $u\ge s_e$, the forward bound is automatic. To exclude
\eqref{sc:terminal-ranks}, use $\sup_{y\ge Y(s_e)}P(y)\lesssim m_e/L_e$
and $4\eta_e<m_e/4$. Thus,
\begin{align}
 \diam_{\mathrm{ess}} X_{\mathrm G}((s_e,1-4\eta_e))
 &\gtrsim Y(s_e+3m_e/4)-Y(s_e+m_e/4)\notag\\
 &\ge \frac{m_e/2}{\sup_{y\ge Y(s_e)}P(y)}\gtrsim L_e .
\end{align}

\subsubsection{Propagation of the two bounds}

\begin{proposition}\label{sc:propagate}
For suitable absolute $\rho,\kappa_0>0$, there is an absolute
$K_0$ such that if $n,K\ge K_0$, then every population iterate is
admissible for every constant step $0<h\le1$. At each fixed $\tau$,
the same holds simultaneously for all the empirical iterates and
all these steps on an event of probability tending to one as
$\min(N,M)\to\infty$.
\end{proposition}

With $H_1,P_1$ as above, take $P_0=2H_1+100$ in \eqref{sc:barrierS}.
Choose $\alpha,D_{\rm tr}$ in \eqref{sc:trim}, then $\theta$ in
\eqref{sc:largevariance}. By choosing the parameters in this order,
we may take the constant $c$ in \eqref{sc:mainbranch} and \eqref{sc:errors}
independently of $\rho$. In particular, the two inequalities
\begin{equation}
 2\rho L+2D_{\rm tr}\le\theta L,\qquad \rho L+C<cL/2
\end{equation}
in the construction of the increasing branch hold for $\rho$
sufficiently small and $K$ sufficiently large depending on $\rho$.
We choose $\kappa_0$ in terms of these absolute lower bounds and
take $\rho$ small enough also for the initial Gaussian. We fix
$\rho_1$ in \eqref{sc:buffer} and $C_1$ in \eqref{sc:ell} after
$\rho$, and $K_0$ last.

The proof in Subsections~\ref{sc:firstviolation}--\ref{sc:remote}
applies first to the population. For the samples we need
\eqref{sc:barrierS}, which is available only from time $J_\tau$
onwards. We show next how to deduce admissibility up to time
$J_\tau$ from the population assertion.

\subsubsection{Dependence of the cuts on the target}
Fix $\tau,n$. To allow the target to vary, normalize $U=-\log p$
and admit $C^1$ potentials satisfying
\begin{equation}
 \tfrac12\le\frac{U'(y)-U'(x)}{y-x}\le2\qquad(x<y).
\end{equation}
All estimates on the potential used in the proof hold in this class.
Indeed, integration gives
\begin{equation}
 \tfrac14 t^2\le U(x+t)-U(x)-tU'(x)\le t^2 .
\end{equation}
Analyticity of the update follows from \eqref{gibbs} and the moment
bounds in Subsection~\ref{sc:basic}.

Let $p_i=e^{-U_i}$ be a sequence of targets. The bounds at the mode
give
\begin{equation}
 \sup_i\big(|U_i(0)|+|U_i'(0)|+\Lip(U_i')\big)<\infty,
 \qquad p_i(x)\le C e^{-cx^2}.
\end{equation}
By Arzel\`a--Ascoli and dominated convergence, after extraction,
\begin{align}
 U_i&\longrightarrow U\quad\text{in }C^1_{\rm loc}(\R),\\
 \int_\R(1+|x|^4)|p_i(x)-e^{-U(x)}|\dd x&\longrightarrow0 .
\end{align}
Hence, $p=e^{-U}$ is a centered probability density, $\Var(p)\ge\tau^2$
and $W_4(p_i,p)\to0$.

Use a superscript $(i)$ for the cuts and functions associated with $p_i$.
The continuity of optimal partitions proved in Subsection~\ref{sc:quant}
gives
\begin{equation}
 z_j^{(i)}\to z_j,\qquad
 s_j^{(i)}=\Phi_{p_i}(z_j^{(i)})\to s_j,\qquad 1\le j<n .
\end{equation}
For $0<\theta<1$ put $a_i=X_{p_i}(\theta s_1^{(i)})$ and
$a=X_p(\theta s_1)$. Then $a_i\to a$. For any
$z_{n-1}<b_-<b(a)<b_+$ the residuals satisfy
\begin{align}
 \min\{\mathcal R_1(a,b_-),-\mathcal R_2(a,b_-)\}&<0,\\
 \min\{\mathcal R_1(a,b_+),-\mathcal R_2(a,b_+)\}&>0.
\end{align}
The same strict inequalities hold with $p_i,a_i$ for large $i$.
Consequently, $b_-<b^{(i)}(a_i)<b_+$, whence $b^{(i)}(a_i)\to b(a)$.
Applying continuity once more, for $0\le j<n$ we obtain
\begin{align}
 (g^{(i)})^{-1}(j+\theta)
 &=\Phi_{p_i}\big(x_j^{(i)}(a_i,b^{(i)}(a_i))\big)\notag\\
 &\longrightarrow\Phi_p\big(x_j(a,b(a))\big)=g^{-1}(j+\theta).
\end{align}
At the integers this is convergence of the ordinary cuts.
Monotonicity upgrades pointwise convergence to uniform convergence
since $g^{-1}$ is continuous. Taking inverses and using
\eqref{sc:gdef} gives
\begin{equation}
 \|g^{(i)}-g\|_\infty+
 \|F^{(i)}-F\|_\infty+\|F_-^{(i)}-F_-\|_\infty\longrightarrow0 .
\end{equation}
The finite cuts stay in a compact interval. Thus, by local uniform
convergence of $p_i$ and of the quantiles on compact subintervals
of $(0,1)$, \eqref{sc:LM} gives
\begin{equation}
 \|Y_{\cl}^{(i)}-Y_{\cl}\|_\infty+
 \|L^{(i)}-L\|_\infty+\|\mu^{(i)}-\mu\|_\infty\longrightarrow0 .
\end{equation}

\subsubsection{The initial steps for samples}
Assume the population assertion, including for the preceding limit
targets. Suppose for contradiction that there are empirical inputs
with the prescribed Gaussian moment bounds and
\begin{equation}
 W_4(q_0^{(i)},(\tau^{-1}\Id)_\#\gamma_1)
 +W_4(\nu^{(i)},P^{(i)})\longrightarrow0
\end{equation}
for which admissibility fails by time $J_\tau$. After extraction
and reflection we may fix the time $j\le J_\tau$, the violated
bound and the side of $1/2$ on which the steps $h_i$ lie. Let
$h_i\to h\in[0,1]$ and take the limits of the targets as above.
By Subsection~\ref{sc:basic}, with $q_j$ the limiting population law,
\begin{equation}
 W_2(q_j^{(i)},q_j)\longrightarrow0,\qquad
 X_i:=X_{q_j^{(i)}}\longrightarrow X:=X_{q_j}
 \quad\text{locally uniformly on }(0,1).
\end{equation}
Since $q_j$ is atomless with full support, $X$ is continuous and
strictly increasing. If $h=0$, the limiting iteration is the identity.
In this case $X=X_{\mathrm G}$, for which we verified the first
line of \eqref{sc:test} before Proposition~\ref{sc:propagate}.
At $h=1/2$, we use the population bound corresponding to the
chosen subsequence.

Consider first a violation of \eqref{sc:test} on $(u_i,v_i)$.
Taking $u_i\to u$, $v_i\to v$, we have
\begin{align}
 v_i-u_i&>F^{(i)}(u_i)-u_i\gtrsim\mu^{(i)}(u_i)\gtrsim_{\tau,n}1,\\
 w_i&=X_i(v_i)-X_i(u_i+)\le\max\{1/2,\rho\|L^{(i)}\|_\infty/2\}.
\end{align}
Here, $u_i<s_{n-1}^{(i)}$. Thus, $u<v$ and the widths are bounded.
For $u<a<b<v$, we have
\begin{equation}
 \liminf_i w_i\ge\lim_i\big(X_i(b)-X_i(a)\big)=X(b)-X(a).
\end{equation}
Since $X(0+)=-\infty$ and $X(1-)=\infty$, we have $0<u<v<1$.
Local uniform convergence now gives $w_i\to w=X(v)-X(u)>0$.

If $h_i\le1/2$, then $w\le1/2$. Choose $\tilde v>v$ with
$X(\tilde v)-X(u)\le1$. Passing to the limit in the violation and
applying the population bound on $(u,\tilde v)$ yields
\begin{equation}
 F(u)\le v<\tilde v\le F(u).
\end{equation}
If $h_i>1/2$, then $w\le\rho L(u)/2$. This time we obtain
\begin{equation}
 \mu(u)L(u)^{-P_1}w\le v-F(u)
 \le\mu(u)L(u)^{-P_1-1}w,
\end{equation}
which is impossible since $L(u)>1$.

Finally, suppose that both inequalities in \eqref{sc:terminal-ranks}
hold for the empirical laws. The three ranks converge to interior
points of $(0,1)$. Also
\begin{equation}
 a_e^{(i)}=\frac{1}{1-s_e^{(i)}}\int_{s_e^{(i)}}^1Y^{(i)}(t)\dd t
 \longrightarrow a_e
\end{equation}
since $\|Y^{(i)}-Y\|_1=\tau^{-1}W_1(p_i,p)\to0$.
Thus,
\begin{align}
 X(1-4\eta_e)-X(s_e)&\le 1/L_e<2/L_e,\\
 X(1-\eta_e)&\le a_e+\kappa_0L_e<a_e+2\kappa_0L_e.
\end{align}
This contradicts admissibility of $q_j$ with $b_e=2$.

The resulting tolerance on the sum of the two $W_4$ distances is
positive at fixed $\tau,n$. We take the minimum over the finitely
many relevant $n\le1/\tau$ and impose this tolerance in addition
to the events of Subsection~\ref{sc:sec:exterior}.

\subsubsection{The self factor on intervals of length one}
Consider ranks $(u,v)$ of width at most $b_0$ for $h\le1/2$
or $R_0L(u)$ for $h>1/2$. By \eqref{sc:test},
\begin{equation}
 g(F(u))-g(u)\le1,\qquad
 (v-F(u))_+\le R_0\mu(u)L(u)^{1-P_2}=o(\mu(u)).
\end{equation}
The first interval meets at most two ordinary cells in positive
mass. Each adjacent cell has mass $\gtrsim\mu(u)$, so the excess
can meet at most two more. A unit interval is covered by at most
two such intervals, splitting the ranks at their common endpoint.
Thus, if $x$ has rank $s$ and $y$ has rank $t$, then
\begin{equation}
 |x-y|\le1\quad\Longrightarrow\quad
 |g(t)-g(s)|\lesssim1,\qquad \mu(t)\asymp\mu(s),\qquad
 |t-s|\lesssim\mu(s).
\end{equation}
This includes both endpoints of the rank interval of an atom.
For $I_j=[x+j,x+j+1]$, we deduce
\begin{equation}\label{sc:localb}
 \begin{split}
 q(I_j)&\le C\mu(s)e^{C|j|},\qquad
 b(I_j)\le C\sqrt{\mu(s)}\,e^{C|j|},\\
 g_b(x)&\le C\sqrt{\mu(s)} .
 \end{split}
\end{equation}
Indeed, it takes at most $|j|+1$ steps of length at most one to
reach either endpoint of $I_j$ from $x$. Hence,
\begin{align}
 q(I_j)&=\Phi_q(x+j+1)-\Phi_q((x+j)-)\le C^{|j|+1}\mu(s),\\
 b(I_j)^2&\le e^{1/2}q(I_j),\\
 g_b(x)&\le\sum_{j\in\mathbb Z}e^{-(|j|-1)_+^2/2}b(I_j)
 \lesssim\sqrt{\mu(s)} .
\end{align}
These constants are independent of $\rho\le1$ for $K$ sufficiently
large depending on $\rho$.

For $h>1/2$, we will also need
\begin{equation}\label{sc:wideb}
 \sup_{|z-x|\le R L(s)}\big(g_b(z)+ b([z,z+1])\big)
                          \lesssim_{R,\rho} \sqrt{\mu(s)}
                    \qquad(R\ge1\text{ fixed}).
\end{equation}
Take $z>x$ and $t=\Phi_q(z)$. Starting from $x_0=x$, $s_0=s$,
successively put
\begin{equation}
 x_{i+1}=\min\{z,x_i+R_0L(s_i)\},\qquad s_{i+1}=\Phi_q(x_{i+1}).
\end{equation}
Since $\inf L\gtrsim K$, we reach $x_l=z$ in finitely many steps.
The cell count just proved gives
\begin{align}
 L(s_{i+1})&\asymp L(s_i),\qquad
 |Y_{\cl}(s_{i+1})-Y_{\cl}(s_i)|\lesssim L(s_i),\\
 |Y_{\cl}(t)-Y_{\cl}(s)|&\lesssim
 \frac1{R_0}\sum_{i=0}^{l-2}(x_{i+1}-x_i)+L(t)
 \lesssim\rho^{-1}|z-x|+L(t).
\end{align}
Reflection gives the estimate to the left, taking the corresponding
one-sided ranks. If $\mu(t)>\mu(s)$, then $L(t)<L(s)$ and
\eqref{sc:localp} gives
\begin{equation}
 \frac{\mu(t)}{\mu(s)}
   =\left(\frac{P(Y_{\cl}(t))}{P(Y_{\cl}(s))}\right)^{2/3}
   \lesssim_{R,\rho}1 .
\end{equation}
The same upper bound is immediate if $\mu(t)\le\mu(s)$. Apply
\eqref{sc:localb} at $z$.

\subsubsection{Cross estimates for an admissible law}

For every $0<s<1$, with $X=X_q$, we have
\begin{equation}\label{sc:crossbound}
 A_-(s)-E(s)\le \mathsf C^\circ(X(s))\le A(s)+E(s),\qquad
 E(s)=
 \begin{cases}
 C L(s)^{-1/2}, & h\le1/2,\\
 C_\rho L(s)^{-1}, & h>1/2.
 \end{cases}
\end{equation}
For $s\ge s_{n-1}$, the upper bound follows from
Lemma~\ref{sc:crosslemma} with $m=1-s$. Otherwise put
\begin{equation}
 (\Delta,m)=
 \begin{cases}
 (b_0,F(s)-s),& h\le1/2,\\
 \big(R_0L(s),\min\{1,F(s)+R_0\mu(s)L(s)^{1-P_2}\}-s\big),&h>1/2 .
 \end{cases}
\end{equation}
By \eqref{sc:test} and \eqref{sc:moving},
\begin{equation}
 \Phi_q(X(s)+\Delta)-s\le m\asymp\mu(s).
\end{equation}
Thus, the lemma applies. For $a=\mean(s,s+m)$, the estimate for
changes of the mean after \eqref{sc:moving} yields
\begin{equation}
 0\le a-A(s)\lesssim L(s)
 \left(\frac{s+m-F(s)}{\mu(s)}\right)^{1/2}\lesssim L(s)^{-4}.
\end{equation}
The difference vanishes for $h\le1/2$. For $a\le t\le Y(s+m)$,
\begin{equation}\label{sc:Jbound}
          J_{\Delta/2}(t)\lesssim \wh P(s)/\Delta .
\end{equation}
Indeed, for $|t-Y_{\cl}(s)|\lesssim L(s)$, concavity of $\log P$
and \eqref{sc:localp} give
\begin{equation}
 J_{\Delta/2}(t)\le P(t)\int_0^\infty
   e^{-(\Delta/2-C/L(s))u}\dd u\lesssim \frac{\wh P(s)}\Delta ,
\end{equation}
since $\Delta\ge1/2$ for large $K$. The only way to go farther right
is to enter the upper terminal cell, since $[s,s+m]$ lies in
a bounded number of cells. There $P$ decreases and is at most
$C\wh P(s)$. Hence, using $m\asymp\wh P(s)L(s)$,
\begin{equation}
 \frac{J_\Delta(a)}m\le\frac{C}{\Delta L(s)}<c_0^2,\qquad
 \frac8\Delta\sqrt{\frac{J_{\Delta/2}(t)}m}
 \lesssim \frac1{\Delta^{3/2}L(s)^{1/2}}.
\end{equation}
This excludes \eqref{sc:firstcase} and gives the required error
in \eqref{sc:secondcase}. Reflection gives the lower bound.

We record a second use of the lemma. For $s$ interior at level $\alpha$, there are
constants $\eta,\kappa>0$ and $D_0<\infty$ depending only on $\alpha$ such that
\begin{equation}\label{sc:denseright}
 \mathsf C^\circ(X(s))\ge A(s)-\eta L(s)
 \quad\Longrightarrow\quad
 \Phi_q(X(s)+D_0/L(s))-s\ge\kappa\mu(s).
\end{equation}
Indeed, $A(s)-Y(s)\gtrsim_\alpha L(s)$ by \eqref{sc:levelmeans}. Choose $\eta$
small, then $\kappa$ small so that $m=\kappa\mu(s)<1-s$ and
\begin{equation}
 Y(s+m)\le Y(s)+C_\alpha\kappa L(s)\le A(s)-3\eta L(s).
\end{equation}
This follows from \eqref{sc:level} and \eqref{sc:localp}.
If the conclusion of \eqref{sc:denseright} fails, take
$\Delta=D_0/L(s)$ in Lemma~\ref{sc:crosslemma}. For $D_0$ large
the tangent bound in \eqref{sc:Jbound} gives
\begin{equation}
 \sup_{a\le t\le Y(s+m)}\frac{J_{\Delta/2}(t)}{m}
 \lesssim_\alpha \frac{\wh P(s)L(s)}{D_0\kappa\mu(s)}
 =\frac1{D_0\kappa}.
\end{equation}
Choose $D_0$ large enough to exclude \eqref{sc:firstcase}. By
\eqref{sc:secondcase}, increasing $D_0$ further gives the contradiction
\begin{equation}
 2\eta L(s)\le\mathsf C^\circ(X(s))-a
 \lesssim_\alpha\frac{L(s)}{\sqrt\kappa D_0^{3/2}}\le\eta L(s).
\end{equation}

Both arguments allow any $x$ of rank $s$, since
\begin{equation}
 s<t<\Phi_q(x+\Delta)\quad\Longrightarrow\quad x\le X_q(t)\le x+\Delta .
\end{equation}
Reflect for the lower comparison. At $s=0$, we use only the upper
bound with $A(0)$, and at $s=1$ only the lower bound with $A_-(1)$.

For samples, \eqref{sc:approxC} transfers both estimates to
$\mathsf C$ on $[-R_\tau,R_\tau]$ after enlarging the constants
in $E(s)$ and halving $\eta$. Every rank interior at level $\alpha$
lies in this range. Indeed, for $|x|\ge R_\tau/2$ and any rank $s$ of $x$,
\begin{equation}\label{sc:interior-tail}
 \min(s,1-s)\le q\{|z|\ge R_\tau/2\}
 \le Ce^{-c\tau^2 R_\tau^2}=o(\tau^3),\qquad
 \mu(s)\gtrsim n^{-3}\ge\tau^3 .
\end{equation}
There is no restriction on the point of evaluation in the population case.

\subsubsection{Estimates for the self displacement}

For every $0<s<t<1$,
\begin{equation}\label{sc:selftail}
  \int_s^t e^{B(X(u))^2/4}\dd u
                   \lesssim t-s+\mu(s)+\mu(t).
\end{equation}
By the conditional form of Jensen's inequality, it suffices to bound
\begin{equation}
 \int_{[X(s),X(t)]}\int_\R e^{-(x-y)^2/4}\dd b(y)\dd b(x).
\end{equation}
Divide the line into consecutive unit intervals $I_j$ beginning at $X(s)$ and let
$I_0,\ldots,I_m$ cover the position interval up to $X(t)$ with only the final
interval possibly extending beyond it. The displayed integral is at most
\begin{equation}
 \sum_{j=0}^m\sum_{l\in\mathbb Z}
           e^{-(|j-l|-1)_+^2/4}\,b(I_j)b(I_l).
\end{equation}
Using $2b(I_j)b(I_l)\le b(I_j)^2+b(I_l)^2$ and
$b(I_j)^2\le e^{1/2}q(I_j)$, we bound the sum by
\begin{equation}
 C\sum_{j=0}^m q(I_j)+C\sum_{l\notin[0,m]}q(I_l)
      \sum_{j=0}^m e^{-(|j-l|-1)_+^2/4}.
\end{equation}
Take the intervals half open on the right, with $X(t)\in I_m$.
The ranks outside $(s,t)$ in the first sum can occur only at
$X(s)$ or in $[X(t),X(t)+1]$. By \eqref{sc:localb},
\begin{align}
 \sum_{j=0}^m q(I_j)&\le t-s+q(\{X(s)\})+q([X(t),X(t)+1])
 \lesssim t-s+\mu(s)+\mu(t),\\
 \sum_{d\ge1}\big(q(I_{-d})+q(I_{m+d})\big)e^{-cd^2}
 &\lesssim(\mu(s)+\mu(t))\sum_{d\ge1} e^{-cd^2+Cd}.
\end{align}
This proves \eqref{sc:selftail}, since the inner sum for $l=-d,m+d$
is $O(e^{-cd^2})$.

If for a rank $s$ and $x=X(s)$ we have
\begin{equation}\label{sc:dense}
 q([x-R,x+R])\ge\kappa\mu(s),\qquad R\ge1,\quad\kappa>0 ,
\end{equation}
then
\begin{align}
 |B(z)|&\le |z-x|+C_{R,\kappa}\qquad(z\in\R),\label{sc:denseB}\\
 |B(z)|+\mathsf S'(z)&\lesssim_{R,\kappa}1
                   \qquad(|z-x|\le 2R+10).\label{sc:denseS}
\end{align}
Indeed, \eqref{sc:localb} gives $g_b\lesssim_R\sqrt{\mu(s)}$ on the enlarged
interval.
Therefore, $b([x-R,x+R])\gtrsim_{R,\kappa}\sqrt{\mu(s)}$, and with $r=|z-x|$,
\begin{equation}
      g_b(z)\gtrsim_{R,\kappa}\sqrt{\mu(s)}e^{-(r+R)^2/2}.
\end{equation}
For $r\le2R+10$, the conditional variance is bounded by the
conditional second moment about $z$. Thus, by \eqref{sc:localb},
\begin{align}
 |B(z)|+\mathsf S'(z)
 &\le\frac{\int (|z-y|+|z-y|^2)e^{-(z-y)^2/2}\dd b(y)}{g_b(z)}\notag\\
 &\lesssim_{R,\kappa}\sum_{j\ge0}(1+j)^2 e^{-j^2/2+Cj}\lesssim_{R,\kappa}1.
\end{align}
For arbitrary $r$ set $l=r+R+A$ with $A$ a large absolute constant.
The part with $|z-y|<l$ contributes at most $l$ to $|B(z)|$.
Applying \eqref{sc:localb} on $l+j\le |z-y|<l+j+1$, we obtain
\begin{align}
 \frac{\int_{|z-y|\ge l}|z-y|e^{-(z-y)^2/2}\dd b(y)}{g_b(z)}
 &\lesssim_{R,\kappa}\sum_{j\ge0}(l+j+1)
     e^{((r+R)^2-(l+j)^2)/2+C(r+l+j+1)}\notag\\
 &\lesssim_{R,\kappa}\sum_{j\ge0}(l+j+1)e^{-r-j^2/4}
 \lesssim_{R,\kappa}1.
\end{align}
Indeed, the exponent in the first sum equals
$-(r+R)(A+j)-(A+j)^2/2+C(2r+R+A+j+1)$, so $A>2C+2$
suffices. This proves \eqref{sc:denseB}.

\subsubsection{Counting the ranks that cross a given position}
Although the order of the positions may change, the map $H$ in
\eqref{sc:rescaledT} is increasing. We use it to count crossings.
Fix $0\le s\le1$ and $x$ with $\Phi_q(x-)\le s\le\Phi_q(x)$.
For every $D\ge0$ we have
\begin{align}
 |\{t<s:T(X(t))\ge H(x)+hD\}|
 +|\{t>s:T(X(t))\le H(x)-hD\}|
               &\lesssim \mu(s)e^{-cD^2}.\label{sc:spill}
\end{align}
Consider the second set in \eqref{sc:spill}. Let $s$ belong to
cell $i$, and take $t>s$ in cell $i+j$, $j\ge0$. For $z=X(t)$,
\begin{equation}
 T(z)\le H(x)-hD
 \quad\Longrightarrow\quad
 -B(z)\ge D+\frac{1-h}h(z-x)+\mathsf C(z)-\mathsf C(x)\ge D .
\end{equation}
For $0\le j<6$, the cells have mass comparable to $\mu(s)$. Thus,
\eqref{sc:selftail}, extended to the terminal ranks by monotone
convergence, gives
\begin{equation}
 |\{t\in(s_{i+j-1},s_{i+j}):|B(X(t))|\ge D\}|
 \lesssim e^{-D^2/4}\mu(s).
\end{equation}

Let $j\ge6$. The upper comparison at $s$ uses at most cells $i,i+1$,
and the lower one at $t$ uses at most cells $i+j-1,i+j$.
By \eqref{sc:crossbound}, for large $K$,
\begin{align}
 \mathsf C(x)&\le Y(s_{i+1})+1,\qquad
 \mathsf C(z)\ge Y(s_{i+j-2})-1,\\
 \mathsf C(z)-\mathsf C(x)
 &\ge\sum_{l=i+2}^{i+j-2}\big(Y(s_l)-Y(s_{l-1})\big)-2
 \ge c(j-4)K .
\end{align}
For samples outside the range of \eqref{sc:approxC} we justify
the first line by monotonicity. By the tail estimate \eqref{sc:interior-tail}
for interior ranks, there are only two possibilities. We have
\begin{align}
 x<-R_\tau&\ \Longrightarrow\ i=1,\qquad
 \mathsf C(x)\le\mathsf C(X(s_1))\le Y(s_2)+1,\\
 z>R_\tau&\ \Longrightarrow\ i+j=n,\qquad
 \mathsf C(z)\ge\mathsf C(X(s_{n-1}))\ge Y(s_{n-2})-1.
\end{align}
The two replacement ranks are interior at a fixed level. These
comparisons also allow $x$ in a gap or of rank zero.

Since consecutive masses are comparable, summing \eqref{sc:selftail}
over the remaining cells costs at most
\begin{equation}
           C\mu(s)\sum_{j\ge6} C^j
                        e^{-(D+c(j-4)K)^2/4}
                  \lesssim\mu(s)e^{-cD^2}.
\end{equation}
Reflection gives the first bound. The constants are independent
of $\rho$ for $K$ sufficiently large depending on $\rho$.

\subsection{The first violation of either bound}\label{sc:firstviolation}

\subsubsection{Selection of the interval}
We prove Proposition~\ref{sc:propagate} by contradiction, first for
the population and then for the samples as explained above. In the
latter case we assume the conditions on the inputs, including
admissibility through time $J_\tau$. Throughout, an ordinary violation
means failure of \eqref{sc:test}. A violation in the terminal cell
means that both inequalities in \eqref{sc:terminal-ranks} hold.

Suppose along a sequence $K,n\to\infty$ we have a first failure at time $k+1$. In the
sampled case $k\ge J_\tau$. Reflect if needed. In the case of an ordinary
violation, there exist ranks $u<s_e$ and $v>F(u)$ in an output interval $I=[a,b_1]$
of width $w$. By shortening the rank interval on the right if needed we may assume
\begin{equation}\label{sc:first}
 \begin{aligned}
 0<v-F(u)&\le \mu(u)L(u)^{-10} &&(h\le1/2),\\
 \mu(u)L(u)^{-P_2} w<v-F(u)&\le 2\mu(u)L(u)^{1-P_2} &&(h>1/2).
 \end{aligned}
\end{equation}
Indeed, if the upper bound fails, reduce $v$ to equality in it. The new width cannot
be larger. Use the closed span of the selected ranks as $I$, including a possible
singleton. For a violation in the terminal cell take
\begin{equation}
 u=s_e,\qquad v=1-4\eta_e,\qquad w\le b_e/L_e
\end{equation}
with the same convention for $I$. In either case put
\begin{equation}
 L=L(u),\qquad m=\mu(u),\qquad c_*=\mean(u,F(u)),\qquad s_*=(u+v)/2 .
\end{equation}
In particular, $v-u\asymp m$ by \eqref{sc:moving} and $c_*=a_e$ in the
terminal case. Write $X=X_k$ for the preceding quantile.

\subsubsection{The middle ranks of the interval}
We first establish estimates also valid if the endpoints of the output interval in
rank are perturbed by $o(m)$ and its width is at most the original allowed
width. Denote the
output ranks under consideration by $u',v'$ and the corresponding image
interval by $I'$.
Let
\begin{equation}
       E=[u'+\alpha m,v'-\alpha m]
\end{equation}
for a sufficiently small absolute $\alpha>0$. Its mass is comparable to $m$, it
contains $s_*$, and all ranks in it are interior at some fixed level by the ordinary
cell estimates. For a sufficiently large absolute $D_{\rm tr}$, \eqref{sc:spill} gives
\begin{equation}\label{sc:trim}
           \operatorname{dist}(H(X(s)), I')\le hD_{\rm tr}
                         \qquad (s\in E).
\end{equation}
Indeed, if $H(X(s))>\sup I'+hD_{\rm tr}$, then
\begin{align}
 \alpha m\le v'-s
 &\le |\{t>s:T(X(t))\le\sup I'\}|\notag\\
 &\le C\mu(s)e^{-cD_{\rm tr}^2}<\alpha m ,
\end{align}
a contradiction. Reflecting gives the other inequality. Also
\begin{equation}\label{sc:trimtarget}
                   |\mathsf C(X(s))-c_*|\lesssim L,\qquad s\in E,
\end{equation}
by \eqref{sc:crossbound}, \eqref{sc:levelmeans}, and the ordinary cell bounds.
Constants here are absolute for $K$ sufficiently large depending on $\rho$.

There is a small absolute $\theta>0$ such that
\begin{equation}\label{sc:largevariance}
 \diam \mathsf C(X(E))\le\theta L
          \quad\Longrightarrow\quad
 \sigma(x_*)\ge \theta L
          \quad\text{for some }x_*\in X(E).
\end{equation}
Suppose $\sigma(x)<\theta L$ on $X(E)$, where $\sigma$ is computed
with the true target. Fix $x_0\in X(E)$ and put
$J=[\mathsf C(x_0)-4\theta L,\mathsf C(x_0)+4\theta L]$. Then
\begin{equation}
 \sup_{x\in X(E)}|\mathsf C^\circ(x)-\mathsf C(x_0)|
 \le\sup_{x\in X(E)}|\mathsf C^\circ(x)-\mathsf C(x)|
     +\diam\mathsf C(X(E))\le 2\theta L
\end{equation}
by \eqref{sc:approxC}. For the true rows $\lambda_x$, Chebyshev gives
\begin{align}
 \lambda_x(J)&\ge 1-\frac{\sigma(x)^2}{4\theta^2L^2}\ge\tfrac34,\\
 cm\le\tfrac34|E|&\le\int_E\lambda_{X(s)}(J)\dd s
 \le\int_J P(z)\dd z\le 8\theta L\sup_J P\le C\theta m .
\end{align}
In the last inequality we used \eqref{sc:trimtarget},
\eqref{sc:moving}, and \eqref{sc:localp}. This is impossible for
$\theta$ sufficiently small.

For samples $|x_*|\le R_\tau/2$. If $|z-x_*|\ge d$ with
$0<d\le 1$, compare first at $x_*+\sgn(z-x_*)d$. Monotonicity,
\eqref{sc:approxC}, and \eqref{sc:secant} give
\begin{equation}
 |\mathsf C(z)-\mathsf C(x_*)|
 \ge\frac{\sigma(x_*)^2d}{1+C_\sigma\sigma(x_*)d}-2e^{-1/\tau^{40}} .
\end{equation}
For $|z-x_*|\le 1$, we also have
$|\mathsf C'(z)-\sigma(z)^2|\le e^{-1/\tau^{40}}$.

\subsubsection{Steps at most one half}\label{sc:small-step}

Here, $w\le1$. We use $I'=I$. By $H'\ge1/2$ and \eqref{sc:trim},
\begin{equation}
                   \diam X(E)\le2(1+2hD_{\rm tr})\lesssim1 .
\end{equation}
Thus, \eqref{sc:dense} holds at every $x\in X(E)$ with absolute parameters. In
particular, \eqref{sc:denseB}--\eqref{sc:denseS} apply.

First consider $h\le h_0$ for a sufficiently small absolute $h_0>0$. Then
\begin{equation}\label{sc:coarse}
       (T(z)-T(x))\sgn(z-x)\ge\tfrac12|z-x|
              \qquad (x\in X(E),\ z\in\R).
\end{equation}
In fact, \eqref{sc:denseS} gives $T'\ge1-Ch$ for $|z-x|\le5$.
For $r=|z-x|>5$, \eqref{sc:denseB} and monotonicity of $\mathsf C$
give
\begin{align}
 |\mathsf S(z)-\mathsf S(x)|&\le r+|B(z)|+|B(x)|\le2r+C,\\
 (T(z)-T(x))\sgn(z-x)&\ge r-h(2r+C)\ge r/2
\end{align}
on choosing $h_0$ small enough. Fixing $x$ in \eqref{sc:coarse}
gives $\lim_{z\to\pm\infty}T(z)=\pm\infty$. The inverse image of $I$
is therefore compact and nonempty. Denote its extreme points by $l,r$.
Every point to the left of $l$ maps below $\inf I$, and every point
to the right of $r$ maps above $\sup I$. Thus, with $q^+=T_\#q$,
\begin{equation}\label{sc:span}
 \Phi_q(l-)\le q^+((-\infty,\inf I))\le u<v
 \le q^+((-\infty,\sup I])\le\Phi_q(r).
\end{equation}
All ranks in $(u,v)$ can therefore be assigned to $[l,r]$. If
$r-l\le b_0$, \eqref{sc:test} would give $v\le F(u)$. Hence, $r-l>b_0$.

For $x\in X(E)\subset[l,r]$, we may now apply \eqref{sc:coarse}
at the two endpoints. By \eqref{sc:denseS},
\begin{align}
 \tfrac12(r-l)&\le T(r)-T(x)+T(x)-T(l)\le b_0\le1,\\
 h(\mathsf C(r)-\mathsf C(l))
 &=T(r)-T(l)-(r-l)+h(\mathsf S(r)-\mathsf S(l))\notag\\
 &\le b_0-(r-l)+Ch(r-l)\le 2Ch .
\end{align}
Dividing by $h>0$ leaves an absolute
upper bound even along sequences $h\to0$. Thus, \eqref{sc:largevariance}
applies for large $K$. One of
$l,r$ is at least $1/4$ from the resulting $x_*$, so \eqref{sc:secant} gives $\mathsf
C(r)-\mathsf C(l)\gtrsim L$, impossible.

For $h_0<h\le1/2$, \eqref{sc:trim} implies
\begin{equation}
       \diam \mathsf C(X(E))\le h^{-1}(1+2hD_{\rm tr})\lesssim1 ,
\end{equation}
since both summands of $H$ increase. Choose $x_*$ by \eqref{sc:largevariance}. If
$|z-x_*|\ge1/5$, \eqref{sc:secant} and \eqref{sc:denseB} give
\begin{align}
 (T(z)-T(x_*))\sgn(z-x_*)
 &\ge(1-2h)|z-x_*|+h\big(|\mathsf C(z)-\mathsf C(x_*)|-C\big)\notag\\
 &\ge h_0(c L-C)>1 .
\end{align}
Now \eqref{sc:trim} and \eqref{sc:denseS} imply $\operatorname{dist}(T(x_*),I)\le C$.
For large $K$ the last lower bound exceeds $C+1$, so all preimages lie within $1/5$
of $x_*$. Apply \eqref{sc:span} and \eqref{sc:test} again. This excludes a first
violation for $h\le1/2$.

\subsubsection{Steps larger than one half}

We now assume $h>1/2$, also allowing equality in the population proof for the second
test. The interval $I'$ in \eqref{sc:trim} can be the original one or one of the
intervals obtained below by taking the inverse on a single increasing branch. Its
width $w'$ satisfies $w'\le\rho L$. By \eqref{sc:trim},
\begin{equation}
      \diam \mathsf C(X(E))\le 2\rho L+2D_{\rm tr} .
\end{equation}
Choose $\rho$ sufficiently small and $K$ large to apply \eqref{sc:largevariance}. In
particular, there is an $x_*\in X(E)$ with $\sigma(x_*)\ge\theta L$. From
\eqref{sc:secant}, for $s\in E$,
\begin{equation}
 \frac{\theta^2 L^2|X(s)-x_*|}{1+C_\sigma\theta L|X(s)-x_*|}
       \le 2\rho L+2D_{\rm tr}+o(1) .
\end{equation}
On decreasing $\rho$ this implies
\begin{equation}\label{sc:trimcompressed}
           |X(s)-x_*|\le C(\rho+L^{-1})/L,\qquad s\in E ,
\end{equation}
with an absolute $C$. Thus, \eqref{sc:dense} holds at $x_*$ with absolute parameters.
The bound on $(1/\sigma)'$ gives $\sigma(z)\gtrsim L$ throughout $|z-x_*|\le1/L$. By
\eqref{sc:denseS} and $h\ge1/2$ we have
\begin{equation}\label{sc:mainbranch}
          T'(z)\ge c L^2\qquad (|z-x_*|\le1/L).
\end{equation}
Indeed, on this interval, by \eqref{sc:secant} and the estimate
on $1/\sigma$ preceding it,
\begin{align}
 \frac1{\sigma(z)}&\le\frac1{\theta L}+\frac{C_\sigma}L,\\
 T'(z)&=1+h(\mathsf C'(z)-\mathsf S'(z))
 \ge 1+h\left(\frac{L^2}{(\theta^{-1}+C_\sigma)^2}-o(1)-C\right),
\end{align}
where the $o(1)$ accounts for \eqref{sc:approxC} in the empirical
case. In particular, $c$ in \eqref{sc:mainbranch} can be fixed before
our final choice of $\rho$. By \eqref{sc:trim} and \eqref{sc:denseS},
\begin{equation}
 \sup_{z\in I'}|z-T(x_*)|\le w'+hD_{\rm tr}+h|B(x_*)|
 \le\rho L+C<cL/2
\end{equation}
for sufficiently small $\rho$ and large $K$. The increasing branch
therefore covers $I'$. Its inverse interval $J'$ satisfies
\begin{equation}
 |J'|\le\frac{w'}{cL^2},\qquad
 J'\subset[x_*-1/(2L),x_*+1/(2L)] .
\end{equation}

Put $x_\pm=x_*\pm1/L$. The unit interval estimates give
$\mu(\Phi_q(x_\pm))\asymp m$. Since $J'$ lies in the middle half
of the branch, \eqref{sc:mainbranch} and \eqref{sc:denseS} give
\begin{align}
 H(x_+)-\sup I'&\ge T(x_+)-T(\sup J')-h|B(x_+)|\ge cL,\\
 \inf I'-H(x_-)&\ge T(\inf J')-T(x_-)-h|B(x_-)|\ge cL .
\end{align}
Applying \eqref{sc:spill} at these two cuts yields
\begin{equation}
 q\{z<x_-:T(z)\ge\inf I'\}+q\{z>x_+:T(z)\le\sup I'\}
 \le Cme^{-cL^2}=:e.
\end{equation}
Write $q^+=T_\#q$. Strict increase on $[x_-,x_+]$ gives
\begin{align}
 q((-\infty,\inf J'))&\le q^+((-\infty,\inf I'))+e\le u'+e,\\
 q((\sup J',\infty))&\le q^+((\sup I',\infty))+e\le1-v'+e.
\end{align}
The strict inequalities defining these four half-lines exclude the
endpoint atoms. Hence, we may assign every rank in $(u'+e,v'-e)$ to
$J'$, even when this means taking only part of an atom. We
have proved
\begin{equation}\label{sc:errors}
 \begin{split}
 X_q((u'+e,v'-e))&\subset J'\quad\text{up to null sets},\\
 y\ge x_+&\ \Longrightarrow\ \mathsf C(y)-\mathsf C(x_*)\ge c L,\\
 y\le x_-&\ \Longrightarrow\ \mathsf C(x_*)-\mathsf C(y)\ge c L .
 \end{split}
\end{equation}
The last two estimates follow from \eqref{sc:secant} and monotonicity.

\subsubsection{The width and the loss of ranks on taking inverses}
Apply this first with $I'=I$. In an ordinary violation, admissibility of
the preceding law and \eqref{sc:modulus} give
\begin{align}
 v-e&\le F(u+e)+\mu(u+e)L(u+e)^{-P_2}|J'|\notag\\
 &\le F(u)+CmL^8(e/m)^{1/4}
        +(1+o(1))mL^{-P_2}\frac{Cw}{L^2}.
\end{align}
The change of the scales here follows from \eqref{sc:localder}.
Since $e=Cme^{-cL^2}$, comparison with \eqref{sc:first} yields
\begin{equation}
 m L^{-P_2}w<v-F(u)\le Cme^{-c'L^2}+\tfrac12 m L^{-P_2}w .
\end{equation}
Decreasing the constant in the exponent to absorb fixed powers of $L$,
we obtain
\begin{equation}\label{sc:tinywidth}
                   w\le C e^{-c L^2},\qquad
              0<v-F(u)\le C m e^{-c L^2}.
\end{equation}
In the terminal case we already have $w\le C/L$, and $|v-F(u)|\le C m L^{-H_1}$.

Set $J=\lceil 10\log_2 L\rceil$. Pull back the interval in this way, retaining only
the indicated increasing branch at each step, as far as time $k-J$ or time zero,
whichever is later. Each preceding law is admissible. After $i$
inversions the width and the total loss of ranks satisfy
\begin{equation}
 |I_{k+1-i}|\le (C/L^2)^i w,\qquad
 |u_{k+1-i}-u|+|v_{k+1-i}-v|\le 2i Cme^{-cL^2}.
\end{equation}
Indeed, the estimates for perturbed endpoints apply inductively, since
$(J+1)e^{-cL^2}=o(1)$ and $C/L^2<1$. We have obtained intervals $I_j$
and ranks $u_j,v_j$ satisfying
\begin{equation}\label{sc:repeated}\begin{aligned}
 I_{k+1}=I,\qquad (u_{k+1},v_{k+1})&=(u,v),\qquad T_j(I_j)=I_{j+1},\\
 |I_j|&\le C L^{-3},\qquad
 |u_j-u|+|v_j-v|\le C m e^{-cL^2}\qquad (j\le k).
\end{aligned}\end{equation}
The map $T_j$ increases on $I_j$, and $X_j(v_j)\in I_j$ by left
continuity. In the ordinary case even $|I_{k+1}|$ is exponentially
small.

In the population case reaching time zero would give, by
\eqref{sc:gausslip} and the upper density bound in the relevant cells,
\begin{equation}
 CL^{-3}\ge |I_0|\ge X_{\mathrm G}(v_0)-X_{\mathrm G}(u_0)
 \gtrsim Y(v_0)-Y(u_0)
 \ge\frac{v_0-u_0}{Cm/L}\gtrsim L .
\end{equation}
For samples $k\ge J_\tau$ and, by \eqref{sc:localder},
$J\lesssim\log(1/\tau)=o(J_\tau)$. Thus, $k>J$ in both cases.
\par\pagebreak
\subsection{Two bounds for the rearranged quantiles}\label{sc:twoquant}

\subsubsection{A bound before the first violation}

Write $\lambda_j=(1-h)^j$, with $\lambda_0=1$, and
\begin{equation}
             \bar X_j(s)=\lambda_j X_{\mathrm G}(s)+(1-\lambda_j)Y(s).
\end{equation}
As in the proof of \eqref{sc:mainbranch}, $h>1/2$ with equality
allowed for the population. For $0\le j\le k$ and every $s$ interior
at any sufficiently small fixed level $\alpha$,
\begin{equation}\label{sc:coarsequant}
                 |X_j(s)-\bar X_j(s)|\lesssim_\alpha L(s).
\end{equation}
We use also the following bound at every rank, with $\overline f(s)=(1-s)^{-1}\int_s^1 f(t)\dd t$ denoting the upper average.
\begin{equation}\label{sc:globalupper}
 X_j(s)\le\lambda_j\overline{X_{q_0}}(s)+(1-\lambda_j)\overline {X_\nu}(s)
                         +C\sqrt{\log(C/(1-s))}.
\end{equation}
Use the probability space of initial labels, adjoining an independent
uniform variable to split atoms. For an event $E$ of probability $1-s$
and an integrable variable $W$ with quantile $X_W$, put $a=X_W(s)$.
Then
\begin{equation}
 \E[\ind_E W]\le (1-s)a+\E(W-a)_+
       =\int_s^1 X_W(t)\dd t .
\end{equation}
Let $Z_i$ be the position of a random label at step $i$.
Draw $W_i$ from the cross row at $Z_i$ using independent randomness.
For $E$ determined by the label and the splitting variable, the
second marginal condition gives
\begin{equation}
 \E[\ind_E\mathsf C_i(Z_i)]=\E[\ind_E W_i]
 \le\int_s^1 X_\nu(t)\dd t.
\end{equation}
For the self term use \eqref{sc:exacttail} to obtain
\begin{equation}
 \E[\ind_E |B_i(Z_i)|]\le\int_0^\infty\min(1-s,Ce^{-t^2})\dd t
 \lesssim (1-s)\sqrt{\log(C/(1-s))}.
\end{equation}
Take $E$ to consist of the top $1-s$ mass of positions at time $j$.
Iterating on this same set of labels gives
\begin{align}
 X_j(s)&\le\frac{\E[\ind_E Z_j]}{1-s}\notag\\
 &\le \lambda_j\overline{X_{q_0}}(s)+
 \sum_{i<j}h\lambda_{j-1-i}
 \left(\overline{X_\nu}(s)+C\sqrt{\log(C/(1-s))}\right).
\end{align}
This proves \eqref{sc:globalupper}. For samples, if
$1-s\ge e^{-1/\tau^{30}}$, then by the input tolerances
\begin{align}
 |\overline{X_{q_0}}(s)-\overline{X_{\mathrm G}}(s)|
   +|\overline{X_\nu}(s)-\overline Y(s)|
 &\le \frac{\|X_{q_0}-X_{\mathrm G}\|_2+\|X_\nu-Y\|_2}{1-s}\notag\\
 &\le \exp(\tau^{-30}-\tau^{-40})\le e^{-1/(2\tau^{40})}.
\end{align}
Here, we used the formula for $W_2$ on the line recalled in
Subsection~\ref{sc:iterations}.

We prove the upper bound in \eqref{sc:coarsequant}. First suppose
$\alpha\mu(1)\le 1-s\le2\alpha\mu(1)$, with $\alpha$ small enough
that $s\ge s_{n-1}$. By \eqref{sc:mills} and \eqref{sc:gausslip},
\begin{align}
 \overline{X_{\mathrm G}}(s)-X_{\mathrm G}(s)
 &\lesssim\overline Y(s)-Y(s)
 \lesssim\frac{1}{\tau U'(\tau Y(s))}\lesssim L(1),\\
 \sqrt{\log(C/(1-s))}&\lesssim_\alpha\sqrt{\log n}\lesssim L(1).
\end{align}
Here, we used \eqref{sc:endorders} and \eqref{sc:localder}.
Since $1-s\gtrsim_\alpha n^{-3}$, the empirical average errors
above are negligible. The claim follows from \eqref{sc:globalupper}.

For $1-s>2\alpha\mu(1)$ choose
\begin{equation}
                s'=s+\mu(s)e^{-c_1 L(s)^2}
\end{equation}
with $c_1>0$ small. Since $\mu(s)\le\mu(1)+\Lip(\mu)(1-s)$,
\begin{equation}
 1-s-\alpha\mu(s)\ge(1/2-\alpha\Lip(\mu))(1-s)
 \gtrsim_\alpha\mu(s).
\end{equation}
Thus, $s'$ is interior at level $\alpha$ for large $K$. By
\eqref{sc:localder} and \eqref{sc:spill},
\begin{align}
 |\{t<s':T_j(X_j(t))\ge H_j(X_j(s'))+hL(s)\}|
 &\le C\mu(s')e^{-cL(s)^2}\notag\\
 &\le\mu(s)e^{-c_1L(s)^2}=s'-s.
\end{align}
At least mass $s$ therefore lies below the indicated level, whence
\begin{align}
 X_{j+1}(s)
 &\le (1-h)X_j(s')+h \mathsf C_j(X_j(s'))+h L(s)\notag\\
 &\le (1-h)X_j(s')+h Y(s)+C_\alpha L(s).
\end{align}
For the second inequality we used \eqref{sc:crossbound},
\eqref{sc:levelmeans} and, by \eqref{sc:level} and \eqref{sc:gausslip},
\begin{equation}
 X_{\mathrm G}(s')-X_{\mathrm G}(s)\lesssim Y(s')-Y(s)
 =\int_s^{s'}\frac{\dd u}{P(Y(u))}
 \lesssim_\alpha (s'-s)\frac{L(s)}{\mu(s)}
 =L(s)e^{-c_1 L(s)^2}.
\end{equation}
Subtracting $\bar X_{j+1}(s)$ gives
\begin{equation}
 \frac{X_{j+1}(s)-\bar X_{j+1}(s)}{L(s)}
 \le (1-h)\frac{L(s')}{L(s)}
       \frac{X_j(s')-\bar X_j(s')}{L(s')}+C_\alpha .
\end{equation}
The coefficient is at most $1/2+o(1)$. Since
$\min(s,1-s)\gtrsim_\alpha n^{-3}\ge c_\alpha\tau^3$, the initial
quantile bound starts the induction. This proves the upper estimate.
Reflect at level $\alpha/2$ and take $t\uparrow s$ to obtain
\begin{equation}
 X_j(s)=\lim_{t\uparrow s}X_j(t+)
 \ge\lim_{t\uparrow s}\big(\bar X_j(t)-C_{\alpha/2}L(t)\big)
 =\bar X_j(s)-C_{\alpha/2}L(s).
\end{equation}
The smaller level allows $s$ to be either endpoint at level $\alpha$.

\subsubsection{The positions from repeated inversion}

For $k-J\le j\le k+1$ set $x_j=X_j(s_*)$. Then $x_j\in I_j$ by \eqref{sc:repeated}. We claim that, for $k-J\le j\le k$,
\begin{align}
 |\{t\notin (u_j,v_j): |X_j(t)-x_j|\le \rho_1 L\}|
                &\le C m L^{-20},\label{sc:buffer}\\
 \sup_{z\in I_j}|B_j(z)|&\lesssim_\rho L^{-3},\label{sc:packetB}\\
 \sup_{z\in I_j}|\mathsf C_j(z)-c_*|&\lesssim_\rho 1/L,\label{sc:packetC}\\
 x_{j+1}&=(1-h)x_j+h c_*+O_\rho(1/L).\label{sc:recurrence}
\end{align}
Here, $\rho_1>0$ depends only on $\rho$, the bars on rank sets denote Lebesgue
measure, and $B_j=\Id-\mathsf S_j$. For the ordinary case the right-hand side of
\eqref{sc:buffer} can be taken to be $C m L^{1-P_2}$.

Indeed,
\begin{equation}\label{sc:nearunit}
 |F(u_j)-v_j|+|F_-(v_j)-u_j|\le C m L^{-60},
\end{equation}
by \eqref{sc:modulus}, $F_-(F(u))=u$, and the choices of exponents, with
exponentially
small errors in the ordinary case. For the right half of \eqref{sc:buffer}, apply
\eqref{sc:test} from rank $u_j$ up through all positions at most $x_j+\rho_1 L$,
using the width bound in \eqref{sc:repeated}. Indeed, take $\rho_1$ small enough that
$2\rho_1 L\le R_0\min(L(u_j),L(v_j))$. Then
\begin{align}
 \Phi_{q_j}(x_j+\rho_1 L)-v_j
 &\le F(u_j)-v_j+2\rho_1 L\mu(u_j)L(u_j)^{-P_2}\notag\\
 &\le C m\big(L^{-60}+L^{1-P_2}\big)
\end{align}
by \eqref{sc:nearunit}. On reflection the difference $F(u_j)-v_j$
becomes $u_j-F_-(v_j)$, which obeys the same bound. In the ordinary
case both differences are exponentially small.

Here and below, $b$ denotes the self factor at step $j$. With $z\in I_j$,
\eqref{sc:localb} and \eqref{sc:repeated} give
\begin{align}
 m&\lesssim q_j(I_j)\le b(I_j)\sup_{I_j}g_b\lesssim\sqrt m\,b(I_j),\\
 g_b(z)&\ge e^{-|I_j|^2/2}b(I_j)\gtrsim\sqrt m .
\end{align}
Set $D_j=[x_j-\rho_1L,x_j+\rho_1L]$. Since all the ranks in
$(u_j,v_j)$ belong to $I_j$, for every unit interval $J'$ we have
\begin{equation}
 b(J'\cap(D_j\setminus I_j))^2\le e^{1/2}q_j(D_j\setminus I_j)
 \lesssim mL^{-20}.
\end{equation}
In the numerator of \eqref{sc:physical} we split the integral into
$I_j$, $D_j\setminus I_j$, and $\R\setminus D_j$. Summing over unit
intervals for the last two terms, by \eqref{sc:localb} we obtain
\begin{align}
 g_b(z)|B_j(z)|
 &\le |I_j| b(I_j)
   +C\sqrt m L^{-10}\sum_{l\ge0}(1+l)e^{-l^2/2}\notag\\
 &\quad+C\sqrt m\sum_{l\ge\rho_1 L/2}(1+l)e^{-l^2/2+Cl}
 \lesssim_\rho\sqrt m L^{-3}.
\end{align}
Dividing by $g_b(z)$ proves \eqref{sc:packetB}.

For $l=\inf I_j$ and $r=\sup I_j$,
\begin{equation}
 0\le \mathsf C_j(r)-\mathsf C_j(l)
 \le h^{-1}|I_{j+1}|+\mathsf S_j(r)-\mathsf S_j(l)
       \lesssim L^{-1},
\end{equation}
by \eqref{sc:denseS} and \eqref{sc:repeated}. For samples,
$|x_j|\le R_\tau/2$ by the interior rank bound at $s_*$. Hence,
$I_j\subset[-R_\tau,R_\tau]$. Applying \eqref{sc:crossbound}
from within $(u_j,v_j)$ gives
\begin{align}
 \mathsf C_j(l)&\le\lim_{t\downarrow u_j} A(t)+O_\rho(1/L)
                  = c_*+O_\rho(1/L),\\
 \mathsf C_j(r)&\ge\lim_{t\uparrow v_j} A_-(t)-O_\rho(1/L)
                  = c_*+O_\rho(1/L).
\end{align}
In both lines, \eqref{sc:nearunit} and the estimate for differences of means
in \eqref{sc:changes-of-mean} bound the change of mean by $CL\sqrt{L^{-60}}$.
The oscillation bound now gives \eqref{sc:packetC}. Also
\begin{equation}
 |x_{j+1}-(1-h)x_j-hc_*|
 \le |I_{j+1}|+h\big(|B_j(x_j)|+|\mathsf C_j(x_j)-c_*|\big)
 \lesssim_\rho L^{-1},
\end{equation}
since $x_{j+1},T_j(x_j)\in I_{j+1}$. Iteration yields
\begin{equation}\label{sc:xposition}
       x_k=\lambda_k X_{\mathrm G}(s_*)+(1-\lambda_k)c_*+O_\rho(1/L).
\end{equation}
Indeed, by \eqref{sc:coarsequant}, \eqref{sc:moving}, and
\eqref{sc:level},
\begin{align}
 |x_{k-J}-\lambda_{k-J}X_{\mathrm G}(s_*)-(1-\lambda_{k-J})c_*|
 &\lesssim L,\\
 |x_k-\lambda_kX_{\mathrm G}(s_*)-(1-\lambda_k)c_*|
 &\lesssim_\rho (1-h)^JL+\frac1L\sum_{i=0}^{J-1}(1-h)^i
 \lesssim L^{-1}.
\end{align}
For samples, and for a violation in the last cell in the population,
we may replace the right-hand side of \eqref{sc:xposition} by $c_*+O_\rho(1/L)$.
Indeed, by \eqref{sc:mills} and \eqref{sc:localder},
\begin{equation}
 \lambda_k|X_{\mathrm G}(s_*)-c_*|\lesssim
 \begin{cases}
 2^{-J_\tau}\tau^{-2}=o(L^{-1}) &\text{for samples},\\
 L_e^{-10}L_e\log n=o(L_e^{-1}) &\text{when }c_*=a_e,\ L=L_e .
 \end{cases}
\end{equation}

\subsubsection{A more precise estimate to the right}

We prove that for any fixed $R<\infty$ and ranks $s\ge v_k$ with $|Y(s)-c_*|\le R L$,
\begin{equation}\label{sc:sharpquant}
               X_k(s)-x_k\le 2(Y(s)-c_*)+O_{R,\rho}(1/L).
\end{equation}
To see why we need this precision, suppose that $h=1$ and that
$T_k(y)\in I$ for some $y$ to the right of $I_k$. In the critical
case of Subsection~\ref{sc:remote}, \eqref{sc:ell} gives
$\mathsf S(y)-y\ge\ell$ with $\ell\asymp L$. We shall find a rank
$s\ge v_k$ with $X_k(s)>y$ and
$Y(s)-c_*=\ell+O(1/\ell)$. Then \eqref{sc:sharpquant} and the
lower bound on $y-x_k$ proved there give
\begin{align}
 X_k(s)-y
 &\le 2\ell+C/\ell-\left(\ell+\frac{2\log\ell-C'}{\ell}\right)
 =\ell-\frac{2\log\ell-C-C'}{\ell}.
\end{align}
An error of order $(\log L)/L$ in \eqref{sc:sharpquant} could
cancel the logarithmic term on which the contradiction rests.

Fix $s$ as in \eqref{sc:sharpquant}. We first show that at $t=s$
and throughout $[v_j,s]$ when nonempty,
\begin{equation}\label{sc:goodranks}
   \mu(t)\asymp_R m,\qquad L(t)\asymp_R L,\qquad
   \min(t,1-t)\gtrsim_R m,\qquad
   c_R L\le Y(t)-c_*\le C_R L .
\end{equation}
Write $Y_-=Y(F(u)-\eta m)$ for $\eta>0$ small. By \eqref{sc:moving},
we have $Y(F(u))\ge c_*+2cL$ for an absolute $c>0$, also when
$F(u)=1$. Hence, by \eqref{sc:localp},
\begin{equation}
 F(u)-\Phi(c_*+cL)
 \ge\int_{c_*+cL}^{c_*+2cL} P(z)\dd z\ge c'm .
\end{equation}
Taking $\eta<c'$ gives $Y_-\ge c_*+cL$. Since $v_j\ge F(u)-o(m)$
by \eqref{sc:repeated} and the definition of $v$, this proves the
lower bound for $t\ge v_j$. For $v_j\le t\le s$, \eqref{sc:localp}
at $u$ and projection onto $[Y(s_1),Y(s_{n-1})]$ give
\begin{align}
 \min(t,1-t)&\ge\min_{\pm}\left|\int_{Y(t)}^{Y(t)\pm L}P(z)\dd z\right|
 \gtrsim_R m,\\
 |Y_{\cl}(t)-Y_{\cl}(u)|&\le |Y(t)-Y_{\cl}(u)|\lesssim_R L,\qquad
 \wh P(t)\asymp_R m/L .
\end{align}
This proves \eqref{sc:goodranks} by \eqref{sc:LM}. The bounds persist
under perturbations of the ranks by at most $CJme^{-cL^2}$, since
$P\gtrsim_R m/L$ within distance $L$ of $Y(t)$. In particular, we
can allow $s$ to lie below $v_j$ by such an amount.

Let $s'$ be any such perturbation of $s$. We first estimate the update for
ranks $v_j\le t\le s'$. From \eqref{sc:balanced} and \eqref{sc:crossbound},
\begin{equation}\label{sc:minuslinear}
 \begin{split}
 \mathsf C_j(X_j(t))&\le A(t)+O_{R,\rho}(1/L),\\
 A(t)&\le 2Y(t)-c_*-\kappa_R L\,(t-v_j)/m+O_R(1/L)
 \end{split}
\end{equation}
for some $\kappa_R>0$. For $t\ge s_1$, \eqref{sc:balanced} gives
$A(t)\le2Y(t)-A_-(t)$. If $t<s_1$, then by \eqref{sc:nearunit}
and $F(0)=s_1$,
\begin{equation}
 0<s_1-t\le F(u_j)-v_j\le CmL^{-60}.
\end{equation}
Since $P\gtrsim_R m/L$ within distance $L$ of $Y(t)$, we have
$Y(s_1)-Y(t)\lesssim_R L^{-59}$. By monotonicity of $A,A_-$ and
\eqref{sc:balanced} at $s_1$,
\begin{align}
 A(t)&\le A(s_1)=2Y(s_1)-A_-(s_1)\notag\\
 &\le 2Y(t)-A_-(t)+2\big(Y(s_1)-Y(t)\big)\notag\\
 &\le 2Y(t)-A_-(t)+C_R L^{-59}.
\end{align}

In either case, \eqref{sc:nearunit} gives
\begin{equation}
 F_-(t)\ge F_-(v_j)\ge u':=\max(0,u_j-CmL^{-60}),\qquad
 A_-(t)\ge\mean(u',t).
\end{equation}
By the cell moment bound up to $v_j$ and \eqref{sc:goodranks}
beyond it,
\begin{align}
 \int_{u'}^t |Y-c_*|^2&\lesssim_R m L^2+(t-v_j)L^2\lesssim_R mL^2,\\
 |\mean(u',t)-\mean(u_j,t)|
 &\lesssim_R L\left(\frac{u_j-u'}m\right)^{1/2}
 \lesssim_R L^{-29}.
\end{align}
Here, $t-v_j\lesssim_R m$ follows by integrating $P$ between $Y(v_j)$
and $Y(t)$, and $t-u_j\gtrsim m$.
The density on the interval of target positions from $Y(u_j)$ to $Y(t)$ is at most
$C_Rm/L$, by the original cell bounds up to $Y(v_j)$ and \eqref{sc:localp}
thereafter. Thus, for $u_j<w<t$,
\begin{equation}
 t-w=\int_{Y(w)}^{Y(t)} P(z)\dd z
 \le \frac{C_Rm}{L}\big(Y(t)-Y(w)\big).
\end{equation}
It follows that
\begin{align}
 \partial_t\mean(u_j,t)
 &=\frac{1}{(t-u_j)^2}\int_{u_j}^t\big(Y(t)-Y(w)\big)\dd w\notag\\
 &\ge\frac{L}{C_Rm(t-u_j)^2}\int_{u_j}^t(t-w)\dd w
 =\frac{L}{2C_Rm}.
\end{align}
Integrating from $v_j$ to $t$ and using
$\mean(u_j,v_j)=c_*+O(L^{-20})$, we obtain
\begin{align}
 A_-(t)&\ge\mean(u_j,t)-C_RL^{-29}\notag\\
 &\ge c_*+\kappa_R L(t-v_j)/m-C_RL^{-20}.
\end{align}
This proves \eqref{sc:minuslinear}.

\subsubsection{The contribution of the self displacement}
It is important to retain the negative term in \eqref{sc:minuslinear}.
The estimate that we have for the positive part of $B_j$ will in
general cost more than $1/L$ if we drop this term.

Consider first those $t$ with $\mathsf C_j(X_j(t))\ge A(t)-\eta L(t)$, with $\eta$
from \eqref{sc:denseright} at the fixed level in \eqref{sc:goodranks}. For
$z=X_j(t)$,
we then have
\begin{equation}
           \Phi_{q_j}(z+C_R/L)-t\ge c_R m .
\end{equation}
Since $t\ge v_j$, all these ranks are outside $(u_j,v_j)$,
including those at the same position $z$. If $z\le x_j+\rho_1L/2$,
then $z\ge x_j$ and \eqref{sc:buffer} would give
\begin{equation}
 c_Rm\le\Phi_{q_j}(z+C_R/L)-t
 \le\Phi_{q_j}(x_j+\rho_1L)-v_j\le CmL^{-20}.
\end{equation}
Hence, $z>x_j+\rho_1L/2$. As in the proof of \eqref{sc:packetB},
the mass on $[z,z+C_R/L]$ gives $g_b(z)\gtrsim_R\sqrt m$.
Excluding the atom at $z$, whose contribution to the numerator
in \eqref{sc:physical} vanishes, gives
\begin{equation}
 q_j([z-\rho_1L/4,z))\le\Phi_{q_j}(z-)-v_j\le t-v_j .
\end{equation}
Thus, $b(I)\lesssim\sqrt{t-v_j}$ for every unit subinterval there.
Discarding the negative part of the numerator in \eqref{sc:physical}
and using \eqref{sc:localb} farther to the left, we find
\begin{align}
 B_j(z)&\le C_R
 \sqrt{\frac{t-v_j}{m}}\sum_{l\ge0}(l+1)e^{-l^2/2}
 +C_R\sum_{l\ge\rho_1 L/8}(l+1)e^{-l^2/2+Cl}\notag\\
 &\le C'_R\sqrt{(t-v_j)/m}+O_{R,\rho}(e^{-c_\rho L^2}).
\end{align}
Writing $a=(t-v_j)/m$, we consequently have
\begin{align}
 \mathsf C_j(z)+B_j(z)
 &\le 2Y(t)-c_*-\kappa_R La+C_R\sqrt a+O_{R,\rho}(1/L)\notag\\
 &\le 2Y(t)-c_*+\frac{C_R^2}{4\kappa_R L}
 -\kappa_R L\left(\sqrt a-\frac{C_R}{2\kappa_R L}\right)^2
 +O_{R,\rho}(1/L).
\end{align}
Thus,
\begin{equation}\label{sc:sumtwo}
         \mathsf C_j(X_j(t))+B_j(X_j(t))
                      \le 2Y(t)-c_*+O_{R,\rho}(1/L).
\end{equation}
For the other $t$, this holds whenever $B_j(X_j(t))\le\eta L(t)$. By
\eqref{sc:selftail}, the exceptional mass is at most $C_R m e^{-c_R L^2}$. For the
length of the rank interval in this application, $s'-v_j\lesssim_R m$ follows from
\eqref{sc:localp} and \eqref{sc:goodranks}.

\subsubsection{Rearranging the output and iterating}
For ranks below $v_j$, we use the cut at $X_j(v_j)$, which belongs to
$I_j$ by left continuity. By \eqref{sc:packetC}, \eqref{sc:recurrence},
and \eqref{sc:repeated},
\begin{equation}
 H_j(X_j(v_j))=(1-h)x_j+h c_*+O_\rho(1/L)
              =x_{j+1}+O_\rho(1/L).
\end{equation}
Take $D=(Y(s)-c_*)/2\gtrsim_R L$ in \eqref{sc:spill}. Since
$h\ge 1/2$, this gives
\begin{equation}\label{sc:otherside}
       T_j(X_j(t))\le x_{j+1}+h(Y(s)-c_*)
\end{equation}
except for mass at most $C_Rm e^{-c_R L^2}$. All constants are uniform over $k-J\le j<k$.

Choose $c'>0$ so small that $\delta=me^{-c'L^2}$ dominates the
total exceptional mass at each step and $\max_j|v_j-v_k|$.
For $s_0=s+i\delta$, $0\le i<J$, put $s'=s_0+\delta$. Then
\begin{equation}
 s'\ge v_k+\delta\ge v_j,\qquad
 0\le Y(s')-Y(s)\lesssim_R \frac{L}{m}J\delta\le e^{-c''L^2}
\end{equation}
by \eqref{sc:goodranks}. Consequently, all but at most $\delta$ of
the mass below rank $s'$ satisfies
\begin{align}
 T_j(X_j(t))-x_{j+1}
   &\le (1-h)(X_j(s')-x_j)+2h(Y(s)-c_*)+O_{R,\rho}(1/L).
\end{align}
Indeed, on $[v_j,s']$ use \eqref{sc:sumtwo} in \eqref{sc:rescaledT} and subtract
\eqref{sc:recurrence}. On the rest use \eqref{sc:otherside} and $X_j(s')\ge x_j$.
Counting these labels gives
\begin{equation}
 X_{j+1}(s_0)-x_{j+1}\le
    (1-h)(X_j(s_0+\delta)-x_j)+2h(Y(s)-c_*)+O_{R,\rho}(1/L).
\end{equation}
Start at $j+1=k$, $s_0=s$ and iterate back $J$ times, increasing
the rank by $\delta$ at each step. This gives
\begin{align}
 X_k(s)-x_k
 &\le (1-h)^J\big(X_{k-J}(s+J\delta)-x_{k-J}\big)\notag\\
 &\quad +2\big(1-(1-h)^J\big)(Y(s)-c_*)
             +O_{R,\rho}\big(1/(hL)\big).
\end{align}
Put $t=s+J\delta$. By \eqref{sc:coarsequant},
\eqref{sc:goodranks}, \eqref{sc:level}, and \eqref{sc:gausslip},
\begin{align}
 X_{k-J}(t)-x_{k-J}
 &\le\bar X_{k-J}(t)-\bar X_{k-J}(s_*)+C_R L\notag\\
 &\lesssim_R Y(t)-Y(s_*)+L\lesssim_R L .
\end{align}
Its coefficient is at most $L^{-10}$. Since $h\ge1/2$ and $Y(s)>c_*$,
this proves \eqref{sc:sharpquant}. At $h=1$, the preceding quantile
drops out after one step. The factor two comes from the midpoint
relation \eqref{sc:balanced} in the estimate for $A(t)$.

\subsection{Excluding a distant branch}\label{sc:remote}

Return to time $k$ and put $x=x_k$, $q=q_k$, $X=X_k$. We show
\begin{equation}
 T(y)\in I\quad\Longrightarrow\quad x_-<y<x_+
\end{equation}
for all $y$ in the population case and for $|y|\le R_\tau$ with
samples. Consider $y\ge x_+$. To offset the increase of the cross
mean, the self mean must lie far to the right of $y$. This forces
a gap of exponentially small mass around $y$, then a lower bound on
$y-x$ incompatible with \eqref{sc:sharpquant}.

Reflection takes $F,F_-$ to the maps
\begin{equation}
 F^{\rm ref}(s)=1-F_-(1-s),\qquad F_-^{\rm ref}(s)=1-F(1-s).
\end{equation}
In particular,
\begin{align}
 F^{\rm ref}(1-v_j)-(1-u_j)&=u_j-F_-(v_j),\\
 F_-^{\rm ref}(1-u_j)-(1-v_j)&=v_j-F(u_j),\\
 \mean^{\rm ref}(1-v_j,1-u_j)&=-\mean(u_j,v_j)=-c_*+O(L^{-20}).
\end{align}
Thus, \eqref{sc:nearunit} holds in the reflected orientation.
Since the scales at $u_j,v_j$ are comparable, we may keep $m,L,J$
and the bound $(1-h)^J\le L^{-10}$. For \eqref{sc:sharpquant},
the required lower bound on the upper endpoint follows from
\begin{equation}
 1-u_j=F^{\rm ref}(1-v_j)+O(mL^{-60})
       \ge F^{\rm ref}(0)-CmL^{-60}.
\end{equation}
In case of a jump, the reflected middle quantile need not equal $-x_j$.
Since $s_*$ is strictly inside the assigned ranks,
\begin{equation}
 X_j^{\rm ref}(1-s_*)=-X_j(s_*+)\in-I_j,\qquad
 |X_j^{\rm ref}(1-s_*)+x_j|\le |I_j|.
\end{equation}
At the upper rank of the interval we take the left limit in the current
orientation. In the reflected terminal case $1-v=4\eta_e$ and
$1-u=1-s_e$ is the first cut. No strict violation in the reversed
orientation is required.

Suppose, then, that $y$ lies in the indicated range, $y\ge x_+$, and $T(y)\in I$. Put
\begin{equation}
              D=y-x,\qquad r=\Phi_q(y),\qquad t=\mathsf C^\circ(y).
\end{equation}
In particular, $r\ge v_k$ since $I_k$ lies strictly to the left of
$x_+$. Recall that $x_*$ is the center of the increasing branch at
time $k$. By \eqref{sc:trim} and $T(x)\in I$,
\begin{equation}
 h|\mathsf C(x_*)-\mathsf C(x)|
 \le |H(x_*)-H(x)|\le hD_{\rm tr}+w+h|B(x)|\lesssim1,
\end{equation}
where we used \eqref{sc:packetB}. Thus, \eqref{sc:errors},
\eqref{sc:packetC} and, for samples, \eqref{sc:approxC} give
$t-c_*\ge cL$. Since $T(x),T(y)\in I$, by \eqref{sc:rescaledT},
\begin{equation}
 w\ge T(y)-T(x)=(1-h)D+h\big(\mathsf C(y)-\mathsf C(x)\big)
                 -h\big(\mathsf S(y)-y\big)-hB(x).
\end{equation}
Dividing by $h$ and using $w\lesssim 1/L$, \eqref{sc:packetB},
and \eqref{sc:packetC}, we obtain
\begin{equation}\label{sc:ell}\begin{aligned}
 \mathsf S(y)-y&\ge \frac{1-h}{h}D+\mathsf C(y)-\mathsf C(x)-B(x)-w/h
            \ge \ell,\\
 \ell&=t-c_* - C_1/L\ge c L ,
\end{aligned}\end{equation}
for a fixed sufficiently large $C_1$ depending on $\rho$. Constants in what follows may depend on $\rho$.

\subsubsection{A gap and a target rank}

In terms of the self factor, \eqref{sc:ell} states
\begin{align}
 \int_{v<\ell}(\ell-v)e^{-v^2/2}\,b(y+\dd v)
 \le \int_{v>\ell}(v-\ell)e^{-v^2/2}\,b(y+\dd v)
 =:I_+ .\label{sc:signed}
\end{align}
Here, $b(y+\dd v)$ denotes the translate of the measure $b$. By the unit
interval bounds \eqref{sc:localb} at $y$,
\begin{align}
 I_+&\le C\sqrt{\mu(r)}\, e^{-\ell^2/2+C\ell}/\ell,\label{sc:roughplus}\\
 q([y-\ell/2,y+\ell/2])&\le C\mu(r)e^{-c\ell^2}.\label{sc:gap}
\end{align}
For the first bound divide $v-\ell\ge0$ into unit intervals.
For $v-\ell\in[0,1]$ use
$(v-\ell)e^{-\ell(v-\ell)}\le1/(e\ell)$. By \eqref{sc:localb},
\begin{equation}
 I_+\le C\sqrt{\mu(r)}\,e^{-\ell^2/2+C\ell}
 \left(\frac1\ell+\sum_{j\ge1}(j+1)e^{-\ell j-j^2/2+Cj}\right).
\end{equation}
The parentheses are $O(1/\ell)$. With $G=[y-\ell/2,y+\ell/2]$,
\eqref{sc:signed} gives
\begin{align}
 \tfrac\ell2 e^{-\ell^2/8}b(G)
 &\le I_+\le C\sqrt{\mu(r)}\,e^{-\ell^2/2+C\ell}/\ell,\\
 \sup_G g_b&\le C\sqrt{\mu(r)}
    \sum_{j\in\mathbb Z}e^{C|j|-(|j|-1-\ell/2)_+^2/2}
    \le C\sqrt{\mu(r)}\,e^{C'\ell},\\
 q(G)&\le b(G)\sup_G g_b\le C\mu(r)e^{-c\ell^2}.
\end{align}

We claim
\begin{align}
 |r-\Phi(t)|&\lesssim P(t)/\ell,\qquad
 s=r+P(t)/\ell<1,\label{sc:rt}\\
 |Y(r)-t|+|Y(s)-t|&\lesssim 1/\ell,\qquad
                      X(s)> y+\ell/2 .\label{sc:ys}
\end{align}
To see this, let $(X',Y')$ have the cross plan at time $k$ with the true target $P$, including for a sampled source. Then
\begin{equation}
 r-\Phi(t)=\PP(X'\le y,Y'>t)-\PP(X'>y,Y'\le t).
\end{equation}
For the first probability outside the gap, multiply by $\lambda_y((-\infty,t])\ge
c_0$, using the conditional law at $y$ in \eqref{sc:halfmass}. Swap the two outputs
by \eqref{sc:swap} with $\Delta=\ell/2$. We obtain
\begin{align}
 c_0 \PP(X'\le y-\ell/2,Y'>t)
   &\le \int_{-\infty}^t e^{-(\ell/2)(t-z)}P(z)\dd z .
\end{align}
For the other probability we multiply by $\lambda_y([t,\infty))$
and interchange the outputs on the right. Thus,
\begin{equation}
 c_0\PP(X'\ge y+\ell/2,Y'\le t)
 \le \int_t^\infty e^{-(\ell/2)(z-t)}P(z)\dd z.
\end{equation}
Both bounds are at most $C P(t)/\ell$ by the tangent to $\log P$ at $t$, since
\begin{equation}\label{sc:scoret}
              \tau |U'(\tau t)|\le C/L+2\tau^2|t-c_*|=o(\ell)
\end{equation}
by \eqref{sc:localp} at $c_*$. This and \eqref{sc:gap} give
\begin{equation}
        |r-\Phi(t)|\le C P(t)/\ell+C\mu(r)e^{-c\ell^2}.
\end{equation}
By \eqref{sc:logp} and clipping,
\begin{equation}\label{sc:stats}
 \left|\log\frac{P(t)}{m/L}\right|
       +\left|\log\frac{\mu(\Phi(t))}{m}\right|
          \lesssim 1+\ell/L+\tau^2\ell^2=o(\ell^2).
\end{equation}
Indeed, clipping $t$ moves its projection by at most $|t-Y_{\cl}(u)|$ from
$Y_{\cl}(u)$. Since $\Lip(\mu)\lesssim1$,
\begin{equation}
 \mu(r)\le \mu(\Phi(t))+C P(t)/\ell+C\mu(r)e^{-c\ell^2}.
\end{equation}
For $\ell$ large, $Ce^{-c\ell^2}\le1/2$. Hence, by
\eqref{sc:stats} and $L\lesssim\ell$,
\begin{align}
 \mu(r)&\le 2\mu(\Phi(t))+C P(t)/\ell\le m e^{o(\ell^2)},\\
 \frac{\ell\,\mu(r)}{P(t)}
 &\le \frac{2\ell\,\mu(\Phi(t))}{P(t)}+C
 \le 2\ell L e^{o(\ell^2)}+C\le e^{o(\ell^2)} .
\end{align}
Multiplying the second estimate by $e^{-c\ell^2}$ gives
\begin{equation}\label{sc:murupper}
          \mu(r)\le m e^{o(\ell^2)},\qquad
          \mu(r)e^{-c\ell^2}=o(P(t)/\ell)
                      \quad\text{for any fixed }c>0 .
\end{equation}
Substituting in the bound for $|r-\Phi(t)|$ proves the first
inequality in \eqref{sc:rt}. For each fixed $A>0$,
\eqref{sc:scoret} and the curvature bound give
\begin{equation}
 \Phi(t\pm A/\ell)=\Phi(t)\pm (1+o(1))\,A P(t)/\ell .
\end{equation}
Choose $A>C+2$, where $C$ is the constant in the first inequality
of \eqref{sc:rt}. Then for $\ell$ sufficiently large,
\begin{equation}
 \Phi(t-A/\ell)<r<s=r+P(t)/\ell<\Phi(t+A/\ell)<1 .
\end{equation}
This proves the bounds on $Y(r)$ and $Y(s)$ in \eqref{sc:ys}.
On the source side, \eqref{sc:gap} and \eqref{sc:murupper} give
\begin{equation}
 \Phi_q(y+\ell/2)\le r+C\mu(r)e^{-c\ell^2}
                <r+P(t)/\ell=s.
\end{equation}
This proves \eqref{sc:ys}, including the strict inequality for $X(s)$
in the presence of atoms.

The short interval $I_k$ has $b$ mass at least $c\sqrt m$, as seen in the proof of
\eqref{sc:packetB}. Thus, \eqref{sc:signed}, \eqref{sc:roughplus}, and
\eqref{sc:murupper} imply
\begin{equation}\label{sc:Drough}
                    D\ge (1-o(1))\ell .
\end{equation}
Indeed, if $D\le(1-\delta)\ell$ for some fixed $\delta>0$, the contribution to
the left-hand side from $I_k$ is at least
\begin{equation}
             c\sqrt m\,\ell \exp\big(-(1-\delta/2)^2\ell^2/2\big),
\end{equation}
using \eqref{sc:repeated}. This is larger than \eqref{sc:roughplus}.

\subsubsection{Reduction to a comparable length}

We can assume $\ell\le R L$ for some fixed $R$, passing to a subsequence. Otherwise
take $\ell/L\to\infty$. We first show $L(s)=o(\ell)$. If instead $L(s)\ge c\ell$
along a subsequence, then \eqref{sc:localder} gives
\begin{equation}
            \tau \ell\lesssim 1,\qquad
            \tau |U'(\tau Y_{\cl}(s))|\lesssim1/\ell .
\end{equation}
By projection, \eqref{sc:ell}, and \eqref{sc:ys},
\begin{align}
 |Y_{\cl}(s)-Y_{\cl}(u)|&\le |Y(s)-Y_{\cl}(u)|\lesssim\ell,\\
 \left|\log\frac{\wh P(u)}{\wh P(s)}\right|
 &\lesssim \tau|U'(\tau Y_{\cl}(s))|\ell+\tau^2\ell^2\lesssim1 .
\end{align}
Hence, $L(s)\asymp L=o(\ell)$, a contradiction.

If $s$ is interior at a fixed sufficiently small level, \eqref{sc:coarsequant} gives
\begin{equation}
         X_k(s)\le\lambda_k X_{\mathrm G}(s)+(1-\lambda_k)Y(s)+o(\ell).
\end{equation}
Otherwise $s$ must be in the upper terminal cell. Indeed,
\begin{equation}
 s\ge v_k\ge F(u)-CmL^{-60}
 \ge(1-CL^{-60})F(u)\ge s_1/2\gtrsim\mu(0).
\end{equation}
Here, we used $F(u)\gtrsim m$. We will use \eqref{sc:globalupper}.
For samples, replacing its two upper averages by the population
averages requires $1-s\ge e^{-1/\tau^{30}}$.

To check this, let $(Z,W)$ have the cross plan with the true target
in the original units. Write $\lambda_z$ for the conditional law
of $W$ given $Z=z$. Since
\begin{equation}
 \E\left[|Z|^2+\int e^{cw^2}\dd\lambda_Z(w)\right]
 =\E|Z|^2+\int e^{cw^2}p(w)\dd w\le C,
\end{equation}
we can choose $|x_0|\le C'$ with $\int e^{cw^2}\dd\lambda_{x_0}(w)\le C'$.
Put $\psi(a)=\log\int e^{aw}\dd\lambda_{x_0}(w)$. Jensen's inequality
and $aw\le cw^2+a^2/(4c)$ give
\begin{equation}
 -C|a|\le\psi(a)\le C(1+a^2).
\end{equation}
Using convexity and the two secants from $a$ to $a\pm(1+|a|)$ gives
$|\psi'(a)|\le C(1+|a|)$. Thus, by \eqref{gibbs} and $|y|\le R_\tau$,
\begin{equation}
 |t|=\tau^{-1}\left|\psi'\left(\frac{\tau y-x_0}{\tau^2}\right)\right|
 \lesssim \tau^{-1}\big(1+\tau^{-2}+\tau^{-1}R_\tau\big)
 \lesssim\tau^{-12}.
\end{equation}
By \eqref{sc:ys}, $|Y(s)|\lesssim\tau^{-12}$. The quadratic upper bound
on $U$ therefore gives $1-s\ge e^{-C\tau^{-22}}\ge e^{-1/\tau^{30}}$,
as claimed.

The upper target
average exceeds $Y(s)$ by at most $C/(\tau U'(\tau Y(s)))\lesssim L(1)=L(s)$, and
similarly for $X_{\mathrm G}$ by \eqref{sc:gausslip}. Also
\begin{equation}
 \sqrt{\log(C/(1-s))}\lesssim1+\tau |Y(s)|
        \lesssim 1+\sqrt{\log(2+L)}+\tau \ell=o(\ell)
\end{equation}
by the tail estimates, \eqref{sc:localp} at $c_*$, and \eqref{sc:ys}. This
proves the claimed bound. Subtract \eqref{sc:xposition} to find
\begin{align}
 X_k(s)-x
 &\le\lambda_k(X_{\mathrm G}(s)-X_{\mathrm G}(s_*))+
                (1-\lambda_k)(Y(s)-c_*)+o(\ell)\notag\\
 &\le (1+o(1))\ell .
\end{align}
Here, $\lambda_k\le L^{-10}$ since $k>J$, and $X_{\mathrm G}(s)-X_{\mathrm
G}(s_*)\lesssim
Y(s)-Y(s_*)=O(\ell)$ by \eqref{sc:gausslip}. On the other hand,
\eqref{sc:ys} and \eqref{sc:Drough} give
\begin{equation}
 X_k(s)-x>D+\ell/2\ge(3/2-o(1))\ell,
\end{equation}
a contradiction.

\subsubsection{The logarithmic correction to the distance between preimages}

We now have $\ell\asymp L$ and may use constants depending on the bound for this
ratio. Since $s>r\ge v_k$, \eqref{sc:ys} and \eqref{sc:sharpquant} yield
\begin{equation}\label{sc:twol}
          X(s)-x\le2(Y(s)-c_*)+O(1/L)\le 2\ell+C/\ell .
\end{equation}
In particular, $D\le 3\ell$, $P(t)\asymp m/L$, and $\mu(r)\asymp m$ by
\eqref{sc:localp} and \eqref{sc:ys}. We can sharpen \eqref{sc:roughplus} to
\begin{equation}\label{sc:fineplus}
                    I_+\le C\sqrt m\, e^{-\ell^2/2}/\ell .
\end{equation}
For $\ell<v\le2\ell$, we have $|y+v-x|\le5\ell\lesssim L$.
Use \eqref{sc:wideb} at $x$ on the successive unit intervals to the
right of $y+\ell$. Beyond $2\ell$, use \eqref{sc:localb} at $y$.
As in the proof of \eqref{sc:roughplus}, the two contributions satisfy
\begin{align}
 \int_{\ell<v\le2\ell}(v-\ell)e^{-v^2/2}b(y+\dd v)
 &\le C\sqrt m\,e^{-\ell^2/2}
 \left(\frac1\ell+\sum_{j\ge1}(j+1)e^{-\ell j-j^2/2}\right),\\
 \int_{v>2\ell}(v-\ell)e^{-v^2/2}b(y+\dd v)
 &\le C\sqrt m\sum_{j\ge0}(\ell+j+1)e^{-(2\ell+j)^2/2+C(2\ell+j)}\notag\\
 &\le C\sqrt m\,e^{-\ell^2}.
\end{align}
This proves \eqref{sc:fineplus}.

If we used only $D\ge(1-o(1))\ell$ in \eqref{sc:twol}, we would
obtain $X(s)-y\le(1+o(1))\ell$. This would allow the entire mass
between $y$ and $X(s)$ to lie beyond the sign change in
\eqref{sc:signed}. We now quantify how far to its left that mass lies.

The contribution of $I_k$ to the left-hand side of \eqref{sc:signed} is
at least $c\sqrt m\,\ell e^{-D^2/2}$ because $D|I_k|=O(L^{-2})$.
Comparison with \eqref{sc:fineplus} gives
\begin{equation}
 c\sqrt m\,\ell e^{-D^2/2}
 \le C\sqrt m\,\ell^{-1}e^{-\ell^2/2},
 \qquad
 e^{(D^2-\ell^2)/2}\ge c\ell^2 .
\end{equation}
Taking logarithms yields
\begin{equation}
         D^2\ge\ell^2+4\log\ell-C,\qquad
         D\ge\ell+\frac{2\log\ell-C'}{\ell}.
\end{equation}
For the second inequality square the right-hand side and take $C'$ sufficiently
large, using $(\log\ell)^2/\ell^2=o(1)$. Consequently, \eqref{sc:twol} gives
\begin{equation}\label{sc:shortfall}
       0<X(s)-y\le\ell-\frac{2\log\ell-C''}{\ell}.
\end{equation}
The interval $[y,X(s)]$ contains enough mass to contradict
\eqref{sc:signed}. Indeed, since $\Phi_q(y)=r$ and
$\Phi_q(X(s))\ge s$, we have
\begin{equation}
 C\sqrt m\, b((y,X(s)])\ge q((y,X(s)])
 =\Phi_q(X(s))-\Phi_q(y)\ge s-r
 =\frac{P(t)}{\ell}\gtrsim\frac m{\ell^2}.
\end{equation}
The first inequality follows from $q=g_b b$ and \eqref{sc:wideb},
since $X(s)-x\le3\ell$ and $\ell\asymp L$. Put $a=2\log\ell-C''$.
For $0\le v\le X(s)-y$, we have $\ell-v\ge a/\ell$ by
\eqref{sc:shortfall}. Consequently,
\begin{align}
      (\ell-v)e^{-v^2/2}
       &\ge \frac{a}{\ell}\exp\!\left(
                 -\frac{\ell^2}{2}+a-\frac{a^2}{2\ell^2}\right)\notag\\
       &\gtrsim \ell\log\ell\, e^{-\ell^2/2}.
\end{align}
Thus, the left-hand side of \eqref{sc:signed} is at least
\begin{equation}
            c\sqrt m\,\frac{\log\ell}{\ell}e^{-\ell^2/2}.
\end{equation}
The factor $\log\ell$ contradicts \eqref{sc:fineplus}. This excludes
a second preimage in the specified range of $y$, on either side.

\subsubsection{The inverse of a longer interval in the last cell}

For both kinds of violation put $A_0=a_e+b_e\kappa_0 L_e$.
In the terminal case we must exclude returns to the larger
interval $[\inf I,A_0]$.
We claim that
\begin{equation}\label{sc:wedgeref}
          T(y)>A_0\qquad (y\ge x_+)
\end{equation}
in the same range of $y$. By \eqref{sc:mainbranch},
\eqref{sc:recurrence}, and \eqref{sc:xposition},
\begin{equation}
 T(x_+)-A_0\ge cL+x_{k+1}-A_0
 \ge cL-b_e\kappa_0L_e-O_\rho(L_e^{-1})\gtrsim L
\end{equation}
for small $\kappa_0$, since $L=L_e$. Suppose instead that
$T(y)\le A_0$ for some $y>x_+$. With $\ell$ as in \eqref{sc:ell},
\begin{equation}
 \mathsf S(y)-y\ge\ell-\frac{A_0-\inf I}{h}
 \ge \ell-4\kappa_0 L_e-O_\rho(1/L_e)\ge\ell/2.
\end{equation}
The lower bound $\ell\ge cL$ is independent of $\kappa_0$.
Repeating the proofs of \eqref{sc:gap} and \eqref{sc:rt} with $\ell/2$ in
the signed moment and separation $\ell/4$ in \eqref{sc:swap}, we obtain
\begin{align}
 q([y-\ell/4,y+\ell/4])&\lesssim\mu(r)e^{-c\ell^2},\\
 |r-\Phi(t)|&\lesssim P(t)/\ell,\qquad
 X(r+P(t)/\ell)>y+\ell/4 .
\end{align}
If $\ell/L$ stays bounded, then $P(t)\asymp m/L$ by
\eqref{sc:localp}. Since $r\ge v_k\ge1-5\eta_e$,
\begin{equation}
 m\lesssim\int_t^{t+L}P(z)\dd z\le1-\Phi(t)
 \le5\eta_e+CP(t)/\ell\lesssim m(L_e^{-H_1}+L^{-2})=o(m).
\end{equation}
If $\ell/L\to\infty$, then $\mathsf S(y)-y\ge\ell-O(L)=(1-o(1))\ell$.
Using this lower bound in the proof of \eqref{sc:Drough} gives
$D\ge(1-o(1))\ell$. With $s=r+P(t)/\ell$, the preceding reduction
now gives
\begin{equation}
 (1+o(1))\ell\ge X(s)-x>D+\ell/4\ge(5/4-o(1))\ell .
\end{equation}
This final contradiction proves \eqref{sc:wedgeref}.

In the terminal case the entire interval $[\inf I,A_0]$ is covered
by the increasing branch, since $T(x_+)-A_0\ge cL$ and
$T(x_-)<\inf I$. Its inverse on this branch contains $I_k$ and has
length at most
\begin{equation}
 \frac{A_0-\inf I}{cL^2}
 \le \frac{2\kappa_0 L_e+C_\rho/L_e}{cL^2}
 \le \frac1{L_e}.
\end{equation}
Here, we use \eqref{sc:mainbranch} and fix $\kappa_0$ small enough
once and for all, for both population and samples. The output ranks in
$[\inf I,A_0]$ extend from $s_e$ through $1-\eta_e$ by the two
inequalities in \eqref{sc:terminal-ranks} at time $k+1$.

\subsubsection{Exclusion of returns from \texorpdfstring{$|y|>R_\tau$}{|y| > R(tau)} in the empirical case}
It remains to exclude returns to $I$ from $|y|>R_\tau$ for samples.
Consider an ordinary violation with $v\le1-3\eta_e$.
Since $k\ge J_\tau$, \eqref{sc:xposition} and \eqref{sc:recurrence}
give $\sup I=x_k+O_\rho(1/L)$. By the stronger form of
\eqref{sc:buffer} and \eqref{sc:repeated},
\begin{align}
 q_k((\sup I,\infty))&\ge q_k((x_k+\rho_1L,\infty))\notag\\
 &\ge 1-v_k-CmL^{1-P_2}\ge1-v-C'mL^{1-P_2}.
\end{align}
If $1-v\ge cm$, this is at least $cm/2$. Otherwise $v$ is in
the last cell for $c$ small enough, since any intervening full
cell has mass comparable to $m$. Thus, $m\asymp m_e$, $L\asymp L_e$, and
\begin{equation}
 \frac{mL^{1-P_2}}{1-v}\lesssim
 \frac{m_eL_e^{1-P_2}}{3\eta_e}\lesssim L_e^{1-P_2+H_1}=o(1).
\end{equation}
By \eqref{sc:LM}, \eqref{sc:localder}, and $n\le1/\tau$,
\begin{equation}
  m\gtrsim n^{-3}\ge\tau^3,\qquad
  \eta_e=m_e L_e^{-H_1}\gtrsim_{H_1}\tau^{3+H_1}.
\end{equation}
Taking $P_0=2H_1+100$ gives
\begin{equation}
 |\sup I|\lesssim\tau^{-2},\quad
 q_k((\sup I,\infty))\ge\tau^{P_0}
 \quad\Longrightarrow\quad T_k(y)>\sup I\quad(y\ge R_\tau)
\end{equation}
by \eqref{sc:barrierS}. Reflect when $u$ is at least three times
the corresponding left $\eta_e$. For a violation in the right
terminal cell the weaker bound in \eqref{sc:buffer} suffices on
the left, since $u-CmL^{-20}=s_e-o(1)\to1$.

There can be at most one side left to treat, since $v-u\lesssim 1/n$. Take it to be
the right side. In an ordinary violation on that side the original orientation could
have been reversed. In either orientation we have $u<s_e$, since the rank interval of
an ordinary violation has $g$-length strictly greater than one. The two cases are
\begin{equation}
 \begin{array}{lll}
  u<s_e,&v>1-3\eta_e&\text{in the ordinary case},\\
  u=s_e,&v=1-4\eta_e&\text{in the terminal case}.
 \end{array}
\end{equation}
In both cases we already
know that every position to the left of the inverse interval $I_k$ maps strictly
below $I$ by continuity and the absence of a left crossing. Thus, the rank assignment
to $I_k$ may begin at $u$ with no loss. Its upper endpoint can still be taken at
$v-Cm e^{-cL^2}$. In the ordinary case this is larger than $1-4\eta_e$, as $L\asymp
L_e$ here.

In the terminal case the upper endpoint $v-Cm e^{-cL^2}$ may be slightly smaller
than $1-4\eta_e$. We therefore take the inverse on the increasing
branch of the larger interval $[\inf I,A_0]$, and call it $J^+$.
By \eqref{sc:denseS},
\begin{equation}
 H(x_+)-A_0\ge T(x_+)-A_0-h|B(x_+)|\ge cL/2.
\end{equation}
Apply \eqref{sc:spill} at $x_+$, and count as in \eqref{sc:errors}.
Since $X_{k+1}(1-\eta_e)\le A_0$,
\begin{align}
 q_k((\sup J^+,\infty))
 &\le q_{k+1}((A_0,\infty))
      +q_k(\{z>x_+:T(z)\le A_0\})\notag\\
 &\le\eta_e+Cme^{-cL^2}\le4\eta_e.
\end{align}
This use of \eqref{sc:spill} requires no estimate on the locations
of the exceptional inputs.

We have therefore proved in either case that
\begin{equation}
 \diam_{\mathrm{ess}} X_k((s_e,1-4\eta_e))\le b_e/L_e ,
\end{equation}
using \eqref{sc:repeated} in the ordinary case. By admissibility
at time $k$, the second
inequality in \eqref{sc:terminal-ranks} must fail. Hence,
\begin{align}
 X_k(1-\eta_e)>A_0
 &\ \Longrightarrow\ \Phi_{q_k}(A_0)<1-\eta_e\notag\\
 &\ \Longrightarrow\ q_k((A_0,\infty))>\eta_e\ge\tau^{P_0}.
\end{align}
Since $k\ge J_\tau$ and $|A_0|\lesssim \tau^{-2}$,
\eqref{sc:barrierS} gives $T_k(y)>A_0$ for every $y\ge R_\tau$.

In the ordinary case we check that this also excludes a return to $I$.
In the present orientation $u<s_e$ and $L\asymp L_e$. By
\eqref{sc:tinywidth} and \eqref{sc:modulus}, also after reflection,
$|v-F(u)|\le Cme^{-cL^2}$. By \eqref{sc:recurrence},
\eqref{sc:xposition}, and the estimate for changes of the mean after
\eqref{sc:moving},
\begin{align}
 \sup I&=\mean(u,v)+O_\rho(1/L_e)\notag\\
       &=A(u)+O_\rho(1/L_e)\le a_e+O_\rho(1/L_e)<A_0 .
\end{align}
This disposes of the last possible return from outside $[-R_\tau,R_\tau]$.

\subsubsection{Conclusion for both population and samples}\label{sc:common-end}
Return to the orientation of \eqref{sc:first}. In the ordinary
case $T^{-1}(I)=I_k$. By continuity and the strict comparisons
at $x_\pm$, the half-line estimates preceding \eqref{sc:errors}
now give
\begin{align}
 q_k((-\infty,\inf I_k))&=q_{k+1}((-\infty,\inf I))\le u,\\
 q_k((\sup I_k,\infty))&=q_{k+1}((\sup I,\infty))\le1-v .
\end{align}
Hence, $X_k((u,v))\subset I_k$. Applying \eqref{sc:test} gives
\begin{equation}
         v\le F(u)+m L^{-P_2}|I_k|
           \le F(u)+m L^{-P_2}Cw/L^2,
\end{equation}
contrary to \eqref{sc:first}, also when $w=0$.

For a violation in the terminal cell, let $J^+$ denote the full inverse
image of $[\inf I,A_0]$. By \eqref{sc:wedgeref} and the exclusion of
returns from the left, this is precisely the interval on the increasing
branch estimated above. The same counting argument now gives
$X_k(s)\in J^+$ for $s_e<s<1-\eta_e$. Since $x_k\in I_k\subset J^+$,
left continuity and \eqref{sc:xposition} give
\begin{align}
 \diam_{\mathrm{ess}} X_k((s_e,1-4\eta_e))
   &\le |J^+|\le 1/L_e,\\
 X_k(1-\eta_e)&\le\sup J^+\le x_k+1/L_e
   =a_e+O_\rho(1/L_e)<A_0 .
\end{align}
Thus, both inequalities in \eqref{sc:terminal-ranks} hold at time
$k$, contradicting the choice of $k+1$ as the first time of failure.

We conclude the proof of Proposition~\ref{sc:propagate}. If no
absolute threshold existed for the population, we could choose
for each integer $i$ parameters and a first violation with
\begin{equation}
 n_i\ge i,\qquad K_i\ge i,\qquad
 \tau_i=(n_i K_i)^{-1},\qquad 0<h_i\le1 .
\end{equation}
This is impossible by the preceding argument, also for limit targets.
Above the population threshold and at fixed $\tau$, let $E_\tau$
be the intersection of the sample events in
Subsection~\ref{sc:sec:exterior} with the initial tolerances in
Subsection~\ref{sc:short}. On $E_\tau$, we have proved
\begin{equation}
 \begin{array}{ll}
 0\le j\le J_\tau &: \quad q_j\ \text{is admissible},\\
 k\ge J_\tau &: \quad q_0,\ldots,q_k\ \text{admissible}
       \ \Longrightarrow\ q_{k+1}\ \text{admissible}
 \end{array}
\end{equation}
for all sufficiently large $n,K$. Indeed, failure of the second line
for arbitrarily large $\min(n,K)$ would give the excluded sequence
with $k_i\ge J_{\tau_i}$. Since $\PP(E_\tau)\to1$ at fixed $\tau$,
this proves Proposition~\ref{sc:propagate}.\qed

\subsection{Integration in the rank variable}\label{sc:endproof}

Fix $K_0\ge2$ as in Proposition~\ref{sc:propagate}. For
$\tau\le (2K_0^2)^{-1}$ choose
\begin{equation}
 n=\left\lfloor\frac1{K_0\tau}\right\rfloor\ge K_0,\qquad
 K_0\le K=\frac1{n\tau}\le2K_0 .
\end{equation}

It remains to integrate the cross estimate. In rescaled units
\begin{equation}
 \int_0^1 L(s)^2\dd s
 \le K^2\int_0^1 p(\tau Y(s))^{-2/3}\dd s
 =K^2\int_\R p(z)^{1/3}\dd z\le C K^2.
\end{equation}
Here, $P(Y(s))\le\wh P(s)$, and we used the quadratic tails of $p$.
By \eqref{sc:crossbound}, \eqref{sc:moving}, and reflection,
$|\mathsf C^\circ(X(s))-Y(s)|\lesssim L(s)$ on $[s_1,s_{n-1}]$.
For $s>s_{n-1}$, the average $A(s)$ is the upper tail mean.
Writing $Z=\tau Y(s_{n-1})$, by \eqref{sc:mills} and the terminal
cell estimates,
\begin{equation}
 0\le A(s)-Y(s)
 =\frac{\int_{\tau Y(s)}^\infty (y-\tau Y(s))p(y)\dd y}
        {\tau\int_{\tau Y(s)}^\infty p(y)\dd y}
 \lesssim\frac{1}{\tau U'(Z)}\lesssim L(1).
\end{equation}
For the lower bound, $|A_-(s)-Y(s_{n-1})|\lesssim L(1)$ by
reflection in \eqref{sc:moving}. Consequently,
\begin{align}
 \int_{s_{n-1}}^1|\mathsf C^\circ(X(s))-Y(s)|^2\dd s
 &\lesssim\int_{s_{n-1}}^1\big(L(1)^2+|Y(s)-Y(s_{n-1})|^2\big)\dd s\notag\\
 &\lesssim(1-s_{n-1})L(1)^2=\int_{s_{n-1}}^1 L(s)^2\dd s .
\end{align}
Here, we used the second moment bound in the terminal cell. Reflecting
and adding the three estimates gives $\|\mathsf C^\circ(X)-Y\|_2\le CK$.

In the population case $\mathsf C=\mathsf C^\circ$. For the samples let
$E=\{s:|X(s)|>R_\tau\}$. The Gaussian moment bound gives
$|E|\le Ce^{-c\tau^2R_\tau^2}$. The conditional form of Jensen's inequality
and the marginal
conditions yield
\begin{equation}
 \|\mathsf C(X)\|_4^4+\|\mathsf C^\circ(X)\|_4^4
 \le \int_\R |z|^4\dd\nu(z)+\int_\R |z|^4 P(z)\dd z\le C\tau^{-4}.
\end{equation}
Hence, by \eqref{sc:approxC} on the complement of $E$ and H\"older's
inequality on $E$,
\begin{align}
 \|\mathsf C(X)-\mathsf C^\circ(X)\|_2
 &\le e^{-1/\tau^{40}}+|E|^{1/4}
    \big(\|\mathsf C(X)\|_4+\|\mathsf C^\circ(X)\|_4\big)\notag\\
 &\le e^{-1/\tau^{40}}+C\tau^{-1}e^{-c\tau^2R_\tau^2}=o(1).
\end{align}

Writing $(q,\nu)$ once more for the original laws, we conclude that
\begin{equation}
 \|B_{q,\nu}(X_q)-X_p\|_2
 =\tau\|\mathsf C(X)-Y\|_2\le C\tau K_0\le C_0\sqrt\eps .
\end{equation}
For $\tau>(2K_0^2)^{-1}$, we impose only one condition on the
samples. Take $C$ with $\int y^2p(y)\dd y\le C$ uniformly in $p$.
By the fourth moment bound in the original units,
\begin{equation}
 \PP\left(\int y^2\dd p_M(y)>2C\right)
 \le \frac{1}{MC^2}\int y^4p(y)\dd y\lesssim M^{-1}.
\end{equation}
On the complementary event for the particles and unconditionally
for the population, Jensen's inequality gives
\begin{align}
 \|B_{q,\nu}(X_q)-X_p\|_2
 &\le \left(\int_\R y^2\dd\nu(y)\right)^{1/2}
      +\left(\int_\R y^2p(y)\dd y\right)^{1/2}\notag\\
 &\le (1+\sqrt 2)\sqrt C\le 2(1+\sqrt 2)\sqrt C\,K_0^2\sqrt\eps .
\end{align}
Increasing $C_0$ gives \eqref{sc:row-error} also in this case.

All the events imposed on the two samples are independent of the
step and the iteration index.
At each fixed $\eps$ their intersection has probability tending to
one as $\min(N,M)\to\infty$, with no restriction on the ratio $N/M$.
This completes the proof of \eqref{sc:row-error}.\qed
\endgroup

\clearpage
\begingroup
\allowdisplaybreaks[2]
\newcommand{\Law}{\operatorname{Law}}
\section{The construction for a standard Gaussian initial law}\label{ng:proof}

We prove Proposition~\ref{ng:small}. Before the dilation of Section~\ref{sec:normal},
the initial law, the regularization parameter, and the decomposition of
the ambient space are
\begin{equation}
 \gamma_{d,\sigma}=\mathcal N(0,\sigma^2 I_d),\qquad
 \eps_*=1/t,\qquad
 (z_1,z_2,H)\in\R^{d_1}\times\R^{d_2}\times\R.
\end{equation}
We fix $t>0$ small before taking $\sigma$ small. Denote physical
time by $u$.

The curves in the first block are themselves particle trajectories.
We prescribe their endpoints $x_i$, make the array stationary, and
solve backwards from a neighborhood of the array. In the time
variable $\tau$, with $d\tau/du=t$, we obtain
\begin{equation}
  Z_i(-\infty)=0,\qquad Z_i(+\infty)=x_i,\qquad
  \sum_i\int_{\R}|\dot Z_i(\tau)|\dd\tau\le C .
\end{equation}
The same construction applies to the second block. In particular,
in the first block we can take
\begin{equation}
 \Gamma_*=\bigcup_i\big(\{0,x_i\}\cup Z_i(\R)\big).
\end{equation}
We must still show that most particles follow the curves to
the sites and subsequently stay near them.

By giving the last coordinate a slightly larger target variance,
we can prescribe the law of the two blocks while they are still
close to the origin. Indeed, given a centered, finite-valued
vector $W$ in the blocks, we arrange that, at some time $T_1$,
\begin{equation}
 W_2\big(q_{T_1},\Law(\alpha W)\otimes\gamma_{1,B}\big)
      \le C\alpha^{1.4},\qquad 0<\alpha\ll1,
\end{equation}
where $\gamma_{1,B}=\mathcal N(0,B^2)$. We take $\alpha W$ to be
the pair of arrays at a large negative time $-A$. The two origins of
$\tau$ in Lemmas~\ref{ng:lemma:startup} and~\ref{ng:lem:fast}
are matched in Subsection~\ref{ng:change-time} at physical time $T_1$.

Even after the blocks have reached the sites, the last coordinate
can move a distance of order one. To study this motion, we first
omit the perturbation of the conditional mean used in
Subsection~\ref{ng:sec:startup}. For the resulting target $p_t$ and
the product $p_t^0$ of its three marginals, we arrange that
\begin{equation}
 \begin{gathered}
 |\mu|+|\nu|+k\le49,\qquad
 \int z_1^\mu z_2^\nu H^k\dd(p_t-p_t^0)\ne0\\
 \Longrightarrow\quad (|\mu|,|\nu|,k)=(24,24,1).
 \end{gathered}
\end{equation}
The first term in the velocity that can detect this dependence
has order $t^{49-1}=t^{48}$ by Subsection~\ref{ng:sec:expansion}.
To see why the blocks can stay near the sites during this motion,
fix the law $q$ of either block at its stationary array. By
Lemma~\ref{ng:lem:code-array}, at each site $x_i$,
\begin{equation}
 D_x V_{q,p_{\mathrm{block},t}}(x_i)=-\theta_0t^{31}I,\qquad
 t^{-48}D_x V_{q,p_{\mathrm{block},t}}(x_i)=-\theta_0t^{-17}I .
\end{equation}
In the time variable $s=t^{48}u$ the restoring force is therefore
large. The preceding calculation holds for a fixed law, whereas the law of the
blocks varies along the evolution.
In Subsection~\ref{ng:sec:core}, we control this variation and keep
the blocks within $t^{17/4}$ of their sites. We restore the perturbation
and pass to the empirical iteration in Subsection~\ref{ng:sec:end}.
In applying Proposition~\ref{ng:prop:slow} in Subsection~\ref{ng:later-time},
we measure physical time from the mesh point $u_n$ at which this
comparison begins, so that $s=t^{48}(u-u_n)$.

\subsection{Quantitative comparison of the conditional means}

At inverse coefficient $t$, Lemma~\ref{lip} and
\eqref{ng:eq:transfer-rough} give, for $p$ of lower curvature $m>0$
and $r=W_2(p,p')$,
\begin{align}
 \langle X-Z,F_p(X)-F_p(Z)\rangle
 &\le (t/m)\|X-Z\|_2^2,\label{ng:eq:transfer-osl}\\
 \|F_{p'}(X)-F_p(X)\|_2
 &\le r+(4t\|X\|_2r/m)^{1/2}.
\end{align}
We also need a pointwise estimate on a ball whose radius can grow
as $t$ tends to zero.

\begin{lemma}\label{ng:lem:transfer-rows}
Let $0<t\le1$, $\sqrt t\,L\le1$. Suppose that $p',p_*$ have a common
Gaussian moment bound, that $X,A$ are coupled and that
$\|X\|_2+\|A\|_2\le C_0t^{-1/2}$. Then
\begin{equation}\label{ng:eq:transfer-compact}
 \sup_{|x|\le2L}|V_{q_X,p'}(x)-V_{q_A,p_*}(x)|
 \le C t^{-1/4}\big(\|X-A\|_2+W_2(p',p_*)\big)^{1/2}.
\end{equation}
On this ball both fields and their derivatives are bounded by
$Ct^{-1/2}$ and $C$, respectively. Here, $C$ depends only on the
dimension, $C_0$, and the target moment bound.
\end{lemma}
\begin{proof}
We work on common spaces of labels as in the proof of Lemma~\ref{lip}.

\subsubsection{Comparison at one label}
Dilation by $\sqrt t$ reduces the regularization parameter to one.
Set $(X_1,X_2)=\sqrt t\,(X,A)$ and, on a second space of labels,
\begin{equation}
 (Y_1,Y_2)=
 \begin{cases}
 \sqrt t\,(Y',Y_*),& (Y',Y_*)\text{ optimally coupled for }W_2(p',p_*),\\
 (X_1',X_2'),& (X_1',X_2')\text{ an independent copy of }(X_1,X_2).
 \end{cases}
\end{equation}
We use the first choice for the cross plans and the second for the
self plans. In particular,
\begin{equation}
 s:=\|X_1-X_2\|_2+\|Y_1-Y_2\|_2
 =\begin{cases}
 \sqrt t\,(\|X-A\|_2+W_2(p',p_*))&\text{for the cross plans},\\
 2\sqrt t\,\|X-A\|_2&\text{for the self plans}.
 \end{cases}
\end{equation}
Let $\pi_i$ denote the optimal plans on labels with common first
marginal $\mu$, and $P_i^a$ their conditional laws given a first
label $a$. By \eqref{ng:eq:transfer-entropy} and the chain rule,
\begin{align}
 \int\KL(P_1^a\mid P_2^a)\dd\mu(a)
 &\le\int|X_1\cdot Y_1-X_2\cdot Y_2|\dd(\pi_1+\pi_2)\notag\\
 &\le2\|X_1-X_2\|_2\|Y_1\|_2
      +2\|X_2\|_2\|Y_1-Y_2\|_2\le Cs .
\end{align}
Put $D_i=Y_i$ in the cross problem and $D_i=Y_i-X_i$ in the
self problem. By the target moment assumption and \eqref{eq:subgauss},
respectively, for some $c>0$,
\begin{equation}
 \int e^{c|D_i|^2}\dd\pi_i\le C,\qquad
 \int\!\int |Y_1-Y_2|^2\dd P_1^a\dd\mu(a)\le s^2 .
\end{equation}
By Markov's inequality, increasing $C$ so that the sum of the
exceptional probabilities is less than one, we can fix a single
$a$ such that, writing $x_i=X_i(a)$ and $P_i=P_i^a$,
\begin{align}
 |x_i|&\le C,& |x_1-x_2|&\le Cs,&\KL(P_1\mid P_2)&\le Cs,\\
 \int e^{c|Y_i|^2/2}\dd P_i&\le C,&
 \int|Y_1-Y_2|^2\dd P_1&\le Cs^2 .
\end{align}
In the self case we used $|Y_i|^2\le2|D_i|^2+2|x_i|^2$ at this label.

\subsubsection{Tilting to the observation point}
For $|x|\le2$, write the unnormalized mass and first moment as
\begin{equation}
 (m_i(x),N_i(x))=\int g_i\dd P_i,\qquad
 g_i=e^{(x-x_i)\cdot Y_i}(1,Y_i).
\end{equation}
Indeed, this is the tilt of Lemma~\ref{row}. By Jensen's inequality
and the preceding exponential moment bound,
\begin{align}
 m_i(x)&\ge\exp\left((x-x_i)\cdot\int Y_i\dd P_i\right)\ge c',\\
 \left|\frac{N_i(x)}{m_i(x)}\right|^2+
 \left\|D_x\frac{N_i(x)}{m_i(x)}\right\|
 &\le\frac{2}{m_i(x)}\int |Y_i|^2e^{(x-x_i)\cdot Y_i}\dd P_i\le C.
\end{align}
Thus, it suffices to compare the means for $s\le1$.

Set $P=P_1\wedge P_2$. By the mean value theorem,
\begin{align}
 |g_1-g_2|&\le C\big(|x_1-x_2|+|Y_1-Y_2|\big)
                 \big(e^{C|Y_1|}+e^{C|Y_2|}\big),\\
 \int|g_1-g_2|\dd P
 &\le C\big(|x_1-x_2|+\|Y_1-Y_2\|_{L^2(P)}\big)\le Cs.
\end{align}
For the remaining terms write $f_i=\dd P_i/\dd(P_1+P_2)$.
Since $(f_i-f_j)_+\le2\sqrt{f_i}\,|\sqrt{f_i}-\sqrt{f_j}|$,
\begin{align}
 \int |g_i|\dd(P_i-P)
 &\le 2\|g_i\|_{L^2(P_i)}
 \left(\int(\sqrt{f_1}-\sqrt{f_2})^2\dd(P_1+P_2)\right)^{1/2}\notag\\
 &\le C\KL(P_1\mid P_2)^{1/2}\le C\sqrt s .
\end{align}
Here, we used $-2\log u\ge2(1-u)$ at $u=\sqrt{f_2/f_1}$.
Consequently,
\begin{align}
 |m_1-m_2|+|N_1-N_2|
 &\le 2\int|g_1-g_2|\dd P+2\sum_{i=1}^2\int|g_i|\dd(P_i-P)
 \le C\sqrt s,\\
 \left|\frac{N_1}{m_1}-\frac{N_2}{m_2}\right|
 &\le\frac{|N_1-N_2|}{m_1}+\frac{|N_2|}{m_2}\frac{|m_1-m_2|}{m_1}
 \le C\sqrt s .
\end{align}
Undoing the dilation preserves the derivative bound and multiplies
the last estimate by $t^{-1/2}$. Since
$t^{-1/2}\sqrt{\sqrt t}=t^{-1/4}$, this proves \eqref{ng:eq:transfer-compact}.
\end{proof}

\subsection{Expansion in moments}\label{ng:sec:expansion}

We will need a scalar energy whose gradient gives the expansion
of the velocity, with a change of sign. The first coefficient of
this energy that involves moments of degree $j$ is that of $t^{j-1}$.
Its Hessian in the moments of degree $j$ is positive definite.
This is the source of the coercive estimate in
Subsection~\ref{ng:sec:core}.

For a probability $\mu$, write
$m_\alpha(\mu)=\int x^\alpha\dd \mu(x)$ and set
\begin{equation}
 A^\mu_\alpha(x)=[v^\alpha]\,
        \frac{\exp(x\cdot v)}{\int\exp(z\cdot v)\dd \mu(z)} .
\end{equation}
The brackets denote formal coefficient extraction. We differentiate
in the nonconstant raw moments as independent variables.

\begin{lemma}\label{ng:lem:expansion}
Suppose $t>0$ is sufficiently small and
\begin{equation}
 \supp q\subseteq\{|x|\le L\},\qquad L=C_0\sqrt{\log(1/t)}\ge1,
 \qquad\int e^{a|y|^2}\dd p(y)\le C_1
\end{equation}
for fixed $a>0,C_1<\infty$. Normalize the logarithm of the forward partition
function in
dot-product coordinates by $w_{q,p}(0)=0$. Then $V_{q,p}=-\nabla J$ with
\begin{equation}
 J(x)=t^{-1}\big(w_{q,q}(x)-w_{q,p}(x)\big).
\end{equation}
For each $1\le n\le49$ there is a polynomial $E_n$ in the
moments of $q,p$ through degree $n$, independent of $t,L$,
such that on the observation ball of radius $L$,
\begin{align}
 J(x)&=\sum_{n=1}^{49}t^{n-1} J_n(x)+\mathcal R(x),
 \qquad
 J_n(x)=\sum_{1\le|\alpha|\le n}
          \frac{\partial E_n}{\partial m_\alpha(q)}\,x^\alpha ,
 \label{ng:eq:moment-J}\\
 J_n(x)&=\sum_{|\alpha|=n}
 (m_\alpha(q)-m_\alpha(p))
 \big(A^q_\alpha(x)-A^q_\alpha(0)\big)+J_n^{<}(x).
 \label{ng:eq:moment-top}
\end{align}
Here, $J_n^{<}$ uses only moments of orders strictly below $n$.
In particular, for $|\alpha|=|\beta|=n$,
\begin{equation}
 \frac{\partial^2 E_n}
 {\partial m_\alpha(q)\partial m_\beta(q)}
       =\frac{\mathbf 1_{\{\alpha=\beta\}}}{\alpha!}.
\end{equation}
Write $\mathcal R_X$ for the remainder when the source is
$q_X$, with the same labels in both slots of the self problem.
For every fixed multi-index $\beta$ and $0\le k\le2$,
\begin{align}
 \sup_{|x|\le L}\big|D_X^k\partial_x^\beta\mathcal R_X(x)[h_1,\ldots,h_k]\big|
 &\le Ct^{49}(1+L)^C\prod_{j=1}^k\|h_j\|_\infty,\\
 \sup_{|x|\le L}\big|\partial_x^\beta(\mathcal R_X-\mathcal R_{\widetilde X})(x)\big|
 &\le Ct^{49}(1+L)^C W_2(q_X,q_{\widetilde X})
\end{align}
if both sources are supported in the ball. The constants may depend
on $C_0$, the dimension, the derivative orders, and the Gaussian moment bound.

The coefficient identities extend to laws with all moments. In
particular, for a common independent Gaussian factor $\gamma$,
\begin{equation}
 J_n(q\otimes\gamma,p\otimes\gamma)(x,H)=J_n(q,p)(x).
\end{equation}
\end{lemma}

\begin{proof}
We fix the measures and let the reciprocal $b$ of the regularization
parameter vary from zero to $t$. We realize the source by labels $X$
and the second marginal by $Y$ on a separate copy of a
probability space. In the self problem, the two copies have
the same position function. Let $\E$ denote integration
on the indicated label space. For a bounded real function $v$
of the first labels put
\begin{align}
 S(y)&=\E_X \exp(b X\cdot y-v),\\
 U(x)&=\E_Y\frac{\exp(b x\cdot Y)}{S(Y)},\qquad
 \Psi_b(v)(x)=\log U(x)-\log U(0).
\end{align}
At a fixed point $v=\Psi_b(v)(X)$ the function
$K(X,Y)=\exp(bX\cdot Y-v)/S(Y)$ satisfies
\begin{equation}
 \E_X K(X,Y)=1,\qquad \E_Y K(X,Y)=e^{-v}U(X)=U(0).
\end{equation}
Taking expectations gives $U(0)=1$. The Gibbs density $K$ therefore
defines the optimizer by the relative entropy identity, and
\begin{equation}
 w_{q,\Law(Y)}(x)=\Psi_b(v)(x),\qquad
 \nabla w_{q,\Law(Y)}(x)=b B_{q,\Law(Y)}(x).
\end{equation}

\subsubsection{Bounds for the derivatives}
Enlarge the bound on source and observation norms to $2L$.
For $\|v\|_\infty\le1$, we have
\begin{equation}
 e^{-1-2bL|y|}\le S(y)\le e^{1+2bL|y|},\qquad
 U(x)\ge e^{-1-4bL\E |Y|}.
\end{equation}
The lower bound on $U$ is uniform. Differentiating in the first
labels or in $v$ gives, for example,
\begin{equation}
 D S(y)[\dot X,\dot v]
   =\E_X\left[e^{bX\cdot y-v}(b\dot X\cdot y-\dot v)\right],
 \quad
 |DS(y)[\dot X,\dot v]|
 \le e^{1+2bL|y|}(b|y|\|\dot X\|_2+\|\dot v\|_2).
\end{equation}
At any fixed order, derivatives in $b,x,v,X$ and in the bounded
second labels in the self problem introduce polynomial factors
in $L,|Y|$ and finitely many powers of $1/S(Y)$. Thus, for directions
of supremum norm at most one the bound after integration is
\begin{equation}
 C(1+L)^C\,\E\big[(1+|Y|)^C e^{CbL|Y|}\big]\le C'(1+L)^{C'} .
\end{equation}
For the self problem we used $tL^2=o(1)$. At one order higher these
estimates justify Fr\'echet differentiation by Taylor's formula.

We next show that we can estimate one variation in $L^2$ while keeping the
other directions bounded. At fixed
$x$, differentiating in the first labels and in $v$ gives
\begin{align}
 D U(x)[\dot X,\dot v]
 &=-\E_Y\left[\frac{e^{bx\cdot Y}}{S(Y)^2}D S(Y)[\dot X,\dot v]\right],\\
 |D U(x)[\dot X,\dot v]|&\le C(1+L)^C(\|\dot X\|_2+\|\dot v\|_2).
\end{align}
In the self problem we add the term
\begin{equation}
 \E_Y\left[\frac{e^{bx\cdot Y}}{S(Y)}
       \big(bx-\nabla\log S(Y)\big)\cdot\dot Y\right],
 \qquad |\nabla\log S(Y)|\le 2bL .
\end{equation}
For the composed map $\mathcal T_b(v)=\Psi_b(v)(X)$ we also have
\begin{equation}
 \|\nabla\Psi_b(v)(X)\cdot\dot X\|_2
 \le\sup_{|x|\le2L}|\nabla\Psi_b(v)(x)|\,\|\dot X\|_2.
\end{equation}
Further differentiation in bounded directions changes only the
polynomial factors in the preceding majorants.

Since $\mathcal T_0(v)=0$ for every $v$, integration in $b$ gives,
for $p=2,\infty$,
\begin{align}
 \|\mathcal T_b(v)\|_\infty+\|D_v\mathcal T_b(v)\|_{p\to p}
 &\le Ct(1+L)^C<1/2,\\
 \|(I-D_v\mathcal T_b(v))^{-1}\|_{p\to p}
 &\le\sum_{k\ge0}\|D_v\mathcal T_b(v)\|_{p\to p}^k\le2 .
\end{align}
Thus, there is a unique fixed point in the unit ball. At order $j$
its derivatives satisfy
\begin{equation}
 (I-D_v\mathcal T_b)D^jv
 =D^j[\mathcal T_b(v)]-D_v\mathcal T_b[D^jv].
\end{equation}
All terms on the right involve derivatives of $v$ of order $<j$.
In a product of such derivatives the designated direction occurs
in just one factor. Placing it first, we use
\begin{equation}
 \|f_1\cdots f_k\|_2\le\|f_1\|_2\prod_{i=2}^k\|f_i\|_\infty .
\end{equation}
Induction and the inverse bound give the same polynomial estimates
at every fixed order, including for the partition at a fixed $x$.

Write $w(b,x)$ for the logarithm of either partition function. Its contribution to
the remainder after division by $t$ is
\begin{equation}
 \frac{t^{49}}{49!}\int_0^1(1-r)^{49}\partial_b^{50}w(rt,x)\dd r .
\end{equation}
For the comparison in law, couple $X,\widetilde X$ optimally and use
$X_\lambda=(1-\lambda)X+\lambda\widetilde X$ in both source slots
of the self problem and the first slot of the cross problem. For
each fixed multi-index $\beta$ the preceding bounds give
\begin{equation}
 \int_0^1\big|\partial_\lambda\partial_x^\beta
                 \mathcal R_{X_\lambda}(x)\big|\dd\lambda
 \le Ct^{49}(1+L)^C\|\widetilde X-X\|_2 .
\end{equation}

\subsubsection{Dependence on the highest moments}
Write $S_j=[b^j]S$ and use the same convention for $U,w$.
We claim that $w_n(x)$ is a polynomial of degree at most $n$,
depending on the first marginal through order $n-1$ and on the
second through order $n$. Indeed, $S_0=U_0=1$, $w_0=0$. With
$v_j=w_j(X)$, at order $n$ we have
\begin{align}
 S_n(y)
 &=-\E_X v_n+[b^n]\E_X\exp\left(bX\cdot y-\sum_{j<n}b^j v_j\right),\\
 U_n(x)
 &=-\E_Y S_n(Y)+[b^n]\E_Y\frac{e^{bx\cdot Y}}{1+\sum_{1\le j<n} b^j S_j(Y)},\\
 w_n(x)&=U_n(x)-U_n(0)
     +[b^n]\log\frac{1+\sum_{1\le j<n}b^j U_j(x)}
                         {1+\sum_{1\le j<n}b^j U_j(0)} .
\end{align}
The cancellation which is useful here is
\begin{equation}
 U_n(x)-U_n(0)
 =[b^n]\E_Y\frac{e^{bx\cdot Y}-1}
                 {1+\sum_{1\le j<n}b^j S_j(Y)}.
\end{equation}
Indeed, $\deg_Xv_j\le j$ by induction. The monomials entering
$S_j$ apart from $-\E_Xv_j$ have the form
\begin{equation}
 (X\cdot y)^k\prod_{\ell<j} v_\ell^{r_\ell},
 \qquad k+\sum_{\ell<j}\ell r_\ell=j .
\end{equation}
Their degrees in $X$ and $y$ are at most $j$. Thus, only $S_n$ could
require a new source moment and it has canceled. Moreover, degree
$j$ in $y$ requires $k=j$. To retain degree $n$ in $y$ at order
$n$ in the difference, we may therefore replace $S_j$ by
$\E_X(X\cdot y)^j/j!$. This gives
\begin{equation}
 [b^n]\frac{e^{bx\cdot y}-1}{\E_X e^{bX\cdot y}}
 =\sum_{|\alpha|=n}\big(A^q_\alpha(x)-A^q_\alpha(0)\big)y^\alpha .
\end{equation}
The logarithm contributes the new moments linearly. Subtracting
the cross expression from the self expression gives
\eqref{ng:eq:moment-top}. The factor $e^{bx\cdot y}-1$ removes the
degree-$n$ source moment, and the leading monomial in the coefficient
of $y^\alpha$ is $x^\alpha/\alpha!$.

\subsubsection{The energy coefficients}
Denote by $A_b(q,\nu)$ the value of the variational problem
\begin{equation}
 A_b(q,\nu)=\sup_{\pi\in\Pi(q,\nu)}
     \left\{b\int x\cdot y\dd \pi-\KL(\pi\mid q\otimes\nu)\right\}.
\end{equation}
Substituting the exact Gibbs
density gives
\begin{equation}
 A_b(q,\nu)=\int w_{q,\nu}\dd q+\int\log S(y)\dd \nu(y).
\end{equation}
The coefficient of order $n$ in
$\tfrac12 A_b(q,q)-A_b(q,p)$ is our $E_n$. The expansion just
proved shows it is polynomial in the asserted moments.
For bounded marginals, varying the first law in the
direction of a signed measure $\xi$ of total mass
zero with bounded density relative to $q$ gives
\begin{equation}
 \delta A_b(q,\nu)=\int w_{q,\nu}\dd \xi .
\end{equation}
More precisely, we use the same contraction argument with first integration weight
$1+s\,\frac{\mathrm d\xi}{\mathrm dq}$, which depends smoothly on $s$ for small $s$.
The derivative of the second integral in the preceding representation of
$A_b(q,\nu)$ is
\begin{equation}
 \int\!\!\int
 \frac{e^{b x\cdot y-w_{q,\nu}(x)}}{S(y)}
  \big(\dd\xi(x)-\delta w_{q,\nu}(x)\dd q(x)\big)\dd \nu(y)
 =-\int\delta w_{q,\nu}\dd q.
\end{equation}
By symmetry the two derivatives of $\tfrac12 A_b(q,q)$ coincide.
Taking the coefficient of $b^n$ in the
variation of $\tfrac12 A_b(q,q)-A_b(q,p)$ gives
\begin{equation}
 \int J_n(x)\dd\xi(x)=
 \sum_{1\le|\alpha|\le n}
    \frac{\partial E_n}{\partial m_\alpha(q)}\int x^\alpha\dd\xi(x).
\end{equation}
Take bounded laws positive on a ball. Testing against all bounded
centered densities relative to $q$ identifies the polynomials up
to a constant. Both vanish at zero. Moreover, for the vector $M$
of nonconstant monomials through degree $n$ and any $a\ne0$,
\begin{equation}
 \left.D_\theta\right|_0\int M(1+\theta\cdot(M-\E_q M))\dd q
   =\Cov_q(M),\qquad a^{\mathsf T}\Cov_q(M)a=\Var_q(a\cdot M)>0 .
\end{equation}
Thus, both moment vectors range over open sets, proving the
polynomial identity \eqref{ng:eq:moment-J}. For $|\alpha|=|\beta|=n$,
taking the coefficient of $x^\alpha$ in \eqref{ng:eq:moment-top} gives
\begin{equation}
 \partial_{m_\beta(q)}\partial_{m_\alpha(q)}E_n
 =[x^\alpha]\partial_{m_\beta(q)}J_n
 =[x^\alpha]A_\beta^q(x)=\frac{\mathbf1_{\{\alpha=\beta\}}}{\alpha!}.
\end{equation}

Let $\mu$ be a boundedly supported common factor. The product of
the optimizers has the required marginals and Gibbs density since
$(x,H)\cdot(y,H')=x\cdot y+H\cdot H'$. With the normalization at zero,
\begin{align}
 w_{q\otimes\mu,p\otimes\mu}(x,H)&=w_{q,p}(x)+w_{\mu,\mu}(H),\\
 w_{q\otimes\mu,q\otimes\mu}(x,H)&=w_{q,q}(x)+w_{\mu,\mu}(H).
\end{align}
Subtract and compare coefficients. Truncating each factor and
passing to the limit in its moments proves the assertion for
unbounded laws.
\end{proof}

\begin{lemma}\label{ng:lem:fast-target-change}
Write the coordinates as $(z,H)$ with $H$ scalar. Suppose that
two targets $p,\widehat p$ satisfying the moment bound in
Lemma~\ref{ng:lem:expansion} agree on moments through total degree
$48$ and satisfy
\begin{equation}
 \int z^\alpha f(H)\dd (p-\widehat p)=0
 \qquad (|\alpha|\le47,\ f\text{ bounded measurable}).
\end{equation}
Suppose that the source positions and observation have norm at
most $L$, and that their first two blocks have norm at most
$\delta\le1$. Then
\begin{equation}
 \left|B_{q,p}(x)-B_{q,\widehat p}(x)\right|
 \le C t^{48}(1+L)^C\delta^{47}.
\end{equation}
For bounded block positions without the $\delta$ condition the
same estimate holds with the factor $\delta^{47}$ omitted.
\end{lemma}
\begin{proof}
Write the blocks of the source and observation as $\delta Z,\delta z$
with $|Z|,|z|\le1$. Let $q_a$ be the law obtained by replacing
$\delta Z$ by $aZ$, $0\le a\le1$, and put
\begin{equation}
 D(a,z,H)=w_{q_a,p}(az,H)-w_{q_a,\widehat p}(az,H).
\end{equation}
Here, $\nabla_{z,H}$ differentiates the composed observation, keeping
$q_a$ fixed. The source and observation stay in the ball of radius
$2L$. The terms through degree $48$ in the inverse coefficient agree
for every $a$ by Lemma~\ref{ng:lem:expansion}. Its proof, applied
with $48$ bounded directions, gives
\begin{equation}
 \sup_{0\le a\le1}|\partial_a^{48}\nabla_{z,H}D(a,z,H)|
 \le Ct^{49}(1+L)^C .
\end{equation}

We also have vanishing to order $48$ in $a$. Indeed, for a target
point $(y,h)$ every explicit factor arising from the block coordinates
in either exponential has the form
\begin{equation}
 [a^j]e^{ta Z\cdot y}=\frac{t^j}{j!}(Z\cdot y)^j
\end{equation}
and likewise with $z$ in place of $Z$. For fixed $v$ put
$S_j=[a^j]S$ and $T_j=[a^j]S^{-1}$. Then
\begin{equation}
 S_0=S_0(h),\qquad T_0=S_0^{-1},\qquad
 T_j=-S_0^{-1}\sum_{k=1}^j S_kT_{j-k}.
\end{equation}
Thus, $\deg_y T_j\le j$. For $j\le47$, the coefficient in the
outer integral for $p$ is
\begin{equation}
 [a^j]U(az,H)=
 \sum_{k=0}^j\frac{t^k}{k!}
 \int e^{tHh}(z\cdot y)^k T_{j-k}(y,h)\dd p(y,h).
\end{equation}
Each integrand is polynomial in $y$ of degree at most $j$. Truncate
its coefficients in $h$ and use the Gaussian bound to pass to the
limit. By hypothesis the expression is unchanged for $\widehat p$,
also after observation differentiation.

At $a=0$, the maps on $v$ coincide. At order $j$, the difference of
the two fixed point equations, assuming equality through order $j-1$,
is therefore
\begin{equation}
 (I-D_v\mathcal T_t|_{a=0})\,\partial_a^j(v_p-v_{\widehat p})|_{a=0}=0 .
\end{equation}
Invertibility proves equality through order $47$. Consequently,
\begin{align}
 \partial_a^j\nabla_{z,H}D(0,z,H)&=0\qquad(0\le j\le47),\\
 |\nabla_{z,H}D(\delta,z,H)|&\le Ct^{49}(1+L)^C\delta^{48},\\
 |B_{q,p}(x)-B_{q,\widehat p}(x)|
 &\le (t\delta)^{-1}|\nabla_{z,H}D(\delta,z,H)|
 \le Ct^{48}(1+L)^C\delta^{47}.
\end{align}
We used $0<\delta\le1$ in the last line. Continuity gives the case
$\delta=0$. Without smallness of the blocks use only the expansion
in the inverse coefficient.
\end{proof}

\subsection{Quadrature and the finite stationary arrays}\label{ng:sec:coding}

We will divide the sites of each block into $J$ groups. If the
two sites belong to the groups $c,d\in\mathbb Z/J\mathbb Z$, we
want to bring the last coordinate $H$ close to $h_{c+d}$ and keep
it there. The nodes $h_s$ must satisfy two conditions.

First, their uniform law must agree with $\gamma_{1,B}$ on a
prescribed number of moments. The second condition concerns the
motion of $H$ once the blocks are near the sites. Writing $z_*$ for
the random pair of sites, we must keep nearly constant the moments
\begin{equation}
 \E[P(z_*)H^l],\qquad 1\le l\le48,\qquad \deg P\le48-l .
\end{equation}
For each $l$ take a basis of the restrictions of these polynomials
to the site pairs. The first variation in a bounded direction $w$ is
\begin{equation}
 \left.\frac{\dd}{\dd a}\right|_{a=0}\E[P(z_*)(H+aw)^l]
 =\E\big[lP(z_*)H^{l-1}w\big].
\end{equation}
We need the gradients $lP(z_*)H^{l-1}$ so obtained to be linearly
independent even at $H=h_{c+d}$. In Lemma~\ref{ng:lem:code-rank},
we verify this by taking the discrete Fourier transform in $c$ with
$c+d$ fixed. This explains the second assertion of the next lemma.

\begin{lemma}\label{ng:lem:code-quadrature}
Let $B>0$ and let $r\ge 120$ be an integer. For every sufficiently
large prime $J$ there are distinct real numbers
$(h_s)_{s\in\mathbb Z/J\mathbb Z}$ such that
\begin{equation}
 \frac1J\sum_s h_s^k=\int x^k\dd\gamma_{1,B}(x)
 \qquad(0\le k\le r).
\end{equation}
For every $n\ne 0$ in $\mathbb Z/J\mathbb Z$, the only complex
polynomials of degree at most $52$ satisfying
\begin{equation}
 P(h_s)+\exp(2\pi\mathrm i n s/J)Q(h_s)=0
 \qquad(s\in\mathbb Z/J\mathbb Z)
\end{equation}
are $P=Q=0$.
\end{lemma}

\begin{proof}
Write $\gamma_{1,B}=N(0,B^2)$. There exist smooth functions $b_1,\ldots,b_r$
of compact support such that
\begin{equation}
 \left(\int k x^{k-1} b_l(x)\dd \gamma_{1,B}(x)\right)_{1\le k,l\le r}
\end{equation}
is invertible. Indeed, take $b_l(x)=l x^{l-1}\chi(x)$ with
$\chi$ nonnegative, smooth, compactly supported, and positive on an
interval. For $a\in\R^r\setminus\{0\}$,
\begin{equation}
 \sum_{k,l}a_ka_l\int kx^{k-1}b_l(x)\dd\gamma_{1,B}(x)
 =\int\left|\sum_k k a_k x^{k-1}\right|^2\chi(x)\dd\gamma_{1,B}(x)>0.
\end{equation}
Fix a realization of independent $\gamma_{1,B}$ variables $u_s$
which are all distinct and satisfy the strong law for the finitely
many functions $x^k$ and $kx^{k-1}b_l(x)$, $1\le k,l\le r$.

For $v\in\R^r$, set $T_v(x)=x+\sum_l v_l b_l(x)$.
The map
\begin{equation}
 F_J(v)=\left(J^{-1}\sum_{s=1}^J T_v(u_s)^k
                  -\int x^k\dd \gamma_{1,B}(x)\right)_{1\le k\le r}
\end{equation}
satisfies $F_J(0)\to0$ and $DF_J(0)$ converges to the preceding
Gram matrix. By compact support of the $b_l$,
\begin{equation}
 \|DF_J(0)^{-1}\|+\sup_{|v|\le1}\|D^2F_J(v)\|\le C
\end{equation}
for $J$ large. Thus, for $T(v)=v-DF_J(0)^{-1}F_J(v)$,
\begin{equation}
 |T(0)|=o(1),\qquad \sup_{|v|\le a}\|DT(v)\|\le C^2 a<1/2
\end{equation}
for fixed small $a$. For large $J$ this is a contraction of the
closed ball of radius $a$ into itself. Its fixed point gives
\begin{equation}
 |v_J|\le2|T(0)|=o(1),\qquad
 \inf_x T'_{v_J}(x)\ge1-C|v_J|>0,\qquad
 h_s=T_{v_J}(u_s).
\end{equation}
Thus, the nodes are distinct. Relabel them by $\mathbb Z/J\mathbb Z$ and
work locally on the level set of the $r$ moments. Take $J\ge r+106$.
For any $106$ selected entries the projection of this level set
onto those entries is a submersion. Indeed, for any $r$ remaining
entries $h_{s_1},\ldots,h_{s_r}$ the corresponding Jacobian satisfies
\begin{equation}
 \det\left(\frac{k}{J}h_{s_i}^{k-1}\right)_{k,i=1}^r
 =\frac{r!}{J^r}\prod_{i<j}(h_{s_j}-h_{s_i})\ne0 .
\end{equation}
Fix $n\ne0$. On the selected rows form the square matrix with columns
\begin{equation}
 (h_s^k)_s,\qquad
 (\exp(2\pi\mathrm i n s/J)h_s^k)_s,\qquad 0\le k\le 52.
\end{equation}
Its determinant is a nonzero polynomial in these entries.
To see this, temporarily give each of $53$ disjoint pairs of
rows a common node, taking the $53$ pair values distinct.
For paired indices $s,s'$ with value $h$, a vector in the kernel gives
\begin{equation}
 \begin{pmatrix}1&e^{2\pi\mathrm i ns/J}\\
                 1&e^{2\pi\mathrm i ns'/J}\end{pmatrix}
 \binom{P(h)}{Q(h)}=0.
\end{equation}
Since $J$ is prime, the two phases differ. Thus, $P,Q$ vanish
at $53$ distinct points. As they have degree at most $52$, both
are identically zero. The set where the determinant is nonzero
is therefore open and dense. Its inverse image under the
submersion has the same property in the local level set.
Intersect these inverse images over the $J-1$ frequencies.
\end{proof}

In the next lemma the first $J-1$ coordinates distinguish the groups
at degree $24$. We use the remaining coordinates to prescribe
the derivatives at the sites without changing these moments.

\begin{lemma}\label{ng:lem:code-array}
Fix $J\ge2$ and $0<\delta<1$. Choose $v_c\in\R^{J-1}$,
$c\in\mathbb Z/J\mathbb Z$, such that
\begin{equation}
 v_c\cdot v_{c'}=J\mathbf 1_{\{c=c'\}}-1.
\end{equation}
For instance, let the columns of a matrix $U$ form an orthonormal
basis of the orthogonal complement of the constants in $\R^J$,
and take the rows of $\sqrt J\,U$ for the $v_c$. Then
\begin{equation}
 UU^{\mathsf T}=I-J^{-1}\mathbf 1\mathbf 1^{\mathsf T},
 \qquad\sum_c v_c=0,\qquad J^{-1}\sum_c v_cv_c^{\mathsf T}=I.
\end{equation}
For $d$ sufficiently large independently of $\delta$, and then
$\eta>0$ sufficiently small, there are distinct sites and positive
weights
\begin{equation}
 x_i=(u_i,z_i)\in\R^{J-1}\times\R^{d-J+1},\qquad
 q=\sum_i a_i\delta_{x_i},\qquad \sum_i a_i=1,
\end{equation}
with the following properties.
\begin{enumerate}
\item The sites can be partitioned into groups indexed by
$c\in\mathbb Z/J\mathbb Z$. Each group is symmetric with equal weights
in opposite pairs. Writing $c(i)$ for the group of $i$, we have
\begin{equation}
 J\sum_{i:\,c(i)=c}a_i x_i^\alpha=\sum_i a_i x_i^\alpha
 \quad(0\le|\alpha|\le23),\qquad \Cov(q)=I.
\end{equation}
For $1\le b\le J-1$, with $\mathrm{He}_{24}$ the monic Hermite
polynomial for the standard Gaussian,
\begin{equation}
 \mathrm{He}_{24}(u_{i,b})=\eta v_{c(i),b}.
\end{equation}
For $|\alpha|=24$, the group moment defect is precisely
\begin{equation}
 J\sum_{i:\,c(i)=c}a_i x_i^\alpha-\sum_i a_i x_i^\alpha
   =
 \begin{cases}
   \eta v_{c,b} &\text{if }\alpha=24e_b,\quad 1\le b\le J-1,\\
   0 &\text{otherwise}.
 \end{cases}
\end{equation}
\item Restriction to any one group is injective on polynomials of
degree at most $23$. Choose one representative $i$ of each pair
$\{x_i,-x_i\}$, and denote the resulting index set by $I_+$. For
arbitrary $b_i\in\R$, $v_i'\in\R^d$, and symmetric $d\times d$ matrices
$M_i$, there is an even polynomial $P$ of degree at most $32$ such that
\begin{equation}
 (P,\nabla P,D^2P)(x_i)=(b_i,v_i',M_i)\qquad(i\in I_+).
\end{equation}
\item For every sufficiently small $\theta_0>0$ and then every
sufficiently small $t>0$, there is
a positive even real analytic probability density $p_{\mathrm{block},t}$
with
\begin{equation}
 (1-\delta)I\preceq D^2(-\log p_{\mathrm{block},t})
       \preceq(1+\delta)I,\qquad
 \operatorname{Cov}(p_{\mathrm{block},t})=(1-\theta_0t^{30})I .
\end{equation}
At inverse coefficient $t$, for every $i$,
\begin{equation}
 V_{q,p_{\mathrm{block},t}}(x_i)=0,\qquad
 D V_{q,p_{\mathrm{block},t}}(x_i)=-\theta_0t^{31}I .
\end{equation}
The symmetric self scaling also gives the first cross scaling in
dot-product coordinates. Writing $g_d$ for the standard Gaussian
density in $\R^d$, we may arrange that
\begin{equation}
 \inf_x\frac{p_{\mathrm{block},t}(x)}{g_d(x)}\ge c,\qquad
 \left\|\frac{p_{\mathrm{block},t}}{g_d}\right\|_{C_b^k}\le C_k
 \qquad(k\ge0).
\end{equation}
The densities are smooth in $t$ up to zero. For fixed $d,J,\delta$
the bounds $c,C_k$ are uniform in $\eta$. The choices of $\theta_0$
and the upper bound on $t$ may depend on $\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct the discrete law in parts~1 and~2 first. Part~3 will
follow by applying part~2 to the difference of two partition functions.

\subsubsection{The special coordinates}
Write $\gamma=N(0,1)$. The monic polynomial $\mathrm{He}_{24}$
is even by uniqueness. If it changed sign at only $k<24$ points
$r_1,\ldots,r_k$, then, by orthogonality,
\begin{equation}
 0=\int\mathrm{He}_{24}(x)\prod_{i=1}^k(x-r_i)\dd\gamma(x)>0,
\end{equation}
since the integrand is nonnegative and monic. Thus, the $24$ roots
are simple and, by parity, nonzero. For small $|w|$, denote the roots
of $\mathrm{He}_{24}-w$ by $r_i(w)$. They remain real and distinct.
Solve the Vandermonde system
\begin{equation}
 \lambda_w=\sum_{i=1}^{24}a_i(w)\delta_{r_i(w)},\qquad
 \sum_{i=1}^{24}a_i(w)r_i(w)^j=\int x^j\dd\gamma(x)
 \quad(0\le j\le23).
\end{equation}
For any polynomial $P$ of degree at most $47$, divide
\begin{equation}
 P=\mathrm{He}_{24} Q+R,\qquad \deg Q,\deg R\le23.
\end{equation}
The root identity and the orthogonality give
\begin{equation}
 \int P\dd \lambda_w=\int R\dd \gamma+w\int Q\dd \gamma
                    =\int P\dd \gamma+w\int Q\dd \gamma.
\end{equation}
Taking $P$ to be the square of the $i$th Lagrange polynomial gives
\begin{equation}
 a_i(0)=\int\left(\prod_{j\ne i}
       \frac{x-r_j(0)}{r_i(0)-r_j(0)}\right)^2\dd\gamma(x)>0.
\end{equation}
Positivity persists by continuity, and symmetry follows from
uniqueness. Within each group $c$ take the product
$\bigotimes_{b=1}^{J-1}\lambda_{\eta v_{c,b}}$.
Write $m_j=\int x^j\dd\gamma$ and, for $24\le j\le32$, let $Q_j$
be the quotient in the division of $x^j$. If $|\alpha|\le32$,
at most one index $b$ can have $\alpha_b\ge24$. In that case
\begin{equation}
 \E[u^\alpha\mid c]-\prod_l m_{\alpha_l}
 =\eta v_{c,b}\left(\int Q_{\alpha_b}\dd\gamma\right)
                   \prod_{l\ne b}m_{\alpha_l}.
\end{equation}
Otherwise the difference vanishes. Averaging in $c$ gives zero
since $\sum_c v_c=0$. At degree $24$ use $Q_{24}=1$.

\subsubsection{A discrete distribution in the remaining coordinates}
Put $D=d-J+1$. We seek a symmetric probability $\nu$ satisfying
\begin{equation}
 \int z^\beta\dd\nu(z)=\int z^\beta\dd\gamma_D(z)
 \quad(|\beta|\le32),\qquad \#\supp\nu\le CD^{25},
\end{equation}
where $\gamma_D$ is standard Gaussian and $C$ is independent of
$\delta$. We use Kuperberg's reduction by a linear code
\cite[Theorems~1.1 and~1.2 in the preprint]{ng:Kuperberg}. The choice
of five symbols gives the exponent $31-\lfloor31/5\rfloor=25$.

We first construct the requisite scalar quadrature. Let $X_1,X_2,X_3$
have the uniform laws on the lists
\begin{equation}
       (5,0,0,0,0),\qquad (5,5,0,0,0),\qquad (5,-5,0,0,0),
\end{equation}
counting repetitions. Write $k_n(X)$ for the $n$th derivative
at zero of $\log\E e^{sX}$. For each even order from $4$
through $32$, the three cumulants include both signs. We compute
the signs by integer arithmetic. Writing $m_j=\E X^j$, we obtain
\begin{equation}
 k_n=m_n-\sum_{j=1}^{n-1}\binom{n-1}{j-1}k_j m_{n-j}
\end{equation}
by differentiating the moment generating function as the exponential
of its logarithm. The respective inputs for $j\ge1$ are $5^{j-1}$,
$2\cdot5^{j-1}$, and $(1+(-1)^j)5^{j-1}$. Substitution gives the signs in the
following table.
\begin{equation}
\setlength{\arraycolsep}{2.2pt}
\begin{array}{c|*{15}{c}}
 n&4&6&8&10&12&14&16&18&20&22&24&26&28&30&32\\\hline
 X_1&+&-&+&-&-&+&-&+&+&-&+&-&-&+&-\\
 X_2&-&+&-&+&-&-&+&-&+&-&+&-&+&-&+\\
 X_3&-&-&+&-&+&-&-&+&-&+&-&+&+&-&+
\end{array}
\end{equation}
For positive rational $a$, consider the rational vectors
\begin{equation}
        (a^{2j}k_{2j}(X_i))_{j=2}^{16},\qquad i=1,2,3.
\end{equation}
If $\sum_{j=2}^{16}c_j y_j$ is a nonzero linear functional and
$j_0$ is the least index with $c_{j_0}\ne0$, choose $i$ by the sign
table. Then for all sufficiently small rational $a>0$,
\begin{equation}
 a^{-2j_0}\sum_{j=2}^{16} c_j a^{2j} k_{2j}(X_i)
 =c_{j_0} k_{2j_0}(X_i)+O(a^2)<0 .
\end{equation}
By compactness of the dual unit sphere we can choose finitely
many of the vectors, say $v_l$, such that
\begin{equation}
 \min_l c\cdot v_l<0\quad (|c|=1),\qquad
 0\in\operatorname{int}\operatorname{conv}\{v_l\},
\end{equation}
where the second assertion follows by separation. Choose a convex
representation $0=\sum_l\lambda_l v_l$ of minimal support and retain
only positive weights. If $\sum_l b_l v_l=0$, $\sum_l b_l=0$, and
$b\ne0$, put $\tau=\min_{b_l>0}\lambda_l/b_l$. Then
\begin{equation}
 \lambda_l-\tau b_l\ge0,\qquad \sum_l(\lambda_l-\tau b_l)=1,\qquad
 \sum_l(\lambda_l-\tau b_l)v_l=0,
\end{equation}
contradicting minimality. Thus, the columns $(1,v_l)$ are independent.
The unique solution for the $\lambda_l$ is rational. Clearing
denominators, we obtain positive integers $n_l$ such that
\begin{equation}
 \sum_l n_l a_l^{2j} k_{2j}(X_{i_l})=0\qquad(2\le j\le16).
\end{equation}
Take all the copies below independent. Then
\begin{align}
 S&=\sum_l a_l\sum_{k=1}^{n_l}(X_{i_l,k}-X'_{i_l,k}),&
 \Var S&=2\sum_l n_l a_l^2\Var(X_{i_l})>0,\\
 k_{2j}(S)&=2\sum_l n_l a_l^{2j}k_{2j}(X_{i_l})=0
     \quad(2\le j\le16),&
 k_{2j-1}(S)&=0\quad(j\ge1).
\end{align}
Consequently, $\E e^{s S/\sqrt{\Var S}}=e^{s^2/2}+O(s^{34})$ at zero.
The required scalar formula uses $L=2\sum_l n_l$ independent
uniform letters.

\subsubsection{Reducing the number of sites}

For all $D$ coordinates choose $DL$ distinct points $b$ in a
field $\mathbb F$ of cardinality $5^m\in[DL,5DL)$.
Take a nonzero $\mathbb F_5$-linear functional $\ell$ on this
field, a uniform $A\in\mathbb F_5$, and uniform $C_j\in\mathbb F$
for $1\le j\le31$, $5\nmid j$, all independent. Set
\begin{equation}
        U_b=A+\ell\bigg(\sum_{\substack{1\le j\le31\\5\nmid j}}
                            C_j b^j\bigg).
\end{equation}
To see that any $k\le32$ letters are jointly uniform, suppose a
linear functional on these letters vanishes identically. Varying
$A$ and each $C_j$ gives
\begin{align}
 \sum_b r_b U_b=0\quad\text{for all inputs}
 &\ \Longrightarrow\
 \sum_b r_b=0,\qquad \ell\left(C_j\sum_b r_b b^j\right)=0
                         \quad\text{for every }C_j,\notag\\
 &\ \Longrightarrow\
 \sum_b r_b b^j=0\qquad(1\le j\le31,\ 5\nmid j).
\end{align}
Here, $r_b\in\mathbb F_5$ and multiplication by a nonzero field
element is onto. Since $r_b^5=r_b$, for $j=5^a j_0\le31$ with
$5\nmid j_0$ we have
\begin{equation}
 \sum_b r_b b^j=\left(\sum_b r_b b^{j_0}\right)^{5^a}=0.
\end{equation}
The equations for $0\le j<k$ form an invertible Vandermonde system.
Thus, every $r_b=0$, proving surjectivity onto the selected letters.

Each term in the expansion of a monomial of degree at most $32$ in
the scalar sums involves at most $32$ letters. Thus, all the required
moments are unchanged. Multiplying the vector by an independent
uniform sign gives symmetry and at most
\begin{equation}
 2\cdot 5\cdot(5^m)^{31-\lfloor31/5\rfloor}
 \le 10(5DL)^{25}
\end{equation}
sites. A mass at zero may provisionally be split into a coincident pair.

\subsubsection{Perturbing the sites while preserving the prescribed moments}
First we record how to realize nearby moment tables by densities.
For the standard Gaussian density of $y=(u,z)$ in dimension $d$,
multiplication by
\begin{equation}
 1+\sum_{\substack{|\alpha|\le32\\|\alpha|\ \mathrm{even}}}
                 v_\alpha y^\alpha e^{-|y|^2}
\end{equation}
changes the even moments by the linear map
\begin{equation}
 v\longmapsto Mv,\qquad
 M_{\alpha\beta}=\int y^{\alpha+\beta}e^{-|y|^2}\dd\gamma_d(y).
\end{equation}
Indeed, $v^{\mathsf T}Mv=\int|\sum_\alpha v_\alpha y^\alpha|^2
 e^{-|y|^2}\dd\gamma_d(y)>0$ for $v\ne0$. If $R_v$ denotes the
multiplier above, then for fixed $d$ and small $|v|$,
\begin{align}
 \|R_v-1\|_{C_b^k}&\le C_{d,k}|v|,\qquad \inf R_v\ge1/2,\\
 \|D^2\log R_v\|_\infty
 &\le 2\|D^2R_v\|_\infty+4\|\nabla R_v\|_\infty^2<\delta .
\end{align}
Thus, every sufficiently close even moment table with mass one
can be realized with the asserted density bounds.

We split the transverse masses into equal opposite pairs,
allowing repeated sites provisionally. Take
\begin{equation}
 n=\max\left\{\text{number of pairs already present},\binom{D+24}{24}\right\}
       =O_L(D^{25})
\end{equation}
pairs. We may perturb the representatives $z_i$ arbitrarily little,
moving the opposite sites accordingly, so that
\begin{equation}
 \operatorname{rank}(z_i^\beta)_{|\beta|\le24,\,1\le i\le n}
       =\binom{D+24}{24}.
\end{equation}
Indeed, evaluation at all points separates polynomials. Choosing
a basis of the dual among these evaluations exhibits a maximal minor
which is a nonzero polynomial in the sites. If the perturbed points
have covariance $\Sigma$, replace them by $\widetilde z_i=\Sigma^{-1/2}z_i$.
Then
\begin{equation}
 \Cov(\widetilde z)=I,\qquad
 P(\widetilde z_i)=0\ \text{for all }i
 \ \Longrightarrow\ P\circ\Sigma^{-1/2}=0\ \Longrightarrow\ P=0
 \quad(\deg P\le24).
\end{equation}
Use this array, arbitrarily close to the original one, as a reference.

For each pair $\{u,-u\}$ in group $c$ place a separate copy at $u$
and reflect at $-u$. We may vary all $2n$ transverse positions at
$u$ independently. Indeed, for the reference moments and weights write
\begin{equation}
 V=(z_i^\beta)_{|\beta|\le24,\,1\le i\le2n},\qquad m=Va.
\end{equation}
Select columns $I$ with $V_I$ square and invertible. After moving the
points, set
\begin{equation}
 \widetilde a_{I^c}=a_{I^c},\qquad
 \widetilde a_I=\widetilde V_I^{-1}(m-\widetilde V_{I^c}a_{I^c})
       \longrightarrow a_I\qquad(\widetilde V\to V).
\end{equation}
Thus, $\widetilde V\widetilde a=m$ with all weights positive.
The moments at $-u$ are $(-1)^{|\beta|}m_\beta=m_\beta$.

Give each group mass $1/J$. Before perturbation the two coordinates
were independent, so for $|\alpha|+|\beta|\le32$ we had
\begin{equation}
 \E[u^\alpha z^\beta]=
 \left(\frac1J\sum_c\E[u^\alpha\mid c]\right)\int z^\beta\dd\nu(z)
 =\int u^\alpha z^\beta\dd\gamma_d(u,z).
\end{equation}
Take the perturbations small enough to stay in the neighborhood
of Gaussian moments just constructed. After perturbation,
\begin{equation}
 \E[u^\alpha z^\beta\mid c]=m_\beta\E[u^\alpha\mid c]
       \qquad(|\alpha|+|\beta|\le24).
\end{equation}
This proves the assertion on the group moments. For injectivity,
let $P$ have degree at most $23$ and vanish on the group. Then
\begin{equation}
 P(u,z)=\sum_{|\beta|\le23}P_\beta(u)z^\beta,\qquad
 P(u,\cdot)\equiv0\quad\text{for each }u\text{ in the group},
\end{equation}
by the transverse evaluation rank. Every $P_\beta$ vanishes on the
full Cartesian grid of $24$ points in each coordinate. Successive
univariate interpolation gives $P_\beta\equiv0$ for all $\beta$.

\subsubsection{Interpolation of values and derivatives}
Fix the special coordinates. To find a nonzero maximal minor
for interpolation it suffices to exhibit one choice of the remaining
coordinates, even outside the open set just constructed.
The number of opposite pairs is
\begin{equation}
 J\cdot\frac{24^{J-1}}2\cdot 2n=O_{J,L}(D^{25}).
\end{equation}
Assign to each pair a distinct $28$-element subset of
$\{1,\ldots,D\}$, with pairwise intersections of size at most $25$.
This is possible since each choice of $A$ excludes only
\begin{equation}
 \sum_{j=26}^{28}\binom{28}{j}\binom{D-28}{28-j}\le CD^2 .
\end{equation}
Thus, the greedy construction gives at least $\binom D{28}/(CD^2)
\gtrsim D^{26}$ sets, enough for all the representatives.

Use $\ind_A$ as the transverse position of the representative of
$A$, leaving its special coordinates fixed. For $p_A(z)=\prod_{l\in A}z_l$,
we have
\begin{equation}
 p_A(\ind_A)=1,\qquad
 \partial^\alpha p_A(\pm\ind_{A'})=0
       \quad(A'\ne A,\ |\alpha|\le2),
\end{equation}
since at least three factors vanish there. At the representative
$y=(u,\ind_A)$ choose $j$ with $y_j=1$ among the transverse
coordinates. The even map $\varphi(y)=y_j y$ satisfies
\begin{equation}
 D\varphi(y)=I+ye_j^{\mathsf T},\qquad \det D\varphi(y)=1+y_j=2 .
\end{equation}
Let $P$ be the prescribed quadratic Taylor polynomial at $y$ and
$Q$ the Taylor polynomial of degree two of $(P/p_A)\circ\varphi^{-1}$
at $\varphi(y)$, using the local inverse. Put $P_A=p_A(Q\circ\varphi)$.
Since $p_A(y)=1$, for small $h$,
\begin{align}
 P_A(y+h)
 &=p_A(y+h)\left(\frac{P(y+h)}{p_A(y+h)}
            +O\big(|\varphi(y+h)-\varphi(y)|^3\big)\right)\notag\\
 &=P(y+h)+O(|h|^3).
\end{align}
For a representative $y'$ associated to $A'\ne A$ and $|\alpha|\le2$,
\begin{equation}
 \partial^\alpha P_A(\pm y')
 =\sum_{\beta\le\alpha}\binom\alpha\beta
     \partial^\beta p_A(\pm y')\,
     \partial^{\alpha-\beta}(Q\circ\varphi)(\pm y')=0 .
\end{equation}
Each $P_A$ is even of degree at most $28+2\cdot2=32$. Summing over
$A$ gives all the prescribed data. The corresponding nonzero minor
remains nonzero on an open dense set, which intersects our open
set of positions with distinct sites and positive weights.

\subsubsection{Realizing the stationary sites}
Write $s_i(t)>0$ for the symmetric scaling factors of the self
coupling in dot-product coordinates. Set
\begin{equation}
 G_t(x)=\sum_i s_i(t)e^{t x\cdot x_i},\qquad
 s_i(t)G_t(x_i)=a_i.
\end{equation}
At $t=0$, we have $s_i(0)=a_i$. Taking logarithms and
differentiating with respect to the log scalings gives
\begin{equation}
 \left.\frac{\partial\log(s_iG_t(x_i))}{\partial\log s_j}\right|_{t=0,s=a}
 =\delta_{ij}+a_j,\qquad
 (I+\mathbf1 a^{\mathsf T})^{-1}=I-\tfrac12\mathbf1 a^{\mathsf T}.
\end{equation}
The implicit function theorem gives smooth scalings near zero.
Uniqueness gives equal scalings in each opposite pair.

For $2\le |\alpha|\le32$ even, prescribe the raw moment of the
target to be the corresponding moment of $q$ plus
$t^{32-|\alpha|}w_\alpha$, keeping mass one. Denote the density
obtained by the preceding linear perturbation of the Gaussian by
$p_{t,w}$ and define
\begin{equation}
 W_{t,w}(x)=\int \frac{e^{t x\cdot y}}{G_t(y)}
                    (p_{t,w}(y)\dd y-\dd q(y)).
\end{equation}
For every such parameter vector,
\begin{equation}
 \sum_i s_i(t) W_{t,w}(x_i)=0,\qquad
 \sum_i s_i(t) D^2 W_{t,w}(x_i)
       =t^2\left(\operatorname{Cov}(p_{t,w})-I\right).
\end{equation}
We require the following affine equations at every site
\begin{equation}
 W_{t,w}(x_i)=0,\qquad \nabla W_{t,w}(x_i)=0,\qquad
 D^2W_{t,w}(x_i)=-\theta_0 t^{32}G_t(x_i)I.
\end{equation}
To solve them, set
\begin{equation}
 \frac{e^{x\cdot v}}{\sum_i a_i e^{x_i\cdot v}}
       =\sum_\alpha A_\alpha(x)v^\alpha
\end{equation}
near $v=0$. Uniformly on compact observation sets, with any fixed
number of observation derivatives, we have
\begin{equation}
 t^{-32}W_{t,w}(x)
       =\sum_{\substack{2\le|\alpha|\le32\\|\alpha|\ \mathrm{even}}}
                       w_\alpha A_\alpha(x)+O(t).
\end{equation}
Indeed, write $A_{\alpha,t}$ for the coefficients obtained by
replacing $a_i$ by $s_i(t)$ in the generating function. Taylor
expansion at $v=0$ followed by $v=ty$ gives
\begin{align}
 W_{t,w}(x)
 &=\sum_{|\alpha|\le32}t^{|\alpha|} A_{\alpha,t}(x)
      \big(m_\alpha(p_{t,w})-m_\alpha(q)\big)+O(t^{33})\notag\\
 &=t^{32}\sum_{\substack{2\le|\alpha|\le32\\|\alpha|\ {\rm even}}}
          w_\alpha A_{\alpha,t}(x)+O(t^{33}),\qquad
 A_{\alpha,t}=A_\alpha+O(t).
\end{align}
For small $t$ the scalings are bounded below. On compact
observation sets each fixed derivative of the integrand in $t,x,w$
is dominated by $C(1+|y|)^C e^{C|y|}$ against the Gaussian and
the finite array. Hence, the extension to $t=0$ is smooth by
\begin{equation}
 t^{-32}W_{t,w}(x)=\frac{1}{31!}\int_0^1(1-r)^{31}
                      (\partial_t^{32} W)_{rt,w}(x)\dd r .
\end{equation}

To identify the range of the limiting map, observe that for
$0<|\alpha|\le32$,
\begin{align}
 A_\alpha(x)&=\frac{x^\alpha}{\alpha!}
                +\text{terms of degree less than }|\alpha|,\\
 \sum_i a_i A_\alpha(x_i)
 &=[v^\alpha]\frac{\sum_i a_i e^{x_i\cdot v}}{\sum_i a_i e^{x_i\cdot v}}=0.
\end{align}
Since $q$ is even, $A_\alpha$ has the parity of $|\alpha|$.
Thus, the even $A_\alpha$ with $|\alpha|>0$ form a basis of the
even polynomials of degree at most $32$ with zero $q$-mean.

Omit the value equation at one representative $i_0$. In the limiting
system the missing value is determined by
\begin{equation}
 P(x_{i_0})=-a_{i_0}^{-1}\sum_{i\in I_+\setminus\{i_0\}}a_iP(x_i).
\end{equation}
Part~2 now gives surjectivity. Write the reduced system after division
by $t^{32}$ as $L_t w=b_t$ and let $R$ be a right inverse of $L_0$. Then
\begin{equation}
 L_t R=I+O(t),\qquad |b_t|\le C(\theta_0+t),\qquad
 w=R(L_t R)^{-1}b_t,\quad |w|\le C'(\theta_0+t).
\end{equation}
Choose $\theta_0$ small and then $t$ small so that the moment table
stays in the prescribed neighborhood. Parity and the identity
$\sum_i s_i W_{t,w}(x_i)=0$ recover the deleted equations.

The actual cross plan from site $i$ has joint measure
\begin{equation}
 s_i(t) e^{t x_i\cdot y}
                 \frac{p_{t,w}(y)}{G_t(y)}\dd y .
\end{equation}
Indeed, its second marginal is $p_{t,w}$ by summation. Its mass at
the first site $x_i$ is
\begin{equation}
 s_i(t)\big(G_t(x_i)+W_{t,w}(x_i)\big)=s_i(t)G_t(x_i)=a_i .
\end{equation}
The Gibbs factorization proves optimality. The two row means are
the logarithmic gradients of $G_t+W_{t,w}$ and $G_t$, divided by
$t$. In particular,
\begin{align}
 V_{q,p_{t,w}}(x)
  &=t^{-1}\nabla\log(1+W_{t,w}(x)/G_t(x)),\\
 V_{q,p_{t,w}}(x_i)&=0,\qquad
 DV_{q,p_{t,w}}(x_i)=\frac{D^2 W_{t,w}(x_i)}{tG_t(x_i)}
                      =-\theta_0t^{31}I,\\
 t^2(\Cov(p_{t,w})-I)
  &=-\theta_0 t^{32}\sum_i s_i(t)G_t(x_i)I=-\theta_0t^{32}I .
\end{align}
This proves the lemma.
\end{proof}

\subsection{The joint target and the constraints on the last coordinate}\label{ng:sec:joining}

Apply Lemma~\ref{ng:lem:code-quadrature} with $r=120$ and $B=1$.
For $1<B^2<1.05$ rescale the nodes by $B$. The same prime $J$ works,
since
\begin{equation}
 \frac1J\sum_s (Bh_s)^k=B^k\int x^k\dd\gamma(x),\qquad
 \deg P(B\,\cdot)=\deg P .
\end{equation}
Here, $\gamma$ denotes the standard Gaussian on the line. Henceforth
$h_s$ denotes the rescaled node.

Apply Lemma~\ref{ng:lem:code-array} in both blocks with tolerance
at most $0.01$ and common $J,v_c,\eta,\theta_0$. We use the same
notation for the two arrays. Their dimensions, transverse sites, and
masses may differ. Take independent labels with joint law
\begin{equation}
 \mathbb P(i=i_0,j=j_0,G\in E)=a_{i_0}a_{j_0}\gamma_{1,B}(E)
\end{equation}
and put
\begin{equation}
 z_*=(x_i,x_j),\qquad
 F=h_{c(i)+c(j)},\qquad
 Y_\rho=\rho F+\sqrt{1-\rho^2}\,G,\qquad 0\le\rho\le1 .
\end{equation}
Write $\mu_\rho$ for the law of $(z_*,Y_\rho)$, so
$\mu_0=q\otimes q\otimes\gamma_{1,B}$. The coordinates of the ambient
space are denoted by $(z,H)=(x,x',H)$. Denote the special coordinates
of $x,x'$ by $u,u'$, respectively. The interpolation from $G$ to
$F$ keeps the moments of total degree at most $48$ fixed. The
following matrix records the changes at degree $49$.
\begin{equation}\label{ng:eq:code-D}
 D_{ab}=\eta^2\,\E[F v_{c(i),a}v_{c(j),b}],
 \qquad 1\le a,b\le J-1.
\end{equation}

\begin{lemma}\label{ng:lem:code-moments}
Through total degree $49$, the only possibly nonzero raw moments of
$\mu_\rho-\mu_0$ are
\begin{equation}\label{ng:eq:code-source-moments}
 \int H u_a^{24}(u'_b)^{24}\dd (\mu_\rho-\mu_0)=\rho D_{ab}.
\end{equation}
In particular, the polynomial
\begin{equation}
 \Psi(z)=\frac{1}{(24!)^2}
     \sum_{a,b=1}^{J-1}D_{ab}\,
                 \mathrm{He}_{24}(u_a)\mathrm{He}_{24}(u'_b)
\end{equation}
obeys
\begin{equation}\label{ng:eq:code-signal}
 \Psi(z_*)=\kappa F,\qquad \kappa=\frac{\eta^4}{(24!)^2}>0 .
\end{equation}
\end{lemma}

\begin{proof}
The sum $c(i)+c(j)$ is uniform and independent of either summand.
Thus, $F$ has the Gaussian moments through degree $120$, and by
independence of $F,G$,
\begin{equation}
 \E Y_\rho^l=\sum_{k=0}^l\binom lk\rho^k(1-\rho^2)^{(l-k)/2}
               \E F^k\,\E G^{l-k}=\E G^l\qquad(0\le l\le120).
\end{equation}
Write $m_{\alpha,c}=\E[x_i^\alpha\mid c(i)=c]$,
$m_\alpha=\E x_i^\alpha$ and use primes for the other block.
For $l\ge1$ and $|\alpha|+|\beta|+l\le49$, conditioning on the
groups and using the independence just noted gives
\begin{align}
 &\E[x_i^\alpha x_j^\beta Y_\rho^l]-m_\alpha m'_\beta\E G^l\notag\\
 &\qquad=\frac{1}{J^2}\sum_{c,d}
 (m_{\alpha,c}-m_\alpha)(m'_{\beta,d}-m'_\beta)
       \E\big[(\rho h_{c+d}+\sqrt{1-\rho^2}G)^l\big].
\end{align}
For a nonzero term we must have $24+24+1\le|\alpha|+|\beta|+l\le49$.
By the group moment identities this leaves only
\begin{align}
 \E[u_a^{24}(u'_b)^{24}Y_\rho]
 &=\frac1{J^2}\sum_{c,d}\eta v_{c,a}\,\eta v_{d,b}\,\rho h_{c+d}
 =\rho D_{ab},
\end{align}
which proves \eqref{ng:eq:code-source-moments}.

For the last assertion take fixed groups $c,d$ for the two sites.
Substituting \eqref{ng:eq:code-D} and the Hermite root identities gives
\begin{equation}
 \Psi(x_i,x_j)=
 \frac{\eta^4}{(24!)^2 J^2}
 \sum_{s,r\in\mathbb Z/J\mathbb Z}
 h_{s+r}(J\mathbf 1_{\{s=c\}}-1)(J\mathbf 1_{\{r=d\}}-1)
 =\frac{\eta^4}{(24!)^2}h_{c+d}.
\end{equation}
Here, every row and column of $(h_{s+r})_{s,r}$ has zero sum.
\end{proof}

\begin{lemma}\label{ng:lem:code-target}
Let $p_t^0=p_{\mathrm{block},t}\otimes p_{\mathrm{block},t}
\otimes\gamma_{1,B}$. For sufficiently small fixed $\eta>0$ and then
sufficiently small $t>0$, there is a positive, real analytic
density $p_t$ with
\begin{equation}
 0.93 I\prec D^2(-\log p_t)\prec 1.05 I .
\end{equation}
The $C_b^2$ norm of $\log(p_t/p_t^0)$ is $O(\eta^2)$, with constant
independent of $t,\eta$ in these ranges. The density is uniformly
comparable to $p_t^0$, with bounded spatial derivatives
of the ratio of each fixed order. Its last marginal is $\gamma_{1,B}$.
Its marginal on the first two blocks is $p_{\mathrm{block},t}^{\otimes2}$ and the block
conditional moments satisfy
\begin{equation}
 \E_{p_t}[z\mid H]=0,\qquad
 \E_{p_t}[zz^{\mathsf T}\mid H]=(1-\theta_0t^{30})I .
\end{equation}
Through total degree $49$,
the only possibly nonzero raw moments of $p_t-p_t^0$ are
\begin{equation}\label{ng:eq:code-target-moments}
 \int H u_a^{24}(u'_b)^{24}\dd (p_t-p_t^0)=2D_{ab}.
\end{equation}
The density is invariant under sign reversal of either of the first
two blocks separately.
\end{lemma}

\begin{proof}
For each $a\le J-1$, let $f_{a,t}(x)$ be a linear combination of
$x^\alpha e^{-|x|^2}$, $|\alpha|\le24$, such that
\begin{equation}
 \int x^\beta f_{a,t}(x)\dd p_{\mathrm{block},t}(x)
       =\mathbf 1_{\{\beta=24e_a\}}
                  \qquad(|\beta|\le24).
\end{equation}
For any polynomial $P=\sum_{|\alpha|\le24}a_\alpha x^\alpha$,
Lemma~\ref{ng:lem:code-array} gives
\begin{equation}
 \int P^2 e^{-|x|^2}\dd p_{\mathrm{block},t}
 \ge c\int P^2 e^{-|x|^2}\dd\gamma_d
 \ge c'\sum_\alpha |a_\alpha|^2 .
\end{equation}
The last inequality follows from equivalence of norms in fixed
dimension. Hence, the Gram matrix has uniformly bounded inverse,
so $\sup_{a,t,\eta}\|f_{a,t}\|_{C_b^k}<\infty$ for each $k$.
Evenness follows by uniqueness.
We take the bounded odd analytic function
\begin{equation}
 b(H)=H e^{-H^2}\bigg/\int H^2 e^{-H^2}\dd \gamma_{1,B}(H).
\end{equation}
Set
\begin{equation}
 \mathrm dp_t=
 \left(1+2 b(H)\sum_{a,b'=1}^{J-1}
              D_{ab'} f_{a,t}(x)f_{b',t}(x')\right)\dd p_t^0 .
\end{equation}
Write $R=p_t/p_t^0-1$. Then $\|R\|_{C_b^2}\lesssim\eta^2$ and
\begin{equation}
 D^2\log(1+R)=\frac{D^2R}{1+R}-\frac{\nabla R\otimes\nabla R}{(1+R)^2},
 \qquad
 \min(0.99,B^{-2})I\preceq D^2(-\log p_t^0)\preceq1.01 I .
\end{equation}
Since $B^{-2}>1/1.05$, smallness of $\eta$ gives the desired bounds.
The zero integrals of $b$ and of the $f_{a,t}$ give the two asserted
marginals and normalization. For a block monomial $x^\alpha(x')^\beta$
and a function $g$ of at most polynomial growth, its integral against
$g(H)\dd(p_t-p_t^0)$ is
\begin{equation}
 2\int gb\dd\gamma_{1,B}\sum_{a,b'} D_{ab'}
 \left(\int x^\alpha f_{a,t}(x)\dd p_{\mathrm{block},t}(x)\right)
 \left(\int (x')^\beta f_{b',t}(x')\dd p_{\mathrm{block},t}(x')\right).
\end{equation}
If $|\alpha|+|\beta|\le47$, one factor vanishes for every $g$.
Taking all bounded $g$ proves the conditional moment assertions.
For $g(H)=H^l$ and total degree at most $49$, the only terms left are
\begin{equation}
 \int H u_a^{24}(u'_b)^{24}\dd(p_t-p_t^0)
 =2\left(\int Hb(H)\dd\gamma_{1,B}\right)
      \sum_{k,j}D_{kj}\delta_{ak}\delta_{bj}=2D_{ab},
\end{equation}
as claimed.
\end{proof}

\begin{lemma}\label{ng:lem:code-rank}
For $1\le l\le 48$ let $\mathcal P_l$ be the restrictions to the
site pairs of polynomials in $z$ of total degree at most $48-l$.
If $P_l\in\mathcal P_l$ satisfy
\begin{equation}
             \sum_{l=1}^{48} l Y_\rho^{\,l-1} P_l(z_*)=0
                    \quad\text{almost surely},
\end{equation}
then every $P_l$ vanishes identically on the site pairs.
In particular, if $(P_{l,k})_k$ is a basis of $\mathcal P_l$, then
\begin{equation}
 \inf_{0\le\rho\le1}\ \inf_{\sum_{l,k}|a_{l,k}|^2=1}
 \E\left|\sum_{l,k}a_{l,k}lY_\rho^{l-1}P_{l,k}(z_*)\right|^2>0 .
\end{equation}
\end{lemma}

\begin{proof}
For $\rho<1$, we have
\begin{equation}
 \Law(Y_\rho\mid i,j)=\mathcal N(\rho h_{c(i)+c(j)},(1-\rho^2)B^2).
\end{equation}
Hence, $\sum_l l y^{l-1}P_l(x_i,x_j)=0$ for almost every $y$ and
every pair. Comparing coefficients proves the assertion.

For $\rho=1$, we work over $\mathbb C$. Let $M_c$ be the space of all
functions on the first-block labels in group $c$ and $L$ the space
of polynomials of degree at most $23$ in the first block. We use
primes in the second block. By Lemma~\ref{ng:lem:code-array},
\begin{equation}
 \ker(L\to M_c)=\ker(L'\to M'_d)=\{0\}.
\end{equation}
Identifying each polynomial with its restriction, choose complements
$M_c=L\oplus K_c$ and $M'_d=L'\oplus K'_d$.

Write a representative of $P_l$ as
$\sum_{\alpha,\beta}p_{\alpha\beta}^{\,l}x^\alpha(x')^\beta$.
Since $|\alpha|+|\beta|\le48-l\le47$, we have
\begin{align}
 A_{l,c}&=\sum_{\alpha,\beta:\,|\beta|\le23}p_{\alpha\beta}^{\,l}
        (x^\alpha|_c)\otimes(x')^\beta\in M_c\otimes L',\\
 B_{l,d}&=\sum_{\alpha,\beta:\,|\beta|\ge24}p_{\alpha\beta}^{\,l}
        x^\alpha\otimes((x')^\beta|_d)\in L\otimes M'_d,\\
 P_l|_{c,d}&=A_{l,c}+B_{l,d}.
\end{align}
In the second sum $|\alpha|\le23$. In particular, the first tensor
is independent of $d$ and the second of $c$.
All group pairs have positive probability and all label weights
are positive. Hence, for every $c,d$,
\begin{equation}
  \sum_{l=1}^{48}l h_{c+d}^{\,l-1}(A_{l,c}+B_{l,d})=0 .
\end{equation}
Let $\Pi_c$ be the projection of $M_c$ onto $K_c$ along $L$.
Projecting in the first factor, we obtain
\begin{equation}
 \sum_{l=1}^{48} l h_{c+d}^{l-1}(\Pi_c\otimes I)A_{l,c}=0
 \quad\text{for every }d
 \quad\Longrightarrow\quad (\Pi_c\otimes I)A_{l,c}=0
 \quad(1\le l\le48),
\end{equation}
since the polynomial has degree at most $47$ and $J$ distinct
roots. Projecting in the other factor gives
$(I\otimes\Pi'_d)B_{l,d}=0$. Both terms therefore lie in
$L\otimes L'$.

Put $\omega=e^{2\pi\mathrm i/J}$ and fix $s=c+d$. With the convention
$\widehat A_{l,n}=J^{-1}\sum_c\omega^{-nc}A_{l,c}$ and likewise for $B$,
\begin{equation}
 \frac1J\sum_c\omega^{-nc}B_{l,s-c}
 =\frac1J\sum_d\omega^{-n(s-d)}B_{l,d}
 =\omega^{-ns}\widehat B_{l,-n}.
\end{equation}
Taking the Fourier transform in $c$ therefore gives
\begin{equation}
 \sum_{l=1}^{48}l h_s^{\,l-1}\widehat A_{l,n}
   +\omega^{-ns}\sum_{l=1}^{48}l h_s^{\,l-1}\widehat B_{l,-n}=0
              \qquad(s\in\mathbb Z/J\mathbb Z).
\end{equation}
For $n\ne0$ apply Lemma~\ref{ng:lem:code-quadrature} with
frequency $-n$ in each coordinate of $L\otimes L'$. For $n=0$
use polynomial uniqueness. Thus,
\begin{equation}
 \widehat A_{l,n}=\widehat B_{l,-n}=0\quad(n\ne0),\qquad
 \widehat A_{l,0}+\widehat B_{l,0}=0 .
\end{equation}
Fourier inversion gives $P_l|_{c,d}=\widehat A_{l,0}+\widehat B_{l,0}=0$.
The asserted infimum is a minimum by continuity on the product of
$[0,1]$ and the coefficient sphere. It is positive by the first assertion.
\end{proof}

\subsection{An orbit converging rapidly to the prescribed sites}\label{ng:sec:fast}

At $t=0$, the linearization at the array has a large kernel.
We prescribe the rate of approach to the array for positive times,
then continue the resulting orbit backwards to the origin.

\begin{lemma}\label{ng:lem:fast}
Let $x=(x_i)$, $(a_i)$, and $p_{\mathrm{block},t}$ be as in
Lemma~\ref{ng:lem:code-array}. Write $\tau$ for physical time
multiplied by $t=1/\eps$. For every sufficiently small
$t>0$ there is a nonconstant complete centered solution
$Z(\tau)=(Z_i(\tau))$ of
\begin{equation}
 \frac{d Z_i}{d\tau}
 =\frac{1}{t}\left(
 B_{q_Z,p_{\mathrm{block},t}}(Z_i)-B_{q_Z,q_Z}(Z_i)\right),
 \qquad q_Z=\sum_i a_i\delta_{Z_i}.
\end{equation}
Opposite labels have opposite positions. For every $T\ge0$,
\begin{equation}\label{ng:eq:fast-ends}
 \max_i |Z_i(-T)|\le C e^{-0.98 T},
 \qquad
 \max_i |Z_i(T)-x_i|\le C e^{-1.85 T}.
\end{equation}
The constants are independent of $t$ and $T$. The product
trajectory $(Z_i(\tau),Z_j(\tau))$ with masses $a_i a_j$
satisfies the corresponding equation and estimates for
$p_{\mathrm{block},t}^{\otimes2}$.
\end{lemma}

\begin{proof}
On centered tuples put
\begin{equation}
 \langle U,W\rangle_a=\sum_i a_i U_i\cdot W_i,\qquad
 \Sigma(Z)=\sum_i a_i Z_iZ_i^{\mathsf T}.
\end{equation}
The right-hand side $F_t(Z)$ of the equation preserves centering since
\begin{equation}
 t\sum_i a_i F_t(Z)_i=\int y\dd p_{\mathrm{block},t}(y)-\sum_i a_iZ_i=0.
\end{equation}
On each fixed bounded set of centered tuples,
\begin{equation}\label{ng:eq:fast-exp}
 F_t(Z)=(I-\Sigma(Z))Z+R_t(Z),
 \qquad \|R_t\|_{C^2}\le Ct,\qquad R_t(0)=0.
\end{equation}
Here, a matrix acts on each entry of a tuple.

For a centered second marginal $\nu$, the linear term in the
logarithm of the partition function vanishes. By centering of $Z$ we also have
$[b]S=0$. Hence,
\begin{align}
 [b^2]\big(\log U(x)-\log U(0)\big)
   &=\tfrac12\int (x\cdot y)^2\dd\nu(y)
     =\tfrac12 x\cdot\Cov(\nu)x,\\
 F_t(Z)&=\big((1-\theta_0 t^{30})I-\Sigma(Z)\big)Z+O_{C^2}(t).
\end{align}
In the second line we used the expansion in Lemma~\ref{ng:lem:expansion}
on a fixed ball and divided the difference of the gradients by $t^2$.
At the zero tuple both conditional means vanish.

\subsubsection{Prescribing the approach to the sites}

Put $F_0(Z)=(I-\Sigma(Z))Z$. Let $P$ be orthogonal projection
in the weighted norm onto $\{Ax:A=A^{\mathsf T}\}$ and let
$Q=I-P$. For $A=A^{\mathsf T}$, using $\Sigma(x)=I$, we have
\begin{align}
 D\Sigma_x[W]&=\sum_i a_i(W_ix_i^{\mathsf T}+x_iW_i^{\mathsf T}),&
 D\Sigma_x[Ax]&=2A,\\
 \tr(A D\Sigma_x[QW])&=2\langle Ax,QW\rangle_a=0,&
 DF_0(x)[W]&=-D\Sigma_x[PW]x=-2PW .
\end{align}
Write
$N_t(W)=F_t(x+W)+2PW$. On $|W|_a\le r$, it vanishes at zero
by exact stationarity of $x$ and has Lipschitz constant at most
$C(t+r)$ by \eqref{ng:eq:fast-exp}.

Choose a fixed small $\delta>0$. On $\tau\ge0$ solve
\begin{align}
 PW(\tau)&=-\delta e^{-2\tau}x+
  \int_0^\tau e^{-2(\tau-u)}PN_t(W(u))\dd u,\\
 QW(\tau)&=-\int_\tau^\infty QN_t(W(u))\dd u .
\end{align}
For a continuous path let $\|W\|_*=\sup_{\tau\ge0} e^{1.9\tau}|W(\tau)|_a$.
The two integral operators have norms bounded respectively by
\begin{equation}
 \int_0^\infty e^{-(2-1.9)v}\dd v=10,\qquad
 \int_0^\infty e^{-1.9v}\dd v=1/1.9 .
\end{equation}
Thus, the right-hand side $\mathcal T$ of the two equations satisfies,
on the closed ball of radius $r=2\delta|x|_a$,
\begin{equation}
 \|\mathcal T(0)\|_*=\tfrac12 r,\qquad
 \Lip(\mathcal T)\le(10+1/1.9)C(t+r)<1/2
\end{equation}
for small $\delta$ and then small $t$. Differentiating the fixed
point equations gives $\dot W=-2PW+N_t(W)$. Hence, $Z=x+W$ is the
required forward solution and satisfies \eqref{ng:eq:fast-ends}
for positive times. Reversing opposite labels and changing sign
fixes $x$ and commutes with $\mathcal T$ by evenness. Uniqueness
gives the symmetry.

\subsubsection{Continuation backwards to the origin}

At $\tau=0$ put $Y=QW(0)$. Then $|Y|_a\le C\delta(t+\delta)$
by the second integral, and $D\Sigma_x[Y]=0$. In particular,
\begin{equation}
 \Sigma(Z(0))=(1-\delta)^2 I+\Sigma(Y)\prec(1-\delta)I .
\end{equation}
We follow this point backward in time. In the region
$\Sigma(Z)\preceq(1-\delta)I$ the tuples are uniformly bounded
and $|R_t(Z)|_a\le Ct |Z|_a$. Therefore,
\begin{equation}
 \frac{d\Sigma}{d\tau}=2\Sigma-2\Sigma^2+E,
 \qquad \|E\|_{\mathrm{op}}\le Ct\operatorname{tr}\Sigma .
\end{equation}
At a first contact in backward time, say at $\tau_0$, take a unit
eigenvector $e$ with $\Sigma(Z(\tau_0))e=(1-\delta)e$. Then
\begin{equation}
 0\ge\left.\frac{\dd}{\dd\tau} e^{\mathsf T}\Sigma(Z(\tau))e
           \right|_{\tau=\tau_0}
 \ge 2\delta(1-\delta)-Ctd>0 ,
\end{equation}
where the first inequality follows by considering $\tau>\tau_0$.
Thus, the solution stays bounded and continues to $-\infty$. There
\begin{equation}
 \frac12\frac{d}{d\tau}|Z|_a^2
 =\operatorname{tr}((I-\Sigma)\Sigma)+\langle Z,R_t(Z)\rangle_a
 \ge (\delta-Ct)|Z|_a^2 .
\end{equation}
For $Ct<\delta/2$, we conclude that $|Z(-T)|_a^2\le d e^{-\delta T}$.
Put $T_0=\delta^{-1}\log(100d)$. For $T\ge T_0$,
\begin{align}
 \|\Sigma(Z(-T))\|_{\mathrm{op}}&\le|Z(-T)|_a^2\le0.01,\\
 |Z(-T)|_a&\le |Z(-T_0)|_a e^{-(0.99-Ct)(T-T_0)}
                  \le C e^{-0.98T}.
\end{align}
Equivalence of the tuple norms gives \eqref{ng:eq:fast-ends}.
The two different limits show that the orbit is nonconstant.
The paired symmetry persists backward by uniqueness.

Finally, the product Gibbs density has the required marginals.
Thus, if $\nu_1,\nu_2$ are the two block targets or the two self marginals, then
\begin{equation}
 B_{q_1\otimes q_2,\nu_1\otimes\nu_2}(z_1,z_2)
 =\big(B_{q_1,\nu_1}(z_1),B_{q_2,\nu_2}(z_2)\big).
\end{equation}
Subtracting gives the product assertion.
\end{proof}

\subsection{Starting from an isotropic Gaussian}\label{ng:sec:startup}

We now prescribe the distribution of the blocks while they are
still close to the origin. The perturbation of the target will be
fixed before the common initial variance is chosen. As before, an
elapsed physical time $u$ corresponds to an elapsed time $tu$ in
the rescaled equation. Write
\begin{equation}
 D=d_1+d_2,\qquad \gamma_D=\mathcal N(0,I_D),\qquad
 \gamma=\mathcal N(0,1),\qquad \gamma_{1,B}=\mathcal N(0,B^2).
\end{equation}

\begin{lemma}\label{ng:lemma:startup}
Fix $1<B^2<1.05$, $D\ge1$, $\theta_0\ge0$, and $K<\infty$.
Let $(Y,BV)$ have law $p_t$. Suppose that $V\sim\gamma$ and
\begin{equation}
 \E[Y\mid V]=0,\qquad
 \E[YY^{\mathsf T}\mid V]=b I_D,\qquad
 b=1-\theta_0 t^{30}.
\end{equation}
Suppose the density ratio $r_t$ of $p_t$ relative to
$\gamma_D\otimes\gamma_{1,B}$ is real analytic and satisfies
\begin{equation}
 -D^2\log p_t\succeq0.92I,\qquad
 \inf_{t,y,h}r_t(y,h)>0,\qquad \sup_t\|r_t\|_{C_b^2}<\infty .
\end{equation}
There are $C,t_0,\alpha_0>0$ such that the following holds.
Let $0<t<t_0$, $0<\alpha<\alpha_0$, and let $W$ be a finite-valued
random vector in $\R^D$ with $\E W=0$ and $\|W\|_\infty\le K$.

For every $\delta_*>0$ there is a real analytic target $\widetilde p_t$
with the same two marginals and covariance as $p_t$, such that
\begin{equation}
 \|\log(\widetilde p_t/p_t)\|_{C_b^2}<\delta_*,\qquad
 -D^2\log\widetilde p_t\succeq0.91 I.
\end{equation}
Its relative density can be taken of the form
$\widetilde r_t(y,Bv)=r_t(y,Bv)+A(y)\cdot m(v)$ with $m$ even and centered.

For every sufficiently small $\sigma>0$, let $X$ be the flow for
$\widetilde p_t$ starting from $\sigma(G,U)$ with
$(G,U)\sim\gamma_D\otimes\gamma$. Write $Z$ for the first $D$
coordinates. At some finite elapsed time $T_{\rm end}$,
\begin{equation}
 W_2\big(\Law(X(T_{\rm end})),\Law(\alpha W)\otimes\gamma_{1,B}\big)
       \le C\alpha^{1.4},\qquad
 \sup_{0\le\tau\le T_{\rm end}}\|Z(\tau)\|_2\le C\alpha^{0.95}.
\end{equation}
The constant $C$ is independent of $t,\alpha,\delta_*$ and the number of
values of $W$. The perturbation and the threshold for $\sigma$ may
depend on $t,\alpha,\delta_*,W$.
\end{lemma}

\begin{proof}
We compute the response to a change of the conditional mean of
$Y$ given $V$. Along the scalar Gaussian trajectory,
this response is diagonal in the Hermite basis.

In the proof we translate the time variable $\tau$ so that
the scalar trajectory $w$ below satisfies $w(0)=B/2$. We use common
labels throughout. For an approximate trajectory $\widehat X$, put
\begin{equation}
 \mathcal R(\tau)=
 \|\dot{\widehat X}-t^{-1}F_{\widetilde p_t}(\widehat X)\|_2 .
\end{equation}
For any perturbation satisfying the asserted curvature bound,
\eqref{ng:eq:transfer-osl} gives, with $L=1/0.91$,
\begin{align}
 \tfrac12\frac{\dd}{\dd\tau}\|X-\widehat X\|_2^2
 &\le L\|X-\widehat X\|_2^2+\mathcal R\|X-\widehat X\|_2,\\
 \|X(\tau)-\widehat X(\tau)\|_2
 &\le e^{L(\tau-r)}\|X(r)-\widehat X(r)\|_2
      +\int_r^\tau e^{L(\tau-s)}\mathcal R(s)\dd s .
\end{align}
On functions of $U$ we use the norms of $L^p(\gamma)$.

\subsubsection{The scalar trajectory and the admissible perturbations}
Let $f(x)$ be the solution of $f/(1-f^2)=x$ in $(-1,1)$. The
Gaussian entropic coupling at standard deviations $w,B$ has
correlation $f(twB)$. Indeed, if $\pi_c$ is the standard bivariate
Gaussian law with correlation $c$, then
\begin{equation}
 \log\frac{\dd\pi_c}{\dd(\gamma\otimes\gamma)}(U,V)
 =-\tfrac12\log(1-c^2)-\frac{c^2(U^2+V^2)}{2(1-c^2)}
    +\frac{c}{1-c^2}UV .
\end{equation}
The last coefficient must equal $twB$ in the Gibbs factorization. Put
\begin{equation}
 c(\tau)=f(tw(\tau)B),\qquad d(\tau)=f(tw(\tau)^2),\qquad
 \dot w=t^{-1}(Bc-wd),\qquad w(0)=B/2 .
\end{equation}
For the unperturbed target the cross plan at $(0,wU)$ is
$\pi_c(\dd U,\dd V)\,p_t(\dd Y\mid V)$. Indeed, its density has
the preceding Gibbs factorization. Thus,
\begin{equation}
 \E[(Y,BV)\mid U]=(0,BcU),\qquad
 \E[(0,wU')\mid U]=(0,wdU)
\end{equation}
in the cross and self plans, respectively. This proves the scalar
equation. Since $f$ is strictly increasing,
\begin{equation}
 0<w<B\quad\Longrightarrow\quad c>d>0,\qquad
 t\dot w=B(c-d)+(B-w)d>0.
\end{equation}
The endpoints are equilibria, so $w$ is defined on $\R$ with
$w(-\infty)=0$ and $w(+\infty)=B$. As $w\downarrow0$,
\begin{align}
 f(x)=x+O(x^3)\quad&\Longrightarrow\quad\dot w=B^2w+O(w^3),\\
 \frac{\dd\tau}{\dd w}-\frac1{B^2 w}=O(w)\quad
 &\Longrightarrow\quad\tau=B^{-2}\log w+C_*+O(w^2).
\end{align}
Exponentiating gives $w(\tau)=c_*e^{B^2\tau}(1+O(e^{2B^2\tau}))$
as $\tau\to-\infty$, with $c_*>0$.

Given an even, centered, real analytic $m\colon\R\to\R^D$
of small $C_b^2$ norm, set
\begin{equation}
 r_{t,m}(y,Bv)=r_t(y,Bv)+A(y)\cdot m(v),\qquad
 A(y)=c_D y e^{-|y|^2},\qquad
 \int yA(y)^{\mathsf T}\dd\gamma_D(y)=I_D .
\end{equation}
Both marginals are unchanged since $\int A\dd\gamma_D=\int m\dd\gamma=0$.
Denoting expectation for the new law by $\E_m$, we have
\begin{align}
 \E_m[Y\mid V]&=m(V),\\
 \E_m[YY^{\mathsf T}\mid V]
 &=bI_D+\int yy^{\mathsf T}(A(y)\cdot m(V))\dd\gamma_D(y)=bI_D,\\
 \E_m[YBV]&=B\int vm(v)\dd\gamma(v)=0 .
\end{align}
The bounds on $r_t$ give
$\|\log(r_{t,m}/r_t)\|_{C_b^2}\le C\|m\|_{C_b^2}$.
Also $\sup_v \E_m[e^{|Y|^2/4}\mid V=v]\le C$.

\subsubsection{A quantitative response estimate}
For $v$ a function of $U$ define
\begin{align}
 M_\rho v(u)&=\int v(\rho u+\sqrt{1-\rho^2}\,z)\dd\gamma(z),\\
 \mathcal A(\tau)&=b(I-M_{c^2})-t^{-1}M_d.
\end{align}
Let $X=(v(U),wU)$ and $\delta=\|v\|_\infty$. For $\delta$ small we claim
\begin{equation}\label{ng:eq:start-response}
 \left\|t^{-1}F_{\widetilde p_t}(X)
       -\big(\mathcal A(\tau)v+t^{-1}M_c m,\dot w U\big)\right\|_2
 \le C\big(\delta^{3/2}+\delta\|m\|_\infty\big),
\end{equation}
uniformly as $t\downarrow0$. Here, $\widetilde p_t$ denotes the target
with relative density $r_{t,m}$.

Let $\pi_0$ be the scalar cross plan extended by the \emph{perturbed}
conditional target. The new cross optimizer minimizes relative entropy
to the normalized tilt of $\pi_0$ by $e^x$, where
\begin{equation}
               x=t\big(v(U)-M_c v(V)\big)\cdot Y .
\end{equation}
The subtracted term depends only on the second label. The lifted
optimizer on labels is equivalent to the physical one by conditioning
on the positions. If $\delta>0$, truncate $Y$ radially at
$R=(t\delta)^{-1/4}$ to $Y_R$ and put
\begin{equation}
 x_R=t\big(v(U)-M_c v(V)\big)\cdot
       \big(Y_R-\E_{\pi_0}[Y_R\mid V]\big).
\end{equation}
Since $Y$ and $U$ are conditionally independent given $V$,
\begin{align}
 \E_{\pi_0}[x_R\mid U,V]
 &=t(v(U)-M_c v(V))\cdot\E_{\pi_0}[Y_R-\E_{\pi_0}[Y_R\mid V]\mid V]=0,\\
 \E_{\pi_0}[x_R\mid Y,V]
 &=t\big(\E_{\pi_0}[v(U)\mid V]-M_cv(V)\big)\cdot
       (Y_R-\E_{\pi_0}[Y_R\mid V])=0 .
\end{align}
Also $|x_R|\le 4t\delta R<1$, so $(1+x_R)\pi_0$ is feasible.
With expectations under $\pi_0$, the conditional Gaussian bound gives
\begin{align}
 \|x-x_R\|_2 &\le C t\delta(e^{-c_1 R^2}+\|m\|_\infty),\\
 \E \big[|x|^3e^{|x|}+|x_R|^3\big]&\le C(t\delta)^3 .
\end{align}
Writing $\rho=e^x\pi_0/\E e^x$, expansion of the logarithms
therefore gives
\begin{align}
 \KL((1+x_R)\pi_0\mid\rho)
 &=
 \tfrac12\E x_R^2-\E (x_R x)
               +\tfrac12\operatorname{Var}(x)+O((t\delta)^3)\notag\\
 &\le C\big((t\delta)^3+(t\delta)^2\|m\|_\infty^2\big).
\end{align}
Indeed, $\E[x\mid Y,V]=0$, so the quadratic terms add up to
$\tfrac12\|x-x_R\|_2^2$. By minimality the optimizer $\pi$ satisfies
\begin{equation}
 \KL(\pi\mid\rho)\le\KL((1+x_R)\pi_0\mid\rho).
\end{equation}
For $\delta=0$, we simply have $\pi=\rho=\pi_0$.

To compare the row means put $Z=(Y,V-cU)$. Since $|x|\le2t\delta |Y|$
and $V-cU$ given $U$ is centered Gaussian under $\pi_0$, for small $c_0>0$
\begin{align}
 \E_{\pi_0}[e^x\mid U]&\ge e^{-2t\delta\E_{\pi_0}[|Y|\mid U]}\ge c_1,\\
 \E_\rho[e^{c_0|Z|^2}\mid U]
 &\le c_1^{-1}\E_{\pi_0}\big[e^{c_0|Z|^2+2t\delta|Y|}\mid U\big]\le C .
\end{align}
Write $\Delta(U)=\E_\pi[Z\mid U]-\E_\rho[Z\mid U]$. For any unit vector $e$,
\begin{equation}
 \log\E_\rho\big[\exp(ae\cdot(Z-\E_\rho[Z\mid U]))\mid U\big]\le Ca^2
 \qquad(a\in\R).
\end{equation}
This follows by Taylor expansion for $|a|\le 1$ and the Gaussian
moment bound for $|a|>1$. The entropy inequality now yields
\begin{equation}
 \frac{|\Delta(U)|^2}{4C}
 =\sup_{a,e}\big(ae\cdot\Delta(U)-Ca^2\big)
 \le\KL\big(\pi(\cdot\mid U)\mid\rho(\cdot\mid U)\big).
\end{equation}
Writing $\rho_1$ for the first marginal of $\rho$, we obtain
\begin{align}
 \|\Delta\|_2^2
 &\le 4C\big(\KL(\pi\mid\rho)-\KL(\gamma\mid\rho_1)\big)\notag\\
 &\le C'\big((t\delta)^3+(t\delta)^2\|m\|_\infty^2\big).
\end{align}

For the tilted means, first observe that
\begin{align}
 \E_{\pi_0}[e^x\mid U,V]
 &=1+t(v(U)-M_c v(V))\cdot m(V)+O((t\delta)^2),\\
 \E_{\pi_0}[Yx\mid U]
 &=tb\big(v(U)-M_c M_c v(U)\big),\\
 \E_{\pi_0}[(V-cU)e^x\mid U]
 &=\E_{\pi_0}[(V-cU)(e^x-1)\mid U]\notag\\
 &=O\big((t\delta)^2+t\delta\|m\|_\infty\big).
\end{align}
Expanding $Ye^x$ and dividing by $\E_{\pi_0}[e^x\mid U]$ gives,
uniformly in $U$,
\begin{align}
 \E_\rho[Y\mid U]
 &= M_c m+t b(v-M_{c^2}v)
           +O((t\delta)^2+t\delta\|m\|_\infty),\\
 \E_\rho[V\mid U]
 &= cU+O((t\delta)^2+t\delta\|m\|_\infty).
\end{align}
Here, we have used $M_c M_c=M_{c^2}$.

For the self plan, the change in the integrand of the interaction term is $t
v(U)\cdot v(U')$.
If $\pi_s^0,\pi_s$ are the original and new self plans on labels,
\eqref{ng:eq:transfer-entropy} and Pinsker's inequality give
\begin{equation}
 D_{\rm sym}
 \le t\delta^2\int|\dd\pi_s-\dd\pi_s^0|
 \le Ct\delta^2\sqrt{D_{\rm sym}},
 \qquad
 D_{\rm sym}=\KL(\pi_s\mid\pi_s^0)+\KL(\pi_s^0\mid\pi_s).
\end{equation}
Applying Pinsker's inequality on each row for $v(U')$ and the
preceding entropy bound for $U'-dU$ yields
\begin{align}
 \|\E_{\pi_s}[v(U')\mid U]-M_d v\|_2
 &\le C\delta\sqrt{D_{\rm sym}}\le Ct\delta^3,\\
 \|\E_{\pi_s}[wU'\mid U]-wdU\|_2
 &\le Cw\sqrt{D_{\rm sym}}\le Cwt\delta^2 .
\end{align}
After subtraction and division by $t$, the error is bounded by
\begin{equation}
 C\big(t^{1/2}\delta^{3/2}+\delta\|m\|_\infty
                  +(t+w)\delta^2+\delta^3\big),
\end{equation}
which proves \eqref{ng:eq:start-response}.

\subsubsection{Choosing the perturbation in the Hermite basis}
For the moment fix an arbitrary even, centered function $W_*(U)$
with $\|W_*\|_{40}\le K$. For the probabilists' Hermite polynomials
$H_j$ we have
\begin{equation}
 M_\rho(e^{zu-z^2/2})=e^{\rho zu-\rho^2z^2/2},
 \qquad M_\rho H_j=\rho^j H_j .
\end{equation}
Fix $0<\rho_0<1/\sqrt{39}$. If $k_{\rho_0}(u,\cdot)$ is the kernel of
$M_{\rho_0}$ relative to $\gamma$, completing the square gives
\begin{equation}
 \|k_{\rho_0}(u,\cdot)\|_2^2
 =(1-\rho_0^4)^{-1/2}\exp\left(\frac{\rho_0^2u^2}{1+\rho_0^2}\right).
\end{equation}
The right-hand side is in $L^{20}(\gamma)$. Hence, for $g$ even and
centered and $0\le\rho\le\rho_0$, Cauchy--Schwarz gives
\begin{equation}
 \|M_\rho g\|_{40}
 =\|M_{\rho_0}M_{\rho/\rho_0}g\|_{40}
 \le C\|M_{\rho/\rho_0}g\|_2
 \le C(\rho/\rho_0)^2\|g\|_2 .
\end{equation}
For completeness, if $p=2$ or $40$ and $g\in L^{p/(p-1)}(\gamma)$
annihilates the polynomials, H\"older's inequality gives
\begin{equation}
 \int |g(x)|e^{R|x|}\dd\gamma(x)<\infty\quad(R>0),\qquad
 \int e^{zx}g(x)\dd\gamma(x)
 =\sum_{k\ge0}\frac{z^k}{k!}\int x^k g(x)\dd\gamma(x)=0 .
\end{equation}
Taking $z$ imaginary and using Fourier uniqueness gives $g=0$.
This proves polynomial density in both spaces.

Since $0<c,d\le t B^2$, on this subspace
\begin{equation}
 \|\mathcal A-bI\|_{40\to40}
 \le C(bc^4+t^{-1}d^2)\le Ct .
\end{equation}
The operators commute. Therefore, for small enough $t$ and $a=0.99$,
\begin{equation}
 \left\|\exp\left(-\int_r^\tau\mathcal A(l)\dd l\right)
                  \right\|_{40\to40}\le e^{-a(\tau-r)}
                      \qquad (r\le\tau).
\end{equation}
The eigenvalue on every even degree $j\ge2$ satisfies
\begin{equation}
              a\le\lambda_j(\tau)=b(1-c(\tau)^{2j})
                              -t^{-1}d(\tau)^j\le 1 .
\end{equation}
Choose a centered even polynomial $W_N$ within $\alpha^{0.4}$ of
$W_*$ in $L^{40}$. For a terminal time $T>1$, set
\begin{equation}
 I_j(T)=t^{-1}\int_{-\infty}^T
          c(r)^j\exp\left(\int_r^T\lambda_j(l)\dd l\right)
                         {\rm d}r,\qquad
 (m_T)_j=\alpha (W_N)_j/I_j(T)
\end{equation}
on the Hermite degrees of $W_N$, setting the other coefficients
of $m_T$ equal to zero. For each of these degrees $j\ge2$,
\begin{align}
 \int_{-\infty}^0 c(r)^j\exp\left(\int_r^T\lambda_j(l)\dd l\right)\dd r
 &\le C_{t,j}e^T\int_{-\infty}^0 e^{(jB^2-1)r}\dd r<\infty,\\
 I_j(T)&\ge t^{-1}e^{aT}\int_{-1}^0 c(r)^j\dd r
       \ge c_{t,j}e^{aT}>0 .
\end{align}
Differentiating $v_j(\tau)=I_j(\tau)(m_T)_j$ gives
\begin{align}
 \dot v_j&=\lambda_j v_j+t^{-1}c^j(m_T)_j,\qquad
 v_j(T)=\alpha(W_N)_j,\\
 \dot v&=\mathcal A(\tau)v+t^{-1}M_{c(\tau)}m_T,\qquad v(T)=\alpha W_N .
\end{align}
In what follows $C_*$ may depend on $t,N,W_N$ but is independent
of $T$.

For the target under consideration, we choose a centered, even, bounded,
analytic function
$\widetilde m_T$ such that
\begin{equation}
 \|\widetilde m_T-m_T\|_2\le e^{-4T},\qquad
 \|\widetilde m_T\|_{C_b^2}
          \le C_*(1+T)^{C_*}\alpha e^{-aT}.
\end{equation}
Indeed, let $g_T$ be the product of $m_T$ with a smooth even
cutoff equal to one on $[-A\sqrt T,A\sqrt T]$ and zero outside
$[-2A\sqrt T,2A\sqrt T]$, obtained by dilation. Put
$h_T(u)=\int g_T(u+e^{-6T}z)\dd\gamma(z)$ and
$\widetilde m_T=h_T-\int h_T\dd\gamma$. Then $h_T$ is real analytic and
\begin{align}
 \|\widetilde m_T\|_{C_b^2}
 &\le 2\|g_T\|_{C_b^2}\le C_*(1+T)^{C_*}\alpha e^{-aT},\\
 \|\widetilde m_T-m_T\|_2
 &\le 2\big(\|g_T-m_T\|_2+e^{-6T}\|g_T'\|_\infty\big)\notag\\
 &\le C_*(1+T)^{C_*}\alpha e^{-aT}(e^{-A^2T/8}+e^{-6T}).
\end{align}
Choose $A$ so that $a+A^2/8>4$. Since $w(T)\uparrow B$, we may
then take $T$ so large that
\begin{equation}
 \|\widetilde m_T-m_T\|_2\le e^{-4T},\qquad
 0<B-w(T)\le\alpha^{1.4},\qquad
 C\|\widetilde m_T\|_{C_b^2}<\min\{\delta_*,0.01\}.
\end{equation}
Here, $C$ is the constant in the estimate on the log ratio, enlarged
if necessary to bound the operator norm of its Hessian as well.
For $\widetilde p_t$ with relative density $r_{t,\widetilde m_T}$,
we obtain
\begin{align}
 \|\log(\widetilde p_t/p_t)\|_{C_b^2}
 &\le C\|\widetilde m_T\|_{C_b^2}<\delta_*,\\
 -D^2\log\widetilde p_t
 &\succeq -D^2\log p_t-C\|\widetilde m_T\|_{C_b^2}I
 \succeq (0.92-0.01)I=0.91I .
\end{align}
We will impose further lower bounds on $T$, all independent of
$\sigma$. Once $T$ is fixed, we use this same target throughout
the evolution and for every sufficiently small $\sigma$.

\subsubsection{A bounded approximate trajectory}
The polynomial profile $v$ need not be bounded, whereas
\eqref{ng:eq:start-response} requires a small supremum norm. We
truncate $v$ with an error bound independent of its degree near
the terminal time. Define
\begin{equation}
   \ell(\tau)=\alpha e^{-a(T-\tau)}
                       \min\{1,e^{(2B^2-a)\tau}\}.
\end{equation}
There is a finite $\tau_*\ge0$, independent of $T$, such that
\begin{equation}
 \|v(\tau)\|_{40}+\|\dot v(\tau)\|_{40}\le
 \begin{cases}
 C\ell(\tau),&\tau_*\le\tau\le T,\\
 C_*\ell(\tau),&\tau\le\tau_* .
 \end{cases}
\end{equation}
Indeed, variation of constants backwards from $T$ gives
\begin{align}
 \|v(\tau)\|_{40}
 &\le (K+1)\alpha e^{-a(T-\tau)}
    +t^{-1}\int_\tau^T e^{-a(r-\tau)}\|M_{c(r)}m_T\|_{40}\dd r\notag\\
 &\le (K+1)\alpha e^{-a(T-\tau)}+C_*\alpha e^{-aT}.
\end{align}
Choose $\tau_*\ge0$ so that $C_*e^{-a\tau_*}\le1$, also for the
analogous bound on the forcing in the equation for $\dot v$. For
$\tau\le0$, on each of the finitely many degrees in $W_N$,
\begin{equation}
 I_j(\tau)\le C_*\int_{-\infty}^{\tau}e^{jB^2r+\tau-r}\dd r
   =\frac{C_*e^{jB^2\tau}}{jB^2-1},\qquad
 I'_j=\lambda_j I_j+t^{-1}c^j .
\end{equation}
Together with boundedness on $[0,\tau_*]$, this proves the second bound.

Put $\beta=0.95$. We choose a smooth odd map $\chi$ which equals the
identity on the ball of radius $1/2$, vanishes off the unit ball, and
satisfies $|\chi|\le1$. Set
\begin{equation}
 \widehat v=\ell^\beta\left(\chi(v/\ell^\beta)
                      -\E\chi(v/\ell^\beta)\right),\qquad
 \|\widehat v\|_\infty\le2\ell^\beta .
\end{equation}
This is centered and even in $U$. For almost every $\tau$,
\begin{equation}
  \|\widehat v-v\|_2+\|\dot{\widehat v}-\dot v\|_2
      \le C\ell^{\,\beta+20(1-\beta)}
                            \qquad (\tau\ge\tau_*),
\end{equation}
and the same bound holds with $C_*$ earlier. Indeed, outside
$E_\tau=\{|v|>\ell^\beta/2\}$ the cutoff changes neither $v$ nor
its derivative. Since $|\dot\ell|/\ell\le 2B^2$, differentiation
of the dilation and H\"older's inequality give, for $\tau\ge\tau_*$,
\begin{align}
 \gamma(E_\tau)&\le (2\ell^{-\beta}\|v\|_{40})^{40}
                     \le C\ell^{40(1-\beta)},\\
 \|\widehat v-v\|_2+\|\dot{\widehat v}-\dot v\|_2
 &\le C\|(|v|+|\dot v|+\ell^\beta)\mathbf 1_{E_\tau}\|_2\notag\\
 &\le C\big(\ell\gamma(E_\tau)^{19/40}
              +\ell^\beta\gamma(E_\tau)^{1/2}\big)\le C\ell^{1.95}.
\end{align}
Here, centering is an orthogonal projection in $L^2$. The same bound
holds for $\|\mathcal A(\widehat v-v)\|_2$ by the eigenvalue bounds.

We now estimate the residual of $\widehat X=(\widehat v,wU)$
for the target with input $\widetilde m_T$. Subtracting the
equation for $v$ in \eqref{ng:eq:start-response} gives
\begin{align}
 \mathcal R(\tau)
 &\le\|\dot{\widehat v}-\dot v\|_2+\|\mathcal A(\widehat v-v)\|_2
       +t^{-1}\|M_c(\widetilde m_T-m_T)\|_2\notag\\
 &\quad+C\big(\|\widehat v\|_\infty^{3/2}
                       +\|\widehat v\|_\infty\|\widetilde m_T\|_\infty\big)\notag\\
 &\le C\big(\ell^{1.95}+t^{-1}c^2e^{-4T}
            +\ell^{1.425}+\ell^\beta\|\widetilde m_T\|_\infty\big)
               \qquad(\tau\ge\tau_*).
\end{align}
Here, $3\beta/2=1.425$ and $M_c$ has norm $c^2$ on centered even $L^2$.
The same estimate holds with $C_*$ for earlier times. For large
$T$ on $[\tau_*,T]$ we have $\|\widetilde m_T\|_\infty\le\ell^\beta$,
so integration gives
\begin{equation}
     \int_{\tau_*}^T e^{L(T-r)}\mathcal R(r)\dd r
       \le C\frac{\alpha^{1.425}}{1.425a-L}+C e^{-(4-L)T},
\end{equation}
since $1.425a>L$ and $c^2/t$ is uniformly bounded.
On the earlier interval the corresponding integral tends to zero
as $T\to\infty$ at fixed $t,\alpha,W_N$. Indeed, up to a factor
$C_*(1+T)^{C_*}$, the three errors for $r\le0$ are bounded by
\begin{equation}
 e^{-1.425aT}e^{2.85B^2r},\qquad
 e^{-(1+\beta)aT}e^{2\beta B^2r},\qquad
 e^{-4T}e^{2B^2r}.
\end{equation}
On $[0,\tau_*]$ replace the factors in $r$ by constants. For
each of the three pairs of exponents $(\mu,\nu)$ above,
\begin{equation}
 \int_{-\infty}^0 e^{L(T-r)}e^{-\mu T+\nu r}\dd r
   =\frac{e^{-(\mu-L)T}}{\nu-L},\qquad
 \int_0^{\tau_*} e^{L(T-r)-\mu T}\dd r\le L^{-1}e^{-(\mu-L)T}.
\end{equation}
Since $\mu,\nu>L$, both estimates tend to zero even after
multiplication by $C_*(1+T)^{C_*}$.

\subsubsection{Equal Gaussian scales at the initial time \texorpdfstring{$\tau_\sigma$}{tau(sigma)}}
For each sufficiently large $T$, keep the corresponding target fixed
and start the trajectory $X$ at the time $\tau_\sigma$ given by
\begin{equation}
 w(\tau_\sigma)=\sigma,\qquad X(\tau_\sigma)=\sigma(G,U),\qquad
 \tau_\sigma=B^{-2}\log\sigma+O(1).
\end{equation}
Put $R_\sigma=A_0\sqrt{\log(1/\sigma)}$ and
$E_\sigma=\{|(G,U)|>R_\sigma\}$.
On $E_\sigma^c$ keep $(G,U)$, and on $E_\sigma$ draw a fresh pair
from the conditional law given $E_\sigma^c$. Denote the resulting
pair by $(G^\sigma,U^\sigma)$ and the trajectory from this truncated
Gaussian by $X^\sigma$. The truncated law is centered. At time
$\tau_\sigma$ we have
\begin{align}
 \|X-X^\sigma\|_2^2
 &\le 2\sigma^2\E\big[(|(G,U)|^2+R_\sigma^2)\mathbf1_{E_\sigma}\big]\notag\\
 &\le C\sigma^2 e^{-R_\sigma^2/4}\le C\sigma^{2J},
\end{align}
for any prescribed $J$ by taking $A_0$ large. Thus,
\begin{equation}
 \sup_{\tau_\sigma\le\tau\le T}\|X(\tau)-X^\sigma(\tau)\|_2
 \le C e^{L(T-\tau_\sigma)}\sigma^J\le C_T\sigma^{J-L/B^2}.
\end{equation}

For a centered compact source in a ball of radius $r\le1$ the
scaled field there satisfies
\begin{equation}
    \sup_{|x|\le r}\big|
      t^{-1}(B_{\rm cross}(x)-B_{\rm self}(x))
                -\operatorname{diag}(bI_D,B^2)x\big|\le C r^2 .
\end{equation}
Write $\E_x$ for expectation in the cross row at $x$. By averaging
choose $x_0$ in the ball with $\E_{x_0}e^{c|y|^2}\le C$. For $|x|\le r$,
the tilt formula and Jensen's inequality yield
\begin{equation}
 \E_x |y|^3=
 \frac{\E_{x_0}[|y|^3e^{t(x-x_0)\cdot y}]}{\E_{x_0}[e^{t(x-x_0)\cdot y}]}
 \le e^{2tr\E_{x_0}|y|}\E_{x_0}[|y|^3e^{2tr|y|}]\le C .
\end{equation}
Set $\Sigma=\operatorname{diag}(bI_D,B^2)$. For $g(y)=y$ or
$yy^{\mathsf T}$, differentiation of the tilt gives
\begin{equation}
 \partial_i\E_x[g]=t\operatorname{Cov}_x(g,y_i),\qquad
 \left|\E_x[g]-\int g\dd p\right|
 \le\int|\E_x[g]-\E_z[g]|\dd q(z)\le Ctr,
\end{equation}
where $q$ is the source and $p$ the perturbed target. Hence, writing
$V=B_{\rm cross}-B_{\rm self}$, we have
\begin{align}
 \|D(t^{-1}V)(x)-\Sigma\|
 &\le\|\operatorname{Cov}_x(y)-\Sigma\|
        +\|\operatorname{Cov}_{{\rm self},x}(y)\|\le Ctr+Cr^2,\\
 |t^{-1}V(x)-\Sigma x|
 &\le\int|t^{-1}(V(x)-V(z))-\Sigma(x-z)|\dd q(z)
 \le 2r(Ctr+Cr^2).
\end{align}
In the last line we used $\int V\dd q=\int y\dd p-\int z\dd q=0$,
an identity which also implies preservation of centering.

Set $u_\sigma=(\log(1/\sigma))^{-3}$ and $w(\tau_u)=u_\sigma$.
For $\tau_\sigma\le r\le\tau\le\tau_u$, the scalar asymptotic gives
\begin{equation}
 \frac{w(\tau)}{w(r)}
 =e^{B^2(\tau-r)}\big(1+O(w(\tau)^2)\big).
\end{equation}
Thus, as long as $\|X^\sigma(\tau)\|_\infty\le C_0R_\sigma w(\tau)$,
variation of constants gives
\begin{align}
 &\|X^\sigma(\tau)-e^{(\tau-\tau_\sigma)\Sigma}X^\sigma(\tau_\sigma)\|_\infty\notag\\
 &\qquad\le CC_0^2R_\sigma^2\int_{\tau_\sigma}^\tau
          e^{B^2(\tau-r)}w(r)^2\dd r\notag\\
 &\qquad\le CC_0^2R_\sigma^2 w(\tau)^2
           \int_{\tau_\sigma}^\tau e^{-B^2(\tau-r)}\dd r
 \le C'C_0^2R_\sigma^2 w(\tau)^2 .
\end{align}
The linear term is bounded by $C R_\sigma w(\tau)$. Choose
$C_0>2C$ and then $\sigma$ small, so
\begin{equation}
 \sup_{\tau_\sigma\le r\le\tau}
 \frac{\|X^\sigma(r)\|_\infty}{R_\sigma w(r)}
 \le C+C'C_0^2R_\sigma u_\sigma<C_0 .
\end{equation}
By Theorem~\ref{s2:well}, the characteristics are continuous on the
compact initial support. Thus, there can be no first contact.

At $\tau_u$, the two linear components satisfy
\begin{align}
 \|\sigma e^{b(\tau_u-\tau_\sigma)}G^\sigma\|_\infty
 &\le C R_\sigma\sigma(u_\sigma/\sigma)^{b/B^2},\\
 \|(\sigma e^{B^2(\tau_u-\tau_\sigma)}-u_\sigma)U^\sigma\|_\infty
 &\le C R_\sigma u_\sigma^3 .
\end{align}
Also $\|U^\sigma-U\|_2\le C\sigma^{J-1}$ and
$\|\widehat v(\tau_u)\|_2\le C_T e^{2B^2\tau_u}\le C_T'u_\sigma^2$.
Since $e^{L(T-\tau_u)}\le C_Tu_\sigma^{-L/B^2}$, we obtain
\begin{align}
 &e^{L(T-\tau_u)}\|X(\tau_u)-(\widehat v(\tau_u),u_\sigma U)\|_2\notag\\
 &\quad\le C_T\Big(\sigma^{J-L/B^2}
      +R_\sigma\sigma^{1-b/B^2}u_\sigma^{(b-L)/B^2}
      +R_\sigma^2u_\sigma^{2-L/B^2}
      +\sigma^{J-1}u_\sigma^{1-L/B^2}\Big)
       \xrightarrow[\sigma\downarrow0]{}0 .
\end{align}
Indeed, $b<B^2$, $3(2-L/B^2)>1$, and we choose $J>1+L/B^2$.

Set $\widehat X=(\widehat v,wU)$. The comparison at the beginning
of the proof gives
\begin{align}
 \sup_{\tau_u\le\tau\le T}\|X(\tau)-\widehat X(\tau)\|_2
 &\le e^{L(T-\tau_u)}\|X(\tau_u)-\widehat X(\tau_u)\|_2
     +\int_{\tau_u}^T e^{L(T-r)}\mathcal R(r)\dd r\notag\\
 &\le o_{\sigma\downarrow0}(1)+C\alpha^{1.425}+o_{T\to\infty}(1).
\end{align}
Fix $T$ so large that the last error is at most $\alpha^{1.425}$,
and then take $\sigma$ small enough that the same holds for the
first error. Since $v(T)=\alpha W_N$ and $\ell(T)=\alpha$,
\begin{align}
 \|X(T)-(\alpha W_*(U),BU)\|_2
 &\le \|X(T)-\widehat X(T)\|_2+\|\widehat v(T)-v(T)\|_2\notag\\
 &\quad+\alpha\|W_N-W_*\|_2+|w(T)-B|\notag\\
 &\le C\big(\alpha^{1.425}+\alpha^{1.95}+\alpha^{1.4}\big).
\end{align}
For the first $D$ coordinates we similarly obtain
\begin{equation}
 \|Z(\tau)\|_2\le
 \begin{cases}
 C_0R_\sigma u_\sigma+C_T\sigma^{J-L/B^2},&\tau_\sigma\le\tau\le\tau_u,\\
 2\alpha^{0.95}+C\alpha^{1.425},&\tau_u\le\tau\le T .
 \end{cases}
\end{equation}
The first bound tends to zero at fixed $T$. In terms of the
elapsed time $T_{\rm end}=T-\tau_\sigma$ in the statement, we have
therefore shown that
\begin{equation}
 \sup_{0\le r\le T_{\rm end}}\|Z(\tau_\sigma+r)\|_2
 =\sup_{\tau_\sigma\le\tau\le T}\|Z(\tau)\|_2
 \le C\alpha^{0.95}.
\end{equation}

\subsubsection{Realizing the product law}
Let $R$ be the distribution function of $|U|$ evaluated at $|U|$,
and $Q$ its quantile function. Then $R$ is uniform on $(0,1)$ and
independent of the sign of $U$. For an integer $n\ge1$ put
\begin{equation}
 I=\lfloor nR\rfloor,\qquad S=nR-I,\qquad
 \mathbb P(I=i,S\le s)=s/n\quad(0\le i<n,\ 0\le s\le1).
\end{equation}
Choose a step function $w$ with $\Law(w(S))=\Law(W)$ by assigning
successive intervals of lengths $\mathbb P(W=w_j)$ to the values $w_j$.
For an independent uniform variable $S'$ on $(0,1)$ set
\begin{equation}
 W_*(U)=w(S),\qquad R'=(I+S')/n,\qquad U'=\operatorname{sgn}(U)Q(R').
\end{equation}
Then $W_*$ is even and centered, $U'\sim\gamma$, and for every
value $w_j$ and Borel set $E$,
\begin{align}
 \mathbb P(W_*=w_j,U'\in E)
 &=\sum_i\mathbb P(I=i)\mathbb P(W_*=w_j\mid I=i)
                      \mathbb P(U'\in E\mid I=i)\notag\\
 &=\mathbb P(W=w_j)\gamma(E).
\end{align}
As $|R-R'|\le1/n$, $U'-U\to0$ in probability by continuity of
the quantile function on $(0,1)$, and in $L^2$ by the common fourth
moments. Choose the mesh before $W_N$ so that $B\|U'-U\|_2\le\alpha^{1.4}$.
It follows that
\begin{equation}\begin{aligned}[b]
 W_2\big(\Law(X(T)),\Law(\alpha W)\otimes\gamma_{1,B}\big)
 &\le\|X(T)-(\alpha W_*(U),BU)\|_2+B\|U-U'\|_2\\
 &\le C\alpha^{1.4}.\end{aligned}\qedhere
\end{equation}
\end{proof}

\subsection{Confinement for the two arrays and the last coordinate}\label{ng:sec:core}

We need to keep the blocks near the arrays even as the last
coordinate moves. We allow an error in the velocity to account
for the discretization and for the particles away from the sites.

On the probability space of Subsection~\ref{ng:sec:joining},
possibly enlarged, write
\begin{align}
 X_*&=(z_*,G),& X&=(Z,H)=(z_*+\zeta,H),\\
 F&=h_{c(i)+c(j)},&Y_\rho&=\rho F+\sqrt{1-\rho^2}\,G,\\
 G_L&=\max(-L,\min(G,L)),&L&=C_{\rm cut}\sqrt{\log(1/t)}.
\end{align}
Fix $C_{\rm cut}$ sufficiently large. Recall $\kappa=\eta^4/(24!)^2$.
In estimates $\mathcal P$ denotes a factor bounded by $C(1+L)^C$,
possibly different at each occurrence. In particular,
$\mathcal P t^a=o(1)$ for every $a>0$.

\begin{proposition}\label{ng:prop:slow}
Let the positions of the labels evolve in physical time $u$ according to
\begin{equation}\label{ng:eq:pert}
 \frac{dX}{du}=V_{\Law(X),p_t}(X)+e(u),\qquad
 \|e(u)\|_\infty\le t^{50}
\end{equation}
with any jointly measurable error, where $V=B_{\rm cross}-B_{\rm self}$
and the reciprocal of the regularization parameter is $t$. We use the integral
equation on almost every label, with locally bounded positions in
$L^\infty$. If
\begin{equation}
 \|\zeta(0)\|_\infty+\|H(0)-G_L\|_\infty\le t^{26},
\end{equation}
then, for all sufficiently small $t$ and all $u\ge0$,
\begin{equation}
       \|\zeta(u)\|_\infty\le t^{17/4},\qquad
       \|H(u)\|_\infty\le 2L .
\end{equation}
These bounds are strict on any interval of existence, even when
the error bound is only assumed up to first contact with the stated
boundaries. The constants are independent of the label space.
\end{proposition}

The energy estimate below controls the moments through degree $48$.
It gives no small bound for the velocity of $H$ on the time scale
$s=t^{48}u$. We will instead estimate its time integral after
projection and compare $H$ with a curve of the form $Y_{\rho(s)}$.

\subsubsection{Moment coordinates and an auxiliary energy}
A dot denotes differentiation in $s$. In addition to the two
bounds in the conclusion we impose, up to first contact,
\begin{equation}
 \|H\|_{400}\le1+\sup_{0\le\rho\le1}\|Y_\rho\|_{400},\qquad
 M(H)\succeq c_*I,
\end{equation}
where we specify the Gram matrix $M$ and $c_*>0$ below.
For fixed $t$, Lemmas~\ref{ng:lem:transfer-rows} and
\ref{ng:lem:expansion} give, on the ball of radius $3L$ in $L^\infty$,
\begin{equation}
 \|F_{p_t}(X)\|_\infty\le C_t,\qquad
 \|F_{p_t}(X)-F_{p_t}(\widetilde X)\|_\infty
        \le C_t\|X-\widetilde X\|_\infty .
\end{equation}
For fixed initial position $X_0$, in physical time put
\begin{equation}
 \mathcal T(X)(u)=X_0+\int_0^u\big(F_{p_t}(X(v))+e(v)\big)\dd v.
\end{equation}
Integrating on each label, for $\|X_0\|_\infty\le5L/2$ we have
\begin{equation}
 \sup_{0\le u\le h}\|\mathcal T(X)(u)\|_\infty
 \le5L/2+h(C_t+t^{50}),\qquad
 \Lip(\mathcal T)\le hC_t .
\end{equation}
For sufficiently small $h$ this gives a contraction on the closed
ball of radius $3L$ in $C([0,h],L^\infty)$. The time of existence
is uniform under the stated bounds for fixed $t$.

All time derivatives are taken almost everywhere in time and labels.
For any polynomial $P$, the chain rule on each label and Fubini give
\begin{equation}
 \frac{\dd}{\dd s}\E[P(X)]=\E[\nabla P(X)\cdot\dot X] .
\end{equation}

We separate the moments through degree $48$ according to whether
they can vary with $H$ at $Z=z_*$. Starting with the constant and
working in increasing order of degree, select each monomial in $z$
whose restriction to the sites is independent of those already
selected. For each rejected monomial choose a replacement
\begin{equation}
 z^\alpha-\sum_{\substack{\beta\ \mathrm{selected}\\|\beta|\le|\alpha|}}
                         c_{\alpha\beta} z^\beta
 \quad\text{which vanishes at all the sites}.
\end{equation}
We multiply the resulting basis polynomials by $H^l$ for all $l\ge0$
such that the total degree is at most $48$, and discard the constant.
Let $R$ be the list $z^\beta H^l$ with $\beta$ selected and $l\ge1$.
The remaining list $A$ consists of the pure block polynomials and the
replacements multiplied by positive powers of $H$. Thus,
\begin{equation}
 A(z_*,H)=A(z_*,G),\qquad \partial_H A(z_*,H)=0
\end{equation}
pointwise. Put
\begin{equation}
 \delta=\binom{\delta_A}{\delta_R}
 =\E\begin{pmatrix} A(X)-A(X_*)\\ R(X)-R(X_*)\end{pmatrix},
 \qquad D_{ii}=t^{(j_i-1)/2},
\end{equation}
where $j_i$ denotes the original total degree of the $i$th component
and $D$ is diagonal. Constants in the basis change cancel in $\delta$.
Write $D_A,D_R$ for its restrictions. The basis changes are triangular in degree and invertible
on each successive quotient. The constraint gradients and their
Gram matrix are given by
\begin{equation}
 C(H)b=\partial_H R(z_*,H)\cdot b,\qquad
 M(H)=C(H)^* C(H),
\end{equation}
with adjoint in $L^2$ of the labels. By Lemma~\ref{ng:lem:code-rank},
we may take
\begin{equation}
 c_*=\tfrac12\min_{0\le\rho\le1}\lambda_{\min}(M(Y_\rho))>0.
\end{equation}
The initial bounds hold strictly for small $t$, since
\begin{equation}
 \|H(0)-G\|_{400}\le t^{26}+\|G_L-G\|_{400}=o(1),
 \qquad M(H(0))=M(G)+o(1)\succeq\tfrac32c_* I .
\end{equation}

Let $J_0$ be the sum of the frozen first variations for the two arrays,
each with its corresponding target. We use the convention
$\nabla J=-V$. On fixed small balls about the sites of the arrays,
\begin{equation}\label{ng:eq:old-J}
 \nabla J_0(z_*)=0,\qquad
 c t^{31} I\preceq D^2J_0\preceq C t^{31}I .
\end{equation}
Indeed, up to an additive constant each block contributes
$-t^{-1}\log(1+W_{t,w}/G_t)$, in the notation of
Lemma~\ref{ng:lem:code-array}. On fixed balls about the sites,
\begin{align}
 \|W_{t,w}\|_{C^3}&\le Ct^{32},\qquad \|1/G_t\|_{C^3}\le C,\\
 \|D^3J_0\|_\infty&\le Ct^{31},\\
 \|D^2J_0(z)-\theta_0t^{31}I\|
 &=\|D^2J_0(z)-D^2J_0(z_*)\|\le Ct^{31}|z-z_*|.
\end{align}
Now take the radii smaller than $\theta_0/(2C)$.

\subsubsection{The expansion about the two stationary arrays}

Apply Lemma~\ref{ng:lem:expansion} on the ball of radius $3L$.
For $1\le n\le49$ set
\begin{align}
 \mathcal B_n&=E_n(\Law(X),p_t)-E_n(\Law(X_*),p_t^0)\notag\\
 &\quad-\sum_{1\le|\alpha|\le n}
    \frac{\partial E_n}{\partial m_\alpha(q)}(\Law(X_*),p_t^0)
                \,\E[X^\alpha-X_*^\alpha].
\end{align}
By \eqref{ng:eq:code-target-moments}, the two targets agree through
degree $48$. Thus, for $n\le48$ this is the first-order Taylor
remainder in the source moments. Write
\begin{equation}
 \mathcal B(\delta)=\sum_{n=1}^{48}t^{n-1}\mathcal B_n,\qquad
 Q(\delta,d)=\mathcal B_{49},\qquad
 d=(\E[X^\alpha-X_*^\alpha])_{|\alpha|=49}.
\end{equation}

By \eqref{ng:eq:moment-J}, the subtracted linear terms have first
variations $J_n$ for the pair $(\Law(X_*),p_t^0)$. The common Gaussian
factor cancels in each $J_n$. Denoting the sum of the two block
polynomials by $J_n^{\rm bl}$, we recover
\begin{align}
 \sum_{n=1}^{49}t^{n-1}\nabla J_n(z,H)
 &=\left(\sum_{n=1}^{49}t^{n-1}\nabla J_n^{\rm bl}(z),0\right)\notag\\
 &=(\nabla J_0(z),0)+O(\mathcal P t^{49}).
\end{align}
Only the first equality involves the unbounded law of $X_*$. In
the second we apply the remainder estimate to the bounded arrays.
This gives the auxiliary energy
\begin{equation}\label{ng:eq:energy}
 \mathcal E(X)=\E[J_0(Z)-J_0(z_*)]
               +\mathcal B(\delta)+t^{48}Q(\delta,d).
\end{equation}
By construction $\mathcal B(0)=0$ and $\nabla\mathcal B(0)=0$.
The coefficients of $Q$ are uniformly bounded, so the same holds
for its derivatives on bounded sets of moments.
At $\delta=0$ its derivative in the last variables is
\begin{equation}\label{ng:eq:qtop}
  Q_{d_\alpha}(0,d)=\frac{d_\alpha-2d_\alpha^F}{\alpha!},
  \qquad d_\alpha^F=\E[(z_*,F)^\alpha-X_*^\alpha].
\end{equation}
Indeed, at $\delta=0$ the lower moments cancel in
\eqref{ng:eq:moment-top}. Hence, for $|\alpha|=49$,
\begin{align}
 \alpha!Q_{d_\alpha}(0,d)
 &=d_\alpha-\int x^\alpha\dd(p_t-p_t^0)(x)\notag\\
 &=d_\alpha-2\int x^\alpha\dd(\mu_1-\mu_0)(x)
 =d_\alpha-2d_\alpha^F,
\end{align}
by \eqref{ng:eq:code-source-moments} and \eqref{ng:eq:code-target-moments}.

We take gradients in the $L^2$ pairing against bounded label
velocities. We claim that
\begin{equation}\label{ng:eq:energy-ineq}
 \dot X=-t^{-48}\nabla\mathcal E(X)+O_{L^\infty}(\mathcal P t),
 \qquad
 \frac{d}{ds}(t^{-48}\mathcal E)
 \le -\tfrac12 v^2+\mathcal P t^2,\qquad v=\|\dot X\|_2 .
\end{equation}
In fact, $\nabla_X\E[X^\alpha]=(\nabla x^\alpha)(X)$. Applying this
identity to the expansion and using \eqref{ng:eq:pert}, we get
\begin{align}
 \|\nabla\mathcal E(X)+F_{p_t}(X)\|_\infty
 &\le \mathcal P t^{49},\\
 \|\dot X+t^{-48}\nabla\mathcal E(X)\|_\infty
 &\le t^{-48}(\mathcal P t^{49}+t^{50})\le\mathcal P t,\\
 \frac{\dd}{\dd s}(t^{-48}\mathcal E)
 &=-v^2+\langle\dot X+t^{-48}\nabla\mathcal E,\dot X\rangle
 \le-\tfrac12 v^2+\mathcal P t^2.
\end{align}

On the bounded moment sets in question, writing $K$ for either the
Hessian of $\mathcal B$ or its average on the segment from zero to $\delta$,
we have, with indices denoting degrees,
\begin{equation}\label{ng:eq:graded}
 cD^2\preceq K\preceq C D^2,\qquad
 K_{ij}=O(t^{\max(i,j)-1}).
\end{equation}
In the raw basis the diagonal block at degree $j$ is
$t^{j-1}(\operatorname{diag}(1/\alpha!)+O(t))$. Higher terms are
bounded by the moment bound. Let $S_j$ be the degree-$j$ diagonal
block of the change from the new moment differences to the raw
ones. Triangularity gives
\begin{equation}
 (D^{-1}KD^{-1})_{ij}=
 \begin{cases}
 S_j^{\mathsf T}\operatorname{diag}_{|\alpha|=j}(1/\alpha!)S_j+O(t),
        &i=j,\\
 O(t^{|i-j|/2}),&i\ne j .
 \end{cases}
\end{equation}
Each $S_j$ is invertible. This proves \eqref{ng:eq:graded} and,
by integration along the segment, $\mathcal B(\delta)\asymp |D\delta|^2$.

\subsubsection{Estimates on a sublevel set}
We first argue under the additional assumption that $t^{-48}\mathcal E\le K_0$ for a
large fixed $K_0$. Choose $C_{\rm cut}$ so large that
$\E[(1+|G|^{400})\mathbf1_{\{|G|>L\}}]=o(t^{120})$.
By the initial bound, \eqref{ng:eq:old-J}, and \eqref{ng:eq:graded},
\begin{align}
 |\delta(0)|+|d(0)|&\le\mathcal P t^{26},\\
 t^{-48}\mathcal E(X(0))
 &\le\sup|Q|+Ct^{-48}\big(t^{31+52}+|D\delta(0)|^2\big)
 \le\sup|Q|+\mathcal P t^4 .
\end{align}
On the prescribed sublevel set we have
\begin{equation}
 ct^{31}\|\zeta\|_2^2+c|D\delta|^2
 \le \mathcal E-t^{48}Q\le(K_0+\sup|Q|)t^{48}.
\end{equation}
Since $\|D^{-1}\|=t^{-47/2}$, it follows that
\begin{equation}\label{ng:eq:rough}
 a:=\|\zeta\|_2\le C t^{17/2},\qquad |D\delta|\le C t^{24},
 \qquad |\delta|\le C t^{1/2}.
\end{equation}
Write $\lambda=\nabla\mathcal B=K\delta$ with the averaged Hessian.
Let $A_0$ consist of the entries in $A$ of degree below $24$, and
$A_1$ the other entries. All entries in $A_0$ are functions of $z$ alone,
by the injectivity on degree at most $23$ in each block. Therefore,
\begin{equation}\label{ng:eq:high}
 |\lambda_{A_1}|\le C t^{23/2}|D\delta|\le C t^{71/2}.
\end{equation}
The $H$ component in \eqref{ng:eq:energy-ineq}, multiplied by $t^{48}$,
and the lower bound for $M(H)$ give
\begin{equation}\label{ng:eq:R}
 |\lambda_R|\le \mathcal P\big[t^{48}(1+v)+|\lambda_{A_1}|a\big].
\end{equation}
Indeed, $\partial_H A_0=0$ and $\partial_H A_1(z_*,H)=0$. Hence,
\begin{align}
 \|t^{48}\dot H+C(H)\lambda_R\|_2
 &\le\mathcal P\big[t^{48}+a(|\lambda_R|+|\lambda_{A_1}|)\big],\\
 c|\lambda_R|\le\|C(H)\lambda_R\|_2
 &\le t^{48}v+\mathcal P\big[t^{48}+a(|\lambda_R|+|\lambda_{A_1}|)\big].
\end{align}
We absorb $\mathcal P a|\lambda_R|$ using \eqref{ng:eq:rough}.
Similarly, the equation for $Z$ gives
\begin{equation}\label{ng:eq:A0}
 |\lambda_{A_0}|\le\mathcal P\big[t^{48}(1+v)+t^{31}a+
                         |\lambda_{A_1}|+|\lambda_R|\big].
\end{equation}
Indeed, for a coefficient vector $b$ set $P=b\cdot A_0$. Since
$\deg\nabla P\le22$, applying injectivity in each block gives
\begin{equation}
 \nabla P(z_*)=0\ \text{a.s.}
 \ \Longrightarrow\ \nabla P\equiv0
 \ \Longrightarrow\ P\ \text{is constant}
 \ \Longrightarrow\ b=0 .
\end{equation}
The last implication uses independence modulo constants. By compactness,
\begin{equation}
 \|\nabla P(Z)\|_2\ge\|\nabla P(z_*)\|_2-C\|\zeta\|_\infty|b|
 \ge(c-Ct^{17/4})|b|.
\end{equation}
Take $b=\lambda_{A_0}$ and use
$\|\nabla J_0(Z)\|_2\le Ct^{31}a$ in the $Z$ equation.

The estimate \eqref{ng:eq:high} loses powers of $t$ upon division
by $t^{48}$. We improve it by eliminating $\delta_R$. Substituting
\begin{equation}
 \delta_R=K_{RR}^{-1}(\lambda_R-K_{RA}\delta_A)
 \quad\text{in}\quad
 \lambda_A=K_{AA}\delta_A+K_{AR}\delta_R
\end{equation}
gives
\begin{equation}\label{ng:eq:schur}\begin{aligned}
 \lambda_A&=K'\delta_A+T\lambda_R,\qquad
 T=K_{AR}K_{RR}^{-1},\\
 K'&=K_{AA}-TK_{RA},\qquad
 cD_A^2\preceq K'\preceq C D_A^2,\qquad |T|\le C .
\end{aligned}\end{equation}
Indeed, for any vector $x$ in the $A$ coordinates,
\begin{equation}
 c|D_Ax|^2\le x^{\mathsf T}K'x
 =\min_y (x,y)^{\mathsf T} K(x,y)
 \le x^{\mathsf T}K_{AA}x\le C|D_Ax|^2 .
\end{equation}
For the estimate on $T$, use
\begin{equation}
 T=(K_{AR}D_R^{-2})(K_{RR}D_R^{-2})^{-1},\qquad
 (KD^{-2})_{ij}=O(t^{\max(i-j,0)}).
\end{equation}
Thus, $K_{RR}D_R^{-2}$ has a block upper triangular limit with
invertible diagonal blocks, by the formula following \eqref{ng:eq:graded}.
In particular, with $W=|D_A\delta_A|$,
\begin{equation}\label{ng:eq:As}
 |\lambda_{A_1}|\le C(t^{23/2} W+|\lambda_R|).
\end{equation}

Pair the equation for $Z$ with $\zeta$. Since the $A$ entries do not
depend on $H$ at $z_*$, Taylor's formula gives
\begin{equation}
 \left|\E[\partial_Z A(Z,H)\zeta]-\delta_A\right|
       \le\mathcal P a^2,\qquad |\delta_A|\le\mathcal P a .
\end{equation}
More explicitly, pairing the terms of the equation separately yields
\begin{align}
 \E[\nabla J_0(Z)\cdot\zeta]&\ge ct^{31}a^2,\\
 \lambda_A\cdot\E[\partial_Z A(Z,H)\zeta]
 &\ge\delta_A^{\mathsf T}K'\delta_A+
             \delta_A^{\mathsf T}T\lambda_R-\mathcal P|\lambda_A|a^2\notag\\
 &\ge cW^2-\mathcal P\big(a|\lambda_R|+a^2|\lambda_A|\big),\\
 |\lambda_R\cdot\E[\partial_Z R(Z,H)\zeta]|
 &\le\mathcal P a|\lambda_R|.
\end{align}
Consequently, \eqref{ng:eq:energy-ineq} implies
\begin{align}
 c t^{31}a^2+cW^2
 &\le\mathcal P\big[(t^{48}(1+v)+|\lambda_R|)a
                      +(|\lambda_{A_0}|+|\lambda_{A_1}|)a^2\big]\notag\\
 &\le\mathcal P\big[t^{48}(1+v)a+
       (|\lambda_{A_1}|+t^{31}a)a^2\big].
\end{align}
Here, we used \eqref{ng:eq:R}--\eqref{ng:eq:A0} and $a\le1$.
By \eqref{ng:eq:rough} and \eqref{ng:eq:high} the last quadratic
term is absorbed. It follows, including the case $a=0$, that
\begin{equation}\label{ng:eq:sharp}
 \begin{aligned}
 a&\le\mathcal P t^{17}(1+v),&
 W&\le\mathcal P t^{65/2}(1+v),\\
 |\lambda_R|&\le\mathcal P t^{48}(1+v),&
 |\lambda_A|&\le\mathcal P t^{44}(1+v).
 \end{aligned}
\end{equation}
To see the exponents, after absorption we have
\begin{equation}
 t^{31}a^2+W^2\le\mathcal P t^{48}(1+v)a .
\end{equation}
This gives the bound on $a$, and substitution on the right gives
$W^2\le\mathcal P t^{65}(1+v)^2$. By \eqref{ng:eq:As} and
\eqref{ng:eq:R},
\begin{equation}
 |\lambda_R|\le \mathcal P\big[t^{48}(1+v)
                  +t^{23/2}Wa+a|\lambda_R|\big].
\end{equation}
Using \eqref{ng:eq:rough} once more, we find
\begin{align}
 t^{23/2}Wa&\le\mathcal P t^{(23+65+17)/2}(1+v),&
 \mathcal P a&=o(1).
\end{align}
Absorbing the last term gives the asserted bound for $\lambda_R$.
Finally, \eqref{ng:eq:As} and \eqref{ng:eq:A0} give
\begin{align}
 |\lambda_{A_1}|&\le\mathcal P(t^{(23+65)/2}+t^{48})(1+v),\\
 |\lambda_{A_0}|&\le\mathcal P(t^{48}+t^{31+17}+t^{44})(1+v).
\end{align}

\subsubsection{Uniform bounds on the energy and block positions}
We now prove that the energy stays in the assumed sublevel set.
Whenever $v\le1$, completing the square in $K$ gives
\begin{equation}
 c|D\delta|^2\le \delta^{\mathsf T}K\delta
 = \delta_A^{\mathsf T}K'\delta_A+
         \lambda_R^{\mathsf T}K_{RR}^{-1}\lambda_R
 \le C W^2+C t^{-47}|\lambda_R|^2.
\end{equation}
Hence, at such times, by \eqref{ng:eq:sharp},
\begin{equation}
 \begin{aligned}
 t^{-48}(\mathcal E-t^{48}Q)
 &\le C t^{-48}\big(t^{31}a^2+W^2+t^{-47}|\lambda_R|^2\big)\\
 &\le\mathcal P t^{-48}(t^{65}+t^{49})=o(1).
 \end{aligned}
\end{equation}
Choose $K_0>\sup|Q|+3$. For $t$ small we have just shown that
\begin{equation}
 K_0-1\le t^{-48}\mathcal E\le K_0
 \quad\Longrightarrow\quad
 v>1
 \quad\Longrightarrow\quad
 \frac{\dd}{\dd s}(t^{-48}\mathcal E)\le-\tfrac14
\end{equation}
almost everywhere, by \eqref{ng:eq:energy-ineq}. Integrating between
the last visit to $K_0-1$ and a first visit to $K_0$ would give a
contradiction. Hence, on any interval $I=[s_1,s_2]$ of length at
most one before the other exits,
\begin{equation}\label{ng:eq:speed}
 \tfrac12\int_I v^2\dd s
 \le t^{-48}\big(\mathcal E(X(s_1))-\mathcal E(X(s_2))\big)
          +\mathcal P t^2
 \le K_0+\sup|Q|+\mathcal P t^2 .
\end{equation}

For an individual label, \eqref{ng:eq:old-J} gives
\begin{equation}
 \zeta\cdot\nabla J_0(Z)=
 \int_0^1\zeta^{\mathsf T}D^2 J_0(z_*+r\zeta)\zeta\dd r
 \ge ct^{31}|\zeta|^2 .
\end{equation}
Using \eqref{ng:eq:energy-ineq} and \eqref{ng:eq:sharp}, we deduce
almost everywhere that
\begin{align}
 \tfrac12\frac{\dd}{\dd s}|\zeta|^2
 &\le-ct^{31-48}|\zeta|^2+
     \mathcal P\big(1+t^{-48}(|\lambda_A|+|\lambda_R|)\big)|\zeta|,\\
 \frac{\dd}{\dd s}|\zeta|
 &\le-ct^{-17}|\zeta|+\mathcal P t^{-4}(1+v).
\end{align}
The second inequality holds also almost everywhere on the zero set
of the absolutely continuous function $|\zeta|$.
Partitioning backwards from $s$ into intervals of length at most
one and using \eqref{ng:eq:speed}, we obtain
\begin{align}
 \int_0^s e^{-ct^{-17}(s-r)}(1+v(r))\dd r
 &\le C\sum_{j\ge0}e^{-ct^{-17}j}
       \left(\int_0^1 e^{-2ct^{-17}r}\dd r\right)^{1/2}\notag\\
 &\le C t^{17/2}.
\end{align}
Since $17/2-4=9/2$, this proves
\begin{equation}\label{ng:eq:supz}
        \|\zeta\|_\infty\le t^{26}+\mathcal P t^{9/2}
                                  <\tfrac12 t^{17/4}.
\end{equation}

\subsubsection{Projection of the equation for the last coordinate}
We next isolate the terms of the velocity that act on the
constraints. Their coefficients can be large, but the moment
differences themselves are small. This distinction will allow us
to estimate the time integral of these terms.

For any scalar position $H$ on these labels, write
\begin{equation}
 d_\alpha(H)=\E[(z_*,H)^\alpha-X_*^\alpha],
 \quad r_\alpha(H)=\partial_H (z_*,H)^\alpha,\qquad |\alpha|=49 .
\end{equation}
The derivative is taken before evaluation. Define
\begin{align}
 U(H)&=\sum_{|\alpha|=49}
        \frac{2d_\alpha^F-d_\alpha(H)}{\alpha!}\,r_\alpha(H),\\
 P(H)&=C(H) M(H)^{-1} C(H)^*,\qquad
 f(H)=(I-P(H))U(H).
\end{align}
Here, $P(H)$ is an orthogonal projection in the label space.
Set $\beta_R=-t^{-48}\lambda_R-\nabla_{\delta_R}Q(\delta,d)$.
We claim that
\begin{equation}\label{ng:eq:vertical}
 \dot H=U(H)+C(H)\beta_R+E,\qquad
 \|E\|_\infty\le\mathcal P t^{1/2}(1+v).
\end{equation}
Indeed, write $\beta_A=-t^{-48}\lambda_A-\nabla_{\delta_A}Q(\delta,d)$.
The bounds \eqref{ng:eq:sharp} and \eqref{ng:eq:supz} yield
\begin{align}
 \|(\partial_H R(Z,H)-\partial_H R(z_*,H))\cdot\beta_R\|_\infty
 &\le\mathcal P t^{9/2}(1+v),\\
 \|\partial_H A(Z,H)\cdot\beta_A\|_\infty
 &\le\mathcal P t^{9/2+44-48}(1+v).
\end{align}
Here, $\partial_H A(z_*,H)=0$. For degree $49$, use
\eqref{ng:eq:qtop} and \eqref{ng:eq:rough} to obtain
\begin{align}
 \left\|\sum_{|\alpha|=49}Q_{d_\alpha}(\delta,d)
                       \partial_H X^\alpha+U(H)\right\|_\infty
 &\le\mathcal P\big(|\delta|+|d-d(H)|+\|\zeta\|_\infty\big)\notag\\
 &\le\mathcal P(t^{1/2}+t^{9/2}).
\end{align}
Substitution into \eqref{ng:eq:energy-ineq} proves \eqref{ng:eq:vertical}.

Put $m(H)=\E[R(z_*,H)-R(X_*)]$. The bounds above give
$|m(H)|\le\mathcal P t^{1/2}$. Since $\dot m=C(H)^*\dot H$, projecting
\eqref{ng:eq:vertical} gives the exact identity
\begin{equation}
 \dot H=f(H)+C(H)M(H)^{-1}\dot m+(I-P(H))E .
\end{equation}
Write $N=C M^{-1}$ along the curve. By \eqref{ng:eq:sharp}
and \eqref{ng:eq:vertical},
\begin{equation}
 |\beta_R|+\|\dot H\|_\infty\le\mathcal P(1+v),\qquad
 \|\dot C\|_\infty+|\dot M|\le\mathcal P\|\dot H\|_\infty .
\end{equation}
Consequently, on every interval $[a,b]$ of length at most one,
\begin{align}
 \dot N&=\dot C M^{-1}-CM^{-1}\dot M M^{-1},\\
 \sup_{[a,b]}\|N\|_\infty+\int_a^b\|\dot N\|_\infty\dd s
 &\le\mathcal P\left(1+\int_a^b v\dd s\right)\le\mathcal P ,
\end{align}
by \eqref{ng:eq:speed}. Integrating by parts on each label gives
\begin{equation}
 \left\|\int_a^b N\dot m\dd s\right\|_\infty
 \le \sup_{[a,b]}|m|\left(2\sup_{[a,b]}\|N\|_\infty
                          +\int_a^b\|\dot N\|_\infty\dd s\right)
 \le\mathcal P t^{1/2}.
\end{equation}
The integral of $(I-P)E$ has the same bound by
\eqref{ng:eq:vertical} and \eqref{ng:eq:speed}, since $P$ has
supremum operator norm at most $\mathcal P$. Thus,
\begin{equation}\label{ng:eq:integral}
 \left\|H(b)-H(a)-\int_a^b f(H(s))\dd s\right\|_\infty
       \le \mathcal P t^{1/2}.
\end{equation}
This estimate on arbitrary short intervals will be used with a
contractive comparison at late times.

\subsubsection{The projected equation and the approach from a Gaussian}

It is useful to subtract from $U$ a fixed combination of the columns
for $l=1$. In fact,
\begin{equation}
 T(z_*)=\sum_{|\alpha|=49}
        d_\alpha^F r_\alpha(H)/\alpha!=\kappa F+T_0(z_*),
\end{equation}
where
\begin{equation}
 T_0(z)=\frac{1}{(24!)^2}
 \sum_{a,b}D_{ab}\Big(u_a^{24}(u'_b)^{24}
     -\mathrm{He}_{24}(u_a)\mathrm{He}_{24}(u'_b)\Big).
\end{equation}
Indeed, this is \eqref{ng:eq:code-signal}. The leading terms cancel,
so $\deg T_0\le47$ and $T_0(z_*)$ belongs to the span of the
columns with $l=1$, for every $H$. By Lemma~\ref{ng:lem:code-moments},
\begin{align}
 d_\alpha(Y_\rho)&=\rho d_\alpha^F,\qquad
 U(Y_\rho)=(2-\rho)T(z_*),\\
 C(Y_\rho)^*(F-\rho Y_\rho)
 &=(1-\rho^2)\frac{\dd}{\dd\rho}\E[R(z_*,Y_\rho)]=0
 \qquad(0\le\rho<1).
\end{align}
The last identity extends to $\rho=1$ by continuity. Since the
column corresponding to $H^2$ is $2Y_\rho$, we have
$P(Y_\rho)F=\rho Y_\rho$. Consequently,
\begin{equation}\label{ng:eq:rho}
 f(Y_\rho)=\kappa(2-\rho)(F-\rho Y_\rho),\qquad
 \dot\rho=\kappa(2-\rho)(1-\rho^2),\qquad \rho(0)=0 .
\end{equation}
Indeed, for the solution of this scalar equation,
\begin{align}
 \frac{\dd}{\dd s}Y_{\rho(s)}
 &=\frac{\dot\rho}{1-\rho^2}(F-\rho Y_\rho)=f(Y_\rho),\\
 \frac{\dd}{\dd s}\log(1-\rho)&=-\kappa(2-\rho)(1+\rho)\le-\kappa.
\end{align}
In particular, $1-\rho(s)\le e^{-\kappa s}$.

We compare with this solution until $H$ is close to $F$ in
$L^\infty$. Write $Y=Y_{\rho(s)}$ and
$Y^L=\rho F+\sqrt{1-\rho^2}\,G_L$. As long as the preliminary
bounds on $H$ hold,
\begin{equation}\label{ng:eq:tracking}
 \| f(H)-\kappa(2-\rho)(F-\rho H)\|_2
       \le C\|H-Y\|_2 ,
\end{equation}
and the corresponding supremum norm has the bound
$\mathcal P\|H-Y\|_2$.
Indeed, put $\xi(H)=M(H)^{-1}C(H)^*U(H)$. We first keep the
coefficients at $Y$ and evaluate the polynomials at $H$. The
uniqueness of the expansion in the independent columns at $Y$ gives
\begin{align}
 C(H)\xi(Y)&=(2-\rho)\big(T_0(z_*)+\kappa\rho H\big),\\
 \sum_{|\alpha|=49}\frac{2d_\alpha^F-d_\alpha(Y)}{\alpha!}r_\alpha(H)
  -C(H)\xi(Y)&=\kappa(2-\rho)(F-\rho H).
\end{align}
The first equality uses only the columns independent of $H$ and
the column $2H$. In the second, $d_\alpha^F\ne0$ implies that
$r_\alpha$ is independent of $H$.

All scalar moments entering $d$, $M$, and $C^*U$ have degree at most
$96$ in the last coordinate. For a bounded function $A$ of the two
labels, we have
\begin{equation}
 |\E[A(H^j-Y^j)]|
 \le j\|A\|_\infty\|H-Y\|_2
      \big(\|H\|_{2j-2}^{j-1}+\|Y\|_{2j-2}^{j-1}\big)
\end{equation}
for $j\ge2$, with the immediate linear bound for $j=1$.
The moment bound and the identity for a difference of inverses give
\begin{equation}
 |d(H)-d(Y)|+|M(H)-M(Y)|+|\xi(H)-\xi(Y)|\le C\|H-Y\|_2 .
\end{equation}
Subtracting the formula with coefficients at $Y$ gives the identity
\begin{align}
 f(H)-\kappa(2-\rho)(F-\rho H)
 &=\sum_{|\alpha|=49}\frac{d_\alpha(Y)-d_\alpha(H)}{\alpha!}r_\alpha(H)\notag\\
 &\quad+C(H)(\xi(Y)-\xi(H)).
\end{align}
The $L^2$ norms of the columns of $C(H)$ and of the $r_\alpha(H)$
are bounded independently of $L$ by the moment bound. Their supremum
norms are at most $\mathcal P$. This proves \eqref{ng:eq:tracking}
and its supremum norm counterpart.

Set $S_L=(10/\kappa)\log L$. By \eqref{ng:eq:rho},
\begin{equation}
 \dot Y^L=\kappa(2-\rho)(F-\rho Y^L),\qquad
 \|Y^L-Y\|_2\le\|G_L-G\|_2=o(t^{60}).
\end{equation}
Put $D_p(s)=\|H(s)-Y^L(s)\|_p$ for $p=2,\infty$. Adding and
subtracting $\kappa(2-\rho)(F-\rho H)$, we obtain
\begin{equation}
 f(H)-\dot Y^L
 =\big(f(H)-\kappa(2-\rho)(F-\rho H)\big)
      -\kappa\rho(2-\rho)(H-Y^L).
\end{equation}
Since $0\le\rho(2-\rho)\le1$, \eqref{ng:eq:tracking} and its
supremum norm counterpart give
\begin{align}
 \|f(H)-\dot Y^L\|_2
 &\le C\big(D_2+\|Y^L-Y\|_2\big)+\kappa D_2,\\
 \|f(H)-\dot Y^L\|_\infty
 &\le\mathcal P\big(D_2+\|Y^L-Y\|_2\big)+\kappa D_\infty .
\end{align}
In particular, the coefficient of $D_\infty$ is independent of $L$.
Up to first exit, sum \eqref{ng:eq:integral} over at most $1+S_L$
intervals of length at most one. Since $D_p(0)\le t^{26}$, we find,
for $0\le s\le S_L$,
\begin{align}
 D_2(s)&\le\mathcal P t^{1/2}+C\int_0^s D_2(r)\dd r
       \le\mathcal P t^{1/2} e^{CS_L}\le\mathcal P t^{1/2},\\
 D_\infty(s)&\le\mathcal P t^{1/2}
       +\mathcal P\int_0^s D_2(r)\dd r+\kappa\int_0^s D_\infty(r)\dd r\notag\\
 &\le\mathcal P t^{1/2}+\kappa\int_0^s D_\infty(r)\dd r
       \le\mathcal P t^{1/2}e^{\kappa S_L}\le\mathcal P t^{1/2}.
\end{align}
In the two applications of Gronwall's inequality we used
$e^{CS_L}=L^{10C/\kappa}$ and $e^{\kappa S_L}=L^{10}$, respectively.
Up to first exit and for $s\le S_L$,
\begin{align}
 \|H\|_\infty&\le L+\|F\|_\infty+\mathcal P t^{1/2}<2L,\\
 \|H-Y\|_{400}&\le D_\infty+\|G_L-G\|_{400}=o(1),\\
 M(H)&\succeq M(Y)-C\|H-Y\|_2I\succeq\tfrac32 c_*I.
\end{align}
Together with \eqref{ng:eq:supz} these estimates rule out exit.
Since $1-\rho(S_L)\le e^{-\kappa S_L}=L^{-10}$, it follows that
\begin{equation}
 \|H(S_L)-F\|_\infty
 \le\mathcal P t^{1/2}+L^{-10}\|F\|_\infty+\sqrt2 L^{-4}=o(1).
\end{equation}

\subsubsection{Confinement for all subsequent times}
The error in \eqref{ng:eq:integral} is small on each unit interval.
To prevent its accumulation we will prove a contraction estimate
near $F$. The projected field preserves the constraint values, so
we first add a term that damps deviations from them. On a fixed
ball about $F$ in $L^\infty$, set
\begin{equation}
 g(H)=f(H)-\kappa C(H)M(H)^{-1}m(H).
\end{equation}
For the exact $g$-flow we have
\begin{equation}
 \dot m=C(H)^*g(H)=
 \underbrace{C(H)^*(I-P(H))U(H)}_{=0}
       -\kappa M(H)M(H)^{-1}m(H)=-\kappa m(H).
\end{equation}
For the perturbed evolution, $\|g(H)-f(H)\|_\infty
\le\mathcal P|m(H)|\le\mathcal P t^{1/2}$. Thus, we may replace $f$
by $g$ in \eqref{ng:eq:integral}. On a small fixed ball about $F$,
$M(H)\succeq c_*I$. The polynomial formulas then give uniform
bounds for $Dg$ and $D^2g$ in the supremum norm.

For the linearization, $T_0(z_*)$ and $H$ belong to the range of $P(H)$.
Consequently,
\begin{equation}
 f(H)=(I-P(H))(U(H)-T_0(z_*)-\kappa H),\qquad
 U(F)-T_0(z_*)-\kappa F=0 .
\end{equation}
Differentiating the formula for $U$ gives
\begin{align}
 DU(F)w
 &=-\sum_{|\alpha|=49}\frac{r_\alpha(F)\langle r_\alpha(F),w\rangle}
                               {\alpha!}
    +\sum_{|\alpha|=49}\frac{d_\alpha^F}{\alpha!}Dr_\alpha(F)w\notag\\
 &=-K_F w,\qquad
 K_F w:=\sum_{|\alpha|=49}
             \frac{r_\alpha(F)\langle r_\alpha(F),w\rangle}{\alpha!}.
\end{align}
Indeed, $d_\alpha^F\ne0$ requires degree one in $H$ by
\eqref{ng:eq:code-source-moments}, so $Dr_\alpha(F)=0$ for these indices.
Using $m(F)=0$ and $Dm(F)=C(F)^*$, we conclude that $g(F)=0$ and
\begin{align}
 Dg(F)
 &=(I-P(F))(-K_F-\kappa I)-\kappa C(F)M(F)^{-1}C(F)^*\notag\\
 &=-\kappa I-(I-P(F))K_F .
\end{align}
On functions of zero conditional mean given the site pair, both
$K_F$ and $P(F)$ vanish. The semigroup there is $e^{-\kappa s}I$.
On functions of the pair, put $P=P(F)$ and write
$w=w_1+w_2$ with $w_1=Pw$ and $w_2=(I-P)w$. The equation
$\dot w=Dg(F)w$ becomes
\begin{align}
 \dot w_1&=-\kappa w_1,\\
 \dot w_2&=-\big(\kappa I+(I-P)K_F(I-P)\big)w_2-(I-P)K_Fw_1 .
\end{align}
The compression of $K_F$ is nonnegative and self-adjoint. Thus,
\begin{align}
 \|w_2(s)\|_2
 &\le e^{-\kappa s}\|w_2(0)\|_2
   +C\int_0^s e^{-\kappa(s-r)}e^{-\kappa r}\|w_1(0)\|_2\dd r\notag\\
 &\le C(1+s)e^{-\kappa s}\|w(0)\|_2 .
\end{align}
Since all pair masses are positive, the two norms on functions of
the pair are equivalent. Conditional expectation is a contraction
in $L^\infty$, whence
\begin{equation}
 \|e^{sDg(F)}\|_{\infty\to\infty}\le C(1+s)e^{-\kappa s}.
\end{equation}

We choose $S>1$ with $\|\exp(S\,Dg(F))\|_{\infty\to\infty}<1/4$.
Let $R_0$ be the radius of the ball where $g$ is defined, chosen
small enough that the moment and Gram bounds hold strictly there.
Write $\Phi_s$ for the flow of $g$. If $\|H_0-F\|_\infty\le r$,
then up to the first exit from the ball of radius $R_0$ we have
\begin{equation}
 \|\Phi_s(H_0)-F\|_\infty
 \le r+C\int_0^s\|\Phi_v(H_0)-F\|_\infty\dd v
 \le e^{Cs}r\le C_Sr\qquad(0\le s\le S).
\end{equation}
Take $C_Sr<R_0/2$, so there is no exit before $S$. By variation of
constants,
\begin{align}
 \Phi_S(H_0)-F
 &=e^{S Dg(F)}(H_0-F)\notag\\
 &\quad+\int_0^S e^{(S-s)Dg(F)}
  \big(g(\Phi_s(H_0))-Dg(F)(\Phi_s(H_0)-F)\big)\dd s .
\end{align}
Since $g(F)=0$ and $D^2g$ is bounded on the ball, Taylor's formula
and the semigroup estimate yield
\begin{equation}
 \|\Phi_S(H_0)-F\|_\infty
 \le \frac r4+C_S\int_0^S\|\Phi_s(H_0)-F\|_\infty^2\dd s
 \le \frac r4+C'_S r^2<\frac r2
\end{equation}
after decreasing $r$ so that $r<R_0/2$ and $C'_S r<1/4$.

Suppose $\|H(s_0)-F\|_\infty\le r$. Summing \eqref{ng:eq:integral}
with $g$ in place of $f$ and applying Gronwall's inequality up to
a possible first exit yields
\begin{equation}
 \sup_{0\le s\le S}\|H(s_0+s)-\Phi_s(H(s_0))\|_\infty
   \le C_S\mathcal P t^{1/2}<r/4 .
\end{equation}
In particular,
\begin{equation}
 \sup_{0\le s\le S}\|H(s_0+s)-F\|_\infty<R_0,\qquad
 \|H(s_0+S)-F\|_\infty<3r/4 .
\end{equation}
The first bound and \eqref{ng:eq:supz} preclude exit. The second
allows us to iterate from $s_0=S_L$ in intervals of length $S$.
This proves Proposition~\ref{ng:prop:slow}.\hfill$\square$

\subsection{From equal initial variances to the confined evolution}\label{ng:sec:end}

We finish the proof of Proposition~\ref{ng:small}. The two
comparisons below serve different purposes. The supremum bound
\eqref{ng:eq:comparison} puts a bounded trajectory within the
neighborhood of Proposition~\ref{ng:prop:slow}. The much smaller
$L^2$ error in \eqref{ng:eq:tiny} controls the mass of the particles
outside that neighborhood.

\subsubsection{Choice of the dimension and curvature bounds}
Choose $J$ for the standard Gaussian with $r=120$ in
Lemma~\ref{ng:lem:code-quadrature}. By Lemma~\ref{ng:lem:code-array},
there is a dimension threshold $d_0$ depending only on $J$.
For $d\ge 2d_0+1$ split $d-1=d_1+d_2$ with $d_i\ge d_0$.
Given $\delta>0$, choose
\begin{equation}
 0<\xi<\min\{0.01,\delta/(2+\delta)\},\qquad
 m_0=1-\xi,\qquad M_0=(1+\delta)m_0>1+\xi .
\end{equation}
Choose $1<B^2<1.05$ with $B^{-2}>1-\xi/4$ and take the two block
tolerances at most $\xi/4$. By Lemmas~\ref{ng:lem:code-array} and
\ref{ng:lem:code-target}, choosing $\eta$ and then $\theta_0$ sufficiently
small, we obtain
\begin{align}
 \|D^2(-\log p_t^0)-I\|_\infty
 &\le\max\{\xi/4,1-B^{-2}\}\le\xi/4,\\
 \|D^2(-\log p_t)-I\|_\infty
 &\le\xi/4+\|D^2\log(p_t/p_t^0)\|_\infty\le\xi/2 .
\end{align}
These choices are independent of $t,\sigma$ and leave room for the
perturbation in Lemma~\ref{ng:lemma:startup}.

\subsubsection{A bounded comparison trajectory}
Take $L=1000\sqrt{\log(1/t)}$ in Proposition~\ref{ng:prop:slow}.
In particular, $\|G-G_L\|_2\le t^{50000}$ for small $t$, by the Gaussian
tail estimate. Write
\begin{equation}
 A=5000\log(1/t),\qquad D=16\log(1/t).
\end{equation}
On $-A\le\tau\le D$, in the time scale of Lemma~\ref{ng:lem:fast},
let
\begin{equation}
 R(\tau)=(Z_i(\tau),Z_j(\tau),G_L).
\end{equation}
Here, the two block trajectories are the indicated one-block orbits.
Let $X^b$ be the exact continuous solution for $p_t$ starting at
$R(-A)$ at time $-A$. We claim
\begin{equation}\label{ng:eq:comparison}
 \sup_{[-A,D]}\|X^b-R\|_\infty\le t^{28},\qquad
 \|X^b(D)-(z_*,G_L)\|_\infty\le t^{27}.
\end{equation}

For $p_t^0$, the field splits exactly on the product law of $R$.
At the unclipped Gaussian the last velocity vanishes. Hence, by
Lemma~\ref{ng:lem:transfer-rows}, the error from clipping in the
scaled velocity, uniformly on $[-L,L]$, is bounded by
\begin{equation}
 Ct^{-5/4}\|G-G_L\|_2^{1/2}\le Ct^{25000-5/4}\le t^{20000}.
\end{equation}
Furthermore, if $|\alpha|+|\beta|\le47$, then
$\min(|\alpha|,|\beta|)<24$. Thus, Lemma~\ref{ng:lem:code-target}
gives, for every bounded measurable $g$,
\begin{equation}
 \int x^\alpha (x')^\beta g(H)\dd(p_t-p_t^0)(x,x',H)=0 .
\end{equation}
By Lemma~\ref{ng:lem:fast-target-change}
and \eqref{ng:eq:fast-ends}, the residual of $R$ in scaled time at $p_t$
has supremum norm at most
\begin{equation}
     r(\tau)=t^{20000}+\mathcal P t^{47}
                            \min(1,e^{47\cdot0.98\tau}).
\end{equation}
The one-sided comparison \eqref{ng:eq:transfer-osl} gives, with
$\lambda=1/0.91$,
\begin{equation}
 \|X^b(\tau)-R(\tau)\|_2
   \le I(\tau):=\int_{-A}^{\tau}e^{\lambda(\tau-v)}r(v)\dd v .
\end{equation}

Write $\mathcal V(q,x)=t^{-1}V_{q,p_t}(x)$ and
$\Delta=X^b-R$. Until $\|\Delta\|_\infty$ reaches one, all positions
lie in the ball of radius $3L$. At a fixed observation in this ball,
the mean value theorem for the polynomial part and the remainder
estimate of Lemma~\ref{ng:lem:expansion} give
\begin{equation}
 |\mathcal V(q_{X^b},x)-\mathcal V(q_R,x)|
 \le t^{-1}\mathcal P\|\Delta\|_2 .
\end{equation}
For a fixed law, the covariance estimate in the proof of
Lemma~\ref{lip} gives
\begin{equation}
 D_x\mathcal V(q,x)=\operatorname{Cov}_{{\rm cross},x}
              -\operatorname{Cov}_{{\rm self},x}\preceq\lambda I.
\end{equation}
Splitting the difference of velocities at $\mathcal V(q_{X^b},R)$
and pairing with the direction of $\Delta$, we obtain
\begin{align}
 \frac{\dd}{\dd\tau}|\Delta|
 &\le\lambda|\Delta|+t^{-1}\mathcal P\|\Delta\|_2+r(\tau),\\
 \|\Delta(\tau)\|_\infty
 &\le I(\tau)+t^{-1}\mathcal P\int_{-A}^\tau
                        e^{\lambda(\tau-v)}I(v)\dd v\notag\\
 &\le (1+t^{-1}\mathcal P(A+D)) I(\tau).
\end{align}
In the last step we used $e^{\lambda(\tau-v)}I(v)\le I(\tau)$
for $v\le\tau$. The supremum distance is continuous by the
characteristic representation in Theorem~\ref{s2:well} on the
compact set of initial positions. Since $47\cdot0.98>\lambda$,
\begin{equation}
 I(\tau)\le C t^{20000}e^{\lambda(A+D)}
                 +\mathcal P t^{47}e^{\lambda D}.
\end{equation}
In particular, $46-16/0.91>28$ and $19999-5016/0.91>28$,
which precludes exit. The second estimate in \eqref{ng:eq:comparison}
uses $16\cdot1.85>28$.

\subsubsection{Comparison with the isotropic Gaussian}\label{ng:change-time}

Use Lemma~\ref{ng:lemma:startup} with
\begin{equation}
        \alpha=e^{-0.98A}=t^{4900},\qquad
        W=(Z_i(-A),Z_j(-A))/\alpha .
\end{equation}
By Lemma~\ref{ng:lem:fast}, this vector is centered and uniformly bounded.
Take the tolerance $\delta_*$ in Lemma~\ref{ng:lemma:startup}
small enough that
\begin{equation}
 W_2(\widetilde p_t,p_t)\le t^{30000},\qquad
 \|D^2\log(\widetilde p_t/p_t)\|_\infty\le\xi/4 .
\end{equation}
Indeed, for a maximal coupling $(Y,\widetilde Y)$, Cauchy--Schwarz gives
\begin{align}
 W_2^2(\widetilde p_t,p_t)
 &\le\big(\E|\widetilde Y-Y|^4\big)^{1/2}\mathbb P(\widetilde Y\ne Y)^{1/2}\notag\\
 &\le C\|\widetilde p_t-p_t\|_{\rm TV}^{1/2}
 \le C\|\log(\widetilde p_t/p_t)\|_\infty^{1/2}
\end{align}
for a small log ratio. The fourth moments are bounded since the two
marginals are preserved. Thus, it suffices to take
$C\delta_*^{1/4}\le t^{30000}$ and $C\delta_*\le\xi/4$ for a
sufficiently large $C$. In particular, $\widetilde p_t$ is centered, and
\begin{equation}
 m_0I\prec (1-3\xi/4)I\preceq-D^2\log\widetilde p_t
       \preceq(1+3\xi/4)I\prec M_0I .
\end{equation}

Let $X(u)$ be the flow from $\gamma_{d,\sigma}$ for this fixed
$\widetilde p_t$, parametrized by physical time $u$. Lemmas~\ref{ng:lem:fast}
and~\ref{ng:lemma:startup} use different origins for $\tau$. We match time $T$ in
the proof of Lemma~\ref{ng:lemma:startup} to time $-A$ for the
arrays in Lemma~\ref{ng:lem:fast}. Recalling $w(\tau_\sigma)=\sigma$,
we have
\begin{align}
 T_1&=\frac{T_{\rm end}}t=\frac{T-\tau_\sigma}t,\\
 \tau&=\tau_\sigma+tu\qquad &&(0\le u\le T_1)
       &&\text{in Lemma~\ref{ng:lemma:startup}},\\
 \tau&=-A+t(u-T_1) &&(T_1\le u\le T_1+(A+D)/t)
       &&\text{in Lemma~\ref{ng:lem:fast}}.
\end{align}
Here, $T,A,D$ are fixed as $\sigma\downarrow0$, whereas $T_1\to\infty$.
In what follows we use the time variable of the arrays. By
Lemma~\ref{ng:lemma:startup}, for all sufficiently small $\sigma$,
\begin{align}
 W_2(\Law(X(T_1)),\Law(R(-A)))
 &\le W_2(\Law(X(T_1)),\Law(\alpha W)\otimes\gamma_{1,B})
             +\|G-G_L\|_2\notag\\
 &\le C(t^{4900})^{1.4}+t^{50000}=Ct^{6860}+t^{50000}.
\end{align}
Couple the two laws optimally and propagate the labels for the next
$(A+D)/t$ units of physical time.
By \eqref{ng:eq:transfer-rough}, uniformly along $X^b$,
\begin{equation}
 t^{-1}\|F_{\widetilde p_t}(X^b)-F_{p_t}(X^b)\|_2
 \le t^{-1}\left(t^{30000}
     +\sqrt{4t\|X^b\|_2t^{30000}/m_0}\right)\le Ct^{14000}.
\end{equation}
By \eqref{ng:eq:transfer-osl} at $\widetilde p_t$,
\begin{equation}\label{ng:eq:tiny}
 \begin{aligned}
 &\sup_{-A\le\tau\le D}
 \|X(T_1+(\tau+A)/t)-X^b(\tau)\|_2\\
 &\quad\le Ce^{\lambda(A+D)}(t^{6860}+t^{50000}+t^{14000})
 \le Ct^{6860-5016/0.91}\le t^{1000}.
 \end{aligned}
\end{equation}

\subsubsection{The projection onto the first block}

For the first block put
\begin{equation}
 \Gamma_t=\bigcup_i\big(\{0,x_i\}\cup Z_i(\R)\big).
\end{equation}
The number of sites is independent of $t$. Since the vector field
in \eqref{ng:eq:fast-exp} vanishes at $0,x$ and is uniformly Lipschitz,
\begin{equation}
 |\dot Z(\tau)|_a\le C\min\{|Z(\tau)|_a,|Z(\tau)-x|_a\}.
\end{equation}
By \eqref{ng:eq:fast-ends} and equivalence of the tuple norms,
\begin{equation}
 \sum_i\int_\R|\dot Z_i(\tau)|\dd\tau
 \le C\left(\int_{-\infty}^0e^{0.98\tau}\dd\tau+
             \int_0^\infty e^{-1.85\tau}\dd\tau\right)\le C .
\end{equation}
Write $\pi_1$ for the projection onto this block and put
$T_2=T_1+(A+D)/t$. Since
$0\in\Gamma_t$, Lemma~\ref{ng:lemma:startup} up to $T_1$ and
\eqref{ng:eq:comparison}, \eqref{ng:eq:tiny} thereafter give
\begin{equation}
 \|\dist(\pi_1 X(u),\Gamma_t)\|_2
 \le\begin{cases}
 C\alpha^{0.95}&0\le u\le T_1,\\
 t^{28}+t^{1000}&T_1\le u\le T_2 .
 \end{cases}
\end{equation}
We fix the moment bound in \eqref{ng:inputs} before choosing $t$.
Both $p_t$ and $\widetilde p_t$ are centered and belong to
$\mathcal C_{m_0,M_0}$ for $0<t\le t_0$ with $t_0$ sufficiently
small. As in Subsection~\ref{sec:localmoment}, for $0<a_0<m_0/8$ we have
\begin{equation}
 p_t(y)+\widetilde p_t(y)\le Ce^{-m_0|y|^2/4},\qquad
 \sup_{0<t\le t_0}\int e^{a_0|y|^2}\dd(p_t+\widetilde p_t)(y)<\infty .
\end{equation}
Fix such an $a_0$ and take $C_0$ larger than this supremum.
In particular, the constants in Lemma~\ref{ng:lem:transfer-rows}
and \eqref{ng:eq:ng-tail} below can be taken independent of
$t,\sigma$ for $0<\sigma\le1$.

Given $0<r<1$, take $0<t\le t_0$ sufficiently small that
\begin{equation}
 \max\{C\alpha^{0.95},\,t^{28}+t^{1000},\,t^{900}\}<r/20,\qquad
 t^{17/4}<r .
\end{equation}
We impose also the smallness conditions on $t$ below, which are
independent of $\sigma$. We take
\begin{equation}
 \eps_*=1/t,\qquad p_*=\widetilde p_t,\qquad \Gamma_*=\Gamma_t .
\end{equation}
By the covariance assertion in Lemma~\ref{ng:lemma:startup},
\begin{equation}
 \Cov(p_*)=\operatorname{diag}((1-\theta_0t^{30})I_{d-1},B^2),
 \qquad \tfrac12 I_d\preceq\Cov(p_*)\preceq2I_d .
\end{equation}
The number and total length of the curves are bounded independently
of $r$. To summarize, after fixing the arrays and $m_0,\pi_1,a_0,C_0$,
we make the remaining choices in the order
\begin{equation}
 r\ \longrightarrow\ t\ \longrightarrow\
 (\eps_*,p_*,\Gamma_*)\ \longrightarrow\
 \sigma\ \longrightarrow\ (T_1,T_2)\ \longrightarrow\ (\delta_0,h_0).
\end{equation}
In particular, only the last two pairs may depend on $\sigma$.

\subsubsection{Uniformity over the steps and the number of iterations}
Fix any sufficiently small $\sigma>0$ and write
$\gamma_\sigma=\gamma_{d,\sigma}$. Let $X_k$ denote the particle positions at
step $k$ on the
space of labels. The initial law is $\nu$, and the empirical target $p'$ is
fixed. It suffices to
work deterministically under
\begin{equation}\label{ng:eq:ng-draw}
 W_2(\nu,\gamma_\sigma)+W_2(p',\widetilde p_t)<\delta_0,\qquad
 \int e^{a_0 |y|^2}\dd p'(y)\le C_0 ,
\end{equation}
where $a_0,C_0$ are as above and $\delta_0>0$ will be small.
All choices below are uniform over meshes with $0<h_j\le h_0\le1$.

Write $u_k=\sum_{j<k}h_j$ and $q_u=\Law(X(u))$. By \eqref{tracklocal}
and continuity of the flow, we can take $\delta_0,h_0$ so small that
\begin{align}
 \sup_{u_k\le T_2+1}W_2^2(\Law(X_k),q_{u_k})
 &\le C_{T_2+1}(\delta_0^2+h_0+\delta_0)\le t^{1800},\\
 \sup_{T_2\le u\le T_2+h_0}W_2(q_u,q_{T_2})&\le t^{900}.
\end{align}
For $u_k<T_2$, the distance to $\Gamma_t$ is $1$-Lipschitz, so
\begin{align}
 \|\dist(\pi_1 X_k,\Gamma_t)\|_2
 &\le\|\dist(\pi_1 X(u_k),\Gamma_t)\|_2
       +W_2(\Law(X_k),q_{u_k})\notag\\
 &\le r/20+t^{900}\le r/10,\\
 \PP(\dist(\pi_1 X_k,\Gamma_t)>r)
 &\le r^{-2}\|\dist(\pi_1 X_k,\Gamma_t)\|_2^2\le 1/100 .
\end{align}
If no mesh point reaches $T_2$, this proves \eqref{ng:tube}.

Otherwise put $n=\min\{k:u_k\ge T_2\}$. Glue the two optimal
couplings above to the coupling in \eqref{ng:eq:tiny} at $\tau=D$.
Conditionally on $X_n$ and $X^b(D)$ retain the corresponding empirical
path and the labels $(i,j,G)$, respectively. Since $u_n\le T_2+h_0$,
\begin{align}
 \|X_n-X^b(D)\|_2
 &\le W_2(\Law(X_n),q_{u_n})+W_2(q_{u_n},q_{T_2})
                           +\|X(T_2)-X^b(D)\|_2\notag\\
 &\le 2t^{900}+t^{1000}\le3t^{900}.
\end{align}
Consequently, for $E=\{|X_n-X^b(D)|>t^{27}\}$,
\begin{equation}
 \vartheta:=\PP(E)\le t^{-54}\|X_n-X^b(D)\|_2^2
                       \le9t^{1746}\le t^{1700}.
\end{equation}

\subsubsection{An estimate on the exceptional labels}
We claim that, uniformly over the entire iteration,
\begin{equation}\label{ng:eq:ng-tail}
 \|{\bf1}_E X_k\|_2\le \delta_0+C t^{-1/2}\vartheta^{1/4},
 \qquad \|X_k\|_2\le C t^{-1/2}.
\end{equation}
In fact, with $Y'$ and $X_k'$ denoting the cross and self partners
of a source label $I$, respectively, we have
\begin{equation}
 X_{k+1}=(1-h_k)X_k+h_k\E[Y'+X_k-X_k'\mid I],
 \qquad
 \|\E[Y'+X_k-X_k'\mid I]\|_4\le Ct^{-1/2}
\end{equation}
by Jensen's inequality, \eqref{ng:eq:ng-draw}, and \eqref{eq:subgauss}.
Denote this conditional mean by $U_k$ and couple $X_0$ to
$X^0\sim\gamma_\sigma$ with $\|X_0-X^0\|_2\le\delta_0$.
With $b_{i,k}=\prod_{j=i}^{k-1}(1-h_j)$, iteration gives
\begin{align}
 X_k&=b_{0,k}(X_0-X^0)+b_{0,k}X^0+\sum_{i<k}h_i b_{i+1,k}U_i,\\
 b_{0,k}+\sum_{i<k}h_i b_{i+1,k}
 &=b_{0,k}+\sum_{i<k}(b_{i+1,k}-b_{i,k})=1 .
\end{align}
All weights are nonnegative. Thus, $\|X_k\|_2\le\delta_0+Ct^{-1/2}$,
and for \emph{any} event $E$ of probability $\vartheta$,
\begin{equation}
 \|\mathbf1_E X_k\|_2
 \le\delta_0+\vartheta^{1/4}
 \left(b_{0,k}\|X^0\|_4+\sum_{i<k}h_i b_{i+1,k}\|U_i\|_4\right)
 \le\delta_0+Ct^{-1/2}\vartheta^{1/4}.
\end{equation}
In particular, the event may depend on the positions at time $u_n$.

\subsubsection{Confinement of the auxiliary polygon}\label{ng:later-time}
Define auxiliary labels by $A_n=\mathbf1_{E^c}X_n+\mathbf1_E X^b(D)$.
By \eqref{ng:eq:comparison}, $\|A_n-(z_*,G_L)\|_\infty\le 2t^{27}$.
Thus, the sum of the two initial errors in Proposition~\ref{ng:prop:slow}
is bounded by $4t^{27}<t^{26}$. For $j\ge n$ and $u_j\le u\le u_{j+1}$
put
\begin{equation}
 A(u)=A_j+(u-u_j)\Big(\mathbf1_{E^c}F_{p'}(X_j)
                          +\mathbf1_E F_{p_t}(A_j)\Big),
 \qquad A_j=A(u_j).
\end{equation}
Inductively $A_j=X_j$ on $E^c$. The particle iteration continues to use
all labels in both optimizations.

As long as the bounds in Proposition~\ref{ng:prop:slow} hold,
the auxiliary polygon $A$ has norm at most $4L$ pointwise.
By \eqref{ng:eq:ng-tail},
\begin{equation}
 \|X_j-A_j\|_2\le\|\mathbf1_E X_j\|_2+4L\sqrt{\vartheta}
          \le\delta_0+Ct^{-1/2}\vartheta^{1/4}.
\end{equation}
Lemma~\ref{ng:lem:transfer-rows} with radius parameter $2L$ gives
$\|A-A_j\|_\infty\le Ch_0t^{-1/2}$. At the mesh point, the observations
on $E^c$ coincide. On the segment, we vary both the observation and
the law. The two estimates of the lemma give, respectively,
\begin{align}
 \|\mathbf1_{E^c}(F_{p'}(X_j)-F_{p_t}(A_j))\|_\infty
 &\le Ct^{-1/4}\big(2\delta_0+Ct^{-1/2}\vartheta^{1/4}
                              +t^{30000}\big)^{1/2},\\
 \|F_{p_t}(A_j)-F_{p_t}(A)\|_\infty
 &\le C\|A_j-A\|_\infty+Ct^{-1/4}\|A_j-A\|_2^{1/2}\notag\\
 &\le Ct^{-1/2}(h_0+\sqrt{h_0}).
\end{align}
Consequently,
\begin{equation}
 \left\|\frac{dA}{du}-F_{p_t}(A)\right\|_\infty
 \le Ct^{-1/2}\left(\sqrt{h_0}+\vartheta^{1/8}
                +t^{1/4}(2\delta_0+t^{30000})^{1/2}\right)
 \le t^{50}.
\end{equation}
Here, we used $W_2(\widetilde p_t,p_t)\le t^{30000}$. The last
inequality holds by first fixing $t$ sufficiently small and then
decreasing $h_0,\delta_0$. Apply Proposition~\ref{ng:prop:slow} with
physical time measured from $u_n$, i.e., with $s=t^{48}(u-u_n)$
in its proof. This precludes exit on every finite sequence of steps.
In the first block each retained position
remains within $t^{17/4}<r$ of its designated site. Since this site belongs to $\Gamma_t$,
\begin{equation}
 \sup_{k\ge n}\PP\big(\dist(\pi_1 X_k,\Gamma_t)>r\big)
 \le\PP(E)\le t^{1700}<0.01 .
\end{equation}
Combining this with the estimate before $T_2$, for every mesh
satisfying the step bound and all data satisfying \eqref{ng:inputs},
we have
\begin{equation}
 \inf_{k\ge0}q_k^{N,M}\big(\{x:\dist(\pi_1x,\Gamma_t)\le r\}\big)
 \ge 0.99 .
\end{equation}
This proves \eqref{ng:tube} and concludes the proof of
Proposition~\ref{ng:small}.\hfill$\square$
\endgroup

\end{document}